\documentclass[12pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-6.5>rsfs5<6.5-7.5>rsfs7<7.5->rsfs10}{}
\usepackage{booktabs,array,longtable}
\usepackage{tikz}
\usepackage{graphicx}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{fillbetween}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{imakeidx}%
\usepackage{environ}
\PassOptionsToPackage{hypertexnames=false}{hyperref}

\makeatletter

\usepackage{lmodern}
\usepackage[sc]{mathpazo}
\usepackage{bm}
\usepackage{microtype}
\microtypesetup{stretch=15,shrink=15}

\usepackage{geometry}
\allowdisplaybreaks[2]

\usepackage{enumitem}
\setlist{topsep=4pt plus 2pt minus 1pt,itemsep=2pt plus 1pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.5em}
\setlist[enumerate]{leftmargin=2em}

\usepackage[newparttoc]{titlesec}
\usepackage{titletoc,fancyhdr}

\newcommand{\trilogy@spacedsc}[1]{{\scshape\textls[90]{\MakeLowercase{#1}}}}
\newcommand{\trilogy@headpar}{\rightskip=0pt plus 0.5\hsize\relax
  \parfillskip=0pt plus 0.5\hsize\relax\hyphenpenalty=10000\relax\exhyphenpenalty=10000\relax}

\titleformat{\part}[display]
  {\normalfont\centering}
  {\large\trilogy@spacedsc{\partname\ \thepart}}
  {22pt}
  {\fontsize{22}{28}\selectfont}
\assignpagestyle{\part}{empty}

\titleformat{\chapter}[display]
  {\normalfont\trilogy@headpar}
  {\trilogy@spacedsc{\chaptertitlename\ \thechapter}}
  {12pt}
  {\fontsize{20}{25}\selectfont}
\titleformat{name=\chapter,numberless}[display]
  {\normalfont\trilogy@headpar}
  {}
  {0pt}
  {\fontsize{20}{25}\selectfont\trilogy@starmark}
\titlespacing*{\chapter}{0pt}{12pt}{30pt}
\newcommand{\trilogy@starmark}[1]{#1\markboth{#1}{#1}}

\titleformat{\section}
  {\normalfont\fontsize{13.5}{17}\selectfont\bfseries\trilogy@headpar}{\thesection}{0.75em}{}
\titlespacing*{\section}{0pt}{22pt plus 4pt minus 2pt}{9pt plus 2pt}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries\trilogy@headpar}{\thesubsection}{0.75em}{}
\titlespacing*{\subsection}{0pt}{15pt plus 3pt minus 2pt}{6pt plus 1pt}
\titleformat{\paragraph}[runin]
  {\normalfont\normalsize\bfseries}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{9pt plus 2pt minus 1pt}{0.6em}

\newcommand{\shorthead}[2]{\expandafter\def\csname trilogy@sh@\detokenize{#1}\endcsname{#2}}
\newcommand{\trilogy@lookup}[1]{%
  \ifcsname trilogy@sh@\detokenize{#1}\endcsname
    \expandafter\let\expandafter\trilogy@headtext\csname trilogy@sh@\detokenize{#1}\endcsname
  \else
    \def\trilogy@headtext{#1}%
  \fi}
\newcommand{\trilogy@headfont}{\normalfont\small\itshape}
\DeclareRobustCommand{\trilogy@hd}[2]{%
  \ifx\relax#1\relax\else{\upshape#1}\hspace{0.8em}\fi#2}
\newsavebox{\trilogy@chapbox}
\newsavebox{\trilogy@secbox}
\newsavebox{\trilogy@cachedchapbox}
\newsavebox{\trilogy@cachedsecbox}
\newif\iftrilogy@headtoolong
\newif\iftrilogy@cachedheadtoolong
\let\trilogy@cachedheadkey\relax
\newcommand{\trilogy@computeheads}{%
  \trilogy@headtoolongfalse
  \sbox\trilogy@chapbox{\trilogy@headfont\nouppercase{\leftmark}}%
  \sbox\trilogy@secbox{}%
  \protected@edef\trilogy@l{\leftmark}%
  \protected@edef\trilogy@r{\rightmark}%
  \ifx\trilogy@r\@empty\else\ifx\trilogy@r\trilogy@l\else
    \sbox\trilogy@secbox{\trilogy@headfont\nouppercase{\rightmark}}%
  \fi\fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@ 4em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@chapbox{\trilogy@headfont\@chapapp\ \thechapter}%
    \trilogy@headtoolongtrue
  \fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@\wd\trilogy@secbox\advance\dimen@ 8em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@secbox{\trilogy@headfont
      \expandafter\let\csname trilogy@hd \endcsname\trilogy@hdnum\nouppercase{\rightmark}}%
  \fi}
\newcommand{\trilogy@heads}[1]{%
  \protected@edef\trilogy@headkey{%
    {\leftmark}{\rightmark}{\the\headwidth}%
    {\fontname\font}{\the\dimexpr1em\relax}{\thechapter}{\@chapapp}}%
  \ifx\trilogy@headkey\trilogy@cachedheadkey\else
    \trilogy@computeheads
    \global\setbox\trilogy@cachedchapbox=\copy\trilogy@chapbox
    \global\setbox\trilogy@cachedsecbox=\copy\trilogy@secbox
    \global\let\trilogy@cachedheadkey\trilogy@headkey
    \iftrilogy@headtoolong
      \global\trilogy@cachedheadtoolongtrue
    \else
      \global\trilogy@cachedheadtoolongfalse
    \fi
  \fi
  \setbox\trilogy@chapbox=\copy\trilogy@cachedchapbox
  \setbox\trilogy@secbox=\copy\trilogy@cachedsecbox
  \iftrilogy@cachedheadtoolong
    \ifx\relax#1\relax\else\PackageWarningNoLine{trilogy-style}{Running head too long on
      page \thepage; give the chapter a \string\shorthead}\fi
  \fi}
\newcommand{\trilogy@hdnum}[2]{\ifx\relax#1\relax\else\S\,{\upshape#1}\fi}

\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\normalfont\small\thepage}%
  }
\renewcommand{\chaptermark}[1]{\trilogy@lookup{#1}%
  \markboth{\trilogy@hd{\ifnum\c@secnumdepth>\m@ne\if@mainmatter\thechapter\fi\fi}{\trilogy@headtext}}{}}
\renewcommand{\sectionmark}[1]{\trilogy@lookup{#1}%
  \markright{\trilogy@hd{\ifnum\c@secnumdepth>\z@\thesection\fi}{\trilogy@headtext}}}

\contentsmargin{2.2em}
\titlecontents{part}[0pt]
  {\addvspace{16pt plus 2pt}\normalfont}
  {\trilogy@spacedsc{\partname\ \thecontentslabel}\hspace{1em}}
  {}
  {\hfill\contentspage}
  [\addvspace{4pt}]
\titlecontents{chapter}[2.2em]
  {\addvspace{7pt plus 1pt}\normalfont}
  {\contentslabel{2.2em}}
  {\hspace*{-2.2em}}
  {\hfill\contentspage}
\titlecontents{section}[4.8em]
  {\normalfont\small}
  {\contentslabel{2.6em}}
  {\hspace*{-2.6em}}
  {\titlerule*[0.9em]{.}\contentspage}

\indexsetup{othercode={\small\raggedcolumns\maxbalancingoverflow=\z@}}
\@ifpackageloaded{natbib}{%
}{}

\newlength{\trilogyenvskip}
\newtheoremstyle{plain}{\trilogyenvskip}{\trilogyenvskip}
  {\itshape}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{definition}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{remark}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\itshape}{.}{0.5em}{}

\newcommand{\walkthroughname}{Technical walkthrough}

\newtheoremstyle{trilogysetoff}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont\leftskip=1.5em\rightskip=1.5em\relax}{}{\bfseries}{.}{0.5em}{}

\theoremstyle{definition}
\newtheorem{trilogywalk}{\walkthroughname}[chapter]

\theoremstyle{plain}

\newenvironment{trilogyaside}[1]
  {\par\addvspace{11pt plus 3pt minus 2pt}%
   \list{}{\leftmargin=1.5em\rightmargin=1.5em\topsep=0pt\partopsep=0pt\parsep=0pt
     \listparindent=1.5em\itemsep=0pt}%
   \item\relax{\trilogy@spacedsc{#1}}\par\nopagebreak\vspace{3pt}\noindent\ignorespaces}
  {\endlist\par\addvspace{11pt plus 3pt minus 2pt}}

\newcommand{\trilogyneedspace}[1]{\par\penalty-100\begingroup
  \setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\vfil\fi\break\fi\endgroup}

\usepackage[font=small,labelsep=period,skip=8pt]{caption}

\usepackage{etoolbox}
\patchcmd{\@footnotetext}{\footnotesize}{\small}{}{}

\newcommand{\trilogy@overhang}{0pt}
\newcommand{\widetablesetup}{%
  \setlength{\LTleft}{-\trilogy@overhang plus 1fill}%
  \setlength{\LTright}{-\trilogy@overhang plus 1fill}%
  \setlength{\linewidth}{\dimexpr\textwidth+2\dimexpr\trilogy@overhang\relax\relax}}

\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={},pdfpagemode=UseNone,pdfdisplaydoctitle=true,
  pdfstartview={FitH \hypercalcbp{\paperheight}}}

\makeatother
\usepackage{xurl}%
\usepackage{aliascnt}
\usepackage{zref-clever}
\zcsetup{cap=true}
\zcRefTypeSetup{chapter}{Name-sg=Section, name-sg=section, Name-pl=Sections, name-pl=sections}
\hypersetup{pdftitle={Supersymmetric Analysis of a Random Band Matrix at Criticality},pdfauthor={Patrick Lopatto}}

\numberwithin{equation}{chapter}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}

\aliascntresetthe{example}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\makeatletter
\@addtoreset{proposition}{chapter}\@addtoreset{lemma}{chapter}\@addtoreset{corollary}{chapter}
\@addtoreset{definition}{chapter}\@addtoreset{example}{chapter}\@addtoreset{remark}{chapter}
\makeatother

\makeatletter
\newcommand{\npp@noteblock}[2]{%
  \ifx\relax#1\relax\else{\centering\trilogy@spacedsc{#1}\par}\vspace{6pt}\fi
  {\centering
   \begin{minipage}{0.84\textwidth}\small\normalfont\setlength{\parindent}{1.5em}%
     \noindent\ignorespaces#2\end{minipage}\par}}
\NewEnviron{authorsnote}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Author's note}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\NewEnviron{abstractpage}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Abstract}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\newcommand{\npptitlepage}[2]{%
  \hypersetup{pageanchor=false}%
  \begin{titlepage}
  \centering\normalfont
  \vspace*{\stretch{1}}
  {\fontsize{28}{35}\selectfont #1\par}
  \vspace{1.1in}
  {\Large\def\\{\par\vspace{10pt}}#2\par}
  \vspace*{\stretch{1.6}}
  \end{titlepage}%
  \hypersetup{pageanchor=true}}
\makeatother
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\dd}{\, \mathrm d}
\newcommand{\iu}{\mathrm i}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}

\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks[2]

\patchcmd{\thebibliography}{\clubpenalty4000}{\clubpenalty10000}{}{}
\newcommand{\Str}{\operatorname{STr}}
\newcommand{\Sdet}{\operatorname{SDet}}
\newcommand{\Ber}{\operatorname{Ber}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\IPR}{\operatorname{IPR}}
\newcommand{\GUE}{\mathrm{GUE}}

\newcommand{\Grass}[1]{{\textstyle\bigwedge}_{#1}}
\newcommand{\Can}{\operatorname{Can}}

\usepackage{zref-xr}

\newcommand{\volumenumber}{II}
\hypersetup{pdftitle={Supersymmetric Analysis of a Random Band Matrix at Criticality, Volume II}}
\input{cross-volume-labels}
\begin{document}

\frontmatter
\npptitlepage{Supersymmetric Analysis of a\\ Random Band Matrix at Criticality\par\vspace{18pt}{\Large Volume~\volumenumber}}{Patrick Lopatto}
\begin{authorsnote}
With the exception of this note, the entire document is machine-written. I
have carefully supervised its preparation to ensure that the proofs are
readable and that previous literature is appropriately cited. I welcome
suggestions concerning mathematical corrections, omitted citations, and
attribution of ideas.

The author was partially supported by NSF grant DMS-2450004.
\end{authorsnote}
\begin{abstractpage}
We study the $N \times N$ complex Hermitian Gaussian band matrix whose variance profile is the inverse of $\Id - W^2 \Delta$, where $\Delta$ is the Neumann Laplacian on $\{1, \dots, N\}$, in the critical regime $W^2 \asymp N$. We prove that, for energies $E$ in a neighborhood of zero, the unfolded eigenvalue process converges to a stationary point process, whose law depends only on the limit $X$ of $N/((4 - E^2) W^2)$ and is given by the partition functions of a supersymmetric sigma model on an interval. We also determine the macroscopic law of the mass of an eigenvector selected near a given energy. Its density is the normalized exponential of a Brownian motion with drift, under the law tilted by its total mass; the same law describes the eigenvectors of the critical one-dimensional random Schr\"odinger operator. Further, we compute the limits of the two-energy correlations of the local densities of states at all pairs of interior sites, of the mean eigenvector profile at the scale of single sites, and of $N$ times the mean inverse participation ratio, which is $2 + 2X/3$. As $X \to 0$ and $X \to \infty$, we recover the pair statistics of the GUE and of a Poisson process, and in the localized limit we obtain an explicit random shape for the eigenvectors. The number variance in a window of length $L$ grows like $\sqrt{XL}$ as $L \to \infty$ at every fixed $X$, and we describe the crossover to Poisson statistics in windows of length of order $X$. Several of these results confirm predictions that physicists obtained from the sigma model. The proof starts from the supersymmetric representation of averages of ratios of characteristic polynomials, which for this profile is a transfer operator on a one-dimensional chain. We show that the transfer chain converges to the heat semigroup of the sigma model, whose noncompact direction produces the Brownian motion in the eigenvector law.

\end{abstractpage}
\tableofcontents

\mainmatter
\setcounter{chapter}{6}
\setcounter{part}{2}
\part{From the sigma model to the eigenvalues and eigenvectors}
\chapter{Inputs and the interface theorem}\label{s:interface}

In Part~III, we prove the results of \zcref{s:intro} from the sigma model of \zcref{s:sigma}. We use three kinds of input.

The first input is the sigma model itself. We use the definitions of \zcref{s:sigma}, the weighted realization of the generator in \zcref{p:sigma-regular}, the multiplier bounds of \zcref{l:sigma-multipliers}, and the analyticity of the partition function in the sources in \zcref{l:sigma-entire}. We also use the supersymmetric localization \zcref{l:sigma-localization} and its consequences \zcref{c:sigma-normalization,c:sigma-ward}. Finally, we use the reduction of rank one in \zcref{s:sigma-radial} (\zcref{l:sigma-polar,l:sigma-radial-integral,l:res-singlet,l:sigma-scalar,l:sigma-singlet}), with the rank-one calculus of \zcref{s:int-rank-one} and the two source derivatives at rank one computed in \zcref{l:sigma-jets}.

The second input consists of facts about the band matrix $H$ that do not involve supersymmetry: the lower bounds on its variance profile, the factorial moment bounds for eigenvalue counts, the asymptotics of the expected density, and the scalar Gaussian component of $H$. We prove them in \zcref{s:iface-variance,s:iface-counts,s:iface-density,s:iface-gaussian}.

The third input is the interface theorem, \zcref{t:interface}, which collects the four statements about $H$ that Part~IV proves. We state it in terms of the matrix $H$ and of the objects of \zcref{s:sigma} only, so that Part~III can be read without Part~IV.

The sections of Part~III are organized as follows. \zcref[S]{s:process} identifies the limiting spectral point process and its source law. \zcref[S]{s:extract} shows how moments of eigenvector entries are extracted from local resolvent moments at positive damping. \zcref[S]{s:residue} computes the limits of the sigma-model kernels as the damping tends to zero, in terms of the Brownian functionals of \zcref{d:brownian}. \zcref[S]{s:intensity,s:coarse} prove the results on local intensities, the inverse participation ratio and the coarse eigenvector law. \zcref[S]{s:metallic,s:scales} analyze the function $I_X$ and the spectral fluctuations on all scales.

Throughout this section, $H$ is the Gaussian band matrix of \zcref{d:model}, with variance matrix $J = (\Id - W^2 \Delta)^{-1}$, and we use the scaling of \eqref{e:scaling}.

\section{The variance profile}\label{s:iface-variance}

We first verify the image formula \eqref{e:intro-images} for $J$, and we record two lower bounds on the entries of $J$ that follow from it. Recall from \zcref{s:intro-results} that $\theta_W = 2 \operatorname{arsinh}(1/(2W))$ and $J_{\Z}(m) = (1 + 4W^2)^{-1/2} e^{-\theta_W |m|}$ for $m \in \Z$.

\begin{lemma}
Let\label{l:iface-variance} $N \ge 2$ and $W > 0$. Then the image formula \eqref{e:intro-images} holds for all $i, j \in \{1, \dots, N\}$. In particular, $J_{ij} \ge J_{\Z}(i - j) > 0$ and $J_{ii} \ge (1 + 4W^2)^{-1/2}$. If $W \ge 1$, then
\begin{equation}\label{e:iface-band-lower}
 J_{ij} \ge \frac{c_J}{W} \quad \text{for } |i - j| \le W, \qquad c_J = \frac{e^{-1}}{\sqrt 5}.
\end{equation}
\end{lemma}

\begin{proof}
We first check that $J_{\Z}(i - j)$ is the kernel of $(\Id - W^2 \Delta_{\Z})^{-1}$. By the definition of $\theta_W$ and the identities $\cosh \theta - 1 = 2 \sinh^2(\theta/2)$ and $\sinh \theta = 2 \sinh(\theta/2) \cosh(\theta/2)$, we have
\[
 \cosh \theta_W = 1 + \frac{1}{2W^2}, \qquad \sinh \theta_W = \frac{\sqrt{1 + 4W^2}}{2W^2} .
\]
For $r \neq 0$, we therefore have
\[
 J_{\Z}(r) - W^2 \bigl( J_{\Z}(r + 1) + J_{\Z}(r - 1) - 2 J_{\Z}(r) \bigr)
 = J_{\Z}(r) \bigl( 1 - 2W^2 (\cosh \theta_W - 1) \bigr) = 0 ,
\]
and for $r = 0$ the left side is
\[
\begin{aligned}
 J_{\Z}(0) \bigl( 1 + 2W^2 (1 - e^{-\theta_W}) \bigr) &= J_{\Z}(0) \bigl( 1 + 2W^2 (1 - \cosh \theta_W + \sinh \theta_W) \bigr) \\
 &= J_{\Z}(0) \sqrt{1 + 4W^2} = 1 .
\end{aligned}
\]

Next, let $\widetilde J_{ij}$ denote the right side of \eqref{e:intro-images}, extended to all $i \in \Z$ by the same formula; the series converges absolutely. Since $J_{\Z}$ is even, $\widetilde J_{ij}$ is invariant under the reflections $i \mapsto 1 - i$ and $i \mapsto 2N + 1 - i$, that is,
\[
 \widetilde J_{1 - i, j} = \widetilde J_{ij} = \widetilde J_{2N + 1 - i, j}, \qquad i \in \Z .
\]
In particular, $\widetilde J_{0 j} = \widetilde J_{1 j}$ and $\widetilde J_{N + 1, j} = \widetilde J_{N j}$,
so for $1 \le i \le N$ the Neumann Laplacian $\Delta$ acts on $\widetilde J_{\cdot j}$ as the Laplacian $\Delta_{\Z}$ of $\Z$. By the first step, we have, for $i \in \Z$,
\[
\begin{aligned}
 (\Id - W^2 \Delta_{\Z}) \, J_{\Z}(\cdot - j + 2mN)(i) &= \1\{ i = j - 2mN \}, \\
 (\Id - W^2 \Delta_{\Z}) \, J_{\Z}(\cdot + j - 1 + 2mN)(i) &= \1\{ i = 1 - j - 2mN \} .
\end{aligned}
\]
Only one of these points lies in $\{1, \dots, N\}$, namely $i = j$, from the first family with $m = 0$. We conclude that
\[
 \bigl( (\Id - W^2 \Delta) \widetilde J \bigr)_{ij} = \delta_{ij}, \qquad i, j \in \{1, \dots, N\} ,
\]
which means that $\widetilde J = J$.

Keeping only the term $J_{\Z}(i - j)$ of \eqref{e:intro-images}, whose other terms are positive, we find
\[
 J_{ij} \ge J_{\Z}(i - j), \qquad J_{ii} \ge J_{\Z}(0) = (1 + 4W^2)^{-1/2} .
\]
Now let $W \ge 1$ and $|i - j| \le W$. Using $\operatorname{arsinh} y \le y$ for $y \ge 0$, we have $\theta_W \le 1/W$, and the first bound yields
\[
 J_{ij} \ge J_{\Z}(i - j) \ge \frac{e^{-\theta_W W}}{\sqrt{1 + 4W^2}} \ge \frac{e^{-1}}{\sqrt 5 \, W} = \frac{c_J}{W} ,
\]
where we used $1 + 4W^2 \le 5W^2$ in the last inequality.
\end{proof}

\section{Factorial moments of eigenvalue counts}\label{s:iface-counts}

For an interval $I \subset \R$, let $\mathcal N_H(I)$ denote the number of eigenvalues of $H$ in $I$, counted with multiplicity. For $a \in \R$ and an integer $m \ge 1$, let $(a)_m = a (a - 1) \cdots (a - m + 1)$ denote the falling factorial.

The following bound is due to Peled, Schenker, Shamis, and Sodin \cite{peled2019wegner}, who proved it for deformed block-Gaussian matrices. For $m = 1$ it is a Wegner estimate, and for $m \ge 2$ an estimate of Minami type. The bound depends on the blocks only through their total size, and this is what makes it uniform in $W$. We reduce our ensemble to theirs by splitting off a block-diagonal Gaussian matrix, as in their proof of \cite[Corollary~1.6]{peled2019wegner}. The only difference is that our variance profile is not translation invariant, and we use \zcref{l:iface-variance} in place of their assumption on the shape function.

\begin{lemma}\label{l:iface-counts}
There exists an absolute constant $C_{\mathrm{cnt}} > 0$ such that for all $N \ge W \ge 4$, all intervals $I \subset \R$ and all integers $m \ge 1$,
\begin{equation}\label{e:iface-counts}
 \E \bigl( \mathcal N_H(I) \bigr)_m \le \bigl( C_{\mathrm{cnt}} N |I| \bigr)^m .
\end{equation}
In particular, for all $E \in (-2, 2)$, all bounded intervals $A \subset \R$, and all $m \ge 1$, the unfolded process $\Xi_N$ of \zcref{s:intro-results} satisfies
\begin{equation}\label{e:iface-counts-unfolded}
 \E \bigl( \Xi_N(A) \bigr)_m \le \Bigl( \frac{C_{\mathrm{cnt}} |A|}{\rho(E)} \Bigr)^m .
\end{equation}
\end{lemma}

\begin{proof}
We first recall the result of \cite{peled2019wegner} in the form we use. In the normalization of \cite[Section~1 and Remark~1.5]{peled2019wegner}, a GUE matrix of size $n$ is a Hermitian matrix $V$ with density proportional to $\exp(-\frac n2 \Tr V^2)$. Its entries on and above the diagonal are independent, the diagonal entries are real centered Gaussians of variance $1/n$, and the off-diagonal entries have independent centered real and imaginary parts of variance $1/(2n)$ each. Let $V_1, \dots, V_\ell$ be independent GUE matrices of sizes $n_1, \dots, n_\ell$. Let $A$ be a deterministic Hermitian matrix of size $n_1 + \dots + n_\ell$. The unitary case of \cite[Theorem~3]{peled2019wegner} states that there exists an absolute constant $C_1$ such that for all intervals $I$ and all $m \ge 1$,
\begin{equation}\label{e:iface-psss}
 \E \bigl( \mathcal N_{A + V_1 \oplus \dots \oplus V_\ell}(I) \bigr)_m \le \Bigl( C_1 |I| \sum_{j = 1}^\ell n_j \Bigr)^m .
\end{equation}

We now write $H$ in this form. Let $\ell = \lceil N/\lfloor W \rfloor \rceil$, and partition $\{1, \dots, N\}$ into $\ell$ consecutive discrete intervals whose lengths $n_1, \dots, n_\ell$ satisfy $n_j \in \{ \lfloor N/\ell \rfloor, \lceil N/\ell \rceil \}$. We claim that
\begin{equation}\label{e:iface-blocks}
 \frac W4 \le n_j \le W, \qquad 1 \le j \le \ell .
\end{equation}
The upper bound follows from $N/\ell \le \lfloor W \rfloor \le W$. For the lower bound, the inequalities $\ell < N/\lfloor W \rfloor + 1$ and $N \ge \lfloor W \rfloor$ imply that
\[
 \frac N\ell > \frac{N \lfloor W \rfloor}{N + \lfloor W \rfloor} \ge \frac{\lfloor W \rfloor}{2}, \qquad \text{so that} \qquad n_j \ge \Bigl\lfloor \frac N\ell \Bigr\rfloor \ge \frac{\lfloor W \rfloor - 1}{2} \ge \frac{W - 2}{2} \ge \frac W4 ,
\]
where we used $W \ge 4$ in the last step. Two sites $i, i'$ in the $j$th interval satisfy
\[
 |i - i'| \le n_j - 1 < W ,
\]
and using \eqref{e:iface-band-lower} and \eqref{e:iface-blocks}, we obtain
\begin{equation}\label{e:iface-block-variance}
 J_{i i'} \ge \frac{c_J}{W} \ge \frac{\sigma^2}{n_j}, \qquad \sigma^2 = \frac{c_J}{4} .
\end{equation}

Let $V_1, \dots, V_\ell$ be independent GUE matrices of sizes $n_1, \dots, n_\ell$. We let $H_0$ be an independent Hermitian matrix with independent centered Gaussian entries on and above the diagonal, with real diagonal entries and with independent real and imaginary parts of equal variance off the diagonal, such that
\[
 \E |(H_0)_{i i'}|^2 = J_{i i'} - \frac{\sigma^2}{n_j} \1 \{ i, i' \text{ lie in the } j\text{th interval} \} .
\]
These variances are nonnegative by \eqref{e:iface-block-variance}. The matrix $H_0 + \sigma (V_1 \oplus \dots \oplus V_\ell)$ has independent centered Gaussian entries on and above the diagonal, with the same variances and the same real structure as $H$. It therefore has the law of $H$.

Conditionally on $H_0$, the matrix $\sigma^{-1} H_0 + V_1 \oplus \dots \oplus V_\ell$ has the form of \eqref{e:iface-psss}, with
\[
 A = \sigma^{-1} H_0, \qquad \sum_{j = 1}^\ell n_j = N .
\]
We apply \eqref{e:iface-psss} to it with the interval $\sigma^{-1} I$. Since $\mathcal N_H(I) = \mathcal N_{\sigma^{-1} H}(\sigma^{-1} I)$, we find
\[
 \E \bigl[ \bigl( \mathcal N_H(I) \bigr)_m \bigm| H_0 \bigr] \le \Bigl( \frac{C_1 N |I|}{\sigma} \Bigr)^m ,
\]
and taking the expectation over $H_0$ proves \eqref{e:iface-counts} with $C_{\mathrm{cnt}} = C_1/\sigma$. Finally, we have
\[
 \Xi_N(A) = \mathcal N_H \bigl( E + a_N^{-1} A \bigr), \qquad \bigl| E + a_N^{-1} A \bigr| = \frac{|A|}{N \rho(E)} ,
\]
and \eqref{e:iface-counts-unfolded} follows from \eqref{e:iface-counts}.
\end{proof}

\section{The expected density}\label{s:iface-density}

The case $m = 1$ of \eqref{e:iface-counts} shows that the expected eigenvalue distribution $N^{-1} \E \sum_\alpha \delta_{\lambda_\alpha}$ is absolutely continuous, with density bounded by $C_{\mathrm{cnt}}$. We let $\rho_{N, W}$ denote this density. We will use the following theorem of Disertori, Lohmann, and Sodin \cite{disertori2021density}, which identifies $\rho_{N, W}$ with the semicircle density up to an error $O(N^{-1} + W^{-2})$ for our ensemble. Their ensemble \cite[(1.4)]{disertori2021density} has the variance matrix $(-W^2 \Delta_N + 1_N)^{-1}$, where $\Delta_N$ has diagonal entries $-1$ at the two endpoints and $-2$ elsewhere, and off-diagonal entries $1$ between neighbors. We have $\Delta_N = \Delta$, so that this variance matrix is our $J$, and their ensemble is ours.\footnote{Disertori, Lohmann, and Sodin write the covariance in \cite[(1.2) and (1.4)]{disertori2021density} as $\E H_{x, y} H_{x', y'} = \delta_{x, x'} \delta_{y, y'} J_{xy}$. Read literally, this is not the covariance of a complex Hermitian matrix. We read it as $\E H_{x, y} \overline{H_{x', y'}} = \delta_{x, x'} \delta_{y, y'} J_{xy}$, which is \eqref{e:intro-covariance}. Their supersymmetric representation \cite[Proposition~2.1]{disertori2021density}, with one complex boson and one pair of Grassmann variables per site, confirms this reading, since it is the representation for complex Hermitian matrices.} Their finite-volume density of states is our $\rho_{N, W}$, and their $\rho_{\mathrm{s.c.}}$ is our $\rho$.

\begin{lemma}\label{l:iface-density}
For every compact interval $I \subset (-2, 2)$, there exists $C_I > 0$ such that for all $W \ge 2$ and $N \ge C_I W \log W$,
\begin{equation}\label{e:iface-dls}
 \sup_{\lambda \in I} |\rho_{N, W}(\lambda) - \rho(\lambda)| \le C_I \bigl( N^{-1} + W^{-2} \bigr) .
\end{equation}
Consequently, let $N, W \to \infty$ with $N/W^2$ bounded below, and let $E_0 \in (0, 2)$ and $R > 0$. Then, uniformly for $|E| \le E_0$, the density $\varrho_N(x) = \rho_{N, W}(E + x/a_N)/\rho(E)$ of $\E \Xi_N$ satisfies
\begin{equation}\label{e:iface-intensity}
 \sup_{|x| \le R} |\varrho_N(x) - 1| \to 0 ,
\end{equation}
and for every deterministic sequence $\bar r_N \downarrow 0$,
\begin{equation}\label{e:iface-window}
 \sup_{0 < r \le \bar r_N} \Bigl| \frac{A_N(E, r)}{N \rho(E)} - 1 \Bigr| \to 0, \qquad A_N(E, r) = \E \sum_\alpha \phi_{E, r}(\lambda_\alpha) ,
\end{equation}
where $A_N(E, r)$ is the denominator of the unrooted selection in \zcref{d:selection}.
\end{lemma}

\begin{proof}
The bound \eqref{e:iface-dls} combines the two estimates of \cite[Theorem~1]{disertori2021density},
\[
 |\rho_{N, W}(\lambda) - \rho_\infty(\lambda)| \le \frac{C(\lambda)}{N}, \qquad |\rho_\infty(\lambda) - \rho(\lambda)| \le \frac{C(\lambda)}{W^2} ,
\]
where $\rho_\infty$ is their infinite-volume density of states. These estimates hold for $|\lambda| < 2$ and $N \ge C(\lambda) W \log W$, and \cite[Remark~1.3]{disertori2021density} states that the constants $C(\lambda)$ are bounded on compact subintervals of $(-2, 2)$.

We now prove the consequences, and we set
\[
 I = \Bigl[ -\frac{2 + E_0}{2}, \frac{2 + E_0}{2} \Bigr] .
\]
The condition $N \ge C_I W \log W$ holds for all sufficiently large $W$, since $N/W^2$ is bounded below. Further, the bound $a_N \ge N \rho(E_0)$ implies that $E + x/a_N \in I$ for $|x| \le R$ and all sufficiently large $N$, and for such $x$ and $N$ we have
\[
\begin{aligned}
 |\varrho_N(x) - 1| &\le \frac{|\rho_{N, W}(E + x/a_N) - \rho(E + x/a_N)| + |\rho(E + x/a_N) - \rho(E)|}{\rho(E_0)} \\
 &\le C \Bigl( \frac1N + \frac1{W^2} + \frac RN \Bigr) ,
\end{aligned}
\]
where we used \eqref{e:iface-dls} and the fact that $\rho$ is Lipschitz on $I$, and \eqref{e:iface-intensity} follows. Next, the change of variables $\lambda = E + r v$ gives
\[
 \frac{A_N(E, r)}{N} = \int \phi_{E, r}(\lambda) \rho_{N, W}(\lambda) \dd \lambda = \int_{-1}^1 \phi(v) \rho_{N, W}(E + r v) \dd v .
\]
For $r \le \bar r_N$ and $|v| \le 1$, the argument above shows that
\[
 |\rho_{N, W}(E + r v) - \rho(E)| \le C \bigl( N^{-1} + W^{-2} + \bar r_N \bigr) .
\]
Using $\int \phi = 1$ and $\rho(E) \ge \rho(E_0) > 0$, we obtain
\[
 \Bigl| \frac{A_N(E, r)}{N \rho(E)} - 1 \Bigr| \le \frac{1}{\rho(E_0)} \int_{-1}^1 \phi(v) \, \bigl| \rho_{N, W}(E + r v) - \rho(E) \bigr| \dd v \le C \bigl( N^{-1} + W^{-2} + \bar r_N \bigr) ,
\]
which proves \eqref{e:iface-window}.
\end{proof}

\section{The scalar Gaussian component}\label{s:iface-gaussian}

The matrix $H$ contains an independent Gaussian multiple of the identity, whose unfolded standard deviation is of order $W^{1/2}$. Translating it moves all unfolded eigenvalues by the same amount and leaves the eigenvectors unchanged. We use the resulting approximate translation invariance for stationarity in \zcref{s:process}, and also in \zcref{s:extract}.

\begin{lemma}\label{l:iface-gaussian}
We set
\begin{equation}\label{e:iface-scalar}
 \sigma_N^2 = \Bigl( \sum_{i = 1}^N J_{ii}^{-1} \Bigr)^{-1}, \qquad
 \gamma_N = \sigma_N^2 \sum_{i = 1}^N \frac{H_{ii}}{J_{ii}}, \qquad
 \widetilde H = H - \gamma_N \Id .
\end{equation}
\begin{enumerate}[label=(\alph*)]
\item The variable $\gamma_N$ is a real centered Gaussian of variance $\sigma_N^2$, it is independent of $\widetilde H$, and $\sigma_N^{-2} \le N (1 + 4W^2)^{1/2}$.
\item For every bounded measurable function $F$ on $N \times N$ Hermitian matrices, all $E \in (-2, 2)$ and all $b \in \R$,
\begin{equation}\label{e:iface-shift}
 \bigl| \E F(H + b a_N^{-1} \Id) - \E F(H) \bigr| \le \sqrt{2/\pi} \, \|F\|_\infty \frac{|b|}{a_N \sigma_N} .
\end{equation}
\item For every nonnegative measurable function $\Phi$ on $N \times N$ Hermitian matrices and all $b \in \R$ and $K > 0$, with $\Phi_b(H) = \Phi(H + b a_N^{-1} \Id)$,
\begin{equation}\label{e:iface-shift-truncated}
 \bigl| \E \Phi_b(H) - \E \Phi(H) \bigr| \le \sqrt{2/\pi} \, \frac{K |b|}{a_N \sigma_N} + \frac{\E \Phi(H)^2 + \E \Phi_b(H)^2}{K} .
\end{equation}
\end{enumerate}
If $N, W \to \infty$ with $N/W^2$ bounded below and $|E| \le E_0 < 2$, then $(a_N \sigma_N)^{-1} \le C W^{-1/2}$, where $C$ depends only on $E_0$ and on the lower bound for $N/W^2$.
\end{lemma}

\begin{proof}
The diagonal entries $H_{ii}$ are independent real centered Gaussians of variance $J_{ii}$, and they are independent of the off-diagonal entries. As a linear combination of them, $\gamma_N$ is a real centered Gaussian. By \eqref{e:iface-scalar}, we have
\[
 \Var(\gamma_N) = \sigma_N^4 \sum_{i = 1}^N \frac{J_{ii}}{J_{ii}^2} = \sigma_N^2, \qquad
 \E [\gamma_N H_{ii}] = \sigma_N^2 \frac{J_{ii}}{J_{ii}} = \sigma_N^2 .
\]
In particular, the diagonal entries $\widetilde H_{ii} = H_{ii} - \gamma_N$ satisfy
\[
 \E[\gamma_N \widetilde H_{ii}] = \E[\gamma_N H_{ii}] - \Var(\gamma_N) = 0, \qquad 1 \le i \le N ,
\]
and $\gamma_N$ is uncorrelated with the off-diagonal entries of $\widetilde H$, which are those of $H$. Since the real coordinates of $(\gamma_N, \widetilde H)$ are jointly Gaussian, $\gamma_N$ and $\widetilde H$ are independent. Further, the bound $J_{ii} \ge (1 + 4W^2)^{-1/2}$ of \zcref{l:iface-variance} implies that
\[
 \sigma_N^{-2} = \sum_{i = 1}^N J_{ii}^{-1} \le N (1 + 4W^2)^{1/2} .
\]
This proves part (a).

We now prove part (b). Set $\beta = b/a_N$, and for $\sigma > 0$ let $\mathsf n_\sigma$ denote the centered Gaussian density on $\R$ of variance $\sigma^2$. Writing $H + \beta \Id = \widetilde H + (\gamma_N + \beta) \Id$ and using the independence of $\gamma_N$ and $\widetilde H$ from part (a), we have
\[
\begin{aligned}
 \bigl| \E F(H + \beta \Id) - \E F(H) \bigr|
 &= \Bigl| \E \int_\R F(\widetilde H + y \Id) \bigl( \mathsf n_{\sigma_N}(y - \beta) - \mathsf n_{\sigma_N}(y) \bigr) \dd y \Bigr| \\
 &\le \|F\|_\infty \, |\beta| \, \|\mathsf n_{\sigma_N}'\|_{L^1} ,
\end{aligned}
\]
and part (b) follows from
\[
 \|\mathsf n_{\sigma_N}'\|_{L^1} = 2 \mathsf n_{\sigma_N}(0) = \sqrt{2/\pi} \, \sigma_N^{-1} .
\]

For part (c), let $F = \min(\Phi, K)$, so that $\|F\|_\infty \le K$ and $0 \le \Phi - F = (\Phi - K)_+ \le \Phi^2/K$. The same holds for $\Phi_b$ and $F_b(H) = F(H + b a_N^{-1} \Id) = \min(\Phi_b(H), K)$. Using part (b) for $F$ and these bounds, we obtain
\[
\begin{aligned}
 \bigl| \E \Phi_b(H) - \E \Phi(H) \bigr| &\le \bigl| \E F_b(H) - \E F(H) \bigr| + \E \bigl( \Phi_b(H) - K \bigr)_+ + \E \bigl( \Phi(H) - K \bigr)_+ \\
 &\le \sqrt{2/\pi} \, \frac{K |b|}{a_N \sigma_N} + \frac{\E \Phi(H)^2 + \E \Phi_b(H)^2}{K} ,
\end{aligned}
\]
which is \eqref{e:iface-shift-truncated}.

Finally, the bound on $\sigma_N^{-2}$ in part (a) implies that
\[
 (a_N \sigma_N)^{-2} \le \frac{(1 + 4W^2)^{1/2}}{N \rho(E)^2} \le \frac{C}{W} ,
\]
where we used $a_N = N \rho(E)$, $\rho(E) \ge \rho(E_0)$, and $N \ge c W^2$ in the last step.
\end{proof}

\section{The interface theorem}\label{s:iface-theorem}

We now state the interface theorem. Its four parts concern the source ratios $T_N^{(k)}$ of \eqref{e:intro-ratio}, their derivatives with respect to local sources at finitely many sites, the diagonal resolvent moments at all sites, and the one-point function. We begin with the local sources.

Throughout this section, $k \ge 1$ and $\eps > 0$ are fixed, $\mathbf u = (u_1, \dots, u_k) \in \R^k$ satisfies $\sum_j u_j = 0$, and $\mathbf b = (b_1, \dots, b_k) \in (0, \infty)^k$. Recall from \zcref{d:rep-sources} the source supermatrix $\Gamma = \Gamma(\mathbf u, \mathbf b) = \diag(\eps \Lambda_{\mathrm B} \mid \Gamma_{\mathrm F})$, with
\[
 \Gamma_{\mathrm F} = \diag \bigl( b_1 - \iu u_1, \dots, b_k - \iu u_k, -b_1 - \iu u_1, \dots, -b_k - \iu u_k \bigr) ,
\]
and $\eta_0 = a_N^{-1}$, where the $2k$ flavors are ordered as $k$ retarded flavors followed by $k$ advanced flavors. Then
\begin{equation}\label{e:iface-Z}
\begin{gathered}
 E + \iu \eta_0 \Gamma = \diag(Z_{\mathrm B} \mid Z_{\mathrm F}) , \\
 Z_{\mathrm B} = \diag \bigl( z^{\mathrm B}_+ \Id_k, z^{\mathrm B}_- \Id_k \bigr), \quad
 Z_{\mathrm F} = \diag \bigl( z^{\mathrm F}_{1, +}, \dots, z^{\mathrm F}_{k, +}, z^{\mathrm F}_{1, -}, \dots, z^{\mathrm F}_{k, -} \bigr) ,
\end{gathered}
\end{equation}
where $z^{\mathrm B}_\pm = E \pm \iu \eps/a_N$ and $z^{\mathrm F}_{j, \pm} = E + (u_j \pm \iu b_j)/a_N$. Let $e_1, \dots, e_N$ denote the standard basis of $\C^N$.

\begin{definition}\label{d:iface-local}
Let $m \ge 0$, let $1 \le i_1 < \dots < i_m \le N$ be distinct sites, and for $1 \le a \le m$ let $Y_a = \diag(Y_a^{\mathrm B} \mid Y_a^{\mathrm F})$ be an even supermatrix with complex $2k \times 2k$ blocks $Y_a^{\mathrm B}$ and $Y_a^{\mathrm F}$. We write $\mathbf Y = (Y_1, \dots, Y_m)$, and we define the \emph{local source function}
\begin{equation}\label{e:iface-local}
 T_N^{(k)}(\mathbf u, \mathbf b; \mathbf Y)
 = \E \frac{\det \bigl( \Id_N \otimes Z_{\mathrm F} - H \otimes \Id_{2k} + \sum_{a = 1}^m e_{i_a} e_{i_a}^* \otimes Y_a^{\mathrm F} \bigr)}
 {\det \bigl( \Id_N \otimes Z_{\mathrm B} - H \otimes \Id_{2k} + \sum_{a = 1}^m e_{i_a} e_{i_a}^* \otimes Y_a^{\mathrm B} \bigr)} .
\end{equation}
\end{definition}

In \eqref{e:iface-local}, the local source $Y_a$ is added to $E + \iu \eta_0 \Gamma$ at the site $i_a$. In the notation of \zcref{s:rep}, we have
\[
 T_N^{(k)}(\mathbf u, \mathbf b; \mathbf Y) = \E \Sdet \Bigl( \Id_N \otimes (E + \iu \eta_0 \Gamma) - H \otimes \Id + \sum_{a = 1}^m e_{i_a} e_{i_a}^* \otimes Y_a \Bigr)^{-1} ,
\]
and the right side is $T_N^{(k)}(\Gamma; \mathbf Y)$ in \zcref{l:rep-dictionary}. Since the eigenvalues $z^{\mathrm B}_\pm - \lambda_\alpha$ of $\Id_N \otimes Z_{\mathrm B} - H \otimes \Id_{2k}$ have modulus at least $\eps/a_N$, the denominator in \eqref{e:iface-local} is bounded away from zero, uniformly in $H$, when $\max_a \|Y_a^{\mathrm B}\| \le \eps/(2 a_N)$. The numerator is a polynomial in the entries of $H$. The local source function is therefore finite and holomorphic in $\mathbf Y$ near zero, and we may differentiate it under the expectation. Only its derivatives at $\mathbf Y = 0$ are used.

The determinants at $\mathbf Y = 0$ factor over the eigenvalues of $H$. Using
\[
 (\lambda - z^{\mathrm F}_{j, +})(\lambda - z^{\mathrm F}_{j, -}) = \frac{(x - u_j)^2 + b_j^2}{a_N^2}, \qquad (\lambda - z^{\mathrm B}_+)(\lambda - z^{\mathrm B}_-) = \frac{x^2 + \eps^2}{a_N^2}
\]
for $x = a_N (\lambda - E)$, we find $T_N^{(k)}(\mathbf u, \mathbf b; 0) = T_N^{(k)}(\mathbf u, \mathbf b)$. The derivatives at $\mathbf Y = 0$ are expectations of the product in \eqref{e:intro-ratio} times polynomials in the resolvent entries $G_{i_a i_b}(z)$ with $z \in \{z^{\mathrm B}_\pm, z^{\mathrm F}_{j, \pm}\}$. For instance, let $k = 1$, $\mathbf u = 0$, and $\mathbf b = \eps$, so that $Z_{\mathrm F} = Z_{\mathrm B}$. Since
\[
 \det(z - H + t e_i e_i^*) = \det(z - H) \bigl( 1 - t G_{ii}(z) \bigr) ,
\]
a fermionic source $Y^{\mathrm F} = \diag(t, 0)$ at the site $i$, with $Y^{\mathrm B} = 0$, gives the first identity in
\begin{equation}\label{e:iface-examples}
 -\partial_t T_N^{(1)}(0, \eps; Y) \big|_{t = 0} = \E G_{ii}(z^{\mathrm B}_+), \qquad
 \partial_t \partial_{t'} T_N^{(1)}(0, \eps; Y_1, Y_2) \big|_{t = t' = 0} = \E G_{ii}(z^{\mathrm B}_+) G_{jj}(z^{\mathrm B}_-) ,
\end{equation}
and the fermionic sources $Y_1^{\mathrm F} = \diag(t, 0)$ at the site $i$ and $Y_2^{\mathrm F} = \diag(0, t')$ at a site $j > i$, with $Y_1^{\mathrm B} = Y_2^{\mathrm B} = 0$, give the second.

The limits of these derivatives are described by the sigma model of \zcref{s:sigma}. Recall the generator $\mathsf G_{X, \Gamma} = X \mathsf C_k + \pi \Str(Q \Gamma)$ of \eqref{e:sigma-generator}, realized as in \zcref{p:sigma-regular}, and the partition function
\[
 \mathcal Z^{(k)}_{X, \eps}(\mathbf u, \mathbf b) = \mathcal B_k \bigl( e^{-s \mathsf G_{X, \Gamma}} 1, e^{-(1 - s) \mathsf G_{X, \Gamma}} 1 \bigr) = \mathcal B_k \bigl( 1, e^{-\mathsf G_{X, \Gamma}} 1 \bigr), \qquad 0 < s < 1 ,
\]
of \zcref{d:sigma-partition}, where $\Gamma = \Gamma(\mathbf u, \mathbf b)$; the second equality and the independence of $s$ are \zcref{p:sigma-regular}(d). In the sigma model, the local resolvent of the matrix at a site is replaced by the even supermatrix
\begin{equation}\label{e:iface-orbit-resolvent}
 \mathcal G(Q) = -\kappa_E \Id + \iu s_E Q, \qquad \kappa_E = E/2 .
\end{equation}
Its retarded and advanced diagonal entries at $Q = \Lambda$ are the limits $-\kappa_E \pm \iu s_E$ of $G_{ii}(E \pm \iu 0)$ for the semicircle law. Recall from \zcref{s:rep-heuristics} that the points of the balanced component of the saddle manifold are the supermatrices $S = \kappa_E - \iu s_E Q$, where $Q$ is the field on $\mathcal M_k$, and that $(E - S)^{-1} = \kappa_E - \iu s_E Q = -\mathcal G(Q)$ at these points, by \eqref{e:rep-saddle-inverse}. For an even supermatrix $Y$ as in \zcref{d:iface-local}, we define the \emph{orbit multiplier} $\mathfrak j_Y(Q) = \Sdet(\Id - \mathcal G(Q) Y)^{-1}$, as a formal power series in the entries of $Y$. By \eqref{e:rep-insertion}, a local source $Y$ multiplies the onsite weight by $\Sdet(\Id + (E - S)^{-1} Y)^{-1}$, and we have $\Sdet(\Id + (E - S)^{-1} Y)^{-1} = \mathfrak j_Y(Q)$ at the point $S = \kappa_E - \iu s_E Q$. For a multi-index $\alpha$ in the entries of $Y$, we let
\begin{equation}\label{e:iface-multiplier}
 \mathfrak j^{(\alpha)}(Q) = \partial_Y^\alpha \Sdet \bigl( \Id - \mathcal G(Q) Y \bigr)^{-1} \big|_{Y = 0}
\end{equation}
denote its Taylor coefficients. Each $\mathfrak j^{(\alpha)}$ is a polynomial in the entries of $Q$, hence a multiplier of finite degree on the weighted spaces $L^2_p$ of \zcref{s:sigma-weighted}, by \zcref{l:sigma-multipliers}.

\begin{theorem}\label{t:interface}
There exist energies $0 < E_* < E_{\mathrm{out}} \le 1/2$ such that the following holds for all $k \ge 1$ and $\eps > 0$. In parts (a) and (b), $N, W \to \infty$ with $|E| \le E_{\mathrm{out}}$ and $X_N(E) \to X \in (0, \infty)$, where the energy $E$ may depend on $N$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Source limit.} There exists $r_{k, \eps} > 0$ such that
\begin{equation}\label{e:iface-source-limit}
 T_N^{(k)}(\mathbf u, \mathbf b) \to \mathcal Z^{(k)}_{X, \eps}(\mathbf u, \mathbf b)
\end{equation}
uniformly on compact subsets of the set of real $(\mathbf u, \mathbf b)$ with $\sum_j u_j = 0$ and $\|\mathbf u\| + \|\mathbf b - \eps \1\| < r_{k, \eps}$.
\item \emph{Local jets.} Let $m \ge 1$ and $\delta \in (0, 1/2)$, let $1 \le i_1 < \dots < i_m \le N$ be sites with $\delta \le i_a/N \le 1 - \delta$ and $i_a/N \to x_a$ for all $a$, and let $\alpha = (\alpha_1, \dots, \alpha_m)$, where $\alpha_a$ is a multi-index in the entries of $Y_a$. Then, uniformly on compact subsets of the set in part (a),
\begin{equation}\label{e:iface-jets}
 \partial_{\mathbf Y}^\alpha T_N^{(k)}(\mathbf u, \mathbf b; \mathbf Y) \big|_{\mathbf Y = 0}
 \to \mathcal B_k \bigl( 1, \, e^{-x_1 \mathsf G_{X, \Gamma}} \mathfrak j^{(\alpha_1)} e^{-(x_2 - x_1) \mathsf G_{X, \Gamma}} \mathfrak j^{(\alpha_2)} \cdots \mathfrak j^{(\alpha_m)} e^{-(1 - x_m) \mathsf G_{X, \Gamma}} 1 \bigr) ,
\end{equation}
where $\Gamma = \Gamma(\mathbf u, \mathbf b)$ and $\mathfrak j^{(\alpha_a)}$ acts by multiplication. No lower bound on $i_{a + 1} - i_a$ is required. In particular, distinct sites whose scaled positions have the same limit $x_a = x_{a + 1}$ give two separate multipliers, with the factor $e^{-0 \cdot \mathsf G_{X, \Gamma}} = \Id$ between them, while all derivatives at one site enter through the single multiplier $\mathfrak j^{(\alpha_a)}$.
\item \emph{All-site moments.} For all integers $p \ge 1$, all $u_0 > 0$, and all $0 < X_- \le X_+ < \infty$, there exist $C$ and $N_0$ such that
\begin{equation}\label{e:iface-allsite}
 \sup_{1 \le i \le N} \, \sup_{|u| \le u_0} \E \bigl| G_{ii} \bigl( E + (u + \iu \eps)/a_N \bigr) \bigr|^{2p} \le C
\end{equation}
for all $N \ge N_0$ and all $(W, E)$ with $|E| \le E_*$ and $X_- \le X_N(E) \le X_+$. For $u = 0$, the same holds with $E_{\mathrm{out}}$ in place of $E_*$.
\item \emph{One-point normalization.} For all $\delta \in (0, 1/2)$ and $u_0 > 0$,
\begin{equation}\label{e:iface-onepoint}
 \E G_{ii} \bigl( E + (u + \iu \eps)/a_N \bigr) - \bigl( -\kappa_E + \iu s_E \bigr) \to 0, \qquad
 \E \ell^\eps_{i, N}(u) \to 1 ,
\end{equation}
uniformly in the critical regime of \zcref{d:intro-critical}, and uniformly for $\delta \le i/N \le 1 - \delta$ and $|u| \le u_0$.
\end{enumerate}
The energies $E_*$ and $E_{\mathrm{out}}$ do not depend on $k$, on the number $m$ of sites, or on the orders of the derivatives in part (b). These affect only the constants, the radius $r_{k, \eps}$, and the rate of convergence.
\end{theorem}

The proof of \zcref{t:interface} occupies Part~IV and is completed in \zcref{s:assembly}; its strategy is described in \zcref{s:overview}.

\begin{remark}\label{r:iface-energies}
We call $E_{\mathrm{out}}$ the \emph{outer energy bound} and $E_*$ the \emph{inner energy bound}. The outer bound is the minimum of $1/2$ and two energy thresholds up to which the estimates of Part~IV on the chain hold, and it is fixed in \eqref{e:asm-Eout}. Parts (a) and (b) hold for $|E| \le E_{\mathrm{out}}$, and so does part (c) at $u = 0$. In parts (c) and (d), the resolvent is evaluated at
\[
 E + \frac{u + \iu \eps}{a_N(E)} = E' + \frac{\iu \eps'}{a_N(E')}, \qquad E' = E + \frac{u}{a_N(E)}, \quad \eps' = \eps \, \frac{\rho(E')}{\rho(E)} ,
\]
and Part~IV deduces these parts from their case $u = 0$ at the energy $E'$, using \zcref{l:asm-recenter}. For $|E| \le E_*$ and $|u| \le u_0$, we have $|E'| \le E_{\mathrm{out}}$ for all sufficiently large $N$, and the margin $E_{\mathrm{out}} - E_*$ absorbs this change of energy. The inner bound is fixed in \zcref{s:asm-choices}, subject only to $0 < E_* < E_{\mathrm{out}}$. Their values are not explicit, since the thresholds of Part~IV depend on constants that are not computed.

Throughout Part~III, we use the inputs of \zcref{t:interface} for $|E| \le E_{\mathrm{out}}$, and we state conclusions for $|E| \le E_*$, as in \zcref{s:intro-results}. We also set $E_{\mathrm{mid}} = (E_* + E_{\mathrm{out}})/2$, so that
\begin{equation}\label{e:iface-energies}
 0 < E_* < E_{\mathrm{mid}} < E_{\mathrm{out}} \le \frac12 .
\end{equation}
Intermediate statements hold for $|E| \le E_{\mathrm{mid}}$, and the margin $E_{\mathrm{out}} - E_{\mathrm{mid}}$ is used to control the eigenvalues far from $E$.
\end{remark}

\begin{remark}\label{r:iface-uses}
Parts (a) and (b) are statements along sequences with $X_N(E) \to X$, while parts (c) and (d) are uniform over $|E| \le E_*$ (in (c) with $u = 0$, over $|E| \le E_{\mathrm{out}}$) and over $X_N(E)$ in compact subsets of $(0, \infty)$. Every sequence with $|E| \le E_{\mathrm{out}}$ and $N/W^2$ in a compact subset of $(0, \infty)$ has a subsequence along which $X_N(E)$ converges. By the argument of \zcref{r:extract-uniform}, the uniform form of (c) and (d) is therefore equivalent to the same statements along all such sequences, and Part~III uses them in either form, for instance in \zcref{l:extract-moments}.

Note that part~(a) identifies $T_N^{(k)}$ only near the base point $(\mathbf u, \mathbf b) = (0, \eps \1)$, at which both sides equal one. We extend the convergence to all real and complex fermionic source parameters, together with all derivatives, in \zcref{c:proc-complex-source}, using only part (a), \zcref{l:iface-counts}, and the analyticity of the partition function in \zcref{l:proc-entire}. Parts~(b)--(d) are used in \zcref{s:extract,s:intensity,s:coarse}. The first limit in \eqref{e:iface-onepoint} at $u = 0$ is a consequence of part (b) with $m = 1$, the first identity in \eqref{e:iface-examples}, and the localization \zcref{l:sigma-localization}; we list it separately because it is used in this form. The second limit in \eqref{e:iface-onepoint} follows from the first, since
\[
 \ell^\eps_{i, N}(u) = s_E^{-1} \Im G_{ii} \bigl( E + (u + \iu \eps)/a_N \bigr)
\]
by \zcref{s:intro-notation}.
\end{remark}

\begin{remark}\label{r:iface-onsite}
The derivatives of the local source function at one site are polynomials in the resolvent entries at that site, and the multiplier $\mathfrak j^{(\alpha)}$ is a Taylor coefficient of the complete local factor $\Sdet(\Id - \mathcal G(Q) Y)^{-1}$, including the off-diagonal entries of $\mathcal G(Q)$. For this reason, one site and two adjacent sites give different limits. For instance, let $k = 1$, $\mathbf u = 0$, and $\mathbf b = \eps$, and let $Y^{\mathrm B} = \diag(t, t')$ and $Y^{\mathrm F} = 0$ at the site $i$. Then
\[
\begin{gathered}
 \partial_t \partial_{t'} T_N^{(1)}(0, \eps; Y) \big|_{t = t' = 0} = \E G_{ii}(z^{\mathrm B}_+) G_{ii}(z^{\mathrm B}_-) , \\
 \partial_t \partial_{t'} \det \bigl( \Id - \mathcal G^{\mathrm{BB}} Y^{\mathrm B} \bigr)^{-1} \big|_{t = t' = 0} = \mathcal G^{\mathrm{BB}}_{\mathrm{RR}} \mathcal G^{\mathrm{BB}}_{\mathrm{AA}} + \mathcal G^{\mathrm{BB}}_{\mathrm{RA}} \mathcal G^{\mathrm{BB}}_{\mathrm{AR}} ,
\end{gathered}
\]
where $\mathcal G^{\mathrm{BB}}_{\mathrm{RR}}, \mathcal G^{\mathrm{BB}}_{\mathrm{RA}}, \mathcal G^{\mathrm{BB}}_{\mathrm{AR}}, \mathcal G^{\mathrm{BB}}_{\mathrm{AA}}$ are the entries of the boson-boson block $\mathcal G^{\mathrm{BB}}$ of $\mathcal G(Q)$, in the notation of \zcref{s:sigma-supermatrices}. When the two sources sit at two distinct sites instead, the limit contains the product $\mathcal G^{\mathrm{BB}}_{\mathrm{RR}} \mathcal G^{\mathrm{BB}}_{\mathrm{AA}}$ of two separate multipliers, with no term $\mathcal G^{\mathrm{BB}}_{\mathrm{RA}} \mathcal G^{\mathrm{BB}}_{\mathrm{AR}}$.
\end{remark}

\paragraph{The energies of Part III.} Recall the energies of \eqref{e:iface-energies} and their roles (\zcref{r:iface-energies}).

\chapter{The limiting point process}\label{s:process}

In this section, we prove \zcref{t:process}. Parts (a) and (b) concern the unfolded spectral process $\Xi_N$: its convergence in law to a unique point process $\Xi_X$, the source law \eqref{e:intro-source-law}, and the stationarity, reflection invariance, simplicity, and unit intensity of $\Xi_X$. In part (c), we compute the first two derivatives of the rank-one source. The inputs are the matrix bounds of \zcref{s:interface}, part (a) of \zcref{t:interface}, and the partition function of \zcref{s:sigma}, with its derivatives at rank one from \zcref{l:sigma-jets}.

The proof has three steps. First, the factorial moment bound of \zcref{l:iface-counts} implies tightness and shows that every subsequential limit is simple and of unit intensity. The scalar Gaussian component of $H$ in \zcref{l:iface-gaussian} shows that every subsequential limit is stationary. Second, we show that the expectations of the products $\prod_{x \in \Xi} R(x)$ over the rational functions $R$ of \eqref{e:intro-source-law}, which all have the denominator $(x^2 + \eps^2)^k$ for one fixed $\eps$, determine the law of a point process. After the Cayley map $x = \eps \tan(\vartheta/2)$, the differences $R - 1$ become trigonometric polynomials, and we obtain the required approximation of Laplace functionals from Fej\'er's theorem. This is the main step specific to our setting. Third, \zcref{t:interface}(a) identifies $T_N^{(k)}$ only near the base point of the source parameters. Since $T_N^{(k)}$ is entire in the fermionic source parameters, with bounds uniform in $N$, a normal-families argument extends the convergence to all parameters.

In \zcref{s:proc-jets}, we identify the first rank-one derivative with the unit intensity of $\Xi_X$, and we take the second from \zcref{l:sigma-jets}, which computes it in the sigma model by a Dyson expansion and supersymmetric localization. The function $I_X$ comes from the two pairings in this expansion with one retarded and one advanced insertion, to which localization does not apply; the radial integration formula of \zcref{l:sigma-radial-integral} writes each of them as its corner term $-1$ minus the kernel $K_X(x, y; 2 \pi \eps)$, and integrating this kernel over the positions $0 < x < y < 1$ of the two insertions gives $I_X(2 \pi \eps)$. Besides this lemma, only the analyticity of the partition function, which \zcref{l:proc-entire} takes from \zcref{l:sigma-entire}, uses the structure of the sigma model.

Throughout this section, $(N, W, E)$ tends to the critical limit at a fixed $X \in (0, \infty)$, in the sense of \zcref{d:intro-critical}, and $\eps > 0$ is fixed. We let $\mathcal N(\R)$ denote the space of locally finite counting measures on $\R$ with the vague topology of \zcref{s:intro-results}, which is a Polish space \cite[Chapter~9]{daley2008introduction}. A random point measure is a random element of $\mathcal N(\R)$; multiple points are allowed. For $\zeta \in \mathcal N(\R)$ and a function $f$, we write $\zeta(f) = \int f \dd \zeta$. For a function $R \colon \R \to \C$ with $\sum_{x \in \zeta} |R(x) - 1| < \infty$, we let $\prod_{x \in \zeta} R(x)$ denote the absolutely convergent product over the points of $\zeta$, counted with multiplicity. When $R > 0$, this product equals $\exp \zeta(\log R)$. Recall that $P_\eps(x) = \eps/(\pi (x^2 + \eps^2))$ denotes the Poisson kernel.

\section{Ratios with poles at \texorpdfstring{$\pm \iu \eps$}{+-i epsilon}}\label{s:proc-ratios}

For $k \ge 1$, $\mathbf u \in \R^k$ with $\sum_j u_j = 0$ and $\mathbf b \in (0, \infty)^k$, we define
\begin{equation}\label{e:proc-ratio}
 R_{k, \mathbf u, \mathbf b}(x) = \frac{\prod_{j = 1}^k \bigl( (x - u_j)^2 + b_j^2 \bigr)}{(x^2 + \eps^2)^k}, \qquad x \in \R .
\end{equation}
By \eqref{e:intro-ratio}, we have
\[
 T_N^{(k)}(\mathbf u, \mathbf b) = \E \prod_{x \in \Xi_N} R_{k, \mathbf u, \mathbf b}(x) .
\]
The centers $u_j$ and the heights $b_j$ of the numerator vary independently, subject to $\sum_j u_j = 0$. The denominator $(x^2 + \eps^2)^k$ depends on $k$, but it involves the one damping $\eps$ for all $k$, so that every ratio $R_{k, \mathbf u, \mathbf b}$ has its poles at $\pm \iu \eps$. We also define $\mathcal V$ to be the set of functions
\begin{equation}\label{e:proc-algebra}
 x \mapsto a(x) P_\eps(x)^k, \qquad k \ge 1, \quad a \in \R[x], \quad \deg a \le 2k - 2 .
\end{equation}

\begin{lemma}\label{l:proc-algebra}
The following statements hold.
\begin{enumerate}[label=(\alph*)]
\item The set $\mathcal V$ is a real algebra of functions, and it is spanned by the functions $P_\eps^j$ with $j \ge 1$ and $x P_\eps^j$ with $j \ge 2$.
\item Under the Cayley map $x = \eps \tan(\vartheta/2)$, $\vartheta \in (-\pi, \pi)$, which is the stereographic parametrization of $\R \cup \{\infty\}$ by the circle, we have
\begin{equation}\label{e:proc-cayley}
 P_\eps(x) = \frac{1 + \cos \vartheta}{2 \pi \eps}, \qquad x P_\eps(x) = \frac{\sin \vartheta}{2 \pi} ,
\end{equation}
and the set $P_\eps^{-1} \mathcal V = \{ f/P_\eps : f \in \mathcal V \}$ is the algebra of real trigonometric polynomials in $\vartheta$.
\item For all $k$, $\mathbf u$, and $\mathbf b$ as in \eqref{e:proc-ratio}, we have $R_{k, \mathbf u, \mathbf b} - 1 \in \mathcal V$. Moreover, $R_{k, \mathbf u, \mathbf b}$ is bounded below by a positive constant, and there exists $C_R > 0$ such that $|\log R_{k, \mathbf u, \mathbf b}(x)| \le C_R P_\eps(x)$ for all $x \in \R$.
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with part (a). Since $(x^2 + \eps^2)^{-1} = (\pi/\eps) P_\eps(x)$, we have, for $j \ge k$,
\[
 a P_\eps^k = \Bigl( \frac \pi \eps \Bigr)^{j - k} a \, (x^2 + \eps^2)^{j - k} P_\eps^j ,
\]
and the polynomial $a (x^2 + \eps^2)^{j - k}$ has degree at most $2j - 2$ if $\deg a \le 2k - 2$. We may thus write two elements of $\mathcal V$ with the same power of $P_\eps$, and $\mathcal V$ is closed under sums. The product of $a_1 P_\eps^{k_1}$ and $a_2 P_\eps^{k_2}$ has a numerator of degree at most $2(k_1 + k_2) - 4$, and $\mathcal V$ is closed under products.

For the spanning set, let $c \in \{0, 1\}$ and $2i + c \le 2k - 2$. Expanding $x^{2i} = (x^2 + \eps^2 - \eps^2)^i$ and using $(x^2 + \eps^2) P_\eps = \eps/\pi$, we find
\[
 x^{2i + c} P_\eps^k = x^c \sum_{i' = 0}^{i} \binom{i}{i'} (-\eps^2)^{i - i'} \Bigl( \frac \eps \pi \Bigr)^{i'} P_\eps^{k - i'} .
\]
The condition $2i + c \le 2k - 2$ implies that $k - i' \ge k - i \ge 1$ for $c = 0$ and $k - i' \ge 2$ for $c = 1$. Conversely, the functions $P_\eps^j$ with $j \ge 1$ and $x P_\eps^j$ with $j \ge 2$ belong to $\mathcal V$.

For part (b), the identity $1 + \tan^2(\vartheta/2) = \cos^{-2}(\vartheta/2)$ gives
\[
 P_\eps(x) = \frac{\cos^2(\vartheta/2)}{\pi \eps} = \frac{1 + \cos \vartheta}{2 \pi \eps}, \qquad
 x P_\eps(x) = \frac{\sin(\vartheta/2) \cos(\vartheta/2)}{\pi} = \frac{\sin \vartheta}{2 \pi} .
\]
By part (a), $P_\eps^{-1} \mathcal V$ is spanned by the functions $P_\eps^j$ with $j \ge 0$ and $x P_\eps^j$ with $j \ge 1$. Using $x P_\eps^j = (x P_\eps) P_\eps^{j - 1}$ and
\[
 (x P_\eps)^2 = \frac{\eps}{\pi} P_\eps - \eps^2 P_\eps^2 ,
\]
we see that this span is the unital algebra generated by $P_\eps$ and $x P_\eps$. By \eqref{e:proc-cayley}, it is the unital algebra generated by $\cos \vartheta$ and $\sin \vartheta$, which is the algebra of real trigonometric polynomials.

We now prove part (c). The numerator of \eqref{e:proc-ratio} satisfies
\[
 \prod_{j = 1}^k \bigl( (x - u_j)^2 + b_j^2 \bigr) = x^{2k} - 2 \Bigl( \sum_{j = 1}^k u_j \Bigr) x^{2k - 1} + O(x^{2k - 2}) = x^{2k} + O(x^{2k - 2}) ,
\]
where $O(x^{2k - 2})$ denotes a polynomial of degree at most $2k - 2$, and the even polynomial $(x^2 + \eps^2)^k$ is also monic of degree $2k$. Their difference has degree at most $2k - 2$, and
\[
 R_{k, \mathbf u, \mathbf b} - 1 = \Bigl( \frac \pi \eps \Bigr)^k \Bigl( \prod_{j = 1}^k \bigl( (x - u_j)^2 + b_j^2 \bigr) - (x^2 + \eps^2)^k \Bigr) P_\eps^k \in \mathcal V .
\]
(The balance condition $\sum_j u_j = 0$ is exactly what is needed here.)

Next, the function $R_{k, \mathbf u, \mathbf b}$ is continuous, positive since $b_j > 0$, and tends to one at $\pm \infty$. It is bounded below by some $c_R > 0$. Every element $a P_\eps^k$ of $\mathcal V$ satisfies $|a P_\eps^k| \le C P_\eps$, since $|a| P_\eps^{k - 1}$ is bounded when $\deg a \le 2k - 2$. Using $|\log y| \le |y - 1|/\min(y, 1)$ for $y > 0$, we conclude that
\[
 |\log R_{k, \mathbf u, \mathbf b}| \le c_R^{-1} |R_{k, \mathbf u, \mathbf b} - 1| \le C_R P_\eps . \qedhere
\]
\end{proof}

\section{Tightness and subsequential limits}\label{s:proc-tight}

We now restate the matrix inputs in the unfolded variables. By \eqref{e:iface-counts-unfolded}, there exists $C_{\exp} > 0$, depending only on $E_*$, such that for all sufficiently large $N$, all bounded intervals $I \subset \R$, and all $m \ge 1$,
\begin{equation}\label{e:proc-counts}
 \E \bigl( \Xi_N(I) \bigr)_m \le (C_{\exp} |I|)^m .
\end{equation}
By \eqref{e:iface-intensity}, the measures $\E \Xi_N$ converge vaguely to the Lebesgue measure. We say that a random point measure $\Xi$ satisfies the \emph{exponential bound with constant $C_{\exp}$} if
\begin{equation}\label{e:proc-exp}
 \E e^{t \Xi(I)} \le \exp \bigl\{ C_{\exp} |I| (e^t - 1) \bigr\} \qquad \text{for all } t \ge 0 \text{ and all bounded intervals } I \subset \R .
\end{equation}

\begin{proposition}\label{p:proc-subsequences}
The laws of the processes $\Xi_N$ are tight in $\mathcal N(\R)$, and $\Xi_N$ satisfies \eqref{e:proc-exp} for all sufficiently large $N$. Let $\Xi$ be the limit in law of $\Xi_N$ along a subsequence. Then $\Xi$ satisfies \eqref{e:proc-exp}, it is stationary and simple, and $\E \Xi(I) = |I|$ for all bounded intervals $I$. Moreover, $\Xi_N(I) \to \Xi(I)$ in law along the subsequence for all bounded intervals $I$.
\end{proposition}

\begin{proof}
We begin with the exponential bound for $\Xi_N$. For an integer $n \ge 0$ and $t \ge 0$, the binomial theorem gives
\[
 e^{t n} = \bigl( 1 + (e^t - 1) \bigr)^n = \sum_{m = 0}^n \frac{(n)_m}{m!} (e^t - 1)^m .
\]
Applying this with $n = \Xi_N(I)$ and using \eqref{e:proc-counts}, we find
\[
 \E e^{t \Xi_N(I)} = \sum_{m \ge 0} \frac{(e^t - 1)^m}{m!} \E \bigl( \Xi_N(I) \bigr)_m \le \sum_{m \ge 0} \frac{(C_{\exp} |I| (e^t - 1))^m}{m!} = \exp \bigl\{ C_{\exp} |I| (e^t - 1) \bigr\} .
\]
In particular,
\[
 \sup_N \E \Xi_N(I) \le C_{\exp} |I| \qquad \text{for all bounded intervals } I ,
\]
where the supremum is over all sufficiently large $N$. Markov's inequality then implies that the counts $\Xi_N(I)$ are tight, and a family of random point measures whose counts of bounded intervals are tight is tight in $\mathcal N(\R)$ \cite[Chapter~11]{daley2008introduction}.

Now let $\Xi$ be a subsequential limit. Recall that for a bounded open interval $I$, the map $\zeta \mapsto \zeta(I)$ is lower semicontinuous on $\mathcal N(\R)$. Since it takes integer values, the map $\zeta \mapsto F(\zeta(I))$ is lower semicontinuous for every nondecreasing $F \colon \{0, 1, 2, \dots\} \to [0, \infty)$. By the portmanteau theorem for nonnegative lower semicontinuous functions, we have
\begin{equation}\label{e:proc-fatou}
 \E F \bigl( \Xi(I) \bigr) \le \liminf_{N} \E F \bigl( \Xi_N(I) \bigr) ,
\end{equation}
where the limit is taken along the subsequence. With $F(n) = e^{t n}$, we obtain \eqref{e:proc-exp} for $\Xi$ and open intervals. Approximating a bounded interval from outside by open intervals, we extend this bound to all bounded intervals. With $F(n) = (n)_2$, which is nondecreasing on the nonnegative integers, we find
\begin{equation}\label{e:proc-pairs}
 \E \bigl( \Xi(I) \bigr)_2 \le (C_{\exp} |I|)^2 \qquad \text{for all bounded open intervals } I .
\end{equation}

Next, the case $F(n) = n$ of \eqref{e:proc-fatou} implies that, for all $a \in \R$ and $\eta > 0$,
\[
 \E \Xi(\{a\}) \le \E \Xi \bigl( (a - \eta, a + \eta) \bigr) \le 2 C_{\exp} \eta .
\]
Letting $\eta \downarrow 0$, we see that $\Xi(\{a\}) = 0$ almost surely for every deterministic $a$. The boundary of a bounded interval $I$ is thus almost surely not charged by $\Xi$, the map $\zeta \mapsto \zeta(I)$ is almost surely continuous at $\Xi$, and $\Xi_N(I) \to \Xi(I)$ in law along the subsequence. By \eqref{e:proc-counts} with $m = 2$, the variables $\Xi_N(I)$ are bounded in $L^2$, hence uniformly integrable, and \eqref{e:iface-intensity} implies that $\E \Xi_N(I) \to |I|$. We conclude that $\E \Xi(I) = |I|$.

We now prove stationarity. For $\zeta \in \mathcal N(\R)$ and $s \in \R$, we let $\zeta + s$ denote the image of $\zeta$ under the translation $x \mapsto x + s$, so that
\[
 (\zeta + s)(A) = \zeta(A - s)
\]
for Borel sets $A$. The map $\zeta \mapsto \zeta + s$ is continuous on $\mathcal N(\R)$. Adding $s a_N^{-1} \Id$ to $H$ shifts every eigenvalue by $s/a_N$, and every unfolded eigenvalue by $s$.

Let $\Phi$ be a bounded continuous function on $\mathcal N(\R)$. For a Hermitian matrix $M$ with eigenvalues $\lambda_\alpha(M)$, we set
\[
 F(M) = \Phi \Bigl( \sum_\alpha \delta_{a_N (\lambda_\alpha(M) - E)} \Bigr) .
\]
Then $F(H) = \Phi(\Xi_N)$ and $F(H + s a_N^{-1} \Id) = \Phi(\Xi_N + s)$. Applying \eqref{e:iface-shift} with this $F$ and with $b = s$, and using the last assertion of \zcref{l:iface-gaussian}, we find
\[
 \bigl| \E \Phi(\Xi_N + s) - \E \Phi(\Xi_N) \bigr| \le \sqrt{2/\pi} \, \|\Phi\|_\infty \frac{|s|}{a_N \sigma_N} \le C \|\Phi\|_\infty |s| W^{-1/2} .
\]
The function $\zeta \mapsto \Phi(\zeta + s)$ is bounded and continuous. Letting $N \to \infty$ along the subsequence, we find
\[
 \E \Phi(\Xi + s) = \E \Phi(\Xi) .
\]
The function $\Phi$ is arbitrary, and $\Xi + s$ and $\Xi$ have the same law for every $s \in \R$.

Finally, we prove that $\Xi$ is simple. Fix $A > 0$ and $\delta \in (0, 1)$, and for $l \in \Z$ let
\[
 I_l = \bigl( (l - 1) \delta, (l + 2) \delta \bigr) .
\]
Let $x \le y$ be points of $[-A, A]$ with $y - x \le \delta$, and let $l = \lfloor x/\delta \rfloor$. Then
\begin{equation}\label{e:proc-cover}
 (l - 1) \delta < l \delta \le x \le y \le x + \delta < (l + 2) \delta ,
\end{equation}
so that $x$ and $y$ both lie in $I_l$. Consequently, if $\Xi$ has a multiple point in $[-A, A]$, then $\Xi(I_l) \ge 2$ for some $l$ with $|l| \le A/\delta + 1$. Using $\1\{n \ge 2\} \le (n)_2/2$ for integers $n \ge 0$ and \eqref{e:proc-pairs} for the intervals $I_l$, of length $3 \delta$, we obtain
\[
 \Prob \bigl( \Xi \text{ has a multiple point in } [-A, A] \bigr) \le \sum_{|l| \le A/\delta + 1} \frac{\E (\Xi(I_l))_2}{2} \le \Bigl( \frac{2A}{\delta} + 3 \Bigr) \frac{(3 C_{\exp} \delta)^2}{2} ,
\]
which tends to zero as $\delta \downarrow 0$. The number $A$ is arbitrary, and $\Xi$ is simple.
\end{proof}

We will also use the following consequences of \eqref{e:proc-exp}.

\begin{lemma}\label{l:proc-moments}
Let $\Xi$ be a random point measure that satisfies \eqref{e:proc-exp} with constant $C_{\exp}$.
\begin{enumerate}[label=(\alph*)]
\item For every measurable $g \ge 0$ on $\R$ such that $A_g = \sum_{j \in \Z} \sup_{[j, j + 1)} g < \infty$,
\begin{equation}\label{e:proc-jensen}
 \E e^{\Xi(g)} \le \exp \bigl\{ C_{\exp} (e^{A_g} - 1) \bigr\} .
\end{equation}
\item Let $(\Xi^{(n)})_{n \ge 1}$ be random point measures that satisfy \eqref{e:proc-exp} with the constant $C_{\exp}$ and converge in law to $\Xi$. Let $g_1, \dots, g_l$ be continuous functions on $\R$ such that $|g_i| \le c P_\eps$ for some $c > 0$, and write $\Xi(\mathbf g) = (\Xi(g_1), \dots, \Xi(g_l))$. Then $\Xi^{(n)}(\mathbf g) \to \Xi(\mathbf g)$ in law. Moreover, $\E F(\Xi^{(n)}(\mathbf g)) \to \E F(\Xi(\mathbf g))$ for every continuous $F \colon \R^l \to \C$ such that $|F(y)| \le C_F e^{C_F |y|}$ for some $C_F > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For part (a), let $I_j = [j, j + 1)$ and $w_j = \sup_{I_j} g$. The weights $w_j/A_g$ sum to one, and
\[
 \Xi(g) \le \sum_{j \in \Z} \frac{w_j}{A_g} \, A_g \Xi(I_j) .
\]
By the convexity of the exponential and \eqref{e:proc-exp} with $t = A_g$, we have
\[
 \E e^{\Xi(g)} \le \sum_{j \in \Z} \frac{w_j}{A_g} \E e^{A_g \Xi(I_j)} \le \exp \bigl\{ C_{\exp} (e^{A_g} - 1) \bigr\} .
\]

For part (b), we first note that Jensen's inequality and \eqref{e:proc-exp} imply that
\[
 e^{t \E \Xi(I)} \le \E e^{t \Xi(I)} \le \exp \bigl\{ C_{\exp} |I| (e^t - 1) \bigr\}, \qquad \text{so that} \qquad \E \Xi(I) \le C_{\exp} |I| \, \frac{e^t - 1}{t} \to C_{\exp} |I|
\]
as $t \downarrow 0$. For $A \ge 3$, let $\chi_A \in C_c(\R)$ satisfy $0 \le \chi_A \le 1$ and $\chi_A = 1$ on $[-A, A]$. Then
\begin{equation}\label{e:proc-tail}
 \E \bigl| \Xi^{(n)} \bigl( (1 - \chi_A) g_i \bigr) \bigr| \le c \sum_{|j| \ge A - 1} \E \Xi^{(n)}(I_j) \sup_{I_j} P_\eps \le \frac{C}{A}
\end{equation}
uniformly in $n$, where we used the previous bound for the intervals $I_j$, of length one. The same bound holds for $\Xi$.

Now let $F$ be bounded and Lipschitz. The map $\zeta \mapsto \zeta(\chi_A \mathbf g)$ is continuous on $\mathcal N(\R)$, since $\chi_A g_i \in C_c(\R)$. Using this continuity and \eqref{e:proc-tail}, we obtain
\[
\begin{aligned}
&\limsup_{n \to \infty} \bigl| \E F(\Xi^{(n)}(\mathbf g)) - \E F(\Xi(\mathbf g)) \bigr| \\
 &\qquad \le \limsup_{n \to \infty} \bigl| \E F(\Xi^{(n)}(\chi_A \mathbf g)) - \E F(\Xi(\chi_A \mathbf g)) \bigr| + \frac{2 C l \operatorname{Lip}(F)}{A}
 = \frac{2 C l \operatorname{Lip}(F)}{A} ,
\end{aligned}
\]
and letting $A \to \infty$ proves the convergence in law.

For the second assertion, part (a) with $g = t c l P_\eps$ yields, for all $t \ge 0$,
\[
 \sup_n \E e^{t |\Xi^{(n)}(\mathbf g)|} \le \sup_n \E e^{t c l \, \Xi^{(n)}(P_\eps)} \le \exp \bigl\{ C_{\exp} \bigl( e^{t c l A_{P_\eps}} - 1 \bigr) \bigr\} < \infty ,
\]
where $|y|$ denotes the $\ell^1$ norm of $y \in \R^l$ and $A_{P_\eps} = \sum_j \sup_{I_j} P_\eps$. Taking $t = 2 C_F$, we obtain
\[
 \sup_n \E \bigl| F(\Xi^{(n)}(\mathbf g)) \bigr|^2 \le C_F^2 \sup_n \E e^{2 C_F |\Xi^{(n)}(\mathbf g)|} < \infty .
\]
The variables $F(\Xi^{(n)}(\mathbf g))$ are therefore uniformly integrable, and their expectations converge, by the convergence in law.
\end{proof}

\section{A determining class}\label{s:proc-determination}

We now show that the products over the ratios \eqref{e:proc-ratio} determine the law of a point process. The main step is the following approximation lemma, in which the rank $k$ depends on $f$ and $\eta$.

\begin{lemma}\label{l:proc-rational}
Let $f \in C_c(\R)$ be nonnegative and let $\eta > 0$. Then there exist $k \ge 1$, $\mathbf u \in \R^k$ with $\sum_j u_j = 0$ and $\mathbf b \in (0, \infty)^k$ such that $R = R_{k, \mathbf u, \mathbf b}$ satisfies
\begin{equation}\label{e:proc-weighted-approx}
 c_f \le R \le 1 \quad \text{and} \quad |\log R(x) + f(x)| \le \eta P_\eps(x) \quad \text{for all } x \in \R ,
\end{equation}
where $c_f = e^{-\|f\|_\infty}/2$.
\end{lemma}

\begin{proof}
We define
\[
 \psi_f = \frac{1 - e^{-f}}{P_\eps} ,
\]
which is nonnegative, continuous, and compactly supported. As a function of the Cayley angle $\vartheta$ of \zcref{l:proc-algebra}(b), the function $\sqrt{\psi_f}$ vanishes near $\vartheta = \pm \pi$ and extends to a continuous function on the circle. By Fej\'er's theorem \cite[Chapter~I]{katznelson2004introduction}, the Ces\`aro means of the Fourier series of $\sqrt{\psi_f}$ are real trigonometric polynomials $q$ that converge to $\sqrt{\psi_f}$ uniformly. In particular, the number
\[
 \delta = \|q^2 - \psi_f\|_\infty \le \|q - \sqrt{\psi_f}\|_\infty \bigl( \|q\|_\infty + \|\sqrt{\psi_f}\|_\infty \bigr)
\]
can be made arbitrarily small. By \zcref{l:proc-algebra}(b), each such $q$ belongs to $P_\eps^{-1} \mathcal V$. Every element of $\mathcal V$ has the form $b P_\eps^{M + 1}$ with $M \ge 0$ and $\deg b \le 2M$, and therefore there exist $M \ge 0$ and $a \in \R[x]$ with $\deg a \le 2M$ such that $q = a P_\eps^M$. We set
\begin{equation}\label{e:proc-constructR}
 R = 1 - q^2 P_\eps = 1 - a^2 P_\eps^{2M + 1} .
\end{equation}

We first prove \eqref{e:proc-weighted-approx}. By the definition of $\psi_f$, we have
\[
 R - e^{-f} = P_\eps (\psi_f - q^2), \qquad \text{and therefore} \qquad |R - e^{-f}| \le \delta P_\eps .
\]
We have $R \le 1$, since $q^2 P_\eps \ge 0$. Using $P_\eps \le (\pi \eps)^{-1}$, we find
\[
 R \ge e^{-\|f\|_\infty} - \frac{\delta}{\pi \eps} \ge c_f \qquad \text{if } \delta \le \frac{\pi \eps}{2} e^{-\|f\|_\infty} .
\]
Since $R$ and $e^{-f}$ take values in $[c_f, 1]$, on which the logarithm has the Lipschitz constant $c_f^{-1}$, we obtain
\[
 |\log R + f| = |\log R - \log e^{-f}| \le \frac{|R - e^{-f}|}{c_f} \le \frac{\delta}{c_f} P_\eps ,
\]
which proves \eqref{e:proc-weighted-approx} once $\delta \le \eta c_f$.

It remains to show that $R$ has the form \eqref{e:proc-ratio}. Let $k = 2M + 1$. Using $P_\eps^k = (\eps/\pi)^k (x^2 + \eps^2)^{-k}$, we write $R = \mathsf p/(x^2 + \eps^2)^k$ with
\[
 \mathsf p(x) = (x^2 + \eps^2)^k - \Bigl( \frac \eps \pi \Bigr)^k a(x)^2 , \qquad \deg (a^2) \le 4M = 2k - 2 .
\]
The polynomial $\mathsf p$ is monic of degree $2k$, with vanishing coefficient of $x^{2k - 1}$. Further, $\mathsf p$ is positive on $\R$, since $R \ge c_f$. Having no real roots, it has $k$ pairs of complex conjugate roots $u_j \pm \iu b_j$ with $b_j > 0$, counted with multiplicity. This gives the factorization
\[
 \mathsf p(x) = \prod_{j = 1}^k \bigl( (x - u_j)^2 + b_j^2 \bigr), \qquad \sum_{j = 1}^k u_j = 0 ,
\]
where the second identity follows from the vanishing coefficient of $x^{2k - 1}$. This shows that $R = R_{k, \mathbf u, \mathbf b}$.
\end{proof}

\begin{proposition}\label{p:proc-determination}
The following statements hold.
\begin{enumerate}[label=(\roman*)]
\item Let $\Xi$ and $\Xi'$ be random point measures such that $\E \Xi(P_\eps) + \E \Xi'(P_\eps) < \infty$. Suppose that $\E \prod_{x \in \Xi} R(x) = \E \prod_{x \in \Xi'} R(x)$ for all ratios $R = R_{k, \mathbf u, \mathbf b}$ of the form \eqref{e:proc-ratio} with $R \le 1$. Then $\Xi$ and $\Xi'$ have the same law.
\item Let $\Xi$ and $(\Xi^{(n)})_{n \ge 1}$ be random point measures that satisfy \eqref{e:proc-exp} with a common constant $C_{\exp}$, and suppose that $\Xi^{(n)} \to \Xi$ in law. Then $\E \prod_{x \in \Xi^{(n)}} R(x) \to \E \prod_{x \in \Xi} R(x)$ for all ratios $R$ of the form \eqref{e:proc-ratio}, including those that exceed one somewhere.
\end{enumerate}
\end{proposition}

\begin{proof}
Recall from \zcref{l:proc-algebra}(c) that each ratio $R$ satisfies $|\log R| \le C_R P_\eps$. Whenever $\Xi(P_\eps) < \infty$, this bound shows that the product
\[
 \prod_{x \in \Xi} R(x) = \exp \Xi(\log R), \qquad |\Xi(\log R)| \le C_R \, \Xi(P_\eps) ,
\]
is well defined.

For part (i), let $f \in C_c(\R)$ be nonnegative, let $\eta > 0$, and choose $R$ by \zcref{l:proc-rational}. The functions $f$ and $-\log R$ are nonnegative, and $|e^{-s} - e^{-s'}| \le |s - s'|$ for $s, s' \ge 0$. Using \eqref{e:proc-weighted-approx}, we have
\[
 \Bigl| \E e^{-\Xi(f)} - \E \prod_{x \in \Xi} R(x) \Bigr| \le \E \Xi \bigl( |f + \log R| \bigr) \le \eta \, \E \Xi(P_\eps) ,
\]
and the same bound holds for $\Xi'$. Letting $\eta \to 0$, we find
\[
 \E e^{-\Xi(f)} = \E e^{-\Xi'(f)} .
\]
The Laplace functionals of the nonnegative functions in $C_c(\R)$ determine the law of a random measure \cite[Chapter~9]{daley2008introduction}, and therefore $\Xi$ and $\Xi'$ have the same law.

To prove part (ii), we apply \zcref{l:proc-moments}(b) with $l = 1$, $g_1 = \log R$, and $F(y) = e^y$; its hypotheses hold, since $\log R$ is continuous and $|\log R| \le C_R P_\eps$.
\end{proof}

\section{Continuation to all source parameters}\label{s:proc-continuation}

For $k \ge 1$, we parametrize the sources by
\begin{equation}\label{e:proc-parameters}
 \mathbf p = (u_1, \dots, u_{k - 1}, b_1, \dots, b_k) \in \C^{2k - 1}, \qquad u_k = -\sum_{j < k} u_j ,
\end{equation}
and for complex $\mathbf p$ we define $R_{k, \mathbf p}$ by the formula \eqref{e:proc-ratio}, as a function of real $x$. The real parameters $\mathbf p \in \R^{k - 1} \times (0, \infty)^k$ correspond to the sources of \eqref{e:proc-ratio}, and for them $R_{k, \mathbf p} = R_{k, \mathbf u, \mathbf b}$. We write $T_N^{(k)}(\mathbf p) = \E \prod_{x \in \Xi_N} R_{k, \mathbf p}(x)$, and $\mathcal Z^{(k)}_{X, \eps}(\mathbf p) = \mathcal Z^{(k)}_{X, \eps}(\mathbf u, \mathbf b)$ for $\mathbf p \in \R^{k - 1} \times (0, \infty)^k$.

We first deduce from \zcref{l:sigma-entire} that the partition function is entire in these parameters.

\begin{lemma}\label{l:proc-entire}
For every $k \ge 1$, the function $\mathbf p \mapsto \mathcal Z^{(k)}_{X, \eps}(\mathbf p)$ on $\R^{k - 1} \times (0, \infty)^k$ is the restriction of an entire function on $\C^{2k - 1}$, which we also denote by $\mathcal Z^{(k)}_{X, \eps}$.
\end{lemma}

\begin{proof}
For $\mathbf p \in \C^{2k - 1}$, with $u_k$ as in \eqref{e:proc-parameters}, we let $\Gamma(\mathbf p)$ denote the source supermatrix of \zcref{d:rep-sources} with the fermion-fermion block
\[
 \Gamma_{\mathrm F}(\mathbf p) = \diag \bigl( b_1 - \iu u_1, \dots, b_k - \iu u_k, -b_1 - \iu u_1, \dots, -b_k - \iu u_k \bigr) .
\]
The diagonal entries of $\Gamma_{\mathrm F}(\mathbf p)$ are affine functions of $\mathbf p$, and for $\mathbf p \in \R^{k - 1} \times (0, \infty)^k$ we have $\Gamma(\mathbf p) = \Gamma(\mathbf u, \mathbf b)$. We apply \zcref{l:sigma-entire}\ref{i:sigma-entire-series} with the present $k$, $X$, and $\eps$. It shows that the partition function, as a function of the diagonal entries of $\Gamma_{\mathrm F}$, is the restriction of an entire function on $\C^{2k}$. The composition of this entire function with the affine map $\mathbf p \mapsto \Gamma_{\mathrm F}(\mathbf p)$ is entire on $\C^{2k - 1}$, and it agrees with $\mathcal Z^{(k)}_{X, \eps}(\mathbf p)$ for $\mathbf p \in \R^{k - 1} \times (0, \infty)^k$.
\end{proof}

The next lemma is a version of Vitali's theorem in several variables, for the expectations of products over point processes with uniform exponential bounds.

\begin{lemma}\label{l:proc-continuation}
Let $(\Xi^{(n)})_{n \ge 1}$ be random point measures that satisfy \eqref{e:proc-exp} with a common constant $C_{\exp}$. Fix $k \ge 1$, and set $T_n(\mathbf p) = \E \prod_{x \in \Xi^{(n)}} R_{k, \mathbf p}(x)$ for $\mathbf p \in \C^{2k - 1}$. Then every $T_n$ is entire, and
\[
 \sup_n \sup_{\mathbf p \in K} |T_n(\mathbf p)| < \infty \qquad \text{for every compact } K \subset \C^{2k - 1} .
\]
If $T_n$ converges pointwise on a nonempty open subset of $\R^{2k - 1}$, then $T_n$ converges locally uniformly on $\C^{2k - 1}$, together with all its partial derivatives, to an entire function.
\end{lemma}

\begin{proof}
The numerator of $R_{k, \mathbf p}$ is a polynomial in $(x, \mathbf p)$. It is monic of degree $2k$ in $x$, with vanishing coefficient of $x^{2k - 1}$, since $\sum_j u_j = 0$. As in the proof of \zcref{l:proc-algebra}(c), its difference with $(x^2 + \eps^2)^k$ has degree at most $2k - 2$ in $x$, with coefficients that are polynomials in $\mathbf p$. It follows that, for every compact $K \subset \C^{2k - 1}$, there exists $C_K$ such that
\begin{equation}\label{e:proc-complexbound}
 |R_{k, \mathbf p}(x) - 1| \le C_K P_\eps(x), \qquad x \in \R, \ \mathbf p \in K .
\end{equation}

Let $\zeta \in \mathcal N(\R)$ satisfy $\zeta(P_\eps) < \infty$. By \eqref{e:proc-complexbound}, the product $\prod_{x \in \zeta} R_{k, \mathbf p}(x)$ converges absolutely and uniformly for $\mathbf p \in K$. It is entire in $\mathbf p$, as a locally uniform limit of polynomials, and
\[
 \sup_{\mathbf p \in K} \Bigl| \prod_{x \in \zeta} R_{k, \mathbf p}(x) \Bigr| \le \exp \bigl\{ C_K \zeta(P_\eps) \bigr\} .
\]
Using \eqref{e:proc-jensen} with $g = C_K P_\eps$, we find that the expectation of the right side is bounded uniformly in $n$,
\[
 \sup_n \E \exp \bigl\{ C_K \Xi^{(n)}(P_\eps) \bigr\} \le \exp \bigl\{ C_{\exp} \bigl( e^{C_K A_{P_\eps}} - 1 \bigr) \bigr\} ,
\]
where $A_{P_\eps}$ is as in the proof of \zcref{l:proc-moments}. Dominated convergence shows that $T_n$ is continuous, and Fubini's theorem and Morera's theorem in each variable show that $T_n$ is holomorphic in each variable separately. By Osgood's lemma, $T_n$ is entire, and the uniform bound on compact sets holds.

Next, Cauchy's estimates show that the functions $T_n$ are equicontinuous on compact sets. The Arzel\`a--Ascoli theorem then shows that every subsequence of $(T_n)$ has a further subsequence that converges locally uniformly on $\C^{2k - 1}$, and the limit is entire (this is Montel's theorem in several variables). Let $T$ and $T'$ be two such limits, which agree on a nonempty open subset $U$ of $\R^{2k - 1}$. The complex partial derivatives of $T - T'$ of every order at a point of $U$ are equal to its real partial derivatives in the directions of $\R^{2k - 1}$, which vanish. We have
\[
 \partial^\beta (T - T')(\mathbf p) = 0 \qquad \text{for all multi-indices } \beta \text{ and } \mathbf p \in U ,
\]
the Taylor series of $T - T'$ at a point of $U$ vanishes, and since $\C^{2k - 1}$ is connected, $T = T'$. We conclude that the whole sequence $(T_n)$ converges locally uniformly. Cauchy's estimates then imply the locally uniform convergence of all partial derivatives.
\end{proof}

\begin{corollary}\label{c:proc-complex-source}
For every $k \ge 1$, $T_N^{(k)} \to \mathcal Z^{(k)}_{X, \eps}$ locally uniformly on $\C^{2k - 1}$, together with all partial derivatives. In particular, $T_N^{(k)}(\mathbf u, \mathbf b) \to \mathcal Z^{(k)}_{X, \eps}(\mathbf u, \mathbf b)$ for all $\mathbf u \in \R^k$ with $\sum_j u_j = 0$ and all $\mathbf b \in (0, \infty)^k$.
\end{corollary}

\begin{proof}
\zcref[S]{p:proc-subsequences} shows that the processes $\Xi_N$ satisfy \eqref{e:proc-exp} with a constant independent of $N$, for all sufficiently large $N$. Let
\[
 U = \bigl\{ \mathbf p \in \R^{k - 1} \times (0, \infty)^k : \|\mathbf u\| + \|\mathbf b - \eps \1\| < r_{k, \eps} \bigr\} ,
\]
which is an open subset of $\R^{2k - 1}$ containing $(0, \eps \1)$; on $U$, the partition function $\mathcal Z^{(k)}_{X, \eps}(\mathbf p)$ is defined by \zcref{d:sigma-partition}. \zcref[S]{t:interface}(a) shows that $T_N^{(k)}$ converges to $\mathcal Z^{(k)}_{X, \eps}$ on $U$. We apply \zcref{l:proc-continuation} to the processes $\Xi_N$ in place of $\Xi^{(n)}$, and we obtain the locally uniform convergence of $T_N^{(k)}$ on $\C^{2k - 1}$, with all partial derivatives, to an entire function $T$. By \zcref{l:proc-entire}, the function $\mathcal Z^{(k)}_{X, \eps}$ is entire. It agrees with $T$ on $U$, and the argument in the proof of \zcref{l:proc-continuation} shows that $T = \mathcal Z^{(k)}_{X, \eps}$ everywhere.
\end{proof}

\section{Proof of parts (a) and (b)}\label{s:proc-proof}

We now prove the statements of \zcref{t:process} about $\Xi_N$ and its source law.

\begin{proof}[Proof of \zcref{t:process}(a) and (b)]
By \zcref{p:proc-subsequences}, the laws of $\Xi_N$ are tight. Let $\Xi$ be a subsequential limit. The same proposition shows that $\Xi$ is stationary, simple, and of unit intensity, and $\Xi$ and $\Xi_N$ satisfy \eqref{e:proc-exp} with a common constant.

Fix $k \ge 1$, $\mathbf u \in \R^k$ with $\sum_j u_j = 0$, and $\mathbf b \in (0, \infty)^k$. By \zcref{c:proc-complex-source}, we have $T_N^{(k)}(\mathbf u, \mathbf b) \to \mathcal Z^{(k)}_{X, \eps}(\mathbf u, \mathbf b)$, which is the first assertion of part (b). Next, we apply \zcref{p:proc-determination}(ii) along the subsequence, with the processes $\Xi_N$ in place of $\Xi^{(n)}$, and we obtain
\begin{equation}\label{e:proc-source-law}
 \E \prod_{x \in \Xi} \prod_{j = 1}^k \frac{(x - u_j)^2 + b_j^2}{x^2 + \eps^2} = \mathcal Z^{(k)}_{X, \eps}(\mathbf u, \mathbf b) .
\end{equation}
Since $\Xi$ has unit intensity, we have
\[
 \E \Xi(P_\eps) = \int_\R P_\eps(x) \dd x = 1 ,
\]
and \zcref{p:proc-determination}(i) implies that the values \eqref{e:proc-source-law}, for all $k$, $\mathbf u$, and $\mathbf b$, determine the law of $\Xi$. These values are functions of $X$ and $\eps$ alone, so all subsequential limits have the same law. We let $\Xi_X$ denote a random point measure with this law.

The laws of $\Xi_N$ are tight and all their subsequential limits agree, and we conclude that $\Xi_N \to \Xi_X$ in law. Further, the law of $\Xi_X$ is the same for all sequences $(N, W, E)$ that tend to the critical limit at $X$, and \eqref{e:proc-source-law} at any one $\eps > 0$ determines it. This proves part (b) and all statements of part (a) except reflection invariance.

It remains to prove that $\Xi_X$ is invariant in law under the reflection $x \mapsto -x$. We may compute the law of $\Xi_X$ along a sequence with $E = 0$, for instance with $W = (N/(4X))^{1/2}$, so that $X_N(0) = X$. The law of $H$ is that of a centered Gaussian matrix, and $-H$ has the same law as $H$. Since $E = 0$, replacing $H$ by $-H$ replaces each $x_\alpha$ by $-x_\alpha$. Therefore $\Xi_N$ has the same law as its image under $x \mapsto -x$, and since this reflection is continuous on $\mathcal N(\R)$, the reflection invariance of $\Xi_X$ follows by passing to the limit.
\end{proof}

\section{The rank-one derivatives}\label{s:proc-jets}

We now prove part (c) of \zcref{t:process}. Throughout this section, $k = 1$, and we abbreviate
\[
 T_N(t) = T_N^{(1)}(0, \eps + t), \qquad \mathcal Z(t) = \mathcal Z^{(1)}_{X, \eps}(0, \eps + t), \qquad t \in \C .
\]
The only fermionic source parameter at rank one is $b_1 = \eps + t$, and \zcref{c:proc-complex-source} shows that $T_N \to \mathcal Z$ locally uniformly on $\C$, together with all derivatives. Part (c) is therefore equivalent to
\begin{equation}\label{e:proc-jet-values}
 \mathcal Z'(0) = 2 \pi, \qquad \mathcal Z''(0) = 4 \pi^2 \bigl( 1 + I_X(2 \pi \eps) \bigr) ,
\end{equation}
where we recall that $I_X$ is the function defined in \eqref{e:intro-I}. We prove the first identity on the side of the matrices, where it expresses the unit intensity of $\Xi_X$, and we obtain the second from the computation of rank one in the sigma model in \zcref{l:sigma-jets}.

\begin{proof}[Proof of the first identity in \eqref{e:proc-jet-values}]
For real $x$, we have
\[
 \partial_t \frac{x^2 + (\eps + t)^2}{x^2 + \eps^2} \Big|_{t = 0} = \frac{2 \eps}{x^2 + \eps^2} = 2 \pi P_\eps(x) .
\]
We differentiate the finite product in \eqref{e:intro-ratio} under the expectation, which is justified by the bound \eqref{e:proc-complexbound} and \eqref{e:proc-jensen}, as in the proof of \zcref{l:proc-continuation}. This gives
\[
 T_N'(0) = 2 \pi \E \sum_\alpha P_\eps(x_\alpha) = 2 \pi \E \Xi_N(P_\eps) .
\]

We now show that $\E \Xi_N(P_\eps) \to 1$. By parts (a) and (b), which we proved in \zcref{s:proc-proof}, we have $\Xi_N \to \Xi_X$ in law. By \zcref{p:proc-subsequences}, the processes $\Xi_N$, for all sufficiently large $N$, and $\Xi_X$ satisfy \eqref{e:proc-exp} with a common constant $C_{\exp}$. We apply \zcref{l:proc-moments}(b) with $l = 1$, $g_1 = P_\eps$, $c = 1$, and $F(y) = y$, and we obtain
\[
 \lim_{N \to \infty} \E \Xi_N(P_\eps) = \E \Xi_X(P_\eps) = \int_\R P_\eps(x) \dd x = 1 ,
\]
where the second equality holds since $\Xi_X$ has unit intensity, as in the proof of parts (a) and (b). Finally, \zcref{c:proc-complex-source} shows that $T_N' \to \mathcal Z'$, and we conclude that
\[
 \mathcal Z'(0) = \lim_{N \to \infty} T_N'(0) = 2 \pi . \qedhere
\]
\end{proof}

\begin{proof}[Proof of the second identity in \eqref{e:proc-jet-values}]
We apply \zcref{l:sigma-jets} with the present $X$ and $\eps$. The function $t \mapsto \mathcal Z^{(1)}_{X, \eps}(0, \eps + t)$ on $(-\eps, \infty)$ of that lemma is the restriction of the entire function $\mathcal Z$ of this section, by \zcref{l:proc-entire}, and the two have the same derivatives at $t = 0$. The second identity in \eqref{e:sigma-jets-values} is therefore the second identity in \eqref{e:proc-jet-values}. This completes the proof of \zcref{t:process}.
\end{proof}

The first identity in \eqref{e:sigma-jets-values} is the first identity in \eqref{e:proc-jet-values}, obtained within the sigma model from the one-insertion pairing in \eqref{e:sigma-jets-pairings}. The proof above identifies it, on the side of the matrices, with the unit intensity of $\Xi_X$.

\begin{remark}\label{r:proc-pair}
The second derivative has the following meaning for $\Xi_X$. For real $x$, we have
\[
 \partial_t^2 \frac{x^2 + (\eps + t)^2}{x^2 + \eps^2} \Big|_{t = 0} = \frac{2}{x^2 + \eps^2} = \frac{2\pi}{\eps} P_\eps(x) ,
\]
and differentiating the product in \eqref{e:intro-ratio} twice, we obtain
\[
 T_N''(0) = \frac{2 \pi}{\eps} \E \Xi_N(P_\eps) + 4 \pi^2 \E \bigl[ \Xi_N(P_\eps)^2 - \Xi_N(P_\eps^2) \bigr] .
\]
We apply \zcref{l:proc-moments}(b) with $g_1 = P_\eps$, $g_2 = P_\eps^2$, and $F(y_1, y_2) = y_1^2 - y_2$. It shows that the last expectation converges to $\E \sum_{x \ne y} P_\eps(x) P_\eps(y)$, where the sum runs over ordered pairs of distinct points of the simple process $\Xi_X$. Using \eqref{e:proc-jet-values} and the limit $\E \Xi_N(P_\eps) \to 1$ from its proof, we conclude that
\[
 \E \sum_{\substack{x, y \in \Xi_X \\ x \ne y}} P_\eps(x) P_\eps(y) = 1 + I_X(2 \pi \eps) - \frac{1}{2 \pi \eps} .
\]
This is the case $v = 0$ of \eqref{e:intro-pair-transform}, with $2 \eps$ in place of $\eps$, since $P_\eps * P_\eps = P_{2\eps}$ and $P_{2\eps}(0) = 1/(2\pi\eps)$; the general case is proved in \zcref{s:scales}.
\end{remark}

\chapter{Weighted moment measures and extraction of eigenvector moments}\label{s:extract}

In this section, we show how resolvent averages at a fixed positive damping, which are the quantities controlled by \zcref{t:interface}, determine expected products of eigenvector weights over arbitrarily small energy windows. The main result is \zcref{t:extract-main}. In \zcref{s:intensity}, we apply it to pairs of sites, which gives the local profile and the inverse participation ratio of \zcref{t:profile}. In \zcref{s:coarse}, it is applied to products over $k$ sites, which give the coarse eigenvector law.

We recall the mechanism from \zcref{s:ov-eigenvectors}. For two sites $i$ and $j$, the terms with $\alpha = \beta$ of the measure $N^2 \sum_{\alpha, \beta} w_\alpha(i) w_\beta(j) \delta_{(x_\alpha, x_\beta)}$ lie on the diagonal and form the eigenvector moment that we want. By \eqref{e:ov-poisson}, a diagonal part with constant density $c$ contributes $c/(2\pi\eps)$ to $\E \ell_{i, N}^\eps(0) \ell_{j, N}^\eps(0)$, while a measure that gives no mass to the diagonal contributes $o(\eps^{-1})$ as $\eps \downarrow 0$, so that the residue at $\eps = 0$ should identify $c$. In physics, eigenvector moments are computed from such residues \cite[Section~3.1]{mirlin2000statistics}.

Since the limits of \zcref{t:interface} are taken at fixed $\eps > 0$, and the residue only afterward, we pass to vague limits of the expected measures. \zcref[S]{s:extract-measures} defines these measures and derives their moment bounds from \zcref{t:interface}(c). In \zcref{s:extract-mixtures}, we show that the scalar Gaussian component of $H$ makes the expected diagonal measures Gaussian mixtures, for which vague convergence implies locally uniform convergence of the densities. The main step is \zcref{l:extract-limits}, which proves that every vague limit is stationary, that its part with distinct eigenvalue labels gives no mass to the diagonal, and that Poisson kernels may be integrated against it. For the second property, one might expect that products over $k$ sites require estimates on $k$ eigenvalues, but the bound on pairs of eigenvalues, which is the case $m = 2$ of \zcref{l:iface-counts}, is enough for every $k$. We deduce the extraction theorem from these properties in \zcref{s:extract-theorem}, and in \zcref{s:extract-windows} we pass from densities to energy windows of arbitrarily small width.

\paragraph{Conventions.} Recall the energies $E_* < E_{\mathrm{mid}} < E_{\mathrm{out}}$ of \eqref{e:iface-energies} and their roles (\zcref{r:iface-energies}). In this section, we consider sequences $N, W \to \infty$ with $N/W^2$ in a compact subset of $(0, \infty)$. The energy $E = E_N$, the sites and all other parameters may depend on $N$, and $a_N$ and $x_\alpha = a_N(\lambda_\alpha - E)$ refer to the energy $E$, as in \eqref{e:scaling}. Since our statements hold along every such sequence, they imply statements that are uniform over compact parameter sets; we spell this out in \zcref{r:extract-uniform}.

\section{Weighted moment measures}\label{s:extract-measures}

The local densities of \zcref{s:intro} are Poisson smoothings of the following random measures.

\begin{definition}\label{d:extract-measures}
For a site $i \in \{1, \dots, N\}$, the \emph{unfolded local spectral measure} at $i$ is the random measure
\begin{equation}\label{e:extract-local-measure}
 \ell_{i, N} = N \sum_{\alpha = 1}^N w_\alpha(i) \delta_{x_\alpha}
\end{equation}
on $\R$. Let $k \ge 1$. We call a random measure $\bm\Pi_N$ on $\R^k$ an \emph{eigenvector-weighted moment measure of order $k$} if it has the form
\[
 \bm\Pi_N = \sum_{\alpha_1, \dots, \alpha_k = 1}^N c_N(\alpha_1, \dots, \alpha_k) \delta_{(x_{\alpha_1}, \dots, x_{\alpha_k})},
\]
where each coefficient $c_N(\alpha_1, \dots, \alpha_k) \ge 0$ is a measurable function of the eigenprojections $u_{\alpha_1} u_{\alpha_1}^*, \dots, u_{\alpha_k} u_{\alpha_k}^*$. Let $\iota_k \colon \R \to \R^k$ denote the diagonal embedding $\iota_k(t) = (t, \dots, t)$, and let $r_k > 0$ be a normalization constant. We set
\[
 \bm\Pi_N^{\mathrm d} = \frac{1}{r_k} \sum_{\alpha = 1}^N c_N(\alpha, \dots, \alpha) \delta_{x_\alpha},
 \qquad
 \bm\Pi_N^{\ne} = \bm\Pi_N - r_k (\iota_k)_* \bm\Pi_N^{\mathrm d},
\]
and we call $r_k (\iota_k)_* \bm\Pi_N^{\mathrm d}$ the \emph{diagonal} (\emph{coincident-eigenvalue}) \emph{part} of $\bm\Pi_N$ and $\bm\Pi_N^{\ne}$ its \emph{off-diagonal part}. We write $\Pi_N = \E \bm\Pi_N$, $\Pi_N^{\mathrm d} = \E \bm\Pi_N^{\mathrm d}$, and $\Pi_N^{\ne} = \E \bm\Pi_N^{\ne}$. Finally, let $i_1, \dots, i_k$ be sites and $C_0 > 0$. We say that $\bm\Pi_N$ is \emph{dominated at the sites $i_1, \dots, i_k$}, with constant $C_0$, if for all nonnegative measurable functions $f_1, \dots, f_k$ on $\R$,
\begin{equation}\label{e:extract-domination}
 \bm\Pi_N(f_1 \otimes \dots \otimes f_k) \le C_0 \sum_{\pi \in S_k} \prod_{a = 1}^k \ell_{i_a, N}(f_{\pi(a)}).
\end{equation}
\end{definition}

The eigenprojections in \zcref{d:extract-measures} are almost surely well defined. Indeed, all entries of $J$ are positive by \zcref{l:iface-variance}, so that $H$ has a density with respect to Lebesgue measure on Hermitian matrices, and its eigenvalues are almost surely simple. By the definition of $\ell_{i, N}^\eps$ in \zcref{s:intro}, we have
\begin{equation}\label{e:extract-smoothing}
 \ell_{i, N}^\eps(u) = \int_\R P_\eps(x - u) \, \ell_{i, N}(\dd x) = (P_\eps * \ell_{i, N})(u),
\end{equation}
and $\ell_{i, N}(\R) = N$, since $u_\alpha$ is a unit vector. With $f_a = 1$, the domination \eqref{e:extract-domination} therefore implies that $\bm\Pi_N(\R^k) \le C_0 k! N^k$.

The basic example is the product $\bm\Pi_N = \ell_{i, N} \otimes \ell_{j, N}$, with coefficients $c_N(\alpha, \beta) = N^2 w_\alpha(i) w_\beta(j)$ and $r_2 = 1$. It is dominated at $(i, j)$ with $C_0 = 1$, and
\[
 \bm\Pi_N^{\mathrm d} = N^2 \sum_\alpha w_\alpha(i) w_\alpha(j) \delta_{x_\alpha} .
\]
In this case, $\Pi_N$ is a mixed second moment measure of the random measures $\ell_{i, N}$ and $\ell_{j, N}$. Its off-diagonal part $\Pi_N^{\ne}$, which is carried by pairs of distinct labels, is an eigenvector-weighted second factorial-moment measure; see \cite{daley2008introduction} for moment and factorial-moment measures of point processes. For $k \ge 3$, the off-diagonal part also contains label tuples with partial coincidences. In \zcref{s:coarse}, the coefficients are squared moduli of permanents of eigenvector entries, which depend on the eigenvectors only through the eigenprojections, and $r_k = k!$.

Under $H \mapsto H + b \Id$ with $b \in \R$, the eigenprojections and the order of the eigenvalues do not change, and every $\lambda_\alpha$ increases by $b$. Therefore the coefficients of an eigenvector-weighted moment measure are invariant under scalar translations of the matrix, and the measure itself is translated by $a_N b (1, \dots, 1)$.

All estimates in this section rest on bounds for moments of local densities, which we now derive from part (c) of \zcref{t:interface}.

\begin{lemma}\label{l:extract-moments}
Let $p \ge 1$ and let $\mathcal K \subset (0, \infty)$ be compact. There exists $C$ such that for all sufficiently large $N$, all sites $i$, all $\eps \in \mathcal K$, all $|E| \le E_{\mathrm{out}}$ and all $u \in \R$ with $|E + u/a_N| \le E_{\mathrm{out}}$,
\begin{equation}\label{e:extract-moments}
 \E \bigl[\ell_{i, N}^\eps(u)^p\bigr] \le C .
\end{equation}
For every $m \ge 1$, the same bound holds for $\E \prod_{a = 1}^m \ell_{i_a, N}^{\eps_a}(u_a)$, uniformly over sites, dampings, and centers as above.
\end{lemma}

\begin{proof}
We recenter at $E' = E + u/a_N$. Let $a_N(E') = N\rho(E')$, and let
\[
 x'_\alpha = a_N(E')(\lambda_\alpha - E'), \qquad\text{so that}\qquad x_\alpha - u = a_N(\lambda_\alpha - E') = \frac{\rho(E)}{\rho(E')} x'_\alpha .
\]
Since $P_\eps(cy) = c^{-1} P_{\eps/c}(y)$ for $c > 0$, we have
\[
 \ell_{i, N}^\eps(u) = \frac{\rho(E')}{\rho(E)} N \sum_\alpha w_\alpha(i) P_{\eps'}(x'_\alpha),
 \qquad \eps' = \frac{\eps \rho(E')}{\rho(E)} .
\]
Note that
\[
 \frac{\rho(E_{\mathrm{out}})}{\rho(0)} \le \frac{\rho(E')}{\rho(E)} \le \frac{\rho(0)}{\rho(E_{\mathrm{out}})} ,
\]
and in particular $\eps'$ ranges over a compact subset of $(0, \infty)$ when $\eps$ does.

By the elementary bound
\begin{equation}\label{e:extract-poisson-compare}
 P_{\eps'} \le \max\Bigl(\frac{\eps'}{\eps''}, \frac{\eps''}{\eps'}\Bigr) P_{\eps''}, \qquad \eps', \eps'' > 0,
\end{equation}
with $\eps'' = 1$, we have
\[
 \ell_{i, N}^\eps(u) \le C \, \frac{1}{s_{E'}} \Im G_{ii}\bigl(E' + \iu/a_N(E')\bigr) \le C \bigl|G_{ii}\bigl(E' + \iu/a_N(E')\bigr)\bigr| .
\]
Further, $X_N(E') = N/((4 - E'^2) W^2)$ ranges over a compact subset of $(0, \infty)$. We apply \zcref{t:interface}(c) with $u = 0$, damping one and moment order $2p$, at the energy $E'$. Passing to subsequences along which $X_N(E')$ converges, we find
\[
 \sup_{1 \le i \le N} \, \sup_{|E'| \le E_{\mathrm{out}}} \E \bigl|G_{ii}\bigl(E' + \iu/a_N(E')\bigr)\bigr|^{2p} \le C .
\]
Combining this with the previous display and Jensen's inequality, we obtain \eqref{e:extract-moments}. The bound for products follows from H\"older's inequality.
\end{proof}

\section{Gaussian mixtures}\label{s:extract-mixtures}

The matrix $H$ contains a scalar Gaussian component. Recall from \zcref{l:iface-gaussian} that $H = \widetilde H + \gamma_N \Id$, where $\gamma_N$ is a centered Gaussian variable of variance $\sigma_N^2$ that is independent of $\widetilde H$. We set $\tau_N = a_N \sigma_N$, the standard deviation of $a_N \gamma_N$. By \zcref{l:iface-gaussian}, there exists $C$, depending only on $E_{\mathrm{out}}$ and the compact range of $N/W^2$, such that
\begin{equation}\label{e:extract-tau}
 \tau_N^{-1} \le C W^{-1/2}, \qquad |E| \le E_{\mathrm{out}} .
\end{equation}
We let $\mathsf n_\tau$ denote the centered Gaussian density on $\R$ with variance $\tau^2$. A change of $\gamma_N$ shifts every unfolded eigenvalue by one common amount and does not change the eigenvectors. As a consequence, expected eigenvector-weighted spectral measures are Gaussian mixtures.

\begin{lemma}\label{l:extract-gaussian}
Let $\bm\mu_N = \sum_\alpha c_N(\alpha) \delta_{x_\alpha}$, where $c_N(\alpha) \ge 0$ is a measurable function of $u_\alpha u_\alpha^*$, and suppose that $\E \bm\mu_N(\R) < \infty$. Then there exists a finite positive measure $m_N$ on $\R$ with $m_N(\R) = \E \bm\mu_N(\R)$ such that $\E \bm\mu_N = m_N * \mathsf n_{\tau_N}$. In particular, $\E \bm\mu_N$ has a smooth density.
\end{lemma}

\begin{proof}
Let $\tilde\lambda_\alpha$ denote the eigenvalues of $\widetilde H$, in increasing order, and set $\tilde x_\alpha = a_N(\tilde\lambda_\alpha - E)$. The eigenprojections of $H$ and $\widetilde H$ coincide, and $x_\alpha = \tilde x_\alpha + a_N \gamma_N$. Therefore $\bm\mu_N$ is the translate by $a_N \gamma_N$ of the measure
\[
 \widetilde{\bm\mu}_N = \sum_\alpha c_N(\alpha) \delta_{\tilde x_\alpha},
\]
which is a function of $\widetilde H$. Since $a_N \gamma_N$ has density $\mathsf n_{\tau_N}$ and is independent of $\widetilde H$, Fubini's theorem gives $\E \bm\mu_N = m_N * \mathsf n_{\tau_N}$ with $m_N = \E \widetilde{\bm\mu}_N$.
\end{proof}

By \zcref{l:extract-gaussian}, the expected diagonal parts $\Pi_N^{\mathrm d}$ are Gaussian mixtures. We will need the following regularity property of such mixtures.

\begin{lemma}\label{l:extract-mixture}
Let $m$ be a finite positive measure on $\R$, let $\tau > 0$, and set $f = m * \mathsf n_\tau$. Then $u \mapsto \log f(u) + u^2/(2\tau^2)$ is convex, and for all $u_0 \in \R$,
\begin{equation}\label{e:extract-mixture-bound}
 f(u_0) \le \frac12 e^{1/(2\tau^2)} \int_{u_0 - 1}^{u_0 + 1} f(u) \dd u .
\end{equation}
Further, let $f_N = m_N * \mathsf n_{\tau_N}$ for finite positive measures $m_N$ and numbers $\tau_N$ with $\inf_N \tau_N > 0$. If $f_N(u) \dd u \to c \dd u$ vaguely for some $c \ge 0$, then $f_N \to c$ locally uniformly.
\end{lemma}

\begin{proof}
We may assume that $m \ne 0$. We have
\[
 f(u) e^{u^2/(2\tau^2)} = \frac{1}{\sqrt{2\pi}\, \tau} \int_\R e^{ut/\tau^2} e^{-t^2/(2\tau^2)} \, m(\dd t) .
\]
The right side is the Laplace transform of the positive measure $e^{-t^2/(2\tau^2)} m(\dd t)$, evaluated at $u/\tau^2$. Laplace transforms of positive measures are log-convex by H\"older's inequality, and the first claim follows. Next, fix $u_0$ and set
\[
 \psi(u) = \log f(u) + \frac{(u - u_0)^2}{2\tau^2} ,
\]
which differs from $\log f(u) + u^2/(2\tau^2)$ by an affine function and is therefore convex. For $0 \le h \le 1$, the inequality $2\psi(u_0) \le \psi(u_0 + h) + \psi(u_0 - h)$ gives
\[
 f(u_0) \le e^{h^2/(2\tau^2)} \sqrt{f(u_0 + h) f(u_0 - h)} \le \frac12 e^{1/(2\tau^2)} \bigl(f(u_0 + h) + f(u_0 - h)\bigr) .
\]
Integrating over $h \in [0, 1]$, we obtain \eqref{e:extract-mixture-bound}.

We now prove the second claim. Fix $R > 0$ and set $\tau_0 = \inf_N \tau_N$. The indices with $m_N = 0$ satisfy $f_N = 0$, and we may discard them. Using \eqref{e:extract-mixture-bound} and the vague convergence, we see that $f_N$ is bounded on $[-R - 1, R + 1]$, uniformly in $N$. Hence there exists $M$ such that the convex functions
\[
 \psi_N(u) = \log f_N(u) + \frac{u^2}{2\tau_N^2}
\]
satisfy $\psi_N \le M$ on $[-R - 1, R + 1]$ for all $N$.

Let $|u| \le R$. By convexity, the one-sided derivatives $\psi_N'(u \pm)$ satisfy
\[
 \psi_N(u) - M \le \psi_N(u) - \psi_N(u - 1) \le \psi_N'(u \pm) \le \psi_N(u + 1) - \psi_N(u) \le M - \psi_N(u) .
\]
Using $x(M - \log x) \le e^{M - 1}$ for $0 < x \le e^M$, we find that $e^{\psi_N}$ has Lipschitz constant at most $e^{M - 1}$ on $[-R, R]$. As $\tau_N \ge \tau_0$, the functions $f_N = e^{\psi_N} e^{-u^2/(2\tau_N^2)}$ are then uniformly bounded and equi-Lipschitz on $[-R, R]$. By the Arzel\`a--Ascoli theorem, every subsequence has a further subsequence that converges uniformly on $[-R, R]$, and the vague convergence identifies the limit as the constant $c$, also when $c = 0$.
\end{proof}

\section{Stationary limits, collisions, and Poisson tails}\label{s:extract-limits}

We now prove the three properties of vague limits that were described at the beginning of the section. Recall that a positive Radon measure $\nu$ on $\R^d$ is translation bounded if $\sup_{s \in \R^d} \nu(s + [0, 1]^d) < \infty$.

\begin{lemma}\label{l:extract-limits}
Let $k \ge 1$, and let $\bm\Pi_N$ be eigenvector-weighted moment measures of order $k$ that are dominated at sites $i_1, \dots, i_k$, with a constant $C_0$ independent of $N$. Suppose that $|E| \le E_{\mathrm{mid}}$.
\begin{enumerate}[label=(\alph*)]
\item For every compact set $V \subset \R$, we have $\sup_N \E[\bm\Pi_N(V^k)^2] < \infty$. In particular, the sequences $\Pi_N$, $\Pi_N^{\mathrm d}$, and $\Pi_N^{\ne}$ are vaguely relatively compact.
\item Suppose that $\Pi_N \to \Pi$, $\Pi_N^{\mathrm d} \to \Pi^{\mathrm d}$, and $\Pi_N^{\ne} \to \Pi^{\ne}$ vaguely along a subsequence. Then $\Pi = r_k (\iota_k)_* \Pi^{\mathrm d} + \Pi^{\ne}$, the measure $\Pi^{\ne}$ gives no mass to the diagonal $\iota_k(\R)$, and $\Pi^{\mathrm d} = c \dd t$ for a constant $c \ge 0$. Moreover, in the coordinates $(t_1, \mathbf y)$ with $\mathbf y = (t_2 - t_1, \dots, t_k - t_1) \in \R^{k - 1}$,
\begin{equation}\label{e:extract-limits}
 \Pi(\dd \mathbf t) = \dd t_1 \, \nu(\dd \mathbf y) ,
 \qquad
 \nu(\{0\}) = r_k c ,
\end{equation}
where $\nu$ is a translation-bounded positive Radon measure on $\R^{k - 1}$. For $k = 1$, the space $\R^{k - 1}$ is a point, and \eqref{e:extract-limits} reads $\Pi = r_1 c \dd t$.
\item Let $\eps > 0$ and $u \in \R$, and let $g_b$ and $g_{b, N}$, $1 \le b \le k$, be continuous functions on $\R$ such that $|g_b|, |g_{b, N}| \le C P_\eps(\cdot - u)$ for all $N$ and $g_{b, N} \to g_b$ locally uniformly. Then, along the subsequence of (b),
\begin{equation}\label{e:extract-tail}
 \int_{\R^k} \prod_{b = 1}^k g_{b, N}(t_b) \, \Pi_N(\dd \mathbf t) \longrightarrow \int_{\R^k} \prod_{b = 1}^k g_b(t_b) \, \Pi(\dd \mathbf t) ,
\end{equation}
and the same holds with $(\Pi_N, \Pi)$ replaced by $(\Pi_N^{\ne}, \Pi^{\ne})$, or by $((\iota_k)_* \Pi_N^{\mathrm d}, (\iota_k)_* \Pi^{\mathrm d})$.
\end{enumerate}
\end{lemma}

By \eqref{e:extract-poisson-compare}, the functions in (c) include products of Poisson kernels $P_{\eps_b}(\cdot - u_b)$ whose dampings and centers converge to a positive damping and a real center, respectively. They also include squared Cauchy kernels $(\cdot - u_b \pm \iu\eps_b)^{-2}$, since $|x - u_b \pm \iu\eps_b|^{-2} = \pi P_{\eps_b}(x - u_b)/\eps_b$, and derivatives of Poisson kernels in their parameters.

\begin{proof}
We begin with (a). Let $V \subset \R$ be compact, and let $m_V > 0$ be a lower bound for $P_1$ on $V$. By \eqref{e:extract-smoothing},
\[
 \ell_{i, N}(V) \le \frac{1}{m_V} \int_\R P_1(x) \, \ell_{i, N}(\dd x) = \frac{\ell_{i, N}^1(0)}{m_V} .
\]
Inserting this bound into the domination \eqref{e:extract-domination} with $f_a = \1_V$, we obtain
\[
 \bm\Pi_N(V^k) \le C_0 \, k! \, m_V^{-k} \prod_{a = 1}^k \ell_{i_a, N}^1(0) .
\]
Using \zcref{l:extract-moments} with $m = 2k$, we find that the right side has a second moment that is bounded uniformly in $N$. Further, $r_k (\iota_k)_* \bm\Pi_N^{\mathrm d} \le \bm\Pi_N$ and $\bm\Pi_N^{\ne} \le \bm\Pi_N$ as measures, which implies $\Pi_N^{\mathrm d}(V) \le r_k^{-1} \Pi_N(V^k)$ and $\Pi_N^{\ne}(V^k) \le \Pi_N(V^k)$. A sequence of positive Radon measures whose masses on compact sets are bounded is vaguely relatively compact, and (a) follows.

We now turn to (b). The relation $\Pi = r_k(\iota_k)_* \Pi^{\mathrm d} + \Pi^{\ne}$ follows from the corresponding relation for $\Pi_N$, since $\varphi \circ \iota_k$ is continuous with compact support for all $\varphi \in C_c(\R^k)$.

To show that $\Pi^{\ne}$ gives no mass to the diagonal, we use the pair count bound, which is the case $m = 2$ of \zcref{l:iface-counts} and an estimate of Minami type \cite{minami1996local}. Fix $R \ge 1$ and $\gamma \in (0, 1)$. Let $\mathcal E_\gamma$ be the event that there exist labels $\alpha \ne \beta$ such that $x_\alpha, x_\beta \in [-R, R]$ and $|x_\alpha - x_\beta| < \gamma$. By the covering \eqref{e:proc-cover} in the proof of \zcref{p:proc-subsequences}, applied with $A = R$ and $\delta = \gamma$, two points $x \le y$ of $[-R, R]$ with $y - x < \gamma$ lie in the interval $I_l$ with $l = \lfloor x/\gamma \rfloor$, where
\[
 I_l = \bigl((l - 1)\gamma, (l + 2)\gamma\bigr), \qquad l \in \Z ,
\]
as there, and this $l$ satisfies $|l| \le R/\gamma + 1$. Therefore, on $\mathcal E_\gamma$, one of the $2R/\gamma + 3 \le 5R/\gamma$ intervals $I_l$ with $|l| \le R/\gamma + 1$ contains two eigenvalues, counted with multiplicity. Using $\1\{n \ge 2\} \le (n)_2/2$ for integers $n \ge 0$, \eqref{e:iface-counts-unfolded} with $m = 2$, and $\rho(E) \ge \rho(E_{\mathrm{out}})$, we find
\[
 \Prob(\mathcal E_\gamma) \le \frac12 \sum_{|l| \le R/\gamma + 1} \E(\Xi_N(I_l))_2 \le \frac{5R}{2\gamma} \Bigl(\frac{3 C_{\mathrm{cnt}} \gamma}{\rho(E_{\mathrm{out}})}\Bigr)^2 \le C_R \gamma .
\]

Next, we consider the band around the diagonal,
\[
 B_\gamma = \Bigl\{\mathbf t \in [-R, R]^k : \max_a t_a - \min_a t_a < \gamma\Bigr\} .
\]
An atom of $\bm\Pi_N^{\ne}$ in $B_\gamma$ sits at a point $(x_{\alpha_1}, \dots, x_{\alpha_k})$ with $\alpha_a \ne \alpha_b$ for some $a, b$, and such a point can occur only on $\mathcal E_\gamma$. By the Cauchy--Schwarz inequality, (a), and the bound on $\Prob(\mathcal E_\gamma)$, we have
\begin{equation}\label{e:extract-collision}
 \Pi_N^{\ne}(B_\gamma) \le \E\bigl[\1_{\mathcal E_\gamma} \bm\Pi_N([-R, R]^k)\bigr] \le \Prob(\mathcal E_\gamma)^{1/2} \E\bigl[\bm\Pi_N([-R, R]^k)^2\bigr]^{1/2} \le C_R \sqrt\gamma .
\end{equation}
Let $\varphi \in C_c(\R^k)$ satisfy $0 \le \varphi \le \1_{B_\gamma}$ and $\varphi = 1$ on $\iota_k([-R + 1, R - 1])$. Then \eqref{e:extract-collision} implies
\[
 \Pi^{\ne}\bigl(\iota_k([-R + 1, R - 1])\bigr) \le \int \varphi \dd \Pi^{\ne} = \lim_N \int \varphi \dd \Pi_N^{\ne} \le C_R \sqrt\gamma .
\]
Letting $\gamma \downarrow 0$, and then $R \to \infty$, we find that $\Pi^{\ne}(\iota_k(\R)) = 0$.

Next, we show that the three limits are invariant under the translations $\mathbf t \mapsto \mathbf t + b\mathbf 1$, where $\mathbf 1 = (1, \dots, 1)$, and $t \mapsto t + b$ for $\Pi^{\mathrm d}$. Let $\bm M_N$ be one of $\bm\Pi_N$, $\bm\Pi_N^{\mathrm d}$, and $\bm\Pi_N^{\ne}$, let $\varphi \ge 0$ be continuous with compact support, and let $\Phi = \bm M_N[\varphi]$, viewed as a function of $H$. By the remarks after \zcref{d:extract-measures}, we have $\Phi_b = \bm M_N[\varphi(\cdot + b\mathbf 1)]$ in the notation of \zcref{l:iface-gaussian}(c). We also have $\E \Phi_0^2 + \E \Phi_b^2 \le C_{\varphi, b}$ uniformly in $N$, by (a). We apply \eqref{e:iface-shift-truncated} with $K = \tau_N^{1/2}$, recalling that $\tau_N = a_N \sigma_N$, and we find
\[
 \bigl| \E \bm M_N[\varphi(\cdot + b\mathbf 1)] - \E \bm M_N[\varphi] \bigr| \le \sqrt{2/\pi} \, \frac{|b|}{\tau_N^{1/2}} + \frac{C_{\varphi, b}}{\tau_N^{1/2}} \longrightarrow 0 , \qquad b \in \R ,
\]
where we used $\tau_N \to \infty$, by \eqref{e:extract-tau}.
By linearity, the same holds for all real $\varphi \in C_c$, and the translation invariance of the limits follows.

We now derive \eqref{e:extract-limits}. The linear map $\mathbf t \mapsto (t_1, \mathbf y)$ has determinant one, and it carries the diagonal translations to translations in the first coordinate. A positive Radon measure on $\R \times \R^{k - 1}$ that is invariant under translations in the first coordinate has the form $\dd t_1 \, \nu(\dd\mathbf y)$ for a unique positive Radon measure $\nu$. (For $\psi \in C_c(\R^{k - 1})$ with $\psi \ge 0$, the Radon measure on $\R$ that integrates $\1_A(t_1)\psi(\mathbf y)$ is translation invariant and hence a multiple $\nu(\psi)$ of Lebesgue measure, and $\psi \mapsto \nu(\psi)$ is a positive linear functional.) The same argument with $k = 1$ shows that $\Pi^{\mathrm d} = c \dd t$. Finally, we have $\nu(\{0\}) = r_k c$, since $(\iota_k)_*(c \dd t) = c \dd t_1 \, \delta_0(\dd \mathbf y)$ and $\Pi^{\ne}$ gives no mass to $\{\mathbf y = 0\}$.

It remains to show that $\nu$ is translation bounded. Let $\mathbf s \in \R^{k - 1}$, and let $A_1 = [0, 1]$ and $A_b = [s_b, s_b + 2]$ for $2 \le b \le k$, so that $\nu(\mathbf s + [0, 1]^{k - 1}) \le \Pi(A_1 \times \dots \times A_k)$. The rectangle is compact, and $P_1 \ge P_1(1)$ on $[-1, 1]$. Using \eqref{e:extract-domination} and H\"older's inequality, we have
\[
 \Pi(A_1 \times \dots \times A_k) \le \limsup_N \Pi_N(A_1 \times \dots \times A_k) \le C_0 \, k! \, P_1(1)^{-k} \limsup_N \sup_{i, u} \bigl\|\ell_{i, N}^1(u)\bigr\|_{L^k}^k ,
\]
where the supremum is over all sites $i$ and all centers $u$ with $|E + u/a_N| \le E_{\mathrm{out}}$. For fixed $\mathbf s$, the midpoints of the intervals $A_b$ are such centers for all sufficiently large $N$ (recall that $|E| \le E_{\mathrm{mid}}$). The right side is bounded independently of $\mathbf s$, by \zcref{l:extract-moments}.

Finally, we prove (c), and we begin with the tails of $\ell_{i, N}^\eps(u)$. We set
\[
 c_1 = \frac{(E_{\mathrm{out}} - E_{\mathrm{mid}})\rho(E_{\mathrm{out}})}{2} ,
\]
so that $|E + t/a_N| \le E_{\mathrm{out}}$ for all $|t| \le c_1N + |u| + 2$ and all sufficiently large $N$. For $R \ge 3$, we define
\[
 T_R = \int_{|x - u| > R} P_\eps(x - u) \, \ell_{i, N}(\dd x) .
\]
The points with $|x - u| > c_1N$ contribute at most
\[
 N \sum_\alpha w_\alpha(i) \frac{\eps}{\pi c_1^2 N^2} = \frac{\eps}{\pi c_1^2 N}
\]
to $T_R$, since $u_\alpha$ is a unit vector.

On the remaining range, we bound $T_R$ as in the tail bound \eqref{e:proc-tail}, with $\ell_{i, N}$ in place of $\Xi^{(n)}$ and the $L^{2k}$ norm in place of the expectation. We cover this range by the unit intervals $u + [m, m + 1)$ with integers $R - 1 \le |m| \le c_1 N + 1$, on which $P_\eps(x - u) \le 4\eps/(\pi m^2)$. In place of the bound on $\E \Xi^{(n)}(I_j)$ used there, we use
\[
 \ell_{i, N}\bigl(u + [m, m + 1)\bigr) \le P_1(1)^{-1} \ell_{i, N}^1(u + m + 1/2)
\]
together with \zcref{l:extract-moments}, which applies at the centers $u + m + 1/2$ by the choice of $c_1$. By Minkowski's inequality, we obtain
\begin{equation}\label{e:extract-tail-bound}
 \|T_R\|_{L^{2k}} \le \sum_{|m| \ge R - 1} \frac{4\eps}{\pi m^2 P_1(1)} \sup_{u'} \bigl\|\ell_{i, N}^1(u')\bigr\|_{L^{2k}} + \frac{\eps}{\pi c_1^2 N} \le C_\eps\Bigl(\frac1R + \frac1N\Bigr) ,
\end{equation}
where the supremum is over centers $u'$ with $|E + u'/a_N| \le E_{\mathrm{out}}$.

Let $\chi_R \in C_c(\R)$ satisfy $0 \le \chi_R \le 1$, $\chi_R = 1$ on $[u - R, u + R]$ and $\supp \chi_R \subset [u - R - 1, u + R + 1]$. We expand each factor as $g_{b, N} = g_{b, N}\chi_R + g_{b, N}(1 - \chi_R)$. The product of the truncated factors is continuous, supported in a compact set that does not depend on $N$, and converges uniformly to $\prod_b g_b(t_b)\chi_R(t_b)$. Its integral against $\Pi_N$ therefore converges, by the vague convergence and (a).

Every other term has at least one factor bounded by $C P_\eps(\cdot - u) \1_{| \cdot - u| > R}$, while the remaining factors are bounded by $C P_\eps(\cdot - u)$. By \eqref{e:extract-domination} and H\"older's inequality, the integral of its modulus against $\Pi_N$ is at most
\[
 C^k C_0 \, k! \, \max_{a} \|T_R(i_a)\|_{L^k} \, \max_a \bigl\|\ell^\eps_{i_a, N}(u)\bigr\|_{L^k}^{k - 1} \le C' \Bigl(\frac1R + \frac1N\Bigr) ,
\]
where $T_R(i)$ denotes $T_R$ at the site $i$, and we used \eqref{e:extract-tail-bound} and \zcref{l:extract-moments}. The same bound $CR^{-1}$ holds for the limit $\Pi$. Indeed, for every nonnegative lower semicontinuous function $f$ on $\R^k$, vague convergence implies
\[
 \int f \dd\Pi \le \liminf_N \int f \dd\Pi_N .
\] Letting $N \to \infty$, and then $R \to \infty$, we obtain \eqref{e:extract-tail}. The measures $\Pi_N^{\ne}$ and $r_k(\iota_k)_*\Pi_N^{\mathrm d}$ are bounded by $\Pi_N$, so the same argument applies to them.
\end{proof}

\section{The extraction theorem}\label{s:extract-theorem}

We now identify the diagonal density from the residue of the source limits. For $\mathbf y = (y_2, \dots, y_k) \in \R^{k - 1}$, we set $y_1 = 0$ and define
\begin{equation}\label{e:extract-overlap}
 \mathsf P_k(\mathbf y) = \int_\R \prod_{b = 1}^k P_1(t + y_b) \dd t ,
 \qquad
 \varkappa_{k, r} = r (2\pi)^{k - 1} \mathsf P_k(0) , \quad r > 0 .
\end{equation}
For $k = 1$, we set $\mathsf P_1 = 1$, so that $\varkappa_{1, r} = r$. The beta integral $\int_\R (1 + t^2)^{-k} \dd t = \sqrt\pi\, \Gamma(k - 1/2)/\Gamma(k)$ gives
\begin{equation}\label{e:extract-constant}
 \mathsf P_k(0) = \frac{(2k - 3)!!}{2^{k - 1} \pi^{k - 1} (k - 1)!} ,
 \qquad
 \varkappa_{k, r} = \frac{r (2k - 3)!!}{(k - 1)!} ,
\end{equation}
with the convention $(-1)!! = 1$. For example, $\varkappa_{2, 1} = 1$ and $\varkappa_{k, k!} = k(2k - 3)!!$.

\begin{theorem}\label{t:extract-main}
Let $k \ge 1$ and $r_k > 0$. For each $N$, let $|E| \le E_{\mathrm{mid}}$, let $i_1, \dots, i_k$ be sites, and let $\bm\Pi_N$ be an eigenvector-weighted moment measure of order $k$ that is dominated at $i_1, \dots, i_k$ with a constant $C_0$ independent of $N$. Suppose that there exist a function $\mathfrak f \colon (0, \infty) \to \R$ and a constant $c_* \ge 0$ such that for all $\eps > 0$,
\begin{equation}\label{e:extract-source}
 \int_{\R^k} \prod_{b = 1}^k P_\eps(t_b) \, \Pi_N(\dd\mathbf t) \longrightarrow \mathfrak f(2\pi\eps) ,
 \qquad
 \lim_{z \downarrow 0} z^{k - 1} \mathfrak f(z) = \varkappa_{k, r_k} c_* .
\end{equation}
Then $\Pi_N^{\mathrm d} \to c_* \dd u$ vaguely, and the densities of $\Pi_N^{\mathrm d}$ converge to $c_*$ locally uniformly.
\end{theorem}

The matrix limit in \eqref{e:extract-source} is used only at fixed positive damping, which is the form in which \zcref{t:interface} provides it. When $\bm\Pi_N$ is a tensor product of the measures $\ell_{i, N}$, the left side of \eqref{e:extract-source} is an expected product of local densities, by \eqref{e:extract-smoothing}.

\begin{proof}
By \zcref{l:extract-limits}(a), it suffices to show that $\Pi^{\mathrm d} = c_* \dd u$ for every vague limit point $\Pi^{\mathrm d}$ of $\Pi_N^{\mathrm d}$. Passing to a further subsequence, we may assume that $\Pi_N$, $\Pi_N^{\mathrm d}$, and $\Pi_N^{\ne}$ converge vaguely along it, and we let $\Pi^{\mathrm d} = c \dd t$ and $\nu$ be as in \zcref{l:extract-limits}(b). Applying \zcref{l:extract-limits}(c) with $g_{b, N} = g_b = P_\eps$ and using \eqref{e:extract-limits}, we find that for all $\eps > 0$,
\[
 \mathfrak f(2\pi\eps) = \int_{\R^{k - 1}} \int_\R \prod_{b = 1}^k P_\eps(t_1 + y_b) \dd t_1 \, \nu(\dd\mathbf y) = \eps^{1 - k} \int_{\R^{k - 1}} \mathsf P_k(\mathbf y/\eps) \, \nu(\dd\mathbf y) ,
\]
where in the second step we used $P_\eps(x) = \eps^{-1} P_1(x/\eps)$ and substituted $t_1 = \eps t$. For $k = 1$, this reads $\mathfrak f(2\pi\eps) = r_1 c$, and \eqref{e:extract-source} implies that $c = c_*$. We assume $k \ge 2$ from now on.

To let $\eps \downarrow 0$, we need three properties of $\mathsf P_k$. First, we insert the representation
\[
 P_1(t) = \frac1\pi \int_0^\infty e^{-s(1 + t^2)} \dd s
\]
into \eqref{e:extract-overlap} and compute the Gaussian integral in $t$, which gives
\[
 \mathsf P_k(\mathbf y) = \pi^{1/2 - k} \int_{(0, \infty)^k} \frac{e^{-|\mathbf s|}}{\sqrt{|\mathbf s|}} \exp\Bigl(-\frac{1}{|\mathbf s|} \sum_{1 \le a < b \le k} s_a s_b (y_a - y_b)^2\Bigr) \dd\mathbf s ,
 \qquad |\mathbf s| = \sum_{b = 1}^k s_b .
\]
It follows that $\mathsf P_k(v\mathbf y) \le \mathsf P_k(\mathbf y)$ for $v \ge 1$, and, by dominated convergence, that $\mathsf P_k(v\mathbf y) \to 0$ as $v \to \infty$ for $\mathbf y \ne 0$. Second, integrating first over $y_2, \dots, y_k$ and using that $P_1$ is a probability density, we find
\[
 \int_{\R^{k - 1}} \mathsf P_k(\mathbf y) \dd\mathbf y = 1 .
\]
Third, we have $|P_1'| \le P_1$, and hence $|\partial_{y_b} \mathsf P_k| \le \mathsf P_k$ for $2 \le b \le k$. The third property implies that on every unit cube, the supremum of $\mathsf P_k$ is bounded by $e^{k - 1}$ times its infimum. Together with the second property, this shows that the suprema of $\mathsf P_k$ over the cubes $\mathbf s + [0, 1)^{k - 1}$, $\mathbf s \in \Z^{k - 1}$, have sum at most $e^{k - 1}$.

Since $\nu$ is translation bounded, the last statement implies that $\mathsf P_k$ is $\nu$-integrable, with
\[
 \int_{\R^{k - 1}} \mathsf P_k \dd\nu \le e^{k - 1} \sup_{\mathbf s \in \R^{k - 1}} \nu\bigl(\mathbf s + [0, 1]^{k - 1}\bigr) .
\] The first property shows that $\mathsf P_k$ dominates $\mathsf P_k(\cdot /\eps)$ for $\eps \le 1$. Using dominated convergence, we obtain
\[
 \lim_{z \downarrow 0} z^{k - 1} \mathfrak f(z) = (2\pi)^{k - 1} \lim_{\eps \downarrow 0} \int_{\R^{k - 1}} \mathsf P_k(\mathbf y/\eps) \, \nu(\dd\mathbf y) = (2\pi)^{k - 1} \mathsf P_k(0) \nu(\{0\}) = \varkappa_{k, r_k} c ,
\]
where we used \eqref{e:extract-limits} in the last step. Comparing with \eqref{e:extract-source}, we find $c = c_*$. For $k = 2$, we have $\mathsf P_2 = P_2$, and this limit is \zcref{l:tools-poisson}(c) with $a = 2\eps$.

It remains to prove the convergence of densities. We have $\E \bm\Pi_N^{\mathrm d}(\R) \le r_k^{-1} C_0 k! N^k$, so \zcref{l:extract-gaussian} applies to $\bm\Pi_N^{\mathrm d}$, and the measure $\Pi_N^{\mathrm d}$ has the density $m_N * \mathsf n_{\tau_N}$ for a finite positive measure $m_N$. Since $\tau_N \to \infty$ by \eqref{e:extract-tau}, and since $\Pi_N^{\mathrm d} \to c_* \dd u$ vaguely, we conclude from \zcref{l:extract-mixture} that the densities converge to $c_*$ locally uniformly.
\end{proof}

\begin{remark}\label{r:extract-uniform}
Since all parameters in \zcref{t:extract-main} may depend on $N$, the theorem implies uniform statements. Suppose that for each $N$ the parameters (the energy, $N/W^2$, the sites, and any further parameters) range over a set $\Theta_N$, and that $c_*(\theta)$ is a bounded function of the parameters. Suppose further that every sequence $\theta_N \in \Theta_N$ has a subsequence along which the hypotheses of \zcref{t:extract-main} hold, for some $\mathfrak f$ and some $c_*$ such that $c_*(\theta_N) \to c_*$. Let $f_\theta$ denote the density of $\Pi_N^{\mathrm d}$ at the parameter $\theta$. Then for all $R > 0$,
\[
 \sup_{\theta \in \Theta_N} \sup_{|u| \le R} |f_\theta(u) - c_*(\theta)| \longrightarrow 0 .
\]
Indeed, otherwise there exist $\delta_0 > 0$ and parameters $\theta_N \in \Theta_N$ with $\sup_{|u| \le R} |f_{\theta_N}(u) - c_*(\theta_N)| \ge \delta_0$ for infinitely many $N$, and the theorem, applied along a suitable subsequence, yields a contradiction.
\end{remark}

\section{Densities and arbitrarily small windows}\label{s:extract-windows}

The case $k = 1$ of \zcref{t:extract-main} normalizes the local spectral measures.

\begin{corollary}\label{c:extract-onepoint}
For each $N$, let $|E| \le E_{\mathrm{mid}}$ and let $i$ be a site. If $\E \ell_{i, N}^\eps(0) \to 1$ for all $\eps > 0$, then the densities of $\E \ell_{i, N}$ converge to one locally uniformly.
\end{corollary}

\begin{proof}
We apply \zcref{t:extract-main} with $k = 1$, $\bm\Pi_N = \ell_{i, N}$, $r_1 = 1$, $\mathfrak f = 1$, and $c_* = 1$. Then $\bm\Pi_N^{\mathrm d} = \ell_{i, N}$ and $\bm\Pi_N^{\ne} = 0$, the domination holds with $C_0 = 1$, and the source limit is the hypothesis, by \eqref{e:extract-smoothing}.
\end{proof}

We now pass from densities to energy windows. Let $\chi \ge 0$ be an integrable function with compact support and $\int \chi > 0$; the window $\phi$ of \zcref{d:selection} is an example. Let $k \ge 1$, and let $F_\alpha = F_{\alpha, N} \ge 0$ be bounded measurable functions of $u_\alpha u_\alpha^*$. For a physical energy $e$, we set $a_N(e) = N\rho(e)$, and we let $f_{N, e}$ denote the density of the measure
\begin{equation}\label{e:extract-unfolded-at-e}
 N^k \E \sum_\alpha F_\alpha \, \delta_{a_N(e)(\lambda_\alpha - e)} ,
\end{equation}
which exists by \zcref{l:extract-gaussian}, applied with the energy $e$ in place of $E$.

\begin{corollary}
Let\label{c:extract-windows} $k$, $F_\alpha$, and $f_{N, e}$ be as above, and let $\bar c_N$ be functions on $[-E_{\mathrm{mid}}, E_{\mathrm{mid}}]$ that are bounded and equicontinuous, uniformly in $N$. Suppose that
\[
 \sup_{|e| \le E_{\mathrm{mid}}} |f_{N, e}(0) - \bar c_N(e)| \longrightarrow 0 .
\]
Then for every sequence $\bar r_N \downarrow 0$, uniformly for $|E| \le E_*$ and $0 < r \le \bar r_N$,
\begin{equation}\label{e:extract-window}
 N^k \frac{\E \sum_\alpha F_\alpha \, \chi((\lambda_\alpha - E)/r)}{\E \sum_\alpha \chi((\lambda_\alpha - E)/r)} - \bar c_N(E) \longrightarrow 0 .
\end{equation}
Let $i = i(N)$ be sites, and suppose in addition that the densities $g_{N, e}$ of the measures $N \E \sum_\alpha w_\alpha(i) \delta_{a_N(e)(\lambda_\alpha - e)}$ satisfy $\sup_{|e| \le E_{\mathrm{mid}}} |g_{N, e}(0) - 1| \to 0$. Then, uniformly in the same sense,
\begin{equation}\label{e:extract-rooted-window}
 N^{k - 1} \frac{\E \sum_\alpha F_\alpha \, \chi((\lambda_\alpha - E)/r)}{\E \sum_\alpha w_\alpha(i) \chi((\lambda_\alpha - E)/r)} - \bar c_N(E) \longrightarrow 0 .
\end{equation}
\end{corollary}

There is no lower bound on $r$, so the ratios in \eqref{e:extract-window} and \eqref{e:extract-rooted-window} are controlled also for windows that typically contain no eigenvalue.

\begin{proof}
The measure $N^k \E \sum_\alpha F_\alpha \delta_{\lambda_\alpha}$ has a density $m_N$ in the physical variable, by \zcref{l:extract-gaussian}. The change of variables $u = a_N(e)(\lambda - e)$ gives
\[
 m_N(e) = a_N(e) f_{N, e}(0) = N\rho(e) f_{N, e}(0)
\]
for all $e$. Similarly, the measure $\E \sum_\alpha w_\alpha(i) \delta_{\lambda_\alpha}$ has the density $\rho(e) g_{N, e}(0)$. Recall from \zcref{l:iface-density} that $\E \sum_\alpha \delta_{\lambda_\alpha}$ has the density $N\rho_{N, W}(e)$, and that $\rho_{N, W}(e) = \rho(e)(1 + o(1))$, uniformly for $|e| \le E_{\mathrm{mid}}$.

Let $\supp\chi \subset [-R_\chi, R_\chi]$. For $|E| \le E_*$ and $r \le \bar r_N$, all energies $e$ with $\chi((e - E)/r) \ne 0$ satisfy $|e - E| \le R_\chi \bar r_N$, and in particular $|e| \le E_{\mathrm{mid}}$ for $N$ large. For such $e$, the hypothesis and the equicontinuity of $\bar c_N$ imply that $f_{N, e}(0) = \bar c_N(E) + o(1)$, uniformly. We obtain
\[
 N^k \frac{\E \sum_\alpha F_\alpha \chi((\lambda_\alpha - E)/r)}{\E \sum_\alpha \chi((\lambda_\alpha - E)/r)}
 = \frac{\int \rho(e) f_{N, e}(0) \chi((e - E)/r) \dd e}{\int \rho_{N, W}(e) \chi((e - E)/r) \dd e}
 = \frac{\bar c_N(E) + o(1)}{1 + o(1)} ,
\]
where we used that
\[
 \int \rho(e)\chi((e - E)/r) \dd e \ge \rho(E_{\mathrm{mid}}) \, r \int\chi > 0 .
\]
Since $\bar c_N$ is bounded, \eqref{e:extract-window} follows. The proof of \eqref{e:extract-rooted-window} is the same, with
\[
\begin{gathered}
 N^{k - 1} \E \sum_\alpha F_\alpha \chi\Bigl(\frac{\lambda_\alpha - E}{r}\Bigr) = \int \rho(e) f_{N, e}(0) \chi\Bigl(\frac{e - E}{r}\Bigr) \dd e , \\
 \E \sum_\alpha w_\alpha(i) \chi\Bigl(\frac{\lambda_\alpha - E}{r}\Bigr) = \int \rho(e) g_{N, e}(0) \chi\Bigl(\frac{e - E}{r}\Bigr) \dd e
\end{gathered}
\]
in place of the identities used above.
\end{proof}

In the applications, we verify the hypothesis of \zcref{c:extract-windows} with \zcref{t:extract-main} and \zcref{r:extract-uniform}. For each energy $e$, the measure \eqref{e:extract-unfolded-at-e} is the expected diagonal part, unfolded at $e$, of an eigenvector-weighted moment measure. Suppose that the hypotheses of \zcref{t:extract-main} hold along all sequences of energies $e = e_N$ with $|e_N| \le E_{\mathrm{mid}}$, with targets $c_*$ such that $\bar c_N(e_N) - c_* \to 0$. Then \zcref{r:extract-uniform} implies that $\sup_{|e| \le E_{\mathrm{mid}}} |f_{N, e}(0) - \bar c_N(e)| \to 0$.

\chapter{The noncompact boundary and Brownian functionals}\label{s:residue}

In this section, we let the damping $z$ of the sigma-model kernels tend to zero. There are two main results. \zcref[S]{t:res-scalar} states that $z K_X(x, y; z)/2 \to \mathcal C_X(x, y)$, and \zcref{l:res-permanent} states that $z^{k - 1} \mathfrak p^{X, z}_k \to k (2k - 3)!! \, M_k^X$ for the permanent pairings $\mathfrak p^{X, z}_k$ of \zcref{d:res-chain}. In \zcref{s:intensity,s:coarse}, these limits identify the eigenvector moments through the extraction theorem \zcref{t:extract-main}, which converts the coefficient of $z^{1 - k}$ at small damping into the density of the diagonal part of a moment measure.

The heuristic is explained in \zcref{s:ov-eigenvectors}, around \eqref{e:ov-gbm}, and we recall it briefly. For small $z$, the killing rate $z d = z(B - F)$ is negligible unless $B$ is of order $1/z$. On this scale, the radial part of the singlet diffusion is a geometric Brownian motion, killed at a rate proportional to its value, and the coordinate $F$ and the angular and anticommuting variables decouple. The identity \eqref{e:ov-laplace} then turns the Laplace transforms of the exponential functional of this geometric Brownian motion into the moment densities $M_k^X$ of \zcref{d:brownian}.

In the physics literature, the same scaling appears in the computation of eigenfunction statistics from the one-dimensional sigma model. As the level broadening tends to zero, the noncompact radial variable is the one that survives, in the scaling form of \cite[(3.9)]{mirlin2000statistics}, and the resulting transfer equation $\partial_\tau W = (z^2 \partial_z^2 - z) W$ of \cite[(3.22)--(3.23)]{mirlin2000statistics} is the backward equation of the killed geometric Brownian motion above; see also \cite{fyodorov1994statistical}. Its stationary solution $2 \sqrt z K_1(2 \sqrt z)$, which goes back to Efetov and Larkin \cite[(55)]{efetov1983kinetics}, is the function $\Upsilon$ of \eqref{e:res-T} below. In this section, we make the passage to this scaling limit rigorous, including the corner of $D$ and, for the permanent pairings, all anticommuting variables. The main difficulty is the second point, and we treat it with a coupling argument in \zcref{s:res-permanent}.

We now outline the section. In \zcref{s:res-diffusions}, we recall the radial and the singlet diffusions of \zcref{s:sigma-scalar}. \zcref[S]{s:res-scaling} introduces the scaled coordinates and the limiting semigroups, and \zcref{s:res-hierarchy} writes all moment densities $M_k^X$ in terms of these semigroups. \zcref[S]{s:res-envelope} proves a tail bound, and \zcref{s:res-scalar} proves \zcref{t:res-scalar}. Finally, \zcref{s:res-chart,s:res-permanent} treat the permanent pairings, for which we need the complete rank-one sigma model in polar coordinates.

\paragraph{Conventions.} Throughout this section, $z > 0$ is real unless stated otherwise, and we set
\[
 \hat z = \frac zX .
\]
We fix $0 < X_- \le X_+ < \infty$ and $\delta \in (0, 1/2]$. Constants $C$ may depend on $X_\pm$ and $\delta$, and on the order $k$ where it appears, and they may change from line to line. We let $D^\circ = (1, \infty) \times (-1, 1)$ denote the interior of $D$.

\section{The radial and the singlet diffusions}\label{s:res-diffusions}

Recall from \zcref{d:kernels} the domain $D$, the function $d = B - F$, the operator $\Delta_D$, the diffusion with generator $X \Delta_D$, which \zcref{s:sigma-scalar} calls the radial diffusion, the semigroup $e^{t (X \Delta_D - z d)}$, and the singlet state $\Psi^{X, z}_t$. Recall from \zcref{s:sigma-scalar} that the coordinates of the radial diffusion are independent diffusions whose finite endpoints are entrance boundaries, so that the radial diffusion started in $D^\circ$ stays in $D^\circ$, and that they solve the stochastic differential equations \eqref{e:res-flat-sde}. Recall also the singlet diffusion of \zcref{l:res-singlet}, which is obtained from the radial diffusion by the Doob transform with the function $1/d$ and is stopped at the corner at its corner time $\tau_{\mathrm c}$. It solves \eqref{e:res-singlet-sde} before $\tau_{\mathrm c}$, and its law is given by the Doob identity \eqref{e:res-doob}. By \eqref{e:res-singlet-fk}, the singlet state is the expectation of its survival factor. All starting points below lie in $D^\circ$.

As in \zcref{s:sigma-scalar}, we let $(\tilde B_t, \tilde F_t)$ and $(B_t, F_t)$ denote the radial and the singlet diffusions, driven by the Brownian motions $\beta^1$, $\beta^2$ and $\beta^{\mathrm s, 1}$, $\beta^{\mathrm s, 2}$ of \eqref{e:res-flat-sde} and \eqref{e:res-singlet-sde}; a pair $(B, F)$ without a time index is a point of $D$. We will use the identity \eqref{e:res-mobius}. The holomorphy and the absolute convergence of the kernels of \zcref{d:kernels} are proved in \zcref{l:sigma-scalar}\ref{i:sigma-scalar-kernels}, where the singlet state is estimated through \zcref{l:res-singlet}(c).

\section{The boundary at infinity}\label{s:res-scaling}

\subsection{Scaled coordinates}

The parameters $X$ and $z$ enter the objects of \zcref{d:kernels} only through $\hat z = z/X$ and the time $Xt$. Indeed, $(\tilde B_{t/X}, \tilde F_{t/X})_{t \ge 0}$ is the radial diffusion with $X = 1$. Using the definition in \zcref{d:kernels}, we find
\[
 e^{t (X \Delta_D - z d)} = e^{Xt (\Delta_D - \hat z d)} , \qquad \Psi^{X, z}_t = \Psi^{1, \hat z}_{Xt} ,
\]
where the second identity follows from the first and \eqref{e:intro-singlet}. From now on, we work with $X = 1$ and the damping $\hat z$, and we use the scaled radial coordinate and the scaled domain
\[
 q = \hat z B , \qquad D_{\hat z} = [\hat z, \infty) \times [-1, 1] ,
\]
and a time $s$ in the scaled variables corresponds to the time $t = s/X$ in \zcref{d:kernels}.

Let $(\tilde B_s, \tilde F_s)$ and $(B_s, F_s)$ be the radial and the singlet diffusions with $X = 1$, started at $(q/\hat z, F)$ with $(q, F) \in (\hat z, \infty) \times (-1, 1)$, and let $\E$ denote the expectation with respect to their laws. We define the \emph{scaled radial diffusion} and the \emph{scaled singlet diffusion} by
\[
 (\tilde q_s, \tilde F_s) = (\hat z \tilde B_s, \tilde F_s) , \qquad
 (q_s, F_s) = (\hat z B_s, F_s) , \qquad s \ge 0 .
\]
Let $\tilde\beta = \beta^1$ and $\beta = \beta^{\mathrm s, 1}$ denote the Brownian motions that drive their first coordinates. We write $\tau_{\mathrm c}$ for the corner time of the singlet. By \eqref{e:res-flat-sde} and \eqref{e:res-singlet-sde},
\begin{equation}\label{e:res-scaled-sde}
\begin{aligned}
 \dd \tilde q_s &= 2 \tilde q_s \dd s + \big( 2 (\tilde q_s^2 - \hat z^2) \big)^{1/2} \dd \tilde\beta_s , \\
 \dd q_s &= 2 \hat z \, \frac{\hat z - q_s F_s}{q_s - \hat z F_s} \dd s + \big( 2 (q_s^2 - \hat z^2) \big)^{1/2} \dd \beta_s , \qquad s < \tau_{\mathrm c} ,
\end{aligned}
\end{equation}
where we used $(1 - BF)/(B - F) = (\hat z - qF)/(q - \hat z F)$. The killing integral becomes
\[
 \hat z \int_0^s d(B_u, F_u) \dd u = \int_0^s (q_u - \hat z F_u) \dd u ,
\]
and the corner corresponds to $(q, F) = (\hat z, 1)$, where $q - \hat z F = 0$. For $s \ge 0$, $(q, F) \in (\hat z, \infty) \times (-1, 1)$, and bounded measurable functions $f$ on $D_{\hat z}$, we define
\begin{equation}\label{e:res-scaled-states}
\begin{gathered}
 \Psi^{(\hat z)}_s(q, F) = \E \exp\Big( -\int_0^s (q_u - \hat z F_u) \dd u \Big) , \\
 \big( \widetilde{\mathcal T}^{(\hat z)}_s f \big)(q, F) = \E \Big[ f(\tilde q_s, \tilde F_s) \exp\Big( -\int_0^s (\tilde q_u - \hat z \tilde F_u) \dd u \Big) \Big] .
\end{gathered}
\end{equation}
Using \zcref{l:res-singlet}(c) and the definition of the radial semigroup, we obtain the exact rescaling
\begin{equation}\label{e:res-rescaling}
 \Psi^{X, z}_t(B, F) = \Psi^{(\hat z)}_{Xt}(\hat z B, F) , \qquad
 \big( e^{t (X \Delta_D - z d)} f \big)(B, F) = \big( \widetilde{\mathcal T}^{(\hat z)}_{Xt} f_{\hat z} \big)(\hat z B, F) ,
\end{equation}
where $f_{\hat z}(q, F) = f(q/\hat z, F)$. In particular, $0 \le \Psi^{(\hat z)}_s \le 1$.

The coefficients of \eqref{e:res-scaled-sde} are close to those of geometric Brownian motion. Indeed, \eqref{e:res-mobius} implies that, for $q \ge \hat z$ and $F \in [-1, 1]$,
\begin{equation}\label{e:res-coefficients}
 \Big| 2 \hat z \, \frac{\hat z - qF}{q - \hat z F} \Big| \le 2 \hat z , \qquad
 0 \le \sqrt 2 \, q - \big( 2 (q^2 - \hat z^2) \big)^{1/2} \le \sqrt 2 \, \hat z ,
\end{equation}
where for the second bound we used
\[
 q - (q^2 - \hat z^2)^{1/2} = \frac{\hat z^2}{q + (q^2 - \hat z^2)^{1/2}} \le \hat z .
\]
Formally setting $\hat z = 0$ in \eqref{e:res-scaled-sde}, we obtain the geometric Brownian motions $\dd q^0_s = \sqrt 2 \, q^0_s \dd \beta_s$ and $\dd \tilde q^0_s = 2 \tilde q^0_s \dd s + \sqrt 2 \, \tilde q^0_s \dd \tilde\beta_s$, killed at the rates $q^0_s$ and $\tilde q^0_s$. We now introduce the corresponding semigroups.

\subsection{The limiting semigroups}

We extend the definition of $g_X$ in \zcref{d:brownian} to all times. For a standard Brownian motion $\beta = (\beta_u)_{u \ge 0}$, we set
\[
 g_1(u) = \sqrt 2 \, \beta_u - u , \qquad A_s = \int_0^s e^{g_1(u)} \dd u , \qquad u, s \ge 0 .
\]
Then $q^0_s = q e^{g_1(s)}$ and $\tilde q^0_s = q e^{g_1(s) + 2s}$ solve the equations above, with $\tilde\beta$ in place of $\beta$ in the second case. For $s \ge 0$, $q > 0$, and measurable functions $f \ge 0$ on $(0, \infty)$, we define
\begin{equation}\label{e:res-T}
 \mathcal T_s f(q) = \E \big[ f(q e^{g_1(s)}) e^{-q A_s} \big] , \qquad
 \Upsilon_s = \mathcal T_s 1 , \qquad
 \Upsilon(q) = 2 \sqrt q \, K_1(2 \sqrt q) ,
\end{equation}
where $K_1$ is the modified Bessel function. The function $\Upsilon_s(q) = \E e^{-q A_s}$ is the Laplace transform of $A_s$, and $\mathcal T_s$ is the semigroup of the geometric Brownian motion $q^0$, killed at the rate $q^0$. We will see in \zcref{l:coarse-side} that $\Upsilon$ is the limit of $\Upsilon_s$ as $s \to \infty$. We also define the differential operator $\mathscr L = -\partial_q (q^2 \partial_q) + q$ on $C_c^\infty((0, \infty))$, and the unitary map $\mathcal U \colon L^2((0, \infty), \dd q) \to L^2(\R, \dd y)$ by $(\mathcal U f)(y) = e^{y/2} f(e^y)$.

\begin{lemma}\label{l:res-limit-semigroups}
\begin{enumerate}[label=(\alph*)]
\item For all $s \ge 0$ and all measurable $f, f' \ge 0$ on $(0, \infty)$,
\[
 \int_0^\infty q^{-2} f'(q) \, \mathcal T_s f(q) \dd q = \int_0^\infty q^{-2} f(q) \, \mathcal T_s f'(q) \dd q .
\]
\item The operator $\mathscr L$ is essentially self-adjoint on $C_c^\infty((0, \infty))$ in $L^2((0, \infty), \dd q)$. We also write $\mathscr L$ for its closure. It satisfies $\mathscr L \ge 1/4$, and $\mathcal U \mathscr L \mathcal U^{-1}$ is the closure of $-\partial_y^2 + e^y + 1/4$ on $C_c^\infty(\R)$.
\item For all $s \ge 0$ and $f \in L^2((0, \infty), \dd q)$, and for almost every $q > 0$,
\begin{equation}\label{e:res-flat-limit}
 (e^{-s \mathscr L} f)(q) = \E \Big[ f(q e^{g_1(s) + 2s}) \exp\Big( -q \int_0^s e^{g_1(u) + 2u} \dd u \Big) \Big] .
\end{equation}
For measurable $f \ge 0$, we use the right side of \eqref{e:res-flat-limit} as the definition of $(e^{-s \mathscr L} f)(q)$ for every $q > 0$.
\item For all $s \ge 0$, $q > 0$, and measurable $f \ge 0$,
\begin{equation}\label{e:res-h-transform}
 \mathcal T_s(q f)(q) = q \, (e^{-s \mathscr L} f)(q) ,
\end{equation}
where $q f$ denotes the function $q \mapsto q f(q)$.
\end{enumerate}
\end{lemma}

The first statement is the symmetry of $\mathcal T_s$ with respect to the speed measure $q^{-2} \dd q$ of $q^0$. The last is the Doob transform of $\mathcal T_s$ by the function $q$, which is harmonic for the generator $q^2 \partial_q^2$ of $q^0$. Under this transform, the driftless geometric Brownian motion $q^0$ becomes the geometric Brownian motion $\tilde q^0$ with generator $q^2 \partial_q^2 + 2q \partial_q$.

\begin{proof}
We begin with (a). Fix a path of $\beta$ on $[0, s]$, and substitute $q = r e^{-g_1(s)}$ in the left side, for which
\[
 q^{-2} \dd q = r^{-2} e^{g_1(s)} \dd r , \qquad q A_s = r \int_0^s e^{g_1(u) - g_1(s)} \dd u .
\]
Tonelli's theorem yields
\[
 \int_0^\infty q^{-2} f'(q) \, \mathcal T_s f(q) \dd q
 = \E \int_0^\infty r^{-2} f(r) \, e^{g_1(s)} f'(r e^{-g_1(s)}) \exp\Big( -r \int_0^s e^{g_1(u) - g_1(s)} \dd u \Big) \dd r .
\]

We now reverse time. The processes
\[
 \hat\beta_u = \beta_s - \beta_{s - u} , \qquad \hat g(u) = \sqrt 2 \, \hat\beta_u - u = g_1(s) - g_1(s - u) , \qquad u \in [0, s] ,
\]
are a standard Brownian motion and a Brownian motion with drift $-1$. In particular,
\[
 g_1(s) = \hat g(s) , \qquad \int_0^s e^{g_1(u) - g_1(s)} \dd u = \int_0^s e^{-\hat g(v)} \dd v .
\]
Next, by the Cameron--Martin theorem \cite{revuz1999continuous}, the variable
\[
 e^{\hat g(s)} = \exp \big( \sqrt 2 \, \hat\beta_s - s \big)
\]
is the density of a measure under which $\hat\beta_u - \sqrt 2 \, u$, $u \le s$, is a standard Brownian motion. Under this measure,
\[
 -\hat g(u) = -\sqrt 2 \big( \hat\beta_u - \sqrt 2 \, u \big) - u
\]
has the law of $g_1$, by the symmetry $\beta \mapsto -\beta$. We obtain
\[
 \int_0^\infty q^{-2} f'(q) \, \mathcal T_s f(q) \dd q = \E \int_0^\infty r^{-2} f(r) f'(r e^{g_1(s)}) e^{-r A_s} \dd r ,
\]
which is the right side of (a).

For (d), we use the Cameron--Martin theorem directly. Under the measure with density $e^{g_1(s)}$, the process
\[
 \beta'_u = \beta_u - \sqrt 2 \, u , \qquad u \le s ,
\]
is a standard Brownian motion, and $g_1(u) = \sqrt 2 \, \beta'_u + u$. This yields
\[
 \mathcal T_s(q f)(q) = q \, \E \big[ e^{g_1(s)} f(q e^{g_1(s)}) e^{-q A_s} \big]
 = q \, \E \Big[ f(q e^{\sqrt 2 \beta'_s + s}) \exp\Big( -q \int_0^s e^{\sqrt 2 \beta'_u + u} \dd u \Big) \Big] ,
\]
and
\[
 \sqrt 2 \, \beta'_u + u = g_1(u) + 2u ,
\]
with $g_1$ built from $\beta'$. This is \eqref{e:res-h-transform}, with the right side of \eqref{e:res-flat-limit} as the definition of $e^{-s \mathscr L} f$.

We now prove (b). The map $\mathcal U$ is unitary, since the substitution $q = e^y$ gives
\[
 \int_\R |e^{y/2} f(e^y)|^2 \dd y = \int_0^\infty |f(q)|^2 \dd q ,
\]
and $\mathcal U$ maps $C_c^\infty((0, \infty))$ onto $C_c^\infty(\R)$. Let $f \in C_c^\infty((0, \infty))$ and $v = \mathcal U f$. The operator $q \partial_q$ corresponds to $\partial_y$, and
\[
 f(e^y) = e^{-y/2} v(y) , \qquad -\partial_q(q^2 \partial_q) = -(q \partial_q)^2 - q \partial_q .
\]
A direct computation gives
\[
 (\mathcal U \mathscr L f)(y) = -v''(y) + \big( e^y + \tfrac14 \big) v(y) .
\]
The operator $-\partial_y^2 + V$ with a nonnegative smooth potential $V$ is essentially self-adjoint on $C_c^\infty(\R)$ \cite{reed1975methods}, and the lower bound follows from
\[
 \int_\R \big( |v'|^2 + (e^y + \tfrac14) |v|^2 \big) \dd y \ge \tfrac14 \|v\|^2 .
\]
Since $\mathcal U$ is unitary, (b) follows.

Finally, we prove (c). Let $\mathscr H$ denote the closure of $-\partial_y^2 + e^y + 1/4$. The potential is continuous and bounded below, and the Feynman--Kac formula \cite{simon2005functional} states that, for $v \in L^2(\R)$ and almost every $y$,
\[
 (e^{-s \mathscr H} v)(y) = e^{-s/4} \, \E \Big[ v(y + \sqrt 2 \, \beta_s) \exp\Big( -\int_0^s e^{y + \sqrt 2 \beta_u} \dd u \Big) \Big] ,
\]
where we used that $\sqrt 2 \, \beta$ has generator $\partial_y^2$. With $v = \mathcal U f$ and $y = \log q$, we find
\[
 (\mathcal U^{-1} e^{-s \mathscr H} \mathcal U f)(q) = \E \Big[ e^{\beta_s/\sqrt 2 - s/4} f(q e^{\sqrt 2 \beta_s}) \exp\Big( -q \int_0^s e^{\sqrt 2 \beta_u} \dd u \Big) \Big] .
\]
Under the measure with density $e^{\beta_s/\sqrt 2 - s/4}$, the Cameron--Martin theorem shows that $\beta'_u = \beta_u - u/\sqrt 2$ is a standard Brownian motion, and
\[
 \sqrt 2 \, \beta_u = \sqrt 2 \, \beta'_u + u = g_1(u) + 2u ,
\]
with $g_1$ built from $\beta'$. By (b), we have
\[
 e^{-s \mathscr L} = \mathcal U^{-1} e^{-s \mathscr H} \mathcal U ,
\]
and we obtain \eqref{e:res-flat-limit}.
\end{proof}

\section{The moment densities as Brownian functionals}\label{s:res-hierarchy}

We now write all moment densities $M_k^X$ of \zcref{d:brownian} in terms of the semigroups of \zcref{l:res-limit-semigroups}. For $k = 2$, this is the identity behind \zcref{t:res-scalar}. For general $k$, it will be used in \zcref{l:res-permanent} and in the long-wire limit of \zcref{s:coarse}.

\begin{lemma}\label{l:res-hierarchy}
Let $k \ge 2$, $X > 0$, and $0 \le x_1 \le \dots \le x_k \le 1$. Set $s_0 = X x_1$, $s_j = X (x_{j + 1} - x_j)$ for $1 \le j \le k - 1$, and $s_k = X (1 - x_k)$. Then
\begin{align}
 \frac{(k - 2)!}{X^{k - 1}} M_k^X(x_1, \dots, x_k)
 &= \int_0^\infty q^{-2} \Upsilon_{s_0}(q) \big[ q \, \mathcal T_{s_1} q \, \mathcal T_{s_2} \cdots q \, \mathcal T_{s_{k - 1}} q \, \Upsilon_{s_k} \big](q) \dd q \notag \\
 &= \int_0^\infty \Upsilon_{s_0}(q) \big[ e^{-s_1 \mathscr L} q \, e^{-s_2 \mathscr L} \cdots q \, e^{-s_{k - 1} \mathscr L} \Upsilon_{s_k} \big](q) \dd q ,
 \label{e:res-hierarchy}
\end{align}
where $q$ denotes multiplication by $q$, there are $k$ such factors in the first line and $k - 2$ in the second, and all operators act on nonnegative functions. All three expressions are finite. In particular, for $k = 2$ and $0 \le x \le y \le 1$,
\begin{equation}\label{e:res-pair}
 \frac{\mathcal C_X(x, y)}{X} = \int_0^\infty \Upsilon_{X x}(q) \big[ e^{-X (y - x) \mathscr L} \Upsilon_{X (1 - y)} \big](q) \dd q .
\end{equation}
\end{lemma}

\begin{proof}
By Brownian scaling, the process $(g_X(t))_{t \in [0, 1]}$ of \zcref{d:brownian} has the law of $(g_1(Xt))_{t \in [0, 1]}$. Under this identification, $Z_X = X^{-1} A_X$. Inserting this into the definition of $M_k^X$, we find
\[
 M_k^X(x_1, \dots, x_k) = X^{k - 1} \, \E \Big[ A_X^{1 - k} \prod_{a = 1}^k e^{g_1(X x_a)} \Big] .
\]
We insert the identity
\[
 A^{1 - k} = \frac{1}{(k - 2)!} \int_0^\infty q^{k - 2} e^{-q A} \dd q , \qquad A > 0 ,
\]
and use Tonelli's theorem. With $q^0_u = q e^{g_1(u)}$, we have
\[
 q A_X = \int_0^X q^0_u \dd u , \qquad \prod_{a = 1}^k e^{g_1(X x_a)} = q^{-k} \prod_{a = 1}^k q^0_{X x_a} ,
\]
and hence
\[
 \frac{(k - 2)!}{X^{k - 1}} M_k^X(x_1, \dots, x_k)
 = \int_0^\infty q^{-2} \, \E \Big[ \prod_{a = 1}^k q^0_{X x_a} \exp\Big( -\int_0^X q^0_u \dd u \Big) \Big] \dd q .
\]

Recall that $q^0$ is a Markov process, killed at the rate $q^0$, with semigroup $\mathcal T_s$. The Markov property at the times $X x_1 \le \dots \le X x_k$ writes the expectation as
\[
 \big[ \mathcal T_{s_0} q \, \mathcal T_{s_1} q \cdots \mathcal T_{s_{k - 1}} q \, \mathcal T_{s_k} 1 \big](q) .
\]
By \zcref{l:res-limit-semigroups}(a), we may move $\mathcal T_{s_0}$ onto the constant function $1$ in the integral against $q^{-2} \dd q$, which turns it into $\Upsilon_{s_0}$. The result is the first line of \eqref{e:res-hierarchy}.

For the second line, we apply \eqref{e:res-h-transform} $k - 1$ times, from the right. The first application gives
\[
 \mathcal T_{s_{k - 1}} (q \Upsilon_{s_k}) = q \, e^{-s_{k - 1} \mathscr L} \Upsilon_{s_k} ,
\]
and each further application moves one factor $q$ to the left through $\mathcal T_{s_j}$ and replaces $\mathcal T_{s_j}$ by $e^{-s_j \mathscr L}$. After $k - 1$ steps, the expression in brackets in the first line becomes
\[
 q^2 \big[ e^{-s_1 \mathscr L} q \cdots q \, e^{-s_{k - 1} \mathscr L} \Upsilon_{s_k} \big] ,
\]
and the factor $q^2$ cancels $q^{-2}$.

The identities hold in $[0, \infty]$, as all expressions are integrals of nonnegative functions. To see that they are finite, we note that Jensen's inequality implies
\[
 Z_X \ge \exp\Big( \int_0^1 g_X(t) \dd t \Big) \ge \exp\Big( -\sup_{t \le 1} |g_X(t)| \Big) .
\]
This bounds the integrand in the definition of $M_k^X$ by
\[
 Z_X^{1 - k} \prod_{a = 1}^k e^{g_X(x_a)} \le \exp\Big( (2k - 1) \sup_{t \le 1} |g_X(t)| \Big) ,
\]
which is integrable because $\sup_{t \le 1} |\beta_t|$ has Gaussian tails.
\end{proof}

\section{A tail envelope}\label{s:res-envelope}

The singlet state is close to one for small $q$ and decays rapidly for large $q$. To integrate the limits of \zcref{s:res-scalar} over $q$, we need a bound for this decay that is uniform in $\hat z$.

\begin{lemma}\label{l:res-envelope}
Let $0 < t_0 \le T$ and $q_* = 4 e^{6T}$. Define $\bar\Upsilon_{t_0, T}(q) = 1$ for $0 < q < q_*$ and
\[
 \bar\Upsilon_{t_0, T}(q) = \exp\big( -t_0 e^{-3T} \sqrt q/2 \big) + \exp\big( -(\log q)^2/(16 T) \big) , \qquad q \ge q_* .
\]
Then for all $0 < \hat z \le 1$, all $(q, F) \in (\hat z, \infty) \times (-1, 1)$ and all $s \in [t_0, T]$,
\begin{equation}\label{e:res-envelope}
 0 \le \Psi^{(\hat z)}_s(q, F) \le \bar\Upsilon_{t_0, T}(q) , \qquad
 0 \le \big( \widetilde{\mathcal T}^{(\hat z)}_s 1 \big)(q, F) \le \bar\Upsilon_{t_0, T}(q) , \qquad
 0 \le \Upsilon_s(q) \le \bar\Upsilon_{t_0, T}(q) .
\end{equation}
Moreover, $\int_0^\infty (1 + q)^r \bar\Upsilon_{t_0, T}(q) \dd q < \infty$ for all $r \ge 0$. In particular, let $\bar\Upsilon = \bar\Upsilon_{X_- \delta, X_+}$. Then for all $X \in [X_-, X_+]$, $0 < z \le X_-$, $t \in [\delta, 1]$, and $(B, F) \in D^\circ$,
\begin{equation}\label{e:res-envelope-original}
 0 \le \Psi^{X, z}_t(B, F) \le \bar\Upsilon(zB/X) , \qquad
 0 \le \big( e^{t (X \Delta_D - z d)} 1 \big)(B, F) \le \bar\Upsilon(zB/X) .
\end{equation}
\end{lemma}

\begin{proof}
The killing rates $q - \hat z F$, $\tilde q - \hat z \tilde F$, and $q^0$ are nonnegative, and all three functions take values in $[0, 1]$. It suffices to consider $q \ge q_*$. We first treat $\Psi^{(\hat z)}_s$. It\^o's formula and \eqref{e:res-scaled-sde} give, on $[0, \tau_{\mathrm c})$,
\begin{gather*}
 \log q_u = \log q + \int_0^u \gamma_v \dd v + M_u , \qquad
 M_u = \int_0^u \Big( 2 - \frac{2 \hat z^2}{q_v^2} \Big)^{1/2} \dd \beta_v , \\
 \gamma_v = 2 \hat z \, \frac{\hat z - q_v F_v}{q_v (q_v - \hat z F_v)} - 1 + \frac{\hat z^2}{q_v^2} .
\end{gather*}
Using \eqref{e:res-coefficients} and $q_v \ge \hat z$, we see that
\[
 -3 \le \gamma_v \le 2 , \qquad \langle M \rangle_u = \int_0^u \Big( 2 - \frac{2 \hat z^2}{q_v^2} \Big) \dd v \le 2u .
\] We extend $M$ to all times by stopping it at $\tau_{\mathrm c}$, and we define the event
\[
 \mathcal A_q = \Big\{ \inf_{u \le T} M_u \ge -\frac12 \log q \Big\} .
\]

We now bound the killing on $\mathcal A_q$. For $u < \tau_{\mathrm c} \wedge T$, the bound $\gamma_v \ge -3$ and $q \ge q_*$ give
\[
 \log q_u \ge \tfrac12 \log q - 3T , \qquad q_u \ge e^{-3T} \sqrt q \ge 2 .
\]
Therefore $\tau_{\mathrm c} > T$ on $\mathcal A_q$, since $q_u \to \hat z \le 1$ as $u \uparrow \tau_{\mathrm c}$. Recalling that $\hat z \le 1$, we obtain on $\mathcal A_q$ that
\[
 q_u - \hat z F_u \ge q_u - 1 \ge \frac{q_u}{2} \ge \frac{e^{-3T} \sqrt q}{2} , \qquad u \le T ,
\]
and the killing integral up to time $s \ge t_0$ is bounded below by $t_0 e^{-3T} \sqrt q/2$.

It remains to bound the probability of $\mathcal A_q^c$. The exponential martingale inequality \cite{revuz1999continuous} and $\langle M \rangle_T \le 2T$ give
\[
 \Prob(\mathcal A_q^c) \le \exp\Big( -\frac{(\frac12 \log q)^2}{2 \cdot 2T} \Big) = \exp\Big( -\frac{(\log q)^2}{16 T} \Big) .
\]
Splitting the expectation in \eqref{e:res-scaled-states} according to $\mathcal A_q$ proves the first bound in \eqref{e:res-envelope}.

The same argument applies to the other two functions. For the radial diffusion, \eqref{e:res-scaled-sde} and It\^o's formula give
\[
 \dd \log \tilde q_v = \Big( 1 + \frac{\hat z^2}{\tilde q_v^2} \Big) \dd v + \Big( 2 - \frac{2 \hat z^2}{\tilde q_v^2} \Big)^{1/2} \dd \tilde\beta_v ,
\]
with drift in $[1, 2]$, and $\tilde q$ never reaches $\hat z$. For $\Upsilon_s$, the logarithm of $q^0_u = q e^{g_1(u)}$ has drift $-1$ and quadratic variation $2u$.

The moments are finite because
\[
 \exp\Big( -\frac{(\log q)^2}{16 T} \Big) = q^{-\log q/(16 T)}
\]
decays faster than every power of $q$. Finally, by \eqref{e:res-rescaling}, we have
\[
 \Psi^{X, z}_t(B, F) = \Psi^{(\hat z)}_{Xt}(zB/X, F) , \qquad \hat z = \frac zX \le 1 , \qquad Xt \in [X_- \delta, X_+] ,
\]
and \eqref{e:res-envelope} implies the first bound in \eqref{e:res-envelope-original}. The second follows in the same way.
\end{proof}

\section{The scalar residue}\label{s:res-scalar}

We now prove the first main result of this section.

\begin{theorem}\label{t:res-scalar}
Let $0 < X_- \le X_+ < \infty$ and $\delta \in (0, 1/2]$. Then
\begin{equation}\label{e:res-scalar}
 \lim_{z \downarrow 0} \frac z2 K_X(x, y; z) = \mathcal C_X(x, y) ,
\end{equation}
uniformly for $X \in [X_-, X_+]$ and $\delta \le x \le y \le 1 - \delta$, where the limit is taken along real $z$.
\end{theorem}

The proof compares the scaled diffusions with the geometric Brownian motions of \zcref{s:res-scaling}, driven by the same Brownian motion. We first record this comparison.

\begin{lemma}\label{l:res-coupling}
For every $T > 0$, there exists $C_T$ such that for all $0 < \hat z \le 1$ and $(q, F) \in (\hat z, \infty) \times (-1, 1)$,
\begin{align}
 \sup_{s \le T} \big| \Psi^{(\hat z)}_s(q, F) - \Upsilon_s(q) \big| &\le C_T \hat z ,
 \label{e:res-side} \\
 \sup_{s, s' \le T} \big| \big( \widetilde{\mathcal T}^{(\hat z)}_s \Psi^{(\hat z)}_{s'} \big)(q, F) - \big( e^{-s \mathscr L} \Upsilon_{s'} \big)(q) \big| &\le C_T \hat z .
 \label{e:res-middle}
\end{align}
\end{lemma}

\begin{proof}
We begin with \eqref{e:res-side}. Let $(q_u, F_u)$ be the scaled singlet diffusion started at $(q, F)$, and recall that $\beta$ drives $q_u$ in \eqref{e:res-scaled-sde}. After the corner time $\tau_{\mathrm c}$, the process $q_u$ is constant. We extend $\beta$ beyond $\tau_{\mathrm c}$ by an independent Brownian motion, on an enlarged probability space, and we compare $q_u$ with the geometric Brownian motion $q^0_u$, where
\[
 q^0_u = q e^{g_1(u)} , \qquad y_u = q_u - q^0_u ,
\]
and $g_1$ is built from $\beta$. Then $y_0 = 0$ and
\[
 \dd y_u = a_u \dd u + (\sqrt 2 \, y_u + e_u) \dd \beta_u , \qquad |a_u| \le 2 \hat z , \quad |e_u| \le \sqrt 2 \, \hat z .
\]
Indeed, for $u < \tau_{\mathrm c}$, the coefficients are
\[
 a_u = 2 \hat z \, \frac{\hat z - q_u F_u}{q_u - \hat z F_u} , \qquad e_u = \big( 2(q_u^2 - \hat z^2) \big)^{1/2} - \sqrt 2 \, q_u ,
\]
and the bounds are \eqref{e:res-coefficients}. For $u \ge \tau_{\mathrm c}$, we have $q_u = \hat z$, $a_u = 0$, and $e_u = -\sqrt 2 \, \hat z$.

By the Burkholder--Davis--Gundy inequality, we have, for $u \le T$,
\[
 \E \sup_{v \le u} |y_v|^2 \le C \Big( T^2 \hat z^2 + T \hat z^2 + \int_0^u \E \sup_{w \le v} |y_w|^2 \dd v \Big) ,
\]
where the left side is finite by the moment bound of \zcref{l:res-singlet}(a). By Gronwall's inequality,
\begin{equation}\label{e:res-coupling}
 \E \sup_{u \le T} |q_u - q^0_u|^2 \le C_T \hat z^2 ,
\end{equation}
with a constant that is uniform in $(q, F)$. Using $|e^{-a} - e^{-a'}| \le |a - a'|$ for $a, a' \ge 0$, we obtain
\[
 \big| \Psi^{(\hat z)}_s(q, F) - \Upsilon_s(q) \big|
 \le \E \Big| \int_0^s (q_u - \hat z F_u) \dd u - \int_0^s q^0_u \dd u \Big|
 \le \int_0^s \E |q_u - q^0_u| \dd u + \hat z s \le C_T \hat z .
\]

We now turn to \eqref{e:res-middle}. The function $\Upsilon_{s'}$ is Lipschitz with constant $s'$, since
\[
 |\partial_q \Upsilon_{s'}(q)| = \E \big[ A_{s'} e^{-q A_{s'}} \big] \le \E A_{s'} = s' .
\]
Let $(\tilde q_u, \tilde F_u)$ be the scaled radial diffusion started at $(q, F)$. We compare it with
\[
 \tilde q^0_u = q e^{g_1(u) + 2u} , \qquad \tilde y_u = \tilde q_u - \tilde q^0_u ,
\]
where $g_1$ is built from $\tilde\beta$. The difference satisfies
\[
 \dd \tilde y_u = 2 \tilde y_u \dd u + (\sqrt 2 \, \tilde y_u + \tilde e_u) \dd \tilde\beta_u , \qquad |\tilde e_u| \le \sqrt 2 \, \hat z ,
\]
and the argument above shows that
\[
 \E \sup_{u \le T} |\tilde y_u|^2 \le C_T \hat z^2 .
\]

We set
\[
 \tilde\kappa = \int_0^s (\tilde q_u - \hat z \tilde F_u) \dd u , \qquad \tilde\kappa^0 = \int_0^s \tilde q^0_u \dd u .
\]
By \eqref{e:res-scaled-states} and \eqref{e:res-flat-limit}, the difference in \eqref{e:res-middle} is
\[
 \E \big[ \Psi^{(\hat z)}_{s'}(\tilde q_s, \tilde F_s) e^{-\tilde\kappa} \big] - \E \big[ \Upsilon_{s'}(\tilde q^0_s) e^{-\tilde\kappa^0} \big] .
\]
All factors lie in $[0, 1]$. Replacing the factors one at a time, we bound the modulus of this difference by
\begin{align*}
 &\E \big| \Psi^{(\hat z)}_{s'}(\tilde q_s, \tilde F_s) - \Upsilon_{s'}(\tilde q_s) \big|
 + \E \big| \Upsilon_{s'}(\tilde q_s) - \Upsilon_{s'}(\tilde q^0_s) \big|
 + \E |\tilde\kappa - \tilde\kappa^0| \\
 &\qquad \le C_T \hat z + T \, \E |\tilde y_s| + \int_0^s \E |\tilde y_u| \dd u + T \hat z \le C_T \hat z ,
\end{align*}
where we used \eqref{e:res-side} for the first term.
\end{proof}

\begin{proof}[Proof of \zcref{t:res-scalar}]
Let $s_0 = X x$, $s_1 = X (y - x)$, and $s_2 = X (1 - y)$. They lie in $[0, X_+]$, and $s_0, s_2 \ge X_- \delta$. In the definition \eqref{e:intro-K} of $K_X$, we use \eqref{e:res-rescaling} and the substitution $q = \hat z B$, for which $\dd B = \dd q/\hat z$ and $z/\hat z = X$. This gives
\begin{equation}\label{e:res-scaled-kernel}
 \frac z2 K_X(x, y; z) = \frac X2 \int_{\hat z}^\infty \int_{-1}^1 \Psi^{(\hat z)}_{s_0}(q, F) \big( \widetilde{\mathcal T}^{(\hat z)}_{s_1} \Psi^{(\hat z)}_{s_2} \big)(q, F) \dd F \dd q .
\end{equation}
By \eqref{e:res-pair}, and since the integrand there is independent of $F$, the target is
\[
 \mathcal C_X(x, y) = \frac X2 \int_0^\infty \int_{-1}^1 \Upsilon_{s_0}(q) \big( e^{-s_1 \mathscr L} \Upsilon_{s_2} \big)(q) \dd F \dd q .
\]
All factors of the two integrands take values in $[0, 1]$.

Let $R \ge 1$, and split the integrals at $q = R$. For $\hat z < q \le R$, \zcref{l:res-coupling} with $T = X_+$ bounds the difference of the integrands by $C \hat z$, uniformly in $F$. The range $q \le \hat z$ contributes at most $X \hat z$ to the target, since its integrand is bounded by one.

For $q > R$, \zcref{l:res-envelope} with $t_0 = X_- \delta$ and $T = X_+$ bounds the first factors of the two integrands by $\bar\Upsilon(q)$. We obtain
\[
 \Big| \frac z2 K_X(x, y; z) - \mathcal C_X(x, y) \Big|
 \le C \Big( R \hat z + \hat z + \int_R^\infty \bar\Upsilon(q) \dd q \Big) ,
\]
uniformly for $X \in [X_-, X_+]$ and $\delta \le x \le y \le 1 - \delta$ (including $x = y$, for which $s_1 = 0$ and the middle factors are the identity). As $z \downarrow 0$, the right side tends to $C \int_R^\infty \bar\Upsilon$, which tends to zero as $R \to \infty$, and we obtain \eqref{e:res-scalar}.
\end{proof}

\section{The rank-one superspace in polar coordinates}\label{s:res-chart}

The permanent pairings of \zcref{d:res-chain} below are built from semigroup products of the complete rank-one sigma model, with all its anticommuting variables, and not only from the radial diffusions of \zcref{s:res-diffusions}. To take their limit, we need the generator in polar coordinates near the noncompact boundary. In this section, we write it down, and we show that on the scale $q = \hat z B$ the terms acting on the hyperbolic angle $\theta_{\mathrm B}$ and the anticommuting variables become negligible. We refer to this as freezing, since these variables do not move in the limit. The spherical diffusion persists and acts trivially on the limiting profiles, which are independent of the spherical variables.

\subsection{The polar chart}

We recall the rank-one objects of \zcref{s:sigma}. The target space $\mathcal M_1$ has four odd generators, and its underlying manifold $\mathcal M_1^0 = H_1 \times S_1$, described in \zcref{s:sigma-body}, is the product of a hyperbolic plane and a sphere. The field $Q$ is a $(2 | 2)$ supermatrix with $Q^2 = \Id$, whose blocks $Q^{\mathrm{BB}}$ and $Q^{\mathrm{FF}}$ are indexed by the retarded and advanced flavors $\mathrm R$ and $\mathrm A$, and $d_1(Q) = \frac12 \Str(\Lambda Q)$. The Casimir operator $\mathsf C_1$ is defined in \zcref{d:sigma-casimir}, the invariant integral and the pairing $\mathcal B_1$ in \zcref{d:sigma-integral}, and the semigroups $e^{-t \mathsf G_{X, z}}$ of $\mathsf G_{X, z} = X \mathsf C_1 + z d_1$ in \zcref{p:sigma-regular}. Since $\mathsf G_{X, z} = X \mathsf G_{1, \hat z}$, we have $e^{-t \mathsf G_{X, z}} = e^{-Xt \mathsf G_{1, \hat z}}$.

We use the polar coordinates $(B, F, \theta_{\mathrm B}, \theta_{\mathrm F}; \xi_1, \dots, \xi_4)$ of \eqref{e:sigma-polar}, in which $Q = e^{-\Theta_\xi} Q_0 e^{\Theta_\xi}$, and we index the rows and columns in the order $(\mathrm{RB}, \mathrm{RF}, \mathrm{AB}, \mathrm{AF})$. Recall that $Q_0 = Q_0(B, F, \theta_{\mathrm B}, \theta_{\mathrm F})$ denotes the point of $\mathcal M_1^0$ with the coordinates of \zcref{s:sigma-body}, whose diagonal is $(B, F, -B, -F)$ and whose entries at $(\mathrm{RB}, \mathrm{AB})$ and $(\mathrm{RF}, \mathrm{AF})$ are $(B^2 - 1)^{1/2} e^{\iu \theta_{\mathrm B}}$ and $\iu (1 - F^2)^{1/2} e^{\iu \theta_{\mathrm F}}$. Recall also that $\Theta_\xi \in \mathfrak k_1$ has the entries $\xi_1$, $\xi_2$, $\xi_3$, $\xi_4$ at $(\mathrm{RB}, \mathrm{RF})$, $(\mathrm{RF}, \mathrm{RB})$, $(\mathrm{AB}, \mathrm{AF})$, $(\mathrm{AF}, \mathrm{AB})$; the blocks of $e^{\pm \Theta_\xi}$ are written out in the proof of \zcref{l:sigma-polar}. Thus $Q^{\mathrm{BB}}$ is, up to nilpotent terms, the point of the hyperboloid with polar coordinates $(B, \theta_{\mathrm B})$, and $Q^{\mathrm{FF}}$ is the point of the sphere with height $F$ and longitude $\theta_{\mathrm F}$. We let $\mathbf e \in S^2$ denote the point with these spherical coordinates. Functions of $(F, \theta_{\mathrm F})$ that are smooth on $S^2$ are then smooth functions of $\mathbf e$, also at the poles $F = \pm 1$. As in \zcref{s:sigma-polar}, we set $n_{\mathrm R} = \xi_1 \xi_2$ and $n_{\mathrm A} = \xi_3 \xi_4$, and $[f]_{\mathrm{top}}$ is the coefficient of $\xi_1 \xi_2 \xi_3 \xi_4 = n_{\mathrm R} n_{\mathrm A}$ in a superfunction $f$ (\zcref{l:sigma-polar}\ref{i:sigma-polar-top}).

By \zcref{l:sigma-polar}\ref{i:sigma-polar-entries}, we have $Q^2 = \Id$ and
\begin{equation}\label{e:res-d-polar}
 d_1(Q) = B - F ,
\end{equation}
without nilpotent terms. By \zcref{l:sigma-polar}\ref{i:sigma-polar-chart}, the polar chart is a coordinate system of $\mathcal M_1$ over the set of body points with $B > 1$ (near $F = \pm 1$, after $(F, \theta_{\mathrm F})$ is replaced by Cartesian coordinates of the sphere). We use two further facts from \zcref{s:sigma-radial}. First, let $f$ be a rapidly decreasing superfunction supported in $\{B \ge 2\}$. Then $f_\emptyset(\Lambda) = 0$, and \zcref{l:sigma-radial-integral} implies that
\begin{equation}\label{e:res-polar-integral}
 \int f = \int_D \frac{1}{(B - F)^2} \int_0^{2\pi} \!\! \int_0^{2\pi} [f]_{\mathrm{top}} \, \frac{\dd \theta_{\mathrm B} \dd \theta_{\mathrm F}}{4 \pi^2} \, \dd B \dd F .
\end{equation}
Second, by \zcref{l:sigma-singlet}, invariant superfunctions are functions of $(B, F)$ in the polar chart, and $e^{-t \mathsf G_{X, z}} 1$ has the radial representative $\Psi^{X, z}_t$.

The source of the permanent pairings is the superfunction
\begin{equation}\label{e:res-source}
 \mathfrak s(Q) = \tfrac12 \big( Q^{\mathrm{BB}}_{\mathrm{RR}} + Q^{\mathrm{BB}}_{\mathrm{RA}} - Q^{\mathrm{BB}}_{\mathrm{AR}} - Q^{\mathrm{BB}}_{\mathrm{AA}} \big) .
\end{equation}
We will show in \zcref{p:coarse-source-limit} that $s_E \mathfrak s$ is the orbit multiplier of \zcref{t:interface}(b) for the local source with $Y^{\mathrm F} = 0$ and $Y^{\mathrm B} = -\frac\iu2 \big( \begin{smallmatrix} 1 & -1 \\ 1 & -1 \end{smallmatrix} \big)$ of \zcref{l:coarse-permanent}(c), which produces permanents of $\Im G$. Multiplying out $Q = e^{-\Theta_\xi} Q_0 e^{\Theta_\xi}$, we find
\begin{align}
 \mathfrak s &= \big( B + (B^2 - 1)^{1/2} \cos\theta_{\mathrm B} \big) \Big( 1 + \frac{n_{\mathrm R} + n_{\mathrm A}}{2} \Big) - \frac F2 (n_{\mathrm R} + n_{\mathrm A}) + \frac{(B^2 - 1)^{1/2} \cos\theta_{\mathrm B}}{4} n_{\mathrm R} n_{\mathrm A} \notag \\
 &\quad - \frac\iu2 (1 - F^2)^{1/2} e^{\iu \theta_{\mathrm F}} \xi_1 \xi_4 + \frac\iu2 (1 - F^2)^{1/2} e^{-\iu \theta_{\mathrm F}} \xi_2 \xi_3 .
 \label{e:res-source-polar}
\end{align}
In particular, $\mathfrak s$ is not invariant. Its body $B + (B^2 - 1)^{1/2} \cos\theta_{\mathrm B}$ is positive, since it is at least $B - (B^2 - 1)^{1/2} = (B + (B^2 - 1)^{1/2})^{-1}$.

\begin{definition}\label{d:res-chain}
Let $X > 0$, $z > 0$, and $k \ge 1$, and let $0 \le x_1 \le \dots \le x_k \le 1$. We define the \emph{permanent pairing}
\[
 \mathfrak p^{X, z}_k(x_1, \dots, x_k) = \mathcal B_1 \big( e^{-x_1 \mathsf G_{X, z}} 1, \, \mathfrak s \, e^{-(x_2 - x_1) \mathsf G_{X, z}} \mathfrak s \cdots e^{-(x_k - x_{k - 1}) \mathsf G_{X, z}} \mathfrak s \, e^{-(1 - x_k) \mathsf G_{X, z}} 1 \big) .
\]
We extend $\mathfrak p^{X, z}_k$ to all $(x_1, \dots, x_k) \in [0, 1]^k$ by symmetry. More generally, for $\hat z > 0$, $n \ge 0$, and $t_0, \dots, t_n \ge 0$, we call the superfunction $e^{-t_0 \mathsf G_{1, \hat z}} \mathfrak s \, e^{-t_1 \mathsf G_{1, \hat z}} \mathfrak s \cdots \mathfrak s \, e^{-t_n \mathsf G_{1, \hat z}} 1$ a \emph{semigroup product with $n$ sources}, and we let $\mathfrak S_k$ denote the set of finite linear combinations of semigroup products with at most $k$ sources.
\end{definition}

Since $\mathfrak s$ is a multiplier of degree one by \zcref{l:sigma-multipliers}, \zcref{p:sigma-regular} shows that the pairing is well defined and finite. The name of $\mathfrak p^{X, z}_k$ refers to \zcref{s:coarse}, where we show, using \zcref{t:interface}(b), that it is the limit of expected permanents of the matrix $\Im G$ at $k$ sites, at the damping $\eps = z/(2\pi)$.

\subsection{Charges}

Semigroup products are not invariant, but they transform in a simple way under phase rotations. For $\gamma = (\gamma_{\mathrm B}, \gamma_{\mathrm F}) \in \R^2$, let
\[
 \mathsf k_\gamma = \diag\big( e^{\iu \gamma_{\mathrm B}/2}, e^{\iu \gamma_{\mathrm F}/2}, e^{-\iu \gamma_{\mathrm B}/2}, e^{-\iu \gamma_{\mathrm F}/2} \big)
\]
in the order of indices above. Recall from \zcref{s:sigma-supermatrices} that $G_0$ is the group of the block diagonal supermatrices $\diag(g_{\mathrm B} | g_{\mathrm F})$ with $g_{\mathrm B} \in U(1, 1)$ and $g_{\mathrm F} \in U(2)$, which acts on $\mathcal M_1$ by conjugation, and that $K_0$ is the subgroup of the elements that commute with $\Lambda$. The matrix $\mathsf k_\gamma$ lies in $K_0$, since its blocks $\diag(e^{\iu \gamma_{\mathrm B}/2}, e^{-\iu \gamma_{\mathrm B}/2})$ and $\diag(e^{\iu \gamma_{\mathrm F}/2}, e^{-\iu \gamma_{\mathrm F}/2})$ are unitary and diagonal. Conjugating $Q_0$ and $e^{\Theta_\xi}$ by $\mathsf k_\gamma$, we see that $\mathsf k_\gamma Q \mathsf k_\gamma^{-1}$ has the same $B$ and $F$ as $Q$, and the remaining polar coordinates
\[
 \theta_{\mathrm B} + \gamma_{\mathrm B}, \quad \theta_{\mathrm F} + \gamma_{\mathrm F}, \quad
 e^{\iu (\gamma_{\mathrm B} - \gamma_{\mathrm F})/2} \xi_1, \quad e^{-\iu (\gamma_{\mathrm B} - \gamma_{\mathrm F})/2} \xi_2, \quad e^{-\iu (\gamma_{\mathrm B} - \gamma_{\mathrm F})/2} \xi_3, \quad e^{\iu (\gamma_{\mathrm B} - \gamma_{\mathrm F})/2} \xi_4 .
\]
For a subset $I \subset \{1, 2, 3, 4\}$, let $\xi^I$ denote the monomial of \zcref{d:grass-algebra}, and set $c_I = \frac12 (|I \cap \{1, 4\}| - |I \cap \{2, 3\}|)$. We say that a superfunction $f$ has \emph{charge} $(m, m')$ if $f(\mathsf k_\gamma Q \mathsf k_\gamma^{-1}) = e^{\iu (m \gamma_{\mathrm B} + m' \gamma_{\mathrm F})} f(Q)$ for all $\gamma$. In the polar chart, this means that
\begin{equation}\label{e:res-charge}
 f = \sum_I e^{\iu (m - c_I) \theta_{\mathrm B}} e^{\iu (m' + c_I) \theta_{\mathrm F}} f_I(B, F) \, \xi^I
\end{equation}
for functions $f_I$ of $(B, F)$. The operators $\mathsf C_1$ and $d_1$ commute with the conjugation by $\mathsf k_\gamma$, by \zcref{l:sigma-casimir}\ref{i:sigma-casimir-commute} and the invariance of $d_1$, and so does the semigroup $e^{-t \mathsf G_{1, \hat z}}$. The entries $Q^{\mathrm{BB}}_{\mathrm{RR}}$ and $Q^{\mathrm{BB}}_{\mathrm{AA}}$ have charge $(0, 0)$, while $Q^{\mathrm{BB}}_{\mathrm{RA}}$ and $Q^{\mathrm{BB}}_{\mathrm{AR}}$ have charges $(1, 0)$ and $(-1, 0)$. It follows that every semigroup product with $n$ sources is a sum of even superfunctions of charges $(m, 0)$ with $|m| \le n$. For even $I$, we have $c_I \in \{-1, 0, 1\}$.

\subsection{The Casimir operator in the polar chart}

Let $\partial_{\xi_a}$ denote the left derivative with respect to $\xi_a$, and set $\partial_+ = \partial_{\theta_{\mathrm B}} + \partial_{\theta_{\mathrm F}}$. We define the odd differential operators
\[
 \mathcal D_1 = \partial_{\xi_1} + \tfrac\iu2 \xi_2 \partial_+ , \qquad
 \mathcal D_2 = \partial_{\xi_2} + \tfrac\iu2 \xi_1 \partial_+ , \qquad
 \mathcal D_3 = \partial_{\xi_3} - \tfrac\iu2 \xi_4 \partial_+ , \qquad
 \mathcal D_4 = \partial_{\xi_4} - \tfrac\iu2 \xi_3 \partial_+ ,
\]
and the antisymmetric matrix $(g^{ab})_{a, b = 1}^4$ with $g^{13} = g^{24} = 0$ and
\begin{gather*}
 g^{12} = g^{34} = \frac{2 (BF - 1)}{(B - F)^2} , \\
 g^{14} = \frac{2 \iu \big( (B^2 - 1)(1 - F^2) \big)^{1/2} e^{\iu (\theta_{\mathrm B} - \theta_{\mathrm F})}}{(B - F)^2} , \qquad
 g^{23} = -\frac{2 \iu \big( (B^2 - 1)(1 - F^2) \big)^{1/2} e^{-\iu (\theta_{\mathrm B} - \theta_{\mathrm F})}}{(B - F)^2} .
\end{gather*}
In the coordinates $(B, F)$, the singlet operator \eqref{e:sigma-singlet-operator} reads
\[
 \Delta^{\mathrm s}_D = \partial_B \big( (B^2 - 1) \partial_B \big) + \partial_F \big( (1 - F^2) \partial_F \big) - \frac{2 (B^2 - 1)}{d} \partial_B + \frac{2 (1 - F^2)}{d} \partial_F .
\]

\begin{lemma}\label{l:res-polar}
For every smooth superfunction $f$ on $\{B > 1\}$, in the polar chart,
\begin{equation}\label{e:res-polar}
 -\mathsf C_1 f = \Delta^{\mathrm s}_D f + \frac{1}{B^2 - 1} \partial_{\theta_{\mathrm B}}^2 f + \frac{1}{1 - F^2} \partial_{\theta_{\mathrm F}}^2 f + \frac12 \sum_{a, b = 1}^4 g^{ab} \mathcal D_b \mathcal D_a f .
\end{equation}
\end{lemma}

We first describe the structure of \eqref{e:res-polar}. There are no mixed terms between the radial coordinates $(B, F)$ and the other coordinates, and the radial part is the singlet operator $\Delta^{\mathrm s}_D$, also on noninvariant superfunctions. The phase terms are those of the polar coordinates of $H_1$ and $S_1$. The entries of the matrix $(g^{ab})$ of the odd part are of order $1/B$ for large $B$, uniformly in $F$, and its Pfaffian $g^{12} g^{34} + g^{14} g^{23} = 4 (B - F)^{-2}$ degenerates only at the corner. The operators $\mathcal D_a$ involve the angles only through $\partial_+$, which shifts $\theta_{\mathrm B}$ and $\theta_{\mathrm F}$ together. Later, \zcref{l:res-freezing} uses three of these facts: the absence of mixed terms, the radial part $\Delta^{\mathrm s}_D$, and the decay of $g^{ab}$.

The proof reduces \eqref{e:res-polar} to a few coefficients that depend only on $(B, F)$, by the symmetry of $\mathsf C_1$ under the stabilizer of $\Lambda$. It computes these coefficients from three sources: the Laplace--Beltrami operator of $\mathcal M_1^0$, the singlet operator of \zcref{l:sigma-radial-part}, and the action of $\mathsf C_1$ on products of two entries of $Q$. We first state the two computations that it needs. We work over the set of body points with $B > 1$ and $|F| < 1$, where the polar coordinates are coordinates, by \zcref{l:sigma-polar}\ref{i:sigma-polar-chart}. The indices $a, b$ run over $\{1, 2, 3, 4\}$. We call $a'$ the partner of $a$, with $1' = 2$, $2' = 1$, $3' = 4$, and $4' = 3$, and we set $\sigma_a = 1$ for $a \in \{1, 2\}$ and $\sigma_a = -1$ for $a \in \{3, 4\}$, so that
\[
 \mathcal D_a = \partial_{\xi_a} + \tfrac\iu2 \sigma_a \xi_{a'} \partial_+ .
\]
We also write $c_a = c_{\{a\}}$ for the numbers of \eqref{e:res-charge}, so that $c_1 = c_4 = \frac12$, $c_2 = c_3 = -\frac12$, and $c_{a'} = -c_a$. At rank one, the even elements of $\mathfrak k$ are the diagonal matrices, and the odd elements are the linear combinations of the four matrix units $E_{\mathrm{RB}, \mathrm{RF}}$, $E_{\mathrm{RF}, \mathrm{RB}}$, $E_{\mathrm{AB}, \mathrm{AF}}$, and $E_{\mathrm{AF}, \mathrm{AB}}$ (\zcref{s:sigma-supermatrices}).

\begin{lemma}\label{l:res-stabilizer}
In the polar chart, the fields $\widehat Y$ of \zcref{l:sigma-action} for $Y \in \mathfrak k$ are as follows. For $Y = \diag(y_1, y_2, y_3, y_4)$,
\begin{equation}\label{e:res-left-even}
 \widehat Y = -\iu (y_1 - y_3) \partial_{\theta_{\mathrm B}} - \iu (y_2 - y_4) \partial_{\theta_{\mathrm F}} + (y_1 - y_2)(\xi_1 \partial_{\xi_1} - \xi_2 \partial_{\xi_2}) + (y_3 - y_4)(\xi_3 \partial_{\xi_3} - \xi_4 \partial_{\xi_4}) ,
\end{equation}
and for the four odd matrix units of $\mathfrak k$,
\begin{equation}\label{e:res-left-odd}
\begin{gathered}
 \widehat{E_{\mathrm{RB}, \mathrm{RF}}} = -\partial_{\xi_1} + \tfrac\iu2 \xi_2 \partial_+ , \qquad \widehat{E_{\mathrm{RF}, \mathrm{RB}}} = -\partial_{\xi_2} + \tfrac\iu2 \xi_1 \partial_+ , \\
 \widehat{E_{\mathrm{AB}, \mathrm{AF}}} = -\partial_{\xi_3} - \tfrac\iu2 \xi_4 \partial_+ , \qquad \widehat{E_{\mathrm{AF}, \mathrm{AB}}} = -\partial_{\xi_4} - \tfrac\iu2 \xi_3 \partial_+ .
\end{gathered}
\end{equation}
In particular, the four odd fields are $-\partial_{\xi_a} + \frac\iu2 \sigma_a \xi_{a'} \partial_+$, none of these fields differentiates in $B$ or $F$, and their coefficients do not depend on $(B, F, \theta_{\mathrm B}, \theta_{\mathrm F})$.
\end{lemma}

\begin{proof}
Let $V$ be a vector field in the polar chart such that $\vartheta V Q = [\vartheta Y, Q]$, where $\vartheta$ is the parameter of \eqref{e:sigma-action}. Then $V = \widehat Y$. Indeed, by \zcref{l:sigma-polar}\ref{i:sigma-polar-entries}, the Jacobian of the eight entries $Q^{\mathrm{BB}}_{\mathrm{RR}}$, $Q^{\mathrm{FF}}_{\mathrm{RR}}$, $Q^{\mathrm{BB}}_{\mathrm{RA}}$, $Q^{\mathrm{FF}}_{\mathrm{RA}}$, $Q^{\mathrm{BF}}_{\mathrm{RR}} = d \xi_1$, $Q^{\mathrm{FB}}_{\mathrm{RR}} = -d \xi_2$, $Q^{\mathrm{BF}}_{\mathrm{AA}} = -d \xi_3$, and $Q^{\mathrm{FB}}_{\mathrm{AA}} = d \xi_4$ with respect to $(B, F, \theta_{\mathrm B}, \theta_{\mathrm F}, \xi_1, \dots, \xi_4)$ has a triangular body with nonzero diagonal entries, so a vector field is determined by its values on these entries.

We begin with $Y = \diag(y_1, y_2, y_3, y_4)$. Conjugation by $e^{sY}$ multiplies the entries of $Q_0$ at $(\mathrm{RB}, \mathrm{AB})$ and $(\mathrm{RF}, \mathrm{AF})$ by $e^{s(y_1 - y_3)}$ and $e^{s(y_2 - y_4)}$, and the entries of $\Theta_\xi$ by the corresponding factors. In the polar coordinates, it therefore replaces $\theta_{\mathrm B}$, $\theta_{\mathrm F}$, $\xi_1$, $\xi_2$, $\xi_3$, and $\xi_4$ by
\[
 \theta_{\mathrm B} - \iu s (y_1 - y_3) , \quad \theta_{\mathrm F} - \iu s (y_2 - y_4) , \quad e^{s(y_1 - y_2)} \xi_1 , \quad e^{s(y_2 - y_1)} \xi_2 , \quad e^{s(y_3 - y_4)} \xi_3 , \quad e^{s(y_4 - y_3)} \xi_4 .
\]
Since
\[
 e^{sY} Q e^{-sY} = e^{-e^{sY} \Theta_\xi e^{-sY}} \big( e^{sY} Q_0 e^{-sY} \big) e^{e^{sY} \Theta_\xi e^{-sY}} ,
\]
the derivative at $s = 0$ gives \eqref{e:res-left-even}.

Next, let $Y = \alpha E_{\mathrm{RB}, \mathrm{RF}} + \beta E_{\mathrm{RF}, \mathrm{RB}}$ with $\alpha, \beta \in \C$. Multiplying the $2 \times 2$ blocks in the flavor block $\mathrm{RR}$, we find $[\vartheta Y, \Theta_\xi] = \vartheta (\alpha \xi_2 + \beta \xi_1) \Id_{\mathrm R}$, which commutes with $\vartheta Y$ and $\Theta_\xi$. Hence
\begin{gather*}
 e^{\vartheta Y} e^{-\Theta_\xi} = e^{-\Theta_{\xi'}} e^{c \Id_{\mathrm R}} , \qquad
 e^{\vartheta Y} Q e^{-\vartheta Y} = e^{-\Theta_{\xi'}} \big( e^{c \Id_{\mathrm R}} Q_0 e^{-c \Id_{\mathrm R}} \big) e^{\Theta_{\xi'}} , \\
 \xi' = (\xi_1 - \vartheta \alpha, \, \xi_2 - \vartheta \beta, \, \xi_3, \, \xi_4) , \qquad c = -\tfrac12 \vartheta (\alpha \xi_2 + \beta \xi_1) .
\end{gather*}
Conjugation by $e^{c \Id_{\mathrm R}}$ multiplies the entries of $Q_0$ at $(\mathrm{RB}, \mathrm{AB})$ and $(\mathrm{RF}, \mathrm{AF})$ by $e^c$, which amounts to replacing $\theta_{\mathrm B}$ and $\theta_{\mathrm F}$ by $\theta_{\mathrm B} - \iu c$ and $\theta_{\mathrm F} - \iu c$. Since $e^{\vartheta Y} Q e^{-\vartheta Y} = Q + [\vartheta Y, Q]$, the terms of first order in $\vartheta$ give the first line of \eqref{e:res-left-odd}. The same computation in the flavor block $\mathrm{AA}$, where conjugation by $e^{c \Id_{\mathrm A}}$ replaces $\theta_{\mathrm B}$ and $\theta_{\mathrm F}$ by $\theta_{\mathrm B} + \iu c$ and $\theta_{\mathrm F} + \iu c$, gives the second line.
\end{proof}

\begin{lemma}\label{l:res-entries}
We have $\mathsf C_1 Q_{\mu\nu} = 0$ for all entries $Q_{\mu\nu}$ of $Q$. Let $Q_{\mu\nu}$ and $Q_{\mu'\nu'}$ be odd entries, so that $|\mu| + |\nu| = |\mu'| + |\nu'| = 1$. Then
\begin{equation}\label{e:res-entries-product}
\begin{split}
 -\mathsf C_1 (Q_{\mu\nu} Q_{\mu'\nu'}) &= (-1)^{|\mu'|} Q_{\mu'\nu} Q_{\mu\nu'} + (-1)^{|\nu|} Q_{\mu\nu'} Q_{\mu'\nu} \\
 &\quad - \delta_{\mu\nu'} \sum_i (-1)^{|i|} Q_{i\nu} Q_{\mu'i} - (-1)^{|\nu|} \delta_{\nu\mu'} (Q^2)_{\mu\nu'} ,
\end{split}
\end{equation}
and the body of this superfunction is
\begin{equation}\label{e:res-carre}
 2 (-1)^{|\nu|} \big( Q_{\mu\nu'} Q_{\mu'\nu} - \delta_{\mu\nu'} \delta_{\nu\mu'} \big)_\emptyset .
\end{equation}
\end{lemma}

\begin{proof}
Recall that $|E_{ij}| = |i| + |j|$ is the parity of $E_{ij}$. By \eqref{e:sigma-action}, for all indices $i, j, \mu, \nu$,
\begin{equation}\label{e:res-action-entries}
 \widehat{E_{ij}} \, Q_{\mu\nu} = \delta_{\mu i} Q_{j\nu} - (-1)^{|E_{ij}| (|\mu| + |i|)} Q_{\mu i} \, \delta_{j\nu} ,
\end{equation}
where the sign comes from moving the odd parameter $\vartheta$ past $Q_{\mu i}$ when $E_{ij}$ is odd. Recall from \eqref{e:sigma-casimir} that
\[
 \mathsf C_1 = - \frac12 \sum_{i, j} (-1)^{|j|} \, \widehat{E_{j i}} \, \widehat{E_{i j}} .
\]
We apply $\widehat{E_{ji}}$ to \eqref{e:res-action-entries}, using \eqref{e:res-action-entries} again, and we sum over $i$ and $j$ with the weights $(-1)^{|j|}$. Since $\sum_i (-1)^{|i|} = 0$ and $\Str Q = 0$ by \eqref{e:sigma-Q-relations}, we find
\[
 -2 \mathsf C_1 Q_{\mu\nu} = \sum_j (-1)^{|j|} Q_{\mu\nu} - 2 \delta_{\mu\nu} \Str Q + \sum_i (-1)^{|i|} Q_{\mu\nu} = 0 .
\]
For homogeneous $f$ and $f'$, the Leibniz rule for the derivations $\widehat{E_{ij}}$, which are odd when $E_{ij}$ is odd, and \eqref{e:sigma-casimir} give
\[
 \mathsf C_1 (f f') = (\mathsf C_1 f) f' + f \, \mathsf C_1 f' - \sum_{i, j} (-1)^{|j| + |E_{ij}| |f|} \, (\widehat{E_{ji}} f)(\widehat{E_{ij}} f') .
\]
For odd entries $f = Q_{\mu\nu}$ and $f' = Q_{\mu'\nu'}$, the first two terms vanish. Inserting \eqref{e:res-action-entries} into the last sum and simplifying the signs with the relations $|\mu| + |\nu| = |\mu'| + |\nu'| = 1$, we obtain \eqref{e:res-entries-product}. Only products of two even entries have a body, and the diagonal blocks of the body $Q_0$ square to the identity. Using also $Q^2 = \Id$, we find \eqref{e:res-carre}.
\end{proof}

\begin{proof}[Proof of \zcref{l:res-polar}]
\emph{Step 1 (a frame that commutes with the fields of $\mathfrak k$).} We consider the two diagonal elements $\mathsf r_{\mathrm B}$ and $\mathsf r_{\mathrm F}$ of $\mathfrak k$ for which $\mathsf k_\gamma = e^{\gamma_{\mathrm B} \mathsf r_{\mathrm B} + \gamma_{\mathrm F} \mathsf r_{\mathrm F}}$, and the operators $\widetilde{\mathcal D}_a$, defined by
\[
 \mathsf r_{\mathrm B} = \tfrac\iu2 \diag(1, 0, -1, 0) , \qquad \mathsf r_{\mathrm F} = \tfrac\iu2 \diag(0, 1, 0, -1) , \qquad \widetilde{\mathcal D}_a = e^{\iu c_a (\theta_{\mathrm B} - \theta_{\mathrm F})} \mathcal D_a .
\]
By \eqref{e:res-left-even}, we have
\[
 \widehat{\mathsf r_{\mathrm B}} = \partial_{\theta_{\mathrm B}} + \iu \sum_a c_a \xi_a \partial_{\xi_a} , \qquad
 \widehat{\mathsf r_{\mathrm F}} = \partial_{\theta_{\mathrm F}} - \iu \sum_a c_a \xi_a \partial_{\xi_a} .
\]
We claim that each of the eight operators $\partial_B$, $\partial_F$, $\partial_{\theta_{\mathrm B}}$, $\partial_{\theta_{\mathrm F}}$, $\widetilde{\mathcal D}_1, \dots, \widetilde{\mathcal D}_4$ supercommutes with each of the six fields \eqref{e:res-left-odd}, $\widehat{\mathsf r_{\mathrm B}}$, and $\widehat{\mathsf r_{\mathrm F}}$. For the first four operators, this holds since the six fields have constant coefficients in $(B, F, \theta_{\mathrm B}, \theta_{\mathrm F})$. The phase of $\widetilde{\mathcal D}_b$ commutes with the odd fields, since $\partial_+$ annihilates $\theta_{\mathrm B} - \theta_{\mathrm F}$. Moreover,
\[
 \big\{ -\partial_{\xi_a} + \tfrac\iu2 \sigma_a \xi_{a'} \partial_+ , \, \mathcal D_b \big\} = \tfrac\iu2 (\sigma_a - \sigma_b) \, \delta_{a' b} \, \partial_+ = 0 , \qquad
 \Big[ \iu \sum_a c_a \xi_a \partial_{\xi_a} , \, \mathcal D_b \Big] = -\iu c_b \mathcal D_b ,
\]
where we used that $a' = b$ implies $\sigma_a = \sigma_b$, and that $c_{b'} = -c_b$. Since $\partial_{\theta_{\mathrm B}} e^{\iu c_b (\theta_{\mathrm B} - \theta_{\mathrm F})} = \iu c_b \, e^{\iu c_b (\theta_{\mathrm B} - \theta_{\mathrm F})}$, the two contributions to $[\widehat{\mathsf r_{\mathrm B}}, \widetilde{\mathcal D}_b]$ cancel, and the same holds for $\widehat{\mathsf r_{\mathrm F}}$.

The eight operators form a frame: their coefficients with respect to the coordinate derivatives form a matrix with invertible body. By induction on the order, every differential operator $P$ of order at most two in the polar chart can therefore be written uniquely as
\[
 P = \sum_w a_w W_w ,
\]
where $W_w$ runs over the identity, the eight operators, and the products $W' W''$ of two of them with $W'$ before $W''$ in the order $\partial_B, \partial_F, \partial_{\theta_{\mathrm B}}, \partial_{\theta_{\mathrm F}}, \widetilde{\mathcal D}_1, \dots, \widetilde{\mathcal D}_4$, and with $W' \ne W''$ if both are odd. Here the $a_w$ are superfunctions, and if $P$ is even, then $a_w$ has the parity of $W_w$.

\emph{Step 2 (reduction to functions of $(B, F)$).} By the last assertion of \zcref{l:sigma-casimir}\ref{i:sigma-casimir-local}, in the coordinates of a section, $\mathsf C_1$ is a sum of finitely many terms, each of which is a superfunction, written on the left, times a product of at most two of the derivatives $\partial_{x_\mu}$ and $\partial_{\chi_a}$. In the polar chart, each of these derivatives becomes a first-order operator in $\partial_B$, $\partial_F$, $\partial_{\theta_{\mathrm B}}$, $\partial_{\theta_{\mathrm F}}$, and $\partial_{\xi_1}, \dots, \partial_{\xi_4}$. Hence $-\mathsf C_1$ is an even differential operator in the polar chart whose order, counting the odd derivatives $\partial_{\xi_a}$ as well as the even ones, is at most two, which is the hypothesis of the expansion of Step 1. By \zcref{l:sigma-casimir}\ref{i:sigma-casimir-commute}, it commutes with all fields $\widehat Y$. We expand $-\mathsf C_1 = \sum_w a_w W_w$ as in Step 1. Let $V$ be one of the six fields of Step 1. Since $V$ supercommutes with each $W_w$, and $a_w$ has the parity of $W_w$, we have
\[
 0 = [-\mathsf C_1, V] = -\sum_w (V a_w) \, W_w ,
\]
and the uniqueness of the expansion gives $V a_w = 0$ for all $w$. The first two fields in \eqref{e:res-left-odd} have the anticommutator $-\iu \partial_+$, and hence $\partial_+ a_w = 0$. The four odd fields then give $\partial_{\xi_a} a_w = 0$ for all $a$, and $\widehat{\mathsf r_{\mathrm B}}$ and $\widehat{\mathsf r_{\mathrm F}}$ show that $a_w$ does not depend on $\theta_{\mathrm B}$ and $\theta_{\mathrm F}$. Thus every $a_w$ is a function of $(B, F)$ without odd terms, and $a_w = 0$ whenever $W_w$ is odd. We conclude that
\begin{equation}\label{e:res-polar-form}
 -\mathsf C_1 = P_{\mathrm{rad}} + \sum_{x, \theta} a_{x \theta} \, \partial_x \partial_\theta + \sum_{\theta \le \theta'} a_{\theta \theta'} \, \partial_\theta \partial_{\theta'} + b_{\mathrm B} \, \partial_{\theta_{\mathrm B}} + b_{\mathrm F} \, \partial_{\theta_{\mathrm F}} + \sum_{a < b} a_{ab} \, \widetilde{\mathcal D}_a \widetilde{\mathcal D}_b ,
\end{equation}
where $x$ runs over $\{B, F\}$ and $\theta, \theta'$ over $\{\theta_{\mathrm B}, \theta_{\mathrm F}\}$, $P_{\mathrm{rad}}$ is a differential operator in $(B, F)$ of order two, and all coefficients are functions of $(B, F)$. In particular, $-\mathsf C_1$ has no terms that mix a derivative in $B$ or $F$ with a derivative in an odd variable.

\emph{Step 3 (the radial and the angular parts).} Let $\phi \in C_c^\infty(D^\circ)$, and let $f$ be the superfunction that equals $\phi(B, F)$ in the polar chart and vanishes elsewhere. It is smooth by \zcref{l:sigma-polar}\ref{i:sigma-polar-chart}, and invariant under $\mathfrak k$ by \zcref{l:res-stabilizer}, since none of the fields there differentiates in $B$ or $F$. Every word in \eqref{e:res-polar-form} outside $P_{\mathrm{rad}}$ ends with $\partial_\theta$ or with some $\widetilde{\mathcal D}_a$, which annihilate $f$. Hence $-\mathsf C_1 f = P_{\mathrm{rad}} \phi$, and \zcref{l:sigma-radial-part} implies that $P_{\mathrm{rad}} \phi = \Delta^{\mathrm s}_D \phi$. As $\phi$ is arbitrary and the coefficients of $P_{\mathrm{rad}}$ are functions of $(B, F)$, we conclude that $P_{\mathrm{rad}} = \Delta^{\mathrm s}_D$.

For the angular part, we use the principal part of $\mathsf C_1$. By \zcref{l:sigma-casimir}\ref{i:sigma-casimir-local}, in the coordinates of a section, the coefficients of the second derivatives of $\mathsf C_1$ in the even coordinates are those of $-\Delta_{\mathcal M_1^0}$ plus superfunctions with nilpotent values. Under a change of coordinates, the bodies of these coefficients transform as for a differential operator on $\mathcal M_1^0$, since the derivatives of the even coordinates in the odd ones, and of the odd coordinates in the even ones, have no body. In the polar chart, the bodies of the coefficients of $\partial_x \partial_y$ for $x, y \in \{B, F, \theta_{\mathrm B}, \theta_{\mathrm F}\}$ are therefore those of the Laplace--Beltrami operator of the metric of \zcref{s:sigma-body},
\[
 \Delta_{\mathcal M_1^0} = \partial_B \big( (B^2 - 1) \partial_B \big) + \frac{1}{B^2 - 1} \partial_{\theta_{\mathrm B}}^2 + \partial_F \big( (1 - F^2) \partial_F \big) + \frac{1}{1 - F^2} \partial_{\theta_{\mathrm F}}^2 .
\]
The products $\widetilde{\mathcal D}_a \widetilde{\mathcal D}_b$ contribute to these coefficients only multiples of $\xi_{a'} \xi_{b'}$, which have no body. Since the coefficients in \eqref{e:res-polar-form} are functions, we conclude that
\[
 a_{x \theta} = a_{\theta_{\mathrm B} \theta_{\mathrm F}} = 0 , \qquad a_{\theta_{\mathrm B} \theta_{\mathrm B}} = \frac{1}{B^2 - 1} , \qquad a_{\theta_{\mathrm F} \theta_{\mathrm F}} = \frac{1}{1 - F^2} .
\]

\emph{Step 4 (the first-order terms).} We write each product $\widetilde{\mathcal D}_a \widetilde{\mathcal D}_b$ with $a < b$ as half the difference $\widetilde{\mathcal D}_a \widetilde{\mathcal D}_b - \widetilde{\mathcal D}_b \widetilde{\mathcal D}_a$ plus half the anticommutator. The phases commute with the operators $\mathcal D_a$, and
\[
 \widetilde{\mathcal D}_a \widetilde{\mathcal D}_b = \tfrac12 \big( \widetilde{\mathcal D}_a \widetilde{\mathcal D}_b - \widetilde{\mathcal D}_b \widetilde{\mathcal D}_a \big) + \tfrac12 e^{\iu (c_a + c_b)(\theta_{\mathrm B} - \theta_{\mathrm F})} \{\mathcal D_a, \mathcal D_b\} , \qquad \{\mathcal D_a, \mathcal D_b\} = \iu \sigma_a \delta_{a' b} \partial_+ .
\]
Since $c_a + c_{a'} = 0$, the anticommutators contribute multiples of $\partial_+$ with coefficients that are functions of $(B, F)$. Combining this with Step 3, we find
\begin{equation}\label{e:res-polar-form2}
 -\mathsf C_1 = \Delta^{\mathrm s}_D + \frac{1}{B^2 - 1} \partial_{\theta_{\mathrm B}}^2 + \frac{1}{1 - F^2} \partial_{\theta_{\mathrm F}}^2 + b'_{\mathrm B} \, \partial_{\theta_{\mathrm B}} + b'_{\mathrm F} \, \partial_{\theta_{\mathrm F}} + \frac12 \sum_{a, b} \tilde g^{ab} \mathcal D_b \mathcal D_a ,
\end{equation}
where $b'_{\mathrm B}$ and $b'_{\mathrm F}$ are functions of $(B, F)$, and $(\tilde g^{ab})$ is an antisymmetric matrix such that $e^{-\iu (c_a + c_b)(\theta_{\mathrm B} - \theta_{\mathrm F})} \tilde g^{ab}$ is a function of $(B, F)$. We show in Step 5 that $\tilde g^{ab} = g^{ab}$.

We now show that $b'_{\mathrm B} = b'_{\mathrm F} = 0$. For superfunctions $f$ and $f'$ with compact support in the polar chart, we set
\[
 \langle f, f' \rangle = \int_D d^{-2} \int_0^{2\pi} \!\! \int_0^{2\pi} [f f']_{\mathrm{top}} \, \dd \theta_{\mathrm B} \dd \theta_{\mathrm F} \, \dd B \dd F .
\]
By \zcref{l:sigma-casimir}\ref{i:sigma-casimir-symmetric} and \eqref{e:sigma-radial-compact}, the operator $-\mathsf C_1$ is symmetric for this form. The first three terms of \eqref{e:res-polar-form2} are symmetric, since
\[
 \Delta^{\mathrm s}_D = d^2 \partial_B \big( d^{-2} (B^2 - 1) \partial_B \big) + d^2 \partial_F \big( d^{-2} (1 - F^2) \partial_F \big) .
\]
Integrating by parts in the odd variables and in the angles, we find that, for homogeneous $f$,
\[
 \langle \mathcal D_a f, f' \rangle = -(-1)^{|f|} \langle f, \mathcal D_a f' \rangle , \qquad
 \langle \mathcal D_b \mathcal D_a f, f' \rangle = -\langle f, \mathcal D_a \mathcal D_b f' \rangle .
\] Since $\mathcal D_a$ annihilates $\tilde g^{ab}$ and $\tilde g^{ab}$ is antisymmetric, the last term of \eqref{e:res-polar-form2} is symmetric. The remaining term $b'_{\mathrm B} \partial_{\theta_{\mathrm B}} + b'_{\mathrm F} \partial_{\theta_{\mathrm F}}$ is antisymmetric, by an integration by parts in the angles. Being also symmetric, it vanishes.

\emph{Step 5 (the odd coefficients).} It remains to show that $\tilde g^{ab} = g^{ab}$. Since $e^{-\iu (c_a + c_b)(\theta_{\mathrm B} - \theta_{\mathrm F})} \tilde g^{ab}$ is a function of $(B, F)$, it suffices to compute bodies. Let $a < b$. We have
\[
 \mathcal D_{a_2} \mathcal D_{a_1} (\xi_a \xi_b) = \delta_{a_1 a} \delta_{a_2 b} - \delta_{a_1 b} \delta_{a_2 a} , \qquad
 \Delta^{\mathrm s}_D (d^2) = d \, \Delta_D d = 2d(B + F) ,
\]
where the second identity follows from \eqref{e:sigma-singlet-operator}. Inserting these identities into \eqref{e:res-polar-form2}, we obtain
\begin{equation}\label{e:res-polar-test}
 -\mathsf C_1 (d^2 \xi_a \xi_b) = 2d(B + F) \, \xi_a \xi_b + d^2 \tilde g^{ab} ,
\end{equation}
whose body is $d^2 \tilde g^{ab}$. By \zcref{l:sigma-polar}\ref{i:sigma-polar-entries}, the superfunction $d^2 \xi_a \xi_b$ is, up to sign, the product of two of the odd entries $Q^{\mathrm{BF}}_{\mathrm{RR}} = d \xi_1$, $Q^{\mathrm{FB}}_{\mathrm{RR}} = -d \xi_2$, $Q^{\mathrm{BF}}_{\mathrm{AA}} = -d \xi_3$, and $Q^{\mathrm{FB}}_{\mathrm{AA}} = d \xi_4$, and \zcref{l:res-entries} computes the body of $-\mathsf C_1$ on such products.

We apply \eqref{e:res-carre} to the six pairs $a < b$, with the bodies of the entries of $Q_0$. For $(a, b) = (1, 2)$, we take $(\mu, \nu, \mu', \nu') = (\mathrm{RB}, \mathrm{RF}, \mathrm{RF}, \mathrm{RB})$, and for $(a, b) = (1, 4)$, we take $(\mu, \nu, \mu', \nu') = (\mathrm{RB}, \mathrm{RF}, \mathrm{AF}, \mathrm{AB})$; the other pairs are analogous. This yields the bodies
\begin{gather*}
 -\mathsf C_1 \big( Q^{\mathrm{BF}}_{\mathrm{RR}} Q^{\mathrm{FB}}_{\mathrm{RR}} \big) \big|_\emptyset = -\mathsf C_1 \big( Q^{\mathrm{BF}}_{\mathrm{AA}} Q^{\mathrm{FB}}_{\mathrm{AA}} \big) \big|_\emptyset = -2 (BF - 1) , \\
 -\mathsf C_1 \big( Q^{\mathrm{BF}}_{\mathrm{RR}} Q^{\mathrm{FB}}_{\mathrm{AA}} \big) \big|_\emptyset = -2 \, Q^{\mathrm{BB}}_{\mathrm{RA}} Q^{\mathrm{FF}}_{\mathrm{AR}} \big|_\emptyset = 2 \iu \big( (B^2 - 1)(1 - F^2) \big)^{1/2} e^{\iu (\theta_{\mathrm B} - \theta_{\mathrm F})} , \\
 -\mathsf C_1 \big( Q^{\mathrm{FB}}_{\mathrm{RR}} Q^{\mathrm{BF}}_{\mathrm{AA}} \big) \big|_\emptyset = 2 \, Q^{\mathrm{FF}}_{\mathrm{RA}} Q^{\mathrm{BB}}_{\mathrm{AR}} \big|_\emptyset = -2 \iu \big( (B^2 - 1)(1 - F^2) \big)^{1/2} e^{-\iu (\theta_{\mathrm B} - \theta_{\mathrm F})} ,
\end{gather*}
for the pairs $(1, 2)$, $(3, 4)$, $(1, 4)$, and $(2, 3)$. For $(1, 3)$ and $(2, 4)$, the entry $Q_{\mu\nu'}$ in \eqref{e:res-carre} is odd, and the body vanishes. We compare these bodies with the body of \eqref{e:res-polar-test}, using
\[
 Q^{\mathrm{BF}}_{\mathrm{RR}} Q^{\mathrm{FB}}_{\mathrm{RR}} = -d^2 \xi_1 \xi_2 , \quad
 Q^{\mathrm{BF}}_{\mathrm{AA}} Q^{\mathrm{FB}}_{\mathrm{AA}} = -d^2 \xi_3 \xi_4 , \quad
 Q^{\mathrm{BF}}_{\mathrm{RR}} Q^{\mathrm{FB}}_{\mathrm{AA}} = d^2 \xi_1 \xi_4 , \quad
 Q^{\mathrm{FB}}_{\mathrm{RR}} Q^{\mathrm{BF}}_{\mathrm{AA}} = d^2 \xi_2 \xi_3 ,
\]
and we find $\tilde g^{ab} = g^{ab}$ for all $a < b$. Together with \eqref{e:res-polar-form2}, this proves \eqref{e:res-polar}.
\end{proof}

\begin{remark}\label{r:res-polar-check}
The formula \eqref{e:res-polar} is also confirmed by exact computer algebra, with the supplementary scripts in the folder \texttt{polar}. The script \texttt{verify\_tangency\_exact.py} computes the sixteen fields $\widehat{E_{ij}}$ in the polar chart and checks \eqref{e:sigma-action} on all entries of $Q$, and \texttt{verify\_op\_exact.py} checks \eqref{e:res-polar} on the superfunctions $\xi^I h$ with $h \in \{1, x_a, x_a x_b\}$, which determine a second-order operator (its output is in \texttt{verify\_op\_exact.log}).
\end{remark}

\subsection{Freezing at the noncompact boundary}

We now pass to the scaled variables. Let $\hat z \in (0, 1]$, and let $f$ be an even superfunction on $\{B > 1\}$ of charge $(m, 0)$. By \eqref{e:res-charge}, we may write
\begin{equation}\label{e:res-components}
 f = \sum_{I \ \mathrm{even}} e^{\iu (m - c_I) \theta_{\mathrm B}} \xi^I f_I(q, \mathbf e) , \qquad q = \hat z B ,
\end{equation}
where $f_I$ is a function of $q$ and of the point $\mathbf e \in S^2$, with charge $c_I$ under the rotations of $S^2$ about its axis. The superfunction $f$ is smooth if and only if the functions $f_I$ are smooth on $(\hat z, \infty) \times S^2$, and we call $(f_I)_I$ the \emph{components} of $f$. Let $\Delta_{S^2} = \partial_F((1 - F^2) \partial_F) + (1 - F^2)^{-1} \partial_{\theta_{\mathrm F}}^2$ denote the Laplace operator of $S^2$. We define
\begin{equation}\label{e:res-scalar-generator}
 \Delta_{\hat z} = (q^2 - \hat z^2) \partial_q^2 + 2 \hat z \, \frac{\hat z - qF}{q - \hat z F} \, \partial_q + \Delta_{S^2} + \frac{2 \hat z (1 - F^2)}{q - \hat z F} \, \partial_F .
\end{equation}
The first two terms form the generator of $q_s$ in \eqref{e:res-scaled-sde}. The last two generate a Brownian motion on $S^2$ with a drift, since the vector field $(1 - F^2) \partial_F$ is the gradient of $F$ on $S^2$, which is smooth.

\begin{lemma}\label{l:res-freezing}
Let $k \ge 1$, $|m| \le k$, and $\hat z \in (0, 1]$. There exist a constant $C_k$ and a matrix $\mathcal V_{\hat z} = \mathcal V_{\hat z, m}$ indexed by the even subsets of $\{1, 2, 3, 4\}$, with entries that are smooth functions of $(q, \mathbf e) \in (\hat z, \infty) \times S^2$, such that the following holds. For every smooth even superfunction $f$ on $\{B > 1\}$ of charge $(m, 0)$, the components of $-\mathsf G_{1, \hat z} f$ are
\begin{equation}\label{e:res-generator-limit}
 \big( -\mathsf G_{1, \hat z} f \big)_I = \big( \Delta_{\hat z} - (q - \hat z F) \big) f_I + \sum_J (\mathcal V_{\hat z})_{IJ} f_J ,
 \qquad
 \|\mathcal V_{\hat z}(q, \mathbf e)\| \le C_k \frac{\hat z}{q} \quad \text{for } q \ge 2 \hat z .
\end{equation}
Moreover, the source satisfies
\begin{equation}\label{e:res-frozen-source}
 \hat z \, \mathfrak s = q \, \mathfrak s_0 + \hat z \, \mathfrak r_{\hat z} , \qquad
 \mathfrak s_0 = (1 + \cos\theta_{\mathrm B}) \Big( 1 + \frac{n_{\mathrm R} + n_{\mathrm A}}{2} \Big) + \frac{\cos\theta_{\mathrm B}}{4} n_{\mathrm R} n_{\mathrm A} ,
\end{equation}
where the coefficients of $\mathfrak r_{\hat z}$ are bounded by an absolute constant on $\{B > 1\}$, uniformly in $\hat z$.
\end{lemma}

In the scaled variables, the generator acts on the components as the scalar operator $\Delta_{\hat z}$ of the singlet diffusion with a spherical angle, plus a matrix potential that vanishes at the noncompact boundary. The source becomes multiplication by $q$ times the element $\mathfrak s_0$, which depends only on $\theta_{\mathrm B}$ and on the odd variables. In the limit, the generator and the source leave the variables $\theta_{\mathrm B}$ and $\xi$ fixed.

\begin{proof}
We use \zcref{l:res-polar} and the substitution $B = q/\hat z$, for which $\partial_B = \hat z \partial_q$. Recall that
\[
 \Delta^{\mathrm s}_D = (B^2 - 1) \partial_B^2 + \frac{2(1 - BF)}{B - F} \partial_B + (1 - F^2) \partial_F^2 - 2F \partial_F + \frac{2(1 - F^2)}{B - F} \partial_F .
\]
In the variable $q$, we have
\[
 (B^2 - 1) \partial_B^2 = (q^2 - \hat z^2) \partial_q^2 , \qquad
 \frac{2(1 - BF)}{B - F} \partial_B = 2 \hat z \, \frac{\hat z - qF}{q - \hat z F} \, \partial_q , \qquad
 \frac{2(1 - F^2)}{B - F} = \frac{2 \hat z (1 - F^2)}{q - \hat z F} ,
\]
Comparing with \eqref{e:res-scalar-generator}, we see that the operator
\[
 \Delta^{\mathrm s}_D + \frac{1}{1 - F^2} \, \partial_{\theta_{\mathrm F}}^2
\]
acts on each component as $\Delta_{\hat z}$. By \eqref{e:res-d-polar}, the multiplication by $\hat z d_1$ is the multiplication by $q - \hat z F$.

We next show that the remaining terms of \eqref{e:res-polar} act on the components as a matrix. By \eqref{e:res-components}, the operator $\partial_{\theta_{\mathrm B}}$ acts on the component of $\xi^I$ as multiplication by $\iu (m - c_I)$, and the term with $\partial_{\theta_{\mathrm B}}^2$ contributes the diagonal entries
\[
 -\frac{(m - c_I)^2}{B^2 - 1} = -\frac{(m - c_I)^2 \hat z^2}{q^2 - \hat z^2} .
\]

For the odd part, note that $\partial_+$ acts on every superfunction of charge $(m, 0)$ as multiplication by $\iu m$, since the coefficient of $\xi^I$ in \eqref{e:res-charge} has the phase charges $m - c_I$ and $c_I$. Multiplication by $\xi_a$ and the derivatives $\partial_{\xi_a}$ preserve the sum of the two charges, so the operators $\mathcal D_a$ act on the coefficients of superfunctions of charge $(m, 0)$ as finite matrices with entries in $\{0, \pm 1, \pm \frac{m}{2}\}$. The last term of \eqref{e:res-polar} acts as a matrix whose entries are linear combinations of the $g^{ab}$, with coefficients bounded in terms of $k$. In the components, the phases $e^{\pm \iu \theta_{\mathrm B}}$ of $g^{14}$ and $g^{23}$ are absorbed by the change of $c_I$, and the factors
\[
 (1 - F^2)^{1/2} e^{\mp \iu \theta_{\mathrm F}}
\]
are smooth functions of $\mathbf e$. We let $\mathcal V_{\hat z}$ be the sum of these two matrices.

Let $B \ge 2$. The bounds $B - F \ge B - 1$ and $(B - 1)^2 \ge B^2/4$ give
\begin{gather*}
 |g^{12}| = |g^{34}| \le \frac{2 (B + 1)}{(B - 1)^2} \le \frac{12}{B} , \qquad
 |g^{14}| = |g^{23}| \le \frac{2B}{(B - 1)^2} \le \frac 8B , \\
 \frac{(m - c_I)^2 \hat z^2}{q^2 - \hat z^2} \le \frac{4 (k + 1)^2}{3 B^2} .
\end{gather*}
Since $1/B = \hat z/q$, these bounds imply the bound on $\mathcal V_{\hat z}$ in \eqref{e:res-generator-limit}.

Finally, \eqref{e:res-source-polar} gives \eqref{e:res-frozen-source} with
\begin{align*}
 \mathfrak r_{\hat z} &= \frac{(q^2 - \hat z^2)^{1/2} - q}{\hat z} \cos\theta_{\mathrm B} \Big( 1 + \frac{n_{\mathrm R} + n_{\mathrm A}}{2} + \frac{n_{\mathrm R} n_{\mathrm A}}{4} \Big) - \frac F2 (n_{\mathrm R} + n_{\mathrm A}) \\
 &\quad - \frac\iu2 (1 - F^2)^{1/2} \big( e^{\iu \theta_{\mathrm F}} \xi_1 \xi_4 - e^{-\iu \theta_{\mathrm F}} \xi_2 \xi_3 \big) ,
\end{align*}
and \eqref{e:res-coefficients} gives
\[
 \big| (q^2 - \hat z^2)^{1/2} - q \big| \le \hat z . \qedhere
\]
\end{proof}

\section{The permanent residue}\label{s:res-permanent}

We now prove the second main result of this section. Its proof extends the coupling argument of \zcref{t:res-scalar} to the matrix potential of \zcref{l:res-freezing}. This is the most technical step of the section.

\begin{lemma}\label{l:res-permanent}
Let $k \ge 2$, $0 < X_- \le X_+ < \infty$, and $\delta \in (0, 1/2]$. Then
\begin{equation}\label{e:res-permanent}
 \lim_{z \downarrow 0} z^{k - 1} \mathfrak p^{X, z}_k(x_1, \dots, x_k) = k (2k - 3)!! \, M_k^X(x_1, \dots, x_k) ,
\end{equation}
uniformly for $X \in [X_-, X_+]$ and $(x_1, \dots, x_k)$ such that $\delta \le x_1$, $x_k \le 1 - \delta$, and $x_{j + 1} - x_j \ge \delta$ for $1 \le j \le k - 1$.
\end{lemma}

The constant $k(2k - 3)!!$ is the constant $\varkappa_{k, k!}$ of \eqref{e:extract-constant}, which the extraction theorem requires for the moment measures of \zcref{s:coarse} whose weights are squared permanents of eigenvector entries (\zcref{d:coarse-permanent}).

We fix the notation for the proof. We use the scaled times $s_0 = X x_1$, $s_j = X (x_{j + 1} - x_j)$ for $1 \le j \le k - 1$, and $s_k = X (1 - x_k)$, which lie in $[s_*, T]$ with $s_* = X_- \delta$ and $T = X_+$. We let $0 < \hat z \le \hat z_0 = \min(1, X_-)$. Since $e^{-t \mathsf G_{X, z}} = e^{-Xt \mathsf G_{1, \hat z}}$, we have
\[
 \mathfrak p^{X, z}_k = \hat z^{-k} \mathcal B_1 \big( \Psi^{(\hat z)}_{s_0}, \mathfrak c_1 \big) .
\]
Here $\Psi^{(\hat z)}_{s_0}$ stands for the invariant superfunction $e^{-s_0 \mathsf G_{1, \hat z}} 1$, whose radial representative, in the variables $(q, F)$, is the function $\Psi^{(\hat z)}_{s_0}$ of \eqref{e:res-rescaling}. The \emph{partial products} $\mathfrak c_j$ are defined by
\begin{equation}\label{e:res-chain-pieces}
 \mathfrak c_k = \hat z \, \mathfrak s \, e^{-s_k \mathsf G_{1, \hat z}} 1 , \qquad
 \mathfrak c_j = \hat z \, \mathfrak s \, e^{-s_j \mathsf G_{1, \hat z}} \mathfrak c_{j + 1} , \quad 1 \le j \le k - 1 .
\end{equation}
We define the \emph{frozen partial products} by
\begin{equation}\label{e:res-frozen-chain}
 \mathfrak c^0_j = \mathfrak s_0^{k - j + 1} \varphi_j , \qquad
 \varphi_k = q \, \Upsilon_{s_k} , \qquad
 \varphi_j = q \, \mathcal T_{s_j} \varphi_{j + 1} , \quad 1 \le j \le k - 1 ,
\end{equation}
where $\mathfrak s_0$ is the element of \eqref{e:res-frozen-source} and $\varphi_j$ is a function of $q$. The proof has four steps. We first prove a Feynman--Kac formula for semigroup products away from the corner (Step 1) and a polynomial bound (Step 2). We then show that $\mathfrak c_j \to \mathfrak c^0_j$ (Step 3), and we integrate over $q$ (Step 4). In the first three steps, the norm $\| \cdot \|$ of a semigroup product at a point is the maximum of the moduli of its components \eqref{e:res-components}, over the finitely many charges $|m| \le k$ and even $I$.

We also use the diffusion of the scalar part of the generator. For $q > 2 \hat z$ and $\mathbf e \in S^2$, let $(q_u, \mathbf e_u)$ denote the diffusion on $(\hat z, \infty) \times S^2$ with generator $\Delta_{\hat z}$, started at $(q, \mathbf e)$. Its radial part $q_u$ is driven by a Brownian motion $\beta$, and the motion on $S^2$ by an independent one. The coefficients of $\Delta_{\hat z}$ are smooth for $q > \hat z$, and the diffusion is well defined up to the hitting time $\tau_2$ of $\{q = 2 \hat z\}$, which corresponds to $B = 2$. By \eqref{e:res-scalar-generator}, the process $(q_u, F_u)$, with $F_u$ the height of $\mathbf e_u$, solves the equation of the scaled singlet diffusion in \eqref{e:res-scaled-sde} up to $\tau_2$. We need the following bounds for it.

\begin{lemma}\label{l:res-radial}
Let $T > 0$ and $n \ge 1$. There exists $C$ such that for all $0 < \hat z \le 1$, $q > 2 \hat z$, and $\mathbf e \in S^2$,
\begin{equation}\label{e:res-radial-moments}
 \E \sup_{u \le T} q_{u \wedge \tau_2}^n \le C q^n , \qquad
 \E q_{u \wedge \tau_2}^{-2} \le e^{10 u} q^{-2} , \quad u \ge 0 ,
\end{equation}
and
\begin{equation}\label{e:res-exit}
 \Prob(\tau_2 \le T) \le \exp\Big( -\frac{(\log(q/(2 \hat z)) - 3T)^2}{4T} \Big) , \qquad q \ge 2 \hat z e^{3T} .
\end{equation}
Moreover, for every compact set $\mathcal K \subset (0, \infty)$,
\begin{equation}\label{e:res-tight}
 \lim_{R \to \infty} \sup_{\hat z \le 1, \, q \in \mathcal K, \, \mathbf e \in S^2} \Prob \big( q_u \notin [R^{-1}, R] \text{ for some } u \le T \wedge \tau_2 \big) = 0 .
\end{equation}
\end{lemma}

\begin{proof}
For $u < \tau_2$, we have $q_u > 2 \hat z$, and \eqref{e:res-coefficients} bounds the drift of $q_u$ by $2 \hat z \le q_u$ and its diffusion coefficient by $\sqrt 2 \, q_u$. It\^o's formula and the Burkholder--Davis--Gundy inequality give the first bound in \eqref{e:res-radial-moments}. Further, the drift of $q_u^{-2}$ satisfies
\[
 -2 q_u^{-3} \cdot 2 \hat z \, \frac{\hat z - q_u F_u}{q_u - \hat z F_u} + 6 (q_u^2 - \hat z^2) q_u^{-4} \le 10 q_u^{-2} ,
\]
and $q_u^{-2} \le (2 \hat z)^{-2}$ before $\tau_2$. Taking expectations of the stopped process and applying Gronwall's inequality, we obtain the second bound.

As in the proof of \zcref{l:res-envelope}, the process $\log q_u - \log q + 3u$ is bounded below by a continuous martingale with quadratic variation at most $2u$, for $u < \tau_2$. The exponential martingale inequality implies \eqref{e:res-exit} and the lower half of \eqref{e:res-tight}. The upper half follows from the first bound in \eqref{e:res-radial-moments} and Markov's inequality.
\end{proof}

The proof also needs the regularity of semigroup products for small values of the last time $s_n$ in \eqref{e:sigma-chain}, since the Feynman--Kac formula below evaluates them there. This regularity is proved in \zcref{l:sigma-chains}. The semigroup products of \zcref{d:res-chain} are semigroup products \eqref{e:sigma-chain} with the multipliers $\mathfrak s$ (\zcref{l:sigma-multipliers}), and we apply \zcref{l:sigma-chains} with $X = 1$, $z_0 = 1$, $z = \hat z \in (0, 1]$, and times in $[0, T]$. We use part \ref{i:sigma-chains-compact} of \zcref{l:sigma-chains}, which is the last assertion of \zcref{p:sigma-regular}\ref{i:sigma-regular-uniform}, to bound semigroup products on the compact set $\{B \le 3\}$ of $\mathcal M_1^0$, which contains the corner, in Step 2 below, uniformly in $\hat z$ and in the times, and its part \ref{i:sigma-chains-time} for the regularity up to time zero, at fixed $\hat z$. These parts bound coefficients in the odd generators $\chi_a$. Recall that these are the coefficients in the coordinates of a section (the regular coordinates of \zcref{d:sigma-target}), and that the translated charts of \zcref{s:sigma-weighted} are the charts $x \mapsto g' x g'^{-1}$ obtained from one fixed chart at $\Lambda$ by the action of an element $g' \in G_0$. In polar coordinates, part \ref{i:sigma-chains-time} implies the following corollary.

\begin{corollary}\label{c:res-chains-polar}
Let $0 < \hat z \le 1$, let $f \in \mathfrak S_k$ be a semigroup product of charge $(m, 0)$, and let $r \ge 0$. The components \eqref{e:res-components} of $e^{-v \mathsf G_{1, \hat z}} f$ are smooth functions of $(v, q, \mathbf e) \in [0, \infty) \times (\hat z, \infty) \times S^2$, and they solve
\begin{equation}\label{e:res-component-equation}
 \partial_v u = \big( \Delta_{\hat z} - (q - \hat z F) + \mathcal V_{\hat z} \big) u \qquad \text{on } \{q > 2 \hat z\} .
\end{equation}
Moreover, there exist $N$ and $C$ such that these components and their derivatives of order at most two are bounded by $C (1 + B)^N$ on $\{B \ge 2\}$, for all $v \in [0, r]$.
\end{corollary}

\begin{proof}
By \zcref{l:sigma-chains}\ref{i:sigma-chains-time}, with $X = 1$, $z = \hat z$, and the multipliers $\mathfrak s$, the map
\[
 (v, Q) \mapsto \big( e^{-v \mathsf G_{1, \hat z}} f \big)(Q) , \qquad (v, Q) \in [0, \infty) \times \mathcal M_1^0 ,
\]
is smooth, also at $v = 0$. It solves $\partial_v u = -\mathsf G_{1, \hat z} u$, and \zcref{l:res-freezing} turns this equation into \eqref{e:res-component-equation}. The weighted bound in \zcref{l:sigma-chains}\ref{i:sigma-chains-time} and the Sobolev embedding theorem on the balls of the translated charts show that, for some $N$, the coefficients of $e^{-v \mathsf G_{1, \hat z}} f$ in the translated charts, and their derivatives of order at most two, are bounded by $C (1 + B)^N$, uniformly for $v \in [0, r]$.

It remains to pass to the polar chart on $\{B \ge 2\}$. We write $Q_0 = g \Lambda g^{-1}$ with a body element $g = \diag(g_{\mathrm B} | g_{\mathrm F})$. We may choose $g_{\mathrm B}$ as a smooth function of $(B, \theta_{\mathrm B})$ whose entries are bounded, with their derivatives, by $C B^{1/2}$ on $\{B \ge 2\}$ (a boost of rapidity $\operatorname{arccosh} B$), and $g_{\mathrm F}$ as a smooth function of $\mathbf e$ on each of two open sets that cover $S^2$. Then, by \eqref{e:sigma-polar}, we have
\[
 Q = g \, e^{-g^{-1} \Theta_\xi g} \Lambda e^{g^{-1} \Theta_\xi g} \, g^{-1} .
\]
In the translated chart centered at the body point $Q_0$, the coordinates of $Q$ are therefore a fixed smooth function of the odd matrix $g^{-1} \Theta_\xi g$. This matrix is linear in $\xi$, with coefficients bounded by $C B$. The transition between the two charts and its derivatives are thus bounded by powers of $B$, and the chain rule transfers the bounds to the components.
\end{proof}

\begin{proof}[Proof of \zcref{l:res-permanent}]
\emph{Step 1 (a Feynman--Kac formula).} Let $(q_u, \mathbf e_u)$ and $\tau_2$ be as in \zcref{l:res-radial}, and let $\mathcal E_u$ be the matrix solution of
\[
 \dd \mathcal E_u = \mathcal E_u \, \mathcal V_{\hat z}(q_u, \mathbf e_u) \dd u , \qquad \mathcal E_0 = \Id , \qquad
 \|\mathcal V_{\hat z}(q_u, \mathbf e_u)\| \le \frac{C_k \hat z}{q_u} \le C_k \quad (u < \tau_2) ,
\]
where the bound is \eqref{e:res-generator-limit}. Gronwall's inequality implies
\begin{equation}\label{e:res-gronwall}
 \|\mathcal E_u\| \le e^{C_k u} , \qquad
 \|\mathcal E_u - \Id\| \le C_k e^{C_k u} \hat z \int_0^u q_v^{-1} \dd v , \qquad u \le \tau_2 .
\end{equation}

Let $f \in \mathfrak S_k$ be a semigroup product of charge $(m, 0)$ and $r \ge 0$. By \zcref{c:res-chains-polar}, the components of $e^{-v \mathsf G_{1, \hat z}} f$ are smooth in $(v, q, \mathbf e)$, also at $v = 0$, they solve \eqref{e:res-component-equation}, and they grow at most polynomially in $B$, uniformly for $v \in [0, r]$. We apply It\^o's formula to the process
\[
 \mathcal E_v \exp\Big( -\int_0^v (q_w - \hat z F_w) \dd w \Big) \big( e^{-(r - v) \mathsf G_{1, \hat z}} f \big)(q_v, \mathbf e_v) , \qquad v \le \tau_2 \wedge r .
\]
The drift of this process vanishes. The polynomial bound on the components, \eqref{e:res-gronwall}, and \eqref{e:res-radial-moments} bound it by an integrable random variable. Hence its martingale part is a true martingale, and taking expectations, we obtain
\begin{equation}\label{e:res-stopped-fk}
 \big( e^{-r \mathsf G_{1, \hat z}} f \big)(q, \mathbf e)
 = \E \Big[ \mathcal E_{\tau_2 \wedge r} \exp\Big( -\int_0^{\tau_2 \wedge r} (q_v - \hat z F_v) \dd v \Big) \big( e^{-(r - \tau_2 \wedge r) \mathsf G_{1, \hat z}} f \big)(q_{\tau_2 \wedge r}, \mathbf e_{\tau_2 \wedge r}) \Big] ,
\end{equation}
as an identity between vectors of components, at points with $q > 2 \hat z$.

\emph{Step 2 (a polynomial bound).} We claim that for $0 \le n \le k$, there exists $C$ such that
\begin{equation}\label{e:res-polynomial-bound}
 \big\| e^{-r \mathsf G_{1, \hat z}} \mathfrak s \, e^{-r_1 \mathsf G_{1, \hat z}} \mathfrak s \cdots \mathfrak s \, e^{-r_n \mathsf G_{1, \hat z}} 1 \big\| \le C (1 + B)^n
\end{equation}
on $\{B > 1\}$ (at points with $B \le 3$, the norm is the maximum of the coefficients in the regular coordinates), for all $0 < \hat z \le \hat z_0$, $r \in [0, T]$, and $r_1, \dots, r_n \in [s_*, T]$. We argue by induction on $n$. Let $f = 1$ if $n = 0$, and
\[
 f = \mathfrak s \, e^{-r_1 \mathsf G_{1, \hat z}} \cdots e^{-r_n \mathsf G_{1, \hat z}} 1
\]
if $n \ge 1$. The entries of $Q^{\mathrm{BB}}$ are bounded by $CB$. Together with the induction hypothesis, this implies
\[
 \|f\| \le C (1 + B)^n \qquad \text{on } \{B > 1\} .
\]

We first bound $e^{-r \mathsf G_{1, \hat z}} f$ on the compact set $\{B \le 3\}$. This superfunction is a semigroup product \eqref{e:sigma-chain} with the multipliers $\mathfrak s$ and times in $[0, T]$. We apply \zcref{l:sigma-chains}\ref{i:sigma-chains-compact} with $X = 1$, $z_0 = 1$, $z = \hat z$, and the compact set $\{B \le 3\}$ of $\mathcal M_1^0$. It bounds the coefficients of $e^{-r \mathsf G_{1, \hat z}} f$ on $\{B \le 3\}$, uniformly in $r \in [0, T]$ and $0 < \hat z \le \hat z_0$; this includes times $r$ close to zero.

We now insert these bounds on $\{B \le 3\}$ into \eqref{e:res-stopped-fk}, at points with $B > 2$. The last factor in \eqref{e:res-stopped-fk} is bounded by a constant on the event $\{\tau_2 \le r\}$, where it is evaluated at $B = 2$. On the complementary event, it reduces to $f(q_r, \mathbf e_r)$, and
\[
 \|f(q_r, \mathbf e_r)\| \le C (1 + B_r)^n = C \hat z^{-n} (\hat z + q_r)^n , \qquad B_r = \frac{q_r}{\hat z} .
\]
Using \eqref{e:res-gronwall}, the nonnegativity of the killing and the moment bound
\[
 \E (\hat z + q_{r \wedge \tau_2})^n \le C (\hat z + q)^n = C \hat z^n (1 + B)^n ,
\]
we obtain \eqref{e:res-polynomial-bound}. Since $\mathfrak c_j$ is $\hat z^{k - j + 1}$ times a semigroup product with $k - j + 1$ sources, \eqref{e:res-polynomial-bound} with $r = 0$ gives
\begin{equation}\label{e:res-chain-bound}
 \|\mathfrak c_j\| \le C \hat z^{k - j + 1} (1 + B)^{k - j + 1} = C (\hat z + q)^{k - j + 1} , \qquad 1 \le j \le k .
\end{equation}
For the frozen partial products, we differentiate
\[
 \mathcal T_s \varphi(q) = \E \big[ \varphi(q e^{g_1(s)}) e^{-q A_s} \big]
\]
in $q$ and argue by induction, using that $e^{g_1(s)}$ and $A_s$ have moments of all orders. We find
\[
 |\varphi_j(q)| + |\varphi_j'(q)| \le C (1 + q)^{k - j + 1} , \qquad 1 \le j \le k .
\]

\emph{Step 3 (the partial products freeze).} We show by downward induction on $j$ that $\mathfrak c_j \to \mathfrak c^0_j$ as $\hat z \to 0$, componentwise, uniformly for $q$ in compact subsets of $(0, \infty)$, for $\mathbf e \in S^2$, and for the times in $[s_*, T]$. For $j = k$, \eqref{e:res-frozen-source} gives
\[
 \mathfrak c_k = (q \, \mathfrak s_0 + \hat z \, \mathfrak r_{\hat z}) \Psi^{(\hat z)}_{s_k} , \qquad \mathfrak c^0_k = q \, \mathfrak s_0 \Upsilon_{s_k} ,
\]
and \eqref{e:res-side} gives the claim.

For the induction step, let $j < k$, $s = s_j$, and $q > 0$, and take $\hat z$ so small that $q \ge 2 \hat z e^{3T}$. By \eqref{e:res-frozen-source} and \eqref{e:res-chain-bound}, it suffices to show that
\[
 \lim_{\hat z \to 0} e^{-s \mathsf G_{1, \hat z}} \mathfrak c_{j + 1} = \mathfrak s_0^{k - j} \mathcal T_s \varphi_{j + 1} .
\]
Let $q^0_u = q e^{g_1(u)}$, with $g_1$ built from the Brownian motion $\beta$ of Step 1, so that
\[
 \mathfrak s_0^{k - j} \mathcal T_s \varphi_{j + 1}(q) = \E \big[ e^{-\kappa^0} \mathfrak c^0_{j + 1}(q^0_s) \big] , \qquad \kappa^0 = \int_0^s q^0_u \dd u .
\]
We compare this with \eqref{e:res-stopped-fk} for $f = \mathfrak c_{j + 1}$ and $r = s$, and we set
\[
 \kappa = \int_0^{\tau_2 \wedge s} (q_u - \hat z F_u) \dd u .
\]

We first consider the event $\{\tau_2 \le s\}$. There, the integrand of the frozen expectation is bounded by $C (1 + q^0_s)^k$, and the integrand of \eqref{e:res-stopped-fk} by a constant, by \eqref{e:res-polynomial-bound} at $B = 2$ and \eqref{e:res-gronwall}. The probability of this event tends to zero by \eqref{e:res-exit}, so the Cauchy--Schwarz inequality shows that its contribution tends to zero.

We now turn to the event $\{s < \tau_2\}$, on which the difference of the integrands is bounded by
\[
 \big( \|\mathcal E_s - \Id\| + |\kappa - \kappa^0| \big) \|\mathfrak c_{j + 1}(q_s, \mathbf e_s)\|
 + \|\mathfrak c_{j + 1}(q_s, \mathbf e_s) - \mathfrak c^0_{j + 1}(q_s)\|
 + \|\mathfrak c^0_{j + 1}(q_s) - \mathfrak c^0_{j + 1}(q^0_s)\| .
\]
We bound the three terms in turn. The proof of \eqref{e:res-coupling} rests on the equation of $q_u$ in \eqref{e:res-scaled-sde} and on the bounds \eqref{e:res-coefficients}. Both hold for the present process up to $\tau_2$, since its pair $(q_u, F_u)$ solves \eqref{e:res-scaled-sde} there, and the same proof shows that
\[
 \E \sup_{u \le s \wedge \tau_2} |q_u - q^0_u|^2 \le C \hat z^2 , \qquad \E \big[ |\kappa - \kappa^0|^2 ; s < \tau_2 \big] \le C \hat z^2 .
\]
By \eqref{e:res-gronwall}, the Cauchy--Schwarz inequality and \eqref{e:res-radial-moments}, we have
\[
 \E \big[ \|\mathcal E_s - \Id\|^2 ; s < \tau_2 \big] \le C \hat z^2 \int_0^s \E q_{u \wedge \tau_2}^{-2} \dd u \le C \hat z^2 q^{-2} .
\]
Together with \eqref{e:res-chain-bound}, the moment bounds of \zcref{l:res-radial} and the Cauchy--Schwarz inequality, these bounds show that the expectation of the first term tends to zero.

The expectation of the second term tends to zero by the induction hypothesis on the event $\{q_s \in [R^{-1}, R]\}$. On the complementary event, we use \eqref{e:res-chain-bound}, the bound on $\varphi_{j + 1}$ and the tightness \eqref{e:res-tight}, and we let $R \to \infty$ after $\hat z \to 0$.

The third term is at most
\[
 \|\mathfrak s_0\|^{k - j} \sup |\varphi'_{j + 1}| \, |q_s - q^0_s| ,
\]
with the supremum over the segment between $q_s$ and $q^0_s$. Its expectation is $O(\hat z)$, by the bound on $\varphi'_{j + 1}$, the moment bounds, and the coupling. All these bounds are uniform in the stated parameters. We multiply by $\hat z \mathfrak s$ and use \eqref{e:res-frozen-source}. This completes the induction step, since
\[
 q \mathfrak s_0 \cdot \mathfrak s_0^{k - j} \mathcal T_s \varphi_{j + 1} = \mathfrak s_0^{k - j + 1} \varphi_j = \mathfrak c^0_j .
\]

\emph{Step 4 (integration).} Let $\chi \in C^\infty(\R)$ satisfy $\chi = 1$ on $(-\infty, 3]$ and $\chi = 0$ on $[4, \infty)$. The superfunction $\chi(d_1)$ is invariant, with radial representative $\chi(d)$, by \eqref{e:res-d-polar}. Since $B \ge d - 1$, the function $1 - \chi(d)$ vanishes on $\{B < 2\}$, and $\chi(d)$ vanishes outside the compact set $\{d \le 4\}$. We split
\[
 \mathcal B_1 \big( \Psi^{(\hat z)}_{s_0}, \mathfrak c_1 \big) = \int \chi(d_1) \Psi^{(\hat z)}_{s_0} \mathfrak c_1 + \int \big( 1 - \chi(d_1) \big) \Psi^{(\hat z)}_{s_0} \mathfrak c_1 .
\]
\zcref[S]{p:sigma-regular}\ref{i:sigma-regular-uniform} and \eqref{e:res-chain-pieces} bound the coefficients of the first integrand in regular coordinates by $C \hat z^k$, on its compact support. Hence, by \eqref{e:sigma-integral}, the first integral is $O(\hat z^k)$, which is $o(\hat z)$ since $k \ge 2$.

The second integrand is supported in $\{B \ge 2\}$, and we use \eqref{e:res-polar-integral}. The functions $\Psi^{(\hat z)}_{s_0}$ and $\chi(d)$ have no odd variables in the polar chart, and
\[
 \big[ (1 - \chi(d)) \Psi^{(\hat z)}_{s_0} \mathfrak c_1 \big]_{\mathrm{top}} = (1 - \chi(d)) \Psi^{(\hat z)}_{s_0} [\mathfrak c_1]_{\mathrm{top}} .
\]
We substitute $q = \hat z B$, for which
\[
 (B - F)^{-2} \dd B = \hat z (q - \hat z F)^{-2} \dd q , \qquad d = \frac{q - \hat z F}{\hat z} .
\]
We obtain
\[
 \hat z^{k - 1} \mathfrak p^{X, z}_k + o(1) = \int_{2 \hat z}^\infty \int_{-1}^1 \Big( 1 - \chi\Big( \frac{q - \hat z F}{\hat z} \Big) \Big) \frac{\Psi^{(\hat z)}_{s_0}(q, F)}{(q - \hat z F)^2} \big\langle [\mathfrak c_1]_{\mathrm{top}} \big\rangle (q, F) \dd F \dd q ,
\]
where $\langle \cdot \rangle$ denotes the average over $\theta_{\mathrm B}$ and $\theta_{\mathrm F}$.

For $q \ge 2 \hat z$ and $F \in [-1, 1]$, we have
\[
 q - \hat z F \ge q - \hat z \ge \frac q2 .
\]
Therefore \zcref{l:res-envelope} with $t_0 = s_*$ and \eqref{e:res-chain-bound} bound the integrand by
\[
 C q^{-2} (\hat z + q)^k \, \bar\Upsilon_{s_*, T}(q) \le C q^{k - 2} \bar\Upsilon_{s_*, T}(q) ,
\]
which is integrable since $k \ge 2$. By Step 3 and \eqref{e:res-side}, the integrand converges to
\[
 q^{-2} \Upsilon_{s_0}(q) \big\langle [\mathfrak s_0^k]_{\mathrm{top}} \big\rangle \varphi_1(q) ,
\]
uniformly for $q$ in compact subsets of $(0, \infty)$, $F \in [-1, 1]$, and the parameters. Splitting the integral over $q$ at $R^{-1}$ and $R$, as in the proof of \zcref{t:res-scalar}, we conclude that, uniformly in the parameters,
\begin{equation}\label{e:res-frozen-limit}
 \lim_{\hat z \downarrow 0} \hat z^{k - 1} \mathfrak p^{X, z}_k
 = 2 \, \big\langle [\mathfrak s_0^k]_{\mathrm{top}} \big\rangle \int_0^\infty q^{-2} \Upsilon_{s_0}(q) \varphi_1(q) \dd q ,
\end{equation}
where the factor two is the integral over $F$.

It remains to compute the constant. Let $t = 1 + \cos\theta_{\mathrm B}$. Since $n_{\mathrm R}^2 = n_{\mathrm A}^2 = 0$, the binomial expansion of
\[
 \mathfrak s_0^k = \Big( t + \frac t2 (n_{\mathrm R} + n_{\mathrm A}) + \frac{t - 1}{4} n_{\mathrm R} n_{\mathrm A} \Big)^k
\]
gives
\[
 [\mathfrak s_0^k]_{\mathrm{top}} = k t^{k - 1} \frac{t - 1}{4} + \binom k2 t^{k - 2} \frac{t^2}{2} = \frac k4 t^{k - 1} (kt - 1) .
\]
The averages of the powers of $t$ are
\[
 \frac{1}{2\pi} \int_0^{2\pi} (1 + \cos\theta)^n \dd \theta = 2^{-n} \binom{2n}{n} , \qquad n \ge 0 ,
\]
and we find
\[
 \big\langle [\mathfrak s_0^k]_{\mathrm{top}} \big\rangle = \frac k4 \Big( k \, 2^{-k} \binom{2k}{k} - 2^{1 - k} \binom{2k - 2}{k - 1} \Big) = \frac{k (2k - 3)!!}{2 (k - 2)!} .
\]
In the last step, we used the identities
\[
 k \binom{2k}{k} = 2(2k - 1) \binom{2k - 2}{k - 1} , \qquad \binom{2k - 2}{k - 1} = \frac{2^{k - 1} (2k - 3)!!}{(k - 1)!} .
\]
Finally, unwinding \eqref{e:res-frozen-chain}, we find
\[
 \varphi_1 = q \, \mathcal T_{s_1} q \cdots q \, \mathcal T_{s_{k - 1}} q \, \Upsilon_{s_k} ,
\]
and the first line of \eqref{e:res-hierarchy} identifies the integral in \eqref{e:res-frozen-limit} with $(k - 2)! \, X^{1 - k} M_k^X$. Thus
\[
 \lim_{z \downarrow 0} z^{k - 1} \mathfrak p^{X, z}_k = X^{k - 1} \lim_{\hat z \downarrow 0} \hat z^{k - 1} \mathfrak p^{X, z}_k = X^{k - 1} \cdot 2 \cdot \frac{k (2k - 3)!!}{2 (k - 2)!} \cdot \frac{(k - 2)!}{X^{k - 1}} M_k^X = k (2k - 3)!! \, M_k^X ,
\]
which is \eqref{e:res-permanent}.
\end{proof}

\chapter{Local intensities and the inverse participation ratio}\label{s:intensity}

In this section, we prove \zcref{t:intensity,t:profile}. In \zcref{l:int-contact-residue}, we also prove that $z \widetilde K_X(x; z) \to 2\mathcal C_X(x, x)$ as $z \downarrow 0$, which, together with \zcref{t:res-scalar}, identifies the eigenvector correlations as the residues of the kernels of \zcref{d:kernels}.

The proof has three steps. First, \zcref{t:interface}(b) expresses the limits of the expected products of two resolvent entries at a fixed damping as pairings in the rank-one sigma model, with explicit multipliers at the sites. We evaluate these pairings with the supersymmetric localization of \zcref{l:sigma-localization} and with the rank-one calculus of \zcref{s:int-rank-one}, which reduces retarded-covariant matrices of superfunctions to a value at the corner of $D$ and a function that evolves by the radial diffusion of \zcref{s:sigma-scalar}. As explained in \zcref{r:iface-onsite}, one site and two distinct sites have different multipliers, and this is the origin of the contact kernel $\widetilde K_X$. For an infinite wire, the corresponding distinction between coincident and nearby points, with the weight $B/(B - F)$ of \eqref{e:intro-Kc}, was found by Skvortsov and Ostrovsky \cite[(7)--(8)]{skvortsov2007local}. Second, the extraction theorem \zcref{t:extract-main} converts the limits at fixed damping into the expected densities of $N^2 \sum_\alpha w_\alpha(i) w_\alpha(j) \delta_{x_\alpha}$, which give the profile. The full two-energy intensity requires the separation measure of the pair also away from its atom. We identify it from its values at coinciding energies, using that it is even, which we prove in \zcref{l:int-even}. Third, the inverse participation ratio is a sum over all sites, and the sites near the ends of the chain are controlled by \zcref{t:interface}(c). Its limit is evaluated exactly in \zcref{p:int-exact}.

In the physics literature, eigenvector statistics of band matrices in this regime were derived from the one-dimensional supersymmetric sigma model by Fyodorov and Mirlin; see \cite[Section~3.2]{mirlin2000statistics} and the references there. In particular, the limit $2 + 2X/3$ of $N\langle \IPR(u_\alpha) \rangle_{E, r}$ agrees with their prediction \cite{fyodorov1992analytical,fyodorov1994statistical}, and its expansion to second order in $X$ appears in \cite[(12), (17)]{fyodorov1995mesoscopic}.

\paragraph{Conventions.} We keep the conventions of \zcref{s:extract}, and in particular the energies $E_* < E_{\mathrm{mid}} < E_{\mathrm{out}}$ of \eqref{e:iface-energies}. We write $s = s_E$, so that $\kappa_E^2 + s^2 = 1$ with $\kappa_E = E/2$, and we set $z = 2\pi\eps$ for a damping $\eps > 0$. We fix $\delta \in (0, 1/2)$, and we call a site $i$ \emph{interior} if $\delta \le i/N \le 1 - \delta$. Statements are along sequences as in \zcref{s:extract}; uniform versions follow by \zcref{r:extract-uniform} or by the same argument.

\section{Local sources}\label{s:int-sources}

We use \zcref{t:interface} at rank $k = 1$, with $\mathbf u = 0$ and $\mathbf b = \eps$, and with local sources at one or two interior sites. We abbreviate $T(\mathbf Y) = T_N^{(1)}(0, \eps; \mathbf Y)$ for the local source function of \zcref{d:iface-local}, and we write
\[
 z_\pm = E \pm \iu\eta, \qquad \eta = \frac{\eps}{a_N}, \qquad G^\pm = G(z_\pm) .
\]
Recall the supermatrix $\mathcal G(Q) = -\kappa_E \Id + \iu s Q$ of \eqref{e:iface-orbit-resolvent} and the multipliers $\mathfrak j^{(\alpha)}$ of \eqref{e:iface-multiplier}. For a $(2|2)$ supermatrix $M$, whose indices are a flavor ($\mathrm R$ or $\mathrm A$) and a type ($\mathrm B$ or $\mathrm F$), we write $M^{\mathrm{BB}}_{\mathrm{RA}}$ for the entry with boson-boson type, retarded row, and advanced column, and similarly for the other entries. We let $E_{\mathrm{RR}}$ and $E_{\mathrm{AA}}$ denote the matrix units of the two flavors.

\begin{lemma}\label{l:int-sources}
Let $i < j$ be sites, and let $t, t'$ be complex parameters. The following derivatives at $\mathbf Y = 0$ hold, where the sources not listed vanish, and each line gives the multipliers at the sites, in the notation of \eqref{e:iface-jets}.
\begin{enumerate}[label=(\alph*)]
\item For $Y^{\mathrm F} = t E_{\mathrm{RR}}$ at $i$, we have $\partial_t T = -\E G^+_{ii}$, with the multiplier $-\mathcal G^{\mathrm{FF}}_{\mathrm{RR}}$.
\item For $Y^{\mathrm F} = t E_{\mathrm{RR}}$ at $i$ and $Y^{\mathrm F} = t' E_{\mathrm{AA}}$ at $j$, we have $\partial_t \partial_{t'} T = \E G^+_{ii} G^-_{jj}$, with the multipliers $-\mathcal G^{\mathrm{FF}}_{\mathrm{RR}}$ at $i$ and $-\mathcal G^{\mathrm{FF}}_{\mathrm{AA}}$ at $j$, whose signs cancel in the product. Exchanging $E_{\mathrm{RR}}$ and $E_{\mathrm{AA}}$ gives $\E G^-_{ii} G^+_{jj}$, with the multipliers exchanged.
\item For $Y^{\mathrm F} = t E_{\mathrm{RR}}$ at $i$ and $Y^{\mathrm F} = t' E_{\mathrm{RR}}$ at $j$, we have $\partial_t \partial_{t'} T = \E (G^+_{ii} G^+_{jj} - G^+_{ij} G^+_{ji})$, with the multiplier $-\mathcal G^{\mathrm{FF}}_{\mathrm{RR}}$ at both sites. For $Y^{\mathrm B} = t E_{\mathrm{RR}}$ at $i$ and $Y^{\mathrm B} = t' E_{\mathrm{RR}}$ at $j$, we have $\partial_t \partial_{t'} T = \E (G^+_{ii} G^+_{jj} + G^+_{ij} G^+_{ji})$, with the multiplier $\mathcal G^{\mathrm{BB}}_{\mathrm{RR}}$ at both sites.
\item For $Y^{\mathrm B} = \diag(t, t')$ at $i$, we have $\partial_t \partial_{t'} T = \E G^+_{ii} G^-_{ii}$, with the multiplier
\begin{equation}\label{e:int-contact-multiplier}
 \mathcal G^{\mathrm{BB}}_{\mathrm{RR}} \mathcal G^{\mathrm{BB}}_{\mathrm{AA}} + \mathcal G^{\mathrm{BB}}_{\mathrm{RA}} \mathcal G^{\mathrm{BB}}_{\mathrm{AR}} .
\end{equation}
For $Y^{\mathrm B} = t E_{\mathrm{RR}}$ at $i$, we have $\frac12 \partial_t^2 T = \E (G^+_{ii})^2$, with the multiplier $(\mathcal G^{\mathrm{BB}}_{\mathrm{RR}})^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
At $\mathbf u = 0$ and $\mathbf b = \eps$, the energies and the matrices of \eqref{e:iface-Z} are
\[
 z^{\mathrm B}_\pm = z^{\mathrm F}_{1, \pm} = z_\pm , \qquad Z_{\mathrm F} = Z_{\mathrm B} = \diag(z_+, z_-) .
\]
With the flavors ordered as $\mathrm R, \mathrm A$, we have $t E_{\mathrm{RR}} = \diag(t, 0)$ and $t' E_{\mathrm{AA}} = \diag(0, t')$. Therefore (a) and the first identity in (b) are the two identities of \eqref{e:iface-examples}, and the first identity in (d) is the first identity of \zcref{r:iface-onsite}. The second identity in (b) is the computation of \eqref{e:iface-examples} with the two flavors exchanged.

For (c) and the last identity in (d), we compute in the same way. All sources listed are diagonal in the flavors, so that the numerator and the denominator in \eqref{e:iface-local} factor over the two flavors, and the factors without sources cancel. The sources are added to $z$, as in \zcref{d:iface-local}. For a matrix $A = t e_i e_i^* + t' e_j e_j^*$ and $z \in \{z_+, z_-\}$, we have $\det(z - H + A) = \det(z - H) \det(\Id - G(z) A)$, since $G(z) = -(z - H)^{-1}$, and
\begin{equation}\label{e:int-rank-two}
 \det\bigl(\Id - G(z) A\bigr) = 1 - t G_{ii} - t' G_{jj} + t t' (G_{ii} G_{jj} - G_{ij} G_{ji}) ,
\end{equation}
with all entries at $z$. Fermionic sources appear in the numerator, and the first part of (c) follows from \eqref{e:int-rank-two} directly. Bosonic sources appear in the denominator, and expanding the reciprocal of \eqref{e:int-rank-two} to second order, we find
\[
 \partial_t \partial_{t'} \det\bigl(\Id - G(z) A\bigr)^{-1} \big|_{t = t' = 0} = -(G_{ii} G_{jj} - G_{ij} G_{ji}) + 2 G_{ii} G_{jj} = G_{ii} G_{jj} + G_{ij} G_{ji} ,
\]
which is the second part of (c). When $Y^{\mathrm B} = t E_{\mathrm{RR}}$, the denominator contains the factor $1 - t G^+_{ii}$, and the last identity in (d) follows from $\frac12 \partial_t^2 (1 - t G^+_{ii})^{-1} = (G^+_{ii})^2$ at $t = 0$.

The multipliers come from the block formula for the superdeterminant of \zcref{l:grass-sdet}. The supermatrix $\Id - \mathcal G Y$ of \eqref{e:iface-multiplier} is block upper triangular when $Y = \diag(0 \mid Y^{\mathrm F})$ and block lower triangular when $Y = \diag(Y^{\mathrm B} \mid 0)$, which gives
\[
\begin{gathered}
 \Sdet\bigl(\Id - \mathcal G \diag(0 \mid Y^{\mathrm F})\bigr)^{-1} = \det\bigl(\Id - \mathcal G^{\mathrm{FF}} Y^{\mathrm F}\bigr) , \\
 \Sdet\bigl(\Id - \mathcal G \diag(Y^{\mathrm B} \mid 0)\bigr)^{-1} = \det\bigl(\Id - \mathcal G^{\mathrm{BB}} Y^{\mathrm B}\bigr)^{-1} ,
\end{gathered}
\]
where $\mathcal G^{\mathrm{FF}}$ and $\mathcal G^{\mathrm{BB}}$ are the diagonal blocks of $\mathcal G$. Distinct sites carry separate multipliers, and the multipliers follow by differentiating these expressions. The multiplier \eqref{e:int-contact-multiplier} for $Y^{\mathrm B} = \diag(t, t')$ is the second identity of \zcref{r:iface-onsite}. The fermionic factors have the first derivatives $-\mathcal G^{\mathrm{FF}}_{\mathrm{RR}}$ and $-\mathcal G^{\mathrm{FF}}_{\mathrm{AA}}$, and these signs cancel in pairs in (b) and (c). The same holds on the matrix side, where each fermionic first derivative carries the factor $-1$.
\end{proof}

\section{Pairings at rank one}\label{s:int-pairings}

We now evaluate the pairings that \zcref{t:interface}(b) produces from the multipliers of \zcref{l:int-sources}, with the rank-one calculus of \zcref{s:int-rank-one} at $z = 2\pi\eps$. Recall from there the generator and the semigroup
\[
 \mathsf G_{X, z} = X \mathsf C_1 + z \, d_1(Q) , \qquad d_1(Q) = \tfrac12 \Str(\Lambda Q) , \qquad U_t = e^{-t \mathsf G_{X, z}} .
\]
At $\mathbf u = 0$ and $\mathbf b = \eps$, we have $\Gamma(0, \eps \1) = \eps \Lambda$, so that $\pi \Str(Q \Gamma) = z \, d_1(Q)$, and $\mathsf G_{X, z}$ is the generator $\mathsf G_{X, \Gamma}$ of \eqref{e:iface-jets}. Using the symmetry of $\mathcal B_1$ under $U_t$ of \zcref{p:sigma-regular}(c), we see that the limits in \eqref{e:iface-jets} with one site $i$ and with two sites $i < j$, where $i/N \to x$ and $j/N \to y$, are
\begin{equation}\label{e:int-jet-limits}
 \mathcal B_1\bigl(U_x 1, \mathfrak j \, U_{1 - x} 1\bigr) ,
 \qquad
 \mathcal B_1\bigl(U_x 1, \mathfrak j \, U_{y - x} \, \mathfrak j' \, U_{1 - y} 1\bigr) ,
\end{equation}
where $\mathfrak j$ and $\mathfrak j'$ are the multipliers at the sites, which act by multiplication.

Recall that $U_t 1$ is an invariant superfunction with the radial representative $\Psi_t$ and the value one at the corner, by fact \ref{i:int-radial} of \zcref{s:int-rank-one}, and we denote it by $\Psi_t$, as in the proof of \zcref{l:sigma-jets}. We write $f_0 = f_\emptyset(\Lambda)$ for the value at the corner of a superfunction $f$. For the multipliers of \zcref{l:int-sources}(a)--(c), which are diagonal entries of $\mathcal G$, the pairings are those of \zcref{l:int-pairings}. For the contact multiplier of \zcref{l:int-sources}(d), we use the radial integration formula \zcref{l:sigma-radial-integral}, with the top coefficients $[A]_{\mathrm{top}}$ and their phase averages $\langle A \rangle_{\mathrm{top}}$ of \zcref{l:sigma-polar}\ref{i:sigma-polar-top}, and the localization fact \ref{i:int-localization}.

The contact multiplier contains the off-diagonal entries of the boson-boson block. By \zcref{l:sigma-polar}\ref{i:sigma-polar-top}, the average over the phases of their top coefficient is
\begin{equation}\label{e:int-offdiag-top}
 \bigl\langle Q^{\mathrm{BB}}_{\mathrm{RA}} Q^{\mathrm{BB}}_{\mathrm{AR}} \bigr\rangle_{\mathrm{top}} = -(B^2 - F^2) = -d(B + F) .
\end{equation}
Only this average enters the radial integration formula \zcref{l:sigma-radial-integral}.

\begin{lemma}\label{l:int-contact}
Let $\delta \le x \le 1 - \delta$. Then
\begin{equation}\label{e:int-contact}
\begin{gathered}
 \mathcal B_1\Bigl(\Psi_x, \bigl(\mathcal G^{\mathrm{BB}}_{\mathrm{RR}} \mathcal G^{\mathrm{BB}}_{\mathrm{AA}} + \mathcal G^{\mathrm{BB}}_{\mathrm{RA}} \mathcal G^{\mathrm{BB}}_{\mathrm{AR}}\bigr) \Psi_{1 - x}\Bigr) = 1 + 2s^2 \widetilde K_X(x; z) , \\
 \mathcal B_1\bigl(\Psi_x, (\mathcal G^{\mathrm{BB}}_{\mathrm{RR}})^2 \Psi_{1 - x}\bigr) = (-\kappa_E + \iu s)^2 .
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathfrak c$ denote the multiplier \eqref{e:int-contact-multiplier}. Inserting $\mathcal G = -\kappa_E\Id + \iu s Q$, we have
\[
 \mathfrak c = \kappa_E^2 - \iu s\kappa_E \bigl(Q^{\mathrm{BB}}_{\mathrm{RR}} + Q^{\mathrm{BB}}_{\mathrm{AA}}\bigr) - s^2 \bigl(Q^{\mathrm{BB}}_{\mathrm{RR}} Q^{\mathrm{BB}}_{\mathrm{AA}} + Q^{\mathrm{BB}}_{\mathrm{RA}} Q^{\mathrm{BB}}_{\mathrm{AR}}\bigr) .
\]
At $\Lambda$, we have $Q^{\mathrm{BB}}_{\mathrm{RR}} = 1$, $Q^{\mathrm{BB}}_{\mathrm{AA}} = -1$, and $Q^{\mathrm{BB}}_{\mathrm{RA}} = 0$, so that
\[
 \mathfrak c_0 = \kappa_E^2 - \iu s \kappa_E (1 - 1) + s^2 = 1 .
\] By \zcref{l:sigma-polar}\ref{i:sigma-polar-entries}, the second term of $\mathfrak c$ is a sum of terms with $n_{\mathrm R}$ or $n_{\mathrm A}$ alone, and $[Q^{\mathrm{BB}}_{\mathrm{RR}} Q^{\mathrm{BB}}_{\mathrm{AA}}]_{\mathrm{top}} = -d^2$. Combining this with \eqref{e:int-offdiag-top}, we find
\[
 \langle \mathfrak c \rangle_{\mathrm{top}} = s^2 \bigl(d^2 + d(B + F)\bigr) = 2s^2 B d .
\]

The functions $\Psi_x$ and $\Psi_{1 - x}$ are invariant, so they depend only on $(B, F)$ in the polar chart, and
\[
 \frac{\langle \Psi_x \mathfrak c \Psi_{1 - x} \rangle_{\mathrm{top}}}{d^2} = 2s^2 \, \frac{B}{d} \, \Psi_x \Psi_{1 - x} .
\]
The right side is integrable on $D$. Indeed, $B/d$ is integrable near the corner, and $\Psi_x \Psi_{1 - x} \le C(1 + B)^{-3}$ by \zcref{l:sigma-scalar}\ref{i:sigma-scalar-tails}, for every $z > 0$. Applying \zcref{l:sigma-radial-integral}, with the corner term $\mathfrak c_0 = 1$, and using the definition \eqref{e:intro-Kc} of $\widetilde K_X$, we obtain the first identity in \eqref{e:int-contact}. The second integrand is advanced-invariant, with the value $(-\kappa_E + \iu s)^2$ at $\Lambda$, and fact \ref{i:int-localization} of \zcref{s:int-rank-one} applies.
\end{proof}

\begin{remark}\label{r:int-gue}
The constant $2s^2$ and the weight $B/d$ can be checked against the GUE. If we set $X = 0$ in \zcref{d:kernels}, then $\Psi_t = e^{-tzd}$, and a direct computation gives
\[
 K_0(x, y; z) = \frac{1 - e^{-2z}}{z^2} = 2 I_{\GUE}(z) , \qquad \widetilde K_0(x; z) = \int_D \frac{B}{d} e^{-zd} \dd B \dd F = \frac1z + I_{\GUE}(z) .
\]
A single site carries the additional term $1/z$, whose residue doubles the coincident-eigenvalue contribution, in agreement with the exact identity $\E |u(i)|^4 = \frac{2N}{N + 1} (\E |u(i)|^2)^2$ for Haar-distributed eigenvectors, whose factor tends to two as $N \to \infty$.
\end{remark}

The contact kernel and the diagonal value of $K_X$ have the same residue at $z = 0$, up to the factor two of \zcref{t:res-scalar}.

\begin{lemma}\label{l:int-contact-residue}
Let $0 < X_- \le X_+ < \infty$. Uniformly for $X \in [X_-, X_+]$ and $\delta \le x \le 1 - \delta$,
\begin{equation}\label{e:int-contact-residue}
 \lim_{z \downarrow 0} z \widetilde K_X(x; z) = 2\mathcal C_X(x, x) .
\end{equation}
\end{lemma}

\begin{proof}
The definitions \eqref{e:intro-K} at $y = x$ and \eqref{e:intro-Kc} give
\[
 \widetilde K_X(x; z) - K_X(x, x; z) = \int_D \frac{F}{d} \Psi_x \Psi_{1 - x} \dd B \dd F .
\]
Let $0 < z \le X_-$. Recall that $\Psi_x \Psi_{1 - x}$ takes values in $[0, 1]$, and note that $1/d$ is integrable on $[1, 2] \times [-1, 1]$. For $B \ge 2$, we have
\[
 \frac{|F|}{d} \le \frac{1}{B - 1} \le \frac2B , \qquad \Psi_x \Psi_{1 - x} \le \min\bigl(1, \bar\Upsilon(zB/X)\bigr) ,
\]
where the second bound is \eqref{e:res-envelope-original}. Substituting $q = zB/X$, we obtain
\[
 \bigl| \widetilde K_X(x; z) - K_X(x, x; z) \bigr| \le C + 4 \int_{2z/X}^\infty \min\bigl(1, \bar\Upsilon(q)\bigr) \frac{\dd q}{q} \le C\Bigl(1 + \log\frac{X_+}{z}\Bigr) ,
\]
where we used
\[
 \int_1^\infty \bar\Upsilon(q) \frac{\dd q}{q} \le \int_0^\infty \bar\Upsilon(q) \dd q < \infty ,
\]
which holds by \zcref{l:res-envelope}. Multiplying by $z$ and letting $z \downarrow 0$, we see that $z(\widetilde K_X - K_X(x, x; \cdot)) \to 0$ uniformly. Now \zcref{t:res-scalar} at $y = x$ implies \eqref{e:int-contact-residue}.
\end{proof}

\section{Local limits at positive damping}\label{s:int-balanced}

We now combine \zcref{t:interface}(b) with the pairings above. The result is the limit of the local densities at a fixed damping, at one or two interior sites, with no lower bound on the distance between the sites.

\begin{proposition}\label{p:int-balanced}
Let $|E| \le E_{\mathrm{out}}$, and let $i, j$ be interior sites such that $i/N \to x$, $j/N \to y$, $X_N(E) \to X \in (0, \infty)$, and $\1_{i = j}$ is constant. Let $\eps > 0$ and $z = 2\pi\eps$. Then $\E G^+_{ii} - (-\kappa_E + \iu s) \to 0$ and $\E \ell^\eps_{i, N}(0) \to 1$. If $i \ne j$, then
\begin{align}
 \E G^+_{ii} G^-_{jj} - 1 - s^2 K_X(x, y; z) &\longrightarrow 0, \qquad
 \E G^+_{ii} G^+_{jj} - (-\kappa_E + \iu s)^2 \longrightarrow 0, \label{e:int-balanced-distinct} \\
 \E \ell^\eps_{i, N}(0) \ell^\eps_{j, N}(0) &\longrightarrow 1 + \tfrac12 K_X(x, y; z) . \label{e:int-balanced-ldos}
\end{align}
If $i = j$, then
\begin{equation}\label{e:int-balanced-contact}
\begin{gathered}
 \E G^+_{ii} G^-_{ii} - 1 - 2s^2 \widetilde K_X(x; z) \to 0 , \\
 \E (G^+_{ii})^2 - (-\kappa_E + \iu s)^2 \to 0 , \\
 \E \ell^\eps_{i, N}(0)^2 \to 1 + \widetilde K_X(x; z) .
\end{gathered}
\end{equation}
\end{proposition}

\begin{proof}
Passing to subsequences, we may assume that $E$ converges, so that $\kappa_E$ and $s$ converge. We first consider two distinct sites, and we assume $i < j$ and $x \le y$; the case $i > j$ is the same, with the second form of \zcref{l:int-sources}(b) and of \eqref{e:int-pairing-cross}, and with $K_X$ extended symmetrically. By \zcref{t:interface}(b), \zcref{l:int-sources}(b), and \eqref{e:int-jet-limits}, $\E G^+_{ii} G^-_{jj}$ has the limit
\begin{multline*}
 \mathcal B_1\bigl(\Psi_x, (-\kappa_E + \iu s Q^{\mathrm{FF}}_{\mathrm{RR}}) U_{y - x} (-\kappa_E + \iu s Q^{\mathrm{FF}}_{\mathrm{AA}}) \Psi_{1 - y}\bigr) \\
 = \kappa_E^2 - \iu s\kappa_E (1 - 1) + (\iu s)^2 \bigl(-1 - K_X(x, y; z)\bigr) = 1 + s^2 K_X(x, y; z) ,
\end{multline*}
where we expanded the product, used \zcref{l:int-pairings}, and used $\kappa_E^2 + s^2 = 1$ in the last step.

Next, let $c \in \{\mathrm{BB}, \mathrm{FF}\}$. Expanding in the same way and using \eqref{e:int-pairing-one} and \eqref{e:int-pairing-same}, we find
\[
 \mathcal B_1\bigl(\Psi_x, (-\kappa_E + \iu s Q^c_{\mathrm{RR}}) U_{y - x} (-\kappa_E + \iu s Q^c_{\mathrm{RR}}) \Psi_{1 - y}\bigr) = \kappa_E^2 - 2\iu s\kappa_E - s^2 = (-\kappa_E + \iu s)^2 .
\]
By \zcref{l:int-sources}(c), with $c = \mathrm{FF}$ and $c = \mathrm{BB}$, the expectations $\E(G^+_{ii} G^+_{jj} - G^+_{ij} G^+_{ji})$ and $\E(G^+_{ii} G^+_{jj} + G^+_{ij} G^+_{ji})$ converge to $(-\kappa_E + \iu s)^2$. Taking their average, we find the second limit in \eqref{e:int-balanced-distinct}. For one site, the first two limits in \eqref{e:int-balanced-contact} follow from \zcref{l:int-sources}(d) and \zcref{l:int-contact}. Similarly, \zcref{l:int-sources}(a) and \eqref{e:int-pairing-one} imply that $\E G^+_{ii} \to -\kappa_E + \iu s$.

It remains to pass to the local densities. Recall that $\ell^\eps_{i, N}(0) = s^{-1} \Im G^+_{ii}$, and that $\overline{G_{jj}(z_+)} = G_{jj}(z_-)$ since $H$ is Hermitian. The identity $\Im a \Im b = \frac12 \Re(a\bar b - ab)$ gives
\[
 \E \ell^\eps_{i, N}(0) \ell^\eps_{j, N}(0) = \frac{1}{2s^2} \Re\bigl( \E G^+_{ii} G^-_{jj} - \E G^+_{ii} G^+_{jj} \bigr) .
\]
The kernels are real for real $z$, and
\[
 \Re(-\kappa_E + \iu s)^2 = \kappa_E^2 - s^2 = 1 - 2s^2 .
\]
Inserting the limits above, we find for $i \ne j$ and $i = j$, respectively,
\[
 \frac{1 + s^2 K_X - (1 - 2s^2)}{2s^2} = 1 + \frac12 K_X(x, y; z) , \qquad
 \frac{1 + 2s^2 \widetilde K_X - (1 - 2s^2)}{2s^2} = 1 + \widetilde K_X(x; z) ,
\]
which are \eqref{e:int-balanced-ldos} and the last limit in \eqref{e:int-balanced-contact}. Finally, $\E \ell^\eps_{i, N}(0) = s^{-1} \Im \E G^+_{ii}$ tends to one.
\end{proof}

We also need these limits at shifted centers, where the damping of \zcref{t:interface} is not fixed. The next lemma provides the necessary equicontinuity.

\begin{lemma}\label{l:int-equicontinuity}
For sites $i, j$, an energy $|E| \le E_{\mathrm{mid}}$, $u \in \R$, and $\eps > 0$, let
\[
 F_N(u, \eps) = \E G_{ii}\Bigl(E + \frac{u + \iu\eps}{a_N}\Bigr) G_{jj}\Bigl(E + \frac{u - \iu\eps}{a_N}\Bigr) .
\]
Then $F_N$ is Lipschitz on compact subsets of $\R \times (0, \infty)$, uniformly in $N$, the sites, and $E$. If $i, j$, $x, y$, and $X$ are as in \zcref{p:int-balanced} and $E = E_N \to E_0$, then, locally uniformly in $(u, \eps)$,
\[
 F_N(u, \eps) \longrightarrow
 \begin{cases}
  1 + s_{E_0}^2 K_X(x, y; 2\pi\eps) , & i \ne j , \\
  1 + 2s_{E_0}^2 \widetilde K_X(x; 2\pi\eps) , & i = j .
 \end{cases}
\]
\end{lemma}

\begin{proof}
For $w = E + (u + \iu\eps)/a_N$, we have
\[
 \partial_u G_{ii}(w) = \frac{(G(w)^2)_{ii}}{a_N} , \qquad \partial_\eps G_{ii}(w) = \frac{\iu (G(w)^2)_{ii}}{a_N} .
\] By the Cauchy--Schwarz inequality and the spectral decomposition,
\begin{equation}\label{e:int-ward-identity}
 \bigl|(G(w)^2)_{ii}\bigr| \le \sum_k |G_{ik}(w)|^2 = \frac{\Im G_{ii}(w)}{\Im w} = \frac{a_N}{\eps} \Im G_{ii}(w) .
\end{equation}
We first show that
\[
 \phi(\eps) = \Bigl(\E \bigl|G_{jj}(E' + \iu\eps/a_N(E'))\bigr|^2\Bigr)^{1/2}
\]
is bounded for $\eps$ in compact subsets of $(0, \infty)$, uniformly in $N$, $j$, and $|E'| \le E_{\mathrm{out}}$. Using \eqref{e:int-ward-identity} and the Cauchy--Schwarz inequality, we find
\[
 \bigl|\partial_\eps \phi(\eps)^2\bigr| \le \frac{2}{\eps} \, \phi(\eps) \, \Bigl(\E \bigl(\Im G_{jj}(E' + \iu\eps/a_N(E'))\bigr)^2\Bigr)^{1/2} .
\] The last factor is bounded by \zcref{l:extract-moments}, since $s_{E'}^{-1} \Im G_{jj}(E' + \iu\eps/a_N(E')) = \ell^\eps_{j, N}(0)$ at the energy $E'$. Therefore $\phi$ is Lipschitz on compact sets. At $\eps = 1$, $\phi$ is bounded by \zcref{t:interface}(c). The recentering of the proof of \zcref{l:extract-moments} extends this bound to the arguments in $F_N$.

Let $w_\pm = E + (u \pm \iu\eps)/a_N$. Using \eqref{e:int-ward-identity} once more, at $w_+$ and at $w_-$, where $\Im w_- = -\eps/a_N$, we find
\[
 |\partial_u F_N| + |\partial_\eps F_N| \le \frac{2}{\eps} \Bigl( \E\bigl[\Im G_{ii}(w_+) \, |G_{jj}(w_-)|\bigr] + \E\bigl[|G_{ii}(w_+)| \, \Im G_{jj}(w_+)\bigr] \Bigr) ,
\]
where we used that $|\Im G_{jj}(w_-)| = \Im G_{jj}(w_+)$, since $w_- = \overline{w_+}$ and $G_{jj}(\bar w) = \overline{G_{jj}(w)}$. The right side is bounded on compact sets, by the Cauchy--Schwarz inequality and the bounds just proved, and the Lipschitz bound follows.

For the convergence, let $E' = E + u/a_N$ and $\eps' = \eps\rho(E')/\rho(E)$, so that
\[
 E + \frac{u \pm \iu\eps}{a_N} = E' \pm \frac{\iu\eps'}{a_N(E')} .
\] Then $|E'| \le E_{\mathrm{out}}$ for $N$ large, and $\eps' - \eps$, $X_N(E') - X_N(E)$, and $s_{E'} - s_E$ tend to zero. The Lipschitz bound allows us to replace $\eps'$ by $\eps$ with an error $o(1)$. Since $E' \to E_0$, we also have $s_{E'} \to s_{E_0}$. Now \zcref{p:int-balanced} at the energy $E'$ implies the stated convergence for each $(u, \eps)$, and the Lipschitz bound makes it locally uniform.
\end{proof}

\section{The profile}\label{s:int-profile}

We now apply the extraction theorem to the pairs of sites.

\begin{proposition}\label{p:int-diagonal}
For sites $i, j$ and an energy $e$, let $f^{ij}_{N, e}$ denote the density of $N^2 \E \sum_\alpha w_\alpha(i) w_\alpha(j) \delta_{a_N(e)(\lambda_\alpha - e)}$. Then for every $R > 0$,
\begin{equation}\label{e:int-diagonal}
 \sup \Bigl| f^{ij}_{N, e}(u) - (1 + \1_{i = j}) \, \mathcal C_{X_N(e)}(i/N, j/N) \Bigr| \longrightarrow 0 ,
\end{equation}
where the supremum is over all interior sites $i, j$, all $|e| \le E_{\mathrm{mid}}$ and all $|u| \le R$. The convergence is uniform for $N/W^2$ in compact subsets of $(0, \infty)$.
\end{proposition}

\begin{proof}
By \zcref{r:extract-uniform}, it suffices to consider sequences of sites $i, j$ and energies $e$ along which $i/N \to x$, $j/N \to y$, $X_N(e) \to X$, and $\1_{i = j}$ is constant, and to prove that $f^{ij}_{N, e}$ converges locally uniformly to $c_* = (1 + \1_{i = j})\mathcal C_X(x, y)$. Indeed, $\mathcal C_X(x, y)$ is continuous in $(X, x, y)$, by dominated convergence in \zcref{d:brownian}, so that $c_* - (1 + \1_{i = j})\mathcal C_{X_N(e)}(i/N, j/N) \to 0$.

We apply \zcref{t:extract-main} at the energy $e$ with $k = 2$, $r_2 = 1$, and $\bm\Pi_N = \ell_{i, N} \otimes \ell_{j, N}$, which is dominated with $C_0 = 1$ and has the diagonal part
\[
 \bm\Pi_N^{\mathrm d} = N^2 \sum_\alpha w_\alpha(i) w_\alpha(j) \delta_{x_\alpha} .
\]
Using \eqref{e:extract-smoothing}, we write the left side of \eqref{e:extract-source} as
\[
 \int_{\R^2} P_\eps(t) P_\eps(v) \, \Pi_N(\dd t, \dd v) = \E \ell^\eps_{i, N}(0) \ell^\eps_{j, N}(0) ,
\]
and \zcref{p:int-balanced} shows that it converges to $\mathfrak f(2\pi\eps)$, where
\[
 \mathfrak f(z) = 1 + \tfrac12 K_X(x, y; z) \quad (i \ne j), \qquad \mathfrak f(z) = 1 + \widetilde K_X(x; z) \quad (i = j) .
\]
By \zcref{t:res-scalar} and \zcref{l:int-contact-residue}, we have $\lim_{z \downarrow 0} z \mathfrak f(z) = c_*$ in both cases. Since $\varkappa_{2, 1} = 1$, \zcref{t:extract-main} implies that the densities $f^{ij}_{N, e}$ of $\Pi_N^{\mathrm d}$ converge to $c_*$ locally uniformly.
\end{proof}

\begin{proof}[Proof of \zcref{t:profile}, first part]
Let $\bar r_N \downarrow 0$. We apply \zcref{c:extract-windows} with $k = 2$, $\chi = \phi$, $F_\alpha = w_\alpha(i) w_\alpha(j)$ and
\[
 \bar c_N(e) = (1 + \1_{i = j}) \, \mathcal C_{X_N(e)}(i/N, j/N) .
\]
These functions are bounded and equicontinuous in $|e| \le E_{\mathrm{mid}}$, uniformly in $N$ and in the sites, since $X_N(e) = N/((4 - e^2)W^2)$ is Lipschitz in $e$ uniformly for $N/W^2$ in a compact set, and $\mathcal C_X(x, y)$ is uniformly continuous on compact sets. The hypothesis of \zcref{c:extract-windows} is \eqref{e:int-diagonal} at $u = 0$.

For the rooted ratio, the densities $g_{N, e}$ of $N \E \sum_\alpha w_\alpha(i) \delta_{a_N(e)(\lambda_\alpha - e)}$ converge to one, uniformly for $|e| \le E_{\mathrm{mid}}$ and interior sites $i$. This follows from \zcref{c:extract-onepoint} and \zcref{r:extract-uniform}, since $\E \ell^\eps_{i, N}(0) \to 1$ by \zcref{p:int-balanced}. With these choices, \eqref{e:extract-window} becomes the statement for $N^2 \langle w_\alpha(i) w_\alpha(j) \rangle_{E, r}$, and \eqref{e:extract-rooted-window} yields \eqref{e:intro-profile} for $P_N(E, r; i, j)$. These limits hold uniformly over interior pairs, since the hypotheses do.
\end{proof}

\section{The two-energy intensity}\label{s:int-twoenergy}

We now turn to the full two-energy intensity, which requires the part of the separation measure of the pair away from zero. Let $i, j$ be interior sites and $|E| \le E_{\mathrm{mid}}$, and set $\Pi_N = \E[\ell_{i, N} \otimes \ell_{j, N}]$. By \zcref{l:extract-limits}, every vague limit of $\Pi_N$ along a subsequence with $i/N \to x$, $j/N \to y$, $X_N(E) \to X$, and constant $\1_{i = j}$ has the form
\begin{equation}\label{e:int-stationary}
 \Pi(\dd t, \dd v) = \dd t \, \nu_{x, y}(\dd(v - t)) ,
\end{equation}
where $\nu_{x, y}$ is a positive translation-bounded measure on $\R$. We call $\nu_{x, y}$ the \emph{separation measure} of the limit. Exchanging the two sites reflects the separation measure, so that the limit for $(j, i)$ has the separation measure $\nu_{x, y}(-\dd r)$. Therefore evenness of $\nu_{x, y}$ is equivalent to its symmetry in the two sites. This symmetry does not follow from exchanging the eigenvalue labels, and we derive it from the limits at coinciding energies.

\begin{lemma}\label{l:int-even}
Every separation measure $\nu = \nu_{x, y}$ in \eqref{e:int-stationary} is even.
\end{lemma}

\begin{proof}
Fix a subsequence along which $\Pi_N \to \Pi$ vaguely, with separation measure $\nu$ as in \eqref{e:int-stationary}. Passing to a further subsequence, we may assume that $E = E_N \to E_0$; this preserves $\Pi$ and $\nu$. Let $F_N$ be as in \zcref{l:int-equicontinuity}, which now shows that $F_N \to A$ locally uniformly on $\R \times (0, \infty)$, where
\[
 A(\eps) = 1 + s_{E_0}^2 K_X(x, y; 2\pi\eps) \quad (i \ne j) , \qquad A(\eps) = 1 + 2s_{E_0}^2 \widetilde K_X(x; 2\pi\eps) \quad (i = j) .
\]
The function $A$ is real and independent of $u$. With $w_\pm = u \pm \iu\eps$, we have $F_N(u, \eps) = \Phi_N(w_+, w_-)$, where
\[
 \Phi_N(w, w') = \E\, G_{ii}(E + w/a_N) \, G_{jj}(E + w'/a_N)
\]
is holomorphic in $(w, w')$ for $\Im w > 0 > \Im w'$, and $\partial_u^2 + \partial_\eps^2 = 4\partial_{w_+}\partial_{w_-}$. Using the spectral decomposition
\[
 G_{ii}(E + w/a_N) = \sum_\alpha \frac{a_N w_\alpha(i)}{x_\alpha - w} ,
\]
we find
\begin{equation}\label{e:int-laplacian}
 (\partial_u^2 + \partial_\eps^2) F_N(u, \eps) = 4\rho(E)^2 \int_{\R^2} \frac{\Pi_N(\dd t, \dd v)}{(t - u - \iu\eps)^2 (v - u + \iu\eps)^2} .
\end{equation}

As $N \to \infty$, the left side converges to $A''(\eps)$ in the sense of distributions on $\R \times (0, \infty)$, and $A''$ is real. By \zcref{l:extract-limits}(c), applied to the squared Cauchy kernels, and $\rho(E) \to \rho(E_0) > 0$, the right side converges locally uniformly along the subsequence to $4\rho(E_0)^2$ times the corresponding integral against $\Pi$. This continuous limit equals $A''$ as a distribution. Since $4\rho(E_0)^2$ is positive and real, the integral against $\Pi$ is real.

We compute this integral with \eqref{e:int-stationary}. For $a = 2\eps$, the residue theorem, applied in the upper half-plane at the double pole $t = \iu\eps$, gives
\[
 \int_\R \frac{\dd t}{(t - \iu\eps)^2 (t + r + \iu\eps)^2} = -\frac{4\pi\iu}{(r + \iu a)^3} , \qquad r \in \R .
\]
Substituting $t \mapsto t + u$, we conclude that
\[
 \Re \int_\R \frac{\nu(\dd r)}{(r + \iu a)^3} = 0 , \qquad a > 0 .
\]

Let $\nu_\pm$ denote the even and the odd part of $\nu$, so that $\nu_- = \frac12(\nu - \check\nu)$ with $\check\nu(\dd r) = \nu(-\dd r)$. Since
\[
 \overline{(r + \iu a)^{-3}} = -(-r + \iu a)^{-3} , \qquad r \in \R ,
\]
the integral of $(r + \iu a)^{-3}$ against the even measure $\nu_+$ is purely imaginary, and against the odd measure $\nu_-$ it is real. Therefore the function
\[
 T(w) = \int_\R \frac{\nu_-(\dd r)}{(r + w)^3}
\]
vanishes on the positive imaginary axis. Since $\nu$ is translation bounded, $T$ is holomorphic in the upper half-plane, and the identity theorem implies that $T = 0$ there. As $\nu_-$ is real, we have $T(\bar w) = \overline{T(w)}$, and $T = 0$ also in the lower half-plane.

Finally, write the Poisson convolution as
\[
 (P_a * \nu_-)(u) = \frac1\pi \int_\R \Im \frac{1}{r - u - \iu a} \, \nu_-(\dd r) .
\]
For fixed $a>0$, this real kernel and its first two derivatives in $u$ are bounded by $C(1+r^2)^{-1}$, locally uniformly in $u$. The translation boundedness of $|\nu_-|$ therefore makes these integrals absolutely convergent and justifies differentiating twice under the integral. Thus
\[
 \partial_u^2 (P_a * \nu_-)(u) = \frac2\pi \Im T(-u - \iu a) = 0 .
\]
The function $P_a * \nu_-$ is bounded, since $\nu$ is translation bounded. Being affine and bounded, it is constant, and being odd, it vanishes. Therefore $P_a * \nu = P_a * \check\nu$ for all $a > 0$, and \zcref{l:tools-poisson}(b) implies that $\nu = \check\nu$.
\end{proof}

We now identify the separation measure from its values at coinciding energies. For an even positive translation-bounded measure $\nu$ on $\R$, we define
\begin{equation}\label{e:int-even-transform}
 \mathcal F_\nu(w) = \int_\R \frac{w}{\pi(w^2 + r^2)} \, \nu(\dd r) , \qquad \Re w > 0 .
\end{equation}
The integrand is holomorphic in $w$ and bounded by $C(1 + r^2)^{-1}$ locally uniformly in $\Re w > 0$, so $\mathcal F_\nu$ is holomorphic. Using the evenness of $\nu$ and
\[
 \frac{w}{w^2 + r^2} = \frac12 \Bigl(\frac{1}{w - \iu r} + \frac{1}{w + \iu r}\Bigr) ,
\]
we find for $a > 0$ and $d \in \R$
\begin{equation}\label{e:int-even-values}
 \mathcal F_\nu(a) = (P_a * \nu)(0) , \qquad \Re \mathcal F_\nu(a - \iu d) = (P_a * \nu)(d) .
\end{equation}
In particular, the values $(P_a * \nu)(0)$ for $a > 0$ determine $\mathcal F_\nu$ by the identity theorem, hence all functions $P_a * \nu$ by \eqref{e:int-even-values}, hence $\nu$ by \zcref{l:tools-poisson}(b).

The uniform statement of \zcref{t:intensity} also needs the continuity of the kernels in all their arguments.

\begin{lemma}\label{l:int-continuity}
The map $(X, x, y, z) \mapsto K_X(x, y; z)$ is continuous on $(0, \infty) \times \{0 < x \le y < 1\} \times \{\Re z > 0\}$, and the map $(X, x, z) \mapsto \widetilde K_X(x; z)$ is continuous on $(0, \infty) \times (0, 1) \times \{\Re z > 0\}$.
\end{lemma}

\begin{proof}
We first remove $X$ by a change of time. The diffusion with generator $X\Delta_D$ is the diffusion with generator $\Delta_D$ at time $Xt$. With $w = z/X$, the definitions in \zcref{d:kernels} therefore imply that
\begin{equation}\label{e:int-time-change}
 e^{t(X\Delta_D - zd)} = e^{Xt(\Delta_D - wd)} , \qquad \Psi^{X, z}_t = \Psi^{1, w}_{Xt} .
\end{equation}
Inserting \eqref{e:int-time-change} into the definitions \eqref{e:intro-K} and \eqref{e:intro-Kc}, with $t_1 = Xx$, $t_2 = X(y - x)$, and $t_3 = X(1 - y)$, we have
\[
 K_X(x, y; z) = \int_D \Psi^{1, w}_{t_1} \, e^{t_2(\Delta_D - wd)} \Psi^{1, w}_{t_3} \dd B \dd F , \qquad
 \widetilde K_X(x; z) = \int_D \frac Bd \, \Psi^{1, w}_{t_1} \Psi^{1, w}_{X(1 - x)} \dd B \dd F .
\]

Let
\[
 f(t, p, w) = \bigl(e^{t(\Delta_D - wd)} 1\bigr)(p) .
\]
For fixed $w$ with $\Re w > 0$, $f$ is continuous in $(t, p)$ on $[0, \infty) \times D$, as shown in the proof of \zcref{l:sigma-scalar}\ref{i:sigma-scalar-singlet}. For fixed $(t, p)$, $f$ is holomorphic in $w$ by dominated convergence in the Feynman--Kac formula, and $|f| \le 1$. Cauchy's estimate therefore shows that $|\partial_w f| \le 1/\alpha$ on $\{\Re w \ge 2\alpha\}$, uniformly in $(t, p)$. Together with the continuity in $(t, p)$, this implies that $f$ is jointly continuous in $(t, p, w)$. By \eqref{e:intro-singlet},
\[
 \Psi^{1, w}_t(p) = 1 - w \, d(p) \int_0^t f(v, p, w) \dd v
\]
is then jointly continuous on $[0, \infty) \times D \times \{\Re w > 0\}$.

Next, let $(\tilde B_t, \tilde F_t)$ be the radial diffusion of \zcref{s:sigma-scalar} with $X = 1$, with generator $\Delta_D$. By the Markov property,
\[
 \bigl(e^{t_2(\Delta_D - wd)} \Psi^{1, w}_{t_3}\bigr)(p) = \E_p\Bigl[ \exp\Bigl(-w \int_0^{t_2} d(\tilde B_u, \tilde F_u) \dd u\Bigr) \Psi^{1, w}_{t_3}(\tilde B_{t_2}, \tilde F_{t_2}) \Bigr] .
\] When $(t_2, t_3, w)$ converges, the integrand converges almost surely, by the previous paragraph and the continuity of the paths, and it is bounded by one. The bounded convergence theorem then shows that this function is continuous in $(t_2, t_3, w)$ for every $p$.

Finally, fix a point in the domain of $K$ and a compact neighborhood of it on which $t_1, t_3 \ge \sigma > 0$, $t_1, t_2, t_3 \le T$ and $\Re w \ge a > 0$. Using \zcref{l:sigma-scalar}\ref{i:sigma-scalar-singlet},\ref{i:sigma-scalar-tails}, we bound the integrand of $K$ there by
\[
 \bigl|\Psi^{1, w}_{t_1}\bigr| \le \Psi^{1, a}_{t_1} \le \Psi^{1, a}_\sigma \le C(1 + B)^{-3} ,
\]
which is integrable on $D$. The continuity of $K$ follows by dominated convergence. For $\widetilde K$, we use the dominating function $(B/d) C (1 + B)^{-3}$, which is integrable since $B/d$ is integrable near the corner.
\end{proof}

\begin{proof}[Proof of \zcref{t:intensity}]
By the argument by contradiction of \zcref{r:extract-uniform}, it suffices to consider sequences of interior sites $i, j$ and of parameters $\eps_1, \eps_2 > 0$ and $u, v \in \R$, with $|E| \le E_*$, along which $i/N \to x$, $j/N \to y$, $X_N(E) \to X$, $\1_{i = j}$ is constant, and the parameters converge to positive dampings $\eps_1, \eps_2$ and real centers $u, v$. Passing to a further subsequence, we may assume that $\Pi_N = \E[\ell_{i, N} \otimes \ell_{j, N}]$ and its diagonal and off-diagonal parts converge vaguely, with the separation measure $\nu$ of \eqref{e:int-stationary}. It suffices to identify the limits along this subsequence.

By \eqref{e:extract-smoothing} and \zcref{l:extract-limits}(c), applied to the Poisson kernels with the converging parameters, $\E \ell^{\eps_1}_{i, N}(u) \ell^{\eps_2}_{j, N}(v)$ converges to
\[
 \int_\R \int_\R P_{\eps_1}(t - u) P_{\eps_2}(t + r - v) \dd t \, \nu(\dd r) = \int_\R P_{\eps_1 + \eps_2}(v - u - r) \, \nu(\dd r) = (P_{\eps_1 + \eps_2} * \nu)(u - v) ,
\]
where we used the semigroup property of the Poisson kernels and the evenness of $\nu$ from \zcref{l:int-even}. For $\eps_1 = \eps_2 = a/2$ and $u = v = 0$, \zcref{p:int-balanced} identifies the same limit. Comparing the two limits and using \eqref{e:int-even-values}, we find
\[
 \mathcal F_\nu(a) = 1 + \tfrac12 K_X(x, y; \pi a) \quad (i \ne j), \qquad \mathcal F_\nu(a) = 1 + \widetilde K_X(x; \pi a) \quad (i = j), \qquad a > 0 .
\]
The kernels are holomorphic in $\Re z > 0$ by \zcref{l:sigma-scalar}\ref{i:sigma-scalar-kernels}, and the identity theorem implies that $\mathcal F_\nu(w) = 1 + \frac12 K_X(x, y; \pi w)$, or $1 + \widetilde K_X(x; \pi w)$, for $\Re w > 0$. Applying \eqref{e:int-even-values} with $a = \eps_1 + \eps_2$ and $d = u - v$, so that $\pi(a - \iu d) = z$ in the notation of \zcref{t:intensity}, we obtain \eqref{e:intro-int-distinct} and \eqref{e:intro-int-contact}.

For the same-eigenvalue part, the diagonal part $\Pi_N^{\mathrm d}$ converges vaguely to $(1 + \1_{i = j})\mathcal C_X(x, y) \dd t$ by \zcref{p:int-diagonal}. We apply \zcref{l:extract-limits}(c) to $(\iota_2)_*\Pi_N^{\mathrm d}$, and we use
\[
 \int_\R P_{\eps_1}(t - u) P_{\eps_2}(t - v) \dd t = P_{\eps_1 + \eps_2}(u - v) .
\]
This shows that the sum in \eqref{e:intro-int-same} converges to $(1 + \1_{i = j})\mathcal C_X(x, y) P_{\eps_1 + \eps_2}(u - v)$. Since the limits do not depend on the subsequence and, by \zcref{l:int-continuity} and the continuity of $\mathcal C_X(x, y)$ in $(X, x, y)$, are continuous in all the parameters, the theorem follows.
\end{proof}

\section{Boundary control and the inverse participation ratio}\label{s:int-ipr}

The inverse participation ratio also involves the sites within distance $\delta N$ of the two ends, at which \zcref{t:interface}(b) is not available. We only need a uniform bound on the diagonal densities there.

\begin{lemma}\label{l:int-density}
For a site $i$ and an energy $e$, let $f^{ii}_{N, e}$ be as in \zcref{p:int-diagonal}. Then
\begin{equation}\label{e:int-density}
 \sup_N \sup_{1 \le i \le N} \sup_{|e| \le E_{\mathrm{mid}}} f^{ii}_{N, e}(0) < \infty .
\end{equation}
\end{lemma}

\begin{proof}
Let $\Pi^{\mathrm d}_N$ denote the measure $N^2 \E \sum_\alpha w_\alpha(i)^2 \delta_{x_\alpha}$, unfolded at $e$. Using
\[
 \sum_\alpha w_\alpha(i)^2 \1_{|x_\alpha| \le 1} \le \Bigl(\sum_\alpha w_\alpha(i) \1_{|x_\alpha| \le 1}\Bigr)^2
\]
and the lower bound $P_1 \ge P_1(1)$ on $[-1, 1]$, we find
\[
 \Pi^{\mathrm d}_N([-1, 1]) \le \E \bigl[\ell_{i, N}([-1, 1])^2\bigr] \le P_1(1)^{-2} \, \E\bigl[\ell^1_{i, N}(0)^2\bigr] \le C ,
\]
uniformly in all sites and in $|e| \le E_{\mathrm{mid}}$, by \zcref{l:extract-moments}. The density of $\Pi^{\mathrm d}_N$ is a Gaussian mixture with variance $\tau_N^2$, by \zcref{l:extract-gaussian}. Using \eqref{e:extract-mixture-bound} with $u_0 = 0$ and \eqref{e:extract-tau}, we conclude that
\[
 f^{ii}_{N, e}(0) \le \frac12 e^{1/(2\tau_N^2)} \, \Pi^{\mathrm d}_N([-1, 1]) \le C . \qedhere
\]
\end{proof}

\begin{proof}[Proof of \zcref{t:profile}, second part]
For a physical energy $e$, the measure
\[
 \frac1N \sum_{i = 1}^N N^2 \E \sum_\alpha w_\alpha(i)^2 \delta_{a_N(e)(\lambda_\alpha - e)} = N^2 \E \sum_\alpha F_\alpha \, \delta_{a_N(e)(\lambda_\alpha - e)} , \qquad F_\alpha = \frac1N \IPR(u_\alpha) ,
\]
has the density
\[
 f_{N, e} = \frac1N \sum_{i = 1}^N f^{ii}_{N, e} .
\] By \zcref{p:int-diagonal}, $f^{ii}_{N, e}(0) - 2\mathcal C_{X_N(e)}(i/N, i/N) \to 0$ uniformly over interior sites and $|e| \le E_{\mathrm{mid}}$, and by \zcref{l:int-density}, the remaining $2\delta N + O(1)$ sites contribute at most $C(\delta + N^{-1})$ to $f_{N, e}(0)$. The function $(X, x) \mapsto \mathcal C_X(x, x)$ is continuous and bounded on $[X_-, X_+] \times [0, 1]$ for $0 < X_- \le X_+$. Taking the Riemann sum over the interior sites, and then letting $\delta \downarrow 0$, we obtain
\[
 \sup_{|e| \le E_{\mathrm{mid}}} \Bigl| f_{N, e}(0) - 2 \int_0^1 \mathcal C_{X_N(e)}(x, x) \dd x \Bigr| \longrightarrow 0 .
\]

We set $\bar c_N(e) = 2 + 2X_N(e)/3$. By \zcref{p:int-exact} below, we have
\[
 \bar c_N(e) = 2 \int_0^1 \mathcal C_{X_N(e)}(x, x) \dd x ,
\]
and these functions are bounded and equicontinuous in $|e| \le E_{\mathrm{mid}}$. We apply \eqref{e:extract-window} with $k = 2$, $\chi = \phi$, and these $F_\alpha$. Since $N^2 F_\alpha = N \IPR(u_\alpha)$, we conclude that $N \langle \IPR(u_\alpha) \rangle_{E, r} - 2 - 2X_N(E)/3 \to 0$, uniformly for $|E| \le E_*$ and $0 < r \le \bar r_N$, which is \eqref{e:intro-ipr}.
\end{proof}

\section{The exact participation formula}\label{s:int-exact}

We now evaluate the integrated diagonal of $\mathcal C_X$. We use the notation of \zcref{s:residue}, with
\[
 g_1(u) = \sqrt2 \beta_u - u , \qquad A_t = \int_0^t e^{g_1(u)} \dd u , \qquad \Upsilon_t(q) = \E e^{-q A_t} , \qquad t \ge 0 , \ q > 0 .
\]
We also set
\[
 A^+_t = \int_0^t e^{\sqrt2 \beta_u + u} \dd u , \qquad \Upsilon^+_t(q) = \E e^{-q A^+_t} ,
\]
which correspond to the opposite drift, and we write $\langle f, g \rangle = \int_0^\infty f(q) g(q) \dd q$ for nonnegative functions on $(0, \infty)$.

For $\lambda > 2$, we set
\[
 \upsilon_\lambda(q) = \int_0^\infty e^{-\lambda t} \Upsilon_t(q) \dd t , \qquad \upsilon^+_\lambda(q) = \int_0^\infty e^{-\lambda t} \Upsilon^+_t(q) \dd t ,
\]
which are the resolvents at $\lambda$, applied to the constant one, of the geometric Brownian motions with drifts $-1$ and $+1$, killed at rate $q$. We will need the following properties of $\upsilon_\lambda$.

\begin{lemma}\label{l:int-resolvent}
Let $\lambda > 2$. The function $\upsilon_\lambda$ is smooth on $(0, \infty)$ and satisfies
\begin{equation}\label{e:int-resolvent-ode}
 q^2 \upsilon_\lambda'' - (q + \lambda) \upsilon_\lambda = -1 .
\end{equation}
Moreover, $\upsilon_\lambda(0+) = \lambda^{-1}$, $\upsilon_\lambda'(0+) = -\lambda^{-2}$, and for all $q > 0$,
\begin{equation}\label{e:int-resolvent-bounds}
 0 \le \upsilon_\lambda(q) \le \min\bigl(\lambda^{-1}, q^{-1}\bigr) , \qquad 0 \le -\upsilon_\lambda'(q) \le \frac{4}{eq^2} , \qquad \upsilon^+_\lambda(q) = \frac{1 - \lambda \upsilon_\lambda(q)}{q} .
\end{equation}
\end{lemma}

\begin{proof}
We have
\[
 \partial_q^m \Upsilon_t(q) = \E\bigl[(-A_t)^m e^{-qA_t}\bigr] , \qquad \bigl| q^m \partial_q^m \Upsilon_t(q) \bigr| \le \sup_{a \ge 0} a^m e^{-a} = m^m e^{-m} ,
\]
for all $m \ge 0$, uniformly in $t$. The process $q^0_u = q e^{g_1(u)}$ satisfies $\dd q^0_u = \sqrt2 q^0_u \dd\beta_u$, and $A_t$ splits at $r \in (0, t)$ as $A_t = A_r + e^{g_1(r)} \tilde A_{t - r}$, where $\tilde A_{t - r}$ is independent of $(\beta_u)_{u \le r}$ and has the law of $A_{t - r}$. Conditioning on $(\beta_u)_{u \le r}$, we find
\[
 \Upsilon_t(q) = \E\bigl[e^{-qA_r} \Upsilon_{t - r}(q^0_r)\bigr] .
\] Applying It\^o's formula to $e^{-qA_u} \Upsilon_{t - r}(q^0_u)$ on $[0, r]$, whose martingale part is a true martingale by the bound on $q\partial_q \Upsilon_{t - r}$, and letting $r \downarrow 0$, we obtain the backward equation
\[
 \partial_t \Upsilon_t = q^2 \partial_q^2 \Upsilon_t - q \Upsilon_t , \qquad \Upsilon_0 = 1 .
\]
Multiplying by $e^{-\lambda t}$ and integrating over $t \in (0, \infty)$, with differentiation under the integral justified by the bounds above, we obtain
\[
 \lambda \upsilon_\lambda - 1 = \int_0^\infty e^{-\lambda t} \partial_t \Upsilon_t \dd t = q^2 \upsilon_\lambda'' - q \upsilon_\lambda ,
\]
which is \eqref{e:int-resolvent-ode}. Since $\E A_t = t$, dominated differentiation gives $\upsilon_\lambda(0+) = \lambda^{-1}$ and
\[
 \upsilon_\lambda'(0+) = -\int_0^\infty e^{-\lambda t} t \dd t = -\lambda^{-2} ,
\]
and $0 \le \Upsilon_t \le 1$ implies that $\upsilon_\lambda \le \lambda^{-1}$.

To prove $\upsilon_\lambda \le 1/q$, note that the generator $q^2\partial_q^2 - q$ of the killed process satisfies
\[
 \big( \lambda - q^2\partial_q^2 + q \big) \frac1q = 1 + \frac{\lambda - 2}{q} \ge 1 .
\]
We apply Dynkin's formula to $1/q$ and the killed process up to the exit time of $[n^{-1}, n]$, and we discard the nonnegative terminal term. Letting $n \to \infty$, which is allowed since geometric Brownian motion reaches neither $0$ nor $\infty$ in finite time, we find that $\upsilon_\lambda(q) \le 1/q$. For the derivative, we use $a e^{-qa/2} \le 2/(eq)$ for $a \ge 0$, which gives
\[
 -\partial_q \Upsilon_t(q) = \E\bigl[A_t e^{-qA_t}\bigr] \le \frac{2}{eq} \Upsilon_t(q/2) .
\] Integrating against $e^{-\lambda t} \dd t$ and using $\upsilon_\lambda(q/2) \le 2/q$, we obtain the bound on $\upsilon_\lambda'$.

Finally, dominated differentiation gives
\[
 \partial_t \Upsilon_t(q) = -q \, \E\bigl[e^{g_1(t)} e^{-qA_t}\bigr] .
\] The density $e^{g_1(t)}$ has mean one, and by the Cameron--Martin theorem, under the measure it defines, $(\beta_u - \sqrt2 u)_{u \le t}$ is a Brownian motion, so that $g_1(u)$ becomes $\sqrt2\beta_u + u$ for $u \le t$. We conclude that $\partial_t \Upsilon_t = -q \Upsilon^+_t$. Integrating by parts in $t$, and using $0 \le \Upsilon_t \le 1$, we obtain
\[
 q \, \upsilon^+_\lambda(q) = -\int_0^\infty e^{-\lambda t} \partial_t \Upsilon_t(q) \dd t = 1 - \lambda \upsilon_\lambda(q) . \qedhere
\]
\end{proof}

\begin{proposition}\label{p:int-exact}
For all $X > 0$,
\begin{equation}\label{e:int-exact}
 \int_0^1 \mathcal C_X(x, x) \dd x = 1 + \frac X3 .
\end{equation}
\end{proposition}

The proof rests on two identities, which come from one Markov decomposition of the exponential functional $A_X$, and on two integrated identities for $\upsilon_\lambda$, which we call the virial identities.

\begin{proof}
We set
\[
 \mathcal A(X) = \int_0^1 \mathcal C_X(x, x) \dd x .
\]
We first express $\mathcal A(X)$ and the number one as integrals of products of $\Upsilon$ and $\Upsilon^+$. By \eqref{e:res-pair} with $y = x$, we have
\[
 \mathcal C_X(x, x) = X \langle \Upsilon_{Xx}, \Upsilon_{X(1 - x)} \rangle ,
\]
and the substitution $t = Xx$ gives
\begin{equation}\label{e:int-trace-split}
 \mathcal A(X) = \int_0^X \langle \Upsilon_t, \Upsilon_{X - t} \rangle \dd t .
\end{equation}

For the second identity, we use Brownian scaling: $(g_X(x))_{x \le 1}$ has the law of $(g_1(Xx))_{x \le 1}$, under which $e^{g_X(x)}/Z_X$ becomes $X e^{g_1(Xx)}/A_X$. Taking the expectation of the total mass of the probability measure $\mu_X$ and substituting $t = Xx$, we find
\[
 \int_0^X \E\Bigl[\frac{e^{g_1(t)}}{A_X}\Bigr] \dd t = 1 .
\] Next, for $0 \le t \le X$, we split the integral defining $A_X$ at $t$ and divide by $e^{g_1(t)}$, which gives
\begin{equation}\label{e:int-split}
 \frac{A_X}{e^{g_1(t)}} = \int_0^t e^{\sqrt2(\beta_{t - r} - \beta_t) + r} \dd r + \int_0^{X - t} e^{\sqrt2(\beta_{t + r} - \beta_t) - r} \dd r .
\end{equation}
The increments of $\beta$ before and after $t$ are independent, and $r \mapsto \beta_{t - r} - \beta_t$ is a Brownian motion on $[0, t]$. The two integrals in \eqref{e:int-split} are therefore independent, with the laws of $A^+_t$ and $A_{X - t}$. Inserting the identity
\[
 \frac1a = \int_0^\infty e^{-qa} \dd q , \qquad a = \frac{A_X}{e^{g_1(t)}} ,
\]
and using the independence of the two integrals in \eqref{e:int-split}, we find
\begin{equation}\label{e:int-mass-split}
 1 = \int_0^X \langle \Upsilon^+_t, \Upsilon_{X - t} \rangle \dd t .
\end{equation}

Next, we take Laplace transforms in $X$. All integrands in \eqref{e:int-trace-split} and \eqref{e:int-mass-split} are nonnegative. Using Tonelli's theorem, we find, for $\lambda > 2$,
\begin{equation}\label{e:int-laplace}
 \int_0^\infty e^{-\lambda X} \mathcal A(X) \dd X = \mathfrak v_1(\lambda) , \qquad \frac1\lambda = \mathfrak v_2(\lambda) ,
\end{equation}
where
\[
 \mathfrak v_1 = \langle \upsilon_\lambda, \upsilon_\lambda \rangle , \qquad \mathfrak v_2 = \langle \upsilon_\lambda, \upsilon^+_\lambda \rangle .
\] We also set
\[
 \mathfrak v_3 = \int_0^\infty q \, \upsilon_\lambda'(q)^2 \dd q .
\] The bounds \eqref{e:int-resolvent-bounds} imply that the integrals $\mathfrak v_1$, $\mathfrak v_2$, and $\mathfrak v_3$ are finite, and that the functions $q^2 (\upsilon_\lambda')^2$, $q \upsilon_\lambda^2$, and $q \upsilon_\lambda \upsilon_\lambda'$ tend to zero as $q \downarrow 0$ and as $q \to \infty$.

We now derive the virial identities, writing $\upsilon = \upsilon_\lambda$ for brevity. First, we multiply \eqref{e:int-resolvent-ode} by $\upsilon'$ and integrate over $(0, \infty)$. Integrating by parts, and using $\upsilon(0+) = \lambda^{-1}$ from \zcref{l:int-resolvent}, $\upsilon(\infty) = 0$, and the vanishing boundary terms, we have
\[
\begin{gathered}
 \int_0^\infty q^2 \upsilon' \upsilon'' \dd q = -\mathfrak v_3 , \qquad
 -\int_0^\infty q \upsilon \upsilon' \dd q = \frac{\mathfrak v_1}{2} , \\
 -\lambda \int_0^\infty \upsilon \upsilon' \dd q = \frac{1}{2\lambda} , \qquad
 -\int_0^\infty \upsilon' \dd q = \frac1\lambda ,
\end{gathered}
\]
and therefore
\[
 -\mathfrak v_3 + \frac{\mathfrak v_1}{2} + \frac{1}{2\lambda} = \frac1\lambda .
\]

Second, by \eqref{e:int-resolvent-bounds}, we may write \eqref{e:int-resolvent-ode} in the form
\[
 q \upsilon_\lambda'' - \upsilon_\lambda + \upsilon^+_\lambda = 0 .
\]
We multiply by $\upsilon$ and integrate. Here we keep $\upsilon \upsilon^+_\lambda = \upsilon(1 - \lambda \upsilon)/q$ together, since its two terms are not separately integrable at zero. Integrating by parts, we have
\[
 \int_0^\infty q \upsilon \upsilon'' \dd q = -\int_0^\infty \bigl(\upsilon \upsilon' + q (\upsilon')^2\bigr) \dd q = \frac{1}{2\lambda^2} - \mathfrak v_3 ,
\]
and we obtain $1/(2\lambda^2) - \mathfrak v_3 - \mathfrak v_1 + \mathfrak v_2 = 0$. Together, the two identities are
\begin{equation}\label{e:int-virial}
 \mathfrak v_1 - 2\mathfrak v_3 = \frac1\lambda , \qquad \mathfrak v_2 = \mathfrak v_1 + \mathfrak v_3 - \frac{1}{2\lambda^2} .
\end{equation}
Recall from \eqref{e:int-laplace} that $\mathfrak v_2 = \lambda^{-1}$. Eliminating $\mathfrak v_2$ and $\mathfrak v_3$ from \eqref{e:int-virial}, we obtain
\[
 \int_0^\infty e^{-\lambda X} \mathcal A(X) \dd X = \mathfrak v_1(\lambda) = \frac1\lambda + \frac{1}{3\lambda^2} = \int_0^\infty e^{-\lambda X} \Bigl(1 + \frac X3\Bigr) \dd X , \qquad \lambda > 2 .
\]
The function $\mathcal A$ is continuous on $(0, \infty)$, by dominated convergence in \zcref{d:brownian}. By the uniqueness of the Laplace transform, $\mathcal A(X) = 1 + X/3$ for all $X > 0$.
\end{proof}

\begin{remark}\label{r:int-metallic}
Let $G_{\mathrm N}$ be the Neumann Green kernel of \zcref{p:metallic}. Since $\Tr G_{\mathrm N} = \int_0^1 (x^2 - x + 1/3) \dd x = 1/6$, the identity \eqref{e:int-exact} reads $\int_0^1 \mathcal C_X(x, x) \dd x = 1 + 2X \Tr G_{\mathrm N}$ for all $X > 0$. Compared with the expansion $\mathcal C_X = 1 + 2XG_{\mathrm N} + O(X^2)$ of \zcref{p:metallic}, the expansion of the diagonal integrated over the chain terminates at first order. The first-order term is the physics prediction \cite[(3.55)]{mirlin2000statistics}, and the vanishing of the second-order term for the inverse participation ratio is visible in \cite[(12), (17)]{fyodorov1995mesoscopic}. The limit $2$ of $2 + 2X/3$ as $X \downarrow 0$ is the value for the GUE, and the slope $2/3$ as $X \to \infty$ agrees with $X^{-1}\mathcal C_X(x, x) \to 1/3$, which is proved in \zcref{s:coarse}.
\end{remark}

\chapter{The coarse eigenvector law}\label{s:coarse}

In this section, we prove \zcref{t:coarse,c:coarse-cov,t:shape,c:mean-shape}, and, in \zcref{p:coarse-endpoints}, the rows of \zcref{p:endpoints} that concern the mass measure and the eigenvector correlation. The argument has four steps. First, we compute all fixed moments $N^k \langle \prod_a w_\alpha(i_a) \rangle_{E, r}$ at separated interior sites (\zcref{t:coarse-moments}). For this we use a positive source built from permanents of $\Im G$, whose limit at fixed damping is the permanent pairing of \zcref{d:res-chain}, by \zcref{t:interface}(b); its residue at zero damping is given by \zcref{l:res-permanent}, and \zcref{t:extract-main} converts it into the moment. This is the main step, and the remaining ones are soft. Second, Scheff\'e's lemma upgrades the pointwise limits to $L^1$ limits of the step densities of the moments, including the collision and boundary strips that the first step excludes. Third, the Stone--Weierstrass theorem identifies the law of the mass measure. Finally, the rooted laws, the infinite-wire shape, and its mean follow from the Cameron--Martin theorem, Brownian scaling, Dufresne's identity, and the Kontorovich--Lebedev transform. In addition, \zcref{l:coarse-second-moment} computes the second moment of the mean shape, which is used only in \zcref{r:coarse-mean-physics}, where we compare our results with the physics literature.

The coarse law was derived in the physics literature for a finite disordered wire in the unitary class. Mirlin \cite[(3.32)--(3.34)]{mirlin2000statistics}, building on Fyodorov and Mirlin \cite{fyodorov1994statistical} and on Kolokolov's method for strictly one-dimensional systems \cite{kolokolov1993method}, wrote the multipoint eigenfunction statistics as a Liouville path integral and gave the law of the envelope of an eigenfunction. In this description, an eigenfunction is the product of a fast factor with Gaussian statistics and a smooth envelope \cite[(3.33)]{mirlin2000statistics}. Positions along the wire are measured in units of the localization length, so that the wire is the interval $[0, X]$. Following \cite[(3.34)]{mirlin2000statistics}, we let $\theta(t)$ denote the logarithm of the square of the envelope at the position $t \in [0, X]$. In particular, $\theta(0)$ and $\theta(X)$ are its values at the two ends of the wire. The law of the path $\theta$ in \cite[(3.34)]{mirlin2000statistics} has, formally, the density
\begin{equation}\label{e:coarse-mirlin}
 e^{-X/4} e^{-(\theta(0) + \theta(X))/2} \exp\Big( -\frac14 \int_0^X \dot\theta(t)^2 \dd t \Big)
\end{equation}
with respect to a flat measure on paths, restricted by the normalization $X^{-1} \int_0^X e^{\theta(t)} \dd t = 1$ of \cite[(3.32)]{mirlin2000statistics}. The Gaussian factor in \eqref{e:coarse-mirlin} describes $\sqrt 2$ times a Brownian motion, which is the diffusion with generator $\partial_\theta^2$, started from a point $\theta(0) \in \R$ that carries Lebesgue measure.

We translate this law into our variables in two steps. First, we factor the weight in front of the Gaussian factor in \eqref{e:coarse-mirlin} as
\[
 e^{-X/4} e^{-(\theta(0) + \theta(X))/2} = e^{-\theta(0)} \cdot e^{-X/4} e^{-(\theta(X) - \theta(0))/2} .
\]
The second factor is the Girsanov density, on the time interval $[0, X]$, of the drift $-1$ for the diffusion with generator $\partial_\theta^2$. After this change of measure, $(\theta(t) - \theta(0))_{t \in [0, X]}$ has the law of $(\sqrt 2 \beta_t - t)_{t \in [0, X]}$ for a standard Brownian motion $\beta$. By Brownian scaling, $(\theta(Xs) - \theta(0))_{s \in [0, 1]}$ then has the law of the process $g_X$ of \zcref{d:brownian}. Second, since $X^{-1} \int_0^X e^{\theta(t)} \dd t = e^{\theta(0)} \int_0^1 e^{\theta(Xs) - \theta(0)} \dd s$, the normalization constraint reads $e^{\theta(0)} Z_X = 1$, and the integration of $e^{-\theta(0)}$ over $\theta(0)$ against this constraint, after the substitution $u = e^{\theta(0)}$, produces the weight $Z_X$. On this constraint, the squared envelope at the position $Xs$ satisfies $e^{\theta(Xs)} = e^{g_X(s)}/Z_X$, which is the density of $\mu_X$, and the envelope law becomes the law of $\mu_X$ under $\mathbb Q_X$. The rooted shape at large $X$ is implicit in the same formulas \cite[(3.30)--(3.34)]{mirlin2000statistics}, and the tail of the mean shape, with the constant $\pi^{7/2}/32$, is due to Efetov and Larkin \cite[(56)]{efetov1983kinetics}. Our results give proofs of these predictions for the Gaussian band matrix.

The same law is known rigorously for the critical one-dimensional random Schr\"odinger operators recalled in \zcref{s:intro-background}, and Rifkind and Vir\'ag conjectured that their eigenvector shape is universal for critical one-dimensional random operators \cite[Conjectures~1.2 and~1.3]{rifkind2018eigenvectors}. We show in \zcref{r:coarse-rv} that, with their parameter $\tau$ equal to $4X$, their limit \cite[Theorem~1.1]{rifkind2018eigenvectors} is the law of $\mu_X$ under $\mathbb Q_X$, and at the start of \zcref{s:coarse-wire} that $p_\infty$ is the crossover shape of Dumaz and Labb\'e \cite[Theorem~3]{dumaz2023localization}, up to a linear change of the space variable and its centering; \zcref{t:coarse,t:shape} therefore add Gaussian band matrices at the critical bandwidth to the operators that this shape describes.

\paragraph{Conventions.} We keep the conventions of \zcref{s:extract}. In particular, $E_* < E_{\mathrm{mid}} < E_{\mathrm{out}}$ are the energies of \eqref{e:iface-energies}, and statements hold along sequences $N, W \to \infty$ with $N/W^2$ in a compact subset of $(0, \infty)$. A damping $\eps > 0$ corresponds to $z = 2\pi\eps$, and we set $z_+ = E + \iu \eps/a_N$, which is the energy $z^{\mathrm B}_+$ of \eqref{e:iface-Z}. For a matrix $A$, we let $\Im A = (A - A^*)/(2\iu)$; in particular, $\Im G(z_+)$ is positive definite. The cell of a site $j \in \{1, \dots, N\}$ is the interval $I_{j, N} = ((j - 1)/N, j/N]$.

\section{Permanent moment measures}\label{s:coarse-permanent}

The products $\prod_a w_\alpha(i_a)$ are the diagonal part of a positive moment measure, which we now define. Recall that the permanent of a $k \times k$ matrix $A$ is
\[
 \operatorname{perm} A = \sum_{\pi \in S_k} \prod_{a = 1}^k A_{a \pi(a)} .
\]

\begin{definition}\label{d:coarse-permanent}
Let $k \ge 1$, and let $i_1, \dots, i_k$ be distinct sites. We define the \emph{permanent moment measure} at these sites to be the random measure on $\R^k$
\[
 \bm\Pi_N = \frac{N^k}{k!} \sum_{\alpha_1, \dots, \alpha_k = 1}^N \big| \operatorname{perm} [u_{\alpha_b}(i_a)]_{a, b = 1}^k \big|^2 \, \delta_{(x_{\alpha_1}, \dots, x_{\alpha_k})} .
\]
\end{definition}

\begin{lemma}\label{l:coarse-permanent}
Let $k \ge 1$ and let $i_1 < \dots < i_k$ be sites.
\begin{enumerate}[label=(\alph*)]
\item The measure $\bm\Pi_N$ is an eigenvector-weighted moment measure of order $k$ in the sense of \zcref{d:extract-measures}, and it is dominated at $i_1, \dots, i_k$ with constant $C_0 = 1$. With $r_k = k!$, its diagonal part is given by
\[
 \bm\Pi_N^{\mathrm d} = N^k \sum_{\alpha = 1}^N \prod_{a = 1}^k w_\alpha(i_a) \, \delta_{x_\alpha} .
\]
\item For all $\eps > 0$, with $\Pi_N = \E \bm\Pi_N$,
\begin{equation}\label{e:coarse-permanent-transform}
 \int_{\R^k} \prod_{b = 1}^k P_\eps(t_b) \, \Pi_N(\dd \mathbf t) = s_E^{-k} \, \E \operatorname{perm} \big[ (\Im G(z_+))_{i_a i_b} \big]_{a, b = 1}^k .
\end{equation}
\item Let $\varrho = (1, 1)^{\mathrm T}$ and $v^{\mathrm T} = \frac\iu2 (1, -1)$, and let $Y$ be the local source of \zcref{d:iface-local} with source rank one, that is, the even supermatrix with $2 \times 2$ blocks, with $Y^{\mathrm F} = 0$ and boson--boson block
\[
 Y^{\mathrm B} = -\varrho v^{\mathrm T} = -\frac\iu2 \begin{pmatrix} 1 & -1 \\ 1 & -1 \end{pmatrix}
\]
in the order $(\mathrm R, \mathrm A)$ of the flavors. (The block $Y^{\mathrm B}$ is also a matrix of rank one.) Then, with the local source function $T_N^{(1)}$ of \zcref{d:iface-local}, of source rank one, at $\mathbf u = 0$ and $\mathbf b = \eps$,
\begin{equation}\label{e:coarse-permanent-source}
 \E \operatorname{perm} \big[ (\Im G(z_+))_{i_a i_b} \big]_{a, b = 1}^k
 = \partial_{t_1} \cdots \partial_{t_k} T_N^{(1)}(0, \eps; t_1 Y, \dots, t_k Y) \big|_{t = 0} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with (a). Let
\[
 c_N(\alpha) = \frac{N^k}{k!} \big| \operatorname{perm}[u_{\alpha_b}(i_a)] \big|^2
\]
denote the coefficient of the point mass at $(x_{\alpha_1}, \dots, x_{\alpha_k})$. Multiplying $u_\alpha$ by a phase multiplies a column of the matrix by this phase and leaves $c_N(\alpha)$ unchanged. Thus $c_N(\alpha)$ is a function of the eigenprojections. If all labels are equal to $\alpha$, then all columns are equal, and
\[
 \operatorname{perm}[u_\alpha(i_a)]_{a, b = 1}^k = k! \prod_{a = 1}^k u_\alpha(i_a) , \qquad c_N(\alpha, \dots, \alpha) = k! \, N^k \prod_{a = 1}^k w_\alpha(i_a) .
\]
This is the diagonal part stated in (a).

For the domination, we apply the Cauchy--Schwarz inequality to the $k!$ terms of the permanent, and we find
\[
 \frac{1}{k!} \big| \operatorname{perm}[u_{\alpha_b}(i_a)] \big|^2 \le \sum_{\pi \in S_k} \prod_{a = 1}^k w_{\alpha_{\pi(a)}}(i_a) .
\]
Let $f_1, \dots, f_k \ge 0$. We multiply by $N^k \prod_b f_b(x_{\alpha_b})$ and sum over $\alpha_1, \dots, \alpha_k$. For fixed $\pi$, the sum factorizes into $\prod_a \ell_{i_a, N}(f_{\pi(a)})$, by the definition \eqref{e:extract-local-measure} of $\ell_{i, N}$. This is \eqref{e:extract-domination} with $C_0 = 1$.

For (b), let $c_\alpha \ge 0$, and consider the matrix
\[
 K = \sum_\alpha c_\alpha u_\alpha u_\alpha^* .
\]
Expanding the permanent of $[K_{i_a i_b}]$, we have
\[
 \operatorname{perm} [K_{i_a i_b}] = \sum_{\alpha_1, \dots, \alpha_k} \prod_a c_{\alpha_a} u_{\alpha_a}(i_a) \sum_{\pi \in S_k} \prod_a \overline{u_{\alpha_a}(i_{\pi(a)})} .
\]
The inner sum is the complex conjugate of $\operatorname{perm}[u_{\alpha_b}(i_a)]$, which is invariant under permutations of the labels $\alpha_1, \dots, \alpha_k$. Averaging the factor $\prod_a u_{\alpha_a}(i_a)$ over these permutations turns it into $\operatorname{perm}[u_{\alpha_b}(i_a)]/k!$. We obtain the permanental Cauchy--Binet identity
\[
 \operatorname{perm} [K_{i_a i_b}] = \frac{1}{k!} \sum_{\alpha_1, \dots, \alpha_k} \prod_b c_{\alpha_b} \, \big| \operatorname{perm}[u_{\alpha_b}(i_a)] \big|^2 .
\]
The spectral theorem and \eqref{e:scaling} give
\[
 \Im G(z_+) = \sum_\alpha \frac{\eps/a_N}{(\lambda_\alpha - E)^2 + (\eps/a_N)^2} \, u_\alpha u_\alpha^* = s_E N \sum_\alpha P_\eps(x_\alpha) \, u_\alpha u_\alpha^* ,
\]
where we used $\pi a_N = s_E N$. Applying the identity with $c_\alpha = s_E N P_\eps(x_\alpha)$ and taking expectations, we obtain \eqref{e:coarse-permanent-transform}.

For (c), we first recall the matrices $Z_{\mathrm B}$ and $Z_{\mathrm F}$ of \eqref{e:iface-Z}, which for source rank one are the diagonal $2 \times 2$ matrices
\[
 Z_{\mathrm B} = \diag(z^{\mathrm B}_+, z^{\mathrm B}_-) , \qquad Z_{\mathrm F} = \diag(z^{\mathrm F}_{1, +}, z^{\mathrm F}_{1, -})
\]
in the flavors $(\mathrm R, \mathrm A)$, with $z^{\mathrm B}_\pm = E \pm \iu \eps/a_N$ and $z^{\mathrm F}_{1, \pm} = E + (u_1 \pm \iu b_1)/a_N$. In particular, at $(\mathbf u, \mathbf b) = (0, \eps)$, we have
\[
 Z_{\mathrm B} = Z_{\mathrm F} = \diag(z_+, \bar z_+) .
\]

We set
\[
 A = \sum_{a = 1}^k t_a e_{i_a} e_{i_a}^* , \qquad M = \Id_N \otimes Z_{\mathrm B} - H \otimes \Id_2 ,
\]
where, as in \eqref{e:iface-local}, the first factor of each tensor product acts on the sites and the second on the flavors. With the matrix units $E_{\mathrm{RR}}$ and $E_{\mathrm{AA}}$ of the flavors $\mathrm R$ and $\mathrm A$, we have
\[
 M = (z_+ - H) \otimes E_{\mathrm{RR}} + (\bar z_+ - H) \otimes E_{\mathrm{AA}} , \qquad
 M^{-1} = -G(z_+) \otimes E_{\mathrm{RR}} - G(\bar z_+) \otimes E_{\mathrm{AA}} .
\]
The local source $t_a Y$ at the site $i_a$ has the BB block $-t_a \varrho v^{\mathrm T}$, and therefore
\[
 \sum_{a = 1}^k e_{i_a} e_{i_a}^* \otimes t_a Y^{\mathrm B} = - A \otimes \varrho v^{\mathrm T} = -(A \otimes \varrho)(\Id_N \otimes v^{\mathrm T}) ,
\]
where $A \otimes \varrho$ is a $2N \times N$ matrix and $\Id_N \otimes v^{\mathrm T}$ is an $N \times 2N$ matrix.

Since $Y^{\mathrm F} = 0$ and $Z_{\mathrm F} = Z_{\mathrm B}$, the ratio in \eqref{e:iface-local} reduces to
\[
 \frac{\det M}{\det(M - A \otimes \varrho v^{\mathrm T})} .
\]

We now apply Sylvester's determinant identity $\det(\Id_{2N} - V V') = \det(\Id_N - V' V)$ with $V = M^{-1}(A \otimes \varrho)$ and $V' = \Id_N \otimes v^{\mathrm T}$. Writing $\varrho = (\varrho_{\mathrm R}, \varrho_{\mathrm A})^{\mathrm T} = (1, 1)^{\mathrm T}$ and $v = (v_{\mathrm R}, v_{\mathrm A})^{\mathrm T} = (\iu/2, -\iu/2)^{\mathrm T}$, we find
\begin{align*}
 \frac{\det(M - A \otimes \varrho v^{\mathrm T})}{\det M} &= \det\big( \Id_N - (\Id_N \otimes v^{\mathrm T}) M^{-1} (A \otimes \varrho) \big) \\
 &= \det\big( \Id_N + v_{\mathrm R} \varrho_{\mathrm R} \, G(z_+) A + v_{\mathrm A} \varrho_{\mathrm A} \, G(\bar z_+) A \big) \\
 &= \det\big( \Id_N + \tfrac\iu2 \big( G(z_+) - G(\bar z_+) \big) A \big) = \det\big( \Id_N - \Im G(z_+) \, A \big) ,
\end{align*}
where in the second step we used $(\Id_N \otimes v^{\mathrm T})(G \otimes E_{\mathrm{RR}})(A \otimes \varrho) = v_{\mathrm R} \varrho_{\mathrm R} \, G A$ and its analogue for $E_{\mathrm{AA}}$, and in the last step $G(\bar z_+) = G(z_+)^*$. Since $\det(\Id_N - \Im G(z_+) A) = \det(\Id_N - A \Im G(z_+))$ by Sylvester's identity, the ratio in \eqref{e:iface-local} reduces to $\det(\Id_N - A \Im G(z_+))^{-1}$.

Conditionally on $H$, let $\zeta = (\zeta_1, \dots, \zeta_N)$ be a centered complex Gaussian vector with
\[
 \E[\zeta \zeta^* \mid H] = \Im G(z_+) , \qquad \E[\zeta \zeta^{\mathrm T} \mid H] = 0 .
\]
For small $t$, the Gaussian integral gives
\[
 \det\big( \Id_N - A \Im G(z_+) \big)^{-1} = \E \Big[ \exp\Big( \sum_a t_a |\zeta_{i_a}|^2 \Big) \Bigm| H \Big] .
\]
We differentiate at $t = 0$ and use Wick's theorem for complex Gaussian vectors. We find that $\partial_{t_1} \cdots \partial_{t_k}$ of the ratio at $t = 0$ is
\[
 \E \Big[ \prod_a |\zeta_{i_a}|^2 \Bigm| H \Big] = \operatorname{perm}\big[ (\Im G(z_+))_{i_a i_b} \big] .
\]
As noted after \zcref{d:iface-local}, the derivatives may be taken under the expectation, and \eqref{e:coarse-permanent-source} follows.
\end{proof}

We now identify the limit of \eqref{e:coarse-permanent-transform}, using \zcref{t:interface}(b). This is the only step of this section that works with the sigma model directly; the other steps use only its residues, computed in \zcref{s:residue}. We first recall the objects involved. The field $Q$ of \zcref{d:sigma-target}, at rank one, is a $(2 | 2)$ supermatrix of superfunctions on $\mathcal M_1$ with $Q^2 = \Id$, and $Q^{\mathrm{BB}}_{\mathrm{RA}}$ denotes the entry of its boson--boson block in the retarded row and the advanced column. Recall the supermatrix $\Lambda = \diag(\Lambda_{\mathrm B} \mid \Lambda_{\mathrm F})$ of \zcref{d:rep-sources}, which at rank one has the blocks $\Lambda_{\mathrm B} = \Lambda_{\mathrm F} = \diag(1, -1)$ in the flavors $(\mathrm R, \mathrm A)$. The superfunction $d_1(Q) = \frac12 \Str(\Lambda Q)$ is the damping term of the generator $\mathsf G_{X, z} = X \mathsf C_1 + z \, d_1$ of \eqref{e:sigma-generator}, and in the polar coordinates of \zcref{s:sigma-polar}, we have $d_1 = B - F$, by \zcref{l:sigma-polar}\ref{i:sigma-polar-entries}. Let $e^{-t \mathsf G_{X, z}}$ be the semigroup of \zcref{p:sigma-regular}, and let $\mathcal B_1$ be the Berezin pairing of \zcref{d:sigma-integral}. For $0 \le x_1 \le \dots \le x_k \le 1$, the permanent pairing of \zcref{d:res-chain} is
\begin{equation}\label{e:coarse-pairing-recall}
 \mathfrak p^{X, z}_k(x_1, \dots, x_k) = \mathcal B_1 \big( e^{-x_1 \mathsf G_{X, z}} 1, \, \mathfrak s \, e^{-(x_2 - x_1) \mathsf G_{X, z}} \mathfrak s \cdots e^{-(x_k - x_{k - 1}) \mathsf G_{X, z}} \mathfrak s \, e^{-(1 - x_k) \mathsf G_{X, z}} 1 \big) ,
\end{equation}
where $\mathfrak s$ is the source \eqref{e:res-source},
\[
 \mathfrak s(Q) = \tfrac12 \big( Q^{\mathrm{BB}}_{\mathrm{RR}} + Q^{\mathrm{BB}}_{\mathrm{RA}} - Q^{\mathrm{BB}}_{\mathrm{AR}} - Q^{\mathrm{BB}}_{\mathrm{AA}} \big) .
\]
Finally, recall the orbit resolvent $\mathcal G(Q) = -\kappa_E \Id + \iu s_E Q$ of \eqref{e:iface-orbit-resolvent}, and the orbit multiplier $\mathfrak j_Y(Q) = \Sdet(\Id - \mathcal G(Q) Y)^{-1}$ of a local source $Y$, whose Taylor coefficients $\mathfrak j^{(\alpha)}$ in \eqref{e:iface-multiplier} are the multipliers of \zcref{t:interface}(b). Here $\Sdet$ is the superdeterminant of \zcref{d:grass-supermatrix}. For an even supermatrix $M$ with blocks $A, B, C, D$, this definition gives, for small $t$,
\begin{equation}\label{e:coarse-sdet-derivative}
\begin{gathered}
 \Sdet(\Id + tM) = \frac{\det\big( \Id + tA - t^2 B (\Id + tD)^{-1} C \big)}{\det(\Id + tD)} , \\
 \partial_t \Sdet(\Id + tM)^{-1} \big|_{t = 0} = -\Tr A + \Tr D = -\Str M .
\end{gathered}
\end{equation}

\begin{proposition}\label{p:coarse-source-limit}
Let $k \ge 1$ and $\eps > 0$, and let $|E| \le E_{\mathrm{out}}$, with $E_{\mathrm{out}}$ as in \eqref{e:iface-energies}. Let $i_1 < \dots < i_k$ be sites with $\delta \le i_a/N \le 1 - \delta$ and $i_a/N \to x_a$, and suppose that $X_N(E) \to X \in (0, \infty)$. Then
\[
 \int_{\R^k} \prod_{b = 1}^k P_\eps(t_b) \, \Pi_N(\dd \mathbf t) \longrightarrow \mathfrak p^{X, 2\pi\eps}_k(x_1, \dots, x_k) .
\]
\end{proposition}

\begin{proof}
Passing to subsequences, we may assume that $E$ converges. Let $Y$ be the local source of \zcref{l:coarse-permanent}(c). We begin with its multiplier.

Since $Y^{\mathrm B} = -\varrho v^{\mathrm T}$ and $Y^{\mathrm F} = 0$, we have $\Id - t \mathcal G(Q) Y = \Id + t M$ with $M = \mathcal G(Q) \diag(\varrho v^{\mathrm T} \mid 0)$. The supermatrix $M$ has the BB block $\mathcal G(Q)^{\mathrm{BB}} \varrho v^{\mathrm T}$ and a vanishing FF block. Using \eqref{e:coarse-sdet-derivative}, we find
\begin{equation}\label{e:coarse-multiplier}
 \partial_t \mathfrak j_{tY}(Q) \big|_{t = 0} = -\Tr\big( \mathcal G(Q)^{\mathrm{BB}} \varrho v^{\mathrm T} \big) = -v^{\mathrm T} \big( -\kappa_E \Id + \iu s_E Q^{\mathrm{BB}} \big) \varrho = s_E \, \mathfrak s(Q) ,
\end{equation}
where in the last step we used $v^{\mathrm T} \varrho = 0$ and
\[
 v^{\mathrm T} Q^{\mathrm{BB}} \varrho = \tfrac\iu2 \big( Q^{\mathrm{BB}}_{\mathrm{RR}} + Q^{\mathrm{BB}}_{\mathrm{RA}} - Q^{\mathrm{BB}}_{\mathrm{AR}} - Q^{\mathrm{BB}}_{\mathrm{AA}} \big) = \iu \, \mathfrak s(Q) .
\]

We next apply \zcref{t:interface}(b) at source rank one, with the $m = k$ sites $i_1 < \dots < i_k$ and at the base point $(\mathbf u, \mathbf b) = (0, \eps)$. By the chain rule, $\partial_{t_a}$ at $t = 0$ is the derivative $\sum_e Y_e \, \partial_{(Y_a)_e}$ in the direction $Y$ of the local source at $i_a$, where $e$ runs over the entries of the BB block. We expand $\partial_{t_1} \cdots \partial_{t_k}$ in this way, and we apply \eqref{e:iface-jets} to each term, with first-order multi-indices. The limits are pairings that are linear in each multiplier, and by \eqref{e:coarse-multiplier}, their sum has the multipliers
\[
 \sum_e Y_e \, \mathfrak j^{(e)} = \partial_t \mathfrak j_{tY} \big|_{t = 0} = s_E \mathfrak s .
\] The base point corresponds to the source supermatrix $\Gamma = \eps \Lambda$ of \zcref{d:rep-sources}, with $\Lambda = \diag(1, -1 \mid 1, -1)$ as recalled above. By \eqref{e:sigma-potential}, the generator of \zcref{t:interface}(b) satisfies
\[
 \mathsf G_{X, \Gamma} = X \mathsf C_1 + 2\pi\eps \, d_1 = \mathsf G_{X, 2\pi\eps} .
\] Writing $\mathsf G = \mathsf G_{X, 2\pi\eps}$, we conclude that \zcref{t:interface}(b) yields
\begin{equation}\label{e:coarse-iface-limit}
 \partial_{t_1} \cdots \partial_{t_k} T_N^{(1)}(0, \eps; t_1 Y, \dots, t_k Y) \big|_{t = 0}
 \longrightarrow s_E^k \, \mathcal B_1 \big( 1, \, e^{-x_1 \mathsf G} \mathfrak s \, e^{-(x_2 - x_1) \mathsf G} \mathfrak s \cdots \mathfrak s \, e^{-(1 - x_k) \mathsf G} 1 \big) .
\end{equation}

We now show that the pairing on the right is the permanent pairing. Let
\[
 f = \mathfrak s \, e^{-(x_2 - x_1) \mathsf G} \mathfrak s \cdots \mathfrak s \, e^{-(1 - x_k) \mathsf G} 1 .
\]
Since $x_k \le 1 - \delta$, the superfunction $e^{-(1 - x_k) \mathsf G} 1$ is rapidly decreasing, by \zcref{p:sigma-regular}\ref{i:sigma-regular-weights}. The source $\mathfrak s$ is a multiplier of degree one, by \zcref{l:sigma-multipliers}\ref{i:sigma-mult-Q}, and multiplication by $\mathfrak s$ maps $L^2_p$ to $L^2_{p - 1}$ for all $p$, by \zcref{l:grass-norm}\ref{i:grass-norm-sub} and the definition \eqref{e:sigma-Lp} of the norm of $L^2_p$. The semigroup maps each $L^2_p$ to itself, and hence $f \in L^2_p$ for all $p$. By \zcref{p:sigma-regular}\ref{i:sigma-regular-split}, we also have $1 \in L^2_{-q}$ for $q > q_1/2$, where $q_1$ is the exponent of the volume bound in \zcref{l:sigma-body}\ref{i:sigma-body-volume}. The transpose symmetry \zcref{p:sigma-regular}\ref{i:sigma-regular-transpose}, applied with $p = -q$, the superfunction $1 \in L^2_{-q}$, and $f \in L^2_q$, gives
\[
 \mathcal B_1 \big( 1, e^{-x_1 \mathsf G} f \big) = \mathcal B_1 \big( e^{-x_1 \mathsf G} 1, f \big) = \mathfrak p^{X, 2\pi\eps}_k(x_1, \dots, x_k) ,
\]
where the last equality is \eqref{e:coarse-pairing-recall} with $z = 2\pi\eps$. Finally, combining this identity with \eqref{e:coarse-iface-limit}, \eqref{e:coarse-permanent-transform}, and \eqref{e:coarse-permanent-source}, we have
\begin{align*}
 \int_{\R^k} \prod_{b = 1}^k P_\eps(t_b) \, \Pi_N(\dd \mathbf t)
 &= s_E^{-k} \, \partial_{t_1} \cdots \partial_{t_k} T_N^{(1)}(0, \eps; t_1 Y, \dots, t_k Y) \big|_{t = 0} \\
 &\longrightarrow s_E^{-k} \cdot s_E^k \, \mathfrak p^{X, 2\pi\eps}_k(x_1, \dots, x_k) = \mathfrak p^{X, 2\pi\eps}_k(x_1, \dots, x_k) . \qedhere
\end{align*}
\end{proof}

\section{All fixed moments}\label{s:coarse-moments}

We first record the properties of the limiting moment densities that we use.

\begin{lemma}\label{l:coarse-densities}
Let $k \ge 1$. The function $(X, \mathbf x) \mapsto M_k^X(\mathbf x)$ is positive and continuous on $(0, \infty) \times [0, 1]^k$, and symmetric in $\mathbf x$. Moreover, $M_1^X = 1$, and for $k \ge 2$,
\begin{equation}\label{e:coarse-consistency}
 \int_0^1 M_k^X(x_1, \dots, x_{k - 1}, y) \dd y = M_{k - 1}^X(x_1, \dots, x_{k - 1}) , \qquad \int_{[0, 1]^k} M_k^X(\mathbf x) \dd \mathbf x = 1 .
\end{equation}
\end{lemma}

\begin{proof}
All the assertions follow from the definition of $M_k^X$ in \zcref{d:brownian}, by dominated convergence and Tonelli's theorem. We realize all $g_X$ with one Brownian motion $\beta$ (with $X$ as a parameter in \zcref{d:brownian}), and the map $(X, t) \mapsto g_X(t)$ is continuous. For $X \le X_+$, as in the proof of \zcref{l:res-hierarchy}, the integrand in the definition of $M_k^X$ is bounded by
\[
 \exp\Big( (2k - 1) \big( \sqrt{2X_+} \sup_{t \le 1} |\beta_t| + X_+ \big) \Big) ,
\]
which is integrable. The continuity follows by dominated convergence. Positivity and symmetry are clear, and $\E e^{g_X(x)} = 1$ implies $M_1^X = 1$. Integrating $e^{g_X(y)}$ over $y \in [0, 1]$ gives $Z_X$, which proves \eqref{e:coarse-consistency}.
\end{proof}

\begin{theorem}\label{t:coarse-moments}
Let $k \ge 1$, $\delta \in (0, 1/2)$, and let $\bar r_N \to 0$ be a deterministic sequence. Then, uniformly in the critical regime, in $0 < r \le \bar r_N$, and in sites $i_1, \dots, i_k$ with $\delta \le i_a/N \le 1 - \delta$ and $|i_a - i_b| \ge \delta N$ for $a \ne b$,
\begin{equation}\label{e:coarse-moments}
 N^k \Big\langle \prod_{a = 1}^k w_\alpha(i_a) \Big\rangle_{E, r} - M_k^{X_N(E)}(i_1/N, \dots, i_k/N) \longrightarrow 0 .
\end{equation}
\end{theorem}

\begin{proof}
We apply \zcref{c:extract-windows} with
\[
 \chi = \phi , \qquad F_\alpha = \prod_a w_\alpha(i_a) , \qquad \bar c_N(e) = M_k^{X_N(e)}(i_1/N, \dots, i_k/N) .
\]
The parameter $X_N(e) = N/((4 - e^2) W^2)$ ranges over a compact subset of $(0, \infty)$ and is Lipschitz in $e$, uniformly. Together with \zcref{l:coarse-densities}, this shows that the functions $\bar c_N$ are bounded and equicontinuous on $[-E_{\mathrm{mid}}, E_{\mathrm{mid}}]$, uniformly in $N$ and in the sites.

It remains to verify the hypothesis of \zcref{c:extract-windows}. Recall that $\chi = \phi$ is the window of \zcref{d:selection}, and that $f_{N, e}$ is the density of the measure \eqref{e:extract-unfolded-at-e}, which here is
\[
 N^k \E \sum_\alpha \prod_{a = 1}^k w_\alpha(i_a) \, \delta_{a_N(e)(\lambda_\alpha - e)} ,
\]
the expected diagonal part of the permanent moment measure of \zcref{d:coarse-permanent} at the sites $i_1, \dots, i_k$, unfolded at the energy $e$ (\zcref{l:coarse-permanent}(a)). The hypothesis of \zcref{c:extract-windows} is
\[
 \sup_{|e| \le E_{\mathrm{mid}}} |f_{N, e}(0) - \bar c_N(e)| \to 0 ,
\]
uniformly in the sites.

We derive this hypothesis from \zcref{r:extract-uniform}, with the energy and the sites as parameters. Thus we take a sequence of energies $|e_N| \le E_{\mathrm{mid}}$ and of admissible sites, and we show that, along a subsequence, the densities $f_{N, e_N}$ converge locally uniformly to a constant $c_*$, and that $\bar c_N(e_N) \to c_*$. Both statements are to hold uniformly in the sites.

For $k = 1$, the measure in question is the local spectral measure $\ell_{i_1, N}$, unfolded at $e_N$. Here \zcref{c:extract-onepoint} applies with $c_* = 1 = M_1^X$, since $\E \ell^\eps_{i_1, N}(0) \to 1$ at interior sites for all $|e_N| \le E_{\mathrm{out}}$, by \zcref{p:int-balanced}.

Let $k \ge 2$. We pass to a subsequence along which $X_N(e_N)$ converges to some $X \in (0, \infty)$ and $i_a/N \to x_a$, and we order the sites. Then $\delta \le x_a \le 1 - \delta$ and $|x_a - x_b| \ge \delta$. We apply \zcref{t:extract-main} at the energy $e_N$ to the permanent moment measure of \zcref{d:coarse-permanent}, with $r_k = k!$.

The hypotheses of \zcref{t:extract-main} hold for the following reasons. \zcref[S]{l:coarse-permanent}(a) shows that the measure is dominated at the sites with $C_0 = 1$ and has the diagonal part above. The source limit \eqref{e:extract-source} holds with $\mathfrak f(z) = \mathfrak p^{X, z}_k(x_1, \dots, x_k)$, by \zcref{p:coarse-source-limit}. Finally, \zcref{l:res-permanent} and \eqref{e:extract-constant} give
\[
 \lim_{z \downarrow 0} z^{k - 1} \mathfrak f(z) = k (2k - 3)!! \, M_k^X(x_1, \dots, x_k) = \varkappa_{k, k!} \, M_k^X(x_1, \dots, x_k) .
\]

Thus \zcref{t:extract-main} applies with $c_* = M_k^X(x_1, \dots, x_k)$, and $\bar c_N(e_N) \to c_*$ by \zcref{l:coarse-densities}. Now \eqref{e:extract-window} implies \eqref{e:coarse-moments} along every sequence, uniformly in $0 < r \le \bar r_N$. As the hypotheses hold along every sequence in the critical regime, the convergence is uniform there.
\end{proof}

\section{The coarse law}\label{s:coarse-law}

We now prove \zcref{t:coarse}. The moments of \zcref{t:coarse-moments} control the tensor powers of the mass measure away from the diagonals and the boundary. We first show that this suffices in $L^1$. For $k \ge 1$ and $\mathbf y \in (0, 1]^k$, let $j_a = \lceil N y_a \rceil$, and define the \emph{step density}
\[
 M_{k, N}(\mathbf y) = N^k \Big\langle \prod_{a = 1}^k w_\alpha(j_a) \Big\rangle_{E, r} .
\]
It depends on $E$, $r$, and $W$, which we do not display.

\begin{lemma}\label{l:coarse-L1}
Let $k \ge 1$, and let $\bar r_N \to 0$ be a deterministic sequence. Then, uniformly in the critical regime and in $0 < r \le \bar r_N$,
\begin{equation}\label{e:coarse-L1}
 \big\| M_{k, N} - M_k^{X_N(E)} \big\|_{L^1([0, 1]^k)} \longrightarrow 0 .
\end{equation}
\end{lemma}

\begin{proof}
The weights of each eigenvector sum to one, and therefore
\[
 M_{k, N} \ge 0 , \qquad \int_{[0, 1]^k} M_{k, N}(\mathbf y) \dd \mathbf y = 1 .
\]
Suppose that \eqref{e:coarse-L1} fails. Then there exist $\eta > 0$ and a sequence of parameters in the critical regime, with $r \le \bar r_N$, along which the $L^1$ distance is at least $\eta$. We pass to a subsequence along which $X_N(E)$ converges to some $X \in (0, \infty)$.

Let $\mathbf y \in (0, 1)^k$ have distinct coordinates, and choose $\delta > 0$ with
\[
 2\delta < \min_a \min(y_a, 1 - y_a) , \qquad 2\delta < \min_{a \ne b} |y_a - y_b| .
\]
For large $N$, the sites $j_a = \lceil N y_a \rceil$ satisfy the hypotheses of \zcref{t:coarse-moments} with this $\delta$. That theorem and the continuity of $M_k^X$ in \zcref{l:coarse-densities} give $M_{k, N}(\mathbf y) \to M_k^X(\mathbf y)$. The excluded set of $\mathbf y$ has Lebesgue measure zero.

We now apply Scheff\'e's lemma. The function $M_k^X$ is a probability density by \eqref{e:coarse-consistency}, and
\[
 \|M_{k, N} - M_k^X\|_{L^1} = 2 - 2 \int \min(M_{k, N}, M_k^X) .
\]
The minimum converges almost everywhere to $M_k^X$ and is bounded by it. Dominated convergence implies $\|M_{k, N} - M_k^X\|_{L^1} \to 0$. Finally, $\|M_k^{X_N(E)} - M_k^X\|_{L^1} \to 0$ by the continuity of \zcref{l:coarse-densities}. This contradicts the choice of the sequence.
\end{proof}

\begin{proof}[Proof of \zcref{t:coarse}]
Let $f \in C([0, 1]^k)$. The definitions of $M_{k, N}$ and of the cells give
\begin{align*}
 \Big\langle \int f \dd (\mu_\alpha^{(N)})^{\otimes k} \Big\rangle_{E, r}
 &= \sum_{j_1, \dots, j_k} f(j_1/N, \dots, j_k/N) \Big\langle \prod_a w_\alpha(j_a) \Big\rangle_{E, r} \\
 &= \int_{[0, 1]^k} f(\lceil N \mathbf y \rceil/N) \, M_{k, N}(\mathbf y) \dd \mathbf y .
\end{align*}
The difference between the right side and $\int f M_{k, N}$ is bounded by the modulus of continuity of $f$ at $\sqrt k/N$. Recall from \zcref{d:brownian} that $M_k^X$ is the density of the $k$-th moment measure of $\mu_X$ under $\mathbb Q_X$. Together with \zcref{l:coarse-L1}, we obtain, uniformly in the critical regime and in $0 < r \le \bar r_N$,
\begin{equation}\label{e:coarse-tensor}
 \Big\langle \int f \dd (\mu_\alpha^{(N)})^{\otimes k} \Big\rangle_{E, r} - \E_{\mathbb Q_{X_N(E)}} \int f \dd \mu_{X_N(E)}^{\otimes k} \longrightarrow 0 .
\end{equation}

Let $\mathcal A$ denote the linear span of the constant function and of the functions on $\mathcal P([0, 1])$ given by
\[
 \mu \mapsto \prod_{a = 1}^k \mu(f_a) = \int (f_1 \otimes \dots \otimes f_k) \dd \mu^{\otimes k} ,
\]
for $k \ge 1$ and $f_a \in C([0, 1])$. By \eqref{e:coarse-tensor}, the convergence holds for every $\Phi \in \mathcal A$ in place of $\int f \dd \mu^{\otimes k}$. The space $\mathcal P([0, 1])$ is compact and metrizable, and $\mathcal A$ is an algebra of continuous functions that contains the constants. It separates points, since two probability measures that agree on all continuous functions are equal. By the Stone--Weierstrass theorem, $\mathcal A$ is dense in $C(\mathcal P([0, 1]))$ for the supremum norm.

Given a continuous $\Phi$ and $\eta > 0$, we choose $\Phi_\eta \in \mathcal A$ with $\|\Phi - \Phi_\eta\|_\infty \le \eta$. Both selections in \zcref{t:coarse} are probability measures, and the difference in \zcref{t:coarse} is bounded by $2\eta$ plus the corresponding difference for $\Phi_\eta$, which tends to zero. The uniform statement follows.

For the last statement, it suffices to show that the map
\[
 X \mapsto \E_{\mathbb Q_X} \Phi(\mu_X) = \E[Z_X \Phi(\mu_X)]
\]
is continuous. We realize all $g_X$ with one Brownian motion. As $X' \to X$, we have $g_{X'} \to g_X$ uniformly on $[0, 1]$, and $Z_{X'} \to Z_X$ and $\mu_{X'} \to \mu_X$ in total variation, almost surely. For $X' \le X_+$, we have
\[
 Z_{X'} \le \exp\Big( \sqrt{2X_+} \sup_{t \le 1} |\beta_t| + X_+ \Big) ,
\]
and the continuity follows from dominated convergence, since $\Phi$ is bounded.
\end{proof}

\begin{remark}\label{r:coarse-rv}
The limit in \zcref{t:coarse} is the law found by Rifkind and Vir\'ag for critical random Schr\"odinger operators \cite[Theorem~1.1]{rifkind2018eigenvectors}. For the operator on $\{1, \dots, n\}$ whose potential has variance $\sigma^2/n$, they show that the mass of an eigenvector chosen uniformly at random converges in law to a limit that depends on a parameter $\tau$, which is determined by $\sigma$ and the energy. Let $\tau > 0$, let $\beta'$ be a two-sided standard Brownian motion and $U$ an independent uniform variable on $[0, 1]$, and set $S(t) = \exp(\beta'_t/\sqrt 2 - |t|/4)$. Their limit is the law of the random probability measure
\[
 \frac{S(\tau(t - U))}{\int_0^1 S(\tau(s - U)) \dd s} \dd t , \qquad t \in [0, 1] .
\]
For $\tau = 4X$, this is the law of $\mu_X$ under $\mathbb Q_X$. Indeed, by Brownian scaling, $(\beta'_{4Xr}/\sqrt 2)_{r \in \R}$ has the law of $(\sqrt{2X} \beta'_r)_{r \in \R}$. Hence, for each $u \in [0, 1]$, the process $(S(4X(t - u)))_{t \in [0, 1]}$ has the law of
\[
 \Big( \exp\big( \sqrt{2X} \beta'_{t - u} - X |t - u| \big) \Big)_{t \in [0, 1]} .
\]
For a standard Brownian motion $\beta$ on $[0, 1]$, the process $(\beta_t - \beta_u)_{t \in [0, 1]}$ has the law of $(\beta'_{t - u})_{t \in [0, 1]}$, since its two branches from $u$ are independent Brownian motions. Comparing with \eqref{e:intro-rooted-density}, we find that the measure above, given $U = u$, has the law of $p_{X, u}(t) \dd t$. By \zcref{l:coarse-cameron-martin}, the mixture of these laws over a uniform $U$ coincides with the law of $\mu_X$ under $\overline{\mathbb Q}_X$, and $\overline{\mathbb Q}_X$ has first marginal $\mathbb Q_X$. The same comparison identifies the pair (shape, $U$) of \cite[Theorem~1.1]{rifkind2018eigenvectors} with $(\mu_X, U)$ under $\overline{\mathbb Q}_X$, which is the limit in \zcref{t:shape}(a).
\end{remark}

\begin{proof}[Proof of \zcref{c:coarse-cov}]
The exact identities \eqref{e:intro-coarse-cov} are elementary. They follow from the definition $\dd \mathbb Q_X = Z_X \dd \Prob$ and the moment densities $M_1^X = 1$ and $M_2^X = \mathcal C_X$, by Tonelli's theorem, for bounded measurable $f$ and $g$.

For the matrix limits, let $f$ and $g$ be bounded and Riemann integrable, and set
\[
 f_N(y) = f(\lceil Ny \rceil/N) , \qquad g_N(y) = g(\lceil Ny \rceil/N) , \qquad y \in (0, 1] .
\]
As in the proof of \zcref{t:coarse},
\begin{gather*}
 \big\langle \mu_\alpha^{(N)}(f) \big\rangle_{E, r} = \int_0^1 f_N M_{1, N} \dd y , \\
 \big\langle \mu_\alpha^{(N)}(f) \, \mu_\alpha^{(N)}(g) \big\rangle_{E, r} = \int_{[0, 1]^2} f_N(y_1) g_N(y_2) M_{2, N}(y_1, y_2) \dd y_1 \dd y_2 .
\end{gather*}
The functions $f_N$ and $g_N$ are bounded by $\|f\|_\infty$ and $\|g\|_\infty$, and they converge to $f$ and $g$ at every point of continuity, hence almost everywhere. By \zcref{l:coarse-L1} at $k = 1$ and $k = 2$, we may replace $M_{1, N}$ and $M_{2, N}$ by $M_1^X = 1$ and $M_2^X = \mathcal C_X$, with an error that tends to zero. Dominated convergence then gives the limits
\[
 \int_0^1 f(y) \dd y , \qquad \iint f(y_1) g(y_2) \mathcal C_X(y_1, y_2) \dd y_1 \dd y_2 ,
\]
and the covariance converges to the right side of \eqref{e:intro-coarse-cov}.
\end{proof}

\section{Rooted laws}\label{s:coarse-rooted}

We now prove parts (a) and (b) of \zcref{t:shape}. Recall the measure $\overline{\mathbb Q}_X$ and the rooted density $p_{X, x}$ of \eqref{e:intro-rooted-density}. We first describe the law of $\mu_X$ under the tilt by $e^{g_X(x)}$, which is the law of the mass measure seen from a root at $x$.

\begin{lemma}\label{l:coarse-cameron-martin}
Let $X > 0$ and $x \in [0, 1]$. Under the probability measure $e^{g_X(x)} \dd \Prob$, the random measure $\mu_X$ has the law of $p_{X, x}(t) \dd t$ under $\Prob$. Under $\overline{\mathbb Q}_X$, the root $U$ is uniform on $[0, 1]$, and given $U = u$, the measure $\mu_X$ has the law of $p_{X, u}(t) \dd t$ under $\Prob$. The branches $(\beta_{x - t} - \beta_x)_{t \in [0, x]}$ and $(\beta_{x + t} - \beta_x)_{t \in [0, 1 - x]}$ that enter $p_{X, x}$ are independent.
\end{lemma}

\begin{proof}
The density $e^{g_X(x)} = \exp(\sqrt{2X} \beta_x - Xx)$ is the Cameron--Martin density of the drift $\sqrt{2X} \1_{[0, x]}$. By the Cameron--Martin theorem \cite{revuz1999continuous}, under $e^{g_X(x)} \dd \Prob$, the process
\[
 \hat\beta_t = \beta_t - \sqrt{2X} \, (t \wedge x)
\]
is a standard Brownian motion. In terms of $\hat\beta$, we have
\[
 g_X(t) - g_X(x) = \sqrt{2X} (\hat\beta_t - \hat\beta_x) + 2X (t \wedge x - x) - X (t - x) = \sqrt{2X} (\hat\beta_t - \hat\beta_x) - X |t - x| .
\]
The measure $\mu_X$ has the density
\[
 \frac{e^{g_X(t) - g_X(x)}}{\int_0^1 e^{g_X(s) - g_X(x)} \dd s} ,
\]
and the first statement follows. The second follows from the definition of $\overline{\mathbb Q}_X$, whose second marginal is uniform, and the third from the independence of the increments of $\hat\beta$.
\end{proof}

\begin{proof}[Proof of \zcref{t:shape}(a) and (b)]
For (a), let $\Phi$ be continuous on $\mathcal P([0, 1]) \times [0, 1]$, and set
\[
 \widetilde\Phi(\mu) = \int_0^1 \Phi(\mu, t) \, \mu(\dd t) .
\]
We first check that $\widetilde\Phi$ is continuous on $\mathcal P([0, 1])$. Let $\mu_n \to \mu$. As $\Phi$ is uniformly continuous, we have
\[
 \int \Phi(\mu_n, t) \mu_n(\dd t) - \int \Phi(\mu, t) \mu_n(\dd t) \to 0 , \qquad \int \Phi(\mu, t) \mu_n(\dd t) \to \int \Phi(\mu, t) \mu(\dd t) .
\]
Now \zcref{t:coarse} and the continuity of $X \mapsto \E_{\mathbb Q_X} \widetilde\Phi(\mu_X)$, shown in its proof, imply that the left side in (a) converges to
\[
 \E_{\mathbb Q_X} \widetilde\Phi(\mu_X) = \E \Big[ Z_X \int_0^1 \Phi(\mu_X, t) \frac{e^{g_X(t)}}{Z_X} \dd t \Big] = \E \int_0^1 \Phi(\mu_X, t) e^{g_X(t)} \dd t = \E_{\overline{\mathbb Q}_X} \Phi(\mu_X, U) ,
\]
uniformly in $0 < r \le \bar r_N$.

For (b), let $i = i_N$ be sites such that $i/N$ converges to some $x \in (0, 1)$. For $k \ge 1$, $\mathbf y \in (0, 1]^k$, and $j_a = \lceil N y_a \rceil$, we define the rooted step density as in \zcref{s:coarse-law}. By \zcref{d:selection},
\[
 M^i_{k, N}(\mathbf y) = N^k \Big\langle \prod_a w_\alpha(j_a) \Big\rangle^i_{E, r} = \frac{N^{k + 1} \langle w_\alpha(i) \prod_a w_\alpha(j_a) \rangle_{E, r}}{N \langle w_\alpha(i) \rangle_{E, r}} .
\]
Let $\mathbf y \in (0, 1)^k$ have distinct coordinates, all different from $x$. Applying \zcref{t:coarse-moments} at the orders $k + 1$ and $1$, we see that the numerator converges to $M_{k + 1}^X(x, \mathbf y)$ and the denominator to one. The rooted step densities are nonnegative with integral one, and their limit $M_{k + 1}^X(x, \cdot)$ has integral $M_1^X(x) = 1$, by \eqref{e:coarse-consistency}. As in the proof of \zcref{l:coarse-L1}, Scheff\'e's lemma implies that
\[
 \big\| M^i_{k, N} - M_{k + 1}^X(x, \cdot) \big\|_{L^1} \to 0 ,
\]
uniformly in $0 < r \le \bar r_N$.

As in the proof of \zcref{t:coarse}, we find
\[
 \Big\langle \int f \dd (\mu_\alpha^{(N)})^{\otimes k} \Big\rangle^i_{E, r} \longrightarrow \int_{[0, 1]^k} f(\mathbf y) M_{k + 1}^X(x, \mathbf y) \dd \mathbf y = \E \Big[ e^{g_X(x)} \int f \dd \mu_X^{\otimes k} \Big]
\]
for all $f \in C([0, 1]^k)$, where the last identity is the definition of $M_{k + 1}^X$. By \zcref{l:coarse-cameron-martin}, the right side is
\[
 \E \int f \dd \big( p_{X, x}(t) \dd t \big)^{\otimes k} .
\]
Part (b) now follows from the Stone--Weierstrass argument of the proof of \zcref{t:coarse}.
\end{proof}

\section{The infinite wire}\label{s:coarse-wire}

As $X \to \infty$, the mass seen from the root lives on the scale $1/X$. In the notation of \zcref{r:coarse-rv}, the limit $p_\infty(s) \dd s$ of \zcref{t:shape}(c) is the normalized measure $S(4s) \dd s$ on $\R$, by Brownian scaling. This is the shape of Dumaz and Labb\'e \cite[Theorem~3]{dumaz2023localization}, centered at the root instead of at its center of mass. We first identify the side states of the infinite wire. Recall $g_1$, $A_s$, and $\Upsilon_s$ from \zcref{s:res-scaling}, and set $A_\infty = \int_0^\infty e^{g_1(u)} \dd u$.

\begin{lemma}\label{l:coarse-side}
\begin{enumerate}[label=(\alph*)]
\item The variable $A_\infty$ is finite almost surely, and it has the law of $1/\gamma$, where $\gamma$ is a standard exponential variable.
\item For all $q > 0$, $\Upsilon_s(q)$ decreases to $\Upsilon(q) = \E e^{-q A_\infty} = 2 \sqrt q \, K_1(2 \sqrt q)$ as $s \to \infty$, and $\Upsilon_s \to \Upsilon$ in $L^2((0, \infty), \dd q)$.
\item For all $s, p > 0$, we have $\E A_s^{-p} \le s^{-p} \exp(ps/2 + p^2 s/3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The law of large numbers for $\beta$ implies that $g_1(u)/u \to -1$ almost surely, and hence $A_\infty < \infty$ almost surely. For (a), the process $\tilde\beta_u = \beta_{2u}/\sqrt 2$ is a standard Brownian motion, and
\[
 g_1(2u) = 2(\tilde\beta_u - u) , \qquad A_\infty = 2 \int_0^\infty \exp\big( 2(\tilde\beta_u - u) \big) \dd u .
\]
Dufresne's identity \cite{dufresne1990distribution}, in the form of \cite[Theorem~6.2]{matsumoto2005exponentialI}, states that for $\mu > 0$,
\[
 \int_0^\infty \exp\big( 2(\tilde\beta_u - \mu u) \big) \dd u \quad \text{has the law of} \quad \frac{1}{2\gamma_\mu} ,
\]
where $\gamma_\mu$ has the Gamma law with parameter $\mu$. With $\mu = 1$, we obtain (a).

For (b), monotone convergence and (a) give
\[
 \Upsilon_s(q) = \E e^{-q A_s} \downarrow \E e^{-q A_\infty} = \int_0^\infty e^{-q/x - x} \dd x = 2 \sqrt q \, K_1(2 \sqrt q) .
\]
The last equality is \cite[(10.32.10)]{dlmf} with $\nu = -1$ and $z = 2 \sqrt q$, together with $K_{-1} = K_1$ \cite[(10.27.3)]{dlmf}. Let $s \ge s_0 > 0$. Then $0 \le \Upsilon_s \le \Upsilon_{s_0} \le 1$, and
\[
 \int_0^\infty \Upsilon_{s_0}(q)^2 \dd q \le \int_0^\infty \Upsilon_{s_0}(q) \dd q = \E A_{s_0}^{-1} ,
\]
which is finite by (c) (with $p = 1$). The $L^2$ convergence follows by dominated convergence.

For (c), we note that Jensen's inequality implies
\[
 A_s \ge s \exp\Big( \frac1s \int_0^s g_1(u) \dd u \Big) .
\]
The variable $s^{-1} \int_0^s g_1(u) \dd u$ is Gaussian with mean $-s/2$ and variance
\[
 \frac{2}{s^2} \int_0^s \int_0^s (u \wedge v) \dd u \dd v = \frac{2s}{3} .
\]
Its moment generating function gives
\[
 \E A_s^{-p} \le s^{-p} \, \E \exp\Big( -\frac ps \int_0^s g_1(u) \dd u \Big) = s^{-p} \exp\Big( \frac{ps}{2} + \frac{p^2 s}{3} \Big) . \qedhere
\]
\end{proof}

Recall the two-sided Brownian motion $(\beta_s)_{s \in \R}$ of \eqref{e:intro-shape}. We set
\[
 g_\infty(s) = \sqrt 2 \, \beta_s - |s| , \qquad Z_\infty = \int_\R e^{g_\infty(s)} \dd s , \qquad Z_\pm = \int_0^\infty e^{g_\infty(\pm s)} \dd s ,
\]
so that $p_\infty = e^{g_\infty}/Z_\infty$ and $Z_\infty = Z_+ + Z_-$. The variables $Z_+$ and $Z_-$ are independent, and each has the law of $A_\infty$.

\begin{proof}[Proof of \zcref{t:shape}(c)]
Let $X \ge 1$ and $u \in (0, 1)$. Recall the map $\sigma_{X, u}(t) = X(t - u)$, defined before \zcref{t:shape}, and let
\[
 J_{X, u} = \sigma_{X, u}([0, 1]) = [-Xu, X(1 - u)] .
\]
Given $U = u$, \zcref{l:coarse-cameron-martin} describes $\mu_X$ under $\overline{\mathbb Q}_X$ through the standard Brownian motion $\hat\beta$ defined in the proof of that lemma, with $x = u$. The pushforward of $p_{X, u}(t) \dd t$ under $\sigma_{X, u}$ has the density
\[
 s \mapsto X^{-1} p_{X, u}(u + s/X) , \qquad s \in J_{X, u} .
\] By Brownian scaling, the process
\[
 \check\beta_s = \sqrt X \, (\hat\beta_{u + s/X} - \hat\beta_u) , \qquad s \in J_{X, u} ,
\]
is the restriction of a two-sided standard Brownian motion to $J_{X, u}$ (its two branches are independent, by \zcref{l:coarse-cameron-martin}), and
\[
 \sqrt{2X} \, (\hat\beta_{u + s/X} - \hat\beta_u) - X |s/X| = \sqrt 2 \, \check\beta_s - |s| .
\]
Consequently, the pushforward has the law of
\[
 p^{(X, u)}(s) \dd s , \qquad p^{(X, u)}(s) = \frac{e^{g_\infty(s)} \1_{J_{X, u}}(s)}{Z_{X, u}} , \qquad Z_{X, u} = \int_{J_{X, u}} e^{g_\infty} .
\]

We now realize all these laws on one probability space. Let $(\beta_s)_{s \in \R}$ be a two-sided standard Brownian motion, $g_\infty$ as above, and $U'$ an independent uniform variable on $[0, 1]$. By the preceding paragraph, the law of $((\sigma_{X, U})_* \mu_X, U)$ under $\overline{\mathbb Q}_X$ is the law of $(p^{(X, U')}(s) \dd s, U')$. As $X \to \infty$, the intervals $J_{X, U'}$ increase to $\R$ almost surely, and $Z_{X, U'} \uparrow Z_\infty$. We claim that
\begin{equation}\label{e:coarse-shape-coupling}
 \big\| p^{(X, U')} - p_\infty \big\|_{L^1(\R)} = 2 \Big( 1 - \frac{Z_{X, U'}}{Z_\infty} \Big) \longrightarrow 0 \qquad \text{almost surely} .
\end{equation}
Indeed, on $J_{X, U'}$, the difference of the densities is
\[
 e^{g_\infty} \big( Z_{X, U'}^{-1} - Z_\infty^{-1} \big) \ge 0 ,
\]
with integral $1 - Z_{X, U'}/Z_\infty$. This is also the mass of $p_\infty$ outside $J_{X, U'}$, and the $L^1$ distance is twice this value.

Convergence in $L^1$ of densities implies weak convergence of the measures. Thus
\[
 \big( p^{(X, U')}(s) \dd s, U' \big) \to \big( p_\infty(s) \dd s, U' \big) \qquad \text{almost surely in } \mathcal P(\R) \times [0, 1] ,
\]
and the laws converge weakly. The same argument with $u = x$ fixed proves the second statement.
\end{proof}

\section{The mean shape}\label{s:coarse-mean}

We now prove \zcref{c:mean-shape}, and we show that $X^{-1} \mathcal C_X(x, x) \to \bar p_\infty(0)$, as announced after \zcref{c:mean-shape}. The first step writes the mean shape in terms of the operator $\mathscr L$ of \zcref{l:res-limit-semigroups}.

\begin{lemma}\label{l:coarse-mean-pairing}
For all $s \ge 0$,
\begin{equation}\label{e:coarse-mean-pairing}
 \bar p_\infty(s) = \int_0^\infty \Upsilon(q) \big( e^{-s \mathscr L} \Upsilon \big)(q) \dd q = \big\langle \Upsilon, e^{-s \mathscr L} \Upsilon \big\rangle_{L^2((0, \infty), \dd q)} .
\end{equation}
In particular, $\bar p_\infty(0) = \int_0^\infty \Upsilon(q)^2 \dd q$. Moreover, for $x \in (0, 1)$, we have $X^{-1} \mathcal C_X(x, x) \downarrow \bar p_\infty(0)$ as $X \to \infty$.
\end{lemma}

\begin{proof}
By the symmetry $\beta \mapsto (\beta_{-s})_{s \in \R}$, it suffices to consider $s \ge 0$. We insert
\[
 \frac{1}{Z_\infty} = \int_0^\infty e^{-q Z_\infty} \dd q ,
\]
and we use the independence of $Z_+$ and $Z_-$ and Tonelli's theorem. We find
\[
 \bar p_\infty(s) = \int_0^\infty \E e^{-q Z_-} \, \E \big[ e^{g_\infty(s)} e^{-q Z_+} \big] \dd q .
\]

Since $Z_-$ has the law of $A_\infty$, \zcref{l:coarse-side}(b) gives $\E e^{-q Z_-} = \Upsilon(q)$. For the second factor, we split
\[
 Z_+ = \int_0^s e^{g_\infty} + e^{g_\infty(s)} Z'_s , \qquad Z'_s = \int_0^\infty e^{g_\infty(s + v) - g_\infty(s)} \dd v ,
\]
where $Z'_s$ is independent of $(\beta_v)_{0 \le v \le s}$ and has the law of $A_\infty$ (by the Markov property of $\beta$ at time $s$). We have $g_\infty = g_1$ on $[0, \infty)$, with $g_1$ built from $\beta$. Conditioning on $(\beta_v)_{0 \le v \le s}$ and using \zcref{l:coarse-side}(b), we obtain
\[
 \E \big[ e^{g_\infty(s)} e^{-q Z_+} \big] = \E \big[ e^{g_1(s)} e^{-q A_s} \Upsilon(q e^{g_1(s)}) \big] = q^{-1} \mathcal T_s(q \Upsilon)(q) = \big( e^{-s \mathscr L} \Upsilon \big)(q) ,
\]
where the last step is \eqref{e:res-h-transform}. The second identity in \eqref{e:coarse-mean-pairing} follows from \zcref{l:res-limit-semigroups}(c), since $\Upsilon \in L^2$ by \zcref{l:coarse-side}(b).

For the last statement, \zcref{l:coarse-cameron-martin} and the definition of $\mathcal C_X$ give
\[
 \mathcal C_X(x, x) = \E \Big[ e^{g_X(x)} \frac{e^{g_X(x)}}{Z_X} \Big] = \E \, p_{X, x}(x) = X \, \E \big[ Z_{X, x}^{-1} \big] ,
\]
where $Z_{X, x}$ is the normalization of $p^{(X, x)}$ in the proof of \zcref{t:shape}(c), by the scaling used there. As $X$ increases, $J_{X, x}$ increases to $\R$, and $Z_{X, x}^{-1}$ decreases to $Z_\infty^{-1}$. For $X \ge 1/\min(x, 1 - x)$, the interval $J_{X, x}$ contains $[-1, 1]$, and
\[
 \E Z_{X, x}^{-1} \le \E \Big( \int_{-1}^1 e^{g_\infty} \Big)^{-1} < \infty ,
\]
by Jensen's inequality, as in \zcref{l:coarse-side}(c). Monotone convergence yields
\[
 X^{-1} \mathcal C_X(x, x) = \E Z_{X, x}^{-1} \downarrow \E Z_\infty^{-1} = \bar p_\infty(0) . \qedhere
\]
\end{proof}

To compute the right side of \eqref{e:coarse-mean-pairing}, we diagonalize $\mathscr L$. By \zcref{l:res-limit-semigroups}(b), the map $\mathcal U$ conjugates $\mathscr L$ to the closure $\mathscr H$ of $-\partial_y^2 + e^y + 1/4$ on $C_c^\infty(\R)$. For $k > 0$ and $y \in \R$, we set
\[
 \psi_k(y) = \frac 2\pi \big( k \sinh(2\pi k) \big)^{1/2} K_{2 \iu k}(2 e^{y/2}) .
\]
The function $K_{\iu \tau}(x)$ is real for $x, \tau > 0$, and $\psi_k$ is real. It is bounded, since $K_{\iu \tau}(x)$ is bounded as $x \downarrow 0$ and decays exponentially as $x \to \infty$.

\begin{lemma}\label{l:coarse-kl}
There exists an isometry $\mathcal W \colon L^2(\R, \dd y) \to L^2((0, \infty), \dd k)$ such that $(\mathcal W v)(k) = \int_\R \psi_k(y) v(y) \dd y$ for almost every $k$, for all $v \in L^1(\R) \cap L^2(\R)$, and
\begin{equation}\label{e:coarse-kl}
 \big\langle v, e^{-s \mathscr H} v \big\rangle_{L^2(\R)} = \int_0^\infty e^{-s (k^2 + 1/4)} |(\mathcal W v)(k)|^2 \dd k , \qquad v \in L^2(\R), \ s \ge 0 .
\end{equation}
\end{lemma}

\begin{proof}
The lemma is the Kontorovich--Lebedev inversion \cite[Section 10.43(v)]{dlmf}, written in the variables of $\mathscr H$. The normalization of $\psi_k$ enters the constant of \zcref{c:mean-shape}, and we first check it. Let $\omega$ be a function on $(0, \infty)$ such that $x^{-1} \omega(x)$ is continuously differentiable on $(0, \infty)$, and the functions $x \omega(x)$ and $x \, \dd(x^{-1} \omega(x))/\dd x$ are absolutely integrable on $(0, \infty)$; this is condition (a) of \cite[Section 10.43(v)]{dlmf}. Then \cite[(10.43.30)--(10.43.31)]{dlmf} state that
\begin{equation}\label{e:coarse-kl-dlmf}
 \omega(x) = \int_0^\infty \Omega(\tau) K_{\iu \tau}(x) \dd \tau , \qquad
 \Omega(\tau) = \frac{2 \tau \sinh(\pi \tau)}{\pi^2} \int_0^\infty \omega(x) K_{\iu \tau}(x) \frac{\dd x}{x} .
\end{equation}

Let $v \in C_c^\infty(\R)$, and set
\[
 (\mathcal W v)(k) = \int_\R \psi_k(y) v(y) \dd y , \qquad k > 0 .
\] The function $\omega(x) = v(2 \log(x/2))$ is smooth with compact support in $(0, \infty)$ and satisfies condition (a). We substitute $x = 2 e^{y/2}$, for which $\dd x/x = \dd y/2$, and $\tau = 2k$. By the definition of $\psi_k$, the second identity in \eqref{e:coarse-kl-dlmf} becomes
\[
 \Omega(2k) = \frac{2k \sinh(2\pi k)}{\pi^2} \int_\R v(y) K_{2 \iu k}(2 e^{y/2}) \dd y = \frac{(k \sinh(2\pi k))^{1/2}}{\pi} \, (\mathcal W v)(k) ,
\]
and the first identity, at $x = 2 e^{y/2}$, becomes
\begin{equation}\label{e:coarse-kl-inversion}
 v(y) = 2 \int_0^\infty \Omega(2k) K_{2 \iu k}(2 e^{y/2}) \dd k = \int_0^\infty \psi_k(y) (\mathcal W v)(k) \dd k .
\end{equation}
Thus the factor $\frac2\pi (k \sinh(2\pi k))^{1/2}$ in $\psi_k$ is the one for which the transform $\mathcal W$ and the expansion \eqref{e:coarse-kl-inversion} are inverse to each other.

Next, we deduce the isometry. Since \cite[Section 10.43(v)]{dlmf} does not state it, we include the short argument. We multiply \eqref{e:coarse-kl-inversion} by $\overline{v(y)}$ and integrate over $y$, and for the interchange of the integrals we use two bounds.

First, by \cite[(10.32.9)]{dlmf}, we have
\[
 K_{\iu \tau}(x) = \frac12 \int_\R e^{-x \cosh t + \iu \tau t} \dd t , \qquad x > 0 , \ \tau \ge 0 .
\] We shift the contour to $\R + \iu \theta$ with $0 \le \theta < \pi/2$, which is allowed since $|e^{-x \cosh(t + \iu \theta)}| = e^{-x \cos\theta \cosh t}$, and we arrive at
\begin{equation}\label{e:coarse-K-bound}
 |K_{\iu \tau}(x)| \le e^{-\theta \tau} K_0(x \cos\theta) , \qquad 0 \le \theta < \pi/2 .
\end{equation}
With $\tau = 2k$ and $\theta = \pi/2 - (1 + 2k)^{-1}$, this implies that
\[
 |\psi_k(y)| \le C (1 + k)^{1/2} \big( 1 + \log(1 + k) \big) ,
\]
uniformly for $y$ in compact sets.

Second, the modified Bessel equation $(x \partial_x)^2 K_{\iu \tau} = (x^2 - \tau^2) K_{\iu \tau}$ of \cite[(10.25.1)]{dlmf} becomes $(-\partial_y^2 + e^y) \psi_k = k^2 \psi_k$, since $x \partial_x = 2 \partial_y$, and two integrations by parts give
\begin{equation}\label{e:coarse-kl-eigen}
 \mathcal W (\mathscr H v) = (k^2 + 1/4) \, \mathcal W v , \qquad v \in C_c^\infty(\R) .
\end{equation}
Applying \eqref{e:coarse-kl-eigen} $n$ times and using the first bound, we find $|(\mathcal W v)(k)| \le C_n (1 + k)^{-n}$ for all $n$. Hence the double integral converges absolutely, and since $\psi_k$ is real, we obtain
\[
 \int_\R |v(y)|^2 \dd y = \int_0^\infty |(\mathcal W v)(k)|^2 \dd k , \qquad v \in C_c^\infty(\R) .
\]

Therefore $\mathcal W$ extends from $C_c^\infty(\R)$ to an isometry. For $v \in L^1 \cap L^2$, we approximate $v$ by $v_n \in C_c^\infty$ in $L^1$ and $L^2$. As $\psi_k$ is bounded, the integrals of $\psi_k v_n$ converge to that of $\psi_k v$ for every $k$, and a subsequence of $\mathcal W v_n$ converges almost everywhere to $\mathcal W v$.

It remains to prove \eqref{e:coarse-kl}. Let $\mathsf M$ denote multiplication by $k^2 + 1/4$. By \eqref{e:coarse-kl-eigen}, we have
\[
 \mathcal W (\mathscr H \pm \iu)^{-1} w = (\mathsf M \pm \iu)^{-1} \mathcal W w , \qquad w \in (\mathscr H \pm \iu) C_c^\infty(\R) .
\] This set is dense, since $\mathscr H$ is essentially self-adjoint on $C_c^\infty(\R)$ by \zcref{l:res-limit-semigroups}(b). By continuity, the identity holds for all $w \in L^2$.

By the Stone--Weierstrass theorem, the polynomials in $(\lambda + \iu)^{-1}$ and $(\lambda - \iu)^{-1}$ are dense in the continuous functions on $[1/4, \infty]$. Functional calculus implies that $\mathcal W e^{-s \mathscr H} = e^{-s \mathsf M} \mathcal W$, and since $\mathcal W$ is an isometry, we conclude that
\[
 \big\langle v, e^{-s \mathscr H} v \big\rangle = \big\langle \mathcal W v, e^{-s \mathsf M} \mathcal W v \big\rangle ,
\]
which is \eqref{e:coarse-kl}.
\end{proof}

\begin{proof}[Proof of \zcref{c:mean-shape}]
The function $\bar p_\infty$ is even, by the symmetry $\beta \mapsto (\beta_{-s})_{s \in \R}$ of the two-sided Brownian motion, and Tonelli's theorem gives
\[
 \int_\R \bar p_\infty(s) \dd s = \E \int_\R p_\infty(s) \dd s = 1 .
\]

We next compute $\bar p_\infty(0)$, by Beta--Gamma algebra. By \zcref{l:coarse-side}(a), the variables $\gamma_\pm = 1/Z_\pm$ are independent standard exponential variables, and
\[
 \bar p_\infty(0) = \E \frac{1}{Z_+ + Z_-} = \E \frac{\gamma_+ \gamma_-}{\gamma_+ + \gamma_-} .
\]
The sum $\gamma_+ + \gamma_-$ has the Gamma law with parameter two, the ratio $\gamma_+/(\gamma_+ + \gamma_-)$ is uniform on $[0, 1]$, and the two are independent. We write
\[
 \frac{\gamma_+ \gamma_-}{\gamma_+ + \gamma_-} = (\gamma_+ + \gamma_-) \cdot \frac{\gamma_+}{\gamma_+ + \gamma_-} \cdot \frac{\gamma_-}{\gamma_+ + \gamma_-} ,
\]
and we obtain
\[
 \bar p_\infty(0) = \E[\gamma_+ + \gamma_-] \int_0^1 v (1 - v) \dd v = 2 \cdot \frac16 = \frac13 .
\]

For the tail, we apply \zcref{l:coarse-mean-pairing}, the identity
\[
 e^{-s \mathscr L} = \mathcal U^{-1} e^{-s \mathscr H} \mathcal U ,
\]
and \zcref{l:coarse-kl} with $v = \mathcal U \Upsilon$. The function $\mathcal U \Upsilon(y) = e^{y/2} \Upsilon(e^y)$ is integrable and square integrable, since $\Upsilon \le \Upsilon_1 \le \bar\Upsilon_{1, 1}$ by \zcref{l:res-envelope}. We obtain
\begin{equation}\label{e:coarse-spectral}
 \bar p_\infty(s) = e^{-s/4} \int_0^\infty e^{-s k^2} \varpi(k) \dd k , \qquad \varpi(k) = \Big| \int_\R \psi_k(y) e^{y/2} \Upsilon(e^y) \dd y \Big|^2 .
\end{equation}

We now compute $\varpi$. With $x = 2 e^{y/2}$, we have
\[
 e^{y/2} \Upsilon(e^y) = 2 e^y K_1(x) = \frac{x^2}{2} K_1(x) , \qquad \dd y = \frac{2 \dd x}{x} ,
\]
and therefore
\[
 \int_\R \psi_k(y) e^{y/2} \Upsilon(e^y) \dd y = \frac 2\pi \big( k \sinh(2\pi k) \big)^{1/2} \int_0^\infty x K_1(x) K_{2 \iu k}(x) \dd x .
\]

We evaluate the last integral with three identities. The product formula \cite[(10.32.17)]{dlmf} gives
\[
 K_1(x) K_{2 \iu k}(x) = 2 \int_0^\infty K_{1 + 2 \iu k}(2x \cosh t) \cosh\big( (1 - 2\iu k) t \big) \dd t .
\]

Next, \cite[(10.43.19)]{dlmf} with $\mu = 2$ and $\nu = 1 + 2 \iu k$, and the substitution $x' = 2x \cosh t$, give
\[
 \int_0^\infty x K_{1 + 2\iu k}(2x \cosh t) \dd x = (2 \cosh t)^{-2} \, \Gamma(\tfrac12 - \iu k) \Gamma(\tfrac32 + \iu k) .
\]
The remaining integral is a beta integral. With $w' = e^{2t}$,
\[
 \int_0^\infty \frac{\cosh(a t)}{\cosh^2 t} \dd t = \int_0^\infty \frac{(w')^{a/2}}{(1 + w')^2} \dd w' = \Gamma(1 + \tfrac a2) \Gamma(1 - \tfrac a2) , \qquad |\Re a| < 2 ,
\]
which we use with $a = 1 - 2\iu k$. We combine these three identities with
\[
 \big| \Gamma(\tfrac12 + \iu k) \big|^2 = \frac{\pi}{\cosh(\pi k)} , \qquad \Gamma(\tfrac32 + \iu k) = (\tfrac12 + \iu k) \Gamma(\tfrac12 + \iu k) ,
\]
where the first identity is \cite[(5.4.4)]{dlmf}. We find
\[
 \int_0^\infty x K_1(x) K_{2 \iu k}(x) \dd x = \frac12 \big| \Gamma(\tfrac12 + \iu k) \big|^2 \big| \Gamma(\tfrac32 + \iu k) \big|^2 = \frac{\pi^2 (k^2 + 1/4)}{2 \cosh^2(\pi k)} .
\]
Inserting this into the definition of $\varpi$, we obtain
\begin{equation}\label{e:coarse-weight}
 \varpi(k) = 2\pi^2 k \Big( k^2 + \frac14 \Big)^2 \frac{\tanh(\pi k)}{\cosh^2(\pi k)} .
\end{equation}
Setting $s = 0$ in \eqref{e:coarse-spectral} and using $\bar p_\infty(0) = 1/3$, we find
\[
 \int_0^\infty \varpi(k) \dd k = \frac13 .
\]
A numerical evaluation of this integral of \eqref{e:coarse-weight} gives the same value, which confirms the normalization of \zcref{l:coarse-kl}.

Finally, \eqref{e:coarse-weight} implies that
\[
 \varpi(k) = \frac{\pi^3}{8} k^2 + O(k^4) \quad \text{as } k \downarrow 0 , \qquad \varpi(k) \le C k^5 e^{-\pi k} \quad \text{for } k \ge 1 .
\]
We split the integral in \eqref{e:coarse-spectral} at $k = 1$ and use
\[
 \int_0^\infty k^2 e^{-sk^2} \dd k = \frac{\sqrt\pi}{4} s^{-3/2} , \qquad \int_0^\infty k^4 e^{-sk^2} \dd k = \frac{3\sqrt\pi}{8} s^{-5/2} .
\]
We obtain
\[
 \int_0^\infty e^{-sk^2} \varpi(k) \dd k = \frac{\pi^{7/2}}{32 \, s^{3/2}} \big( 1 + O(s^{-1}) \big) , \qquad s \to \infty ,
\]
which proves \eqref{e:intro-tail}.
\end{proof}

The second moment of the mean shape is also explicit.

\begin{lemma}\label{l:coarse-second-moment}
We have $\int_\R s^2 \bar p_\infty(s) \dd s = 8\zeta(3)$.
\end{lemma}

\begin{proof}
By the evenness of $\bar p_\infty$, \eqref{e:coarse-spectral} and Tonelli's theorem,
\[
 \int_\R s^2 \bar p_\infty(s) \dd s = 2 \int_0^\infty \varpi(k) \int_0^\infty s^2 e^{-s(k^2 + 1/4)} \dd s \dd k = 4 \int_0^\infty \frac{\varpi(k)}{(k^2 + 1/4)^3} \dd k = 8\pi^2 J ,
\]
where we used \eqref{e:coarse-weight} and set
\[
 J = \int_0^\infty \frac{k \tanh(\pi k)}{\cosh^2(\pi k) (k^2 + 1/4)} \dd k .
\]
It remains to show that $J = \zeta(3)/\pi^2$, and we do this by a residue computation. We use the identity
\[
 \tanh(\pi k) \operatorname{sech}^2(\pi k) = -\frac{1}{2\pi} \, \partial_k \operatorname{sech}^2(\pi k) ,
\]
where $\operatorname{sech} = 1/\cosh$. An integration by parts without boundary terms gives
\[
 J = \frac{1}{2\pi} \int_0^\infty \operatorname{sech}^2(\pi k) \, \frac{1/4 - k^2}{(k^2 + 1/4)^2} \dd k = \frac{1}{2\pi} \Re \int_0^\infty f(k) \dd k , \qquad f(k) = \frac{\operatorname{sech}^2(\pi k)}{(1/2 + \iu k)^2} .
\]
For real $k$, we have $f(-k) = \overline{f(k)}$, and therefore
\[
 J = \frac{1}{4\pi} \int_\R f(k) \dd k .
\]

We now close the contour in the lower half-plane. Let $n \ge 1$ be an integer and $R > 0$, and consider the rectangle with vertices $\pm R$ and $\pm R - \iu n$. On its bottom side, we have
\[
 |\cosh(\pi(x - \iu n))| = \cosh(\pi x) , \qquad |1/2 + \iu k| \ge n ,
\]
and this side contributes $O(n^{-2})$. On the vertical sides, $|\cosh(\pi k)| \ge \sinh(\pi R)$, and they contribute $O(n e^{-2\pi R})$.

Inside the rectangle, the poles of $f$ are the zeros $k_m = -\iu (m + 1/2)$, $0 \le m < n$, of $\cosh(\pi k)$. Near $k_m$, we have $\cosh(\pi k) = -\iu (-1)^m \sinh(\pi (k - k_m))$, and hence
\[
 \operatorname{sech}^2(\pi k) = -\frac{1}{\pi^2 (k - k_m)^2} + O(1) ,
\]
with no term of order $(k - k_m)^{-1}$, since $\sinh^2$ is even. We write $(1/2 + \iu k)^2 = -(k - \iu/2)^2$. The residue of $f$ at $k_m$ is therefore
\[
 \frac{1}{\pi^2} \, \partial_k (k - \iu/2)^{-2} \big|_{k = k_m} = -\frac{2}{\pi^2} \big( -\iu (m + 1) \big)^{-3} = \frac{2\iu}{\pi^2 (m + 1)^3} .
\]
The rectangle is traversed clockwise, and we let $R \to \infty$ and then $n \to \infty$. We obtain
\[
 \int_\R f(k) \dd k = -2\pi\iu \sum_{m \ge 0} \frac{2\iu}{\pi^2 (m + 1)^3} = \frac{4}{\pi} \, \zeta(3) ,
\]
and we conclude that
\[
 J = \frac{1}{4\pi} \cdot \frac{4\zeta(3)}{\pi} = \frac{\zeta(3)}{\pi^2} . \qedhere
\]
\end{proof}

\begin{remark}\label{r:coarse-mean-physics}
The tail \eqref{e:intro-tail}, with the same constant, is the asymptotic form of the eigenfunction correlation of an infinite wire obtained by Efetov and Larkin \cite[(56)]{efetov1983kinetics}, in units in which their localization length $L_c$ is one. Ivanov, Ostrovsky, and Skvortsov \cite[(75)]{ivanov2009correlations} give the zero-frequency limit $R(0, x)$ of the correlation of the local density of states of an infinite wire, which describes the decay of a single eigenfunction, in the form
\[
 R(0, x) = 4\pi^2 \partial_t^2 \int_0^\infty k \tanh(\pi k) \cosh^{-2}(\pi k) e^{-(k^2 + 1/4) t} \dd k ,
\]
where $t = x/\xi$. By \eqref{e:coarse-spectral} and \eqref{e:coarse-weight}, we have $R(0, x) = 2\bar p_\infty(t)$, where the factor two is their normalization of the correlator. The expansion of Efetov and Larkin \cite[(57)]{efetov1983kinetics} corresponds to the second moment $\int_\R s^2 \bar p_\infty(s) \dd s = 8\zeta(3)$, which is \zcref{l:coarse-second-moment}. (The supplementary script \texttt{coarse\_constants.py} confirms this value, and the tail constant, numerically.)
\end{remark}

\section{Endpoints of the coarse law}\label{s:coarse-endpoints}

We now prove the third and fourth rows of the table in \zcref{p:endpoints}.

\begin{proposition}\label{p:coarse-endpoints}
As $X \downarrow 0$, the law of $\mu_X$ under $\mathbb Q_X$ converges weakly to the point mass $\delta_{\mathrm{Leb}}$, and $\mathcal C_X(x, y) \to 1$ uniformly in $x, y \in [0, 1]$. As $X \to \infty$, the law of $\mu_X$ under $\mathbb Q_X$ converges weakly to the law of $\delta_U$, with $U$ uniform on $[0, 1]$, and for $0 < x < y < 1$, there exists $C$ such that
\begin{equation}\label{e:coarse-correlation-decay}
 \mathcal C_X(x, y) \le C X e^{-X (y - x)/4} , \qquad X \ge 1/\min(x, 1 - y) .
\end{equation}
\end{proposition}

\begin{proof}
For $X \downarrow 0$, we realize all $g_X$ with one Brownian motion. Then $g_X \to 0$ uniformly on $[0, 1]$, and $Z_X \to 1$ and the density of $\mu_X$ converges uniformly to one, almost surely. For $X \le 1$, the variables $Z_X$ and the integrands in the definition of $M_2^X$ are bounded by
\[
 \exp\Big( 3 \big( \sqrt 2 \sup_{t \le 1} |\beta_t| + 1 \big) \Big) ,
\]
which is integrable. Dominated convergence yields
\[
 \E[Z_X \Phi(\mu_X)] \to \Phi(\mathrm{Leb})
\]
for every continuous $\Phi$ on $\mathcal P([0, 1])$, and $\mathcal C_X \to 1$ uniformly.

For $X \to \infty$, we use the coupling in the proof of \zcref{t:shape}(c). Under $\overline{\mathbb Q}_X$, the pair $(\mu_X, U)$ has the law of $(\mu^{(X)}, U')$, where $\mu^{(X)}$ is the pushforward of $p^{(X, U')}(s) \dd s$ under $s \mapsto U' + s/X$. Let $\eta > 0$. The Wasserstein distance satisfies
\begin{align*}
 W_1(\mu^{(X)}, \delta_{U'}) = \int |t - U'| \, \mu^{(X)}(\dd t) &\le \eta + \int_{|s| > X\eta} p^{(X, U')}(s) \dd s \\
 &\le \eta + \big\| p^{(X, U')} - p_\infty \big\|_{L^1} + \int_{|s| > X\eta} p_\infty(s) \dd s .
\end{align*}
By \eqref{e:coarse-shape-coupling}, the right side tends to $\eta$ almost surely, and $W_1(\mu^{(X)}, \delta_{U'}) \to 0$ almost surely. Since $\mathbb Q_X$ is the first marginal of $\overline{\mathbb Q}_X$, the law of $\mu_X$ under $\mathbb Q_X$ converges weakly to the law of $\delta_{U'}$.

For \eqref{e:coarse-correlation-decay}, \zcref{l:coarse-cameron-martin} and the scaling of the proof of \zcref{t:shape}(c) give
\[
 \mathcal C_X(x, y) = \E \, p_{X, x}(y) = X \, \E \Big[ \frac{e^{g_\infty(s)}}{Z_{X, x}} \Big] , \qquad s = X(y - x) .
\]
As $X \ge 1/\min(x, 1 - y)$, the interval $J_{X, x}$ contains $[-1, 0]$ and $[s, s + 1]$. Let
\[
 Z^{(0)} = \int_{-1}^0 e^{g_\infty(v)} \dd v , \qquad Z^{(s)} = \int_0^1 e^{g_\infty(s + v) - g_\infty(s)} \dd v .
\]
Then
\[
 Z_{X, x} \ge Z^{(0)} + e^{g_\infty(s)} Z^{(s)} , \qquad
 \frac{e^{g_\infty(s)}}{Z_{X, x}} \le \min\Big( \frac{e^{g_\infty(s)}}{Z^{(0)}}, \frac{1}{Z^{(s)}} \Big) \le \frac{e^{g_\infty(s)/2}}{(Z^{(0)} Z^{(s)})^{1/2}} .
\]
The variables $g_\infty(s)$, $Z^{(0)}$, and $Z^{(s)}$ depend on the increments of $\beta$ on $[0, s]$, $[-1, 0]$, and $[s, s + 1]$, and they are independent. The exponent $g_\infty(s)/2$ is Gaussian with mean $-s/2$ and variance $s/2$, and
\[
 \E e^{g_\infty(s)/2} = \E e^{\beta_s/\sqrt 2 - s/2} = e^{-s/4} ,
\]
and the variables $Z^{(0)}$ and $Z^{(s)}$ have the same law, with $\E (Z^{(0)})^{-1/2} < \infty$ by Jensen's inequality, as in \zcref{l:coarse-side}(c). Together, these bounds give \eqref{e:coarse-correlation-decay}.
\end{proof}

\chapter{The metallic expansion}\label{s:metallic}

In this section we prove \zcref{p:metallic}, which gives the first corrections to the eigenvector correlation $\mathcal C_X$ and to the function $I_X$ as $X \downarrow 0$. We also prove that the kernel $K_X(x, y; z)$ tends to $(1 - e^{-2z})/z^2 = 2 I_{\GUE}(z)$ as $X \downarrow 0$, uniformly in $0 < x \le y < 1$. This limit is the metallic endpoint of the last row of \zcref{p:endpoints}, which is proved in \zcref{s:scales}.

The two statements of \zcref{p:metallic} have different proofs. The correlation $\mathcal C_X$ is a Brownian functional, and we expand it by Taylor's theorem in the parameter $\sqrt{2X}$ of a Gaussian integral (\zcref{s:met-profile}). The function $I_X$ is defined in \zcref{d:kernels} through the diffusion $(\tilde B_t, \tilde F_t)$ with generator $X \Delta_D$. Heuristically, the semigroups in \eqref{e:intro-K} act almost as multiplication operators for small $X$, since the diffusion moves only by $O(\sqrt X)$ during the times $x$, $y - x$, and $1 - y$. In the limiting case $X = 0$, the semigroups would be the multiplications by $e^{-tzd}$, the singlet state would be $e^{-tzd}$, and the kernel would be $\int_D e^{-zd} \dd B \dd F$. We expand the semigroups in powers of $X$ by Duhamel's formula, with remainders in closed form (\zcref{s:met-singlet}). The main point is to bound these remainders uniformly over the closed time simplex $0 \le x \le y \le 1$. The difficulty is that some of the three times vanish on the faces of the simplex, where the corresponding factors give no decay in $B$. We overcome this with an envelope for $\log(1 + \tilde d_t)$, where $\tilde d_t = \tilde B_t - \tilde F_t$ is the function $d = B - F$ of \zcref{d:kernels} along the diffusion. This is the quantity $\log(1 + \gamma \tilde d_t)$ of \zcref{l:met-ito,l:met-envelope} with $\gamma = 1$, the value used in this section; \zcref{s:scales} uses other values of $\gamma$. The envelope shows that the killing accumulated over all the time intervals decays faster than every power of $B$. The coefficients are then elementary integrals, which we evaluate in \zcref{s:met-scalar}. In \zcref{s:met-modes}, we express them through the Neumann Laplacian and compare them, heuristically, with the corrections of Kravtsov and Mirlin \cite{kravtsov1994level}.

\section{The eigenvector correlation}\label{s:met-profile}

Recall the Brownian motion $\beta$ and the objects $g_X$, $Z_X$, and $\mathcal C_X$ of \zcref{d:brownian}, and the Neumann Green kernel $G_{\mathrm N}$ of \zcref{p:metallic}.

\begin{lemma}\label{l:met-profile}
Let $X_0 > 0$. There exists $C > 0$ such that for all $X \in (0, X_0]$,
\begin{equation}\label{e:met-profile}
\sup_{x, y \in [0, 1]} \big| \mathcal C_X(x, y) - 1 - 2 X G_{\mathrm N}(x, y) \big| \le C X^2 .
\end{equation}
\end{lemma}

\begin{proof}
For $\tau \in \R$ and $x, y \in [0, 1]$, we set
\[
g^\tau(u) = \tau \beta_u - \frac{\tau^2 u}{2}, \qquad Z^\tau = \int_0^1 e^{g^\tau(u)} \dd u, \qquad R^\tau(x, y) = \frac{e^{g^\tau(x) + g^\tau(y)}}{Z^\tau} .
\]
Since $g_X = g^{\sqrt{2X}}$, we have $\mathcal C_X(x, y) = \E R^{\sqrt{2X}}(x, y)$. We will show that $\tau \mapsto \E R^\tau(x, y)$ is an even function of class $C^4$ whose fourth derivative is bounded uniformly in $x$, $y$, and $|\tau| \le \sqrt{2 X_0}$, and we will compute its second derivative at $\tau = 0$.

We begin by justifying differentiation under the expectation. Let $\tau_0 = \sqrt{2X_0}$, and set
\[
\beta^* = \sup_{u \in [0, 1]} |\beta_u| .
\]
Differentiating $e^{g^\tau(u)}$ $j$ times in $\tau$ produces $e^{g^\tau(u)}$ times a polynomial of degree at most $j$ in $\beta_u - \tau u$ and $u$. For $|\tau| \le \tau_0$ and $u \in [0, 1]$, we have
\[
\big| \partial_\tau^j e^{g^\tau(u)} \big| \le C_j (1 + \beta^* + \tau_0)^j e^{g^\tau(u)}, \qquad \big| \partial_\tau^j Z^\tau \big| \le C_j (1 + \beta^* + \tau_0)^j Z^\tau,
\]
and the same bound holds for $e^{g^\tau(x) + g^\tau(y)}$. Expanding the derivatives of $R^\tau = e^{g^\tau(x) + g^\tau(y)} (Z^\tau)^{-1}$ by the Leibniz rule, we find that for $0 \le j \le 4$
\begin{equation}\label{e:met-profile-domination}
\sup_{x, y \in [0, 1]} \big| \partial_\tau^j R^\tau(x, y) \big| \le C_j (1 + \beta^* + \tau_0)^j R^\tau(x, y) \le C_j (1 + \beta^* + \tau_0)^j e^{3 \tau_0 \beta^* + \tau_0^2/2},
\end{equation}
where we used $e^{g^\tau(x) + g^\tau(y)} \le e^{2\tau_0 \beta^*}$ and $Z^\tau \ge e^{-\tau_0 \beta^* - \tau_0^2/2}$ in the last step. The reflection principle implies that $\beta^*$ has Gaussian tails, and the right side of \eqref{e:met-profile-domination} is therefore integrable.

Therefore $\tau \mapsto \E R^\tau(x, y)$ is of class $C^4$ on $[-\tau_0, \tau_0]$, with derivatives $\E \partial_\tau^j R^\tau(x, y)$. Further, its fourth derivative is bounded uniformly in $x$ and $y$. Since $-\beta$ is a Brownian motion, $R^{-\tau}(x, y)$ has the same law as $R^\tau(x, y)$. It follows that $\E R^\tau(x, y)$ is an even function of $\tau$, whose odd derivatives vanish at $\tau = 0$. Taylor's theorem and $R^0 = 1$ then yield
\begin{equation}\label{e:met-profile-taylor}
\E R^\tau(x, y) = 1 + \frac{\tau^2}{2} \E \partial_\tau^2 R^\tau(x, y) \big|_{\tau = 0} + O(\tau^4),
\end{equation}
uniformly in $x, y \in [0, 1]$ and $|\tau| \le \tau_0$.

We now compute the second derivative. Let
\[
\beta^{(1)} = \int_0^1 \beta_u \dd u, \qquad \beta^{(2)} = \int_0^1 (\beta_u^2 - u) \dd u .
\]
At $\tau = 0$, we have
\[
\begin{gathered}
\partial_\tau e^{g^\tau(x) + g^\tau(y)} = \beta_x + \beta_y, \qquad \partial_\tau^2 e^{g^\tau(x) + g^\tau(y)} = (\beta_x + \beta_y)^2 - (x + y), \\
\partial_\tau Z^\tau = \beta^{(1)}, \qquad \partial_\tau^2 Z^\tau = \beta^{(2)} .
\end{gathered}
\]
Differentiating the quotient twice, we find
\[
\partial_\tau^2 R^\tau(x, y) \big|_{\tau = 0} = (\beta_x + \beta_y)^2 - (x + y) - 2 (\beta_x + \beta_y) \beta^{(1)} - \beta^{(2)} + 2 \big( \beta^{(1)} \big)^2 .
\]
We have $\E \beta^{(2)} = 0$, $\E (\beta^{(1)})^2 = 1/3$, $\E \beta_x \beta_y = \min(x, y)$, and
\[
\E \beta_x \beta^{(1)} = \int_0^1 \min(x, u) \dd u = x - \frac{x^2}{2} .
\]
Using these identities and $\min(x, y) - x - y = -\max(x, y)$, we conclude that
\[
\E \partial_\tau^2 R^\tau(x, y) \big|_{\tau = 0} = 2 \min(x, y) - 2x - 2y + x^2 + y^2 + \frac23 = 2 G_{\mathrm N}(x, y) .
\]
Inserting this into \eqref{e:met-profile-taylor} with $\tau = \sqrt{2X}$ proves \eqref{e:met-profile}.
\end{proof}

\section{Feynman--Kac preliminaries}\label{s:met-fk}

We now collect the facts about the diffusions of \zcref{d:kernels} and \zcref{r:intro-singlet} that the expansion of $I_X$ uses. Since \zcref{s:scales} uses them with a different time scale and a different size of the killing, we state them with general parameters.

We say that a function on $D$ is smooth if it is the restriction to $D$ of a smooth function on an open neighborhood of $D$ in $\R^2$, and we let $C^\infty(D)$ denote the space of these functions. A smooth function of $(B, F)$ is a smooth function on $\mathbb H^2 \times S^2$ (the hyperbolic cosine $B$ and the cosine $F$ of the two distances to the base points are smooth functions of the squares of these distances). For $f, g \in C^\infty(D)$, we set
\[
\langle \nabla_D f, \nabla_D g \rangle = (B^2 - 1) \, \partial_B f \, \overline{\partial_B g} + (1 - F^2) \, \partial_F f \, \overline{\partial_F g}, \qquad |\nabla_D f|^2 = \langle \nabla_D f, \nabla_D f \rangle,
\]
which is the inner product of the Riemannian gradients on $\mathbb H^2 \times S^2$, linear in the first argument and conjugate linear in the second. We say that a function $f$ on $D$ has \emph{polynomial growth} if there exist $C, q \ge 0$ such that $|f| \le C (1 + d)^q$ on $D$. Note that $1 \le B \le 1 + d$, since $|F| \le 1$. In particular, every polynomial in $B$ and $F$ has polynomial growth. We will often use the identities
\begin{equation}\label{e:met-d-identities}
\Delta_D d = 2(B + F), \qquad |\nabla_D d|^2 = B^2 - F^2 = d (B + F), \qquad 0 \le B + F \le d + 2 .
\end{equation}

Recall that the radial diffusion $(\tilde B_t, \tilde F_t)$ of \zcref{d:kernels} has generator $X \Delta_D$, and that the singlet diffusion $(B_t, F_t)$ of \zcref{r:intro-singlet} has generator $X \Delta^{\mathrm s}_D$, where $\Delta^{\mathrm s}_D = d \Delta_D d^{-1}$, and is stopped at the corner $(1, 1)$. We write $\tilde d_t = \tilde B_t - \tilde F_t$ and $d_t = B_t - F_t$. For a measurable function $f$ of polynomial growth, $t \ge 0$, and $\Re z > 0$, we define $e^{t(X \Delta_D - z d)} f$ by the Feynman--Kac formula of \zcref{d:kernels}, whose expectation is finite by \eqref{e:met-moments} below. By the Markov property of $(\tilde B_t, \tilde F_t)$, these operators form a semigroup on the functions of polynomial growth, and
\begin{equation}\label{e:met-fk-domination}
\big| e^{t(X \Delta_D - z d)} f \big| \le e^{t(X \Delta_D - (\Re z) d)} |f| .
\end{equation}

\begin{lemma}\label{l:met-ito}
Let $X$, $\gamma$, and $T$ be positive, and let $\Theta \ge X (1 + 2\gamma) T$.
\begin{enumerate}[label=(\alph*)]
\item For $f \in C^\infty(D)$ and $p \in D$, the process
\[
f(\tilde B_t, \tilde F_t) - f(p) - X \int_0^t \Delta_D f(\tilde B_s, \tilde F_s) \dd s, \qquad t \ge 0,
\]
is a continuous local martingale under $\E_p$, with quadratic variation
\[
2X \int_0^t |\nabla_D f|^2 (\tilde B_s, \tilde F_s) \dd s .
\]
For a complex martingale $M$, quadratic variation here means the positive
process $[\Re M]+[\Im M]$.
\item Let $(R_t)_{t \ge 0}$ denote either $\gamma \tilde d_t$ under $\E_p$ or $\gamma d_t$ under $\E^{\mathrm s}_p$, where in the second case $p$ lies in the interior of $D$, and set $\ell_t = \log(1 + R_t)$. There exists a continuous local martingale $N$ with $N_0 = 0$ and $\langle N \rangle_T \le 2\Theta$ such that $\ell_t - \ell_0 - N_t$ is a continuous process of finite variation with values in $[-\Theta, 2\Theta]$ for $t \le T$.
\item With $R_t$ as in (b), for all $m \ge 0$,
\begin{equation}\label{e:met-moments}
\sup_{t \le T} \E (1 + R_t)^m \le e^{m(m + 2) \Theta} (1 + R_0)^m .
\end{equation}
\item With $R_t$ as in (b), and with $\Prob$ denoting the law under which $R$ is defined,
\begin{equation}\label{e:met-log-tail}
\Prob\Big( \inf_{t \le T} (1 + R_t) < (1 + R_0)^{1/2} \Big) \le \exp\Big( - \frac{\big( \frac12 \log(1 + R_0) - \Theta \big)_+^2}{4 \Theta} \Big) .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with (a), and first let $p \in D^\circ$. By the boundary classification that precedes \eqref{e:res-flat-sde}, the radial diffusion started at $p$ stays in $D^\circ$. Its coordinates solve the stochastic differential equations \eqref{e:res-flat-sde}, driven by independent standard Brownian motions $\beta^1$ and $\beta^2$. In particular,
\[
\dd \langle \tilde B \rangle_t = 2X (\tilde B_t^2 - 1) \dd t, \qquad \dd \langle \tilde F \rangle_t = 2X (1 - \tilde F_t^2) \dd t, \qquad \langle \tilde B, \tilde F \rangle_t = 0 .
\]
Since $f$ is smooth on a neighborhood of $D$, Itô's formula applies to $f(\tilde B_t, \tilde F_t)$, and we find
\[
\begin{aligned}
\dd f(\tilde B_t, \tilde F_t) = {} & X \Delta_D f(\tilde B_t, \tilde F_t) \dd t + \big( 2X (\tilde B_t^2 - 1) \big)^{1/2} \partial_B f(\tilde B_t, \tilde F_t) \dd \beta^1_t \\
& + \big( 2X (1 - \tilde F_t^2) \big)^{1/2} \partial_F f(\tilde B_t, \tilde F_t) \dd \beta^2_t ,
\end{aligned}
\]
where we used $\Delta_D = (B^2 - 1) \partial_B^2 + 2B \partial_B + (1 - F^2) \partial_F^2 - 2F \partial_F$. The local martingale part has the quadratic variation $2X \int_0^t |\nabla_D f|^2 (\tilde B_s, \tilde F_s) \dd s$, which proves (a) for $p \in D^\circ$.

Now let $p$ lie on the boundary of $D$. We write $N_t$ for the process in (a), and we set
\[
A_t = 2X \int_0^t |\nabla_D f|^2 (\tilde B_s, \tilde F_s) \dd s .
\]
The diffusion does not reach the boundary of $D$ at positive times (see the discussion after \zcref{d:kernels}). For $\eps > 0$, the Markov property at time $\eps$ and the first case show that $N_t - N_\eps$ and $|N_t - N_\eps|^2 - (A_t - A_\eps)$, $t \ge \eps$, are continuous local martingales for the filtration of the diffusion. For $n \ge 1$, let $T_n$ be the first time $t$ with $|N_t| + A_t \ge n$. The stopped increments
\[
N_{t\wedge T_n}-N_{\eps\wedge T_n},\qquad
|N_{t\wedge T_n}-N_{\eps\wedge T_n}|^2-(A_{t\wedge T_n}-A_{\eps\wedge T_n}),\qquad t\ge\eps,
\]
are bounded martingales: they vanish on $\{T_n\le\eps\}$, and on $\{T_n>\eps\}$ the preceding local martingales are stopped at $T_n$. We let $\eps \downarrow 0$, using $N_0 = A_0 = 0$ and bounded convergence, and find that $N_{t \wedge T_n}$ and $|N_{t \wedge T_n}|^2 - A_{t \wedge T_n}$ are martingales on $[0, \infty)$. Since $T_n \to \infty$, (a) follows for $p$.

We next prove (b) for the radial diffusion. Let $\ell(r) = \log(1 + \gamma r)$ for $r \ge 0$. Applying (a) to $\ell(d)$, we see that $\ell_t - \ell_0 - X \int_0^t \Delta_D \ell(d)(\tilde B_s, \tilde F_s) \dd s$ is a local martingale with quadratic variation $2X \int_0^t |\nabla_D \ell(d)|^2 (\tilde B_s, \tilde F_s) \dd s$. The identities \eqref{e:met-d-identities} give
\[
\Delta_D \ell(d) = \frac{2 \gamma (B + F)}{1 + \gamma d} - \frac{\gamma^2 d (B + F)}{(1 + \gamma d)^2}, \qquad |\nabla_D \ell(d)|^2 = \frac{\gamma^2 d (B + F)}{(1 + \gamma d)^2} .
\]
We write $R = \gamma d$. The last inequality in \eqref{e:met-d-identities} implies that $0 \le \gamma (B + F) \le R + 2\gamma$, and we find
\[
0 \le \frac{2 \gamma (B + F)}{1 + R} \le \frac{2 (R + 2 \gamma)}{1 + R} \le 2 (1 + 2\gamma), \qquad 0 \le \frac{\gamma^2 d (B + F)}{(1 + R)^2} \le \frac{R (R + 2\gamma)}{(1 + R)^2} \le 1 + 2\gamma .
\]
Multiplying by $X$, we obtain
\[
-X(1 + 2\gamma) \le X \Delta_D \ell(d) \le 2 X (1 + 2\gamma), \qquad 2 X |\nabla_D \ell(d)|^2 \le 2X(1 + 2\gamma) .
\]
These bounds, integrated over $[0, t]$ with $t \le T$, imply (b).

For the singlet diffusion, the drift $-2 X d^{-1} \langle \nabla_D \, \cdot \, , \nabla_D d \rangle$ of $X \Delta^{\mathrm s}_D$ cancels the first-order term of $\Delta_D \ell(d)$. Indeed, by \eqref{e:met-d-identities},
\[
\Delta^{\mathrm s}_D \ell(d) = \Delta_D \ell(d) - \frac{2 \ell'(d) |\nabla_D d|^2}{d} = \ell''(d) |\nabla_D d|^2 = - \frac{\gamma^2 d (B + F)}{(1 + \gamma d)^2},
\]
which is smooth on $D$ and vanishes at the corner. By the stochastic differential equation for the singlet diffusion in \zcref{l:res-singlet}, Itô's formula applies to $\ell(d)$ up to the time at which the corner is reached, and $\ell_t$ is constant after this time. The bounds above then imply (b), with $\ell_t - \ell_0 - N_t$ nonincreasing.

For (c), we apply Itô's formula to $e^{m \ell_t} = (1 + R_t)^m$. By the bounds in the proof of (b), its drift is bounded by $m (2 + m) X (1 + 2\gamma) e^{m \ell_t}$. We stop at the exit time of $\{R \le n\}$, take expectations, and apply Gronwall's lemma. Letting $n \to \infty$ and using Fatou's lemma, we obtain \eqref{e:met-moments}.

We now prove (d). We may assume that $\delta = \frac12 \log(1 + R_0) - \Theta$ is positive. Using (b), we see that on the event in \eqref{e:met-log-tail},
\[
\inf_{t \le T} N_t \le -\frac12 \log(1 + R_0) + \Theta = -\delta .
\]
For $\sigma > 0$, the process $\exp(-\sigma N_t - \sigma^2 \langle N \rangle_t / 2)$ is a nonnegative local martingale, hence a supermartingale, and $\langle N \rangle_T \le 2 \Theta$. Doob's maximal inequality implies that
\[
\Prob\Big( \inf_{t \le T} N_t \le -\delta \Big) \le \Prob\Big( \sup_{t \le T} e^{-\sigma N_t - \sigma^2 \langle N \rangle_t / 2} \ge e^{\sigma \delta - \sigma^2 \Theta} \Big) \le e^{-\sigma \delta + \sigma^2 \Theta},
\]
and the choice $\sigma = \delta / (2\Theta)$ gives \eqref{e:met-log-tail}.
\end{proof}

We will use \zcref{l:met-ito} through the following bound on the Feynman--Kac weight of a path along which polynomial factors and killing factors are collected at finitely many times. For $\lambda > 0$, $\Theta > 0$, and $\tau \ge 0$, we define
\begin{equation}\label{e:met-envelope-function}
\mathcal E_\tau(R) = \exp\big( -\lambda \tau \big( (1 + R)^{1/2} - 1 \big) \big) + \exp\Big( - \frac{\big( \frac12 \log(1 + R) - \Theta \big)_+^2}{8 \Theta} \Big), \qquad R \ge 0,
\end{equation}
and we suppress the dependence on $\lambda$ and $\Theta$ in the notation. The function $\mathcal E_\tau$ is nonincreasing in $\tau$ and bounded by two. Observe that the second term in \eqref{e:met-envelope-function} decays faster than every power of $1 + R$, since its logarithm behaves like $-(\log(1 + R))^2/(32 \Theta)$ as $R \to \infty$. In particular, $(1 + R)^q \mathcal E_\tau(R)$ is integrable over $[0, \infty)$ for all $q \ge 0$ and $\tau > 0$.

\begin{lemma}\label{l:met-envelope}
Let $X$, $\gamma$, $T$, $\Theta$, and $R_t$ be as in \zcref{l:met-ito}, and let $\lambda > 0$, $n \ge 1$, and $q \ge 0$. Let $0 \le t_1 \le \dots \le t_n \le T$ and $r_1, \dots, r_n \ge 0$, and set $\tau = t_n + r_1 + \dots + r_n$. Then
\begin{equation}\label{e:met-envelope}
\E \bigg[ \prod_{i = 1}^n (1 + R_{t_i})^q e^{-\lambda r_i R_{t_i}} \exp\Big( -\lambda \int_0^{t_n} R_s \dd s \Big) \bigg] \le e^{2 n q (n q + 1) \Theta} (1 + R_0)^{n q} \, \mathcal E_\tau(R_0) .
\end{equation}
\end{lemma}

\begin{proof}
Let $G$ denote the event that $1 + R_t \ge (1 + R_0)^{1/2}$ for all $t \le T$. The exponential factors in \eqref{e:met-envelope} satisfy, on $G$,
\[
\prod_{i = 1}^n e^{-\lambda r_i R_{t_i}} \exp\Big( -\lambda \int_0^{t_n} R_s \dd s \Big) \le \exp\big( -\lambda \tau \big( (1 + R_0)^{1/2} - 1 \big) \big) .
\]
Using Hölder's inequality and \eqref{e:met-moments} with $m = nq$, we find
\[
\E \prod_{i = 1}^n (1 + R_{t_i})^q \le \prod_{i = 1}^n \Big( \E (1 + R_{t_i})^{n q} \Big)^{1/n} \le e^{n q (n q + 2) \Theta} (1 + R_0)^{n q} .
\]
We bound the exponential factors by one on the complement of $G$. By the Cauchy--Schwarz inequality, Hölder's inequality, \eqref{e:met-moments} with $m = 2nq$, and \eqref{e:met-log-tail}, we have
\[
\E \Big[ \prod_{i = 1}^n (1 + R_{t_i})^q \1_{G^c} \Big] \le e^{n q (2 n q + 2) \Theta} (1 + R_0)^{n q} \exp\Big( - \frac{\big( \frac12 \log(1 + R_0) - \Theta \big)_+^2}{8 \Theta} \Big) .
\]
Adding the two bounds yields \eqref{e:met-envelope}.
\end{proof}

The expansions of the next section rest on the following form of Duhamel's formula.

\begin{lemma}\label{l:met-duhamel}
Let $X > 0$, $\Re z > 0$, and $T > 0$. Let $u \colon [0, T] \times D \to \C$ be such that $u(t, \cdot) \in C^\infty(D)$ for all $t$, the functions $u$, $\partial_t u$, $\partial_B u$, $\partial_F u$, and $\Delta_D u$ are continuous on $[0, T] \times D$, and there exist $C, q \ge 0$ such that
\[
|u| + |\partial_t u| + |\nabla_D u| + |\Delta_D u| \le C (1 + d)^q \qquad \text{on } [0, T] \times D .
\]
Let $g = \partial_t u - (X \Delta_D - z d) u$. Then
\begin{equation}\label{e:met-duhamel}
e^{T(X \Delta_D - z d)} u(0) = u(T) - \int_0^T e^{(T - r)(X \Delta_D - z d)} g(r) \dd r .
\end{equation}
\end{lemma}

\begin{proof}
Fix $p \in D$, and consider under $\E_p$ the process
\[
N_r = \exp\Big( -z \int_0^r \tilde d_s \dd s \Big) u(T - r, \tilde B_r, \tilde F_r), \qquad 0 \le r \le T .
\]
By \zcref{l:met-ito}(a) and Itô's formula for its product with the factor of finite variation, the process
\[
N_r - N_0 + \int_0^r e^{-z \int_0^s \tilde d_v \dd v} g(T - s, \tilde B_s, \tilde F_s) \dd s, \qquad 0 \le r \le T,
\]
is a local martingale, whose quadratic variation at time $T$ has expectation at most $2X \int_0^T \E_p |\nabla_D u|^2 (T - s, \tilde B_s, \tilde F_s) \dd s$. This expectation is finite by the growth assumption and \eqref{e:met-moments} with $\gamma = 1$, and a local martingale with this property is a martingale with mean zero.

Taking expectations at $r = T$, and using Fubini's theorem, which applies since $g$ has polynomial growth uniformly in $t$, we obtain
\[
\E_p N_T - u(T, p) = - \int_0^T \Big( e^{s(X \Delta_D - z d)} g(T - s) \Big)(p) \dd s .
\]
Since $\E_p N_T = (e^{T(X \Delta_D - z d)} u(0))(p)$, the change of variables $r = T - s$ gives \eqref{e:met-duhamel}.
\end{proof}

\section{Expansion of the singlet state}\label{s:met-singlet}

We now expand the singlet state and the right branch $e^{b(X \Delta_D - zd)} \Psi^{X, z}_c$ of the kernel \eqref{e:intro-K} in powers of $X$. Throughout this section, $\Re z > 0$. Recall the singlet operator $\Delta^{\mathrm s}_D = d \Delta_D d^{-1}$, and let $\C + d \, C^\infty(D)$ denote the space of functions $c + d g$ with $c \in \C$ and $g \in C^\infty(D)$. Since $1/d$ is harmonic for $\Delta_D$ away from the corner, we have
\begin{equation}\label{e:met-singlet-operator}
\Delta^{\mathrm s}_D (c + d g) = d \, \Delta_D g, \qquad c \in \C, \ g \in C^\infty(D),
\end{equation}
away from the corner, and we use the right side to define $\Delta^{\mathrm s}_D$ on $\C + d \, C^\infty(D)$. For $k \ge 0$ and $t \ge 0$, we define functions $\Psi^{[k]}_t$ on $D$ by
\begin{equation}\label{e:met-singlet-recursion}
\Psi^{[0]}_t = e^{-t z d}, \qquad \Psi^{[k]}_t = \int_0^t e^{-(t - r) z d} \, \Delta^{\mathrm s}_D \Psi^{[k - 1]}_r \dd r \quad (k \ge 1).
\end{equation}
We will see that $\Psi^{[k]}_t$ is the coefficient of $X^k$ in the singlet state $\Psi^{X, z}_t$. For $\tau \ge 0$, we call a function on $D$ an \emph{exponential polynomial of order $\tau$} if it is the product of $e^{-\tau z d}$ and a polynomial in $B$ and $F$.

\begin{lemma}\label{l:met-singlet}
The following statements hold.
\begin{enumerate}[label=(\alph*)]
\item For all $k \ge 0$ and $t \ge 0$, we have $\Psi^{[k]}_t \in \C + d \, C^\infty(D)$, and $\Psi^{[k]}_t$ is an exponential polynomial of order $t$, whose polynomial factor has coefficients that are polynomials in $t$ and $z$ and is divisible by $d$ if $k \ge 1$. Moreover, $d^{-1} \Delta^{\mathrm s}_D \Psi^{[k]}_t$ is an exponential polynomial of order $t$, and
\begin{equation}\label{e:met-first-coefficient}
\Delta^{\mathrm s}_D \Psi^{[0]}_t = z^2 t^2 d (B + F) e^{-tzd}, \qquad \Psi^{[1]}_t = \frac{z^2 t^3}{3} \, d (B + F) e^{-tzd} .
\end{equation}
\item Let $X > 0$ and $M \ge 0$. For all $t \ge 0$,
\begin{equation}\label{e:met-singlet-expansion}
\Psi^{X, z}_t = \sum_{k = 0}^M X^k \Psi^{[k]}_t + X^{M + 1} d \, \mathcal R_M(t), \qquad \mathcal R_M(t) = \int_0^t e^{(t - r)(X \Delta_D - z d)} \big[ d^{-1} \Delta^{\mathrm s}_D \Psi^{[M]}_r \big] \dd r .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with (a), and first treat $k = 0$. We have $\Psi^{[0]}_t = 1 + d g_t$, where $g_t = (e^{-tzd} - 1)/d$ is an entire function of $d$. Let $\psi$ be a smooth function on $[0, \infty)$. By \eqref{e:met-d-identities}, we have
\[
\Delta_D \psi(d) = (B + F) \big( 2\psi'(d) + d \psi''(d) \big) = (B + F) \, \frac{\dd^2}{\dd r^2} \big( r \psi(r) \big) \Big|_{r = d} .
\]
With $r g_t(r) = e^{-tzr} - 1$, this identity yields $\Delta_D g_t = z^2 t^2 (B + F) e^{-tzd}$, and the first identity in \eqref{e:met-first-coefficient} follows from \eqref{e:met-singlet-operator}. Inserting it into \eqref{e:met-singlet-recursion} gives the second.

Now let $k \ge 2$, and suppose that $\Psi^{[k - 1]}_r = d e^{-rzd} \rho_r$, where $\rho_r$ is a polynomial in $B$ and $F$ whose coefficients are polynomials in $r$ and $z$. The product rule and \eqref{e:met-d-identities} show that $e^{rzd} \Delta_D(e^{-rzd} \rho_r)$ is a polynomial of the same kind. By \eqref{e:met-singlet-operator}, we have $\Delta^{\mathrm s}_D \Psi^{[k - 1]}_r = d \Delta_D(e^{-rzd} \rho_r)$, and inserting this into \eqref{e:met-singlet-recursion}, we see that $\Psi^{[k]}_t$ has the same form, with $t$ in place of $r$ and another polynomial of the same kind. By induction, (a) follows.

For (b), we compare the difference quotients by $d$. By \eqref{e:intro-singlet}, we have
\[
\frac{\Psi^{X, z}_t - 1}{d} = -z \int_0^t e^{v(X \Delta_D - z d)} 1 \dd v .
\]
We set
\[
u(t) = \frac1d \Big( \sum_{k = 0}^M X^k \Psi^{[k]}_t - 1 \Big),
\]
which belongs to $C^\infty(D)$ by (a), and which satisfies $u(0) = 0$, since $\Psi^{[0]}_0 = 1$ and $\Psi^{[k]}_0 = 0$ for $k \ge 1$. Differentiating \eqref{e:met-singlet-recursion} in $t$, we find $\partial_t \Psi^{[0]}_t = -zd \Psi^{[0]}_t$, and $\partial_t \Psi^{[k]}_t = -zd \Psi^{[k]}_t + \Delta^{\mathrm s}_D \Psi^{[k - 1]}_t$ for $k \ge 1$. We sum these identities with the weights $X^k$ and use $\Delta^{\mathrm s}_D (1 + d u(t)) = d \Delta_D u(t)$, which follows from \eqref{e:met-singlet-operator}. This gives
\[
d \, \partial_t u(t) = -z d \big( 1 + d u(t) \big) + X d \Delta_D u(t) - X^{M + 1} \Delta^{\mathrm s}_D \Psi^{[M]}_t ,
\]
and after division by $d$,
\[
\partial_t u(t) - (X \Delta_D - z d) u(t) = -z - X^{M + 1} d^{-1} \Delta^{\mathrm s}_D \Psi^{[M]}_t .
\]

The function $u$ satisfies the assumptions of \zcref{l:met-duhamel} on $[0, t]$, by (a). We apply \zcref{l:met-duhamel} with $T = t$. Using \eqref{e:met-duhamel} and $u(0) = 0$, we find
\[
u(t) = -z \int_0^t e^{(t - r)(X \Delta_D - z d)} 1 \dd r - X^{M + 1} \mathcal R_M(t) = \frac{\Psi^{X, z}_t - 1}{d} - X^{M + 1} \mathcal R_M(t) .
\]
Multiplying by $d$ proves \eqref{e:met-singlet-expansion}.
\end{proof}

We next treat the right branch. For $n \ge 0$ and $b, c \ge 0$, we define
\begin{equation}\label{e:met-branch-recursion}
\Psi^{[0]}_{b, c} = e^{-(b + c) z d}, \qquad \Psi^{[n]}_{b, c} = e^{-bzd} \Psi^{[n]}_c + \int_0^b e^{-(b - r) z d} \Delta_D \Psi^{[n - 1]}_{r, c} \dd r \quad (n \ge 1),
\end{equation}
so that $\Psi^{[n]}_{0, c} = \Psi^{[n]}_c$. By \zcref{l:met-singlet}(a) and the product rule, $\Psi^{[n]}_{b, c}$ is an exponential polynomial of order $b + c$, whose polynomial factor has coefficients that are polynomials in $b$, $c$, and $z$.

\begin{lemma}\label{l:met-branch}
Let $X > 0$, $M \ge 0$, and $b, c \ge 0$. Then
\begin{equation}\label{e:met-branch-expansion}
e^{b(X \Delta_D - z d)} \Psi^{X, z}_c = \sum_{n = 0}^M X^n \Psi^{[n]}_{b, c} + X^{M + 1} \mathcal R_M(b, c),
\end{equation}
where
\[
\mathcal R_M(b, c) = e^{b(X \Delta_D - z d)} \big[ d \, \mathcal R_M(c) \big] + \int_0^b e^{(b - r)(X \Delta_D - z d)} \Delta_D \Psi^{[M]}_{r, c} \dd r .
\]
\end{lemma}

\begin{proof}
We set
\[
u(b) = \sum_{n = 0}^M X^n \Psi^{[n]}_{b, c} .
\]
Differentiating \eqref{e:met-branch-recursion} in $b$, we find
\[
\partial_b u(b) = (X \Delta_D - z d) u(b) - X^{M + 1} \Delta_D \Psi^{[M]}_{b, c},
\]
and by \eqref{e:met-singlet-expansion}, we have $u(0) = \Psi^{X, z}_c - X^{M + 1} d \mathcal R_M(c)$. The function $u$ satisfies the assumptions of \zcref{l:met-duhamel}, and \eqref{e:met-duhamel} implies that
\[
e^{b(X \Delta_D - z d)} u(0) = u(b) + X^{M + 1} \int_0^b e^{(b - r)(X \Delta_D - z d)} \Delta_D \Psi^{[M]}_{r, c} \dd r .
\]
The function $d \mathcal R_M(c)$ has polynomial growth by \eqref{e:met-fk-domination}, \zcref{l:met-singlet}(a), and \eqref{e:met-moments}, and the semigroup may be applied to it. Inserting the expression for $u(0)$ into this identity gives \eqref{e:met-branch-expansion}.
\end{proof}

\section{The kernel and the function $I_X$}\label{s:met-scalar}

We now insert the expansions of \zcref{s:met-singlet} into the definition \eqref{e:intro-K} of $K_X$. For $0 < x \le y < 1$, we write $a = x$, $b = y - x$, and $c = 1 - y$, so that $(a, b, c)$ ranges over the time simplex $a, b, c \ge 0$, $a + b + c = 1$, with $a, c > 0$. For $m \ge 0$, we define
\begin{equation}\label{e:met-kernel-coefficients}
K^{[m]}(x, y; z) = \int_D \sum_{i + n = m} \Psi^{[i]}_a \Psi^{[n]}_{b, c} \dd B \dd F, \qquad I^{[m]}(z) = \int_0^1 \int_x^1 K^{[m]}(x, y; z) \dd y \dd x .
\end{equation}
The integrand of $K^{[m]}$ is an exponential polynomial of order $a + b + c = 1$, and these integrals converge absolutely (see \eqref{e:met-radial} below), and $K^{[m]}$ extends continuously to the closed simplex.

\begin{proposition}\label{p:met-kernel}
Let $X_0 > 0$ and $M \ge 0$, and let $\mathcal K \subset \{z \in \C : \Re z > 0\}$ be compact. There exists $C > 0$ such that for all $X \in (0, X_0]$, $z \in \mathcal K$, and $0 < x \le y < 1$,
\begin{equation}\label{e:met-kernel-expansion}
\Big| K_X(x, y; z) - \sum_{m = 0}^M X^m K^{[m]}(x, y; z) \Big| \le C X^{M + 1} .
\end{equation}
Consequently,
\begin{equation}\label{e:met-scalar-expansion}
\Big| I_X(z) - \sum_{m = 0}^M X^m I^{[m]}(z) \Big| \le C X^{M + 1} .
\end{equation}
\end{proposition}

\begin{proof}
Let $\alpha = \min_{\mathcal K} \Re z$, which is positive. By \eqref{e:met-singlet-expansion} with $t = a$ and \eqref{e:met-branch-expansion}, we have
\[
\Psi^{X, z}_a \, e^{b(X \Delta_D - z d)} \Psi^{X, z}_c = \sum_{m = 0}^M X^m \sum_{i + n = m} \Psi^{[i]}_a \Psi^{[n]}_{b, c} + X^{M + 1} \mathcal R ,
\]
where
\begin{equation}\label{e:met-all-remainders}
\mathcal R = d \, \mathcal R_M(a) \, e^{b(X \Delta_D - z d)} \Psi^{X, z}_c + \Big( \sum_{i = 0}^M X^i \Psi^{[i]}_a \Big) \mathcal R_M(b, c) + \sum_{\substack{0 \le i, n \le M \\ i + n \ge M + 1}} X^{i + n - M - 1} \Psi^{[i]}_a \Psi^{[n]}_{b, c} .
\end{equation}
It suffices to show that $\int_D |\mathcal R| \dd B \dd F$ is bounded uniformly in $X$, $z$, and the simplex. We bound each factor in \eqref{e:met-all-remainders} pointwise with \zcref{l:met-envelope}, applied to the radial diffusion with $\gamma = 1$, $T = 1$, $\Theta = 3 X_0$, and $\lambda = \alpha$. Below, $C$ and $q$ denote constants depending only on $X_0$, $M$, and $\mathcal K$, whose values may change from line to line.

We first describe the form in which the semigroups appear. Let $f_1, \dots, f_n$ be exponential polynomials of orders $r_1, \dots, r_n$ whose polynomial factors have coefficients bounded for $z \in \mathcal K$, and let $s_1, \dots, s_n \ge 0$ with $s_1 + \dots + s_n \le 1$. Consider the function
\[
e^{s_1 (X \Delta_D - z d)} \Big[ f_1 \, e^{s_2 (X \Delta_D - z d)} \big[ f_2 \cdots e^{s_n (X \Delta_D - z d)} f_n \big] \Big] .
\]
The Markov property and \eqref{e:met-fk-domination} bound its absolute value at $p$ by a constant times the left side of \eqref{e:met-envelope}, with $t_i = s_1 + \dots + s_i$. \zcref[S]{l:met-envelope} therefore bounds it by $C (1 + d(p))^q \mathcal E_\tau(d(p))$, where
\[
\tau = s_1 + \dots + s_n + r_1 + \dots + r_n .
\]
We call $\tau$ the total time of such an expression.

We now bound the factors of the first two terms of \eqref{e:met-all-remainders}. Recall from \zcref{l:met-singlet}(a) that $\Psi^{[i]}_a$ is an exponential polynomial of order $a$. Using $(1 + d)^{1/2} - 1 \le d$, we obtain
\[
|\Psi^{[i]}_a| \le C (1 + d)^q e^{-\alpha a d} \le C (1 + d)^q \mathcal E_a(d) .
\]
The function $\mathcal R_M(a)$ in \eqref{e:met-singlet-expansion} is an integral over $r \in [0, a]$ of expressions of total time $(a - r) + r = a$. It follows that
\[
|d \mathcal R_M(a)| \le C (1 + d)^q \mathcal E_a(d) .
\]

For the right branch, we recall from \eqref{e:met-singlet-expansion} with $M = 0$ that $\Psi^{X, z}_c = e^{-czd} + X d \mathcal R_0(c)$, and therefore
\[
e^{b(X \Delta_D - z d)} \Psi^{X, z}_c = e^{b(X \Delta_D - z d)} e^{-czd} + X \int_0^c e^{b(X \Delta_D - z d)} \Big[ d \, e^{(c - r)(X \Delta_D - z d)} \big[ d^{-1} \Delta^{\mathrm s}_D \Psi^{[0]}_r \big] \Big] \dd r .
\]
Both terms are expressions, or integrals of expressions, of total time $b + c$, so that
\[
\big| e^{b(X \Delta_D - zd)} \Psi^{X, z}_c \big| \le C (1 + d)^q \mathcal E_{b + c}(d) .
\]
The same argument applies to the two terms of $\mathcal R_M(b, c)$ in \zcref{l:met-branch}. In the first term, the times add up to $b + (c - r) + r = b + c$. In the second, $\Delta_D \Psi^{[M]}_{r, c}$ is an exponential polynomial of order $r + c$, and the times add up to $(b - r) + (r + c) = b + c$. We conclude that
\[
|\mathcal R_M(b, c)| \le C (1 + d)^q \mathcal E_{b + c}(d) .
\]

Finally, each term of the last sum in \eqref{e:met-all-remainders} is an exponential polynomial of order $a + b + c = 1$. Combining these bounds, we find
\[
|\mathcal R| \le C (1 + d)^{2q} \big( \mathcal E_a(d) \, \mathcal E_{b + c}(d) + \mathcal E_1(d) \big) \le 3C (1 + d)^{2q} \mathcal E_{1/2}(d),
\]
where we used that $\max(a, b + c) \ge 1/2$, that $\mathcal E_\tau$ is nonincreasing in $\tau$, and that $\mathcal E_\tau \le 2$. (When $a$ is small, the left factor decays slowly, but then $b + c \ge 1/2$, and the right factor provides the decay.)

It remains to integrate over $D$. For a nonnegative measurable function $\psi$ on $[0, \infty)$, the change of variables to $d = B - F$ and $B + F$ gives
\begin{equation}\label{e:met-radial}
\int_D \psi(d) \dd B \dd F = \int_0^\infty \psi(d) \min(d, 2) \dd d .
\end{equation}
Applying \eqref{e:met-radial} with $\psi = (1 + d)^{2q} \mathcal E_{1/2}(d)$, which is integrable, we find that $\int_D |\mathcal R| \dd B \dd F \le C$. We have proved \eqref{e:met-kernel-expansion}. Integrating it over the simplex, we find \eqref{e:met-scalar-expansion}.
\end{proof}

We now evaluate the coefficients, using the variables $d = B - F$ and $B + F$ on $D$. For fixed $d \ge 0$, the variable $B + F$ ranges over $[|d - 2|, d + 2]$, and $\dd B \dd F = \frac12 \dd d \, \dd (B + F)$. It follows that for $j \ge 0$ and a measurable function $\psi$ on $[0, \infty)$ such that $|\psi(d)| (1 + d)^{j + 1}$ is integrable,
\begin{equation}\label{e:met-fiber}
\int_D \psi(d) (B + F)^j \dd B \dd F = \int_0^\infty \psi(d) \, \frac{(d + 2)^{j + 1} - |d - 2|^{j + 1}}{2 (j + 1)} \dd d .
\end{equation}
For $j = 0$, $1$, and $2$, the fraction in \eqref{e:met-fiber} takes the values
\[
\min(d, 2), \qquad 2d, \qquad
\begin{cases}
d^3/3 + 4d, & d \le 2, \\
2d^2 + 8/3, & d \ge 2,
\end{cases}
\]
respectively. For $m \ge 0$, we also define
\[
K^{[m]}_\triangle(B, F; z) = e^{zd} \int_0^1 \int_0^{1 - a} \sum_{i + n = m} \Psi^{[i]}_a \Psi^{[n]}_{b, 1 - a - b} \dd b \dd a ,
\]
which is a polynomial in $B$ and $F$, since the integrand is an exponential polynomial of order one. By Fubini's theorem, we have
\begin{equation}\label{e:met-scalar-coefficient}
I^{[m]}(z) = \int_D e^{-zd} K^{[m]}_\triangle \dd B \dd F .
\end{equation}

\begin{lemma}\label{l:met-coefficients}
For $\Re z > 0$ and $0 < x \le y < 1$,
\begin{equation}\label{e:met-coefficients}
K^{[0]}(x, y; z) = \frac{1 - e^{-2z}}{z^2}, \qquad I^{[0]}(z) = I_{\GUE}(z), \qquad I^{[1]}(z) = 0, \qquad I^{[2]}(z) = \frac{1 - e^{-2z}}{45} .
\end{equation}
\end{lemma}

\begin{proof}
By the definitions \eqref{e:met-singlet-recursion} and \eqref{e:met-branch-recursion}, we have
\[
\Psi^{[0]}_a \Psi^{[0]}_{b, c} = e^{-azd} e^{-(b + c)zd} = e^{-zd},
\]
and \eqref{e:met-radial} gives
\[
K^{[0]}(x, y; z) = \int_0^\infty e^{-zd} \min(d, 2) \dd d = \frac{1 - e^{-2z}}{z^2} .
\]
Since the simplex has area $1/2$, this identity implies that $I^{[0]} = I_{\GUE}$.

We next compute $K^{[1]}_\triangle$. The sum in its definition has the three terms $\Psi^{[1]}_a \Psi^{[0]}_{b, c}$, $\Psi^{[0]}_a e^{-bzd} \Psi^{[1]}_c$, and $\Psi^{[0]}_a$ times the integral in \eqref{e:met-branch-recursion} with $n = 1$. By \eqref{e:met-first-coefficient}, the first two terms are given by
\[
\Psi^{[1]}_a \Psi^{[0]}_{b, c} = \frac{z^2 a^3}{3} \, d (B + F) e^{-zd}, \qquad \Psi^{[0]}_a e^{-bzd} \Psi^{[1]}_c = \frac{z^2 c^3}{3} \, d (B + F) e^{-zd} .
\]

For the third term, we use the identity
\[
\Delta_D e^{-\tau zd} = \big( \tau^2 z^2 d (B + F) - 2 \tau z (B + F) \big) e^{-\tau zd}, \qquad \tau \ge 0,
\]
which follows from \eqref{e:met-d-identities}, and we find
\[
\int_0^b e^{-(b - r) zd} \Delta_D e^{-(r + c) zd} \dd r = e^{-(b + c) zd} (B + F) \Big( \frac{z^2 d}{3} \big( (b + c)^3 - c^3 \big) - z \big( (b + c)^2 - c^2 \big) \Big) .
\]
Adding the three terms and using $b + c = 1 - a$, we find
\[
K^{[1]}_\triangle = (B + F) \int_0^1 \int_0^{1 - a} \Big( \frac{z^2 d}{3} \big( a^3 + (1 - a)^3 \big) - z \big( (1 - a)^2 - c^2 \big) \Big) \dd b \dd a, \qquad c = 1 - a - b .
\]
Integrating componentwise over the simplex, we have
\[
\int_0^1 \int_0^{1 - a} \big( a^3, (1 - a)^3, (1 - a)^2, c^2 \big) \dd b \dd a = \Big( \frac{1}{20}, \frac15, \frac14, \frac{1}{12} \Big),
\]
where for $c^2$ we used that $a$, $b$, and $c$ play symmetric roles. Inserting these values, we find
\[
K^{[1]}_\triangle = (B + F) \Big( \frac{d z^2}{12} - \frac{z}{6} \Big) .
\]
Inserting this into \eqref{e:met-scalar-coefficient}, and using \eqref{e:met-fiber} with $j = 1$ and the integrals
\begin{equation}\label{e:met-laplace-powers}
\int_0^\infty e^{-zd} d^n \dd d = \frac{n!}{z^{n + 1}}, \qquad n \ge 0,
\end{equation}
we obtain
\[
I^{[1]}(z) = \int_0^\infty e^{-zd} \Big( \frac{d z^2}{12} - \frac{z}{6} \Big) 2d \dd d = \frac{z^2}{6} \cdot \frac{2}{z^3} - \frac{z}{3} \cdot \frac{1}{z^2} = 0 .
\]

The second-order term is computed in the same way, and we give the steps. The sum in the definition of $K^{[2]}_\triangle$ has the three terms $\Psi^{[2]}_a \Psi^{[0]}_{b, c}$, $\Psi^{[1]}_a \Psi^{[1]}_{b, c}$, and $\Psi^{[0]}_a \Psi^{[2]}_{b, c}$. Besides \eqref{e:met-d-identities}, we use the identities
\[
\begin{gathered}
\Delta_D (B + F) = 2d, \qquad |\nabla_D (B + F)|^2 = d (B + F), \\
2 \langle \nabla_D d, \nabla_D (B + F) \rangle = d^2 + (B + F)^2 - 4,
\end{gathered}
\]
which follow from $\Delta_D B = 2B$, $\Delta_D F = -2F$, and the definition of $\langle \nabla_D \cdot, \nabla_D \cdot \rangle$. Inserting them into the complex product rule $\Delta_D(fg) = f \Delta_D g + g \Delta_D f + 2 \langle \nabla_D f, \nabla_D \overline g \rangle$, we find, for $w \in \C$,
\begin{equation}\label{e:met-laplace-moments}
\begin{aligned}
e^{w d} \Delta_D \big( (B + F) e^{-w d} \big) &= (w^2 d - 3w) (B + F)^2 - w d^2 + 2d + 4w, \\
e^{w d} \Delta_D \big( d (B + F) e^{-w d} \big) &= (w^2 d^2 - 5 w d + 3) (B + F)^2 + 3d^2 - w d^3 + 4 w d - 4 .
\end{aligned}
\end{equation}
Below, all integrals over the simplex are over $a \in [0, 1]$ and $b \in [0, 1 - a]$, with $c = 1 - a - b$, and we will use the identities
\begin{equation}\label{e:met-simplex-moments}
\int_0^1 \int_0^{1 - a} a^n \dd b \dd a = \int_0^1 \tau^n (1 - \tau) \dd \tau = \frac{1}{(n + 1)(n + 2)}, \qquad n \ge 0 .
\end{equation}

We begin with the first term. Using \eqref{e:met-first-coefficient} and \eqref{e:met-singlet-operator}, we find
\[
\Delta^{\mathrm s}_D \Psi^{[1]}_r = \frac{z^2 r^3}{3} \, d \, \Delta_D \big( (B + F) e^{-rzd} \big) .
\]
We insert the first identity in \eqref{e:met-laplace-moments} with $w = rz$ into \eqref{e:met-singlet-recursion} with $k = 2$, and we integrate over $r \in [0, t]$, which gives
\[
e^{tzd} \Psi^{[2]}_t = \Big( \frac{z^4 t^6 d^2}{18} - \frac{z^3 t^5 d}{5} \Big) (B + F)^2 + \frac{z^2 t^4 d^2}{6} + \frac{z^3 t^5 (4d - d^3)}{15} .
\]
We have $e^{zd} \Psi^{[0]}_{b, c} = e^{azd}$, and integrating this function with $t = a$ over the simplex with \eqref{e:met-simplex-moments} gives the first line of \eqref{e:met-second-terms} below.

For the second term, we add the two terms of $\Psi^{[1]}_{b, c}$ computed above, which gives
\begin{equation}\label{e:met-branch-first}
e^{(b + c) zd} \Psi^{[1]}_{b, c} = (B + F) \Big( \frac{z^2 d}{3} (b + c)^3 - z \big( (b + c)^2 - c^2 \big) \Big) .
\end{equation}
We multiply by $e^{azd} \Psi^{[1]}_a = (z^2 a^3/3) \, d (B + F)$, use $b + c = 1 - a$, and integrate over the simplex with the values
\[
\int_0^1 \int_0^{1 - a} \big( a^3 (1 - a)^3, a^3 (1 - a)^2, a^3 c^2 \big) \dd b \dd a = \Big( \frac{1}{280}, \frac{1}{140}, \frac{1}{420} \Big),
\]
which follow from the Beta integral. This gives the second line of \eqref{e:met-second-terms}.

For the third term, we recall from \eqref{e:met-branch-recursion} that
\[
\Psi^{[2]}_{b, c} = e^{-bzd} \Psi^{[2]}_c + \int_0^b e^{-(b - r) zd} \Delta_D \Psi^{[1]}_{r, c} \dd r .
\]
The part $\Psi^{[0]}_a e^{-bzd} \Psi^{[2]}_c = e^{-zd} e^{czd} \Psi^{[2]}_c$ has the same simplex integral as the first term, since $a$ and $c$ play symmetric roles.

In the second part, we substitute $\tau = r + c$, and we integrate over $(b, c)$ instead of $(a, b)$, which preserves the Lebesgue measure. For $0 \le c \le \tau \le 1$, the variable $b$ then ranges over $[\tau - c, 1 - c]$, an interval of length $1 - \tau$. Multiplied by $e^{zd}$, the second part therefore has the simplex integral
\[
\int_0^1 (1 - \tau) \int_0^\tau G(\tau, c) \dd c \dd \tau, \qquad G(\tau, c) = e^{\tau zd} \Delta_D \Big( (B + F) e^{-\tau zd} \Big( \frac{z^2 d}{3} \tau^3 - z (\tau^2 - c^2) \Big) \Big),
\]
where we used \eqref{e:met-branch-first} with $(r, c)$ in place of $(b, c)$. Inserting \eqref{e:met-laplace-moments} with $w = \tau z$ and using $\int_0^\tau (\tau^2 - c^2) \dd c = 2\tau^3/3$, we obtain
\[
\begin{aligned}
\int_0^\tau G(\tau, c) \dd c = {} & \frac{z^2 \tau^4}{3} \big( z^2 \tau^2 d^2 - 7 z \tau d + 9 \big) (B + F)^2 \\
& + \frac{z^2 \tau^4}{3} (5 d^2 - 12) + \frac{z^3 \tau^5}{3} (4d - d^3) - \frac{4 z \tau^3 d}{3} .
\end{aligned}
\]
Integrating against $1 - \tau$ with \eqref{e:met-simplex-moments} and adding the first part, we obtain the third line of
\begin{equation}\label{e:met-second-terms}
\begin{aligned}
\int_0^1 \int_0^{1 - a} e^{zd} \Psi^{[2]}_a \Psi^{[0]}_{b, c} \dd b \dd a &= \frac{z^2 d^2}{180} + \frac{z^3 (4d - d^3)}{630} + (B + F)^2 \Big( \frac{z^4 d^2}{1008} - \frac{z^3 d}{210} \Big), \\
\int_0^1 \int_0^{1 - a} e^{zd} \Psi^{[1]}_a \Psi^{[1]}_{b, c} \dd b \dd a &= (B + F)^2 \Big( \frac{z^4 d^2}{2520} - \frac{z^3 d}{630} \Big), \\
\int_0^1 \int_0^{1 - a} e^{zd} \Psi^{[0]}_a \Psi^{[2]}_{b, c} \dd b \dd a &= -\frac{zd}{15} - \frac{2 z^2}{15} + \frac{11 z^2 d^2}{180} + \frac{z^3 (4d - d^3)}{105} \\
&\qquad + (B + F)^2 \Big( \frac{z^2}{10} - \frac{19 z^3 d}{315} + \frac{z^4 d^2}{144} \Big) .
\end{aligned}
\end{equation}
Adding the three lines, we find
\begin{equation}\label{e:met-second-polynomial}
K^{[2]}_\triangle = -\frac{dz}{15} + \frac{(d^2 - 2) z^2}{15} + \frac{(4d - d^3) z^3}{90} + (B + F)^2 \Big( \frac{z^2}{10} - \frac{d z^3}{15} + \frac{d^2 z^4}{120} \Big) .
\end{equation}

It remains to integrate over $D$. We write the right side of \eqref{e:met-second-polynomial} as $\psi_0(d) + \psi_2(d) (B + F)^2$, and we insert it into \eqref{e:met-scalar-coefficient} with $m = 2$. For $j = 0$ and $j = 2$, we write the fractions in \eqref{e:met-fiber} as
\[
\min(d, 2) = d - (d - 2)_+, \qquad \frac{(d + 2)^3 - |d - 2|^3}{6} = \frac{d^3}{3} + 4d - \frac{(d - 2)_+^3}{3} .
\]
Substituting $d = 2 + u$ in the integrals over $\{d > 2\}$, we find
\[
\begin{aligned}
I^{[2]}(z) = {} & \int_0^\infty e^{-zd} \Big( \psi_0(d) \, d + \psi_2(d) \Big( \frac{d^3}{3} + 4d \Big) \Big) \dd d \\
& - e^{-2z} \int_0^\infty e^{-zu} \Big( \psi_0(2 + u) \, u + \psi_2(2 + u) \frac{u^3}{3} \Big) \dd u .
\end{aligned}
\]
Expanding the polynomial factors of the two integrands, we find
\[
\begin{aligned}
\psi_0(d) \, d + \psi_2(d) \Big( \frac{d^3}{3} + 4d \Big) &= \frac{4z^2}{15} d - \Big( \frac{z}{15} + \frac{2z^3}{9} \Big) d^2 + \Big( \frac{z^2}{10} + \frac{z^4}{30} \Big) d^3 - \frac{z^3}{30} d^4 + \frac{z^4}{360} d^5, \\
\psi_0(2 + u) \, u + \psi_2(2 + u) \frac{u^3}{3} &= \frac{2(z^2 - z)}{15} u + \Big( \frac{4z^2}{15} - \frac{z}{15} - \frac{4z^3}{45} \Big) u^2 + \Big( \frac{z^2}{10} - \frac{z^3}{9} + \frac{z^4}{90} \Big) u^3 \\
&\qquad + \Big( \frac{z^4}{90} - \frac{z^3}{30} \Big) u^4 + \frac{z^4}{360} u^5 .
\end{aligned}
\]
By \eqref{e:met-laplace-powers}, the terms of order $z^{-2}$ and $z^{-1}$ cancel in both integrals, and the constant terms add up to $1/45$. We conclude that $I^{[2]}(z) = (1 - e^{-2z})/45$.
\end{proof}

\begin{remark}\label{r:met-script}
The supplementary script \texttt{metallic\_coefficients.py} confirms the computations in the proof of \zcref{l:met-coefficients} in exact arithmetic. It implements \eqref{e:met-singlet-recursion}, \eqref{e:met-branch-recursion}, the integrals over the simplex, and the integrals over $D$, the latter both through \eqref{e:met-fiber} and directly in the coordinates $(B, F)$. It confirms \eqref{e:met-second-polynomial} and the four values in \eqref{e:met-coefficients}. (All the functions involved are holomorphic in $z$, and the script evaluates them for real $z > 0$.)
\end{remark}

\begin{proof}[Proof of \zcref{p:metallic}]
The expansion \eqref{e:intro-metallic-C} is \zcref{l:met-profile}. We apply \zcref{p:met-kernel} with $M = 2$ and $X_0 = 1$. Using \zcref{l:met-coefficients}, we obtain
\[
I_X(z) = I_{\GUE}(z) + \frac{X^2}{45} \big( 1 - e^{-2z} \big) + O(X^3),
\]
uniformly for $z$ in compact subsets of $\{\Re z > 0\}$, which is \eqref{e:intro-metallic-I}.
\end{proof}

The case $M = 0$ of \zcref{p:met-kernel} will be used in \zcref{s:scales}.

\begin{corollary}\label{c:met-kernel}
Let $\mathcal K \subset \{z \in \C : \Re z > 0\}$ be compact. There exists $C > 0$ such that for all $X \in (0, 1]$, $z \in \mathcal K$, and $0 < x \le y < 1$,
\[
\Big| K_X(x, y; z) - \frac{1 - e^{-2z}}{z^2} \Big| \le C X .
\]
\end{corollary}

\begin{proof}
This is \eqref{e:met-kernel-expansion} with $M = 0$ and $X_0 = 1$, together with the first identity in \eqref{e:met-coefficients}.
\end{proof}

\section{The coefficients and the diffusion modes}\label{s:met-modes}

We now express the coefficients through the Neumann Laplacian on $[0, 1]$, with eigenvalues $0$ and $(\pi n)^2$ for $n \ge 1$ and normalized eigenfunctions $1$ and $\sqrt 2 \cos(\pi n t)$. Recall from \zcref{s:intro-results} that
\[
G_{\mathrm N}(x, y) = \sum_{n \ge 1} \frac{2 \cos(\pi n x) \cos(\pi n y)}{(\pi n)^2},
\]
so that the integral operator with kernel $G_{\mathrm N}$ satisfies $\Tr G_{\mathrm N}^p = \sum_{n \ge 1} (\pi n)^{-2p}$ for $p \ge 1$.

\begin{remark}\label{r:met-traces}
The coefficients in \zcref{p:metallic} are spectral quantities of $G_{\mathrm N}$. The first correction to $\mathcal C_X$ is the kernel of $2X G_{\mathrm N}$. In $I_X$, the coefficient $I^{[1]}$ of $X$ vanishes, and the coefficient of $X^2$ satisfies $I^{[2]}(z) = (1 - e^{-2z})/45$ by \zcref{l:met-coefficients}, with
\[
\frac{1}{45} = 2 \sum_{n \ge 1} \frac{1}{(\pi n)^4} = 2 \Tr G_{\mathrm N}^2 .
\]
Carrying the recursion one order further, the supplementary script of \zcref{r:met-script} gives $I^{[3]}(z) = -8z/945 = -8 z \Tr G_{\mathrm N}^3$.

In the metallic perturbation theory of the physics literature, $2X G_{\mathrm N}$ has the form of the diffusion propagator of a wire with hard-wall ends. In the normalization of Mirlin's review \cite{mirlin2000statistics}, in which the dimensionless conductance is $g_{\rm M}$, the propagator on its diagonal is $(2/g_{\rm M}) G_{\mathrm N}(x, x)$ \cite[(3.55)]{mirlin2000statistics}, and the correction to the correlation of one eigenfunction at two distinct points is the propagator itself \cite[(3.74)]{mirlin2000statistics}. This agrees with \eqref{e:intro-metallic-C} under the identification $g_{\rm M} = 1/X$ of the conductance, which we make in \zcref{r:met-km}.

The quadratic term has the following meaning for the pair measure $\nu_X$ of \zcref{c:intro-pair}. For $z = \pi \eps - \iu \pi v$, we have
\[
\Re \big( 1 - e^{-2z} \big) = 1 - e^{-2\pi \eps} \cos(2 \pi v) = \int_\R P_\eps(v - u) \, 2 \sin^2(\pi u) \dd u,
\]
where we used $\int_\R P_\eps(v - u) \cos(2\pi u) \dd u = e^{-2\pi\eps} \cos(2\pi v)$. The measure $\nu_{\GUE}(\dd s) = (1 - (\sin \pi s/(\pi s))^2) \dd s$ satisfies
\[
(P_\eps * \nu_{\GUE})(v) = 1 + \Re I_{\GUE}(\pi \eps - \iu \pi v) - P_\eps(v)
\]
by \zcref{l:scales-gue}, which \zcref{s:scales} proves by a direct computation. Together with \eqref{e:intro-pair-transform} and \zcref{p:metallic}, this implies that the Poisson transform $(P_\eps * \nu_X)(v)$ is the sum of the Poisson transforms of the densities $1 - (\sin \pi u/(\pi u))^2$ and $4 X^2 \Tr(G_{\mathrm N}^2) \sin^2(\pi u)$, up to an error $O(X^3)$, uniformly for $\eps$ and $v$ in compact subsets of $(0, \infty)$ and $\R$. This is a statement about the Poisson transforms at positive $\eps$, and we do not prove a corresponding expansion of $\nu_X$ itself.
\end{remark}

\begin{remark}\label{r:met-km}
The quadratic term in \zcref{r:met-traces} has the form of the correction of order $1/g_{\rm KM}^2$ that Kravtsov and Mirlin \cite[(15)]{kravtsov1994level} obtained for the pair correlation of a metallic sample in the unitary class, whose dimensionless conductance $g_{\rm KM}$ is the ratio of the Thouless energy to the mean level spacing. In dimension one, their correction has the coefficient $a_1/(\pi^2 g_{\rm KM}^2)$ with $a_1 = \Tr G_{\mathrm N}^2$ \cite[(13)]{kravtsov1994level}. In their notation, the diffusion modes appear through the denominators $-\iu s + \pi^2 g_{\rm KM} n^2$ \cite[(16)]{kravtsov1994level}, so that their correction is $\pi^{-2} \sum_{n \ge 1} (\pi^2 g_{\rm KM} n^2)^{-2} \sin^2(\pi s)$. The two corrections agree if $g_{\rm KM} = 1/(2\pi X)$. We use this heuristic identification of the conductance in our comparisons with the physics literature. In the normalization of \cite[(2.27)]{mirlin2000statistics}, where the conductance is $g_{\rm M} = 2\pi g_{\rm KM}$, it reads $g_{\rm M} = 1/X$.

This identification can also be read off from our generator by the following heuristic computation, which we do not justify. Let $\varrho \in \R^4$ denote geodesic normal coordinates on $\mathbb H^2 \times S^2$ at the point that corresponds to the corner, so that $d = |\varrho|^2/2 + O(|\varrho|^4)$, and $\Delta_D$ is the Euclidean Laplacian to leading order. In the Gaussian approximation of $X \Delta_D - zd$, a path $\varrho(t)$, $0 \le t \le 1$, with coefficients $\varrho_n$ in the Neumann basis $1, \sqrt 2 \cos(\pi n t)$, has the Feynman--Kac action
\[
\sum_{n \ge 0} \Big( z + \frac{(\pi n)^2}{2X} \Big) \frac{|\varrho_n|^2}{2} .
\]
The spectral variable corresponds to $z = -\iu \pi s$, so that $\pi^{-1}(z + (\pi n)^2/(2X)) = -\iu s + (\pi n)^2/(2\pi X)$, and the comparison with the denominators $-\iu s + \pi^2 g_{\rm KM} n^2$ gives $g_{\rm KM} = 1/(2\pi X)$. Then $\pi^{-2} \sum_n (\pi^2 g_{\rm KM} n^2)^{-2} = 4 X^2 \sum_n (\pi n)^{-4}$, in agreement with the coefficient $2X^2/45$ of $\sin^2(\pi s)$ in \zcref{r:met-traces}. This agreement is a consistency check, not part of our proofs.
\end{remark}

\chapter{Spectral fluctuations across scales}\label{s:scales}

In this section we prove the results of \zcref{s:intro-results} on the second-order statistics of the limiting process $\Xi_X$, namely \zcref{c:intro-pair} on the pair measure $\nu_X$ and the count covariances, the rows of \zcref{p:endpoints} other than the law of $\mu_X$, the large-scale covariance of \zcref{t:largecov}, and the crossover of \zcref{t:crossover}. The law of $\mu_X$ in \zcref{p:endpoints} is treated in \zcref{s:coarse}.

We follow the plan of \zcref{s:ov-scalar}, which explains how these statistics are read off from the function $I_X$ of \zcref{d:kernels}. The main estimate of this section is \zcref{l:scales-approx}, which shows that $X I_X(Xa)$ is close to a stationary pairing $\mathcal I(a)$ when the wire is long compared with the relaxation time of the diffusion, and we compute $\mathcal I(a)$ in closed form in \zcref{l:scales-pairing}.

Throughout this section, we use the notation of \zcref{s:met-fk}. For functions $f$ and $g$ on $D$ such that $fg$ is integrable, we write $\langle f, g \rangle_D = \int_D f g \dd B \dd F$, and we write $\|f\|_{L^p(D)}$ for the norms with respect to $\dd B \dd F$. For functions on $\R$, the Fourier transform $\hat f(k) = \int_\R e^{-2\pi \iu k s} f(s) \dd s$ is that of \zcref{s:intro-notation}.

\section{The pair measure}\label{s:scales-pair}

We begin with the existence of $\nu_X$. Following \cite[Section~8.1]{daley2003introduction}, where it is written $\breve M_{[2]}$, we call the measure $\nu_X$ of \eqref{e:intro-pair} the \emph{reduced second factorial moment measure} of $\Xi_X$. We also keep the shorter name used in \zcref{s:intro-results}, the pair measure. Recall from \zcref{p:proc-subsequences} that $\Xi_X$ is stationary and simple, with $\E \Xi_X(I) = |I|$ for all bounded intervals $I$, that it satisfies the exponential bound \eqref{e:proc-exp} with the constant $C_{\exp}$, which does not depend on $X$, and that it satisfies \eqref{e:proc-pairs}. The existence of $\nu_X$ is a standard fact about stationary point processes with locally finite second moments \cite[Section~8.1]{daley2003introduction}, and the bound \eqref{e:scales-translation-bound}, which is uniform in $X$, is the part that we need beyond it.

\begin{lemma}\label{l:scales-pair}
Let $X > 0$. There exists an even positive Radon measure $\nu_X$ on $\R$ such that \eqref{e:intro-pair} holds for all nonnegative measurable functions $f$ on $\R^2$. Further, there exists $C_\nu$, depending only on $C_{\exp}$, such that for all $X > 0$,
\begin{equation}\label{e:scales-translation-bound}
\sup_{s \in \R} \nu_X([s, s + 1]) \le C_\nu .
\end{equation}
\end{lemma}

\begin{proof}
For a Borel set $A \subset \R^2$, we let
\[
\mu^{[2]}(A) = \E \sum_{\substack{x, y \in \Xi_X \\ x \neq y}} \1_A(x, y)
\]
denote the second factorial moment measure of $\Xi_X$. By \eqref{e:proc-pairs}, we have $\mu^{[2]}(I \times I) \le (C_{\exp} |I|)^2$ for all bounded open intervals $I$, and $\Xi_X$ has locally finite second moments. For Borel sets $A \subset \R^2$, we also let
\[
M_2(A) = \E \sum_{x, y \in \Xi_X} \1_A(x, y)
\]
denote the second moment measure of $\Xi_X$. Since $\Xi_X$ is stationary, \cite[Proposition~8.1.I(b)]{daley2003introduction} implies that there exists a positive Radon measure $\breve M_2$ on $\R$ such that
\[
\int_{\R^2} f \dd M_2 = \int_\R \int_\R f(v, v + s) \, \breve M_2(\dd s) \dd v
\]
for all bounded measurable functions $f$ with bounded support. We call $\breve M_2$ the reduced second moment measure of $\Xi_X$, as in that reference. It is symmetric by \cite[Proposition~8.1.II(i)]{daley2003introduction}.

Since $\Xi_X$ is simple and has intensity one, $M_2$ is the sum of $\mu^{[2]}$ and the image of the Lebesgue measure under $v \mapsto (v, v)$. Therefore \eqref{e:intro-pair} holds with $\nu_X = \breve M_2 - \delta_0$ for bounded measurable $f$ with bounded support, and monotone convergence extends it to all nonnegative measurable $f$. Taking $f(x, y) = \1_{[0, 1)}(x) \1_S(y - x)$ for bounded Borel sets $S$, we see that $\nu_X$ is positive and that \eqref{e:intro-pair} determines it. It is even, since $\breve M_2$ and $\delta_0$ are.

It remains to prove \eqref{e:scales-translation-bound}. Let $s \in \R$ and $\eta \in (0, 1)$, and let $I_1 = (-\eta, 1 + \eta)$ and $I_2 = (s - \eta, s + 2 + \eta)$. Every pair $(v, v + r)$ with $v \in [0, 1)$ and $r \in [s, s + 1]$ belongs to $I_1 \times I_2$. Now \eqref{e:intro-pair} and the Cauchy--Schwarz inequality give
\[
\nu_X([s, s + 1]) \le \E \big[ \Xi_X(I_1) \Xi_X(I_2) \big] \le \Big( \E \Xi_X(I_1)^2 \, \E \Xi_X(I_2)^2 \Big)^{1/2} .
\]
For a bounded open interval $I$, \eqref{e:proc-pairs} and the unit intensity of $\Xi_X$ give
\[
\E \Xi_X(I)^2 = \E \big( \Xi_X(I) \big)_2 + \E \Xi_X(I) \le (C_{\exp} |I|)^2 + |I| .
\]
Letting $\eta \downarrow 0$ yields \eqref{e:scales-translation-bound} with $C_\nu = ((C_{\exp}^2 + 1)(4 C_{\exp}^2 + 2))^{1/2}$.
\end{proof}

We now identify the Poisson transform of $\nu_X$, using the rank-one derivatives of \zcref{t:process}(c).

\begin{lemma}\label{l:scales-pair-transform}
Let $X > 0$. The measure $\nu_X$ satisfies \eqref{e:intro-pair-transform}, and it is the unique positive Radon measure $\nu$ with $\sup_s \nu([s, s + 1]) < \infty$ that satisfies \eqref{e:intro-pair-transform} for all $\eps > 0$ and $v \in \R$.
\end{lemma}

\begin{proof}
Fix $\eps > 0$, and set
\[
c_\eps(x) = \frac{2\eps}{x^2 + \eps^2} = 2\pi P_\eps(x), \qquad x \in \R .
\]
For finite $N$, the product in \eqref{e:intro-ratio} with $k = 1$, $u = 0$, and $b = \eps + t$ is
\[
T_N^{(1)}(0, \eps + t) = \E \prod_{\alpha = 1}^N \Big( 1 + c_\eps(x_\alpha) t + \frac{t^2}{x_\alpha^2 + \eps^2} \Big),
\]
a polynomial in $t$ with bounded coefficients. Differentiating twice at $t = 0$, we find
\begin{equation}\label{e:scales-second-jet}
\partial_t^2 T_N^{(1)}(0, \eps + t) \big|_{t = 0} = \frac{1}{\eps} \E \Xi_N(c_\eps) + \E \big[ \Xi_N(c_\eps)^2 - \Xi_N(c_\eps^2) \big] .
\end{equation}
The functions $c_\eps$ and $c_\eps^2$ are continuous and bounded by multiples of $P_\eps$. Applying \zcref{l:proc-moments}(b) to $\Xi_N \to \Xi_X$, we see that the expectations on the right side of \eqref{e:scales-second-jet} converge to the same expressions for $\Xi_X$, and $\E \Xi_X(c_\eps) = 2\pi$. Comparing with \eqref{e:intro-jets}, we obtain
\[
4\pi^2 \E \sum_{\substack{x, y \in \Xi_X \\ x \neq y}} P_\eps(x) P_\eps(y) = \E \big[ \Xi_X(c_\eps)^2 - \Xi_X(c_\eps^2) \big] = 4 \pi^2 \big( 1 + I_X(2\pi\eps) \big) - \frac{2\pi}{\eps} .
\]
We now apply \eqref{e:intro-pair} to the left side, and use the identity
\[
\int_\R P_\eps(v) P_\eps(v + s) \dd v = P_{2\eps}(s), \qquad s \in \R ,
\]
which follows from $P_\eps * P_\eps = P_{2\eps}$ and the evenness of $P_\eps$. With $a = 2\eps$, we obtain
\begin{equation}\label{e:scales-balanced}
\int_\R P_a(s) \, \nu_X(\dd s) = 1 + I_X(\pi a) - P_a(0), \qquad a > 0 .
\end{equation}

We now remove the restriction to the center $v = 0$. For $\Re w > 0$, we set
\[
\mathcal Y_X(w) = \int_\R \frac{w}{\pi (w^2 + s^2)} \, \nu_X(\dd s) .
\]
For $w$ in a compact subset of the half-plane, $w^2 + s^2$ does not vanish, and $|w/(w^2 + s^2)| \le C (1 + s^2)^{-1}$. Using \eqref{e:scales-translation-bound}, dominated convergence, and Morera's theorem, we see that $\mathcal Y_X$ is holomorphic. The function $I_X$ is holomorphic in the half-plane as well, and \eqref{e:scales-balanced} shows that $\mathcal Y_X(a) = 1 + I_X(\pi a) - (\pi a)^{-1}$ for $a > 0$. The identity theorem now implies that
\[
\mathcal Y_X(w) = 1 + I_X(\pi w) - \frac{1}{\pi w}, \qquad \Re w > 0 .
\]

For $w = \eps - \iu v$, we have
\[
\Re \frac{w}{\pi (w^2 + s^2)} = \frac{1}{2\pi} \Re \Big( \frac{1}{w + \iu s} + \frac{1}{w - \iu s} \Big) = \frac12 \big( P_\eps(v - s) + P_\eps(v + s) \big) .
\]
Integrating against the even measure $\nu_X$, we obtain $\Re \mathcal Y_X(\eps - \iu v) = (P_\eps * \nu_X)(v)$. Taking real parts in the formula for $\mathcal Y_X$ and using $\Re (\pi (\eps - \iu v))^{-1} = P_\eps(v)$, we arrive at \eqref{e:intro-pair-transform}.

Finally, let $\nu$ be a translation-bounded positive Radon measure that satisfies \eqref{e:intro-pair-transform}. Then $P_\eps * \nu = P_\eps * \nu_X$ for all $\eps > 0$, and \zcref{l:tools-poisson}(b) implies that $\nu = \nu_X$.
\end{proof}

\begin{proof}[Proof of \zcref{c:intro-pair}]
The existence of $\nu_X$, its translation bound, and \eqref{e:intro-pair} are \zcref{l:scales-pair}, and \eqref{e:intro-pair-transform} and the uniqueness are \zcref{l:scales-pair-transform}.

Let $A_1$ and $A_2$ be bounded intervals. Applying \eqref{e:intro-pair} with $f(x, y) = \1_{A_1}(x) \1_{A_2}(y)$, and using that $\Xi_X$ has intensity one, we find
\[
\E \big[ \Xi_X(A_1) \Xi_X(A_2) \big] = |A_1 \cap A_2| + \int_\R |A_1 \cap (A_2 - s)| \, \nu_X(\dd s),
\]
Subtracting $\E \Xi_X(A_1) \, \E \Xi_X(A_2) = |A_1| |A_2|$ from this identity gives the formula for the covariance of $\Xi_X(A_1)$ and $\Xi_X(A_2)$.

We now prove the convergence in \eqref{e:intro-count-cov}. Almost surely, $\Xi_X$ does not charge the endpoints of $A_1$ and $A_2$, since it has intensity one. As in the proof of \zcref{p:proc-subsequences}, the map $\Pi \mapsto (\Pi(A_1), \Pi(A_2))$ on $\mathcal N(\R)$ is continuous at every point measure that does not charge these endpoints, and therefore $(\Xi_N(A_1), \Xi_N(A_2))$ converges in law to $(\Xi_X(A_1), \Xi_X(A_2))$. The bound \eqref{e:proc-counts} with $m = 4$ shows that the variables $\Xi_N(A_1) \Xi_N(A_2)$ are bounded in $L^2$, hence uniformly integrable, and the same holds for $\Xi_N(A_i)$. The means and the covariances converge, which proves \eqref{e:intro-count-cov}.
\end{proof}

\section{The Bartlett spectrum}\label{s:scales-fourier}

We next record the Poisson transform of the pair measure of the sine process, which identifies the metallic endpoint of $\nu_X$.

\begin{lemma}\label{l:scales-gue}
The measure $\nu_{\GUE}(\dd s) = \big( 1 - (\sin \pi s/(\pi s))^2 \big) \dd s$ satisfies, for all $\eps > 0$ and $v \in \R$,
\begin{equation}\label{e:scales-gue}
(P_\eps * \nu_{\GUE})(v) = 1 + \Re I_{\GUE}(\pi \eps - \iu \pi v) - P_\eps(v) .
\end{equation}
\end{lemma}

\begin{proof}
We set
\[
\sigma(s) = \Big( \frac{\sin \pi s}{\pi s} \Big)^2, \qquad s \in \R .
\]
The function $\sin(\pi s)/(\pi s)$ is the inverse Fourier transform of the indicator of $[-\frac12, \frac12]$, and $\sigma$ is the inverse Fourier transform of the convolution of this indicator with itself. The Fourier transforms of $\sigma$ and $P_\eps$ are
\[
\hat \sigma(k) = (1 - |k|)_+, \qquad \hat P_\eps(k) = e^{-2\pi \eps |k|} .
\]
Both functions are integrable, and with $z = \pi \eps - \iu \pi v$, the Fourier inversion formula yields
\[
(P_\eps * \sigma)(v) = \int_\R e^{-2\pi \eps |k| + 2\pi \iu k v} (1 - |k|)_+ \dd k = 2 \Re \int_0^1 e^{-2zk} (1 - k) \dd k .
\]
Integrating by parts, we find
\[
\int_0^1 e^{-2zk}(1 - k) \dd k = \frac{1}{2z} - \frac{1 - e^{-2z}}{4z^2},
\]
and therefore $(P_\eps * \sigma)(v) = \Re z^{-1} - \Re I_{\GUE}(z)$. Inserting $\Re z^{-1} = P_\eps(v)$ and $P_\eps * 1 = 1$, we obtain \eqref{e:scales-gue}.
\end{proof}

We now recall the spectral theory of second-order stationary point processes \cite[Section~8.2]{daley2003introduction}, in the normalization of our Fourier transform. We let $\nu^{\mathrm c}_X$ denote the signed measure $\delta_0 + \nu_X - \dd s$, and we call it the \emph{reduced covariance measure} of $\Xi_X$. By the proof of \zcref{l:scales-pair}, $\delta_0 + \nu_X$ is the reduced second moment measure of $\Xi_X$, and since $\Xi_X$ has intensity one, $\nu^{\mathrm c}_X$ is the reduced covariance measure $\breve C_2$ of \cite[(8.1.6)]{daley2003introduction}. Recall from \cite[Proposition~8.2.I and Definition~8.2.II]{daley2003introduction} that the Bartlett spectrum of $\Xi_X$ is defined as the positive measure on $\R$ with Fourier transform $\nu^{\mathrm c}_X$, in the sense of the Parseval relation. That reference uses the Fourier transform $\int_\R e^{\iu \omega u} f(u) \dd u = \hat f(-\omega/(2\pi))$, and we let $m_X$ denote the image of the Bartlett spectrum of $\Xi_X$ under $\omega \mapsto \omega/(2\pi)$. We also call $m_X$ the \emph{Bartlett spectrum} of $\Xi_X$. In physics, $m_X$ is called the structure factor of $\Xi_X$ (see the discussion after \zcref{t:crossover}).

The following lemma states the properties of $m_X$ that we use. Its first assertion and part (b) are standard, and the Laplace identity \eqref{e:scales-laplace} of part (a), which links $m_X$ to the function $I_X$, is the part specific to $\Xi_X$.

\begin{lemma}\label{l:scales-fourier}
Let $X > 0$. The Bartlett spectrum $m_X$ is an even, positive, and translation-bounded Radon measure on $\R$, and
\begin{equation}\label{e:scales-parseval}
\int_\R f \dd \nu^{\mathrm c}_X = \int_\R \hat f \dd m_X
\end{equation}
for all Schwartz functions $f$ on $\R$. Moreover, the following statements hold.
\begin{enumerate}[label=(\alph*)]
\item For $\Re z > 0$, the function $e^{-2z|k|}$ is integrable with respect to $m_X$, and
\begin{equation}\label{e:scales-laplace}
I_X(z) = \int_\R e^{-2z|k|} m_X(\dd k) .
\end{equation}
\item Let $f$ and $g$ be functions on $\R$, each of which is the sum of a bounded measurable function with bounded support and a Schwartz function. Then
\begin{equation}\label{e:scales-cov-fourier}
\Cov\big( \Xi_X(f), \Xi_X(g) \big) = \int_\R \hat f(k) \overline{\hat g(k)} \, m_X(\dd k) .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Recall from \zcref{p:proc-subsequences} and \eqref{e:proc-pairs} that $\Xi_X$ is stationary and has locally finite second moments, so that it is second-order stationary in the sense of \cite[Section~8.1]{daley2003introduction}. By \cite[Proposition~8.2.I(a)]{daley2003introduction}, its Bartlett spectrum is a symmetric and translation-bounded measure that satisfies the Parseval relation \cite[(8.2.1)]{daley2003introduction} for all Schwartz functions. It is positive; see the remarks after \cite[Definition~8.2.II]{daley2003introduction}. Its image $m_X$ under $\omega \mapsto \omega/(2\pi)$ is therefore even, positive, and translation-bounded. After the change of variables $\omega = 2\pi k$, the Parseval relation becomes
\[
\int_\R f \dd \nu^{\mathrm c}_X = \int_\R \hat f(-k) \, m_X(\dd k),
\]
which is \eqref{e:scales-parseval}, since $m_X$ is even. In the same way, \cite[Proposition~8.2.I(c)]{daley2003introduction} implies that
\begin{equation}\label{e:scales-variance-bartlett}
\Var \Xi_X(f) = \int_\R |\hat f|^2 \dd m_X
\end{equation}
for all bounded measurable functions $f$ with bounded support and for all Schwartz functions $f$.

We now prove (a). Let $a > 0$. For $\delta \in (0, 1]$, we set
\[
\psi_\delta(s) = \delta^{-1} e^{-\pi s^2/\delta^2}, \qquad s \in \R,
\]
so that $\hat \psi_\delta(k) = e^{-\pi \delta^2 k^2}$. For $r \in \R$, we apply \eqref{e:scales-parseval} to the Schwartz function $\psi_\delta(\cdot - r)$, with Fourier transform $k \mapsto e^{-2\pi \iu k r} \hat \psi_\delta(k)$. We multiply by $P_a(r)$ and integrate over $r$. Since $\psi_\delta$ is even and $\hat P_a(k) = e^{-2\pi a |k|}$, Fubini's theorem gives
\begin{equation}\label{e:scales-laplace-smoothed}
\int_\R (P_a * \psi_\delta) \dd \nu^{\mathrm c}_X = \int_\R e^{-2\pi a |k|} e^{-\pi \delta^2 k^2} \, m_X(\dd k) .
\end{equation}

To justify the use of Fubini's theorem, we note that
\[
(P_a * \psi_\delta)(s) = \int_\R P_a(s - \delta t) e^{-\pi t^2} \dd t \le 4 P_a(s) + \frac{e^{-\pi s^2/4}}{\pi a}, \qquad s \in \R,
\]
where we split the integral at $|\delta t| = |s|/2$ and used $P_a(s/2) \le 4 P_a(s)$ and $P_a \le 1/(\pi a)$. The total variation of $\nu^{\mathrm c}_X$ is at most $\delta_0 + \nu_X + \dd s$, which is translation-bounded by \eqref{e:scales-translation-bound}, and $m_X$ is translation-bounded. Therefore the integrals in \eqref{e:scales-laplace-smoothed} converge absolutely.

As $\delta \downarrow 0$, we have $P_a * \psi_\delta \to P_a$ pointwise, and the bound above does not depend on $\delta$. Dominated convergence on the left side of \eqref{e:scales-laplace-smoothed} and monotone convergence on the right side give
\[
\int_\R e^{-2\pi a |k|} m_X(\dd k) = \int_\R P_a \dd \nu^{\mathrm c}_X = P_a(0) + (P_a * \nu_X)(0) - 1 = I_X(\pi a),
\]
where we used that $P_a$ is even with integral one, \eqref{e:intro-pair-transform} with $\eps = a$ and $v = 0$, and that $I_X$ is real on the positive axis. In particular, $e^{-2\pi a |k|}$ is integrable with respect to $m_X$ for all $a > 0$. By dominated convergence and Morera's theorem, the right side of \eqref{e:scales-laplace} is holomorphic in $\Re z > 0$, and so is $I_X$. The identity theorem now implies \eqref{e:scales-laplace}.

Finally, we prove (b). The functions in (b) form a vector space, and the left and right sides of \eqref{e:scales-cov-fourier} are sesquilinear forms on it. By the polarization identity, it suffices to prove \eqref{e:scales-variance-bartlett} for all $f$ in this space. Let $f = f_1 + f_2$, where $f_1$ is a bounded measurable function with bounded support and $f_2$ is a Schwartz function. Let $\chi$ be a smooth function with compact support such that $0 \le \chi \le 1$ and $\chi = 1$ on $[-1, 1]$, and set
\[
g_n(s) = \chi(s/n) f_2(s), \qquad s \in \R, \ n \ge 1 .
\]
Then $f_1 + g_n$ has bounded support, and $f_2 - g_n$ is a Schwartz function, so that \eqref{e:scales-variance-bartlett} holds for $f_1 + g_n$ and for $f_2 - g_n$. Since $f_2 - g_n \to 0$ in the Schwartz space, there exist $\eps_n \to 0$ such that $|\widehat{f_2 - g_n}(k)| \le \eps_n (1 + k^2)^{-1}$ for all $k$, and the translation bound of $m_X$ implies that
\[
\Var \Xi_X(f_2 - g_n) = \int_\R |\widehat{f_2 - g_n}|^2 \dd m_X \le \eps_n^2 \int_\R (1 + k^2)^{-2} \, m_X(\dd k) \longrightarrow 0 .
\]
It follows that $\Var \Xi_X(f_1 + g_n) \to \Var \Xi_X(f)$ and that $\hat f_1 + \hat g_n \to \hat f$ in $L^2(m_X)$, which proves \eqref{e:scales-variance-bartlett} for $f$.
\end{proof}

By \eqref{e:scales-cov-fourier} with $f = g = \1_{[0, L]}$, we have
\begin{equation}\label{e:scales-variance-fourier}
\Sigma_X^2(L) = \int_\R \Big( \frac{\sin \pi L k}{\pi k} \Big)^2 m_X(\dd k), \qquad L \ge 0 .
\end{equation}
At the two endpoints of \zcref{p:endpoints}, the corresponding measures are explicit. By the proof of \zcref{l:scales-gue}, the reduced covariance measure $\delta_0 + \nu_{\GUE} - \dd s$ of the sine process has the Bartlett spectrum $\min(|k|, 1) \dd k$, and
\[
\int_\R e^{-2z|k|} \min(|k|, 1) \dd k = I_{\GUE}(z), \qquad \Re z > 0 .
\]
For a Poisson process of intensity one, the reduced covariance measure reduces to the atom $\delta_0$, and the Bartlett spectrum to the Lebesgue measure \cite[Example~8.2(a)]{daley2003introduction}, with Laplace transform $1/z$.

\section{Laplace transforms of positive measures}\label{s:scales-filter}

The following lemma passes from the convergence of Laplace transforms of even positive measures to their convergence against test functions that are not compactly supported. Its first part is a form of the continuity theorem for Laplace transforms \cite[Section~XIII.1]{feller1971introduction}. We give the short proof, since we need the bound \eqref{e:scales-growth} for the second part.

\begin{lemma}\label{l:scales-filter}
Let $(\mu_n)_{n \ge 1}$ be even positive Radon measures on $\R$, and set $L_n(a) = \int e^{-2a|u|} \mu_n(\dd u)$ for $a > 0$. Suppose that there exist $C > 0$ and $\beta \in (0, 2)$ such that $L_n(a) \le C a^{-\beta}$ for all $n \ge 1$ and $a > 0$, and that $L_n(a)$ converges to a limit $L(a)$ for all $a > 0$.
\begin{enumerate}[label=(\alph*)]
\item There exists a unique even positive Radon measure $\mu$ on $\R$ such that $\int e^{-2a|u|} \mu(\dd u) = L(a)$ for all $a > 0$, and $\mu_n$ converges vaguely to $\mu$.
\item Let $\Phi \colon \R \to \C$ be continuous, and suppose that there exists $A > 0$ such that $|\Phi(u)| \le A \min(1, u^{-2})$ for all $u \neq 0$. Then $\int \Phi \dd \mu_n \to \int \Phi \dd \mu$.
\item Let $\mathcal T$ be a compact metric space, and let $(u, t) \mapsto \Phi_t(u)$ be a continuous function on $\R \times \mathcal T$ such that each $\Phi_t$ satisfies the assumption of (b) with the same constant $A$. Then the convergence in (b) is uniform in $t \in \mathcal T$.
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with (a). Bounding $e^{-2|u|/R}$ from below by $e^{-2}$ on $[-R, R]$, we find
\begin{equation}\label{e:scales-growth}
\mu_n([-R, R]) \le e^2 L_n(1/R) \le C e^2 R^\beta, \qquad R > 0 .
\end{equation}
The measures $\mu_n$ are bounded on compact sets uniformly in $n$, and every subsequence has a further subsequence that converges vaguely. Let $\mu$ be such a limit. It is even and positive, and it satisfies \eqref{e:scales-growth}, since $\mu([-R, R]) \le \liminf_n \mu_n((-R - \eta, R + \eta))$ for $\eta > 0$. For $a > 0$ and $R > 0$, the tails satisfy
\[
\int_{|u| > R} e^{-2a|u|} \mu_n(\dd u) \le e^{-aR} L_n(a/2) \le C e^{-aR} (a/2)^{-\beta},
\]
uniformly in $n$. Approximating $e^{-2a|u|}$ by continuous functions with compact support, we obtain
\[
\int_\R e^{-2a|u|} \mu(\dd u) = L(a), \qquad a > 0 .
\]

It remains to show that an even positive Radon measure $\mu$ is determined by its Laplace transform $L$, when $L$ is finite on $(0, \infty)$; then all subsequential limits agree, and the whole sequence converges. Let $\rho$ denote the image of $e^{-2|u|} \mu(\dd u)$ under $u \mapsto |u|$, which is a finite measure on $[0, \infty)$ with
\[
\int_{[0, \infty)} e^{-2\lambda x} \rho(\dd x) = L(1 + \lambda), \qquad \lambda \ge 0 .
\]
The linear span of the functions $x \mapsto e^{-2\lambda x}$, $\lambda \ge 0$, is an algebra that contains the constants and separates the points of the one-point compactification $[0, \infty]$, to which these functions extend continuously. By the Stone--Weierstrass theorem, it is dense in $C([0, \infty])$, and $\rho$ is determined by $L$. The even measure $\mu$ is in turn determined by $\rho$.

For (b), let $R \ge 1$. Covering $\{|u| > R\}$ by the shells $2^j R < |u| \le 2^{j + 1} R$, $j \ge 0$, and using \eqref{e:scales-growth}, we have
\begin{equation}\label{e:scales-filter-tail}
\int_{|u| > R} u^{-2} \mu_n(\dd u) \le \sum_{j \ge 0} (2^j R)^{-2} \mu_n([-2^{j + 1} R, 2^{j + 1} R]) \le C_\beta R^{\beta - 2},
\end{equation}
where
\[
C_\beta = C e^2 2^\beta \sum_{j \ge 0} 2^{(\beta - 2) j} < \infty ,
\]
since $\beta < 2$. The same bound holds for $\mu$. Let $\eta_R$ be continuous, with $0 \le \eta_R \le 1$, $\eta_R = 1$ on $[-R, R]$, and $\eta_R = 0$ outside $[-2R, 2R]$. Part (a) implies that
\[
\int_\R \Phi \eta_R \dd \mu_n \longrightarrow \int_\R \Phi \eta_R \dd \mu .
\]
Using \eqref{e:scales-filter-tail}, we bound the integrals of $\Phi (1 - \eta_R)$ against $\mu_n$ and $\mu$ by $A C_\beta R^{\beta - 2}$, and letting $R \to \infty$ proves (b).

For (c), we note that the tail bound in the proof of (b) is uniform in $t$. For fixed $R$, the functions $\Phi_t \eta_R$ form a compact set in the space of continuous functions supported in $[-2R, 2R]$ with the uniform norm, since $(u, t) \mapsto \Phi_t(u) \eta_R(u)$ is uniformly continuous on $[-2R, 2R] \times \mathcal T$. We cover this set by finitely many balls of radius $\delta$ and use the uniform bound \eqref{e:scales-growth} on $[-2R, 2R]$. We conclude that the convergence of $\int \Phi_t \eta_R \dd \mu_n$ to $\int \Phi_t \eta_R \dd \mu$ is uniform in $t$, and (c) follows.
\end{proof}

\section{The stationary approximation}\label{s:scales-stationary}

In this section and the next, $a > 0$, and we write $\bar a = \max(1, a)$. We consider the semigroup $e^{t(\Delta_D - a d)}$ of \zcref{d:kernels} with $X = 1$ and $z = a$, and the singlet states $\Psi^{1, a}_t$. By the scaling of time in the Feynman--Kac formula, we have
\begin{equation}\label{e:scales-scaling}
e^{t(X \Delta_D - zd)} = e^{Xt(\Delta_D - (z/X) d)}, \qquad \Psi^{X, z}_t = \Psi^{1, z/X}_{Xt}, \qquad X, t > 0, \ \Re z > 0 .
\end{equation}
Inserting \eqref{e:scales-scaling} with $z = Xa$ into \eqref{e:intro-K} and \eqref{e:intro-I}, we obtain
\begin{equation}\label{e:scales-scaled-scalar}
X I_X(Xa) = X \int_0^1 \int_x^1 \big\langle \Psi^{1, a}_{Xx}, e^{X(y - x)(\Delta_D - a d)} \Psi^{1, a}_{X(1 - y)} \big\rangle_D \dd y \dd x .
\end{equation}
Heuristically, the diffusion relaxes on the time scale $1/\sqrt{\bar a}$, and when $X \sqrt{\bar a}$ is large, the two outer singlet states in \eqref{e:scales-scaled-scalar} are close to their limit as $t \to \infty$, except near the faces of the simplex. We make this precise in \zcref{l:scales-approx}, after four preliminary lemmas.

We next introduce the limit of the singlet states $\Psi^{1, a}_t$ as $t \to \infty$, which is identified in \zcref{l:scales-limit} below. For $a > 0$, we define functions on $D$ by
\begin{equation}\label{e:scales-pq}
p_a = 2 \sqrt{a(B + 1)}, \qquad q_a = 2 \sqrt{a(F + 1)},
\end{equation}
and
\begin{equation}\label{e:scales-state}
\Psi^{1, a}_\infty = p_a K_1(p_a) I_0(q_a) + q_a I_1(q_a) K_0(p_a) ,
\end{equation}
where $I_0$, $I_1$, $K_0$, and $K_1$ denote the modified Bessel functions of orders zero and one \cite[Section 10.25]{dlmf}. Since $B \ge 1$ and $F \le 1$, we have $p_a \ge \sqrt{8a} \ge q_a$, with equality at the corner. The function $\Psi^{1, a}_\infty$ was found by Skvortsov and Ostrovsky \cite[(14)]{skvortsov2007local} as the exact zero mode of the transfer-matrix Hamiltonian of a disordered wire in the unitary class; in their notation, $B = \lambda_1$, $F = \lambda$, and $4a = -2\iu \omega/\Delta_\xi$. We verify the properties that we need directly in \zcref{l:scales-state} and \zcref{l:scales-limit}.

\begin{lemma}\label{l:scales-state}
Let $a > 0$. The following statements hold.
\begin{enumerate}[label=(\alph*)]
\item Let $\mathfrak u_a = 2 K_0(p_a) I_0(q_a)$. The functions $\Psi^{1, a}_\infty$ and $\mathfrak u_a$ are smooth, positive, and bounded on $D$, and
\begin{equation}\label{e:scales-bessel-identities}
(ad - \Delta_D) \mathfrak u_a = \Psi^{1, a}_\infty, \qquad \partial_a \Psi^{1, a}_\infty = -d \mathfrak u_a .
\end{equation}
\item Let $\mathfrak w_a = \int_0^a \mathfrak u_{a'} \dd a'$. Then $\mathfrak w_a$ is smooth, nonnegative, and bounded on $D$, with $\nabla_D \mathfrak w_a$ bounded, and
\begin{equation}\label{e:scales-w}
\Psi^{1, a}_\infty = 1 - d \mathfrak w_a, \qquad (ad - \Delta_D) \mathfrak w_a = a .
\end{equation}
In particular, $\Psi^{1, a}_\infty \le 1$, with equality at the corner.
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with (a). By the series \cite[(10.25.2)]{dlmf}, $I_0(q)$ and $q I_1(q)$ are entire functions of $q^2 = 4a(F + 1)$, and in particular smooth functions of $F$. The functions $K_0(p)$ and $p K_1(p)$ are analytic for $p > 0$, and $p_a \ge \sqrt{8a} > 0$; they are therefore smooth functions of $B$. All four functions are nonnegative; only $q I_1(q)$ vanishes, and only at $q = 0$. By \cite[(10.29.3), (10.29.4)]{dlmf}, we have $K_0' = -K_1$, $(pK_1(p))' = -p K_0(p)$, $I_0' = I_1$, and $(q I_1(q))' = q I_0(q)$. It follows that $K_0(p)$ and $pK_1(p)$ are decreasing in $p$, and $I_0(q)$ and $q I_1(q)$ are increasing in $q$. The bounds $p_a \ge \sqrt{8a} \ge q_a$ show that all four functions are bounded by their values at $\sqrt{8a}$, and $\Psi^{1, a}_\infty$ and $\mathfrak u_a$ are bounded.

We now prove the first identity in \eqref{e:scales-bessel-identities}. Let $\zeta_a = \sqrt{8a}$. In the variables $(p, q) = (p_a, q_a)$, we have $B + 1 = p^2/(4a)$, $B - 1 = (p^2 - \zeta_a^2)/(4a)$, $F + 1 = q^2/(4a)$, $1 - F = (\zeta_a^2 - q^2)/(4a)$, and $d = (p^2 - q^2)/(4a)$. Since $\partial_B = (2a/p) \partial_p$ and $\partial_F = (2a/q) \partial_q$, we find
\[
\Delta_D = \frac{1}{4p} \partial_p \big( p (p^2 - \zeta_a^2) \partial_p \big) + \frac{1}{4q} \partial_q \big( q (\zeta_a^2 - q^2) \partial_q \big) .
\]
By the modified Bessel equation \cite[(10.25.1)]{dlmf} with order zero, $K_0'' = K_0 - K_0'/p$ and $I_0'' = I_0 - I_0'/q$. Inserting these identities, we find
\begin{align*}
\frac{1}{4p} \partial_p \big( p (p^2 - \zeta_a^2) K_0'(p) \big) &= \frac{(p^2 - \zeta_a^2) K_0(p) + 2p K_0'(p)}{4}, \\
\frac{1}{4q} \partial_q \big( q (\zeta_a^2 - q^2) I_0'(q) \big) &= \frac{(\zeta_a^2 - q^2) I_0(q) - 2 q I_0'(q)}{4} .
\end{align*}
Multiplying the first identity by $I_0(q)$ and the second by $K_0(p)$, adding, and using $K_0' = -K_1$ and $I_0' = I_1$, we find
\begin{align*}
\Delta_D \big[ K_0(p) I_0(q) \big] &= \frac{p^2 - q^2}{4} K_0(p) I_0(q) - \frac12 \big( p K_1(p) I_0(q) + q I_1(q) K_0(p) \big) \\
&= a d \, K_0(p) I_0(q) - \frac12 \Psi^{1, a}_\infty,
\end{align*}
which is the first identity. For the second, we use $\partial_a p_a = p_a/(2a)$ and $\partial_a q_a = q_a/(2a)$ and the derivatives above, which give
\begin{align*}
\partial_a \Psi^{1, a}_\infty &= \frac{1}{2a} \Big( -p^2 K_0(p) I_0(q) + p q K_1(p) I_1(q) + q^2 I_0(q) K_0(p) - p q I_1(q) K_1(p) \Big) \\
&= -\frac{p^2 - q^2}{2a} K_0(p) I_0(q),
\end{align*}
and $(p^2 - q^2)/(2a) = 2d$.

For (b), we note that $K_0(p_{a'}) \le C(1 + |\log a'|)$ for $0 < a' \le a$ by \cite[(10.30.3)]{dlmf}. The integral defining $\mathfrak w_a$ therefore converges, and $\mathfrak w_a$ is bounded. Its derivatives are given by differentiating under the integral sign.

To justify this, we bound the derivatives of $\mathfrak u_{a'}$ for $0 < a' \le a$. Let $p = p_{a'}$ and $q = q_{a'}$, so that
\[
\partial_B p = \frac{2a'}{p} = \frac{p}{2(B + 1)}, \qquad \partial_F q = \frac{2a'}{q} .
\]
By \cite[(10.29.2), (10.29.4)]{dlmf}, we have
\[
K_0' = -K_1, \qquad \Big( \frac{K_1(p)}{p} \Big)' = -\frac{p K_0(p) + 2 K_1(p)}{p^2}, \qquad I_0' = I_1, \qquad \Big( \frac{I_1(q)}{q} \Big)' = \frac{I_2(q)}{q} .
\]
These identities give
\[
|\partial_B K_0(p)| = \frac{p K_1(p)}{2(B + 1)} \le \frac{1}{2(B + 1)}, \qquad \partial_B^2 K_0(p) = \frac{p^2 K_0(p) + 2 p K_1(p)}{4 (B + 1)^2} ,
\]
where we used $p K_1(p) \le 1$, a consequence of \cite[(10.30.2)]{dlmf} and the monotonicity of $p K_1(p)$, and
\[
\partial_F I_0(q) = 2a' \, \frac{I_1(q)}{q}, \qquad \partial_F^2 I_0(q) = 4 a'^2 \, \frac{I_2(q)}{q^2} .
\]
The functions $p^2 K_0(p)$ and $p K_1(p)$ are bounded on $(0, \infty)$, and $I_1(q)/q$ and $I_2(q)/q^2$ are bounded on $[0, \sqrt{8a}]$, since they are entire functions of $q^2$ by \cite[(10.25.2)]{dlmf}. The mixed derivative of $K_0(p) I_0(q)$ is the product $\partial_B K_0(p) \, \partial_F I_0(q)$. Together with $K_0(p) \le C(1 + |\log a'|)$ and $I_0(q) \le I_0(\sqrt{8a})$, these bounds show that all derivatives of $\mathfrak u_{a'}$ of order at most two are bounded on $D$ by an integrable function of $a' \in (0, a]$. This justifies the differentiation under the integral sign. Since $(B^2 - 1)/(B + 1)^2 \le 1$, they also show that $\nabla_D \mathfrak w_a$ is bounded.

As $a \downarrow 0$, we have $p_a K_1(p_a) \to 1$, $I_0(q_a) \to 1$, and $q_a I_1(q_a) K_0(p_a) \to 0$, by \cite[(10.30.1)--(10.30.3)]{dlmf} and $q_a \le p_a$. Integrating the second identity in \eqref{e:scales-bessel-identities} over $a$ yields the first identity in \eqref{e:scales-w}. For the second, we note that (a) and the first identity give $(a' d - \Delta_D) \mathfrak u_{a'} = 1 - d \mathfrak w_{a'}$ for $a' > 0$. We write $ad = a'd + (a - a')d$ and integrate over $a' \in (0, a)$, which gives
\begin{align*}
(ad - \Delta_D) \mathfrak w_a &= \int_0^a \big( (a' d - \Delta_D) \mathfrak u_{a'} + (a - a') d \mathfrak u_{a'} \big) \dd a' \\
&= a - d \int_0^a \mathfrak w_{a'} \dd a' + d \int_0^a (a - a') \mathfrak u_{a'} \dd a' = a,
\end{align*}
where the last step uses the identity
\[
\int_0^a \mathfrak w_{a'} \dd a' = \int_0^a \int_0^{a'} \mathfrak u_{a''} \dd a'' \dd a' = \int_0^a (a - a'') \mathfrak u_{a''} \dd a'' ,
\]
which follows from Fubini's theorem.
\end{proof}

\begin{lemma}\label{l:scales-l2}
Let $a > 0$. The following statements hold.
\begin{enumerate}[label=(\alph*)]
\item For nonnegative measurable functions $f$ and $g$ on $D$ and $t \ge 0$, we have $\langle f, e^{t(\Delta_D - ad)} g \rangle_D = \langle e^{t(\Delta_D - ad)} f, g \rangle_D$.
\item The operators $e^{t(\Delta_D - ad)}$, $t \ge 0$, restrict to a semigroup of self-adjoint contractions on $L^2(D)$, and for all $f \in L^2(D)$ and $t \ge 0$,
\begin{equation}\label{e:scales-gap}
\big\| e^{t(\Delta_D - ad)} f \big\|_{L^2(D)} \le e^{-t \sqrt{\bar a}/4} \|f\|_{L^2(D)} .
\end{equation}
\item For $t > 0$,
\begin{equation}\label{e:scales-flat-constant}
\big\| e^{t(\Delta_D - ad)} 1 \big\|_{L^2(D)}^2 \le \frac{1 - e^{-4at}}{4 a^2 t^2} .
\end{equation}
In particular, $\| e^{t(\Delta_D - ad)} 1 \|_{L^2(D)}^2 \le 2/a$ for $t \ge 1/(2\sqrt{\bar a})$.
\item There exists an absolute constant $C$ such that for all $g \in L^2(D)$,
\begin{equation}\label{e:scales-multiplier}
\big\| d \, e^{(\Delta_D - ad)/\sqrt{\bar a}} g \big\|_{L^2(D)} \le \frac{C \sqrt{\bar a}}{a} \|g\|_{L^2(D)} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We write $S_t = e^{t(\Delta_D - ad)}$ in this proof. We begin with (a). By \zcref{l:sigma-scalar}(a) with $X = 1$ and $z = a$, the identity holds for bounded integrable functions $f$ and $g$. For nonnegative measurable $f$ and $g$, we apply it to $\min(f, n) \1_{\{B \le n\}}$ and $\min(g, n) \1_{\{B \le n\}}$, and (a) follows by monotone convergence as $n \to \infty$.

For (b), the Cauchy--Schwarz inequality for the positive kernel of $S_t$, the bound $S_t 1 \le 1$, and (a) give
\[
\|S_t f\|^2_{L^2(D)} \le \int_D S_t(|f|^2) \, S_t 1 \le \int_D |f|^2 \, S_t 1 \le \|f\|^2_{L^2(D)} .
\]
In particular, $S_t$ is a contraction on $L^2(D)$, and (a) shows that it is self-adjoint.

To prove \eqref{e:scales-gap}, we use the following form of Schur's test. Let $S$ be a self-adjoint operator with a nonnegative kernel, and suppose that $S \vartheta \le \theta \vartheta$ for a positive function $\vartheta$ and a constant $\theta > 0$. Then $\|S\|_{L^2 \to L^2} \le \theta$. Indeed, by the Cauchy--Schwarz inequality, we have $(S|f|)^2 \le S(|f|^2/\vartheta) \, S\vartheta$, and integrating with the symmetry of $S$, we find
\[
\|S f\|^2 \le \theta \int \vartheta \, S\big( |f|^2/\vartheta \big) = \theta \int |f|^2 \frac{S\vartheta}{\vartheta} \le \theta^2 \|f\|^2 .
\]

We apply Schur's test with two functions. First, let $\vartheta = (B + 1)^{-1/2}$. A computation gives
\[
\Delta_D \vartheta = -\frac{B + 3}{4(B + 1)} \vartheta \le -\frac14 \vartheta .
\]
By \zcref{l:met-ito}(a) with $X = 1$, the process $e^{t/4 - a \int_0^t \tilde d_s \dd s} \vartheta(\tilde B_t, \tilde F_t)$ is a positive local supermartingale, hence a supermartingale, which implies that $S_t \vartheta \le e^{-t/4} \vartheta$. Second, we use the function $\mathfrak u_a$ of \zcref{l:scales-state}(a), which satisfies $(ad - \Delta_D) \mathfrak u_a = \Psi^{1, a}_\infty$. Using \eqref{e:scales-state}, we find
\[
\frac{\Psi^{1, a}_\infty}{\mathfrak u_a} = \frac{p_a K_1(p_a)}{2 K_0(p_a)} + \frac{q_a I_1(q_a)}{2 I_0(q_a)} \ge \frac{p_a}{2} \ge \sqrt{2a},
\]
where we used $K_1 \ge K_0$, which follows from \cite[(10.32.9)]{dlmf}, and $p_a \ge \sqrt{8a}$. The same supermartingale argument shows that $S_t \mathfrak u_a \le e^{-\sqrt{2a} t} \mathfrak u_a$. Schur's test now implies that $\|S_t\| \le \exp(-t \max(\frac14, \sqrt{2a}))$, and $\max(\frac14, \sqrt{2a}) \ge \sqrt{\bar a}/4$, which proves \eqref{e:scales-gap}.

For (c), we note that (a) and the semigroup property give
\[
\|S_t 1\|^2_{L^2(D)} = \langle S_t 1, S_t 1 \rangle_D = \langle 1, S_{2t} 1 \rangle_D .
\]
By Jensen's inequality for the time average of $\tilde d_s$ on $[0, 2t]$,
\[
\exp\Big( -a \int_0^{2t} \tilde d_s \dd s \Big) \le \frac{1}{2t} \int_0^{2t} e^{-2ta \tilde d_s} \dd s .
\]
The radial diffusion without killing preserves $\dd B \dd F$, since its mass is conserved and its transition kernel is symmetric, by (a) and monotone convergence as $a \downarrow 0$. Taking expectations and integrating over the starting point, we find
\[
\int_D S_{2t} 1 \le \int_D e^{-2tad} \dd B \dd F = \int_0^\infty e^{-2tad} \min(d, 2) \dd d = \frac{1 - e^{-4at}}{4 a^2 t^2},
\]
where we used \eqref{e:met-radial}. The last assertion of (c) follows from the bound
\[
\frac{1 - e^{-4at}}{4 a^2 t^2} \le \min\Big( \frac{1}{at}, \frac{1}{4 a^2 t^2} \Big),
\]
applied with the first term if $a \le 1$ and with the second if $a \ge 1$.

For (d), let $r = 1/\sqrt{\bar a}$ and $\gamma = a/\sqrt{\bar a}$. Positivity of the kernel, the Cauchy--Schwarz inequality, and (a) give, also for complex-valued $g$,
\[
\| d \, S_r g \|^2 \le \int_D d^2 \, S_r(|g|^2) \, S_r 1 \le \langle S_r(d^2), |g|^2 \rangle_D \le \sup_D S_r(d^2) \, \|g\|^2 .
\]
To bound $S_r(d^2)$, we apply \zcref{l:met-envelope} to the radial diffusion with $X = 1$, this $\gamma$, $T = r$, $\lambda = \sqrt{\bar a}$, $n = 1$, $q = 2$, $t_1 = r$, and $r_1 = 0$, so that $\lambda \gamma d = ad$ and $\lambda \tau = 1$. We may take $\Theta = 3$, since $(1 + 2\gamma) r \le 3$ for all $a > 0$. With $R = \gamma d$, the lemma yields
\[
S_r\big( (1 + R)^2 \big) \le e^{36} (1 + R)^2 \mathcal E_r(R) \le C,
\]
where $C$ is absolute, since $(1 + R)^2 \mathcal E_r(R)$ is bounded on $[0, \infty)$. With $d^2 \le \gamma^{-2} (1 + R)^2$, it follows that $S_r(d^2) \le C \gamma^{-2}$. Inserting this into the previous bound and using $\gamma^{-2} = \bar a / a^2$, we obtain \eqref{e:scales-multiplier}.
\end{proof}

\begin{lemma}\label{l:scales-limit}
Let $a > 0$. For all $t \ge 0$,
\begin{equation}\label{e:scales-state-identity}
\Psi^{1, a}_t = \Psi^{1, a}_\infty + d \, e^{t(\Delta_D - ad)} \mathfrak w_a .
\end{equation}
Consequently, $0 < \Psi^{1, a}_\infty \le \Psi^{1, a}_t \le 1$, the function $\Psi^{1, a}_t$ is nonincreasing in $t$ and converges to $\Psi^{1, a}_\infty$ at every point of $D$ as $t \to \infty$, and
\begin{equation}\label{e:scales-state-tail}
\Psi^{1, a}_t - \Psi^{1, a}_\infty = a d \int_t^\infty e^{s(\Delta_D - ad)} 1 \dd s .
\end{equation}
\end{lemma}

\begin{proof}
We apply \zcref{l:met-duhamel} with $X = 1$, $z = a$, and the time-independent function $u = \mathfrak w_a$, which satisfies its assumptions by \zcref{l:scales-state}(b). Using $(\Delta_D - ad) \mathfrak w_a = -a$ in \eqref{e:met-duhamel}, we find
\[
e^{t(\Delta_D - ad)} \mathfrak w_a = \mathfrak w_a - a \int_0^t e^{s(\Delta_D - ad)} 1 \dd s .
\]
Multiplying by $d$ and using \eqref{e:intro-singlet} and \eqref{e:scales-w}, we obtain
\[
d \, e^{t(\Delta_D - ad)} \mathfrak w_a = (1 - \Psi^{1, a}_\infty) - (1 - \Psi^{1, a}_t),
\]
which is \eqref{e:scales-state-identity}. Since $\mathfrak w_a \ge 0$, this identity implies that $\Psi^{1, a}_t \ge \Psi^{1, a}_\infty > 0$, and \eqref{e:intro-singlet} shows that $\Psi^{1, a}_t \le 1$ and that $\Psi^{1, a}_t$ is nonincreasing in $t$.

We now identify the limit, and we first show that $e^{t(\Delta_D - ad)} 1 \to 0$ at every point $p \in D$. The radial diffusion escapes to infinity in the coordinate $B$. Indeed, we have $\Delta_D \log B = 1 + B^{-2}$ and $|\nabla_D \log B|^2 = 1 - B^{-2}$. Applying \zcref{l:met-ito}(a) with $X = 1$ and $f = \log B$, which is smooth on a neighborhood of $D$, we find
\[
\log \tilde B_t = \log \tilde B_0 + \int_0^t \big( 1 + \tilde B_s^{-2} \big) \dd s + \tilde M_t \ge t + \tilde M_t ,
\]
where $\tilde M$ is a continuous local martingale with $\langle \tilde M \rangle_t \le 2t$. For $\theta > 0$, the process $\exp(-\theta \tilde M_t - \theta^2 \langle \tilde M \rangle_t/2)$ is a supermartingale, as in the proof of \zcref{l:met-ito}(d), and Doob's maximal inequality with $\theta = 1/8$ implies that
\[
\Prob_p \Big( \inf_{s \le t} \tilde M_s \le -\frac t4 \Big) \le e^{-t/64} .
\]
On the complementary event, we have for all $s \in [t/2, t]$
\[
\log \tilde B_s \ge \frac s2 \ge \frac t4, \qquad \tilde d_s \ge \tilde B_s - 1 \ge e^{t/4} - 1 .
\]
It follows that
\[
\big( e^{t(\Delta_D - ad)} 1 \big)(p) \le \exp\Big( -\frac{at}{2} \big( e^{t/4} - 1 \big) \Big) + e^{-t/64} ,
\]
which tends to zero as $t \to \infty$.

Next, by \eqref{e:scales-state-identity}, we have
\[
0 \le \Psi^{1, a}_t - \Psi^{1, a}_\infty = d \, e^{t(\Delta_D - ad)} \mathfrak w_a \le d \, \|\mathfrak w_a\|_\infty \, e^{t(\Delta_D - ad)} 1 ,
\]
and the right side tends to zero at every point of $D$. Finally, for $t < t'$, \eqref{e:intro-singlet} implies that
\[
\Psi^{1, a}_t - \Psi^{1, a}_{t'} = ad \int_t^{t'} e^{s(\Delta_D - ad)} 1 \dd s,
\]
and letting $t' \to \infty$ with monotone convergence gives \eqref{e:scales-state-tail}.
\end{proof}

\begin{lemma}\label{l:scales-bounds}
There exists an absolute constant $C$ such that for all $a > 0$ the following statements hold.
\begin{enumerate}[label=(\alph*)]
\item For $t \ge 1/\sqrt{\bar a}$, we have $\|\Psi^{1, a}_t\|_{L^1(D)} \le C/a$. Moreover, $\|\Psi^{1, a}_\infty\|^2_{L^2(D)} \le \|\Psi^{1, a}_\infty\|_{L^1(D)} \le C/a$.
\item For $t \ge 2/\sqrt{\bar a}$,
\begin{equation}\label{e:scales-transient}
\big\| \Psi^{1, a}_t - \Psi^{1, a}_\infty \big\|_{L^2(D)} \le \frac{C}{\sqrt a} e^{-t \sqrt{\bar a}/4} .
\end{equation}
\item For $s, v, t \ge 0$ with $s + v + t \ge 3/\sqrt{\bar a}$,
\begin{equation}\label{e:scales-kernel-bound}
0 \le \big\langle \Psi^{1, a}_s, e^{v(\Delta_D - ad)} \Psi^{1, a}_t \big\rangle_D \le \frac{C}{a} e^{-v \sqrt{\bar a}/4} .
\end{equation}
\item For $X \ge 3$, we have $X I_X(Xa) \le C/a$.
\end{enumerate}
\end{lemma}

\begin{proof}
Below, $C$ denotes an absolute constant whose value may change from line to line, and we write $S_t = e^{t(\Delta_D - ad)}$. We begin with (a). As $\Psi^{1, a}_t$ is nonincreasing in $t$ (\zcref{l:scales-limit}), we may assume that $t = 1/\sqrt{\bar a}$. By \zcref{l:res-singlet}(c) with $X = 1$ and $z = a$, we have
\[
\Psi^{1, a}_t(p) = \E^{\mathrm s}_p \exp\Big( -a \int_0^t d_s \dd s \Big), \qquad p \in D^\circ,
\]
where the singlet diffusion has generator $\Delta^{\mathrm s}_D$. We apply \zcref{l:met-envelope} to the singlet diffusion with $X = 1$, $\gamma = a/\sqrt{\bar a}$, $T = t$, $\lambda = \sqrt{\bar a}$, $n = 1$, $q = 0$, $t_1 = t$, and $r_1 = 0$, so that $\lambda \gamma d = ad$ and $\lambda \tau = 1$. We may take $\Theta = 3$, since $(1 + 2\gamma) t \le 3$. With $R = \gamma d$, we obtain
\[
\Psi^{1, a}_t \le \mathcal E_t(R) = e^{-((1 + R)^{1/2} - 1)} + e^{-(\frac12 \log(1 + R) - 3)_+^2/24} \qquad \text{on } D^\circ .
\]
The boundary of $D$ is a null set, and this bound suffices for the $L^1$ norm.

Using \eqref{e:met-radial}, we find
\[
\|\Psi^{1, a}_t\|_{L^1(D)} \le \int_0^\infty \mathcal E_t(\gamma d) \min(d, 2) \dd d .
\]
If $a \le 1$, then $\gamma = a$, and we bound $\min(d, 2) \le 2$. If $a \ge 1$, then $\gamma = \sqrt a$, and we bound $\min(d, 2) \le d$. In both cases, the change of variables $R = \gamma d$ gives
\[
\|\Psi^{1, a}_t\|_{L^1(D)} \le \frac2a \int_0^\infty (1 + R) \, \mathcal E_t(R) \dd R \le \frac Ca ,
\]
since $\mathcal E_t(R)$ decays faster than every power of $1 + R$. The second assertion of (a) follows from $0 < \Psi^{1, a}_\infty \le \Psi^{1, a}_t \le 1$.

We next prove (b). Let $r = 1/\sqrt{\bar a}$ and $r' = 1/(2\sqrt{\bar a})$, and let $t \ge 2/\sqrt{\bar a}$. The identity \eqref{e:scales-state-tail}, the semigroup property, and Tonelli's theorem give
\[
\Psi^{1, a}_t - \Psi^{1, a}_\infty = a d \, S_r u, \qquad u = \int_{t - r}^\infty S_s 1 \dd s .
\]
For $s \ge r'$, \eqref{e:scales-gap} and \zcref{l:scales-l2}(c) give
\[
\|S_s 1\|_{L^2(D)} \le e^{-(s - r')\sqrt{\bar a}/4} \|S_{r'} 1\|_{L^2(D)} \le e^{-(s - r')\sqrt{\bar a}/4} \Big( \frac2a \Big)^{1/2} .
\]
Integrating over $s \ge t - r$ and using $t - r \ge r'$, we find
\[
\|u\|_{L^2(D)} \le \Big( \frac2a \Big)^{1/2} \frac{4}{\sqrt{\bar a}} e^{-(t - r - r')\sqrt{\bar a}/4} \le \frac{C}{\sqrt{a \bar a}} e^{-t \sqrt{\bar a}/4} .
\]
Finally, by \eqref{e:scales-multiplier}, we have $\|a d \, S_r u\| \le C \sqrt{\bar a} \|u\|$, which proves \eqref{e:scales-transient}.

For (c), the lower bound follows from $\Psi^{1, a}_t \ge 0$ and the positivity of $S_v$. Suppose first that $v \ge 1/\sqrt{\bar a}$. The bound $0 \le \Psi^{1, a}_t \le 1$ for all $t$, \zcref{l:scales-l2}(a), \eqref{e:scales-gap}, and \zcref{l:scales-l2}(c) give
\[
\big\langle \Psi^{1, a}_s, S_v \Psi^{1, a}_t \big\rangle_D \le \langle 1, S_v 1 \rangle_D = \|S_{v/2} 1\|^2 \le e^{-(v - 2r')\sqrt{\bar a}/4} \|S_{r'} 1\|^2 \le \frac{2 e^{1/4}}{a} e^{-v \sqrt{\bar a}/4} .
\]
Suppose next that $v < 1/\sqrt{\bar a}$. Then $s + t > 2/\sqrt{\bar a}$, and $s \ge 1/\sqrt{\bar a}$ or $t \ge 1/\sqrt{\bar a}$. In the first case, we use $S_v \Psi^{1, a}_t \le S_v 1 \le 1$ and (a), which give
\[
\big\langle \Psi^{1, a}_s, S_v \Psi^{1, a}_t \big\rangle_D \le \|\Psi^{1, a}_s\|_{L^1(D)} \le \frac Ca \le \frac{C e^{1/4}}{a} e^{-v\sqrt{\bar a}/4} .
\]
In the second case, we use \zcref{l:scales-l2}(a) to move $S_v$ to the other side, and conclude in the same way. This proves \eqref{e:scales-kernel-bound}.

For (d), we use \eqref{e:scales-scaled-scalar} and (c) with $s = Xx$, $v = X(y - x)$, and $t = X(1 - y)$, whose sum $X$ satisfies $X \ge 3 \ge 3/\sqrt{\bar a}$. Integrating, we obtain
\[
X I_X(Xa) \le X \int_0^1 \int_x^1 \frac{C}{a} e^{-X(y - x)\sqrt{\bar a}/4} \dd y \dd x \le \frac{4C}{a \sqrt{\bar a}},
\]
which proves (d).
\end{proof}

We define the \emph{stationary pairing} by
\begin{equation}\label{e:scales-pairing}
\mathcal I(a) = \int_0^\infty \big\langle \Psi^{1, a}_\infty, e^{v(\Delta_D - ad)} \Psi^{1, a}_\infty \big\rangle_D \dd v, \qquad a > 0,
\end{equation}
which is finite by \eqref{e:scales-gap} and \zcref{l:scales-bounds}(a).

The stationary pairing and its integrand have a meaning in physics, which we explain in \zcref{r:scales-physics}.

The next lemma is the main estimate of this section. The difficulty is that the bounds must be uniform in $a \in (0, \infty)$: the relaxation time $1/\sqrt{\bar a}$ and the size $1/a$ of the stationary state both vary with $a$, and the three regimes of \zcref{p:scales-scalar} below use small $a$, large $a$, and fixed $a$.

\begin{lemma}\label{l:scales-approx}
There exists an absolute constant $C$ such that for all $a > 0$ and $X > 0$ with $X \sqrt{\bar a} \ge 3$,
\begin{equation}\label{e:scales-approx}
\big| X I_X(Xa) - \mathcal I(a) \big| \le \frac{C}{a \bar a X} .
\end{equation}
\end{lemma}

\begin{proof}
Below, $C$ denotes an absolute constant whose value may change from line to line, and we write $S_v = e^{v(\Delta_D - ad)}$ and $\Psi_t = \Psi^{1, a}_t$ for $t \in [0, \infty]$. In \eqref{e:scales-scaled-scalar}, we change variables to $b = x$ and $v = X(y - x)$, which gives
\begin{equation}\label{e:scales-simplex}
X I_X(Xa) = \int_0^X \int_0^{1 - v/X} \big\langle \Psi_{Xb}, S_v \Psi_{X(1 - b) - v} \big\rangle_D \dd b \dd v .
\end{equation}
The three times $Xb$, $v$, and $X(1 - b) - v$ add up to $X \ge 3/\sqrt{\bar a}$, and \eqref{e:scales-kernel-bound} bounds the integrand by $(C/a) e^{-v\sqrt{\bar a}/4}$.

We first remove the region where one of the times $Xb$ and $X(1 - b) - v$ of the two end states is less than $2/\sqrt{\bar a}$. For fixed $v$, the set of $b$ in this region has measure at most $4/(X \sqrt{\bar a})$. Its contribution to \eqref{e:scales-simplex} is therefore at most
\[
\int_0^X \frac{4}{X \sqrt{\bar a}} \frac{C}{a} e^{-v \sqrt{\bar a}/4} \dd v \le \frac{C}{a \bar a X} .
\]

On the remaining region, both of these times are at least $2/\sqrt{\bar a}$, and we replace the two end states by $\Psi_\infty$. Writing $s = Xb$ and $t = X(1 - b) - v$, we have
\[
\big| \langle \Psi_s, S_v \Psi_t \rangle_D - \langle \Psi_\infty, S_v \Psi_\infty \rangle_D \big| \le \|\Psi_s - \Psi_\infty\| \, \|S_v \Psi_t\| + \|\Psi_\infty\| \, \|S_v (\Psi_t - \Psi_\infty)\| .
\]
We bound the right side with \eqref{e:scales-gap}, \eqref{e:scales-transient}, and the bounds $\|\Psi_t\|^2 \le \|\Psi_t\|_{L^1(D)} \le C/a$ of \zcref{l:scales-bounds}(a). The right side is then at most
\[
\frac{C}{a} e^{-v \sqrt{\bar a}/4} \big( e^{-s \sqrt{\bar a}/4} + e^{-t \sqrt{\bar a}/4} \big) .
\]
The integral of $e^{-s\sqrt{\bar a}/4} + e^{-t\sqrt{\bar a}/4}$ over $b$ is bounded by $8/(X \sqrt{\bar a})$, and the integral of $e^{-v\sqrt{\bar a}/4}$ over $v$ by $4/\sqrt{\bar a}$. The error of the replacement is therefore bounded by $C/(a \bar a X)$.

The stationary integrand $\langle \Psi_\infty, S_v \Psi_\infty \rangle_D$ is also bounded by $(C/a) e^{-v \sqrt{\bar a}/4}$, by \eqref{e:scales-gap} and \zcref{l:scales-bounds}(a). Adding it back on the removed region costs at most $C/(a \bar a X)$, as in the first step. We have shown that
\[
\Big| X I_X(Xa) - \int_0^X \Big( 1 - \frac vX \Big) \langle \Psi_\infty, S_v \Psi_\infty \rangle_D \dd v \Big| \le \frac{C}{a \bar a X} .
\]
Finally, we compare this integral with $\mathcal I(a)$. Their difference is bounded by
\[
\frac{C}{a} \int_0^X \frac vX e^{-v \sqrt{\bar a}/4} \dd v + \frac{C}{a} \int_X^\infty e^{-v \sqrt{\bar a}/4} \dd v \le \frac{16 C}{a \bar a X} + \frac{4C}{a \sqrt{\bar a}} e^{-X \sqrt{\bar a}/4} \le \frac{C}{a \bar a X},
\]
where we used $e^{-y} \le 1/y$ for $y > 0$ in the last step. This completes the proof.
\end{proof}

\section{The stationary pairing}\label{s:scales-pairing}

We now compute $\mathcal I(a)$. The computation is elementary once the stationary state is explicit, and we will need a Laplace transform of the product $I_0 K_0$.

\begin{lemma}\label{l:scales-bessel}
For $a > 0$,
\begin{equation}\label{e:scales-bessel}
I_0(\sqrt{8a}) K_0(\sqrt{8a}) = \int_0^\infty e^{-at} \frac{e^{-4/t} I_0(4/t)}{2t} \dd t .
\end{equation}
\end{lemma}

\begin{proof}
For $r, \rho \ge 0$, let
\[
\mathrm{Av}(r, \rho) = \frac{1}{2\pi} \int_0^{2\pi} K_0\big( \sqrt a \, |r e^{\iu \theta} - \rho| \big) \dd \theta ,
\]
which is the average of $K_0(\sqrt a |x - y|)$ over $x$ on the circle of radius $r$ centered at zero, for $|y| = \rho$. We first show that
\begin{equation}\label{e:scales-circle}
\mathrm{Av}(r, \rho) = I_0\big( \sqrt a \min(r, \rho) \big) K_0\big( \sqrt a \max(r, \rho) \big), \qquad r, \rho > 0 .
\end{equation}
Fix $\rho > 0$. For $y \in \R^2$, the function $x \mapsto K_0(\sqrt a |x - y|)$ is smooth on $\R^2 \setminus \{y\}$ and satisfies $\Delta u = a u$ there, by the modified Bessel equation \cite[(10.25.1)]{dlmf} in polar coordinates centered at $y$. Averaging over the rotations of $y$ about zero, we see that $\mathrm{Av}(\cdot, \rho)$ is smooth on $[0, \rho)$ and satisfies the radial equation
\[
\partial_r^2 \mathrm{Av}(r, \rho) + \frac1r \partial_r \mathrm{Av}(r, \rho) = a \, \mathrm{Av}(r, \rho), \qquad 0 < r < \rho .
\]
The solutions of this equation are the combinations of $I_0(\sqrt a r)$ and $K_0(\sqrt a r)$, and $K_0(\sqrt a r)$ is unbounded as $r \downarrow 0$ by \cite[(10.30.3)]{dlmf}. The function $\mathrm{Av}(\cdot, \rho)$ is continuous at $r = 0$, with $\mathrm{Av}(0, \rho) = K_0(\sqrt a \rho)$. With $I_0(0) = 1$, this gives \eqref{e:scales-circle} for $r < \rho$.

The identity $|r e^{\iu \theta} - \rho| = |\rho e^{\iu\theta} - r|$ shows that $\mathrm{Av}$ is symmetric, which implies \eqref{e:scales-circle} for $r > \rho$. It remains to treat $r = \rho$. For $r \ge \rho/2$, we have
\[
|r e^{\iu \theta} - \rho|^2 = (r - \rho)^2 + 2 r \rho (1 - \cos\theta) \ge \rho^2 (1 - \cos\theta),
\]
and $K_0(\sqrt a \rho (1 - \cos\theta)^{1/2})$ is integrable in $\theta$, since $K_0$ is decreasing and has a logarithmic singularity at zero. Dominated convergence shows that $\mathrm{Av}(\cdot, \rho)$ is continuous at $\rho$, and \eqref{e:scales-circle} follows for $r = \rho$.

We now take $r = \rho = \sqrt 8$. By \cite[(10.32.1)]{dlmf}, we have
\[
I_0(4/t) = \frac{1}{2\pi} \int_0^{2\pi} e^{(4/t) \cos\theta} \dd \theta, \qquad t > 0,
\]
and since $|\sqrt 8 e^{\iu\theta} - \sqrt 8|^2 = 16 (1 - \cos\theta)$, we obtain
\[
\frac{e^{-4/t} I_0(4/t)}{2t} = \frac{1}{2\pi} \int_0^{2\pi} \frac{1}{2t} \exp\Big( - \frac{|\sqrt 8 e^{\iu\theta} - \sqrt 8|^2}{4t} \Big) \dd \theta .
\]
For $R > 0$, the substitution $s = at$ and \cite[(10.32.10)]{dlmf} with order zero give
\[
\int_0^\infty e^{-at} \frac{1}{2t} e^{-R^2/(4t)} \dd t = \frac12 \int_0^\infty \exp\Big( -s - \frac{a R^2}{4s} \Big) \frac{\dd s}{s} = K_0(\sqrt a R) .
\]
Integrating over $t$, using Tonelli's theorem and \eqref{e:scales-circle}, we obtain \eqref{e:scales-bessel}.
\end{proof}

Recall the function $m_\infty(u) = e^{-2/|u|} I_0(2/|u|)$ of \zcref{t:crossover} (with $m_\infty(0) = 0$). By \cite[(10.32.1)]{dlmf},
\begin{equation}\label{e:scales-angular}
m_\infty(u) = \frac1\pi \int_0^\pi \exp\Big( -\frac{2(1 - \cos\theta)}{|u|} \Big) \dd \theta, \qquad u \neq 0 .
\end{equation}

\begin{lemma}\label{l:scales-pairing}
The following statements hold.
\begin{enumerate}[label=(\alph*)]
\item The function $m_\infty$ is even and continuous, $0 < m_\infty(u) < 1$ for $u \neq 0$, and $m_\infty(u)$ is strictly increasing in $|u|$. Moreover, $m_\infty(u) \to 1$ as $|u| \to \infty$,
\begin{equation}\label{e:scales-m-endpoints}
m_\infty(u) \sim \frac{|u|^{1/2}}{2\sqrt\pi} \quad (u \to 0), \qquad m_\infty(u) \le \min\Big( 1, \frac{\sqrt{\pi |u|}}{4} \Big) \quad (u \in \R) .
\end{equation}
\item For $a > 0$, with $\zeta_a = \sqrt{8a}$,
\begin{equation}\label{e:scales-pairing-explicit}
\begin{aligned}
\mathcal I(a) &= \frac{8}{\zeta_a} \big( I_0(\zeta_a) K_1(\zeta_a) - I_1(\zeta_a) K_0(\zeta_a) \big) \\
&= -2 \frac{\dd}{\dd a} \Big( I_0(\sqrt{8a}) K_0(\sqrt{8a}) \Big) = \int_\R e^{-2a|u|} m_\infty(u) \dd u .
\end{aligned}
\end{equation}
\item As $a \downarrow 0$, we have $a \mathcal I(a) \to 1$, and as $a \to \infty$, we have $a^{3/2} \mathcal I(a) \to 1/(4\sqrt 2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with (a). The integrand in \eqref{e:scales-angular} lies in $(0, 1)$ for $\theta \in (0, \pi]$ and is strictly increasing in $|u|$, which implies the first assertions, and the limit as $|u| \to \infty$ follows by dominated convergence. For the behavior at zero, we substitute $\theta = |u|^{1/2} v$, which gives
\[
m_\infty(u) = \frac{|u|^{1/2}}{\pi} \int_0^{\pi |u|^{-1/2}} \exp\Big( - \frac{2(1 - \cos(|u|^{1/2} v))}{|u|} \Big) \dd v .
\]
The inequality $1 - \cos\theta \ge 2\theta^2/\pi^2$ for $\theta \in [0, \pi]$ bounds the integrand by $e^{-4v^2/\pi^2}$, and the integrand tends to $e^{-v^2}$ as $u \to 0$. Dominated convergence and the integral $\int_0^\infty e^{-v^2} \dd v = \sqrt\pi/2$ give the asymptotic in \eqref{e:scales-m-endpoints}. The same bound implies that
\[
m_\infty(u) \le \frac{|u|^{1/2}}{\pi} \int_0^\infty e^{-4v^2/\pi^2} \dd v = \frac{\sqrt{\pi |u|}}{4},
\]
which completes the proof of (a).

We now prove (b). By \zcref{l:scales-state}(a), the function $\mathfrak u_a$ is smooth and bounded, $(\Delta_D - ad) \mathfrak u_a = -\Psi^{1, a}_\infty$, and $\nabla_D \mathfrak u_a$ is bounded, by the argument in the proof of \zcref{l:scales-state}(b). Applying \zcref{l:met-duhamel} with $X = 1$, $z = a$, and the time-independent function $u = \mathfrak u_a$, we obtain
\[
\mathfrak u_a = e^{t(\Delta_D - ad)} \mathfrak u_a + \int_0^t e^{v(\Delta_D - ad)} \Psi^{1, a}_\infty \dd v, \qquad t \ge 0 .
\]
The function $\mathfrak u_a$ belongs to $L^2(D)$, since $K_0$ decays exponentially by \cite[(10.40.2)]{dlmf} and $p_a \ge 2 \sqrt{aB}$. We pair this identity with $\Psi^{1, a}_\infty$ and let $t \to \infty$. The contribution of the first term on the right tends to zero by \eqref{e:scales-gap}, and that of the second tends to $\mathcal I(a)$ by monotone convergence. We conclude that
\[
\mathcal I(a) = \langle \Psi^{1, a}_\infty, \mathfrak u_a \rangle_D .
\]

We change variables to $(p, q) = (p_a, q_a)$, which range over $p \ge \zeta_a$ and $0 \le q \le \zeta_a$, with $\dd B \dd F = pq \dd p \dd q/(4a^2)$. This gives
\[
\mathcal I(a) = \frac{1}{2a^2} \bigg( \int_{\zeta_a}^\infty p^2 K_0 K_1 \dd p \int_0^{\zeta_a} q I_0^2 \dd q + \int_{\zeta_a}^\infty p K_0^2 \dd p \int_0^{\zeta_a} q^2 I_0 I_1 \dd q \bigg),
\]
where the arguments of $K_0$, $K_1$ are $p$ and those of $I_0$, $I_1$ are $q$. Using $K_0' = -K_1$ and $I_0' = I_1$, we integrate by parts in the mixed integrals, which gives
\[
\int_{\zeta_a}^\infty p^2 K_0 K_1 \dd p = \frac{\zeta_a^2}{2} K_0(\zeta_a)^2 + \int_{\zeta_a}^\infty p K_0^2 \dd p, \qquad \int_0^{\zeta_a} q^2 I_0 I_1 \dd q = \frac{\zeta_a^2}{2} I_0(\zeta_a)^2 - \int_0^{\zeta_a} q I_0^2 \dd q .
\]
We also use
\[
\int_{\zeta_a}^\infty p K_0(p)^2 \dd p = \frac{\zeta_a^2}{2} \big( K_1(\zeta_a)^2 - K_0(\zeta_a)^2 \big), \qquad \int_0^{\zeta_a} q I_0(q)^2 \dd q = \frac{\zeta_a^2}{2} \big( I_0(\zeta_a)^2 - I_1(\zeta_a)^2 \big),
\]
which follow by differentiation in $\zeta_a$ from the derivative formulas \cite[(10.29.2), (10.29.3)]{dlmf}. Inserting these four identities and using $\zeta_a^4 = 64 a^2$, we obtain
\[
\mathcal I(a) = \frac{\zeta_a^4}{8 a^2} \Big( K_0^2 \big( I_0^2 - I_1^2 \big) + I_0^2 \big( K_1^2 - K_0^2 \big) \Big)(\zeta_a) = 8 \Big( (I_0 K_1)^2 - (I_1 K_0)^2 \Big)(\zeta_a) .
\]
By the Wronskian \cite[(10.28.2)]{dlmf}, $I_0 K_1 + I_1 K_0 = 1/\zeta_a$, and the first identity in \eqref{e:scales-pairing-explicit} follows. The second follows from $\dd \zeta_a/\dd a = 4/\zeta_a$ and $(I_0 K_0)' = I_1 K_0 - I_0 K_1$.

For the third identity, we differentiate the identity of \zcref{l:scales-bessel} in $a$. This is justified by dominated convergence, since the integrand of \eqref{e:scales-bessel} can be written as $e^{-at} m_\infty(t/2)/(2t)$ and $m_\infty \le 1$. We obtain
\[
-2 \frac{\dd}{\dd a} \Big( I_0(\sqrt{8a}) K_0(\sqrt{8a}) \Big) = \int_0^\infty e^{-at} m_\infty(t/2) \dd t = \int_\R e^{-2a|u|} m_\infty(u) \dd u ,
\]
where we substituted $t = 2|u|$ and used that $m_\infty$ is even.

For (c), we substitute $u = v/a$ in the last expression in \eqref{e:scales-pairing-explicit}, which gives
\[
a \mathcal I(a) = \int_\R e^{-2|v|} m_\infty(v/a) \dd v, \qquad a^{3/2} \mathcal I(a) = \int_\R e^{-2|v|} \sqrt a \, m_\infty(v/a) \dd v .
\]
As $a \downarrow 0$, we find the limit $\int e^{-2|v|} \dd v = 1$ by dominated convergence with $m_\infty \le 1$. As $a \to \infty$, dominated convergence with the bound $\sqrt a \, m_\infty(v/a) \le \sqrt{\pi |v|}/4$ of \eqref{e:scales-m-endpoints} gives the limit
\[
\frac{1}{2\sqrt\pi} \int_\R e^{-2|v|} |v|^{1/2} \dd v = \frac{1}{2\sqrt\pi} \cdot \frac{2 \Gamma(3/2)}{2^{3/2}} = \frac{1}{4\sqrt 2} .
\]
This completes the proof.
\end{proof}

\begin{remark}\label{r:scales-physics}
The stationary pairing and its inverse Laplace transform $m_\infty$ appear in the physics literature on long wires in the unitary class. We begin with the integrand of \eqref{e:scales-pairing}. In the notation of Ivanov, Ostrovsky, and Skvortsov \cite{ivanov2009correlations}, where $2\tilde H = ad - \Delta_D$ with $a = 2\Omega$, the integrand in \eqref{e:scales-pairing} at $v = t$ is the bilinear expression $\langle \Psi_0 | e^{-2\tilde H t} | \Psi_0 \rangle$ of \cite[(16)]{ivanov2009correlations}, which enters their formula for the local density of states correlation at two points of an infinite wire at distance $t$, in units of the localization length. In \cite[(16)--(22)]{micklitz2016spectral}, Micklitz computed the correlation of levels in a long wire from the zero mode and from the solution of the transfer-matrix equation with the zero mode as its source. The stationary pairing corresponds to the integral of the bilinear expression over the distance, and he evaluated it in closed form.

We now compare the closed forms precisely. Micklitz \cite[(8)--(9)]{micklitz2016spectral} and Marinho and Micklitz \cite[(12)--(13)]{marinho2018spectral} computed the connected correlation function $K$ of the density of states at a separation $\omega$ of energies, for a wire whose length $L$ is large compared with its localization length $\xi$. We use the localization length $\xi$ and the level spacing $\Delta_\xi$ of a localization volume as defined in \cite[after (2)]{micklitz2016spectral}, we let $\Delta$ denote the mean level spacing, and we set
\[
\frac L\xi = X, \qquad \Delta_\xi = \frac{X \Delta}{2\pi}, \qquad s = \frac \omega\Delta .
\]
This is the identification $g_{\rm KM} = 1/(2\pi X)$ of \zcref{r:met-km}, since in these conventions the conductance $g_{\rm KM}$ of \cite{kravtsov1994level}, the ratio of the Thouless energy to $\Delta$, equals $\xi/(2\pi L)$. The localization length and the level spacing in \cite{marinho2018spectral} are those of the orthogonal class, and they correspond to $\xi/2$ and $4\Delta_\xi$ in our notation \cite[notes 31 and 43]{marinho2018spectral}. With $a = -\iu \pi s/X$, the arguments of the Bessel functions in both formulas are $\sqrt{8a}$, and the first identity in \eqref{e:scales-pairing-explicit} shows that the formula of \cite[(12)--(13)]{marinho2018spectral} for the unitary class is
\begin{equation}\label{e:scales-physics}
K = \frac1X \Re \mathcal I\Big( -\frac{\iu \pi s}{X} \Big),
\end{equation}
where $\mathcal I$ is continued to $\{\Re a \ge 0, \ a \neq 0\}$ by its closed form. The formula of \cite[(8)--(9)]{micklitz2016spectral} is twice the right side of \eqref{e:scales-physics}, and \cite[note 34]{marinho2018spectral} records the correction of a factor $4$ in \cite{micklitz2016spectral}, in the relation between the zero mode and the generating function.

In our setting, \eqref{e:scales-physics} arises as follows. Formally, \eqref{e:intro-pair-transform} at $\eps = 0$ identifies the density of $\nu_X - \dd s$ at $s \neq 0$ with $\Re I_X(-\iu \pi s)$, and \zcref{p:scales-scalar}(c) gives $I_X(z) \approx X^{-1} \mathcal I(z/X)$ for large $X$. The right side of \eqref{e:scales-physics} is therefore the pair function of $\Xi_X$ on the scale $X$ that our results suggest, although we do not prove a pointwise statement of this kind. As $s/X \to \infty$, the asymptotic expansions \cite[(10.40.1), (10.40.2)]{dlmf} give $\mathcal I(a) \sim a^{-3/2}/(4\sqrt 2)$ also for $a$ on the imaginary axis, and the right side of \eqref{e:scales-physics} behaves like $-X^{1/2} s^{-3/2}/(8 \pi^{3/2})$. This is the regime of \zcref{t:largecov}, whose constant agrees with the law of Altshuler and Shklovskii (see the discussion after \zcref{t:largecov}).

By \zcref{l:scales-pairing}(b), the function $m_\infty$ is the inverse Laplace transform of $\mathcal I$. In the physics literature, $m_\infty$ is computed in \cite[(12)--(13)]{micklitz2014strong}, as the forward-scattering contrast discussed after \zcref{t:crossover}, and in \cite[(19)]{marinho2018spectral}, as a form factor, where $u$ is the time in units of the Heisenberg time $1/\Delta_\xi$ of a localization volume. At finite $X$, the corresponding object is the correlation function of the density of states of a wire of finite length. Altland and Fuchs \cite{altland1995spectral} computed it in the supersymmetric $\sigma$-model for practically all lengths and energy separations, from numerical solutions of the transfer-matrix equations according to \cite[Section~V]{micklitz2016spectral}, and Micklitz \cite[(25)--(26)]{micklitz2016spectral} gives a closed formula for separations large compared with $\Delta_\xi$ at every ratio $L/\xi$.
\end{remark}

We now collect the consequences of \zcref{l:scales-approx} and \zcref{l:scales-pairing} for the function $I_X$.

\begin{proposition}\label{p:scales-scalar}
The following statements hold.
\begin{enumerate}[label=(\alph*)]
\item As $X \to \infty$, $I_X(z) \to 1/z$ locally uniformly in $\Re z > 0$.
\item For fixed $X > 0$, as $z \to \infty$ along the positive axis,
\begin{equation}\label{e:scales-large-damping}
I_X(z) = \frac{\sqrt X}{4 \sqrt 2 \, z^{3/2}} \big( 1 + o(1) \big) .
\end{equation}
\item For fixed $a > 0$, $X I_X(Xa) \to \mathcal I(a)$ as $X \to \infty$. Moreover, $X I_X(Xa) \le C/a$ for all $X \ge 3$ and $a > 0$, with an absolute constant $C$.
\end{enumerate}
\end{proposition}

\begin{proof}
We begin with (a), first for $z$ in a compact interval $[z_0, z_1] \subset (0, \infty)$. For $X \ge \max(z_1, 3)$, we apply \zcref{l:scales-approx} with $a = z/X \le 1$, for which $\bar a = 1$, and we find
\[
I_X(z) = \frac1X \mathcal I\Big( \frac zX \Big) + O\Big( \frac{1}{zX} \Big) = \frac1z \Big( \frac zX \, \mathcal I\Big( \frac zX \Big) \Big) + O\Big( \frac{1}{zX} \Big) .
\]
The right side tends to $1/z$ uniformly for $z \in [z_0, z_1]$, by \zcref{l:scales-pairing}(c).

We now treat complex $z$. For $\Re z \ge \alpha > 0$, \eqref{e:scales-laplace} implies that
\[
|I_X(z)| \le I_X(\Re z) \le I_X(\alpha),
\]
and the right side is bounded for large $X$ by what we just proved. The functions $I_X$ are therefore locally bounded on the half-plane, uniformly for large $X$. By Montel's theorem, every sequence $X_n \to \infty$ has a subsequence along which $I_{X_n}$ converges locally uniformly to a holomorphic function, which equals $1/z$ on the positive axis. The identity theorem shows that this limit coincides with $1/z$ on the whole half-plane. This proves (a).

For (b), let $a = z/X$. When $z \ge X$, we have $\bar a = a$ and $X \sqrt{\bar a} = \sqrt{Xz}$, which is at least three for large $z$. Applying \zcref{l:scales-approx}, we find
\[
I_X(z) = \frac1X \mathcal I\Big( \frac zX \Big) + O\Big( \frac{1}{a^2 X^2} \Big) = \frac1X \mathcal I\Big( \frac zX \Big) + O(z^{-2}),
\]
and \zcref{l:scales-pairing}(c) gives $X^{-1} \mathcal I(z/X) \sim X^{-1} (4\sqrt 2)^{-1} (X/z)^{3/2}$, which is \eqref{e:scales-large-damping}.

The first assertion of (c) is \zcref{l:scales-approx} with $a$ fixed, and the second is \zcref{l:scales-bounds}(d).
\end{proof}

\section{The endpoints}\label{s:scales-endpoints}

We now prove the rows of \zcref{p:endpoints} for the pair measure, the number variance, and the kernel. The rows for the law of $\mu_X$ and for the eigenvector correlation are \zcref{p:coarse-endpoints}.

\begin{proof}[Proof of the rows of \zcref{p:endpoints} for $\nu_X$, $\Sigma_X^2$, and $K_X$]
We begin with the pair measure. By \eqref{e:scales-translation-bound}, the measures $\nu_X$ have unit-interval masses bounded by $C_\nu$ for all $X > 0$. As $X \downarrow 0$, \zcref{p:metallic} implies that $I_X \to I_{\GUE}$ pointwise in $\Re z > 0$. Using \eqref{e:intro-pair-transform} and \eqref{e:scales-gue}, we find
\[
(P_\eps * \nu_X)(v) \longrightarrow 1 + \Re I_{\GUE}(\pi\eps - \iu\pi v) - P_\eps(v) = (P_\eps * \nu_{\GUE})(v), \qquad \eps > 0, \ v \in \R .
\]
By \zcref{l:tools-poisson}(d), applied along every sequence $X_n \downarrow 0$, the measures $\nu_{X_n}$ converge vaguely to a translation-bounded measure $\nu$ with $P_\eps * \nu = P_\eps * \nu_{\GUE}$ for all $\eps > 0$, and \zcref{l:tools-poisson}(b) gives $\nu = \nu_{\GUE}$.

As $X \to \infty$, \zcref{p:scales-scalar}(a) implies that $I_X(z) \to 1/z$. Using $\Re (\pi \eps - \iu \pi v)^{-1} = P_\eps(v)$, we see that the right side of \eqref{e:intro-pair-transform} tends to one (the Poisson transform of the Lebesgue measure), and the same argument gives $\nu_X \to \dd s$ vaguely.

For the number variance, we note that $s \mapsto (L - |s|)_+$ is continuous with compact support, and $\int (L - |s|)_+ \dd s = L^2$. By \eqref{e:intro-variance} and the vague convergence just proved, $\Sigma_X^2(L)$ tends to
\[
L + L^2 - 2 \int_0^L (L - s) \Big( \frac{\sin \pi s}{\pi s} \Big)^2 \dd s - L^2 = \Sigma^2_{\GUE}(L)
\]
as $X \downarrow 0$, and to $L + L^2 - L^2 = L$ as $X \to \infty$.

For the kernel, \zcref{c:met-kernel} implies that
\[
\frac12 K_X(x, y; z) \longrightarrow \frac{1 - e^{-2z}}{2 z^2} = I_{\GUE}(z) \qquad (X \downarrow 0),
\]
uniformly for $z$ in compact subsets of $\{\Re z > 0\}$.

We now consider the limit $X \to \infty$. Let $\mathcal K$ be such a compact set, and let $\alpha > 0$ and $\alpha' < \infty$ be the minimum and the maximum of $\Re z$ over $\mathcal K$. By \zcref{r:intro-singlet} and \eqref{e:met-fk-domination}, we have $|K_X(x, y; z)| \le K_X(x, y; \Re z)$. Using \eqref{e:scales-scaling} with $a = \Re z/X$ and \eqref{e:scales-kernel-bound} with $s = Xx$, $v = X(y - x)$, and $t = X(1 - y)$, we obtain for $X \ge \max(\alpha', 3)$, so that $a \le 1$,
\[
|K_X(x, y; z)| \le \big\langle \Psi^{1, a}_{Xx}, e^{X(y - x)(\Delta_D - ad)} \Psi^{1, a}_{X(1 - y)} \big\rangle_D \le \frac{C X}{\alpha} e^{-X(y - x)/4},
\]
which tends to zero uniformly for $z \in \mathcal K$.
\end{proof}

The decay of the bound on $K_X$ is not uniform as $y - x \downarrow 0$; this is why the last two rows of \zcref{p:endpoints} concern fixed separated sites.

\section{Large-scale covariance}\label{s:scales-largecov}

We now prove \zcref{t:largecov}. For $X > 0$ and $L > 0$, we define $m_{X, L}$ as the image of $L^{3/2} m_X$ under $k \mapsto Lk$.

\begin{proof}[Proof of \zcref{t:largecov}]
Fix $X > 0$, and let $f$ and $g$ be as in the statement. With $\hat f_L(k) = L \hat f(Lk)$, \eqref{e:scales-cov-fourier} gives
\begin{equation}\label{e:scales-largecov-exact}
\Cov\big( \Xi_X(f_L), \Xi_X(g_L) \big) = L^2 \int_\R \hat f(Lk) \overline{\hat g(Lk)} \, m_X(\dd k) = \sqrt L \int_\R \hat f(u) \overline{\hat g(u)} \, m_{X, L}(\dd u) .
\end{equation}
We apply \zcref{l:scales-filter} to the measures $m_{X, L}$ along an arbitrary sequence $L \to \infty$, with $\beta = 3/2$. By \eqref{e:scales-laplace}, their Laplace transforms are
\[
\int_\R e^{-2a|u|} m_{X, L}(\dd u) = L^{3/2} I_X(aL), \qquad a > 0 .
\]
\zcref[S]{p:scales-scalar}(b) shows that these converge to $\sqrt X/(4\sqrt 2 a^{3/2})$.

We next verify the growth bound of \zcref{l:scales-filter}. Summing the integrand of \eqref{e:scales-laplace} over unit intervals and using the translation bound of $m_X$ in \zcref{l:scales-fourier}, we find $I_X(s) \le C_X s^{-1}$ for $0 < s \le 1$. By \eqref{e:scales-large-damping} and the continuity of $I_X$ on $[1, \infty)$, we have $I_X(s) \le C_X s^{-3/2}$ for $s \ge 1$. For $L \ge 1$ and $a > 0$, these two bounds give
\[
L^{3/2} I_X(aL) \le
\begin{cases}
C_X L^{1/2} a^{-1} \le C_X a^{-3/2} & \text{if } aL \le 1, \\
C_X a^{-3/2} & \text{if } aL \ge 1 .
\end{cases}
\]
The even measure $\sqrt X |u|^{1/2} \dd u/(2\sqrt\pi)$ has the Laplace transform $\sqrt X/(4\sqrt 2 a^{3/2})$, since
\[
\int_\R e^{-2a|u|} \frac{\sqrt X |u|^{1/2}}{2\sqrt\pi} \dd u = \frac{\sqrt X}{\sqrt\pi} \cdot \frac{\Gamma(3/2)}{(2a)^{3/2}} = \frac{\sqrt X}{4 \sqrt 2 \, a^{3/2}} .
\]
The uniqueness in \zcref{l:scales-filter}(a) shows that $m_{X, L}$ converges vaguely to this measure.

If $f$ is of bounded variation with compact support, then $f$ is bounded and integrable, and an integration by parts in the Stieltjes sense gives
\begin{equation}\label{e:scales-bv-fourier}
|\hat f(u)| \le \min\Big( \|f\|_{L^1}, \frac{\operatorname{TV}(f)}{2\pi |u|} \Big), \qquad u \neq 0,
\end{equation}
where $\operatorname{TV}(f)$ is the total variation of $f$ on $\R$. Schwartz functions satisfy $|\hat f(u)| \le C (1 + u^2)^{-1}$. Therefore the function $\Phi = \hat f \overline{\hat g}$ is continuous, and there exists $A > 0$ such that $|\Phi(u)| \le A \min(1, u^{-2})$ for all $u \neq 0$. \zcref[S]{l:scales-filter}(b) and \eqref{e:scales-largecov-exact} give
\[
\frac{\Cov\big( \Xi_X(f_L), \Xi_X(g_L) \big)}{\sqrt{XL}} \longrightarrow \frac{1}{2\sqrt\pi} \int_\R |u|^{1/2} \hat f(u) \overline{\hat g(u)} \dd u = \frac{1}{2\sqrt\pi} \langle f, g \rangle_{\dot H^{1/4}},
\]
which is the first limit in \eqref{e:intro-largecov}, and the bound on $\Phi$ shows that this integral converges absolutely.

We next prove the second expression in \eqref{e:intro-largecov}. For $c > 0$, an integration by parts and the integral $\int_0^\infty x^{-1/2} \sin x \dd x = \sqrt{\pi/2}$ give
\[
\int_0^\infty \frac{1 - \cos(c y)}{y^{3/2}} \dd y = \sqrt c \int_0^\infty \frac{1 - \cos x}{x^{3/2}} \dd x = 2 \sqrt c \int_0^\infty \frac{\sin x}{x^{1/2}} \dd x = \sqrt{2\pi c} .
\]
Taking $c = 2\pi |u|$, we find
\begin{equation}\label{e:scales-fractional}
\int_\R \big| e^{2\pi \iu u y} - 1 \big|^2 \frac{\dd y}{|y|^{3/2}} = 2 \int_\R \big( 1 - \cos(2\pi u y) \big) \frac{\dd y}{|y|^{3/2}} = 8 \pi |u|^{1/2}, \qquad u \in \R .
\end{equation}
By the Plancherel theorem and Tonelli's theorem,
\[
\int_\R \int_\R \frac{|f(s) - f(s')|^2}{|s - s'|^{3/2}} \dd s \dd s' = \int_\R \frac{\|f(\cdot + y) - f\|_{L^2}^2}{|y|^{3/2}} \dd y = 8\pi \int_\R |u|^{1/2} |\hat f(u)|^2 \dd u,
\]
which is finite. Both sides are Hermitian forms in $f$, and polarization gives the identity for $f \neq g$, and the Cauchy--Schwarz inequality shows that the double integral in \eqref{e:intro-largecov} converges absolutely. Dividing by $16 \pi^{3/2}$, we arrive at the second expression in \eqref{e:intro-largecov}.

Finally, $\Sigma_X^2(L) = \Var \Xi_X(f_L)$ for $f = \1_{[0, 1]}$, and for this function the double integral equals
\begin{align*}
2 \int_0^1 \Big( \int_{-\infty}^0 (x - y)^{-3/2} \dd y + \int_1^\infty (y - x)^{-3/2} \dd y \Big) \dd x &= 2 \int_0^1 \big( 2 x^{-1/2} + 2 (1 - x)^{-1/2} \big) \dd x \\
&= 16 .
\end{align*}
Inserting this value into the second expression in \eqref{e:intro-largecov}, we find
\[
\frac{\Sigma_X^2(L)}{\sqrt{XL}} \longrightarrow \frac{16}{16 \pi^{3/2}} = \frac{1}{\pi^{3/2}} .
\]
\end{proof}

\section{The crossover}\label{s:scales-crossover}

We now prove \zcref{t:crossover}. For $X > 0$, we define $\bar m_X$ as the image of $X m_X$ under $k \mapsto Xk$. The next proposition describes the covariance of linear statistics on the scale $X$; it shows that $m_\infty$ is the limit of the Bartlett spectra $m_X$ in the scaling of \zcref{t:crossover}.

\begin{proposition}\label{p:scales-wire}
As $X \to \infty$, the measures $\bar m_X$ converge vaguely to $m_\infty(u) \dd u$. Moreover, for compactly supported functions $f$ and $g$ of bounded variation, or Schwartz functions,
\begin{equation}\label{e:scales-wire}
\frac1X \Cov\big( \Xi_X(f_X), \Xi_X(g_X) \big) \longrightarrow \int_\R m_\infty(u) \hat f(u) \overline{\hat g(u)} \dd u .
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{e:scales-laplace}, the Laplace transforms of $\bar m_X$ are
\[
\int_\R e^{-2a|u|} \bar m_X(\dd u) = X I_X(Xa), \qquad a > 0 .
\]
\zcref[S]{p:scales-scalar}(c) shows that they converge to $\mathcal I(a)$, and they are bounded by $C/a$ for $X \ge 3$. \zcref[S]{l:scales-pairing}(b) shows that $\mathcal I$ is the Laplace transform of the even measure $m_\infty(u) \dd u$. Applying \zcref{l:scales-filter}(a) with $\beta = 1$ along every sequence $X \to \infty$, we obtain the vague convergence. As in \eqref{e:scales-largecov-exact}, \eqref{e:scales-cov-fourier} gives
\[
\frac1X \Cov\big( \Xi_X(f_X), \Xi_X(g_X) \big) = X \int_\R \hat f(Xk) \overline{\hat g(Xk)} \, m_X(\dd k) = \int_\R \hat f(u) \overline{\hat g(u)} \, \bar m_X(\dd u),
\]
and \zcref{l:scales-filter}(b), applied with $\Phi = \hat f \overline{\hat g}$ and the bound $|\Phi(u)| \le A \min(1, u^{-2})$ from the proof of \zcref{t:largecov}, gives \eqref{e:scales-wire}.
\end{proof}

\begin{proof}[Proof of \zcref{t:crossover}]
For $\ell \ge 0$, we let
\[
\Phi_\ell(u) = \Big( \frac{\sin \pi \ell u}{\pi u} \Big)^2, \quad u \neq 0, \qquad \Phi_\ell(0) = \ell^2,
\]
so that $\Phi_\ell = |\hat f|^2$ for $f = \1_{[0, \ell]}$. By \eqref{e:scales-variance-fourier} with $L = X\ell$, we have
\[
\frac{\Sigma_X^2(X\ell)}{X} = \int_\R \Phi_\ell \dd \bar m_X .
\]
Let $\ell_0 > 0$. The function $(u, \ell) \mapsto \Phi_\ell(u)$ is continuous on $\R \times [0, \ell_0]$, and $\Phi_\ell(u) \le \max(\ell_0^2, \pi^{-2}) \min(1, u^{-2})$. \zcref[S]{p:scales-wire} and \zcref{l:scales-filter}(c) give $\Sigma_X^2(X\ell)/X \to V(\ell)$ uniformly for $\ell \in [0, \ell_0]$, and the same lemma shows that $V$ is continuous, with $V(0) = 0$.

We now prove the properties of $V$. The substitution $v = \ell u$ gives
\begin{equation}\label{e:scales-V-ratio}
\frac{V(\ell)}{\ell} = \int_\R m_\infty(v/\ell) \Big( \frac{\sin \pi v}{\pi v} \Big)^2 \dd v, \qquad \ell > 0 .
\end{equation}
By \zcref{l:scales-pairing}(a), the function $\ell \mapsto m_\infty(v/\ell)$ is strictly decreasing for $v \neq 0$, with values in $(0, 1)$. It follows from \eqref{e:scales-V-ratio} that $V(\ell)/\ell$ is strictly decreasing in $\ell > 0$, and that
\[
0 < V(\ell) < \ell \int_\R \Big( \frac{\sin \pi v}{\pi v} \Big)^2 \dd v = \ell .
\]
As $\ell \downarrow 0$, we have $m_\infty(v/\ell) \to 1$ for $v \neq 0$, and dominated convergence gives $V(\ell)/\ell \to 1$. As $\ell \to \infty$, the bound $\sqrt\ell \, m_\infty(v/\ell) \le \sqrt{\pi |v|}/4$ of \eqref{e:scales-m-endpoints} and the asymptotic there give, by dominated convergence,
\[
\frac{V(\ell)}{\sqrt \ell} = \int_\R \sqrt \ell \, m_\infty(v/\ell) \Big( \frac{\sin \pi v}{\pi v} \Big)^2 \dd v \longrightarrow \frac{1}{2\sqrt\pi} \int_\R |v|^{1/2} \Big( \frac{\sin \pi v}{\pi v} \Big)^2 \dd v = \frac{1}{\pi^{3/2}} .
\]
In the last step, we used $(\sin \pi v)^2 = (1 - \cos 2\pi v)/2$ and \eqref{e:scales-fractional} with $u = 1$, which give
\[
\int_\R |v|^{1/2} \Big( \frac{\sin \pi v}{\pi v} \Big)^2 \dd v = \frac{1}{2\pi^2} \int_\R \frac{1 - \cos 2\pi v}{|v|^{3/2}} \dd v = \frac{2}{\pi} .
\]
This completes the proof.
\end{proof}

\part{From the matrices to the sigma model}
\chapter{A priori bounds on transfer chains}\label{s:hist}

Part IV proves \zcref{t:interface}, which is the only result of Part IV that Part III uses. The proof compares the exact transfer chain of \zcref{s:rep} with the continuum semigroup of the sigma model of \zcref{s:sigma}. Recall from \zcref{p:rep-exact} that the source ratio $T_N^{(k)}$ is, up to an explicit prefactor, the pairing of two endpoints with a power of the transfer operator $T_\Gamma$, which acts on superfunctions on the Sch\"afer--Wegner cycle. In this section we prove a priori bounds on the partial chains $T_\Gamma^j 1$. \zcref{s:tube} introduces the normal tube around the saddle manifold and the normal oscillator, and \zcref{s:stab} proves that the transfer kernel is stable on this tube. In \zcref{s:cons} we prove that the transfer operator agrees with the continuum generator to first order on the invariant normal line, and in \zcref{s:end} we attach the endpoints of the chain to the tube. Finally, \zcref{s:assembly} combines these results into the proof of \zcref{t:interface}. The heuristics behind this strategy are explained in \zcref{s:overview}.

The main result of this section is \zcref{t:hist-bound}. It states that the partial chains $T_\Gamma^j 1$, for $1 \le j \le N$, and their versions with finitely many local source derivatives, have norm $e^{o(W)}$ in a space with a negative polynomial weight. We now explain why a bound of this order is needed. In \zcref{s:assembly}, the physical chain is compared with a chain on the normal tube. Every local error in this comparison is of order $e^{-\gamma W}$ for some $\gamma > 0$, and the telescoping identity of \zcref{l:asm-telescope} pairs it with a partial chain. The errors are therefore harmless only if the partial chains are of size $e^{o(W)}$. One step satisfies the trivial bound $\|T_\Gamma\| \le e^{C/W}$, by \zcref{l:end-kinetic,l:end-onsite}. Over the $N \asymp W^2$ steps of the chain, this bound grows to $e^{C W}$, which is of the same exponential order as the error.

We obtain the bound $e^{o(W)}$ from two estimates of a different nature. Away from the saddle manifold, one step of the chain contracts the norm by a factor $e^{-c (\log W)^2/W}$, by the onsite bound \zcref{l:end-onsite}. Near the saddle manifold, on cores of radius $h \log W$, we use the anchored identity of \zcref{p:rep-anchored}. It writes a partial chain at a point of the cycle as the expectation, over a Gaussian band matrix, of a ratio of a fermionic and a bosonic determinant. We compare the two determinants by Hua's determinant inequality, and we take the expectation by spectral averaging over the diagonal entries of the matrix, in the form of Minami's estimate due to Graf and Vaghi. These tools yield a bound $e^{C \sqrt W (\log W)^2}$ on the cores, and a recurrence combines the two estimates. Since the fermionic determinants can vanish, we only bound them from above and never divide by them.

In \zcref{s:hist-setting} we fix the coordinates on the cycle and the weighted spaces, and in \zcref{s:hist-det} we prove the determinant inequalities. \zcref{s:hist-step} contains the two bounds for one step on the cycle, the kinetic bound \zcref{l:end-kinetic} and the onsite bound \zcref{l:end-onsite}. \zcref{s:hist-averaging,s:hist-coefficients} contain the spectral averaging and the coefficient bounds that we use on the cores, and \zcref{s:hist-bound} proves \zcref{t:hist-bound}.

\section{Setting}\label{s:hist-setting}

Throughout Part IV, the rank $k \ge 1$ is fixed, and we write
\begin{equation}\label{e:hist-scales}
 h = W^{-1/2}, \qquad \delta_W = W^{-2} = h^4, \qquad \tau_{\rm phys} = (2W^2)^{-1}, \qquad r_W = h \log W.
\end{equation}
In this section we assume that $|E| \le 1/2$, so that $|\kappa_E| \le 1/4$ and $s_E \ge \sqrt{15}/4$, and we abbreviate $\kappa = \kappa_E$ and $s = s_E$. Let $\| \cdot \|$ denote the operator norm of a matrix and $\| \cdot \|_{\rm HS}$ its Hilbert--Schmidt norm. In \zcref{s:hist-step}, and only there, we use instead the convention of \zcref{s:rep}, in which $\| \cdot \|$ denotes the Hilbert--Schmidt norm and $\| \cdot \|_{\rm op}$ the operator norm. Constants $C, c > 0$ may depend on $k$ and on the parameters fixed in the statements, but not on $N$, $W$, $E$, $\eta$, the point of the cycle, or the positions of the marks defined below. Their values may change from line to line.

\paragraph{The cycle and its coordinates.}
Recall the Sch\"afer--Wegner cycle $\mathcal S$ and its coordinates $(P, X, M)$ from \zcref{d:rep-cycle}. We set $P_0 = P - \kappa \Id$, so that the BB and FF blocks of a point $S \in \mathcal S$ are
\begin{equation}\label{e:hist-blocks}
 S_{BB} = \kappa \Id + P_0 - \iu s \Lambda_B \mathsf g^2, \qquad S_{FF} = \kappa \Id + \iu M,
\end{equation}
where $\mathsf g = \mathsf g_X$ is the positive definite matrix of \eqref{e:rep-f0}, which we call the \emph{boost} of $S$. The odd blocks $S_{BF}$ and $S_{FB}$ of $S$ have free odd generators as entries. Recall from \zcref{l:rep-cycle}(a) that $\mathsf g \Lambda_B \mathsf g = \Lambda_B$ and $\det \mathsf g = 1$. We let $v_{\mathcal S} = 1 + \Tr f_0(X)$ denote the \emph{orbit height} of $S$. It is the counterpart on $\mathcal S$ of the weight $v$ of \eqref{e:sigma-weight}: at the point of $\mathcal S$ with $P = \kappa \Id$, \zcref{l:rep-kick} gives $v_{\mathcal S} = 1 + 2s(v(Q_X) - 1)$, with $Q_X$ as in \zcref{l:rep-cycle}\ref{i:rep-cycle-saddle}. Since $\|X\| \le \|f_0(X)\| \le \Tr f_0(X)$ and $\Lambda_B \mathsf g^2 \Lambda_B = \mathsf g^{-2}$, we have
\begin{equation}\label{e:hist-boost-props}
 \|\mathsf g^2\| = \|\mathsf g^{-2}\| \le 2 s^{-1} v_{\mathcal S} \le 3 v_{\mathcal S}, \qquad \Tr \mathsf g^2 = s^{-1} \Tr f_0(X) = s^{-1}(v_{\mathcal S} - 1),
\end{equation}
where we used $\Tr X = 0$ in the second identity.

We define the \emph{transported odd coordinates} of $S$ to be the entries of the $2k \times 2k$ matrices
\begin{equation}\label{e:hist-transported}
 O_1 = \mathsf g^{-1} \Lambda_B S_{BF}, \qquad O_2 = S_{FB} \, \mathsf g^{-1}.
\end{equation}
At each point of the underlying manifold of $\mathcal S$, these $8k^2$ entries are odd generators, obtained from the entries of $S_{BF}$ and $S_{FB}$ by an invertible linear map, and we call them the \emph{transported odd frame}. For a superfunction $f$ on $\mathcal S$, let $|f|_{1; h}$ and $|f|_{2; h}$ denote the coefficient norms of \zcref{d:grass-norm} with the weight $h$, taken at each point of the body in the monomials of the transported odd coordinates. For a matrix with such entries, $\| \cdot \|_{1; h}$ is the matrix norm of \zcref{d:grass-norm}.

\paragraph{Weighted spaces.}
We parametrize the underlying manifold of $\mathcal S$ by $(P_0, X, M)$, and we let $\dd P_0 \dd X \dd M$ denote Lebesgue measure in these coordinates, with the Hilbert--Schmidt metric. For $p \in \R$, we define $\mathcal H_p(\mathcal S)$ to be the space of superfunctions $f$ on $\mathcal S$ with measurable coefficients such that
\begin{equation}\label{e:hist-Hp}
 \|f\|_{\mathcal H_p(\mathcal S)}^2 = \int v_{\mathcal S}^{2p} \, |f|_{2; h}^2 \dd P_0 \dd X \dd M < \infty.
\end{equation}
By \zcref{l:grass-norm}(a), we have $|a f|_{2; h} \le |a|_{1; h} |f|_{2; h}$, and therefore multiplication by a superfunction $a$ has norm at most $\sup |a|_{1; h}$ on $\mathcal H_p(\mathcal S)$. We will also need the following bound for the pairing $\mathcal B_{\mathcal S}$ of \zcref{d:rep-chain}, which is used in \zcref{s:assembly}.

\begin{lemma}\label{l:hist-pairing}
For all $p \in \R$, $f \in \mathcal H_{-p}(\mathcal S)$, and $u \in \mathcal H_p(\mathcal S)$, we have
\[
 |\mathcal B_{\mathcal S}(f, u)| \le C_k W^{4k^2} \|f\|_{\mathcal H_{-p}(\mathcal S)} \|u\|_{\mathcal H_p(\mathcal S)},
\]
where $C_k$ depends only on $k$.
\end{lemma}

\begin{proof}
By \zcref{d:rep-cycle} and the normalization \eqref{e:rep-flat-normalization}, $\mathcal B_{\mathcal S}(f, u)$ is a constant $c_k$ times the integral over the body, with respect to $\dd P_0 \dd X \dd M$, of the coefficient of the top monomial of $fu$ in the entries of $S_{BF}$ and $S_{FB}$. The map \eqref{e:hist-transported} from these entries to the transported odd coordinates has determinant
\[
 \det(\mathsf g^{-1} \Lambda_B)^{2k} \det(\mathsf g^{-1})^{2k} = 1,
\]
so by \zcref{l:grass-berezin}(c) the top coefficient is the same in both frames. In the $h$-scaled monomials, the top coefficient of $fu$ is the product of $h^{-8k^2} = W^{4k^2}$ with a signed sum, over complementary monomials, of products of a coefficient of $f$ and a coefficient of $u$. The Cauchy--Schwarz inequality bounds this sum by $|f|_{2; h} |u|_{2; h}$, and we obtain
\[
 |\mathcal B_{\mathcal S}(f, u)| \le |c_k| W^{4k^2} \int v_{\mathcal S}^{-p} |f|_{2; h} \, v_{\mathcal S}^p |u|_{2; h} \dd P_0 \dd X \dd M \le |c_k| W^{4k^2} \|f\|_{\mathcal H_{-p}(\mathcal S)} \|u\|_{\mathcal H_p(\mathcal S)}. \qedhere
\]
\end{proof}

\paragraph{Sources and marks.}
Recall from \zcref{d:rep-sources,d:rep-chain} the source supermatrix $\Gamma = \diag(\eps \Lambda_B \,|\, \Gamma_F)$, the onsite weight $w_\Gamma$, the marked onsite weight $w_{\Gamma, Y}$, and the transfer operator $T_\Gamma = M_{w_\Gamma} K_{\tau_{\rm phys}}$, and recall that $\eta = \eps \eta_0$. These objects depend on $\eta_0$ and $\Gamma$ only through $\eta_0 \Gamma$. We define the \emph{normalized source} $\hat \Gamma = \eps^{-1} \Gamma$, so that
\begin{equation}\label{e:hist-normalized}
 \eta_0 \Gamma = \eta \hat \Gamma, \qquad \hat \Gamma = \diag(\Lambda_B \,|\, \hat \Gamma_F), \qquad
 w_\Gamma(S) = e^{-\Str(S^2)/2 - \iu \eta \Str(S \hat \Gamma)} \, \Sdet(E - S)^{-1}.
\end{equation}
In this section, $\eta > 0$ is arbitrary, and $\hat \Gamma_F$ is a complex $2k \times 2k$ matrix with $\Tr \hat \Gamma_F = 0$ and $\|\hat \Gamma_F\| \le C_\Gamma$. The sources $\Gamma(\mathbf u, \mathbf b)$ of \zcref{d:rep-sources} are of this form, also after complex continuation of $(\mathbf u, \mathbf b)$, since their FF block is traceless. We write the FF spectral matrix as
\begin{equation}\label{e:hist-ff-source}
 \iu \hat \Gamma_F = \gamma_1 + \iu \gamma_2, \qquad \gamma_1 = \gamma_1^*, \quad \gamma_2 = \gamma_2^*, \qquad \Tr \gamma_1 = \Tr \gamma_2 = 0, \qquad \|\gamma_1\|, \|\gamma_2\| \le C_\Gamma.
\end{equation}

Recall that a local source at one site is a supermatrix $Y = \diag(Y^B \,|\, Y^F)$ with zero odd blocks, and that $w_{\Gamma, Y}(S)$ is obtained from $w_\Gamma(S)$ by replacing $\Sdet(E - S)^{-1}$ with $\Sdet(E - S + Y)^{-1}$. A jet of local source derivatives at one site gives the following onsite weights.

\begin{definition}\label{d:hist-marks}
Let $Y_1, \dots, Y_m$ be local sources with $\|Y_l^B\|, \|Y_l^F\| \le 1$. The \emph{onsite jet} of order $m$ with these directions, a mixed derivative of the marked onsite weight, is
\[
 w_\Gamma[Y_1, \dots, Y_m](S) = \frac{\partial^m}{\partial t_1 \cdots \partial t_m} \, w_{\Gamma, t_1 Y_1 + \dots + t_m Y_m}(S) \Big|_{t = 0},
\]
and for $m = 0$ it is $w_\Gamma$. A \emph{marked partial chain} of length $j \ge 1$ and total order $d$ is a superfunction
\begin{equation}\label{e:hist-marked-chain}
 F_j = M_{w_j} K_{\tau_{\rm phys}} M_{w_{j - 1}} K_{\tau_{\rm phys}} \cdots M_{w_2} K_{\tau_{\rm phys}} w_1,
\end{equation}
where each $w_i$ is an onsite jet of some order $m_i$, and $m_1 + \dots + m_j = d$. We call the steps $i$ with $m_i \ge 1$ the \emph{marked steps}, and we set $F_0 = 1$.
\end{definition}

The derivatives at zero of $w_{\Gamma, Y}$ are defined at every point of $\mathcal S$, as noted after \zcref{d:rep-chain}, and every derivative of finite order in the entries of $Y$ is a linear combination of onsite jets. Since $K_{\tau_{\rm phys}} 1 = 1$, the unmarked partial chain of length $j$ satisfies $F_j = T_\Gamma^j 1$. By \zcref{p:rep-exact}(c), the derivatives of the source ratio in local sources are chain integrals of onsite jets, and they are pairings of marked partial chains. In the analytic transpose order of \zcref{d:rep-chain}, the marked partial chains are the functions $K_{\tau_{\rm phys}} F_j$, just as $\ell_m = K_{\tau_{\rm phys}} f_m$ in \zcref{p:rep-exact}(b).

\paragraph{The anchored identity.}
For $n \ge 1$, recall the anchored covariance $J_n$, the boundary profile $\varsigma \in (0, 1)^n$, the number $\sigma_n$, and the Gaussian matrix $H^{(n)}$ of \eqref{e:rep-anchored-cov}. We also write $\varsigma$ for the diagonal matrix $\diag(\varsigma_1, \dots, \varsigma_n)$. For $S \in \mathcal S$, we define the supermatrix $\mathbb M_n(S)$ on $\C^n \otimes \C^{2k|2k}$ and the Gaussian factor $\mathcal G_n(S)$ by
\begin{align}
 \mathbb M_n(S) &= \Id_n \otimes E - H^{(n)} \otimes \Id - \varsigma \otimes S + \iu \eta (\Id_n - \varsigma) \otimes \hat \Gamma, \label{e:hist-Mn}\\
 \mathcal G_n(S) &= \exp\Bigl[ - \frac{\sigma_n}{2} \Str(S^2) - \iu \eta \sigma_n \Str(S \hat \Gamma) - \frac{\eta^2 (n - \sigma_n)}{2} \Str(\hat \Gamma^2) \Bigr]. \label{e:hist-Gn}
\end{align}
By \eqref{e:hist-normalized}, \zcref{p:rep-anchored} states that
\begin{equation}\label{e:hist-anchored}
 (K_{\tau_{\rm phys}} T_\Gamma^n 1)(S) = \mathcal G_n(S) \, \E \Sdet\bigl[\mathbb M_n(S)\bigr]^{-1}.
\end{equation}
Let $\mathbf B$, $\mathbf F$, $\mathbf O_{BF}$, and $\mathbf O_{FB}$ denote the blocks of $\mathbb M_n(S)$. As in \zcref{d:rep-chain}, and by \zcref{l:grass-sdet}(a), the inverse superdeterminant is
\[
 \Sdet\bigl[\mathbb M_n(S)\bigr]^{-1} = \frac{\det(\mathbf F - \mathbf O_{FB} \mathbf B^{-1} \mathbf O_{BF})}{\det \mathbf B},
\]
which only requires $\mathbf B$ to be invertible; we check this in \zcref{l:hist-bb}. In the anchored chain, the site $i$ is linked to $S$ through $i - 1$ other sites, so it carries the step $n + 1 - i$ of the chain.

\section{Determinant inequalities}\label{s:hist-det}

We now prove the determinant inequalities that compare the bosonic and fermionic blocks of the anchored identity. We begin with elementary bounds for logarithms of determinants, which we will use several times.

\begin{lemma}\label{l:hist-logdet}
Let $A$ be a Hermitian and $Y$ a positive definite matrix of the same size, and set $R = (A + \iu Y)^{-1}$ and $\Im R = (R - R^*)/(2\iu)$. Then $A + \iu Y$ is invertible, and
\begin{equation}\label{e:hist-resolvent}
 \|R\| \le \|Y^{-1}\|, \qquad 0 \le -\Im R = R Y R^* \le Y^{-1}.
\end{equation}
For all positive semidefinite $Z$ of the same size,
\begin{equation}\label{e:hist-height}
 \frac{\dd}{\dd t} \log |\det(A + \iu (Y + t Z))| \Big|_{t = 0} = \Tr\bigl(Z (-\Im R)\bigr) \in \bigl[0, \Tr(Z Y^{-1})\bigr].
\end{equation}
In particular, $Y \mapsto |\det(A + \iu Y)|$ is nondecreasing for the order of positive definite matrices. Moreover, for all Hermitian $Z$ of the same size, the function $\ell(u) = \log |\det(A + u Z + \iu Y)|$ of $u \in \R$ satisfies
\begin{equation}\label{e:hist-shift}
 |\ell'(0)| \le \|Z\| \Tr(Y^{-1}), \qquad |\ell''(0)| \le \|Z\|^2 \|Y^{-1}\| \Tr(-\Im R).
\end{equation}
\end{lemma}

\begin{proof}
Set $A' = Y^{-1/2} A Y^{-1/2}$. Then
\[
 A + \iu Y = Y^{1/2} (A' + \iu \Id) Y^{1/2}, \qquad \|(A' + \iu \Id)^{-1}\| \le 1,
\]
where the second bound holds since $A'$ is Hermitian. The invertibility and the bound $\|R\| \le \|Y^{-1}\|$ follow. Further,
\[
\begin{gathered}
 R - R^* = R \bigl((A - \iu Y) - (A + \iu Y)\bigr) R^* = -2\iu R Y R^*, \\
 Y^{1/2} R Y R^* Y^{1/2} = (A'^2 + \Id)^{-1} \le \Id,
\end{gathered}
\]
and \eqref{e:hist-resolvent} follows.

The derivative in \eqref{e:hist-height} is
\[
 \Re \Tr(\iu R Z) = -\Tr(Z \Im R) = \Tr\bigl(Z^{1/2} (-\Im R) Z^{1/2}\bigr),
\]
and \eqref{e:hist-resolvent} places it in the stated interval. The monotonicity follows by integrating \eqref{e:hist-height} along the segment between two ordered positive definite matrices.

We now prove \eqref{e:hist-shift}. Set $Z' = Y^{-1/2} Z Y^{-1/2}$. We have
\[
 \ell'(0) = \Re \Tr(R Z), \qquad \ell''(0) = -\Re \Tr(R Z R Z), \qquad -\|Z\| Y^{-1} \le Z' \le \|Z\| Y^{-1},
\]
where the last bound follows by conjugating $-\|Z\| \Id \le Z \le \|Z\| \Id$ with $Y^{-1/2}$. Let $\Pi_\pm$ be the spectral projections of $Z'$ onto its positive and negative eigenspaces. Then
\[
\begin{aligned}
 |\Tr(R Z)| = \bigl|\Tr\bigl((A' + \iu \Id)^{-1} Z'\bigr)\bigr| \le \Tr |Z'| &= \Tr(\Pi_+ Z' \Pi_+) - \Tr(\Pi_- Z' \Pi_-) \\
 &\le \|Z\| \Tr(Y^{-1}).
\end{aligned}
\]

For the second derivative, the Cauchy--Schwarz inequality for the Hilbert--Schmidt inner product gives
\[
 |\Tr(R Z R Z)| \le \Tr(Z R^* R Z) = \Tr(R Z^2 R^*) \le \|Z\|^2 \Tr(R R^*) \le \|Z\|^2 \|Y^{-1}\| \Tr(-\Im R),
\]
where in the last step we used $R R^* \le \|Y^{-1}\| R Y R^*$, which follows from $Y \ge \|Y^{-1}\|^{-1} \Id$.
\end{proof}

The next lemma is the main determinant inequality. Let $\Lambda'$ be a Hermitian involution (a Hermitian matrix with $\Lambda'^2 = \Id$, such as $\Lambda_B$). The first part of the lemma says that, if $L$ is Hermitian and commutes with $\Lambda'$, and if $Y$ is positive definite with $\Lambda' Y \Lambda' = Y^{-1}$, then replacing $Y$ by the identity does not increase the modulus of $\det(L + \iu Y)$. The proof rests on Hua's determinant inequality \eqref{e:hist-hua-inequality} below, which Hua derived from a matrix identity \cite{hua1955inequalities}. Paige, Styan, Wang, and Zhang state the identity and the inequality as \cite[(1), (4)]{paige2008hua}, and they locate both in the proof of Theorem~1 of \cite{hua1955inequalities}. Since Hua's paper is not easily available, we include the short derivation, following \cite{paige2008hua}.

\begin{lemma}\label{l:hist-hua}
The following statements hold.
\begin{enumerate}[label=(\alph*)]
\item Let $\Lambda'$ be a Hermitian involution, let $Y$ be positive definite with $\Lambda' Y \Lambda' = Y^{-1}$, and let $L$ be Hermitian with $L \Lambda' = \Lambda' L$, all of the same size. Then
\[
 |\det(L + \iu Y)| \ge |\det(L + \iu \Id)|.
\]
\item Let $\mathsf g$ be a positive definite $2k \times 2k$ matrix with $\mathsf g \Lambda_B \mathsf g = \Lambda_B$, let $Y_0$ be a positive semidefinite $n \times n$ matrix, let $s_0 > 0$, and let $L$ be a Hermitian matrix on $\C^n \otimes \C^{2k}$ that commutes with $\Id_n \otimes \Lambda_B$. Then
\[
 \bigl|\det\bigl(L + \iu (Y_0 \otimes \Id + s_0 \Id_n \otimes \mathsf g^2)\bigr)\bigr| \ge \bigl|\det\bigl(L + \iu (Y_0 + s_0 \Id_n) \otimes \Id\bigr)\bigr|.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We first recall Hua's inequality. Let $A$ and $B$ be complex $d_1 \times d_2$ matrices with $\|A\|, \|B\| < 1$. Hua's matrix identity \cite[(1)]{paige2008hua}, with $A$ and $B$ replaced by $B^*$ and $A^*$, states that
\[
 (\Id - A B^*)(\Id - B B^*)^{-1}(\Id - B A^*) - (\Id - A A^*) = (A - B)(\Id - B^* B)^{-1}(A - B)^*.
\]
One checks it by multiplying out, using
\[
 (\Id - B B^*)^{-1} = \Id + B(\Id - B^* B)^{-1} B^*.
\]

Since the right side is positive semidefinite, the first term on the left is bounded below by $\Id - A A^* > 0$. Taking determinants, we find
\begin{equation}\label{e:hist-hua-inequality}
 |\det(\Id - A B^*)|^2 \ge \det(\Id - A A^*) \det(\Id - B B^*),
\end{equation}
which is \cite[(4)]{paige2008hua} with $A$ and $B$ replaced by $A^*$ and $B^*$.

We now prove part (a) by Cayley transforms. Set
\[
 Y_c = (Y - \Id)(Y + \Id)^{-1}, \qquad U = (\Id + \iu L)^{-1}(\Id - \iu L).
\]
The matrix $Y_c$ is Hermitian with $\|Y_c\| < 1$, and
\[
 \Lambda' Y_c \Lambda' = (Y^{-1} - \Id)(Y^{-1} + \Id)^{-1} = -Y_c.
\]
The matrix $U$ is unitary and commutes with $\Lambda'$. In an orthonormal basis in which $\Lambda' = \diag(\Id, -\Id)$, we therefore have
\[
 Y_c = \begin{pmatrix} 0 & y \\ y^* & 0 \end{pmatrix}, \qquad U = \diag(U_+, U_-),
\]
with $\|y\| < 1$.

We now compute the determinant. Since $Y = (\Id + Y_c)(\Id - Y_c)^{-1}$ and $(\Id + \iu L) U = \Id - \iu L$, we have
\[
 Y + \iu L = (\Id + \iu L)(\Id + U Y_c)(\Id - Y_c)^{-1}.
\]
Taking determinants and computing $\det(\Id + U Y_c)$ by a Schur complement, we find
\[
 \frac{\det(Y + \iu L)}{\det(\Id + \iu L)} = \frac{\det(\Id + U Y_c)}{\det(\Id - Y_c)} = \frac{\det(\Id - U_+ y U_- y^*)}{\det(\Id - y y^*)}.
\]
We apply \eqref{e:hist-hua-inequality} with $A = U_+ y$ and $B = y U_-^*$, for which
\[
\begin{gathered}
 \det(\Id - A B^*) = \det(\Id - U_+ y U_- y^*), \\
 \det(\Id - A A^*) = \det(\Id - B B^*) = \det(\Id - y y^*),
\end{gathered}
\]
and we conclude that the right side has modulus at least one. Taking moduli in the identities
\[
 L + \iu Y = \iu (Y + \iu L)^*, \qquad L + \iu \Id = \iu (\Id + \iu L)^*,
\]
we obtain part (a).

We now prove part (b). Set $\Lambda' = \Id_n \otimes \Lambda_B$ and
\[
 Y_1 = Y_0 \otimes \Id + s_0 \Id_n \otimes \mathsf g^2, \qquad \Lambda' Y_1 \Lambda' = Y_0 \otimes \Id + s_0 \Id_n \otimes \mathsf g^{-2},
\]
where we used $\Lambda_B \mathsf g^2 \Lambda_B = \mathsf g^{-2}$. The matrices $Y_1$ and $\Lambda' Y_1 \Lambda'$ commute. Let $G_1$ be the positive square root of $Y_1 \, \Lambda' Y_1 \Lambda'$. Then
\begin{equation}\label{e:hist-hua-G}
 G_1^2 = Y_0^2 \otimes \Id + s_0 Y_0 \otimes (\mathsf g^2 + \mathsf g^{-2}) + s_0^2 \Id \ge (Y_0 + s_0 \Id_n)^2 \otimes \Id,
\end{equation}
where we used $\mathsf g^2 + \mathsf g^{-2} \ge 2 \Id$ and $Y_0 \ge 0$.

We have
\[
 \Lambda' G_1^2 \Lambda' = \Lambda' Y_1 \Lambda' \, Y_1 = G_1^2,
\]
so the matrix $G_1$ commutes with $\Lambda'$; it also commutes with $Y_1$. Consider the positive definite matrix
\[
 Y = G_1^{-1/2} Y_1 G_1^{-1/2} = Y_1 G_1^{-1}, \qquad \text{which satisfies} \qquad Y \, \Lambda' Y \Lambda' = Y_1 \, \Lambda' Y_1 \Lambda' \, G_1^{-2} = \Id,
\]
and $L' = G_1^{-1/2} L G_1^{-1/2}$ is Hermitian and commutes with $\Lambda'$. Using part (a) for $L'$ and $Y$, we find
\[
 |\det(L + \iu Y_1)| = \det G_1 \, |\det(L' + \iu Y)| \ge \det G_1 \, |\det(L' + \iu \Id)| = |\det(L + \iu G_1)|.
\]
Since $G_1$ commutes with $(Y_0 + s_0 \Id_n) \otimes \Id$, \eqref{e:hist-hua-G} implies $G_1 \ge (Y_0 + s_0 \Id_n) \otimes \Id$. The monotonicity in \zcref{l:hist-logdet} completes the proof.
\end{proof}

We next bound the modulus of the bosonic part of the onsite weight from above. For $-1 < t < 1$, the energy $E = 2t$ has $\kappa_E = t$ and $s_E = (1 - t^2)^{1/2}$. The following lemma compares the BB part of the onsite weight at a point with BB coordinate $P_0$ with its value at $P_0 = 0$, for every boost and every rank. Its proof shows that the deficit $V_t(P_0)$ defined below, which is minus the logarithm of the ratio of the two moduli, is a concave function of $t$, and it bounds $V_{\pm 1/2}(P_0)$ from below by Hua's inequality.

\begin{lemma}\label{l:hist-coercivity}
Let $\mathsf g$ be a positive definite $2k \times 2k$ matrix with $\mathsf g \Lambda_B \mathsf g = \Lambda_B$, let $P_0$ be a Hermitian $2k \times 2k$ matrix commuting with $\Lambda_B$, and set $L = \mathsf g^{-1} \Lambda_B P_0 \mathsf g^{-1}$. For $-1 < t < 1$, set $s_t = (1 - t^2)^{1/2}$ and $R_t(P_0) = t \Id + P_0 - \iu s_t \Lambda_B \mathsf g^2$, and define the \emph{BB onsite deficit}
\begin{multline}\label{e:hist-deficit-def}
 V_t(P_0) = \Bigl[\tfrac12 \Re \Tr R_t(P_0)^2 + \log |\det(2t \Id - R_t(P_0))|\Bigr] \\
 - \Bigl[\tfrac12 \Re \Tr R_t(0)^2 + \log |\det(2t \Id - R_t(0))|\Bigr].
\end{multline}
Then $L$ is Hermitian,
\begin{equation}\label{e:hist-congruence}
 \mathsf g^{-1} \Lambda_B \bigl(2t \Id - R_t(P_0)\bigr) \mathsf g^{-1} = t \Lambda_B - L + \iu s_t \Id,
\end{equation}
and
\begin{equation}\label{e:hist-deficit}
 V_t(P_0) = \tfrac12 \Tr P_0^2 + t \Tr P_0 + \tfrac12 \Tr \log\bigl[\Id + L^2 - t (\Lambda_B L + L \Lambda_B)\bigr].
\end{equation}
Moreover, for $|t| \le 1/2$,
\begin{equation}\label{e:hist-coercive}
 V_t(P_0) \ge (1 - 2|t|) V_0(P_0),
\end{equation}
and in particular $V_t(P_0) \ge \frac12 V_0(P_0) \ge \frac14 \Tr P_0^2$ for $|t| \le 1/4$.
\end{lemma}

When $t = \kappa_E$, the matrix $R_t(P_0)$ is the BB block \eqref{e:hist-blocks} of the point of $\mathcal S$ with coordinates $(\kappa \Id + P_0, X, M)$, and $e^{-V_t(P_0)}$ is the modulus of the BB part $e^{-\Tr S_{BB}^2/2} \det(E - S_{BB})^{-1}$ of the onsite weight, divided by its value at $P_0 = 0$.

\begin{proof}
The matrix $\Lambda_B P_0$ is Hermitian, since $P_0$ commutes with $\Lambda_B$, and therefore $L = \mathsf g^{-1} (\Lambda_B P_0) \mathsf g^{-1}$ is Hermitian. 

We begin with the Gaussian part. The diagonal blocks of $\Lambda_B \mathsf g^2$ are Hermitian, since $\mathsf g^2$ is, and $t \Id + P_0$ is block diagonal and Hermitian. Therefore $\Tr((t \Id + P_0) \Lambda_B \mathsf g^2)$ is real. Using $(\Lambda_B \mathsf g^2)^2 = \Id$, which follows from $\Lambda_B \mathsf g^2 \Lambda_B = \mathsf g^{-2}$, we find
\[
 \Re \Tr R_t(P_0)^2 = \Tr(t \Id + P_0)^2 - 2k s_t^2 = \Tr P_0^2 + 2t \Tr P_0 + 2k(t^2 - s_t^2).
\]

We now turn to the determinant. The identity $\mathsf g \Lambda_B \mathsf g = \Lambda_B$ implies that
\[
 \mathsf g^{-1} \Lambda_B \mathsf g^{-1} = \Lambda_B, \qquad \mathsf g^{-1} \Lambda_B (\Lambda_B \mathsf g^2) \mathsf g^{-1} = \Id.
\]
Multiplying the identity
\[
 2t \Id - R_t(P_0) = t \Id - P_0 + \iu s_t \Lambda_B \mathsf g^2
\]
by $\mathsf g^{-1} \Lambda_B$ on the left and by $\mathsf g^{-1}$ on the right, we obtain \eqref{e:hist-congruence}. The matrix $t \Lambda_B - L$ is Hermitian, and $\det \mathsf g = 1$ and $t^2 + s_t^2 = 1$. Using \eqref{e:hist-congruence}, we find
\[
\begin{aligned}
 \log |\det(2t \Id - R_t(P_0))| &= \tfrac12 \Tr \log\bigl[(t \Lambda_B - L)^2 + s_t^2 \Id\bigr] \\
 &= \tfrac12 \Tr \log\bigl[\Id + L^2 - t(\Lambda_B L + L \Lambda_B)\bigr].
\end{aligned}
\]
The two parts equal $k(t^2 - s_t^2)$ and $0$ at $P_0 = 0$, and \eqref{e:hist-deficit} follows.

We now prove \eqref{e:hist-coercive} by concavity in $t$, at fixed $\mathsf g$ and $P_0$. Set
\[
 A_L = \Id + L^2, \qquad M_L = A_L^{-1/2} (\Lambda_B L + L \Lambda_B) A_L^{-1/2},
\]
so that
\[
 \Id + L^2 - t(\Lambda_B L + L \Lambda_B) = A_L^{1/2} (\Id - t M_L) A_L^{1/2}.
\]
Then \eqref{e:hist-deficit} becomes
\begin{equation}\label{e:hist-deficit-line}
 V_t(P_0) = V_0(P_0) + t \Tr P_0 + \tfrac12 \Tr \log(\Id - t M_L), \qquad |t| < 1,
\end{equation}
where $M_L$ does not depend on $t$.

The matrix $M_L$ is Hermitian with $\|M_L\| \le 1$. Indeed, the Hermitian matrices $Z_1 = L A_L^{-1/2}$ and $Z_2 = A_L^{-1/2}$ commute with $L$, and they satisfy
\[
 Z_1^2 + Z_2^2 = \Id, \qquad M_L = Z_1 \Lambda_B Z_2 + Z_2 \Lambda_B Z_1.
\]
Using these identities, we find
\[
 |\langle x, M_L x \rangle| = 2 |\Re \langle Z_1 x, \Lambda_B Z_2 x \rangle| \le \|Z_1 x\|^2 + \|Z_2 x\|^2 = \|x\|^2.
\]
Differentiating \eqref{e:hist-deficit-line} twice, we find
\[
 \frac{\dd^2}{\dd t^2} V_t(P_0) = -\tfrac12 \Tr\bigl[\bigl((\Id - t M_L)^{-1} M_L\bigr)^2\bigr] \le 0,
\]
since $(\Id - t M_L)^{-1} M_L$ is Hermitian. Thus $t \mapsto V_t(P_0)$ is concave on $(-1, 1)$.

It remains to show that $V_{\pm 1/2}(P_0) \ge 0$, and we show that $V_t(P_0) \ge 0$ for $|t| \le 1/2$. Note that
\[
 \Lambda_B \bigl(2t \Id - R_t(P_0)\bigr) = t \Lambda_B - \Lambda_B P_0 + \iu s_t \mathsf g^2.
\]
We apply \zcref{l:hist-hua}(a) with $\Lambda' = \Lambda_B$, $Y = \mathsf g^2$, and $L$ replaced by $s_t^{-1}(t \Lambda_B - \Lambda_B P_0)$, which is Hermitian and commutes with $\Lambda_B$. It implies that
\[
 |\det(2t \Id - R_t(P_0))| \ge |\det(t \Lambda_B - \Lambda_B P_0 + \iu s_t \Id)| = \prod_{\nu} (1 - 2t\nu + \nu^2)^{1/2},
\]
where the product is over the eigenvalues $\nu$ of $P_0$, counted with multiplicity. Here we diagonalized $P_0$ by a unitary that commutes with $\Lambda_B$, and we used $(t - \nu)^2 + s_t^2 = 1 - 2t\nu + \nu^2$.

Combining this bound with the formula for the Gaussian part, we obtain
\[
 V_t(P_0) \ge \sum_\nu \phi_t(\nu), \qquad \phi_t(\nu) = \tfrac12 \nu^2 + t \nu + \tfrac12 \log(1 - 2t\nu + \nu^2).
\]
We have $\phi_t(0) = 0$ and
\[
 \phi_t'(\nu) = \frac{\nu \bigl[\nu^2 - t \nu + 2(1 - t^2)\bigr]}{1 - 2t\nu + \nu^2}.
\]
The quadratic polynomial in brackets has discriminant $9t^2 - 8 < 0$. Therefore $\phi_t'(\nu)$ has the sign of $\nu$, so that $\phi_t \ge 0$ and $V_t(P_0) \ge 0$.

Now let $|t| \le 1/2$, and let $\pm$ be the sign of $t$. Since $t$ is the convex combination of $0$ and $\pm 1/2$ with weights $1 - 2|t|$ and $2|t|$, concavity implies that
\[
 V_t(P_0) \ge (1 - 2|t|) V_0(P_0) + 2|t| \, V_{\pm 1/2}(P_0) \ge (1 - 2|t|) V_0(P_0).
\]
Finally, at $t = 0$, the identity \eqref{e:hist-deficit} reads
\[
 V_0(P_0) = \tfrac12 \Tr P_0^2 + \tfrac12 \Tr \log(\Id + L^2) \ge \tfrac12 \Tr P_0^2. \qedhere
\]
\end{proof}

We now apply Hua's inequality to the BB block of the anchored identity. In the following lemma, $\varsigma$ is an arbitrary diagonal matrix with entries in $(0, 1]$; in our application it is the boundary profile.

\begin{lemma}
Let\label{l:hist-bb} $A$ be a Hermitian $n \times n$ matrix, let $\varsigma = \diag(\varsigma_1, \dots, \varsigma_n)$ with $0 < \varsigma_i \le 1$, and let $\eta, s_0 > 0$. Let $\mathsf g$ be a positive definite $2k \times 2k$ matrix with $\mathsf g \Lambda_B \mathsf g = \Lambda_B$, and let $Z$ be a Hermitian $2k \times 2k$ matrix that commutes with $\Lambda_B$ and satisfies $\|Z\| \le r$. Set
\begin{equation}\label{e:hist-B}
 \mathbf B = A \otimes \Id - \varsigma \otimes Z + \iu \eta (\Id_n - \varsigma) \otimes \Lambda_B + \iu s_0 \varsigma \otimes \Lambda_B \mathsf g^2,
 \qquad
 \Pi = \sum_{i = 1}^n \frac{\varsigma_i}{\eta(1 - \varsigma_i) + s_0 \varsigma_i}.
\end{equation}
Then $\mathbf B$ is invertible, and
\begin{align}
 |\det \mathbf B| &\ge e^{-2k r \Pi} \, \bigl|\det\bigl(A + \iu \eta (\Id_n - \varsigma) + \iu s_0 \varsigma\bigr)\bigr|^{2k}, \label{e:hist-B-det}\\
 \|\mathbf B^{-1}\| &\le \max\bigl\{\eta^{-1}, s_0^{-1} \|\mathsf g^2\|\bigr\}. \label{e:hist-B-inverse}
\end{align}
\end{lemma}

\begin{proof}
We first prove \eqref{e:hist-B-inverse}. We write
\[
\begin{gathered}
 (\Id_n \otimes \Lambda_B) \mathbf B = X_1 + \iu Y_1, \\
 X_1 = A \otimes \Lambda_B - \varsigma \otimes \Lambda_B Z, \qquad Y_1 = \eta(\Id_n - \varsigma) \otimes \Id + s_0 \varsigma \otimes \mathsf g^2.
\end{gathered}
\]
The matrices $X_1$ and $Y_1$ are Hermitian, since $\Lambda_B Z$ is Hermitian. Since $\Lambda_B \mathsf g^2 \Lambda_B = \mathsf g^{-2}$, we have $\|\mathsf g^{-2}\| = \|\mathsf g^2\|$, and therefore
\[
 \mathsf g^2 \ge \|\mathsf g^{-2}\|^{-1} \Id = \|\mathsf g^2\|^{-1} \Id, \qquad Y_1 \ge \min\bigl\{\eta, s_0 \|\mathsf g^2\|^{-1}\bigr\} \Id.
\]
The matrix $\Id_n \otimes \Lambda_B$ is unitary. Therefore $\|\mathbf B^{-1}\| = \|(X_1 + \iu Y_1)^{-1}\|$, and the first bound in \eqref{e:hist-resolvent} implies \eqref{e:hist-B-inverse}.

For \eqref{e:hist-B-det}, we set
\[
 A' = \varsigma^{-1/2} A \varsigma^{-1/2}, \qquad Y_0 = \eta \varsigma^{-1}(\Id_n - \varsigma) \ge 0.
\]
Then
\[
\begin{gathered}
 (\varsigma^{-1/2} \otimes \Id)(X_1 + \iu Y_1)(\varsigma^{-1/2} \otimes \Id) = L + \iu (Y_0 \otimes \Id + s_0 \Id_n \otimes \mathsf g^2), \\
 L = A' \otimes \Lambda_B - \Id_n \otimes \Lambda_B Z,
\end{gathered}
\]
and $L$ is Hermitian and commutes with $\Id_n \otimes \Lambda_B$. Since $|\det(\Id_n \otimes \Lambda_B)| = 1$, \zcref{l:hist-hua}(b) implies that
\[
 |\det \mathbf B| \ge (\det \varsigma)^{2k} \bigl|\det\bigl(L + \iu (Y_0 + s_0 \Id_n) \otimes \Id\bigr)\bigr|.
\]

The last matrix is block diagonal in the flavor space. We diagonalize $Z$ by a unitary that commutes with $\Lambda_B$, with eigenvalues $\nu_1, \dots, \nu_{2k}$, and use $|\det(-Y' + \iu Y'')| = |\det(Y' + \iu Y'')|$ for Hermitian $Y'$ and $Y''$. This yields
\[
 \bigl|\det\bigl(L + \iu (Y_0 + s_0 \Id_n) \otimes \Id\bigr)\bigr| = \prod_{a = 1}^{2k} \bigl|\det\bigl(A' - \nu_a \Id_n + \iu (Y_0 + s_0 \Id_n)\bigr)\bigr|.
\]
By \eqref{e:hist-shift} with $Z = \Id_n$, we have
\[
 \Bigl|\frac{\dd}{\dd u} \log \bigl|\det\bigl(A' - u \Id_n + \iu (Y_0 + s_0 \Id_n)\bigr)\bigr|\Bigr| \le \Tr (Y_0 + s_0 \Id_n)^{-1} = \Pi \qquad \text{for all } u \in \R.
\]
Using $|\nu_a| \le r$ and
\[
 \det \varsigma \, |\det(A' + \iu(Y_0 + s_0 \Id_n))| = |\det(A + \iu \eta (\Id_n - \varsigma) + \iu s_0 \varsigma)|,
\]
we obtain \eqref{e:hist-B-det}.
\end{proof}

\section{One step on the cycle}\label{s:hist-step}

One step of the chain is the heat link followed by the onsite weight, $T_\Gamma = M_{w_\Gamma} K_{\tau_{\rm phys}}$, and in this section we bound the two factors separately on the weighted spaces $\mathcal H_p(\mathcal S)$. The kinetic bound \zcref{l:end-kinetic} shows that $K_{\tau_{\rm phys}}$ has norm at most $e^{C/W}$. The onsite bound \zcref{l:end-onsite} shows that $|w_\Gamma|_{1; h} \le e^{C/W} e^{-c \vartheta}$, where the escape function $\vartheta$ of \eqref{e:end-escape} vanishes on the saddle manifold and grows with the distance from it. The proof of \zcref{t:hist-bound} needs both bounds. Together they give the trivial bound $\|T_\Gamma\| \le e^{C/W}$, and away from the cores, where $\vartheta \ge c r_W^2$, they give the contraction by $e^{-c (\log W)^2/W}$. For this reason we prove them here, before \zcref{t:hist-bound}; \zcref{s:end} uses them as well. The proof of the onsite bound rests on the concavity bound \zcref{l:hist-coercivity} and the congruence \eqref{e:hist-congruence}.

We use the following objects of \zcref{s:rep}. Recall from \zcref{d:rep-cycle} that the Sch\"afer--Wegner cycle $\mathcal S$ has the coordinates $(P, X, M)$, where $P$ is Hermitian and block diagonal, $X$ is Hermitian and block off-diagonal, and $M$ is Hermitian, and that the odd entries of $S \in \mathcal S$ are free generators. By \eqref{e:hist-blocks}, the blocks of $S$ are
\[
 S_{BB} = \kappa \Id + P_0 - \iu s \Lambda_B \mathsf g^2, \qquad S_{FF} = \kappa \Id + \iu M, \qquad P_0 = P - \kappa \Id,
\]
where the boost $\mathsf g = \mathsf g_X$ of \eqref{e:rep-f0} satisfies $s \mathsf g^2 = f_0(X) + X$, with $f_0(X) = (s^2 \Id + X^2)^{1/2}$. Recall also from \zcref{d:rep-chain} the onsite weight $w_\Gamma$, the heat operators $K_t$ with the kernels $k_t(S, S') = e^{-\Str(S - S')^2/(4t)}$, and the transfer operator $T_\Gamma$. Finally, recall from \zcref{s:rep-heuristics} the saddle manifold, the union of the $2k + 1$ orbits of the diagonal supermatrices $R_*^{(p)}$, $p \in \{0, \dots, 2k\}$, under conjugation by even invertible supermatrices, where $R_*^{(p)}$ has the BB block $\kappa \Id - \iu s \Lambda_B$ and an FF block that depends on the signature $p$.

From here to the end of this section, $\| \cdot \|$ denotes the Hilbert--Schmidt norm of a matrix and $\| \cdot \|_{\rm op}$ its operator norm, as in \zcref{s:rep}. This replaces the convention of \zcref{s:hist-setting}, since the gradients, the Fourier variable, and the defect below are taken for the Hilbert--Schmidt inner product. Recall also that $|E| \le 1/2$, so that $s^{-1} \le 4/\sqrt{15}$.

\subsection{The cycle near the saddle manifold}\label{s:end-cycle}

We first write the BB block of the cycle in coordinates adapted to the saddle manifold, and we prove the kinetic bound.

\paragraph{The boost.}
By \zcref{l:rep-cycle}\ref{i:rep-cycle-g}, the boost satisfies
\begin{equation}\label{e:end-boost}
 s \mathsf g^2 = f_0(X) + X , \qquad \mathsf g \Lambda_B \mathsf g = \Lambda_B , \qquad \det \mathsf g^2 = 1 .
\end{equation}
Let $\log \mathsf g$ be its Hermitian logarithm, which is off-diagonal, and define the operators $\operatorname{ch}_{\mathsf g} = \cosh(\operatorname{ad}_{\log \mathsf g})$ and $\operatorname{th}_{\mathsf g} = \tanh(\operatorname{ad}_{\log \mathsf g})$ on $2k \times 2k$ matrices. Since $\operatorname{ad}_{\log \mathsf g}$ is selfadjoint for the Hilbert--Schmidt inner product and exchanges block-diagonal and off-diagonal matrices, $\operatorname{ch}_{\mathsf g}$ preserves both classes and satisfies $\operatorname{ch}_{\mathsf g} \ge \Id$, while $\operatorname{th}_{\mathsf g}$ exchanges them and has norm at most one. A direct computation gives
\begin{equation}\label{e:end-boost-conj}
 \mathsf g S_{BB} \mathsf g^{-1} = R_{*, B} + \widetilde P + \operatorname{th}_{\mathsf g} \widetilde P ,
 \qquad R_{*, B} = \kappa \Id - \iu s \Lambda_B , \quad \widetilde P = \operatorname{ch}_{\mathsf g} P_0 ,
\end{equation}
where $R_{*, B}$ is the BB block of $R_*^{(p)}$, which is the same for all $p$, and we used $S_{BB} = \kappa \Id + P_0 - \iu s \Lambda_B \mathsf g^2$, $\mathsf g \Lambda_B \mathsf g = \Lambda_B$, and $\operatorname{Ad}_{\mathsf g} = \operatorname{ch}_{\mathsf g} + \operatorname{th}_{\mathsf g} \operatorname{ch}_{\mathsf g}$. We call the block-diagonal matrix $\widetilde P$ the \emph{physical normal} of the point. Since $\operatorname{ch}_{\mathsf g} \ge \Id$, we have $\|\widetilde P\| \ge \|P_0\|$.

\paragraph{Divided differences.}
We diagonalize $X$ at a given point, with eigenvalues $x_a = s \sinh r_a$. Differentiating $f_0(X)^2 = s^2 \Id + X^2$ in the direction $V$ gives the Sylvester equation $f_0 \, Df_0(V) + Df_0(V) f_0 = X V + V X$, and therefore
\begin{equation}\label{e:end-divided}
 \bigl(Df_0(X)V\bigr)_{ab} = c_{ab} V_{ab} ,
 \qquad
 c_{ab} = \frac{x_a + x_b}{(s^2 + x_a^2)^{1/2} + (s^2 + x_b^2)^{1/2}} = \tanh\frac{r_a + r_b}{2} ,
\end{equation}
where repeated eigenvalues use the continuous value. For a block-diagonal Hermitian $\Xi$, we set $\phi_\Xi(X) = \langle \Xi, \Lambda_B f_0(X)\rangle$ and define the \emph{defect}
\begin{equation}\label{e:end-defect}
 d_X(\Xi) = \|\Xi\|^2 - \|\nabla \phi_\Xi(X)\|^2 = \sum_{a, b} (1 - c_{ab}^2) |(\Lambda_B \Xi)_{ab}|^2 \ge 0 .
\end{equation}
Since $|c_{ab}| < 1$, the map $X \mapsto -\Lambda_B f_0(X)$ is Lipschitz with constant one, and by \zcref{d:rep-cycle}, the BB block of $S$ differs from that of the flat cycle $\mathcal S_\flat$ by $\iu$ times this map. In the proof of \zcref{l:end-kinetic}, we take the Fourier transform of the heat kernel in $P_0$, with Fourier variable $\Xi$, and the bound $d_X(\Xi) \ge 0$ then shows that the transformed generator is dissipative. For the logarithmic derivative of the boost, with $\bar r = (r_a + r_b)/2$ and $\delta r = (r_a - r_b)/2$, the same calculation gives
\begin{equation}\label{e:end-logg}
 \bigl(\mathsf g^{-1} D\mathsf g(V)\bigr)_{ab} = \frac{e^{-\delta r/2}}{2 s \cosh \bar r \cosh(\delta r/2)} V_{ab} ,
\end{equation}
and the right logarithmic derivative has $e^{\delta r/2}$ in place of $e^{-\delta r/2}$. It follows that
\begin{equation}\label{e:end-connection}
\begin{aligned}
 \|\mathsf g^{-1} D\mathsf g(V)\| + \|D\mathsf g(V) \mathsf g^{-1}\| &\le C s^{-1} \|V\| , \\
 \|\mathsf g^{-1} D\mathsf g(\nabla \phi_\Xi)\| + \|D\mathsf g(\nabla \phi_\Xi) \mathsf g^{-1}\| &\le C s^{-1} d_X(\Xi)^{1/2} ,
\end{aligned}
\end{equation}
where the second bound uses $\cosh^{-2} \bar r = 1 - \tanh^2 \bar r$ and \eqref{e:end-defect}. The constant $C$ in \eqref{e:end-connection} is universal; in particular, it does not depend on $k$.

\paragraph{Norms on the cycle.}
Recall the transported odd frame of \eqref{e:hist-transported}, the orbit height $v_{\mathcal S} = 1 + \Tr f_0(X)$, and the weighted spaces $\mathcal H_p(\mathcal S)$ of \eqref{e:hist-Hp}, whose norms are built from the coefficient norm $| \cdot |_{2; h}$ of \zcref{d:grass-norm}, taken in the transported odd frame. We let $\rho(\mathsf g)$ denote the linear map \eqref{e:hist-transported} from the odd entries of $S$ to the transported odd frame. Recall from \zcref{l:grass-norm}(b) that multiplication by an $h$-scaled monomial is a partial isometry for $| \cdot |_{2; h}$, and from \zcref{s:hist-setting} that multiplication by a coefficient function $a$ has norm at most $\sup |a|_{1; h}$ on $\mathcal H_p(\mathcal S)$.

\begin{lemma}\label{l:end-kinetic}
Let $K_t$ be the heat operators of \zcref{d:rep-chain}\ref{i:rep-chain-heat}, acting on superfunctions on $\mathcal S$ whose coefficients are taken in the transported odd frame. For all $p \in \R$,
\[
 \|K_t\|_{\mathcal H_p(\mathcal S) \to \mathcal H_p(\mathcal S)} \le \exp\bigl[(C_k W + C_{k, p}) t\bigr] ,
 \qquad 0 \le t \le \tau_{\rm phys} ,
\]
and the same bound holds for the adjoint of $K_t$ in the Hilbert space $\mathcal H_p(\mathcal S)$. Moreover, the operators $K_t$ satisfy the semigroup law and are strongly continuous at $t = 0$ on $\mathcal H_p(\mathcal S)$.
\end{lemma}

\begin{proof}
We first treat the BB block without weight and without odd variables. In the coordinates $(P_0, X)$, we have
\[
 S_{BB} - S_{BB}' = \bigl[(P_0 - P_0') - \iu \Lambda_B (f_0(X) - f_0(X'))\bigr] - \iu \Lambda_B (X - X') ,
\]
where the first term is block diagonal and the second is off-diagonal, so that the cross term of the two parts has zero trace. Since $\Lambda_B Y \Lambda_B = -Y$ for off-diagonal $Y$, the off-diagonal part contributes $\Tr (X - X')^2$ to $\Tr (S_{BB} - S_{BB}')^2$. The block-diagonal part is a Gaussian in $P_0 - P_0'$ shifted by the imaginary amount $\iu \Lambda_B(f_0(X) - f_0(X'))$, and partial Fourier transformation in $P_0$, with the Fourier variable $\Xi$, turns the BB kernel into
\[
 T_{t, \Xi} = e^{-t \|\Xi\|^2} \, e^{\phi_\Xi} \, e^{t \Delta_X} \, e^{-\phi_\Xi} ,
\]
where $\Delta_X$ is the flat Laplacian in $X$. Its generator is
\[
 \mathcal L_\Xi = \sum_j (\partial_j - \partial_j \phi_\Xi)^2 - \|\Xi\|^2 .
\]
Since $\phi_\Xi$ is real, the operator $\sum_j (\partial_j \phi_\Xi \, \partial_j + \partial_j \, \partial_j \phi_\Xi)$ is skew-adjoint. Integration by parts on a bounded Dirichlet domain, together with \eqref{e:end-defect}, gives
\[
 \Re \langle u, \mathcal L_\Xi u\rangle = - \|\nabla u\|^2 + \int \bigl(\|\nabla \phi_\Xi\|^2 - \|\Xi\|^2\bigr) |u|^2 = - \|\nabla u\|^2 - \int d_X(\Xi) |u|^2 \le 0 .
\]

Next, we add the odd variables. In the transported frame the fibre generator is conjugated by $\rho(\mathsf g)$. On a bounded Dirichlet domain we set
\[
 C_j = \rho(\mathsf g)^{-1} \partial_j \rho(\mathsf g) = A_j + S_j ,
\]
where $A_j$ and $S_j$ are the skew-adjoint and selfadjoint parts of $C_j$ for the inner product of $| \cdot |_{2; h}$. With the skew-adjoint operators $D_j^0 = \partial_j + A_j$, the fibre generator becomes
\[
 \mathcal L_\Xi = \sum_j \bigl(D_j^0 + S_j - \partial_j \phi_\Xi\bigr)^2 - \|\Xi\|^2 .
\]
Since the anticommutator of a skew-adjoint operator with a selfadjoint multiplication is skew-adjoint, integration by parts yields the identity
\[
 \Re \langle u, \mathcal L_\Xi u\rangle = - \sum_j \|D_j^0 u\|^2 + \sum_j \|(S_j - \partial_j \phi_\Xi) u\|^2 - \|\Xi\|^2 \|u\|^2 .
\]
The operators $C_j$ act on the finite-dimensional Grassmann algebra of the transported odd coordinates through the logarithmic derivatives of the boost, and \eqref{e:end-connection} therefore implies that
\[
 \Bigl\|\sum_j (\partial_j \phi_\Xi) S_j\Bigr\| \le C_k d_X(\Xi)^{1/2} ,
 \qquad
 \sum_j \|S_j\|^2 \le C_k .
\]
Expanding $\|(S_j - \partial_j \phi_\Xi) u\|^2$ and using \eqref{e:end-defect}, we see that the last two terms in the identity for $\Re \langle u, \mathcal L_\Xi u\rangle$ are bounded by
\[
 \int \bigl(-d_X(\Xi) + C_k d_X(\Xi)^{1/2} + C_k\bigr) |u|^2 \le C_k' \|u\|^2 .
\]
The odd part of the Laplacian of the heat kernel is preserved by the congruence actions, since $\mathsf g \Lambda_B \mathsf g = \Lambda_B$ preserves the odd bilinear form, and by \zcref{l:grass-norm}(c), two odd derivatives have norm at most $h^{-2} = W$ for $| \cdot |_{2; h}$. Therefore the odd part of the heat has norm at most $e^{C_k W t}$, and the energy inequality yields the bound $e^{(C_k W + C_k) t}$ for the fibre operator.

We now remove the Dirichlet domain. For compactly supported input, the Dirichlet heat kernels on an exhaustion of the Cartesian domain converge pointwise to the free Gaussian kernel. The frame factors are polynomially bounded and $\phi_\Xi$ grows at most linearly. Fatou's lemma then implies the same norm bound for the actual fibre kernel, and by density the bound extends to all inputs. Plancherel's theorem in $P_0$ yields the BB bound. The FF block of the cycle is the flat Cartesian space of Hermitian matrices $M$, on which the FF part of the heat kernel defines the flat heat $e^{t \Delta_M}$, which is a contraction. In a product of two kernels, the frame changes cancel at the middle point, so that the semigroup law follows from \zcref{l:rep-heat}. Strong continuity holds on compactly supported smooth inputs, by local heat approximation, and it extends to all inputs by the uniform bound.

Finally, we add the weight $v_{\mathcal S}^p$. Conjugation by $v_{\mathcal S}^p$ adds first- and zeroth-order terms with coefficients given by the derivatives of $p \log v_{\mathcal S}$. The only potentially unbounded cross term in the Fourier variable is aligned with the defect. Indeed, in the eigenbasis of $X$ we have
\[
 |\langle \nabla \phi_\Xi, \nabla \log v_{\mathcal S}\rangle|
 \le d_X(\Xi)^{1/2} \, \frac{(\sum_a \sinh^4 r_a/\cosh^2 r_a)^{1/2}}{v_{\mathcal S}} \le s^{-1} d_X(\Xi)^{1/2} .
\]
The other derivatives of $\log v_{\mathcal S}$ and their frame terms are bounded. Retaining part of the negative defect, we obtain the weighted bound by the same exhaustion. The adjoint of $K_t$ in $\mathcal H_p(\mathcal S)$ has the same norm.
\end{proof}

\subsection{The escape function and the onsite weight}\label{s:end-onsite}

In this subsection we define the escape function, which measures the distance from the saddle manifold, and we prove that the onsite weight gains a universal fraction of it, in the form of an $\ell^1$ bound on its coefficients.

Fix a nondecreasing smooth function $\chi_0$ on $[0, \infty)$ with $\chi_0(0) = 0$ and $\chi_0'(0) > 0$, which is linear near zero and constant on $[1, \infty)$, and fix a radius $0 < r_{\rm esc} \le 1$. Then $\chi_0(x)/\min(x, 1)$ is continuous and positive on $(0, \infty)$, with the positive limit $\chi_0'(0)$ at zero and the constant value $\chi_0(1) > 0$ on $[1, \infty)$, so there exist $c, C > 0$ such that
\begin{equation}\label{e:end-chi0}
 c \min(x, 1) \le \chi_0(x) \le C \min(x, 1) , \qquad x \ge 0 .
\end{equation}
We define the \emph{escape function}
\begin{equation}\label{e:end-escape}
 \vartheta = \vartheta_B + \vartheta_F ,
 \qquad
 \vartheta_B = r_{\rm esc}^2 \, \chi_0\bigl(\|\widetilde P\|^2/r_{\rm esc}^2\bigr) ,
 \qquad
 \vartheta_F = \Tr \frac{(M^2 - s^2 \Id)^2}{\Id + M^2} .
\end{equation}
By \eqref{e:end-chi0}, we have
\[
 c \min(\|\widetilde P\|^2, r_{\rm esc}^2) \le \vartheta_B \le C \min(\|\widetilde P\|^2, r_{\rm esc}^2) .
\]
Moreover, with $x = \|\widetilde P\|^2/r_{\rm esc}^2$,
\[
 |\nabla_{\widetilde P} \vartheta_B|^2 = 4 r_{\rm esc}^2 \chi_0'(x)^2 x \le C \vartheta_B ,
\]
since $\chi_0'(x)^2 x \le C \chi_0(x)$ near zero and $\chi_0'$ vanishes on $[1, \infty)$. All BB derivatives of $\vartheta_B$ vanish where $\|\widetilde P\| \ge r_{\rm esc}$. Writing $\vartheta_F = \sum_i \theta(\mu_i)$ over the eigenvalues $\mu_i$ of $M$, with $\theta(\mu) = (\mu^2 - s^2)^2/(1 + \mu^2)$, we have
\begin{equation}\label{e:end-escape-gradient}
 |\nabla_M \vartheta_F|^2 = \sum_i \theta'(\mu_i)^2 \le C_F \vartheta_F ,
 \qquad
 \frac{\theta'(\mu)^2}{\theta(\mu)} = \frac{4 \mu^2 (\mu^2 + 2 + s^2)^2}{(1 + \mu^2)^3} \le C_F ,
\end{equation}
with a universal constant $C_F$. Since $\operatorname{ch}_{\mathsf g} \ge \Id$, the escape function vanishes exactly at the points where $P_0 = 0$ and $M$ has only the eigenvalues $\pm s$. By \zcref{l:rep-cycle}\ref{i:rep-cycle-saddle}, these are the points of $\mathcal S$ with BB block $\kappa \Id - \iu s Q_X$ and with FF block of eigenvalues $\kappa \pm \iu s$, and they lie on the saddle manifold, in the $2k + 1$ signatures.

We first bound the FF part of the onsite weight. For $D = 0$ and $d = 2k$, the function of the following lemma satisfies
\[
 \mathcal W_\kappa(M, 0) = e^{k(s^2 - \kappa^2)} \bigl|e^{\Tr S_{FF}^2/2} \det(E - S_{FF})\bigr| ,
\]
where $e^{\Tr S_{FF}^2/2} \det(E - S_{FF})$ is the FF part of the onsite weight, and $\mathcal W_\kappa(M, 0) = 1$ when $M$ has only the eigenvalues $\pm s$. The lemma also treats a shift by a Hermitian matrix $D$, which \zcref{s:end-canonical} needs; here we use only the case $D = 0$.

\begin{lemma}\label{l:end-ff-strip}
Let $|\kappa| \le \kappa_0 < 1$, $s^2 = 1 - \kappa^2$, and let $M$ and $D$ be Hermitian $d \times d$ matrices with $\|D\|_{\rm op} \le d_0$. Define
\[
 \mathcal W_\kappa(M, D) = e^{(d s^2 - \Tr M^2)/2 + \kappa \Tr D + \Tr D^2/2} \, |\det(\kappa \Id - D + \iu M)| .
\]
There exist $c, C > 0$, depending only on $\kappa_0$ and $d_0$ and not on $d$, such that
\[
 \mathcal W_\kappa(M, D) \le \exp\Bigl\{ C \|D\|^2 - c \Tr \frac{(M^2 - s^2 \Id)^2}{\Id + M^2} \Bigr\} .
\]
\end{lemma}

\begin{proof}
We diagonalize $M$ but not $D$. Let $\lambda_i$ be the eigenvalues of $M$, and in the eigenbasis set
\[
 d_i = D_{ii} \in \R, \qquad t_i = \sum_j |D_{ji}|^2 .
\]
By Hadamard's inequality for the columns, we have
\[
 |\det(\kappa \Id - D + \iu M)| \le \prod_i y_i^{1/2} ,
 \qquad
 y_i = \lambda_i^2 + \kappa^2 - 2 \kappa d_i + t_i \ge 0 .
\]
We may assume that every $y_i$ is nonzero, since otherwise the corresponding column vanishes and the conclusion is immediate. Set $x_i = \lambda_i^2 + \kappa^2$. Using $s^2 = 1 - \kappa^2$, we find that the logarithm of the resulting bound for $\mathcal W_\kappa(M, D)$ is
\[
 \sum_i \Bigl\{ - \frac{x_i - 1}{2} + \kappa d_i + \frac{t_i}{2} + \frac12 \log y_i \Bigr\}
 = \sum_i \Bigl\{ t_i - \frac12 (y_i - 1 - \log y_i) \Bigr\} .
\]
The terms linear in $D$ cancel in this identity, because of the factor $e^{\kappa \Tr D}$ in the definition of $\mathcal W_\kappa$.

For $y > 0$ we have $y - 1 - \log y \ge (y - 1)^2/(2(1 + y))$, as one checks by differentiating the difference on $(0, 1)$ and on $(1, \infty)$. The function $x \mapsto (x - 1)(1 + x)^{-1/2}$ has bounded derivative on $[0, \infty)$, and
\[
 |x_i - y_i|^2 = |2 \kappa d_i - t_i|^2 \le 8 \kappa_0^2 t_i + 2 t_i^2 \le C_{\kappa_0, d_0} t_i ,
\]
since $t_i \le \|D\|_{\rm op}^2 \le d_0^2$. It follows that
\[
 \frac{(x_i - 1)^2}{1 + x_i} \le C (y_i - 1 - \log y_i) + C t_i .
\]
The quantities $1 + x_i$ and $1 + \lambda_i^2$ are comparable with constants independent of $d$, and $x_i - 1 = \lambda_i^2 - s^2$. Substituting the last inequality into the logarithmic bound, we obtain
\[
 \log \mathcal W_\kappa(M, D) \le C \sum_i t_i - c \sum_i \frac{(\lambda_i^2 - s^2)^2}{1 + \lambda_i^2} = C \|D\|^2 - c \Tr \frac{(M^2 - s^2 \Id)^2}{\Id + M^2} ,
\]
where we used $\sum_i t_i = \|D\|^2$.
\end{proof}

We now state the onsite bound. We write the damping of the onsite weight as $e^{-\iu \eta \Str(S \Gamma)}$, with a matrix $\Gamma$ whose BB block is close to $\Lambda_B$, as in \eqref{e:hist-normalized}, and we allow complex values of the damping, which \zcref{s:stab,s:end} use.

\begin{lemma}\label{l:end-onsite}
Let $|E| \le 1/2$ and $0 < \eta \le C_X W^{-2}$. Let $\Gamma$ be a constant even $(2k|2k)$ supermatrix with zero odd blocks such that $\|\Gamma_{BB} - \Lambda_B\|_{\rm op} \le 1/4$ and $\|\Gamma_{FF}\|_{\rm op} \le C_\Gamma$, and set
\[
 w_\Gamma(S) = e^{-\Str(S^2)/2 - \iu \eta \Str(S \Gamma)} \, \Sdet(E - S)^{-1} .
\]
There exists a universal $c > 0$ such that for all sufficiently large $W$ and all $S \in \mathcal S$,
\begin{equation}\label{e:end-onsite}
 |w_\Gamma|_{1; h} \le e^{C_k/W + C_k \eta} \, e^{-c \vartheta - c \eta v_{\mathcal S}} .
\end{equation}
More precisely, the body of $w_\Gamma$ has modulus at most $e^{C_k \eta - c \vartheta - c \eta v_{\mathcal S}}$, and the absolute values of its other coefficients sum to at most $C_k h^2 e^{C_k \eta - c \vartheta - c \eta v_{\mathcal S}}$. The constants $C_k$ and the threshold on $W$ depend on $k$, $C_X$, and $C_\Gamma$.
\end{lemma}

The hypothesis on $\Gamma$ covers the normalized sources $\hat \Gamma$ of \eqref{e:hist-normalized}, for which $\hat \Gamma_{BB} = \Lambda_B$ and $\|\hat \Gamma_F\|_{\rm op} \le C_\Gamma$, and the parameter balls of \eqref{e:end-damping} below. For $\Gamma = \hat \Gamma$, the function defined in the lemma is the onsite weight of \zcref{d:rep-chain} for the source supermatrix $\eps \hat \Gamma$, by \eqref{e:hist-normalized}. The body bound in \eqref{e:end-onsite} carries no constant factor, and the factor $e^{C_k/W}$ comes only from the nonbody coefficients. This is the form that the contraction away from the saddle manifold in the proof of \zcref{t:hist-bound} needs, since a constant factor larger than one would be raised to the power of the number of steps.

\begin{proof}
We first bound the body. Its modulus is the product of the BB factor $e^{-V_\kappa(P_0)}$, where $V_\kappa$ is the BB onsite deficit \eqref{e:hist-deficit-def} of \zcref{l:hist-coercivity} (the real part of $\frac12 \Tr S_{BB}^2 + \log \det(E - S_{BB})$ minus its value at $P_0 = 0$), of the FF factor $\mathcal W_\kappa(M, 0)$ of \zcref{l:end-ff-strip}, and of the damping $|e^{-\iu \eta \Str(S \Gamma)}|$. Indeed, the BB part of $\log |w_0|$ is $-V_\kappa(P_0) - k(\kappa^2 - s^2)$, since its value at $P_0 = 0$ is $k(\kappa^2 - s^2)$, and the FF part is
\[
 \tfrac12 \Re \Tr(\kappa \Id + \iu M)^2 + \log|\det(\kappa \Id - \iu M)| = \log \mathcal W_\kappa(M, 0) + k(\kappa^2 - s^2) .
\]
The two constants cancel, so that the product of the BB and FF parts equals one at the saddle points.

By the concavity bound \eqref{e:hist-coercive}, for $|E| \le 1/2$ we have
\[
 V_\kappa \ge (1 - 2|\kappa|) V_0 \ge V_0/2 ,
\]
where
\[
 V_0 = \tfrac12 \Tr P_0^2 + \tfrac12 \Tr \log(\Id + L^2) ,
 \qquad L = \mathsf g^{-1} \Lambda_B P_0 \mathsf g^{-1} = \Lambda_B \, \mathsf g P_0 \mathsf g^{-1} ,
\]
and we used $\mathsf g^{-1} \Lambda_B = \Lambda_B \mathsf g$. Since $\mathsf g P_0 \mathsf g^{-1} = \widetilde P + \operatorname{th}_{\mathsf g} \widetilde P$ is an orthogonal sum, we have $\|L\| \ge \|\widetilde P\|$. Let $k_j$ be the eigenvalues of the Hermitian matrix $L$. Then
\[
\begin{aligned}
 \tfrac12 \Tr \log(\Id + L^2) &= \tfrac12 \log \prod_j (1 + k_j^2) \ge \tfrac12 \log\Bigl(1 + \sum_j k_j^2\Bigr) \\
 &= \tfrac12 \log\bigl(1 + \|L\|^2\bigr) \ge \tfrac12 \log\bigl(1 + \|\widetilde P\|^2\bigr) .
\end{aligned}
\]
Using also $\log(1 + x) \ge (\log 2) \min(x, 1)$ and $\vartheta_B \le C \min(\|\widetilde P\|^2, r_{\rm esc}^2)$ with $r_{\rm esc} \le 1$, we obtain
\begin{equation}\label{e:end-BB-deficit}
 V_\kappa \ge \tfrac14 \Tr P_0^2 + \tfrac14 \log\bigl(1 + \|\widetilde P\|^2\bigr) \ge \tfrac14 \Tr P_0^2 + c_B \vartheta_B
\end{equation}
for a universal $c_B > 0$. By \zcref{l:end-ff-strip} with $D = 0$, we also have $\mathcal W_\kappa(M, 0) \le e^{-c_F \vartheta_F}$.

Next, we bound the damping. Write $\Gamma_{BB} = \Lambda_B + \gamma$. Since $X$ is off-diagonal, $\Tr X = 0$, and therefore
\[
\begin{gathered}
 \Tr(S_{BB} \Lambda_B) = \Tr(P_0 \Lambda_B) - \iu \Tr f_0(X) , \\
 \Re\bigl(-\iu \eta \Tr(S_{BB} \Lambda_B)\bigr) = -\eta \Tr f_0(X) = -\eta(v_{\mathcal S} - 1) .
\end{gathered}
\]
The positive matrix $f_0(X) + X = s \mathsf g^2$ has trace norm $\Tr f_0(X)$, and therefore
\[
 |\eta \Tr(S_{BB} \gamma)| \le \frac{\eta}{4} \bigl(2k|\kappa| + \|P_0\|_1 + \Tr f_0(X)\bigr)
 \le C_k \eta + \tfrac18 \Tr P_0^2 + \tfrac14 \eta \Tr f_0(X) ,
\]
where we used $\|P_0\|_1 \le 2k + \Tr P_0^2$ and $\eta \le 1/2$. For the FF block, the bounds $\|\kappa \Id + \iu M\|_1 \le 2k + \|M\|_1$ and $|\mu| \le 2 + 2\theta(\mu)$ for real $\mu$ give
\[
 |\eta \Tr(S_{FF} \Gamma_{FF})| \le C_k \eta + 2 C_\Gamma \eta \vartheta_F ,
\]
and we take $W$ so large that $2 C_\Gamma \eta \le c_F/2$. Combining these bounds with \eqref{e:end-BB-deficit}, we find that the modulus of the body is at most
\[
 \exp\bigl\{C_k \eta - c_B \vartheta_B - c_F \vartheta_F/2 - 3\eta(v_{\mathcal S} - 1)/4\bigr\} .
\]

We now bound the other coefficients. By \eqref{e:hist-congruence}, congruence by $\mathsf g^{-1}$ turns the BB block of $\Lambda_B(E - S)$ into $\kappa \Lambda_B - L + \iu s \Id$, whose inverse has operator norm at most $s^{-1}$, and the congruence changes the superdeterminant only by a sign, since $\det \mathsf g^2 = 1$. In the transported frame, the odd blocks of $E - S$ are the transported odd coordinates, and the Schur complement of the BB block yields
\[
 \Sdet(E - S)^{-1} = \pm \frac{\det(E - S_{FF} - \mathcal N)}{\det(\kappa \Lambda_B - L + \iu s \Id)} ,
\]
where the entries of $\mathcal N$ are quadratic in the transported odd coordinates, with coefficients bounded by $C/s$. The congruence preserves the odd part of $\Str(S^2)$, since $\mathsf g \Lambda_B \mathsf g = \Lambda_B$, and that part has bounded coefficients. Every nonbody coefficient therefore contains at least two $h$-scaled odd coordinates, and hence a factor $h^2$. We expand $\det(E - S_{FF} - \mathcal N)$ by complementary minors, without inverting $E - S_{FF} = \kappa \Id - \iu M$. Let $\mu_1, \dots, \mu_{2k}$ be the eigenvalues of $M$. After a unitary diagonalization of $M$, whose minors have modulus at most one, each minor of $E - S_{FF}$ is bounded by $C_k$ times a product $\prod_{i \in I} |\kappa + \iu \mu_i|$ over a set $I \subset \{1, \dots, 2k\}$. The proof of \zcref{l:end-ff-strip}, with $D = 0$, shows that
\[
 |\kappa + \iu \mu_i| e^{(s^2 - \mu_i^2)/2} \le e^{-c\theta(\mu_i)} \quad (i \in I), \qquad e^{(s^2 - \mu_i^2)/2} \le C e^{-c\theta(\mu_i)} \quad (i \notin I) .
\]
Each minor, times the FF Gaussian, is thus bounded by $C_k e^{-c \vartheta_F}$. Multiplying by the bounded coefficients of $\mathcal N$, the BB body and the damping, and summing over the finitely many monomials, we obtain the bound on the nonbody coefficients. Adding the body bound and using $1 + C_k h^2 \le e^{C_k/W}$, we obtain \eqref{e:end-onsite}.
\end{proof}

\paragraph{Parameter balls.}
In \zcref{s:stab,s:end}, the damping of the onsite weight takes complex values. We call a constant even $(2k|2k)$ supermatrix $\Gamma$ with zero odd blocks, used in the damping $e^{-\iu \eta \Str(S \Gamma)}$ as in \zcref{l:end-onsite}, a \emph{linear damping direction}. For the sources of \zcref{d:rep-sources}, it is the normalized source $\hat \Gamma$ of \eqref{e:hist-normalized}, whose BB and FF blocks are the normalized damping and source matrices. We fix nested complex balls $\mathcal U_0 \Subset \mathcal U_1 \Subset \mathcal U_2$ of linear damping directions around the normalized base point $\Lambda = \eps^{-1} \Gamma_0$ of \zcref{d:rep-sources}, with uniformly bounded FF blocks, such that
\begin{equation}\label{e:end-damping}
 \Re(\Gamma_{BB} \Lambda_B) \ge c_\eps \Id , \qquad \Gamma \in \mathcal U_2 ,
\end{equation}
for some $c_\eps > 0$, and such that $\mathcal U_2$ lies inside the ball $\|\Gamma_{BB} - \Lambda_B\|_{\rm op} \le 1/4$ of \zcref{l:end-onsite}. The order in which these balls are chosen, relative to the other parameters of Part IV, is given in \zcref{tab:end-constants}.

\section{Spectral averaging}\label{s:hist-averaging}

The determinant inequalities reduce the anchored identity to exponential moments of traces of imaginary parts of resolvents of the Gaussian matrix $H^{(n)}$. We bound these by averaging over the diagonal entries. The following lemma is a consequence of Minami's estimate \cite{minami1996local}, in the form proved by Graf and Vaghi \cite[Lemma~2]{graf2007remark}, which applies to determinants of all orders and does not need the symmetry of the matrix. (We use the numbering of the arXiv version of \cite{graf2007remark}.)

\begin{lemma}\label{l:hist-averaging}
Let $A$ be a random Hermitian $n \times n$ matrix whose diagonal entries are, conditionally on the off-diagonal entries, independent real random variables with densities bounded by $\mathsf d_1, \dots, \mathsf d_n$. Let $\eta, c > 0$, let $Y$ be a deterministic positive definite matrix with $Y \ge c \eta \Id$, let $Z_0$ be a deterministic real diagonal matrix, and set $R = (A + Z_0 + \iu Y)^{-1}$. Then for all $t \ge 0$,
\begin{equation}\label{e:hist-averaging}
 \E e^{t \eta \Tr(-\Im R)} \le \exp\Bigl(\pi c \bigl(e^{t/c} - 1\bigr) \eta \sum_{i = 1}^n \mathsf d_i\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Since $A + Z_0$ satisfies the same hypothesis as $A$, with the same bounds $\mathsf d_i$, we may assume that $Z_0 = 0$. Then \eqref{e:hist-resolvent} implies that
\[
 0 \le c \eta (-\Im R) \le c \eta Y^{-1} \le \Id.
\]

For $0 \le x \le 1$ and $\lambda \ge 0$, we have $e^{\lambda x} \le 1 + (e^\lambda - 1) x$, by convexity. We apply this bound to the eigenvalues of $c \eta(-\Im R)$, with $\lambda = t/c$, and we expand the resulting determinant into principal minors. We obtain
\[
 e^{t \eta \Tr(-\Im R)} \le \det\bigl[\Id + (e^{t/c} - 1) c \eta (-\Im R)\bigr] = \sum_{I \subset [n]} \bigl((e^{t/c} - 1) c \eta\bigr)^{|I|} \det\bigl[(-\Im R)_{II}\bigr],
\]
where $(-\Im R)_{II}$ is the principal submatrix with rows and columns in $I$, and the term with $I = \emptyset$ is one. We will show that
\begin{equation}\label{e:hist-minami}
 \E \det\bigl[(-\Im R)_{II}\bigr] \le \pi^{|I|} \prod_{i \in I} \mathsf d_i \qquad \text{for all } I \subset [n].
\end{equation}
Inserting \eqref{e:hist-minami} into the sum, we then find
\[
 \E e^{t \eta \Tr(-\Im R)} \le \prod_{i = 1}^n \bigl[1 + \pi (e^{t/c} - 1) c \eta \mathsf d_i\bigr] \le \exp\Bigl(\pi c (e^{t/c} - 1) \eta \sum_{i = 1}^n \mathsf d_i\Bigr).
\]

To prove \eqref{e:hist-minami}, let $I \ne \emptyset$, and condition on all entries of $A$ except the diagonal entries $a_i$ with $i \in I$; let $V_I = \diag(a_i)_{i \in I}$. Recall from \eqref{e:hist-resolvent} that $\Im R^* = -\Im R = R Y R^*$, where $R^* = (A - \iu Y)^{-1}$, and this matrix is positive definite. It follows that the principal submatrix $C_I = (R^*)_{II}$ has positive definite imaginary part as well. By the Schur complement formula, $C_I = (V_I - Z_I)^{-1}$, where the matrix $Z_I$ is a function of the entries we conditioned on. Moreover,
\[
 \Im Z_I = -\Im(C_I^{-1}) = C_I^{-1} (\Im C_I) (C_I^{-1})^*
\]
is positive definite.

By \cite[Lemma~2]{graf2007remark}, we have
\[
 \int_{\R^{|I|}} \det\bigl[\Im (V_I - Z_I)^{-1}\bigr] \prod_{i \in I} \dd a_i \le \pi^{|I|}
\]
for every square matrix $Z_I$ with positive definite imaginary part $\Im Z_I = (Z_I - Z_I^*)/(2\iu)$. Recall that $\Im C_I = (-\Im R)_{II}$, so that the integrand is
\[
 \det \Im (V_I - Z_I)^{-1} = \det \Im C_I = \det(-\Im R)_{II} \ge 0.
\]
The conditional density of $V_I$ is bounded by $\prod_{i \in I} \mathsf d_i$, and \eqref{e:hist-minami} follows.
\end{proof}

We now record the properties of the anchored covariance and of the boundary profile that the averaging uses.

\begin{lemma}\label{l:hist-profile}
Let $n, W \ge 1$, and define $\theta_W > 0$ by $\cosh \theta_W = 1 + (2W^2)^{-1}$, so that $\theta_W = 2 \operatorname{arsinh}(1/(2W))$ as in \zcref{s:intro}. Then the following statements hold.
\begin{enumerate}[label=(\alph*)]
\item For $1 \le i \le n$, we have $\varsigma_i = \cosh(\theta_W(n + \frac12 - i))/\cosh(\theta_W(n + \frac12))$, and in particular $0 < \varsigma_i \le \min(1, 2 e^{-\theta_W i})$. Moreover, $1/(2W) \le \theta_W \le 1/W$ and $\sigma_n \le 4W$.
\item For $1 \le i \le n$, we have $(J_n)_{ii} \ge \min(i, W)/(8W^2)$. Consequently, the diagonal entries of $H^{(n)}$ are independent of the other entries and have densities bounded by $\mathsf d_i = (2\pi (J_n)_{ii})^{-1/2}$, with
\[
 \sum_{i = 1}^n \mathsf d_i \le 3 \bigl(W^{3/2} + n \sqrt W\bigr).
\]
\item For all $\eta > 0$ and $s_0 \in (0, 1]$,
\[
 \Pi_n = \sum_{i = 1}^n \frac{\varsigma_i}{\eta(1 - \varsigma_i) + s_0 \varsigma_i} \le \frac{6W}{s_0} \bigl(1 + \log(1 + \eta^{-1})\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with (a). Set $\varsigma_0 = 1$ and $\varsigma_{n + 1} = \varsigma_n$. Recall that
\[
 \varsigma = W^2 J_n e_1, \qquad J_n^{-1} = \Id_n - W^2 \Delta_n + W^2 e_1 e_1^*.
\]
The equation $J_n^{-1} \varsigma = W^2 e_1$ then says that
\[
 \varsigma_{i + 1} + \varsigma_{i - 1} = (2 + W^{-2}) \varsigma_i = 2 \cosh(\theta_W) \varsigma_i, \qquad 1 \le i \le n.
\]

The solutions of this recurrence are linear combinations of $e^{\pm \theta_W i}$, and the conditions $\varsigma_0 = 1$ and $\varsigma_{n + 1} = \varsigma_n$ determine the stated formula. This formula implies that $0 < \varsigma_i \le 1$ and
\[
 \varsigma_i \le \frac{e^{\theta_W(n + 1/2 - i)}}{e^{\theta_W(n + 1/2)}/2} = 2 e^{-\theta_W i}.
\]

Comparing the Taylor series term by term, we have
\[
 \frac{\theta_W^2}{2} \le \cosh \theta_W - 1 \le \frac12 \theta_W^2 \cosh \theta_W.
\]
The first inequality implies that $\theta_W \le 1/W \le 1$. Using $\cosh 1 \le 8/5$, we deduce from the second inequality that
\[
 \frac{1}{2W^2} = \cosh \theta_W - 1 \le \frac45 \theta_W^2,
\]
so that $\theta_W \ge 1/(2W)$. Finally,
\[
 \sigma_n = \sum_{i = 1}^n \varsigma_i \le \sum_{i \ge 1} 2 e^{-\theta_W i} \le \frac{2}{\theta_W} \le 4W.
\]

For (b), let $\ell = \min(i, W)$, and define $f \in \R^n$ by
\[
 f_j = \max\bigl(0, 1 - |j - i|/\ell\bigr), \qquad 1 \le j \le n.
\]
By the variational characterization of the diagonal entries of the inverse of a positive definite matrix, we have
\[
 (J_n)_{ii} \ge \frac{f_i^2}{\langle f, J_n^{-1} f \rangle}, \qquad
 \langle f, J_n^{-1} f \rangle = \sum_{j = 1}^n f_j^2 + W^2 \sum_{j = 1}^{n - 1} (f_{j + 1} - f_j)^2 + W^2 f_1^2.
\]
We have $f_i = 1$, and $f$ vanishes outside an interval of length $2\ell$ about $i$. In particular, the first sum is bounded by $2\ell + 1 \le 3\ell$, and the second sum has at most $2\ell + 2 \le 4\ell$ nonzero terms, each bounded by $\ell^{-2}$.

Moreover, $f_1 \le 1/\ell$. Indeed, if $\ell = i$, then $f_1 = 1/i$, and if $\ell = W < i$, then $(i - 1)/W > 1 - 1/W$ and $f_1 < 1/W$. Using $1 \le \ell \le W$, we find
\[
 \langle f, J_n^{-1} f \rangle \le 3\ell + \frac{4W^2}{\ell} + \frac{W^2}{\ell^2} \le \frac{8 W^2}{\ell},
\]
which implies the lower bound on $(J_n)_{ii}$. The matrix $H^{(n)}$ has independent entries up to the Hermitian symmetry, and $H^{(n)}_{ii}$ is a real centered Gaussian variable with variance $(J_n)_{ii}$, whose density is bounded by $\mathsf d_i$. We conclude that
\[
 \sum_{i = 1}^n \mathsf d_i \le \frac{2W}{\sqrt \pi} \sum_{i = 1}^n \min(i, W)^{-1/2} \le \frac{2W}{\sqrt \pi} \bigl(2 \sqrt W + n W^{-1/2}\bigr) \le 3\bigl(W^{3/2} + n \sqrt W\bigr).
\]

For (c), set
\[
 i_0 = \bigl\lceil \theta_W^{-1} \log(4(1 + \eta^{-1})) \bigr\rceil.
\]
Each term of $\Pi_n$ is bounded by $s_0^{-1}$. Therefore the terms with $i \le i_0$ contribute at most
\[
 \frac{i_0}{s_0} \le \frac{2W \log(4(1 + \eta^{-1})) + 1}{s_0} \le \frac{W}{s_0} \bigl(4 + 2 \log(1 + \eta^{-1})\bigr).
\]

For $i > i_0$, part (a) gives
\[
 \varsigma_i \le 2 e^{-\theta_W i_0} \le \frac{\eta}{2(1 + \eta)} \le \frac12,
\]
so that $1 - \varsigma_i \ge 1/2$ and
\[
 \frac{\varsigma_i}{\eta(1 - \varsigma_i) + s_0 \varsigma_i} \le \frac{2 \varsigma_i}{\eta} \le \frac{4 e^{-\theta_W i}}{\eta}.
\]
These terms therefore contribute at most
\[
 \frac{4}{\eta} \sum_{i > i_0} e^{-\theta_W i} \le \frac{4}{\eta} \cdot \frac{e^{-\theta_W i_0}}{e^{\theta_W} - 1} \le \frac{4}{\eta} \cdot \frac{\eta}{4 \theta_W} \le 2W \le \frac{2W}{s_0}.
\]
Adding the two contributions proves (c).
\end{proof}

\section{Coefficient bounds}\label{s:hist-coefficients}

The anchored identity contains the odd coordinates of the free site $S$ and, after differentiation, the local sources. The next lemma bounds the coefficients of determinants and inverses whose body is controlled, relative to a determinant that may vanish. We state it for a finite commutative algebra with a monomial basis, which covers the even part of a Grassmann algebra tensored with truncated polynomials in the source variables.

Let $\mathcal A$ be a finite-dimensional commutative algebra over $\C$ with a basis of \emph{monomials} that contains $1$, such that the product of two monomials is a monomial, minus a monomial, or zero, and such that every product of $m_{\mathcal A} + 1$ monomials different from $1$ vanishes. For $a \in \mathcal A$, let $|a|_1$ be the sum of the absolute values of the coefficients of $a$ in this basis. For a matrix $\mathcal N = \sum_\mu \mu \, \mathcal N_\mu$ with entries in $\mathcal A$, where $\mu$ runs over the monomials and the $\mathcal N_\mu$ are complex matrices, let $\|\mathcal N\|_1 = \sum_\mu \|\mathcal N_\mu\|$. These norms are submultiplicative, by the argument of \zcref{l:grass-norm}(a). We say that $\mathcal N$ has no constant term if $\mathcal N_1 = 0$.

\begin{lemma}\label{l:hist-coefficients}
In this setting, let $\mathcal N$ be a $d \times d$ matrix with entries in $\mathcal A$ and no constant term.
\begin{enumerate}[label=(\alph*)]
\item Let $A$ and $Y$ be Hermitian $d \times d$ matrices, and let $Y_+$ be a positive definite $d \times d$ matrix with $-Y_+ \le Y \le Y_+$. Then
\begin{equation}\label{e:hist-coef-det}
 |\det(A + \iu Y + \mathcal N)|_1 \le |\det(A + \iu Y_+)| \bigl(1 + d \|\mathcal N\|_1 \|Y_+^{-1}\|\bigr)^{m_{\mathcal A}}.
\end{equation}
\item Let $\mathbf B$ be an invertible complex $d \times d$ matrix, and set $\alpha = \|\mathbf B^{-1}\| \, \|\mathcal N\|_1$. Then $\mathbf B - \mathcal N$ is invertible over $\mathcal A$, and
\begin{equation}\label{e:hist-coef-inverse}
 \|(\mathbf B - \mathcal N)^{-1}\|_1 \le \|\mathbf B^{-1}\| (1 + \alpha)^{m_{\mathcal A}}.
\end{equation}
If, moreover, every $\mathcal N_\mu$ has rank at most $m_0$, then
\begin{equation}\label{e:hist-coef-ratio}
 \Bigl|\frac{\det \mathbf B}{\det(\mathbf B - \mathcal N)}\Bigr|_1 \le \bigl(1 + (m_0 + m_{\mathcal A}) \alpha\bigr)^{m_{\mathcal A}}.
\end{equation}
\end{enumerate}
\end{lemma}

The case $\mathcal N = 0$ of \eqref{e:hist-coef-det} is the bound $|\det(A + \iu Y)| \le |\det(A + \iu Y_+)|$, which holds also when $\det(A + \iu Y) = 0$.

\begin{proof}
Each of the three quantities is obtained by substituting $t_\mu = \mu$ into a formal power series in commuting variables $t_\mu$, one for each monomial $\mu \ne 1$, whose constant term is the value at $\mathcal N = 0$. This substitution is a ring homomorphism from formal power series to $\mathcal A$, since only the terms of total degree at most $m_{\mathcal A}$ survive it. Since every product of monomials has norm at most one, the norm $| \cdot |_1$ of the result is bounded by the sum of the absolute values of the coefficients of total degree at most $m_{\mathcal A}$.

We begin with (a). Set
\[
\begin{gathered}
 A' = Y_+^{-1/2} A Y_+^{-1/2}, \\
 Y' = Y_+^{-1/2} Y Y_+^{-1/2}, \\
 Q_+ = \tfrac12 (\Id + Y'), \\
 U = (A' + \iu \Id)^{-1}(A' - \iu \Id).
\end{gathered}
\]
Then $0 \le Q_+ \le \Id$, $U$ is unitary, and
\[
 (A' + \iu \Id)^{-1}(A' + \iu Y') = Q_+ + U(\Id - Q_+).
\]
Let $(e_a)$ be an orthonormal eigenbasis of $Q_+$, with eigenvalues $q_a \in [0, 1]$. In this basis, the $a$th column of this matrix is
\[
 q_a e_a + (1 - q_a) U e_a,
\]
which has norm at most one.

The matrices
\[
 \mathcal N_\mu' = (A' + \iu \Id)^{-1} Y_+^{-1/2} \mathcal N_\mu Y_+^{-1/2}
\]
have norm at most $\|\mathcal N_\mu\| \|Y_+^{-1}\|$, and we have
\[
 \det\Bigl(A + \iu Y + \sum_\mu t_\mu \mathcal N_\mu\Bigr) = \det(A + \iu Y_+) \det\Bigl(Q_+ + U(\Id - Q_+) + \sum_\mu t_\mu \mathcal N_\mu'\Bigr),
\]
where we used the identity
\[
 \det Y_+ \det(A' + \iu \Id) = \det\bigl(Y_+^{1/2} (A' + \iu \Id) Y_+^{1/2}\bigr) = \det(A + \iu Y_+) .
\]

We expand the last determinant by columns in the basis $(e_a)$. Let $\nu = (\nu_\mu)$ be a multi-index of total degree $r$. The coefficient of $\prod_\mu t_\mu^{\nu_\mu}$ is a sum of $d!/((d - r)! \prod_\mu \nu_\mu!)$ determinants, in which $\nu_\mu$ of the columns are columns of $\mathcal N_\mu'$ and the others are columns of $Q_+ + U(\Id - Q_+)$. By Hadamard's inequality, each of them is bounded in modulus by $\prod_\mu (\|\mathcal N_\mu\| \|Y_+^{-1}\|)^{\nu_\mu}$. Summing over $\nu$ with $|\nu| = r$, and using the multinomial theorem and $d!/(d - r)! \le d^r$, we find that the coefficients of degree $r$ contribute at most
\[
 |\det(A + \iu Y_+)| \, \frac{(d \|\mathcal N\|_1 \|Y_+^{-1}\|)^r}{r!}.
\]
Summing over $r \le m_{\mathcal A}$ and using $1/r! \le \binom{m_{\mathcal A}}{r}$, we obtain \eqref{e:hist-coef-det}.

We now prove (b). Set $\widetilde{\mathcal N}_\mu = \mathbf B^{-1} \mathcal N_\mu$, so that
\[
 \sum_\mu \|\widetilde{\mathcal N}_\mu\| \le \|\mathbf B^{-1}\| \sum_\mu \|\mathcal N_\mu\| = \alpha.
\]

Every entry of $(\mathbf B^{-1} \mathcal N)^{m_{\mathcal A} + 1}$ is a sum of products of $m_{\mathcal A} + 1$ monomials different from $1$, and therefore
\[
 (\mathbf B^{-1} \mathcal N)^{m_{\mathcal A} + 1} = 0.
\]
It follows that the finite geometric series
\[
 (\mathbf B - \mathcal N)^{-1} = \sum_{p = 0}^{m_{\mathcal A}} (\mathbf B^{-1} \mathcal N)^p \mathbf B^{-1}
\]
is the inverse. Its norm satisfies
\[
 \|(\mathbf B - \mathcal N)^{-1}\|_1 \le \|\mathbf B^{-1}\| \sum_{p = 0}^{m_{\mathcal A}} \alpha^p \le \|\mathbf B^{-1}\| (1 + \alpha)^{m_{\mathcal A}},
\]
which is \eqref{e:hist-coef-inverse}.

Next, we prove \eqref{e:hist-coef-ratio}. As formal power series,
\[
 \frac{\det \mathbf B}{\det\bigl(\mathbf B - \sum_\mu t_\mu \mathcal N_\mu\bigr)} = \det\Bigl(\Id - \sum_\mu t_\mu \widetilde{\mathcal N}_\mu\Bigr)^{-1} = \exp\Bigl(\sum_{l \ge 1} \frac1l \Tr\Bigl(\sum_\mu t_\mu \widetilde{\mathcal N}_\mu\Bigr)^l\Bigr).
\]

A product $\widetilde{\mathcal N}_{\mu_1} \cdots \widetilde{\mathcal N}_{\mu_l}$ has rank at most $m_0$, and therefore its trace has modulus at most $m_0 \prod_i \|\widetilde{\mathcal N}_{\mu_i}\|$. The coefficients of the exponent are therefore dominated in modulus by those of the series
\[
 -m_0 \log\Bigl(1 - \sum_\mu \|\widetilde{\mathcal N}_\mu\| t_\mu\Bigr) = m_0 \sum_{l \ge 1} \frac1l \Bigl(\sum_\mu \|\widetilde{\mathcal N}_\mu\| t_\mu\Bigr)^l .
\]
Since the exponential has nonnegative Taylor coefficients, the coefficients of the left side are dominated by those of $(1 - \sum_\mu \|\widetilde{\mathcal N}_\mu\| t_\mu)^{-m_0}$. For $p \le m_{\mathcal A}$, the coefficients of total degree $p$ of the latter series sum to
\[
 \binom{m_0 + p - 1}{p} \Bigl(\sum_\mu \|\widetilde{\mathcal N}_\mu\|\Bigr)^p \le \frac{((m_0 + m_{\mathcal A}) \alpha)^p}{p!}.
\]
Summing over $p \le m_{\mathcal A}$ as in part (a), we obtain \eqref{e:hist-coef-ratio}.
\end{proof}

We now apply this lemma to the onsite jets. The following bound is far from optimal near the saddle manifold, where \zcref{l:end-onsite} is sharper. However, it holds on the whole cycle. We use it to bound the first step $F_1 = w_1$ of a chain, whose norm is an integral over all of $\mathcal S$.

\begin{lemma}\label{l:hist-marked-onsite}
Let $m \ge 0$ and $\eta \in (0, 1]$, and let $w = w_\Gamma[Y_1, \dots, Y_m]$ be an onsite jet. Set $A_1 = 2(4k^2 + m)^2$. Then at every point of $\mathcal S$,
\begin{equation}\label{e:hist-marked-onsite}
 |w|_{1; h} \le C v_{\mathcal S}^{A_1} \exp\Bigl[-\frac14 \|P_0\|_{\rm HS}^2 - \frac18 \|M\|_{\rm HS}^2 - \eta v_{\mathcal S}\Bigr],
\end{equation}
where $C$ depends only on $k$, $m$, and $C_\Gamma$. In particular,
\[
 \sup_{\mathcal S} |w|_{1; h} \le C \eta^{-A_1}, \qquad \|w\|_{\mathcal H_{-p}(\mathcal S)} \le C \eta^{-A_1 - k^2} \quad \text{for all } p \ge 0.
\]
\end{lemma}

\begin{proof}
Let $S \in \mathcal S$. We work in the algebra $\mathcal A$ obtained from the even part of the Grassmann algebra generated by the transported odd coordinates \eqref{e:hist-transported} by adjoining commuting variables $t_1, \dots, t_m$ with $t_l^2 = 0$. Its monomials are the products of $h$-scaled monomials of even degree with monomials in the $t_l$, so that $| \cdot |_1 = | \cdot |_{1; h}$ on the even Grassmann part, and $m_{\mathcal A} = 4k^2 + m$. The onsite jet $w$ is the coefficient of $t_1 \cdots t_m$ in
\[
 \tilde w = e^{-\Str(S^2)/2 - \iu \eta \Str(S \hat \Gamma)} \, \Sdet\Bigl(E - S + \sum_l t_l Y_l\Bigr)^{-1},
\]
so that $|w|_{1; h} \le |\tilde w|_1$. We will bound the superdeterminant and the exponential factor in turn.

\textit{The BB block.} Recall from \eqref{e:hist-blocks} that
\[
 E - S_{BB} = \kappa \Id - P_0 + \iu s \Lambda_B \mathsf g^2.
\]
By \eqref{e:hist-congruence} with $t = \kappa$, we have
\[
 E \Id - S_{BB} = \Lambda_B \mathsf g B_0 \mathsf g, \qquad B_0 = \kappa \Lambda_B - L + \iu s \Id, \qquad L = \mathsf g^{-1} \Lambda_B P_0 \mathsf g^{-1}.
\]
Therefore the BB block of $E - S + \sum_l t_l Y_l$ is
\[
 \mathbf B_t = \Lambda_B \mathsf g (B_0 - \mathcal N_B) \mathsf g, \qquad \mathcal N_B = -\sum_{l = 1}^m t_l \, \mathsf g^{-1} \Lambda_B Y_l^B \mathsf g^{-1}.
\]

Since $\kappa \Lambda_B - L$ is Hermitian, the first bound in \eqref{e:hist-resolvent} implies that $\|B_0^{-1}\| \le s^{-1} \le 2$. By \eqref{e:hist-boost-props}, $\|\mathcal N_B\|_1 \le 3 m v_{\mathcal S}$, and every coefficient of $\mathcal N_B$ has rank at most $2k$. We apply \zcref{l:hist-coefficients}(b) with $\mathbf B = B_0$ and $\mathcal N = \mathcal N_B$, for which $\alpha \le 6 m v_{\mathcal S}$, and the lemma yields
\begin{equation}\label{e:hist-marked-BB}
 \Bigl|\frac{\det B_0}{\det(B_0 - \mathcal N_B)}\Bigr|_1 \le (1 + C v_{\mathcal S})^{m_{\mathcal A}}, \qquad \|(B_0 - \mathcal N_B)^{-1}\|_1 \le 2(1 + 6m v_{\mathcal S})^{m_{\mathcal A}}.
\end{equation}

\textit{The Schur complement.} By \eqref{e:hist-transported}, we have $S_{BF} = \Lambda_B \mathsf g O_1$ and $S_{FB} = O_2 \mathsf g$. By \zcref{l:grass-sdet}(a),
\[
 \Sdet\Bigl(E - S + \sum_l t_l Y_l\Bigr)^{-1} = \frac{\det\bigl(\mathbf F_t - O_2 \mathsf g \mathbf B_t^{-1} \Lambda_B \mathsf g O_1\bigr)}{\det \mathbf B_t}, \qquad \mathbf F_t = \kappa \Id - \iu M + \sum_l t_l Y_l^F.
\]
Here
\[
 \mathsf g \mathbf B_t^{-1} \Lambda_B \mathsf g = (B_0 - \mathcal N_B)^{-1}, \qquad \det \mathbf B_t = \det(\Lambda_B) \det(B_0 - \mathcal N_B),
\]
where we used $\det \mathsf g = 1$. Thus the numerator is the determinant of $\kappa \Id - \iu M + \mathcal N_F$, where
\[
 \mathcal N_F = \sum_l t_l Y_l^F - O_2 (B_0 - \mathcal N_B)^{-1} O_1
\]
has no constant term.

Each odd term of $\mathcal N_F$ is the product of two transported odd coordinates, each of norm $h$, with a matrix of norm at most $\|(B_0 - \mathcal N_B)^{-1}\|_1$. By \eqref{e:hist-marked-BB}, we have
\[
 \|\mathcal N_F\|_1 \le m + (2k)^4 h^2 \|(B_0 - \mathcal N_B)^{-1}\|_1 \le C (1 + v_{\mathcal S})^{m_{\mathcal A}}.
\]
We apply \zcref{l:hist-coefficients}(a) to the matrix
\[
 M + \iu \kappa \Id + \iu \mathcal N_F = \iu(\kappa \Id - \iu M + \mathcal N_F),
\]
with $A = M$, $Y = \kappa \Id$, and $Y_+ = \Id$. Writing $\mu_1, \dots, \mu_{2k}$ for the eigenvalues of $M$, we find
\[
 \bigl|\det(\kappa \Id - \iu M + \mathcal N_F)\bigr|_1 \le |\det(M + \iu \Id)| \bigl(1 + 2k \|\mathcal N_F\|_1\bigr)^{m_{\mathcal A}} \le C v_{\mathcal S}^{m_{\mathcal A}^2} \prod_{j = 1}^{2k} (1 + \mu_j^2)^{1/2}.
\]
Combining this with \eqref{e:hist-marked-BB} and $|\det B_0| = |\det(E - S_{BB})|$, we obtain
\begin{equation}\label{e:hist-marked-sdet}
 \Bigl|\Sdet\Bigl(E - S + \sum_l t_l Y_l\Bigr)^{-1}\Bigr|_1 \le \frac{C v_{\mathcal S}^{A_1}}{|\det(E - S_{BB})|} \prod_{j = 1}^{2k} (1 + \mu_j^2)^{1/2}.
\end{equation}

\textit{The exponential factor.} We have
\begin{equation}\label{e:hist-odd-trace}
\begin{gathered}
 \Str(S^2) = \Tr S_{BB}^2 - \Tr S_{FF}^2 + 2 \Tr(S_{BF} S_{FB}), \\
 \Tr(S_{BF} S_{FB}) = \Tr(\Lambda_B \mathsf g O_1 O_2 \mathsf g) = \Tr(\Lambda_B O_1 O_2),
\end{gathered}
\end{equation}
where we used $\mathsf g \Lambda_B \mathsf g = \Lambda_B$ in the last identity. The odd trace has norm at most $4k^2 h^2 \le 4k^2$, and \zcref{l:grass-norm}(e) shows that the odd factor $e^{-\Tr(S_{BF} S_{FB})}$ has norm at most $e^{4k^2}$. The damping involves only the even blocks of $S$, since $\hat \Gamma$ has zero odd blocks.

We now bound the body. The computation in the proof of \zcref{l:hist-coercivity} gives
\[
 \frac{|e^{-\Tr S_{BB}^2/2}|}{|\det(E - S_{BB})|} = e^{-V_\kappa(P_0) - k(\kappa^2 - s^2)}, \qquad |e^{\Tr S_{FF}^2/2}| = e^{k \kappa^2 - \Tr M^2/2}.
\]
For the damping, we have
\[
 \Str(S \hat \Gamma) = \Tr(S_{BB} \Lambda_B) - \Tr(S_{FF} \hat \Gamma_F), \qquad \Tr(\Lambda_B \mathsf g^2 \Lambda_B) = \Tr \mathsf g^2 = s^{-1}(v_{\mathcal S} - 1),
\]
where we used \eqref{e:hist-boost-props}. Since $\Tr(P_0 \Lambda_B)$ is real, we find
\[
 \Re\bigl(-\iu \eta \Tr(S_{BB} \Lambda_B)\bigr) = -\eta (v_{\mathcal S} - 1), \qquad |\eta \Tr(S_{FF} \hat \Gamma_F)| \le \eta C_\Gamma (2k + \|M\|_1).
\]

Using these bounds, \eqref{e:hist-marked-sdet}, $\eta \le 1$, and \zcref{l:hist-coercivity} in the form $V_\kappa(P_0) \ge \frac14 \|P_0\|_{\rm HS}^2$, we conclude that
\[
 |\tilde w|_1 \le C v_{\mathcal S}^{A_1} \exp\Bigl[-\frac14 \|P_0\|_{\rm HS}^2 - \eta v_{\mathcal S} + C_\Gamma \|M\|_1\Bigr] \prod_{j = 1}^{2k} e^{(s^2 - \mu_j^2)/2} (1 + \mu_j^2)^{1/2}.
\]
Finally, for real $\mu$ we have
\[
 e^{-\mu^2/2 + C_\Gamma |\mu|} (1 + \mu^2)^{1/2} \le C e^{-\mu^2/8},
\]
and \eqref{e:hist-marked-onsite} follows.

The supremum bound follows from \eqref{e:hist-marked-onsite} and
\[
 \sup_{v_{\mathcal S} \ge 1} v_{\mathcal S}^{A_1} e^{-\eta v_{\mathcal S}} \le \Bigl(\frac{A_1}{e \eta}\Bigr)^{A_1}.
\]
To bound the norm, we use $|w|_{2; h} \le |w|_{1; h}$ and $v_{\mathcal S}^{-2p} \le 1$, we integrate the Gaussian factors in $P_0$ and $M$, and we use $v_{\mathcal S} \ge 1 + \|X\|_{\rm HS}$, which follows from \zcref{l:rep-cycle}(a). Since $X$ ranges over a real vector space of dimension $2k^2$, we obtain
\[
 \|w\|_{\mathcal H_{-p}(\mathcal S)}^2 \le C \int v_{\mathcal S}^{2A_1} e^{-2\eta v_{\mathcal S}} \dd X \le C \eta^{-2A_1 - 2k^2}. \qedhere
\]
\end{proof}

\section{The a priori bound on partial chains}\label{s:hist-bound}

We now state the main result of this section. Recall that $r_W = h \log W$, as in \eqref{e:hist-scales}. For a constant $C_1 > 0$, we define
\begin{equation}\label{e:hist-EW}
 \mathcal E_W(\eta) = C_1 \Bigl(\sqrt W + r_W W \bigl(1 + \log(1 + \eta^{-1})\bigr) + \eta W + N \eta^2\Bigr).
\end{equation}

\begin{theorem}\label{t:hist-bound}
Fix integers $k \ge 1$ and $d \ge 0$, and fix $C_\Gamma, C_X \ge 1$. There exist $p, A, C_1$ and $W_0$, depending only on $k$, $d$, $C_\Gamma$, and $C_X$, such that the following holds for all $W \ge W_0$. Let $N \le C_X W^2$, $|E| \le 1/2$, and $0 < \eta \le C_X W^{-2}$, and let $\hat \Gamma$ be a normalized source as in \eqref{e:hist-normalized}, with $\Tr \hat \Gamma_F = 0$ and $\|\hat \Gamma_F\| \le C_\Gamma$. Then every marked partial chain $F_j$ of length $1 \le j \le N$ and total order at most $d$ satisfies
\begin{equation}\label{e:hist-bound}
 \|F_j\|_{\mathcal H_{-p}(\mathcal S)} + \|K_{\tau_{\rm phys}} F_j\|_{\mathcal H_{-p}(\mathcal S)} \le W^A (1 + \eta^{-1})^A e^{\mathcal E_W(\eta)},
\end{equation}
uniformly in the positions and the directions of the marks.
\end{theorem}

We have $r_W W = \sqrt W \log W$ and $N \eta^2 \le C_X^3 W^{-2}$. If moreover $\eta \ge W^{-C}$ for some constant $C$, then $\log(1 + \eta^{-1}) \le (C + 1) \log W$, and the right side of \eqref{e:hist-bound} is at most $\exp(C \sqrt W (\log W)^2) = e^{o(W)}$. This is the case in the applications of \zcref{s:assembly}, where $\eta = \eps/a_N \asymp W^{-2}$, so that $(1 + \eta^{-1})^A$ is a power of $W$. Every marked chain in the analytic transpose order of \zcref{d:rep-chain} is of the form $K_{\tau_{\rm phys}} F_j$, so the theorem also covers that order.

The proof combines two estimates. The first is a bound on the coefficients of the anchored marked chains on the \emph{core}
\begin{equation}\label{e:hist-core}
 \mathcal K_W = \bigl\{ S \in \mathcal S : \|P_0\|_{\rm HS} \le r_W, \ \bigl||\mu| - s\bigr| \le r_W \text{ for every eigenvalue } \mu \text{ of } M \bigr\},
\end{equation}
which contains a neighborhood of the BB saddle orbit in every FF signature of the saddle manifold. The second is the contraction of one step away from the core. In the proofs below we assume that $W$ is so large that $\eta \le C_X W^{-2} \le s/2$ and $r_W \le 1/2$.

\subsection{Local sources in the anchored identity}

To bound marked chains on the core, we need the anchored identity \eqref{e:hist-anchored} with local sources inserted, which is the second part of \zcref{p:rep-anchored}. We restate it in the form used below. Let $F_n$ be a marked partial chain whose marked step $j_a$ carries the directions $Y_{a, 1}, \dots, Y_{a, m_a}$, and let $i_a = n + 1 - j_a$ be the corresponding site of the anchored chain. We introduce commuting variables $t_{a, l}$ with $t_{a, l}^2 = 0$, and we set
\begin{equation}\label{e:hist-Mn-marked}
 \mathbb M_n^t(S) = \mathbb M_n(S) + \sum_{a, l} t_{a, l} \, e_{i_a} e_{i_a}^* \otimes Y_{a, l},
\end{equation}
where $e_i$ is the $i$th standard basis vector of $\C^n$.

\begin{lemma}\label{l:hist-jets}
Let $n \ge 1$, let $F_n$ be a marked partial chain, and let $S \in \mathcal S$. Then $(K_{\tau_{\rm phys}} F_n)(S)$ is the coefficient of $\prod_{a, l} t_{a, l}$ in
\begin{equation}\label{e:hist-jet-HS}
 \mathcal G_n(S) \, \E \Sdet\bigl[\mathbb M_n^t(S)\bigr]^{-1},
\end{equation}
where the expectation is taken coefficientwise.
\end{lemma}

\begin{proof}
For a complex vector $\zeta = (\zeta_{a, l})$, let $\mathbb M_n^\zeta(S)$ be defined by \eqref{e:hist-Mn-marked} with $\zeta$ in place of $t$. The function $K_{\tau_{\rm phys}} F_n$ is the function $\ell_n^{(\alpha)}$ of \zcref{p:rep-anchored}, for the derivatives $\partial_{\zeta_{a, 1}} \cdots \partial_{\zeta_{a, m_a}}$ at $\zeta = 0$ in the directions $Y_{a, 1}, \dots, Y_{a, m_a}$ at the site $i_a$, which are linear combinations of the derivatives in the entries of $Y_{i_a}$. By \zcref{p:rep-anchored}, we therefore have
\[
 (K_{\tau_{\rm phys}} F_n)(S) = \partial_\zeta^{\mathbf 1} \Bigl[\mathcal G_n(S) \, \E \Sdet\bigl[\mathbb M_n^\zeta(S)\bigr]^{-1}\Bigr]\Big|_{\zeta = 0} ,
\]
where $\partial_\zeta^{\mathbf 1}$ is the mixed derivative of first order in each $\zeta_{a, l}$.

It remains to identify this derivative with the coefficient of $\prod t_{a, l}$ in \eqref{e:hist-jet-HS}. After multiplication by $\Id_n \otimes \Lambda_B$, the BB block of $\mathbb M_n(S)$ has imaginary part at least $\min_i \eta (1 - \varsigma_i) > 0$, uniformly in $H^{(n)}$, by the remark after \zcref{p:rep-anchored}. Consider the polydisk
\[
 \mathcal D_\zeta = \Bigl\{ \zeta : \sum_l |\zeta_{a, l}| \le \tfrac12 \min_i \eta(1 - \varsigma_i) \text{ for all } a \Bigr\}.
\]

The local BB sources keep half of this margin on $\mathcal D_\zeta$. There, $\Sdet[\mathbb M_n^\zeta(S)]^{-1}$ is holomorphic in $\zeta$ for every $H^{(n)}$, the inverse of its BB block is bounded uniformly in $H^{(n)}$, and its coefficients are bounded by a polynomial in $\|H^{(n)}\|$. Dominated convergence therefore allows us to differentiate under the expectation. Finally, for a function holomorphic near $\zeta = 0$, the mixed derivative $\partial_\zeta^{\mathbf 1}$ at zero is the coefficient of $\prod t_{a, l}$ in its Taylor expansion evaluated at $\zeta = t$, since $t_{a, l}^2 = 0$. This completes the proof.
\end{proof}

\subsection{The bound on the core}

\begin{lemma}\label{l:hist-core}
In the setting of \zcref{t:hist-bound}, there exist $A$, $p_0$, and $C_1$, depending only on $k$, $d$, $C_\Gamma$, and $C_X$, such that for all marked partial chains $F_n$ with $0 \le n \le N - 1$ and total order at most $d$, and all $S \in \mathcal K_W$,
\begin{equation}\label{e:hist-core-bound}
 |(K_{\tau_{\rm phys}} F_n)(S)|_{1; h} \le W^A (1 + \eta^{-1})^A v_{\mathcal S}^{p_0} e^{\mathcal E_W(\eta)},
\end{equation}
with $\mathcal E_W(\eta)$ given by \eqref{e:hist-EW}.
\end{lemma}

\begin{proof}
For $n = 0$ we have $K_{\tau_{\rm phys}} F_0 = 1$, and there is nothing to prove. Let $n \ge 1$ and $S \in \mathcal K_W$. Let $\mathcal A$ be the algebra of the proof of \zcref{l:hist-marked-onsite}, with the variables $t_{a, l}$ of \eqref{e:hist-Mn-marked} in place of the $t_l$, so that $m_{\mathcal A} \le 4k^2 + d$. By \zcref{l:hist-jets}, it suffices to bound the norm $| \cdot |_1$ in $\mathcal A$ of \eqref{e:hist-jet-HS}. Since the expectation is taken coefficientwise, this norm is at most
\[
 |\mathcal G_n(S)|_{1; h} \, \E \bigl|\Sdet[\mathbb M_n^t(S)]^{-1}\bigr|_1.
\]
We bound the second factor in four steps, and the first factor at the end. Throughout the proof, we write $D_\varsigma = \eta(\Id_n - \varsigma)$, and we recall that $\|D_\varsigma\| \le \eta$.

\textit{The blocks.} Using \eqref{e:hist-blocks} and $\hat \Gamma_{BB} = \Lambda_B$, we see that the BB block of $\mathbb M_n(S)$ is the matrix $\mathbf B$ of \eqref{e:hist-B}, with
\begin{equation}\label{e:hist-core-A}
 A = E \Id_n - \kappa \varsigma - H^{(n)}, \qquad Z = P_0, \qquad s_0 = s, \qquad r = r_W.
\end{equation}

We write the FF block of $\mathbb M_n(S)$ as $\mathbf F = X_F + \iu Y_F$, with the Hermitian matrices
\[
 X_F = A \otimes \Id + D_\varsigma \otimes \gamma_1, \qquad Y_F = D_\varsigma \otimes \gamma_2 - \varsigma \otimes M,
\]
where $\gamma_1$ and $\gamma_2$ are as in \eqref{e:hist-ff-source}, and the odd blocks of $\mathbb M_n(S)$ are given by $-\varsigma \otimes S_{BF}$ and $-\varsigma \otimes S_{FB}$. In $\mathbb M_n^t(S)$, the blocks $\mathbf B$ and $\mathbf F$ are replaced by
\[
 \mathbf B_t = \mathbf B + \sum_{a, l} t_{a, l} \, e_{i_a} e_{i_a}^* \otimes Y_{a, l}^B, \qquad \mathbf F_t = \mathbf F + \sum_{a, l} t_{a, l} \, e_{i_a} e_{i_a}^* \otimes Y_{a, l}^F.
\]

By \zcref{l:hist-bb} and \eqref{e:hist-boost-props}, $\mathbf B$ is invertible, uniformly in $H^{(n)}$, with
\begin{equation}\label{e:hist-core-Binv}
 \|\mathbf B^{-1}\| \le \max\{\eta^{-1}, 3 s^{-1} v_{\mathcal S}\} \le 4v_{\mathcal S}/\eta.
\end{equation}

\textit{Odd coefficients and marks.} We apply \zcref{l:hist-coefficients}(b) to $\mathbf B_t = \mathbf B - \mathcal N_B$, where $\|\mathcal N_B\|_1 \le d$ and every coefficient of $\mathcal N_B$ has rank at most $2k$. By \eqref{e:hist-core-Binv}, we have $\alpha \le 4d v_{\mathcal S}/\eta$, and the lemma yields
\begin{equation}\label{e:hist-core-marks}
 \Bigl|\frac{\det \mathbf B}{\det \mathbf B_t}\Bigr|_1 \le \Bigl(1 + \frac{C v_{\mathcal S}}{\eta}\Bigr)^{m_{\mathcal A}}, \qquad \|\mathbf B_t^{-1}\|_1 \le \frac{4v_{\mathcal S}}{\eta} \Bigl(1 + \frac{4d v_{\mathcal S}}{\eta}\Bigr)^{m_{\mathcal A}}.
\end{equation}

By \eqref{e:hist-transported}, we may write the odd blocks as
\[
 -\varsigma \otimes S_{BF} = -(\Id_n \otimes \Lambda_B \mathsf g)(\varsigma \otimes O_1), \qquad -\varsigma \otimes S_{FB} = -(\varsigma \otimes O_2)(\Id_n \otimes \mathsf g) .
\] Then \zcref{l:grass-sdet}(a) yields
\[
 \Sdet\bigl[\mathbb M_n^t(S)\bigr]^{-1} = \frac{\det(\mathbf F + \mathcal N_F)}{\det \mathbf B_t},
\]
where
\[
 \mathcal N_F = \mathbf F_t - \mathbf F - (\varsigma \otimes O_2)(\Id_n \otimes \mathsf g) \mathbf B_t^{-1} (\Id_n \otimes \Lambda_B \mathsf g)(\varsigma \otimes O_1)
\]
has no constant term. Its odd part is a sum of $(2k)^4$ terms, each the product of two transported odd coordinates with a matrix of norm at most $\|\mathsf g\|^2 \|\mathbf B_t^{-1}\|_1$. The two coordinates contribute $h^2 \le 1$, and \eqref{e:hist-boost-props} implies that
\[
 \|\mathsf g\|^2 = \|\mathsf g^2\| \le 3 v_{\mathcal S}.
\]
Using \eqref{e:hist-core-marks}, we find
\begin{equation}\label{e:hist-core-NF}
 \|\mathcal N_F\|_1 \le d + (2k)^4 \cdot 3v_{\mathcal S} \cdot \frac{4v_{\mathcal S}}{\eta} \Bigl(1 + \frac{4d v_{\mathcal S}}{\eta}\Bigr)^{m_{\mathcal A}} \le C \Bigl(\frac{v_{\mathcal S}}{\eta}\Bigr)^{m_{\mathcal A} + 2}.
\end{equation}

\textit{The fermionic determinant.} Let $c_+ = \max(1, \|\gamma_2\|)$, and set
\[
 Y_+ = c_+ D_\varsigma + (s + r_W) \varsigma.
\]
Every eigenvalue of $M$ has modulus at most $s + r_W$ on $\mathcal K_W$. Using also $\eta \le s$, we find
\[
 -Y_+ \otimes \Id \le Y_F \le Y_+ \otimes \Id, \qquad Y_+ \ge D_\varsigma + s\varsigma \ge \min(\eta, s) \Id = \eta \Id.
\]

We apply \zcref{l:hist-coefficients}(a) to $X_F + \iu Y_F + \mathcal N_F$, with the envelope $Y_+ \otimes \Id$ and the matrix size $2kn \le 2k C_X W^2$. Using \eqref{e:hist-core-NF}, we find
\[
 |\det(\mathbf F + \mathcal N_F)|_1 \le \bigl|\det(X_F + \iu Y_+ \otimes \Id)\bigr| \Bigl(1 + C W^2 \Bigl(\frac{v_{\mathcal S}}{\eta}\Bigr)^{m_{\mathcal A} + 3}\Bigr)^{m_{\mathcal A}}.
\]

We diagonalize $\gamma_1$ by a unitary in the flavor space, with eigenvalues $u_1, \dots, u_{2k}$, which satisfy
\[
 |u_a| \le C_\Gamma, \qquad \sum_{a = 1}^{2k} u_a = \Tr \gamma_1 = 0.
\]
In this basis, we have
\begin{equation}\label{e:hist-ff-body}
 \bigl|\det(X_F + \iu Y_+ \otimes \Id)\bigr| = \prod_{a = 1}^{2k} |\det(A + u_a D_\varsigma + \iu Y_+)|.
\end{equation}

\textit{Comparison of the determinants.} We compare each factor in \eqref{e:hist-ff-body} with $|\det(A + \iu(D_\varsigma + s\varsigma))|$, which appears in \eqref{e:hist-B-det}, in three steps. First, for $u \in \R$, set
\[
 \ell(u) = \log |\det(A + u D_\varsigma + \iu Y_+)|, \qquad R_u = (A + u D_\varsigma + \iu Y_+)^{-1}.
\]
Since $\|D_\varsigma\| \le \eta$ and $\|Y_+^{-1}\| \le \eta^{-1}$, the second bound in \eqref{e:hist-shift} implies that
\[
 |\ell''(u)| \le \|D_\varsigma\|^2 \|Y_+^{-1}\| \Tr(-\Im R_u) \le \eta \Tr(-\Im R_u), \qquad u \in \R.
\]
Using Taylor's formula and the tracelessness of $\gamma_1$, we find
\[
 \sum_{a = 1}^{2k} \ell(u_a) - 2k \ell(0) = \sum_{a = 1}^{2k} u_a^2 \int_0^1 (1 - x) \ell''(x u_a) \dd x \le C_\Gamma^2 \eta \sum_{a = 1}^{2k} \int_0^1 \Tr(-\Im R_{x u_a}) \dd x.
\]

This is the step that uses the tracelessness of the FF source. Without it, the left side would contain the linear term $\ell'(0) \sum_a u_a$, which \eqref{e:hist-shift} bounds only by $C \eta \Tr(Y_+^{-1}) \le C n$, and the resulting factor $e^{C n}$ could be as large as $e^{C W^2}$.

Second, for $1 \le \tau \le c_+$, set
\[
 R'_\tau = \bigl(A + \iu(\tau D_\varsigma + (s + r_W)\varsigma)\bigr)^{-1}.
\]
By \eqref{e:hist-height}, we have
\[
 \frac{\dd}{\dd \tau} \log \bigl|\det\bigl(A + \iu(\tau D_\varsigma + (s + r_W)\varsigma)\bigr)\bigr| = \Tr\bigl(D_\varsigma (-\Im R'_\tau)\bigr) \le \eta \Tr(-\Im R'_\tau).
\]
Integrating from $1$ to $c_+$, we obtain
\[
 \ell(0) \le \log |\det(A + \iu(D_\varsigma + (s + r_W)\varsigma))| + \eta \int_1^{c_+} \Tr(-\Im R'_\tau) \dd \tau.
\]

Third, the upper bound in \eqref{e:hist-height} shows that the derivative in $\sigma \ge s$ of $\log |\det(A + \iu(D_\varsigma + \sigma \varsigma))|$ is bounded by
\[
 \Tr\bigl(\varsigma (D_\varsigma + \sigma\varsigma)^{-1}\bigr) \le \Tr\bigl(\varsigma(D_\varsigma + s\varsigma)^{-1}\bigr) = \Pi_n,
\]
where $\Pi_n$ is as in \zcref{l:hist-profile}(c) with $s_0 = s$. Integrating from $s$ to $s + r_W$, we find
\[
 \log |\det(A + \iu(D_\varsigma + (s + r_W)\varsigma))| \le \log |\det(A + \iu(D_\varsigma + s\varsigma))| + r_W \Pi_n.
\]

Combining the three steps with \eqref{e:hist-ff-body} and \eqref{e:hist-B-det}, we find
\begin{equation}\label{e:hist-quotient}
\begin{gathered}
 \frac{|\det(X_F + \iu Y_+ \otimes \Id)|}{|\det \mathbf B|} \le e^{4k r_W \Pi_n} e^{\eta \mathcal T_W}, \\
 \mathcal T_W = 2k \int_1^{c_+} \Tr(-\Im R'_\tau) \dd \tau + C_\Gamma^2 \sum_{a = 1}^{2k} \int_0^1 \Tr(-\Im R_{x u_a}) \dd x.
\end{gathered}
\end{equation}

\textit{Expectation.} The quantity $\mathcal T_W$ is a sum of $2k + 1$ integrals, over parameter intervals of length at most $c_+$, of $\lambda \Tr(-\Im R)$ with $\lambda \le 2k + C_\Gamma^2$. Each resolvent $R$ here is of the form of \zcref{l:hist-averaging}, with a deterministic real diagonal shift $Z_0 = u D_\varsigma$ or $Z_0 = 0$ and a deterministic diagonal $Y \ge \eta \Id$. We use H\"older's inequality for the $2k + 1$ terms, Jensen's inequality for the normalized parameter integrals, and Fubini's theorem. They show that $\E e^{\eta \mathcal T_W}$ is bounded by the supremum over the parameter of $\E e^{t_* \eta \Tr(-\Im R)}$, where
\[
 t_* = (2k + 1)(2k + C_\Gamma^2) c_+.
\]

The diagonal entries of $A = E \Id_n - \kappa \varsigma - H^{(n)}$ have densities bounded by the $\mathsf d_i$ of \zcref{l:hist-profile}(b). Applying \zcref{l:hist-averaging} with $c = 1$ and $t = t_*$, and using \zcref{l:hist-profile}(b), $n \le N \le C_X W^2$, and $\eta \le C_X W^{-2}$, we obtain
\[
 \E e^{\eta \mathcal T_W} \le \exp\Bigl(\pi (e^{t_*} - 1) \eta \sum_{i = 1}^n \mathsf d_i\Bigr) \le \exp\bigl(C \eta (W^{3/2} + N \sqrt W)\bigr) \le e^{C \sqrt W}.
\]
By \zcref{l:hist-profile}(c), we also have
\[
 4k r_W \Pi_n \le C r_W W \bigl(1 + \log(1 + \eta^{-1})\bigr).
\]
Combining these bounds with \eqref{e:hist-core-marks} and the bound on the fermionic determinant, we conclude that
\begin{equation}\label{e:hist-sdet-bound}
 \E \bigl|\Sdet\bigl[\mathbb M_n^t(S)\bigr]^{-1}\bigr|_1 \le C W^{2m_{\mathcal A}} \Bigl(\frac{v_{\mathcal S}}{\eta}\Bigr)^{C m_{\mathcal A}^2} \exp\Bigl(C \sqrt W + C r_W W \bigl(1 + \log(1 + \eta^{-1})\bigr)\Bigr).
\end{equation}

\textit{The Gaussian factor.} By \eqref{e:hist-odd-trace}, the odd part of the exponent of \eqref{e:hist-Gn} is the product of $-\sigma_n$ with $\Tr(\Lambda_B O_1 O_2)$. Using \zcref{l:hist-profile}(a), we bound its norm by
\[
 \sigma_n (2k)^2 h^2 \le 4W \cdot 4k^2 W^{-1} = 16 k^2.
\]
For the body, \zcref{l:rep-cycle}(c) with $P = \kappa \Id + P_0$ shows that
\[
 \Re \Str(S^2) = \Tr P_0^2 + 2\kappa \Tr P_0 + \Tr M^2 - 2k s^2 \qquad \text{on the body of } \mathcal S.
\]

On $\mathcal K_W$, every eigenvalue $\mu$ of $M$ and the trace of $P_0$ satisfy
\[
 s^2 - \mu^2 = (s - |\mu|)(s + |\mu|) \le 3 r_W, \qquad |\Tr P_0| \le \sqrt{2k} \|P_0\|_{\rm HS} \le \sqrt{2k} \, r_W.
\]
Using also $\sigma_n \le 4W$, we find
\[
 -\tfrac12 \sigma_n \Re \Str(S^2) \le C \sigma_n r_W \le C W r_W \qquad \text{on } \mathcal K_W.
\]
The computation of the damping in the proof of \zcref{l:hist-marked-onsite} and the bound $|\Str(\hat \Gamma^2)| \le C$ give
\[
 \Re\bigl(-\iu \eta \sigma_n \Str(S \hat \Gamma)\bigr) \le \eta \sigma_n C_\Gamma (2k + \|M\|_1) \le C \eta W, \qquad \frac{\eta^2 (n - \sigma_n)}{2} |\Str(\hat \Gamma^2)| \le C N \eta^2
\]
on $\mathcal K_W$. By \zcref{l:grass-norm}(e), we conclude that
\[
 |\mathcal G_n(S)|_{1; h} \le \exp\bigl(16k^2 + C W r_W + C \eta W + C N \eta^2\bigr) \qquad \text{for } S \in \mathcal K_W.
\]
Combining this bound with \eqref{e:hist-sdet-bound}, we conclude that \eqref{e:hist-core-bound} holds, where $C_1$ is the largest of the constants in the exponents.
\end{proof}

\subsection{Proof of the theorem}

\begin{proof}[Proof of \zcref{t:hist-bound}]
Let $\| \cdot \|$ denote the norm of $\mathcal H_{-p}(\mathcal S)$, where $p$ will be chosen below, and let $\1_{\mathcal K_W}$ and $\1_{\mathcal K_W^c}$ denote the indicator functions of $\mathcal K_W$ and of its complement. Set
\[
 a_j = \|\1_{\mathcal K_W^c} F_j\|, \qquad b_j = \|\1_{\mathcal K_W} F_j\|, \qquad 1 \le j \le N.
\]
Let $w_j$ be the onsite weight of the step $j$ in \eqref{e:hist-marked-chain}, so that
\[
 F_j = w_j K_{\tau_{\rm phys}} F_{j - 1}, \qquad 1 \le j \le N.
\]
Let $A_1$ be the largest of the constants $A_1 = 2(4k^2 + m)^2$ of \zcref{l:hist-marked-onsite} for $m \le d$. By that lemma, there exists a constant $C_2$ such that
\begin{equation}\label{e:hist-Qm}
 \sup_{\mathcal S} |w|_{1; h} \le Q_m, \qquad Q_m = C_2 (1 + \eta^{-1})^{A_1},
\end{equation}
for all onsite jets $w$ of order at most $d$, including the unmarked weight $w_\Gamma$.

\textit{The core.} By \zcref{l:grass-norm}(a), we have the pointwise bound
\[
 |F_j|_{1; h} \le |w_j|_{1; h} \, |K_{\tau_{\rm phys}} F_{j - 1}|_{1; h}.
\]
Using \eqref{e:hist-Qm} and \zcref{l:hist-core}, we find
\[
 |F_j|_{1; h} \le Q_m W^A (1 + \eta^{-1})^A v_{\mathcal S}^{p_0} e^{\mathcal E_W(\eta)} \qquad \text{on } \mathcal K_W.
\]

The coordinates $P_0$ and $M$ range over bounded sets on $\mathcal K_W$, while $X$ ranges over all off-diagonal Hermitian matrices. We choose $p = p_0 + k^2 + 1$. Using $|F_j|_{2; h} \le |F_j|_{1; h}$ and $v_{\mathcal S} \ge 1 + \|X\|_{\rm HS}$, we find
\begin{equation}\label{e:hist-core-norm}
 b_j \le Q_m W^A (1 + \eta^{-1})^A e^{\mathcal E_W(\eta)} \Bigl(C \int v_{\mathcal S}^{2p_0 - 2p} \dd X\Bigr)^{1/2} \le C Q_m W^A (1 + \eta^{-1})^A e^{\mathcal E_W(\eta)}.
\end{equation}

\textit{The far region.} Let $S \notin \mathcal K_W$. Then either $\|P_0\|_{\rm HS} > r_W$, or $M$ has an eigenvalue $\mu$ with $||\mu| - s| > r_W$. We claim that the escape function $\vartheta = \vartheta_B + \vartheta_F$ of \eqref{e:end-escape} satisfies $\vartheta(S) \ge c_\vartheta r_W^2$ in both cases, once $r_W \le r_{\rm esc}$, where $c_\vartheta > 0$ depends only on the choice of $\chi_0$ in \eqref{e:end-escape}. Both $\vartheta_B$ and $\vartheta_F$ are nonnegative.

In the first case, recall that the physical normal $\widetilde P = \operatorname{ch}_{\mathsf g} P_0$ of \eqref{e:end-boost-conj} satisfies $\|\widetilde P\|_{\rm HS} \ge \|P_0\|_{\rm HS}$. Recall also the lower bound in \eqref{e:end-chi0}, which holds since $\chi_0(0) = 0$ and $\chi_0'(0) > 0$. We let $c_0 > 0$ denote the constant $c$ of that bound, so that $\chi_0(x) \ge c_0 \min(x, 1)$ for all $x \ge 0$. Using this bound and the definition of $\vartheta_B$ in \eqref{e:end-escape}, we find
\[
 \vartheta(S) \ge \vartheta_B(S) = r_{\rm esc}^2 \chi_0\bigl(\|\widetilde P\|_{\rm HS}^2/r_{\rm esc}^2\bigr) \ge c_0 \min\bigl(\|\widetilde P\|_{\rm HS}^2, r_{\rm esc}^2\bigr) \ge c_0 r_W^2.
\]

In the second case, $\vartheta_F$ is the sum of the nonnegative terms $(\mu'^2 - s^2)^2/(1 + \mu'^2)$ over the eigenvalues $\mu'$ of $M$, and for the given $\mu$,
\[
 \frac{(\mu^2 - s^2)^2}{1 + \mu^2} = (|\mu| - s)^2 \, \frac{(|\mu| + s)^2}{1 + \mu^2} \ge s^2 r_W^2 \ge \tfrac12 r_W^2,
\]
where we used $(x + s)^2 \ge s^2 (1 + x^2)$ for $x \ge 0$ and $s \le 1$. This proves the claim, with $c_\vartheta = \min(c_0, 1/2)$.

We now bound one unmarked step on the far region. We apply \zcref{l:end-onsite} with $\Gamma = \hat \Gamma$, for which $\hat \Gamma_{BB} = \Lambda_B$ and $\|\hat \Gamma_{FF}\| \le C_\Gamma$. Since $\vartheta \ge c_\vartheta r_W^2$ off the core, the lemma implies that
\[
 |w_\Gamma|_{1; h} \le e^{C/W + C\eta - c c_\vartheta r_W^2} \qquad \text{on the complement of } \mathcal K_W.
\]
By \zcref{l:end-kinetic} with the weight $-p$, we have $\|K_{\tau_{\rm phys}}\| \le e^{C/W}$ on $\mathcal H_{-p}(\mathcal S)$.

Recall that $r_W^2 = (\log W)^2/W$ and $\eta \le C_X W^{-2}$. Therefore, for all sufficiently large $W$,
\begin{equation}\label{e:hist-far}
 \|\1_{\mathcal K_W^c} M_{w_\Gamma} K_{\tau_{\rm phys}}\| \le q_W, \qquad q_W = \exp\bigl[-c_2 (\log W)^2/W\bigr],
\end{equation}
with $c_2 = c c_\vartheta/2$. Note that the indicator acts on the output of the step, after the heat.

At a marked step $j$, we use \eqref{e:hist-Qm} and \zcref{l:end-kinetic} instead, and we find
\[
 \|\1_{\mathcal K_W^c} M_{w_j} K_{\tau_{\rm phys}}\| \le 2 Q_m.
\]

\textit{The recurrence.} Set $q_j = q_W$ if the step $j$ is unmarked and $q_j = 2 Q_m$ if it is marked; at most $d$ steps are marked. Using $\|F_j\| \le a_j + b_j$ and
\[
 \1_{\mathcal K_W^c} F_{j + 1} = \1_{\mathcal K_W^c} M_{w_{j + 1}} K_{\tau_{\rm phys}} F_j,
\]
we obtain
\[
 a_{j + 1} \le q_{j + 1} (a_j + b_j), \qquad 1 \le j \le N - 1.
\]
Iterating this inequality, we find
\[
 a_j \le \Bigl(\prod_{l = 2}^{j} q_l\Bigr) a_1 + \sum_{i = 1}^{j - 1} \Bigl(\prod_{l = i + 1}^{j} q_l\Bigr) b_i.
\]
Each product contains at most $d$ marked factors, and all its other factors equal $q_W$. Using $q_W^{-d} \le 2$ for large $W$ and summing the geometric series, we find
\begin{equation}\label{e:hist-far-norm}
 a_j \le 2 (2Q_m)^d \Bigl[a_1 + (1 - q_W)^{-1} \max_{i < j} b_i\Bigr], \qquad (1 - q_W)^{-1} \le C W.
\end{equation}

The recurrence starts at $j = 1$, since $F_0 = 1$ has no finite norm in $\mathcal H_{-p}(\mathcal S)$. Instead, $F_1 = w_1$ is an onsite jet, and \zcref{l:hist-marked-onsite} implies that
\[
 a_1 \le \|w_1\| \le C \eta^{-A_1 - k^2}.
\]

\textit{Conclusion.} Combining \eqref{e:hist-core-norm} and \eqref{e:hist-far-norm}, and recalling \eqref{e:hist-Qm}, we obtain \eqref{e:hist-bound} for $\|F_j\| \le a_j + b_j$, with a larger constant $A$. By \zcref{l:end-kinetic}, the final heat in $K_{\tau_{\rm phys}} F_j$ multiplies the norm by at most $e^{C/W} \le 2$. All the estimates above are uniform in the positions and the directions of the marks, and so is the bound.
\end{proof}

\chapter{The normal tube and the normal oscillator}\label{s:tube}

This section and the next prove that the transfer operator of the
supersymmetric representation is stable over the $N \asymp W^2$ steps of
the chain, uniformly in $W$, when it is written in coordinates adapted
to its saddle manifold. In this section we set up these coordinates and
study the frozen normal transfer, the normal part of the transfer operator, which is a
supersymmetric harmonic oscillator. In \zcref{s:stab} we compare the
full transfer operator with a product of this oscillator and a heat
semigroup on the saddle manifold. The results are used in three places.
The stability theorem of \zcref{s:stab}, the fixed state of the
normal oscillator (\zcref{p:tube-gap}), and the identification of the
heat generator on the saddle manifold with a multiple of the Casimir
operator in \zcref{l:tube-casimir}, which fixes the time normalization of
one link, are the inputs of the averaging argument of \zcref{s:cons}, and
the endpoint and assembly
arguments of \zcref{s:end,s:assembly} use the coordinates and the gauge of
\zcref{s:tube-gauge}. The transfer-operator approach to one-dimensional
band matrices in the supersymmetric representation goes back to
M.~Shcherbina and T.~Shcherbina (see \cite{shcherbina2019transfer} and
the introduction).

Throughout Part IV we write
\[
 h = W^{-1/2}, \qquad \delta_W = W^{-2} = h^4 ,
\]
as in \zcref{s:hist}. The reader who knows Ornstein--Uhlenbeck
semigroups but not superanalysis may read this section as follows. The
normal variables are Gaussian at scale $h$, and in standardized
coordinates the frozen normal transfer is an Ornstein--Uhlenbeck
operator at a small complex time of order $h^2$, tensored with a finite
fermionic analogue. Every estimate below is an estimate for this
operator and for its perturbations by multipliers, cutoffs, and first-
and second-order differential operators. The fermionic variables enter
only through finite-dimensional linear algebra, which we carry out
before taking any norm. Grassmann variables, Berezin integrals,
supermatrices, $\Str$, and $\Sdet$ are as in \zcref{s:grassmann}, and
\zcref{s:tube-prelim} collects the further superalgebra that we use, from
super vector spaces to invariant Berezin integration on homogeneous
superspaces.

\section{Two scales}\label{s:tube-scales}

We first explain heuristically why there are two scales. Recall from
\zcref{p:rep-exact} that the source ratio is given by powers of the
transfer operator $T_\Gamma$, which multiplies by the
onsite weight $w_\Gamma$ after applying the ambient heat factor
$K_{\tau_{\rm phys}}$. The heat factor has the Gaussian kernel
\begin{equation}\label{e:tube-heat-kernel}
 K_{\tau_{\rm phys}}(R, R') = \exp\Bigl\{-\frac{\Str (R - R')^2}{2h^4}\Bigr\},
\end{equation}
where $R$ and $R'$ are the supermatrix variables of two neighboring sites.
The kernel carries no normalizing constant. Indeed, the Berezin form $\dd R$ of \zcref{d:rep-flat} is
not rescaled on the cycle, its order of the odd coordinates makes the
Gaussian integral \eqref{e:rep-flat-normalization} equal to $+1$ with
$c_k = (2\pi)^{-4k^2}$, and \zcref{s:rep-chain} shows that $K_t1 = 1$
without a constant factor. Recall from
\zcref{s:ov-scales} that the chain stays near the saddle manifold of
\zcref{s:rep-heuristics}, the union of $2k + 1$ orbits of critical points
of the onsite weight, whose balanced component is a copy of the target
superspace $\mathcal M_k$ of \zcref{s:sigma}, and that one link moves the
supermatrix by $h^2 = W^{-1}$. Normal to the saddle manifold, the chain
behaves as a discretized Ornstein--Uhlenbeck process that relaxes over
about $h^{-2}$ links to a size of order $h$, and along it as a random
walk with variance $\delta_W = h^4$ per link, which runs for a time of order
one over the $N \asymp h^{-4}$ links (\zcref{f:tube-scales}). We make
the first statement precise in \zcref{l:tube-quadratic}: in the balanced
signature the exact quadratic normal transfer is the Mehler operator
$\mu^{\mathbf N}$ with $-\log\mu \asymp h^2$. In the other signatures it
also carries the scalar root phase and the zero-point factor computed there.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.15]
 \fill[gray!14] plot[smooth] coordinates {(-0.2,0.55) (2,1.15) (4,1.05) (6,1.55) (8.2,1.35)}
   -- plot[smooth] coordinates {(8.2,0.35) (6,0.55) (4,0.05) (2,0.15) (-0.2,-0.45)} -- cycle;
 \draw[dashed,gray] plot[smooth] coordinates {(-0.2,1.15) (2,1.75) (4,1.65) (6,2.15) (8.2,1.95)};
 \draw[dashed,gray] plot[smooth] coordinates {(-0.2,-1.05) (2,-0.45) (4,-0.55) (6,-0.05) (8.2,-0.25)};
 \draw[thick] plot[smooth] coordinates {(-0.2,0.05) (2,0.65) (4,0.55) (6,1.05) (8.2,0.85)};
 \draw[blue!60!black] plot[smooth,tension=0.4] coordinates {(0.3,0.1) (0.45,0.35) (0.62,0.18) (0.8,0.45)
   (0.98,0.62) (1.15,0.38) (1.33,0.6) (1.5,0.85) (1.7,0.7) (1.88,0.95) (2.05,0.78) (2.25,0.52) (2.45,0.7)
   (2.65,0.9) (2.85,0.66) (3.05,0.83) (3.25,0.62) (3.45,0.42) (3.65,0.6) (3.85,0.8)};
 \foreach \p in {(0.3,0.1),(0.45,0.35),(0.62,0.18),(0.8,0.45),(0.98,0.62),(1.15,0.38),(1.33,0.6),
   (1.5,0.85),(1.7,0.7),(1.88,0.95),(2.05,0.78),(2.25,0.52),(2.45,0.7),(2.65,0.9),(2.85,0.66),(3.05,0.83),
   (3.25,0.62),(3.45,0.42),(3.65,0.6),(3.85,0.8)} \fill[blue!60!black] \p circle (0.03);
 \draw[<->] (6.9,0.97) -- (6.9,1.47) node[midway,right] {\small $h$};
 \draw[<->] (7.6,0.9) -- (7.6,1.98) node[midway,right] {\small $r$};
 \node[below] at (5.3,0.62) {\small saddle manifold};
 \node[above] at (2.1,1.25) {\small normal tube};
 \node[blue!60!black,below] at (2.2,0.0) {\small links of size $h^2$};
\end{tikzpicture}
\caption{The saddle manifold (solid), the region within normal distance
of order $h$ of it where the normal variables of the chain are
concentrated (shaded), and the normal cutoff at a fixed radius $r$
(dashed). Each link moves the supermatrix by $h^2$. The normal
coordinate relaxes after about $h^{-2}$ links, during which the tangent
coordinate moves by about $h$; over the $h^{-4}$ links of the chain the
tangent coordinate moves by a distance of order one.}
\label{f:tube-scales}
\end{figure}

The heuristic suggests the method. We write the transfer operator in
coordinates $(x, U)$, where $x$ is a point of the saddle manifold and
$U$ is a normal displacement, and we restrict $U$ to a ball of fixed
radius $r$ by a cutoff. In the standardized normal coordinate
$Z = U/h$, the frozen normal transfer is, to leading
order, an Ornstein--Uhlenbeck operator at time of order $h^2$, and the
normal relaxation comes from its spectral gap of order $h^2$ off the
vacuum.
Recall from \zcref{s:ov-averaging} that an error of size $h^3$ per step
accumulates to $h^{-1}$ over the chain, so that every error term must be
compared with this gap or with the size $\delta_W$ of the tangent step. We
measure errors relative to the defect operators of a reference
contraction, in the form required by \zcref{l:tools-defect}. The
cutoff and Mehler estimates of \zcref{s:tube-cutoff,s:tube-amplitude}
provide these relative bounds for the frozen normal transfer, and
\zcref{s:tube-gap} proves the Ward identity of \zcref{s:ov-averaging},
the exact preservation of the Gaussian mean on closed vectors, which no
perturbative estimate could give.

\section{Super vector spaces and homogeneous superspaces}
\label{s:tube-prelim}

The tubular coordinates of \zcref{s:tube-geometry} use some superalgebra
beyond that of \zcref{s:grassmann,s:sigma-target}: super vector spaces
with the supertraces and superdeterminants of operators on them, the
stabilizer of a point of the saddle manifold, and the invariant Berezin
volume of the quotient by this stabilizer. We use them to prove the
identity \eqref{e:tube-volume} of \zcref{l:tube-volume}, which is the
supersymmetric analogue of the Weyl integration formula. For a Hermitian
$n \times n$ matrix $H = g\diag(\lambda)g^{-1}$ with $g \in U(n)$, this
formula reads $\dd H = \prod_{i < j}(\lambda_j - \lambda_i)^2\dd\lambda\dd g$
up to a constant factor, where $\dd g$ is the invariant measure on the
orbit of $\diag(\lambda)$. In \eqref{e:tube-volume}, a supermatrix near
the saddle manifold is written as a conjugate $T(R_* + U)T^{-1}$ of a
block-diagonal supermatrix $R_* + U$, the invariant Berezin volume $\nu$
of this section plays the role of the orbit measure $\dd g$, and a
superdeterminant $\varpi$, defined in \eqref{e:tube-half-density}, plays
the role of the Vandermonde factor. In the ordinary case, in which all
entries commute, $\varpi$ is the product of the differences between the
eigenvalues of the two diagonal blocks of $R_* + U$, a cross-Vandermonde
factor. The differences within a block do not appear, since $U$ ranges
over block-diagonal rather than diagonal matrices.
\zcref{r:tube-harmonic-checks} treats this ordinary case. We collect these notions here,
in the concrete form in which we use them. We follow
\cite[Chapter~3]{varadarajan2004supersymmetry} for super linear algebra,
\cite[Section~II.F]{zirnbauer1996riemannian} for symmetric superspaces,
and \cite{alldridge2010invariant} for invariant Berezin integration on
homogeneous superspaces. Recall the supermatrices, their supertrace
$\Str$ and their superdeterminant $\Sdet$ from \zcref{d:grass-supermatrix},
and recall from \zcref{s:sigma-supermatrices,s:sigma-symmetries} that
$U(k, k|2k)$ denotes the pair of the group
$G_0 = \{\diag(g_{\rm B} | g_{\rm F}) : g_{\rm B} \in U(k, k), \ g_{\rm F} \in U(2k)\}$
and the Lie superalgebra $\mathfrak g = \mathfrak{gl}(2k|2k)$ of all
$(2k|2k)$ supermatrices, with the bracket
$[Y, Y'] = YY' - (-1)^{|Y||Y'|}Y'Y$.

\subsection{Super vector spaces}

We define a \emph{super vector space} to be a finite-dimensional complex
vector space $V$ with a decomposition $V = V_0 \oplus V_1$ into an even
part $V_0$ and an odd part $V_1$. If $\dim V_0 = m$ and $\dim V_1 = n$,
we write $\dim V = m|n$, and we call $\operatorname{sdim} V = m - n$ the
\emph{superdimension} of $V$. A homogeneous basis of $V$ is a basis of
$V_0$ followed by a basis of $V_1$, and we write $|i| \in \{0, 1\}$ for
the parity of its $i$th vector. For instance, the columns of size
$(2k|2k)$, with even bosonic and odd fermionic coordinates, form a super
vector space of dimension $2k|2k$, and the $(2k|2k)$ supermatrices are the
matrices of its linear maps in the standard basis. For super vector spaces
$V$ and $W$, the space $\operatorname{Hom}(W, V)$ of linear maps is a super
vector space, whose even part consists of the maps that preserve the
parity and whose odd part of the maps that reverse it. In homogeneous
bases, the matrix unit $E_{i\alpha}$ has the parity $|i| + |\alpha|$, as
in \zcref{s:sigma-integral}. If $\dim V = m|n$ and $\dim W = m'|n'$, then
$\operatorname{Hom}(W, V)$ has dimension $(mm' + nn')|(mn' + nm')$, and
therefore
\begin{equation}\label{e:tube-sdim-hom}
 \operatorname{sdim}\operatorname{Hom}(W, V) = \operatorname{sdim} V\,\operatorname{sdim} W .
\end{equation}
We write $\operatorname{End}(V) = \operatorname{Hom}(V, V)$.

Let $\mathcal R$ be a Grassmann algebra, possibly with auxiliary
generators (\zcref{s:grass-algebra}). An element of $V$ with coefficients
in $\mathcal R$ is a sum $X = \sum_I X_Ie_I$ over a homogeneous basis
$(e_I)$, with coordinates $X_I \in \mathcal R$. It is even if every $X_I$ has
the parity $|I|$. For instance, an even supermatrix over
$\mathcal R$ is an even element of the endomorphisms of the columns, with
its entries as coordinates. We call a map $L$ of the even elements of $V$
with coefficients in $\mathcal R$ into themselves an \emph{even operator}
on $V$ if there exists an even supermatrix $M = (M_{IJ})$ over $\mathcal
R$, indexed by the basis, such that $(LX)_I = \sum_JM_{IJ}X_J$ for all
$X$, and we call $M$ the matrix of $L$. We define
\[
 \Str_V L = \Str M , \qquad \Sdet_V L = \Sdet M ,
\]
the second when $M$ is invertible. These do not depend on the homogeneous
basis. Indeed, a change of homogeneous basis replaces $M$ by
$B^{-1}MB$ for an even invertible supermatrix $B$ with complex entries,
and by \zcref{l:grass-sdet}\ref{i:grass-sdet-trace} and
\ref{i:grass-sdet-mult}, we have $\Str(B^{-1}MB) = \Str M$ and
$\Sdet(B^{-1}MB) = \Sdet M$. For example, $\Sdet_V(c\Id) = c^{\operatorname{sdim} V}$
for every even $c \in \mathcal R$ with nonzero body, and
\zcref{l:grass-sdet}\ref{i:grass-sdet-exp} implies that
$\Sdet_V e^L = e^{\Str_V L}$.

For even supermatrices $A$ on $V$ and $B$ on $W$ with entries in
$\mathcal R$, we let $\lambda_A$ and $\rho_B$ denote the even operators
$X \mapsto AX$ and $X \mapsto XB$ on $\operatorname{Hom}(W, V)$. They
commute, and
\begin{equation}\label{e:tube-tensor-trace}
 \Str_{\operatorname{Hom}(W, V)}(\lambda_A \rho_B) = \Str_V(A)\Str_W(B) .
\end{equation}
Indeed, in homogeneous bases of $V$ and $W$, we have
\[
 (AXB)_{i\alpha} = \sum_{j, \beta}(-1)^{(|j| + |\beta|)(|\beta| + |\alpha|)}A_{ij}B_{\beta\alpha}X_{j\beta} .
\]
The matrix of $\lambda_A\rho_B$ has the diagonal entries
$A_{ii}B_{\alpha\alpha}$, at $(j, \beta) = (i, \alpha)$, and the coordinate
$X_{i\alpha}$ has the parity $|i| + |\alpha|$. Summing the
diagonal entries with the signs $(-1)^{|i| + |\alpha|}$, we obtain
\eqref{e:tube-tensor-trace}. For $W = V$, the identity says that the
operator $Y \mapsto AYA'$ of $\operatorname{End}(V)$ has the supertrace
$\Str(A)\Str(A')$. In particular, the operator
$\operatorname{ad}_A = \lambda_A - \rho_A$ of $\operatorname{End}(V)$ satisfies
\begin{equation}\label{e:tube-ad-trace}
 \Str_{\operatorname{End}(V)}(\operatorname{ad}_A) = \Str(A)\operatorname{sdim} V - \operatorname{sdim} V\Str(A) = 0 .
\end{equation}

\subsection{The stabilizer of a root point}

Fix a signature $p \in \{0, \dots, 2k\}$, and let
$\Sigma = \diag\bigl(\Lambda_{\rm B} \,|\, \diag(\Id_p, -\Id_{2k - p})\bigr)$,
so that $R_* = \kappa_E\Id - \iu s_E\Sigma$ is the root point of signature
$p$ of \zcref{s:rep-heuristics}. We let $V_+$ and $V_-$ denote the
eigenspaces of $\Sigma$ in $\C^{2k|2k}$ for the eigenvalues $1$ and $-1$.
Then $\dim V_+ = k|p$ and $\dim V_- = k|(2k - p)$, so that
\[
 \operatorname{sdim} V_+ = k - p , \qquad
 \operatorname{sdim} V_- = p - k .
\]
We call the signature $p = k$ balanced. In the balanced signature
$\Sigma = \Lambda$, and $V_+$ and $V_-$ are spanned by the retarded and by
the advanced basis vectors of \zcref{s:sigma-supermatrices}. We set
\[
 \mathfrak k = \{Y \in \mathfrak g : \Sigma Y = Y\Sigma\} , \qquad
 \mathfrak m = \{Y \in \mathfrak g : \Sigma Y = -Y\Sigma\} ,
\]
which are the block-diagonal and the block off-diagonal supermatrices
relative to the splitting $V_+ \oplus V_-$, so that
$\mathfrak k = \operatorname{End}(V_+) \oplus \operatorname{End}(V_-)$ and
$\mathfrak m = \operatorname{Hom}(V_-, V_+) \oplus \operatorname{Hom}(V_+, V_-)$,
and for $p = k$ these are the spaces of \eqref{e:sigma-km}. The map
$Y \mapsto \Sigma Y\Sigma$ is an automorphism of order two of $\mathfrak g$,
with the eigenspaces $\mathfrak k$ and $\mathfrak m$ for the eigenvalues
$1$ and $-1$, and therefore
\begin{equation}\label{e:tube-symmetric-pair}
 [\mathfrak k, \mathfrak k] \subset \mathfrak k , \qquad
 [\mathfrak k, \mathfrak m] \subset \mathfrak m , \qquad
 [\mathfrak m, \mathfrak m] \subset \mathfrak k .
\end{equation}
Since the supertrace of a block off-diagonal supermatrix vanishes, the
spaces $\mathfrak k$ and $\mathfrak m$ are orthogonal for the form
$\Str(YY')$, and this form is nondegenerate on each of them. We let
$K_0 = \{g \in G_0 : g\Sigma = \Sigma g\}$, which is isomorphic to
$U(k) \times U(k) \times U(p) \times U(2k - p)$ and connected, and we call
the pair $K = (K_0, \mathfrak k)$ the \emph{stabilizer} of $R_*$ in
$U(k, k|2k)$. For $p = k$, the group $K_0$ is the group of
\zcref{s:sigma-supermatrices}. We let
$\mathfrak m_\R = \mathfrak m_0 \cap \operatorname{Lie}(G_0)$ denote the
real form of the even part of $\mathfrak m$ that is tangent to $G_0$.

The odd elements of $\mathfrak k$ do not change volumes on $\mathfrak m$.
Precisely, let $C = \diag(C_+, C_-)$ be an even supermatrix that commutes
with $\Sigma$, with entries in a Grassmann algebra. Then $\operatorname{ad}_C$
preserves $\mathfrak m$, it acts as $\lambda_{C_+} - \rho_{C_-}$ on
$\operatorname{Hom}(V_-, V_+)$ and as $\lambda_{C_-} - \rho_{C_+}$ on
$\operatorname{Hom}(V_+, V_-)$. By \eqref{e:tube-tensor-trace}, we have
\begin{equation}\label{e:tube-unimodular}
\begin{aligned}
 \Str_{\mathfrak m}(\operatorname{ad}_C)
 &= \bigl(\Str C_+\operatorname{sdim} V_- - \operatorname{sdim} V_+\Str C_-\bigr) \\
 &\qquad + \bigl(\Str C_-\operatorname{sdim} V_+ - \operatorname{sdim} V_-\Str C_+\bigr) = 0 .
\end{aligned}
\end{equation}
By \zcref{l:grass-sdet}\ref{i:grass-sdet-exp}, this implies that
$\Sdet_{\mathfrak m}(e^{\operatorname{ad}_C}) = 1$. Since $K_0$ is
connected, the conjugation $\operatorname{Ad}_k \colon Y \mapsto kYk^{-1}$
also satisfies $\Sdet_{\mathfrak m}\operatorname{Ad}_k = 1$ for all
$k \in K_0$, and therefore for all products $k e^C$ of such elements.

\subsection{The homogeneous superspace and its invariant volume}

We define the superfunctions on the superspace $U(k, k|2k)/K$ as in
\zcref{d:sigma-target}, with $\Lambda$ replaced by $\Sigma$. We fix a
basis $(e_a)$ of the odd part $\mathfrak m_1$ of $\mathfrak m$ that is
orthonormal for the Hilbert--Schmidt inner product
$\langle Y, Y'\rangle = \Tr(Y^*Y')$, as in \zcref{s:sigma-supermatrices}.
The space $\mathfrak m_1$ has dimension $4k^2$ for every signature, and we
set $\Theta = \sum_a\chi_ae_a$. A superfunction is a smooth map $f$ from $G_0$
into the Grassmann algebra of the $\chi_a$ such that
$f(g\mathsf k) = \alpha_{\mathsf k}(f(g))$ for all $\mathsf k \in K_0$,
where $\alpha_{\mathsf k}$ replaces $\Theta$ by $\mathsf k\Theta\mathsf k^{-1}$.
We identify the underlying manifold $G_0/K_0$ with the set of matrices
$g\Sigma g^{-1}$, and we call the matrix of superfunctions
$Q = ge^\Theta\Sigma e^{-\Theta}g^{-1}$ the field. For $p = k$, this is the target
space $\mathcal M_k$ of \zcref{d:sigma-target}. Let $\mathcal O$ be an open
subset of $G_0/K_0$ with coordinates $x$, and let $\mathsf s$ be a section
over $\mathcal O$, that is, a smooth map into $G_0$ with
$\mathsf s(x)\Sigma\mathsf s(x)^{-1} = x$. As in
\zcref{s:sigma-superfunctions}, the superfunctions on $\mathcal O$ are then
the superfunctions of the coordinates $z = (x, \chi)$. We call an even
invertible supermatrix $T$ of superfunctions on $\mathcal O$ with
$T\Sigma T^{-1} = Q$ a \emph{local section} of $U(k, k|2k)$ over
$\mathcal O$. For instance, $T = \mathsf s(x)e^\Theta$ is a local section.
Two local sections $T$ and $T'$ over $\mathcal O$ differ by
$T' = Tk$, where $k$ commutes with $\Sigma$.

The quotient of $\mathrm{GL}(2k|2k)$ by the stabilizer
$\mathrm{GL}(k|p) \times \mathrm{GL}(k|2k - p)$ of $\Sigma$, together with
the real manifold $G_0/K_0$, is a Riemannian symmetric superspace in the
sense of \cite[Definition~2.5]{zirnbauer1996riemannian}, of the type
AIII$|$AIII of Table~2 there, and we call $U(k, k|2k)/K$ a symmetric
superspace. We use this only through the automorphism
$Y \mapsto \Sigma Y\Sigma$, which fixes $K$ and acts as $-\Id$ on
$\mathfrak m$, and through the form $\Str(YY')$, for which $\mathfrak k$
and $\mathfrak m$ are orthogonal and which is positive definite on
$\mathfrak m_\R$.

Let $T$ be a local section over $\mathcal O$. For an even derivation
$\mathcal V$ of the superfunctions on $\mathcal O$, that is, a vector field
in the coordinates $z$ or the product of an odd vector field with an
auxiliary odd parameter as in \zcref{s:sigma-symmetries}, we set
\begin{equation}\label{e:tube-maurer-cartan}
 \mathfrak a(\mathcal V) = T^{-1}(\mathcal VT) ,
\end{equation}
where $\mathcal V$ acts on each entry of $T$, and we write
$\mathfrak a(\mathcal V) = \mathfrak a_{\mathfrak k}(\mathcal V) + \mathfrak a_{\mathfrak m}(\mathcal V)$
for its components in $\mathfrak k$ and $\mathfrak m$. We call
$\mathfrak a$ the \emph{Maurer--Cartan form} of $T$. Its value is an even
element of $\mathfrak g$ with coefficients in the superfunctions. The
Maurer--Cartan form does not change if $T$ is replaced by $gT$ with
$g \in G_0$. If $T$ is replaced by $T' = Tk$, then
\begin{equation}\label{e:tube-gauge-change}
 \mathfrak a'(\mathcal V) = k^{-1}\mathfrak a(\mathcal V)k + k^{-1}\mathcal Vk ,
 \qquad
 \mathfrak a'_{\mathfrak m}(\mathcal V) = k^{-1}\mathfrak a_{\mathfrak m}(\mathcal V)k ,
\end{equation}
since $k^{-1}\mathcal Vk$ commutes with $\Sigma$.

We call a local section $T$ together with a homogeneous basis $(Y_b)$ of
$\mathfrak m$, whose even elements form a basis of $\mathfrak m_\R$, a
\emph{local orbit frame}. In a local orbit frame we let
$\mathcal J_{\mathfrak a}$ denote the even supermatrix, with rows indexed
by the coordinates $z_I$ and columns by the basis $(Y_b)$, such that
\[
 \mathfrak a_{\mathfrak m}(\vartheta^{|I|}\partial_{z_I}) = \vartheta^{|I|}\sum_b(\mathcal J_{\mathfrak a})_{Ib}Y_b ,
\]
where $\vartheta$ is an auxiliary odd parameter and $|I|$ is the parity of
$z_I$. It is the analogue of the Jacobian supermatrix
\eqref{e:grass-jacobian}, with the components of $\mathfrak a_{\mathfrak m}$
in place of the differentials of new coordinates. Its body is invertible:
in the even rows, the body of $\mathfrak a_{\mathfrak m}$ maps the tangent
space of $G_0/K_0$ isomorphically onto $\mathfrak m_\R$, and in the odd
rows, for $T = \mathsf s(x)e^\Theta$, we have
$\mathfrak a_{\mathfrak m}(\vartheta\partial_{\chi_a}) = \vartheta e_a$
up to terms of positive degree in the $\chi$. We define the
invariant Berezin volume $\nu$ by
\begin{equation}\label{e:tube-nu}
 \int f\dd\nu = \int f\,\Sdet(\mathcal J_{\mathfrak a})\dd x\dd\chi
\end{equation}
for superfunctions $f$ whose coefficients have compact support in
$\mathcal O$.

The volume $\nu$ does not depend on the coordinates, among those that
induce a fixed orientation of $G_0/K_0$, which we choose before
\zcref{l:tube-volume}: by the chain rule,
another system of coordinates replaces $\mathcal J_{\mathfrak a}$ by the
product of the Jacobian supermatrix \eqref{e:grass-jacobian} of the
coordinate change with the new $\mathcal J_{\mathfrak a}$, and \zcref{l:grass-sdet}\ref{i:grass-sdet-mult}
and \zcref{t:grass-change}, which applies to changes of coordinates that
preserve orientation, show that \eqref{e:tube-nu} is unchanged. It
does not depend on the local section: by \eqref{e:tube-gauge-change}, a
second section multiplies $\mathcal J_{\mathfrak a}$ by the matrix of
$\operatorname{Ad}_k^{-1}$ on $\mathfrak m$, whose superdeterminant is one by
\eqref{e:tube-unimodular}. The integrals over overlapping coordinate
patches therefore agree, and \eqref{e:tube-nu} defines $\int f\dd\nu$ for
all superfunctions with compactly supported integrable coefficients.
Since $\mathfrak a$ is unchanged under $T \mapsto gT$, the volume $\nu$
is invariant under $G_0$. It is also invariant under the odd symmetries,
by \cite[Theorem~4.13]{alldridge2010invariant}, which we apply below. In
the terminology of \cite{alldridge2010invariant}, $\nu$ is the Berezinian
form whose value in the frame $\mathfrak a_{\mathfrak m}$ is constant. By
\cite[Corollary~4.12]{alldridge2010invariant}, the Berezinian bundle of
$U(k, k|2k)/K$ is the bundle associated with the Berezinian of
$(\mathfrak g/\mathfrak k)^*$, so that an invariant Berezinian form is a
constant element of this Berezinian that is invariant under the
stabilizer. By \cite[Theorem~4.13]{alldridge2010invariant}, applied with
the condition that the Berezinian of $(\mathfrak g/\mathfrak k)^*$ be a
trivial module of the stabilizer, which is
$\Sdet_{\mathfrak m}\operatorname{Ad}_k = 1$ and
$\Str_{\mathfrak m}(\operatorname{ad}_C) = 0$ by
\eqref{e:tube-unimodular}, the form $\nu$ is invariant under the whole of
$U(k, k|2k)$; such a form is unique up to a constant factor (see also
\cite[Remark~4.15]{alldridge2010invariant} for symmetric pairs). In
particular, for $p = k$ the volume $\nu$ is a constant multiple of the
invariant Berezin integral of \zcref{d:sigma-integral}, by the uniqueness
proved in \zcref{s:sigma-integral}.

Near the body point $\Sigma$ we use the exponential chart, in which
$T = e^Y$ with $Y = \sum_by_bY_b \in \mathfrak m$ and the coordinates
$y_b$ (real for even $b$). It is a local section, since the change from
the coordinates $y$ to the coordinates of a section satisfies the
hypotheses of \zcref{l:grass-coordinates}: its body is the exponential map
of $G_0/K_0$ at $\Sigma$, and its linear part in the odd coordinates is
the identity at $\Sigma$. For an even derivation $\mathcal V$, the
differential of the exponential map gives
\[
 \mathfrak a(\mathcal V) = e^{-Y}\mathcal Ve^Y
 = \frac{1 - e^{-\operatorname{ad}_Y}}{\operatorname{ad}_Y}(\mathcal VY)
 = \frac{\sinh\operatorname{ad}_Y}{\operatorname{ad}_Y}(\mathcal VY)
 + \frac{1 - \cosh\operatorname{ad}_Y}{\operatorname{ad}_Y}(\mathcal VY) ,
\]
where the first term lies in $\mathfrak m$ and the second in
$\mathfrak k$, since $\operatorname{ad}_Y$ exchanges $\mathfrak k$ and
$\mathfrak m$ by \eqref{e:tube-symmetric-pair}. It follows that
$\mathcal J_{\mathfrak a}$ is the matrix of the operator
$\sinh(\operatorname{ad}_Y)/\operatorname{ad}_Y$ of $\mathfrak m$, and
\begin{equation}\label{e:tube-exp-density}
 \dd\nu = j(Y)\dd y , \qquad
 j(Y) = \Sdet_{\mathfrak m}\Bigl(\frac{\sinh\operatorname{ad}_Y}{\operatorname{ad}_Y}\Bigr) ,
\end{equation}
which is the formula of \cite[Section~II.F]{zirnbauer1996riemannian}. In
particular $j(0) = 1$, and $j(-Y) = j(Y)$, since $\sinh(u)/u$ is even; in
the language of symmetric spaces, the geodesic symmetry $Y \mapsto -Y$ at
$\Sigma$ preserves $\nu$. We normalize the basis $(Y_b)$ by requiring
that $\dd y$ be the flat Berezin form $\dd Y$ of $\mathfrak m$ defined as
follows. We let $\dd U$ denote the flat Berezin form of $\mathfrak k$,
normalized by $\int e^{-\Str(U^2)/2}\dd U = 1$ over the real form of
$\mathfrak k$ with Hermitian boson--boson block, $\iu$ times a Hermitian
fermion--fermion block, and free odd entries, and we let $\dd Y$ denote
the flat Berezin form of $\mathfrak m$ for which the flat Berezin form
$\dd R$ of \zcref{d:rep-flat} splits as $\dd R = \dd U\dd Y$ along
$\mathfrak g = \mathfrak k \oplus \mathfrak m$. With this choice we say
that $\nu$ is normalized at the root.

\section{Tubular coordinates around the saddle manifold}
\label{s:tube-geometry}

We compute the volume of the tubular coordinates, including every odd
coefficient, prove that the square root of the Berezinian of the
tubular map is harmonic in the normal variables, and derive the
resulting decomposition of the ambient Laplacian.

\subsection{Root spaces and the tubular map}

Fix a signature $p$, and recall from \zcref{s:tube-prelim} the root point
$R_* = \kappa_E\Id - \iu s_E\Sigma$, the eigenspaces $V_\pm$ of $\Sigma$,
and the spaces $\mathfrak k$ and $\mathfrak m$, where $\kappa_E = E/2$ and
$s_E = (1 - E^2/4)^{1/2}$ as in \zcref{e:scaling}. The points $R_*$, for
the $2k + 1$ signatures, are the saddle points of the onsite weight of
\zcref{s:rep} up to conjugation by $\mathrm{GL}(2k|2k)$. All matrices below
are even supermatrices with entries in a Grassmann algebra that contains
all odd coordinates. We call the elements of $\mathfrak k$ normal and those
of $\mathfrak m$ tangent. For a normal $U = \diag(U_+, U_-)$ we set
$S = R_* + U$, with blocks $S_\pm$, and we define the operator $L_S$ on
$\mathcal H_{+-} = \operatorname{Hom}(V_-, V_+)$ and the function
$\varpi$ by
\begin{equation}\label{e:tube-half-density}
 L_S A = S_+ A - A S_- , \qquad \varpi(S) = \Sdet_{\mathcal H_{+-}} L_S .
\end{equation}
Note that a scalar shift of $S$ does not change $L_S$. At the root we
have $L_{R_*} = -2\iu s_E\Id$, and by \eqref{e:tube-sdim-hom} we have
$\operatorname{sdim}\mathcal H_{+-} = (k - p)(p - k)$, so that
$\varpi(R_*) = (-2\iu s_E)^{-(p - k)^2}$. In particular, $\varpi(R_*) = 1$
in the balanced signature.

We fix $r_* \in (0, s_E/8]$ so small that the body of $L_S$ is
invertible, with $\|L_S^{-1}\| \le 1/s_E$, whenever the body of $U$ has
norm at most $2r_*$. Then $\varpi$ and $\varpi^{-1}$ are analytic in the entries of
$U$, with all derivatives bounded in terms of $s_E$, $k$, and $r_*$. For
$0 < r \le r_*$ we call the set of normal $U$ whose body has norm less
than $2r$ the normal tube of radius $r$. All statements of this section
and the next are local to a normal tube with $r \le r_*$. Throughout, the energy $E$ ranges over a compact subset of $(-2, 2)$
that does not depend on the rank $k$, and constants may depend on it.

Recall the stabilizer $K = (K_0, \mathfrak k)$ of $R_*$ from
\zcref{s:tube-prelim}. The symmetric superspace $U(k, k|2k)/K$, with the
underlying manifold $G_0/K_0$, is the real form of the component of the
saddle manifold through $R_*$; in the balanced signature, it is the
balanced component of \zcref{s:rep-heuristics}. Let $T(x)$ be a local
section of $U(k, k|2k)$ over a coordinate patch of $U(k, k|2k)/K$, as in
\zcref{s:tube-prelim}, where $x$ stands for all coordinates of the patch,
even and odd. We call the map
\begin{equation}\label{e:tube-map}
 (x, U) \longmapsto R(x, U) = T(x)(R_* + U) T(x)^{-1}
\end{equation}
the tubular map, and $(x, U)$ the tubular coordinates. We let $\nu$
denote the invariant Berezin volume \eqref{e:tube-nu} on $U(k, k|2k)/K$,
normalized at the root, and $\dd U$ the flat Berezin form of
$\mathfrak k$ of \zcref{s:tube-prelim}. In a second local section $Tk$,
the same points $R$ have the normal coordinate $k^{-1}Uk$. We call a function of
the normal coordinate $U$ alone that is invariant under the conjugations
$U \mapsto kUk^{-1}$, for all even invertible supermatrices $k$ with
Grassmann entries that commute with $\Sigma$, a \emph{normal class
function}. Such functions do not depend on the choice of the local
section, and they are annihilated by the normal charges of
\zcref{s:tube-operator}.

The normal integration in this section and in \zcref{s:stab} runs over a rotated real
form of the normal space, which we now fix. For $\sigma \in \{+, -\}$ let
$r_\sigma = \kappa_E + \sigma\iu s_E$ be the two roots, and set
\begin{equation}\label{e:tube-c}
 m_\sigma = 1 - r_\sigma^2 , \qquad
 c_\sigma = \bigl(W^2m_\sigma + \tfrac14m_\sigma^2\bigr)^{1/2} ,
 \qquad
 \theta_\sigma = \tfrac12\arg c_\sigma ,
\end{equation}
with the branch of positive real part. Then $|\theta_\sigma| \le C|E|$.

\begin{definition}\label{d:tube-cycle}
For each root $\sigma$, let $\mathfrak k_\sigma^\R$ denote the real form of
the normal block of root $\sigma$: Hermitian boson--boson block,
$\iu$ times a Hermitian fermion--fermion block, and free odd entries. We
call $\bigoplus_\sigma e^{-\iu\theta_\sigma}\mathfrak k_\sigma^\R$ the adapted
real normal space. We call the set of points
$T(x)(R_* + U)T(x)^{-1}$ with $x \in G_0/K_0$ and $U$ in the adapted real
normal space whose body has norm less than $2r$ the real tube.
\end{definition}

All operators and Hilbert spaces of this section and \zcref{s:stab} are
defined on the real tube, which is their integration cycle. It differs from the
Sch\"afer--Wegner cycle $\mathcal S$ of \zcref{s:rep}, and the two are
connected in \zcref{s:end,s:assembly}. On the unrotated real normal space
the frozen quadratic kernel, whose coefficient $m_\sigma$ is complex, is a
complex harmonic oscillator whose Hermite eigenfunctions are not
orthogonal; on the rotated space its Gaussian ground state is real, as we
will see in \zcref{l:tube-quadratic}.

Integrals over the real tube depend on two orientations, which we fix
here. First, the volume $\nu$ depends on the
orientation of $G_0/K_0$ induced by the coordinates $x$ in
\eqref{e:tube-nu}, and reversing this orientation changes the sign of
$\nu$. In the balanced signature, $\nu$ is a constant multiple of the
integral of \zcref{d:sigma-integral} by \zcref{s:tube-prelim}, and we
show in \zcref{s:tube-gauge} that the constant is $\pm 1$. We orient
$G_0/K_0$ so that it is $+1$. In an unbalanced signature, either
orientation of $G_0/K_0$ may be used, and \zcref{s:asm-telescope} fixes
one. Second, the flat form $\dd R$ is
holomorphic in the entries of $R$, and its integral over the real tube,
a real cycle in the complex supermatrices, depends on an orientation of
the real tube. We orient the real tube so that the identity
\eqref{e:tube-volume} of the next lemma holds; in its proof, this choice
absorbs a sign $(-1)^{(p - k)^2}$. All later sections use these
orientations. In particular, \zcref{s:tube-gauge} concludes that, in the
balanced signature, $\dd\nu$ is the invariant measure of $\mathcal M_k$
with the orientation of the pairing $\mathcal B_k$, and
\zcref{s:asm-telescope} uses this orientation of the real tube when it
deforms the Sch\"afer--Wegner cycle into the real tube.

\begin{lemma}
Let\label{l:tube-volume} $\mathfrak a$ be the Maurer--Cartan form \eqref{e:tube-maurer-cartan}
of $T$, applied to even derivations $\mathcal V$ of the superfunctions of
the tubular coordinates $(x, U)$. Then
\begin{equation}\label{e:tube-differential}
 T^{-1} (\mathcal V R) T = \mathcal V U + [\mathfrak a_{\mathfrak k}(\mathcal V), U] + [\mathfrak a_{\mathfrak m}(\mathcal V), S] .
\end{equation}
The first two terms are normal and the last is tangent, and the flat
Berezin form $\dd R$ of \zcref{d:rep-flat} satisfies
\begin{equation}\label{e:tube-volume}
 \dd R = \varpi(S)^2 \dd U \dd\nu(x) ,
\end{equation}
including all nilpotent terms, with the orientations fixed above.
\end{lemma}

\begin{proof}
Since $T$ depends only on $x$, the derivation $\mathcal V$ acts on $T$
through its tangent part. Applying $\mathcal V$ to $R = TST^{-1}$ and using
$\mathcal V(T^{-1}) = -T^{-1}(\mathcal VT)T^{-1}$, we have
\[
 T^{-1}(\mathcal VR)T = \mathfrak a(\mathcal V)S + \mathcal VU - S\mathfrak a(\mathcal V)
 = \mathcal VU + [\mathfrak a_{\mathfrak k}(\mathcal V), S] + [\mathfrak a_{\mathfrak m}(\mathcal V), S] .
\]
Since $\mathfrak a_{\mathfrak k}(\mathcal V)$ is block diagonal, it commutes
with $R_*$, and therefore
$[\mathfrak a_{\mathfrak k}(\mathcal V), S] = [\mathfrak a_{\mathfrak k}(\mathcal V), U]$,
and \eqref{e:tube-differential} follows. By \eqref{e:tube-symmetric-pair},
the first two terms lie in $\mathfrak k$ and the last in $\mathfrak m$.

To compute the volume, we use linear coordinates of the ambient
supermatrices adapted to $\mathfrak g = \mathfrak k \oplus \mathfrak m$, the
coordinates of the normal part and those of the tangent part in the basis
$(Y_b)$ of \zcref{s:tube-prelim}, in which $\dd R = \dd U\dd Y$. Let $\mathcal J$ be the Jacobian supermatrix
\eqref{e:grass-jacobian} of the tubular coordinates relative to these
coordinates, whose row indexed by a tubular coordinate $w$ consists of the
coordinates of $\mathcal V_wR$, where
$\mathcal V_w = \vartheta^{|w|}\partial_w$. By \zcref{t:grass-change}, we
have $\dd R = \Sdet(\mathcal J)\dd x\dd U$.

We multiply $\mathcal J$ on the right by the matrix of
$\operatorname{Ad}_T^{-1}$ on $\mathfrak g$. This does not change the
superdeterminant: $T$ is a product of exponentials of even supermatrices
$A$, and $\operatorname{ad}_A$ has supertrace zero on
$\mathfrak g = \operatorname{End}(\C^{2k|2k})$ by \eqref{e:tube-ad-trace}. The rows of the new
matrix $\mathcal J'$ consist of the coordinates of
$T^{-1}(\mathcal V_wR)T$, which are given by \eqref{e:tube-differential}.
For a normal coordinate $w$, we have $\mathfrak a(\mathcal V_w) = 0$, and the
row is the unit vector of $w$ in $\mathfrak k$. For a coordinate $z_I$ of
$x$, we have $\mathcal V_{z_I}U = 0$, and the tangent part of the row is
the row of $\mathcal J_{\mathfrak a}$ multiplied by the matrix of the
operator $Y \mapsto [Y, S]$ of $\mathfrak m$. With the rows ordered as
$(x, U)$ and the columns as $(\mathfrak m, \mathfrak k)$, the matrix
$\mathcal J'$ is therefore block upper triangular, with the diagonal blocks
$\mathcal J_{\mathfrak a} \cdot [Y \mapsto [Y, S]]$ and $\Id$. Then
\zcref{l:grass-sdet}\ref{i:grass-sdet-triangular} and
\ref{i:grass-sdet-mult}, together with \eqref{e:tube-nu}, imply that
\[
 \dd R = \Sdet_{\mathfrak m}\bigl(Y \mapsto [Y, S]\bigr)\dd U\dd\nu(x) .
\]

It remains to compute this superdeterminant. The operator
$Y \mapsto [Y, S]$ preserves the two summands of $\mathfrak m$. It acts
as $-L_S$ on $\mathcal H_{+-} = \operatorname{Hom}(V_-, V_+)$, and on
$\operatorname{Hom}(V_+, V_-)$ as
\[
 B \longmapsto BS_+ - S_- B = (\rho_{S_+} - \lambda_{S_-})B .
\]
Using \eqref{e:tube-tensor-trace} on the two
spaces, we find that for every polynomial $f$ we have
\[
 \Str_{\operatorname{Hom}(V_+, V_-)}f(\rho_{S_+}, \lambda_{S_-})
 = \Str_{\mathcal H_{+-}}f(\lambda_{S_+}, \rho_{S_-}) ,
\]
since the two sides are the same combination of $\Str S_+^i\Str S_-^j$.
Since $\Sdet = \exp\Str\log$, we obtain
\[
\begin{gathered}
 \Sdet(\rho_{S_+} - \lambda_{S_-}) = \Sdet_{\mathcal H_{+-}}(\lambda_{S_+} - \rho_{S_-}) = \varpi(S) , \\
 \Sdet_{\mathcal H_{+-}}(-L_S) = (-1)^{\operatorname{sdim}\mathcal H_{+-}}\varpi(S) = (-1)^{(p - k)^2}\varpi(S) ,
\end{gathered}
\]
and our choice of orientation for the real tube absorbs the sign.
Inserting the two
superdeterminants into the last display, we conclude that
\eqref{e:tube-volume} holds.
\end{proof}

\subsection{The harmonic half-density}

We let $\Delta_{\rm nor} = \Delta_+ + \Delta_-$ denote the flat
Laplacian of the normal variables for the metric $\Str(\dd U_+)^2 +
\Str(\dd U_-)^2$, which is the restriction of the ambient metric of
\eqref{e:tube-heat-kernel}. Precisely, we define $\Delta_+$ to be the
second-order operator with constant coefficients in the entries of
$U_+$ such that
\begin{equation}\label{e:tube-laplace-symbol}
 \Delta_+ e^{\Str(P U_+)} = \Str(P^2) e^{\Str(P U_+)}
\end{equation}
for every even supermatrix $P$ on $V_+$ whose entries lie in an
auxiliary Grassmann algebra, and we define $\Delta_-$ in the same way. For
a function $\phi$ of $U_+$ we let $\nabla_+ \phi$ denote the
supermatrix on $V_+$ such that $\frac{\dd}{\dd t}\phi(U_+ + tX)|_{t = 0}
= \Str(X \nabla_+ \phi)$ for all even $X$, and we set
$|\nabla_+ \phi|^2 = \Str(\nabla_+\phi\, \nabla_+\phi)$. We use the same
notation for $U_-$. Applying \eqref{e:tube-laplace-symbol} to
products of exponentials, we find that
\begin{equation}\label{e:tube-carre}
 \Delta_\pm(\phi\psi) = \phi\,\Delta_\pm\psi + \psi\,\Delta_\pm\phi
 + 2\Str(\nabla_\pm\phi\,\nabla_\pm\psi)
\end{equation}
for an even function $\phi$ and an arbitrary function $\psi$ (with odd
auxiliary parameters in the exponentials when $\psi$ has odd parts), and
therefore
\begin{equation}\label{e:tube-exp-rule}
 e^{-g}\Delta_\pm e^{g} = \Delta_\pm g + |\nabla_\pm g|^2
\end{equation}
for every even function $g$. Moreover, the value of $\Delta_+\phi$ at a point is determined by the
Hessian of $\phi$ there. Precisely, suppose that $\mathcal B$ is a linear map of
$\operatorname{End}(V_+)$ such that
\[
 \frac{\partial^2}{\partial s\partial t}\phi(U_+ + sX + tY)\Big|_{s = t = 0} = \Str(X\, \mathcal B Y)
\]
for all even $X$ and $Y$. Then $\Delta_+\phi = \Str_{\operatorname{End}(V_+)} \mathcal B$,
the supertrace of $\mathcal B$ as an endomorphism of the super vector
space $\operatorname{End}(V_+)$. To see this, note that both sides are linear in the Hessian and that
the Hessians of the exponentials in \eqref{e:tube-laplace-symbol} span
all Hessians. It suffices to check the claim for
$\phi = e^{\Str(PU_+)}$. Then $\mathcal BY = P\Str(PY)\phi$, and
$\Str_{\operatorname{End}(V_+)}\mathcal B = \Str(P^2)\phi$.

Recall the operators $\lambda_A$ and $\rho_B$ of left and right
multiplication, here on $\mathcal H_{+-}$, with even supermatrices $A$ on
$V_+$ and $B$ on $V_-$, and the identity \eqref{e:tube-tensor-trace}
$\Str_{\mathcal H_{+-}}(\lambda_A\rho_B) = \Str(A)\Str(B)$, together with
its form $\Str_{\operatorname{End}(V_+)}(Y \mapsto AYA') = \Str(A)\Str(A')$
for $W = V$.

\begin{lemma}\label{l:tube-harmonic}
On the normal tube of radius $r_*$, we have
\begin{equation}\label{e:tube-cross}
 \Delta_+ \log\varpi = -|\nabla_- \log\varpi|^2 ,
 \qquad
 \Delta_- \log\varpi = -|\nabla_+ \log\varpi|^2 ,
\end{equation}
and consequently
\begin{equation}\label{e:tube-harmonic}
 \Delta_{\rm nor} \varpi = 0 .
\end{equation}
These are identities of all Grassmann coefficients. For every normal
superfunction $f$, with
$\varpi^{-2}\operatorname{div}_{\rm nor}(\varpi^2\nabla_{\rm nor}f)$ defined as
$\Delta_{\rm nor}f + 2\Str(\nabla_{\rm nor}\log\varpi\,\nabla_{\rm nor}f)$,
\begin{equation}\label{e:tube-conjugacy}
 \varpi\bigl[\varpi^{-2}\operatorname{div}_{\rm nor}(\varpi^2\nabla_{\rm nor} f)\bigr]
 = \Delta_{\rm nor}(\varpi f) .
\end{equation}
\end{lemma}

The identity \eqref{e:tube-conjugacy} says that the half-density change
$f \mapsto \varpi f$, which turns the tubular measure $\varpi^2 \dd U$
into the flat measure $\dd U$, conjugates the normal part of the
tubular Laplacian to the flat normal Laplacian with no potential term.
Without harmonicity, a potential $\varpi^{-1}\Delta_{\rm nor}\varpi$
would appear, of order one on the tube.

\begin{proof}
Let $G = L_S^{-1}$, an even invertible operator on $\mathcal H_{+-}$.
We define the even supermatrices $\Gamma_+$ on $V_+$ and $\Gamma_-$ on
$V_-$ by
\begin{equation}\label{e:tube-partial-traces}
 \Str(X\Gamma_+) = \Str_{\mathcal H_{+-}}(G\lambda_X) ,
 \qquad
 \Str(Y\Gamma_-) = \Str_{\mathcal H_{+-}}(G\rho_Y)
\end{equation}
for all even $X$ and $Y$. They exist and are unique, since $\Str$ is a
nondegenerate pairing. Since $\log\Sdet = \Str\log$ and
$\dd L_S = \lambda_{\dd U_+} - \rho_{\dd U_-}$, we have
$\dd\log\varpi = \Str(G\lambda_{\dd U_+}) - \Str(G\rho_{\dd U_-})$, and
therefore
\[
 \nabla_+\log\varpi = \Gamma_+ , \qquad \nabla_-\log\varpi = -\Gamma_- .
\]

We now compute $\Delta_+ \log\varpi$. On the tube, the body of
$\iu L_S$ has spectrum in the half-plane $\{\Re w \ge s_E\}$, since
$\iu L_{R_*} = 2s_E$ and $\|L_U\| \le 4r_* \le s_E/2$.
Using that $\lambda_{S_+}$ and $\rho_{S_-}$ commute, we obtain
\begin{equation}\label{e:tube-resolvent-integral}
 G = \iu \int_0^\infty e^{-\iu t L_S}\dd t
 = \int_0^\infty \lambda_{A(t)}\rho_{B(t)}\dd t ,
 \qquad A(t) = \iu e^{-\iu tS_+} , \quad B(t) = e^{\iu tS_-} ,
\end{equation}
where the integral converges absolutely, since the nilpotent parts
of $S_\pm$ contribute only polynomial factors in $t$.

Differentiating
$\log\varpi$ twice and using $\dd G = -G(\dd L_S)G$, we find that the
Hessian of $\log\varpi$ in $U_+$ is the bilinear form
$(X, Y) \mapsto -\Str_{\mathcal H_{+-}}(G\lambda_X G\lambda_Y)$. Since
$\lambda$ and $\rho$ commute and $\rho_B\rho_{B'} = \rho_{B'B}$,
inserting \eqref{e:tube-resolvent-integral} twice and using
\eqref{e:tube-tensor-trace}, we find that
\[
 \Str_{\mathcal H_{+-}}(G\lambda_X G\lambda_Y)
 = \int_0^\infty\!\!\int_0^\infty \Str\bigl(A(t) X A(t') Y\bigr)\Str\bigl(B(t')B(t)\bigr)\dd t\dd t' .
\]
The Hessian is therefore $\Str(X\mathcal B Y)$, where
\[
 \mathcal B Y = -\iint\Str\bigl(B(t')B(t)\bigr)\, A(t') Y A(t)\dd t\dd t' ,
\]
and the characterization of $\Delta_+$ by the Hessian, together with the
identity $\Str_{\operatorname{End}(V_+)}(Y \mapsto AYA') = \Str(A)\Str(A')$,
implies that
\[
 \Delta_+\log\varpi
 = -\iint \Str A(t)\,\Str A(t')\,\Str\bigl(B(t')B(t)\bigr)\dd t\dd t' .
\]
On the other hand, inserting \eqref{e:tube-resolvent-integral} into
\eqref{e:tube-partial-traces} and using \eqref{e:tube-tensor-trace}, we
have
\[
 \Gamma_- = \int_0^\infty\Str A(t)\, B(t)\dd t ,
\]
and hence
\[
 |\nabla_-\log\varpi|^2 = \Str(\Gamma_-^2)
 = \iint\Str A(t)\,\Str A(t')\,\Str\bigl(B(t)B(t')\bigr)\dd t\dd t' .
\]
Since $\Str(B(t)B(t')) = \Str(B(t')B(t))$, this proves the first
identity in \eqref{e:tube-cross}. The second identity follows in the
same way. The Hessian of $\log\varpi$ in $U_-$ is
\[
 (X, Y) \mapsto -\Str_{\mathcal H_{+-}}(G\rho_X G\rho_Y)
 = -\iint\Str\bigl(A(t)A(t')\bigr)\Str\bigl(XB(t)YB(t')\bigr)\dd t\dd t' ,
\]
and
\[
 \Gamma_+ = \int_0^\infty\Str B(t)\,A(t)\dd t .
\]

Adding the two identities in \eqref{e:tube-cross} and using that the
two blocks are orthogonal, we obtain
$\Delta_{\rm nor}\log\varpi + |\nabla_{\rm nor}\log\varpi|^2 = 0$, which
is \eqref{e:tube-harmonic} by \eqref{e:tube-exp-rule}. Finally, by the
product rule \eqref{e:tube-carre}, we have
\[
 \Delta_{\rm nor}(\varpi f)
 = \varpi\,\Delta_{\rm nor} f
 + 2\varpi\Str(\nabla_{\rm nor}\log\varpi\,\nabla_{\rm nor} f)
 + f\,\Delta_{\rm nor}\varpi ,
\]
where the first two terms on the right add up to
$\varpi[\varpi^{-2}\operatorname{div}_{\rm nor}(\varpi^2\nabla_{\rm nor} f)]$
by the definition in the statement.
Together with \eqref{e:tube-harmonic}, this proves \eqref{e:tube-conjugacy}.
\end{proof}

\begin{remark}\label{r:tube-harmonic-checks}
In the purely even analogue, where $V_+$ and $V_-$ are ordinary vector spaces, the
proof is the classical computation for $\varpi = \prod_{i, a}(x_i - y_a)$
in terms of the eigenvalues $x_i$ of $S_+$ and $y_a$ of $S_-$. The two sides of the first identity in \eqref{e:tube-cross} equal
$-\sum_a(\sum_i (x_i - y_a)^{-1})^2$. The identities \eqref{e:tube-cross} and
\eqref{e:tube-harmonic} were checked numerically, coefficient by coefficient in a finite Grassmann
algebra, at selected complex base points in six signatures with
$\dim V_\pm \le 3$, and the scripts are in the supplementary material
(\texttt{tube\_cross\_identity.py}, \texttt{tube\_super\_check.py} and
\texttt{tube\_ordinary\_check.py}). The second script also confirms the
normalization of the odd part of $\Delta_{\rm nor}$ through the identity
$\Delta_+\Str(U_+^2) = 2(\operatorname{sdim}V_+)^2$, which follows from
\eqref{e:tube-laplace-symbol} and \eqref{e:tube-tensor-trace}.
\end{remark}

\subsection{The decomposition of the ambient Laplacian}
\label{s:tube-operator}

We first define the normal charges. For an even element $\mathfrak e$ of
$\mathfrak k$, possibly with Grassmann coefficients, we let
$\mathcal N_{\mathfrak e}$ denote the first-order differential operator
$f \mapsto \frac{\dd}{\dd t}f(e^{-t\mathfrak e}Ue^{t\mathfrak e})|_{t = 0}$ in
the normal variable, which is the derivative in the direction
$[U, \mathfrak e]$. We call the operators $\mathcal N_{\mathfrak e}$ with
even $\mathfrak e \in \mathfrak k$, and the operators $\mathcal N_{\vartheta\mathfrak e}$
with odd $\mathfrak e \in \mathfrak k$ and an auxiliary odd parameter
$\vartheta$, divided by $\vartheta$, the compact and the odd normal charges.
On the normal oscillator of \zcref{s:tube-oscillator} they are the
operators $\mathfrak j_a$ and $\mathfrak q_a$ of \zcref{s:tube-cutoff}. The
normal charges are divergence-free for the flat normal form $\dd U$, since
the supertrace of $\operatorname{ad}_{\mathfrak e}$ on
$\mathfrak k = \operatorname{End}(V_+) \oplus \operatorname{End}(V_-)$
vanishes by \eqref{e:tube-tensor-trace}. They annihilate every normal class
function, in particular $\varpi$, which is invariant under conjugation by
block-diagonal supermatrices, since conjugating $S$ conjugates $L_S$ by
$\lambda_{k_+}\rho_{k_-^{-1}}$. They also preserve the normal metric
$\Str(\dd U)^2$.

We now define the horizontal covariant fields. Let $T$ be a local section.
For an even element $Y$ of $\mathfrak m$ whose coefficients are
superfunctions of $x$, we let $X_Y$ denote the even derivation of the
superfunctions of $x$ with $\mathfrak a_{\mathfrak m}(X_Y) = Y$, which
exists and is unique since $\mathcal J_{\mathfrak a}$ is invertible, and
we set
\[
 \mathbb D_Y = X_Y + \mathcal N_{\mathfrak a_{\mathfrak k}(X_Y)} ,
\]
an even derivation of the superfunctions of $(x, U)$. By
\eqref{e:tube-differential}, $\mathbb D_Y$ is characterized by
\begin{equation}\label{e:tube-horizontal}
 \mathfrak a_{\mathfrak m}(\mathbb D_Y) = Y , \qquad
 \mathbb D_YU + [\mathfrak a_{\mathfrak k}(\mathbb D_Y), U] = 0 , \qquad
 T^{-1}(\mathbb D_YR)T = [Y, S] .
\end{equation}
We call $\mathbb D_Y$ horizontal because it moves the point $R$ only along
its orbit under conjugation, and covariant because its normal part
compensates the rotation $\mathfrak a_{\mathfrak k}$ of the frame. In a local orbit frame $(T, (Y_b))$, we let
$\mathbb D_b = \mathbb D_{Y_b}$, defined for odd $Y_b$ by
$\mathbb D_{\vartheta Y_b} = \vartheta\mathbb D_b$, and we call the
$\mathbb D_b$ the horizontal covariant fields of the frame. The normal
part of $\mathbb D_b$ is the normal charge of
$\mathfrak e_b = \mathfrak a_{\mathfrak k}(X_{Y_b})$.

Every even derivation $\mathcal V$ of the superfunctions of $(x, U)$
splits into a normal and a horizontal part. Indeed,
$\mathcal V - \mathbb D_{\mathfrak a_{\mathfrak m}(\mathcal V)}$ has
vanishing Maurer--Cartan form, so that it has no tangent part, and by
\eqref{e:tube-horizontal} it is the derivative in $U$ in the direction
$\mathcal VU + [\mathfrak a_{\mathfrak k}(\mathcal V), U]$. For a
superfunction $\phi$ on the tube, we let $\nabla_{\rm nor}\phi \in
\mathfrak k$ denote its gradient in $U$, as in \zcref{s:tube-geometry} for
the two blocks, and we let $\nabla_H\phi \in \mathfrak m$ denote the
horizontal gradient, defined by $\Str(Y\nabla_H\phi) = \mathbb D_Y\phi$
for all even $Y \in \mathfrak m$. Then
\begin{equation}\label{e:tube-derivation-split}
 \mathcal V\phi = \Str\bigl((\mathcal VU + [\mathfrak a_{\mathfrak k}(\mathcal V), U])\nabla_{\rm nor}\phi\bigr)
 + \Str\bigl(\mathfrak a_{\mathfrak m}(\mathcal V)\nabla_H\phi\bigr) .
\end{equation}

We now derive the decomposition of the ambient flat Laplacian
$\Delta_{\rm amb}$ of \eqref{e:tube-heat-kernel}, which is the operator
with constant coefficients in the linear ambient coordinates such that
$\Delta_{\rm amb}e^{\Str(PR)} = \Str(P^2)e^{\Str(PR)}$, as in
\eqref{e:tube-laplace-symbol}. Let $\nabla F$ denote the ambient gradient
of a function $F$ of $R$, defined by
$\frac{\dd}{\dd t}F(R + tX)|_{t = 0} = \Str(X\nabla F)$. For an even
derivation $\mathcal V$, we obtain from \eqref{e:tube-differential} and
the orthogonality of $\mathfrak k$ and $\mathfrak m$ that
\[
 \mathcal VF = \Str\bigl(T^{-1}(\mathcal VR)T \cdot T^{-1}(\nabla F)T\bigr)
 = \Str\bigl((\mathcal VU + [\mathfrak a_{\mathfrak k}(\mathcal V), U])G_{\mathfrak k}\bigr)
 + \Str\bigl(\mathfrak a_{\mathfrak m}(\mathcal V)[S, G_{\mathfrak m}]\bigr) ,
\]
where $G = T^{-1}(\nabla F)T = G_{\mathfrak k} + G_{\mathfrak m}$. The
operator $\operatorname{ad}_S = [S, \cdot \,]$ is invertible on
$\mathfrak m$ on the tube, by the proof of \zcref{l:tube-volume}. Comparing
with \eqref{e:tube-derivation-split} for all $\mathcal V$, we conclude that
\begin{equation}\label{e:tube-gradient-split}
 T^{-1}(\nabla F)T = \nabla_{\rm nor}F + \operatorname{ad}_S^{-1}(\nabla_HF) .
\end{equation}
Applying the definition of $\Delta_{\rm amb}$ to products of
exponentials, as for \eqref{e:tube-carre}, we find that
\[
 \Delta_{\rm amb}(\phi\psi) = \phi\,\Delta_{\rm amb}\psi + \psi\,\Delta_{\rm amb}\phi + 2\mathcal Q_{\rm amb}(\phi, \psi) ,
 \qquad
 \mathcal Q_{\rm amb}(\phi, \psi) = \Str(\nabla\phi\,\nabla\psi) ,
\]
for even $\phi$, and we call $\mathcal Q_{\rm amb}$ the carr\'e du champ of
$\Delta_{\rm amb}$. Inserting \eqref{e:tube-gradient-split}, we find that
\begin{equation}\label{e:tube-carre-split}
 \mathcal Q_{\rm amb}(\phi, \psi)
 = \Str(\nabla_{\rm nor}\phi\,\nabla_{\rm nor}\psi)
 + \Str\bigl(\operatorname{ad}_S^{-1}\nabla_H\phi\,\operatorname{ad}_S^{-1}\nabla_H\psi\bigr)
 = \mathcal Q_{\rm nor}(\phi, \psi) + \mathcal Q_H(\phi, \psi) .
\end{equation}
The second term is the inverse of the horizontal metric
\[
 g_S(Y, Z) = \Str([Y, S][Z, S]) , \qquad Y, Z \in \mathfrak m ,
\]
applied to the horizontal gradients: since $\operatorname{ad}_S$ is skew
for the form $\Str(YZ)$, the metric $g_S$ corresponds to the operator
$-\operatorname{ad}_S^2$ of $\mathfrak m$, and
$\mathcal Q_H(\phi, \psi) = -\Str(\nabla_H\phi\,\operatorname{ad}_S^{-2}\nabla_H\psi)$.
In this sense, the ambient metric is the orthogonal sum of the constant
normal metric and the horizontal metric $g_S$.

Let $\phi$ and $\psi$ be superfunctions on the tube, with $\phi$ even and
with compactly supported coefficients. We integrate by parts in the
linear ambient coordinates, by
\zcref{l:grass-berezin}\ref{i:grass-berezin-odd-ibp} and
\ref{i:grass-berezin-even-ibp}, and we write the result in tubular
coordinates by \eqref{e:tube-volume} and \eqref{e:tube-carre-split}. This
yields
\[
 \int\phi\,\Delta_{\rm amb}\psi\,\varpi^2\dd U\dd\nu
 = -\int\mathcal Q_{\rm nor}(\phi, \psi)\,\varpi^2\dd U\dd\nu
 - \int\mathcal Q_H(\phi, \psi)\,\varpi^2\dd U\dd\nu .
\]
For the first term on the right, we integrate by parts in $U$ and use
the product rule \eqref{e:tube-carre} for $\Delta_{\rm nor}$, and we obtain
\[
\begin{aligned}
 -\int\mathcal Q_{\rm nor}(\phi, \psi)\,\varpi^2\dd U
 &= \int\phi\,\bigl(\Delta_{\rm nor}\psi + 2\Str(\nabla_{\rm nor}\log\varpi\,\nabla_{\rm nor}\psi)\bigr)\varpi^2\dd U \\
 &= \int\phi\,\varpi^{-2}\operatorname{div}_{\rm nor}(\varpi^2\nabla_{\rm nor}\psi)\,\varpi^2\dd U ,
\end{aligned}
\]
with the notation of \zcref{l:tube-harmonic}. Let $L_H(U)$ denote the
operator $\Delta_{\rm amb} - \varpi^{-2}\operatorname{div}_{\rm nor}(\varpi^2\nabla_{\rm nor})$
in tubular coordinates. The last two displays show that
\[
 \int\phi\,L_H(U)\psi\,\varpi^2\dd U\dd\nu = -\int\mathcal Q_H(\phi, \psi)\varpi^2\dd U\dd\nu .
\]
Since $\mathbb D_Y\varpi = 0$, we have
$\mathcal Q_H(\varpi^{-2}\phi, \psi) = \varpi^{-2}\mathcal Q_H(\phi, \psi)$,
and replacing $\phi$ by $\varpi^{-2}\phi$ yields
\begin{equation}\label{e:tube-horizontal-weak}
 \int\phi\,L_H(U)\psi\dd U\dd\nu = -\int\mathcal Q_H(\phi, \psi)\dd U\dd\nu .
\end{equation}
For the same reason, $\mathcal Q_H(\phi, \varpi\psi) = \mathcal Q_H(\varpi\phi, \psi)$,
so that $L_H(U)$ commutes with multiplication by $\varpi$. Together with
\eqref{e:tube-conjugacy}, applied to $\varpi^{-1}\psi$, this implies the
exact identity
\begin{equation}\label{e:tube-decomposition}
 \varpi\,\Delta_{\rm amb}\,\varpi^{-1} = \Delta_{\rm nor} + L_H(U) ,
 \qquad
 L_H(U) = \operatorname{div}_{\nu, \mathbb D}(g_S^{-1}\mathbb D) ,
\end{equation}
for all Grassmann coefficients, where we write
$\operatorname{div}_{\nu, \mathbb D}(g_S^{-1}\mathbb D)$ for the operator
characterized by \eqref{e:tube-horizontal-weak}, the divergence-form
operator of the horizontal metric with respect to $\dd U\dd\nu$. We call
$L_H(U)$ the horizontal operator.

In a local orbit frame, integrating by parts along the fields
$\mathbb D_b$ in \eqref{e:tube-horizontal-weak}, whose normal parts are
divergence-free, shows that $L_H(U)$ is a finite sum of products of at
most two of the fields $\mathbb D_b$, with coefficients that are
superfunctions of $(x, U)$, analytic in $U$. Its ordinary second-order
part has the form $\sum_{b, c}g_S^{bc}X_{Y_b}X_{Y_c}$, summed over the even
$b$ and $c$, where $(g_S^{bc})$ is the inverse of the matrix $(g_S(Y_b, Y_c))$. In
particular, all normal derivatives in $L_H(U)$ come from the normal
charges, and $L_H(U)1 = 0$. The inverse horizontal metric is analytic in
$U$ on the tube. It satisfies $g_S^{-1} - g_{R_*}^{-1} = O(U)$, and its
derivatives of every fixed order are bounded. At $U = 0$, we have
$g_{R_*}(Y, Z) = 4s_E^2\Str(YZ)$.

At $U = 0$, the horizontal operator is a constant multiple of the
Casimir operator of the sigma model. In the balanced signature, $U(k, k|2k)/K$ is the
target space $\mathcal M_k$, and we identify the functions of the tangent
variables $x$ alone with the superfunctions on $\mathcal M_k$ through the
field $Q = T\Lambda T^{-1}$, so that $R(x, 0) = \kappa_E - \iu s_EQ$. For
such a function $\psi$, we write $L_H(0)\psi$ for the restriction of
$L_H(U)\psi$ to $U = 0$.

\begin{lemma}\label{l:tube-casimir}
In the balanced signature, on superfunctions on $\mathcal M_k$,
\begin{equation}\label{e:tube-casimir}
 L_H(0) = -\frac{1}{2s_E^2}\,\mathsf C_k ,
\end{equation}
where $\mathsf C_k$ is the Casimir operator of \zcref{d:sigma-casimir}.
\end{lemma}

In words, at $U = 0$ the horizontal operator is the Laplace--Beltrami
operator of the orbit metric
\[
 g_{R_*}(Y, Z) = 4s_E^2\Str(YZ) = -s_E^2\Str([Y, \Lambda][Z, \Lambda]) ,
\]
that is, of $2s_E^2$ times the metric \eqref{e:sigma-body-metric} on the
vectors $[Y, \Lambda]$ (see the proof of
\zcref{l:sigma-casimir}\ref{i:sigma-casimir-local}), and
$\mathsf C_k$ is minus the Laplace--Beltrami operator of the metric
\eqref{e:sigma-body-metric}, extended to the odd directions as the
supermetric $-\frac12\Str(\dd Q\,\dd Q)$.

\begin{proof}
We first express $L_H(0)$ through its horizontal carr\'e du champ. Let
$\phi$ and $\psi$ be functions of $x$ alone, with $\phi$ even and
compactly supported, and let $\zeta$ be a normal function with compactly
supported coefficients. Then $\mathbb D_Y\phi = X_Y\phi$, while
$\mathbb D_Y\zeta = \mathcal N_{\mathfrak a_{\mathfrak k}(X_Y)}\zeta$ is a
derivative of $\zeta$ along a vector field in $U$ that is divergence-free
and vanishes at $U = 0$. We apply \eqref{e:tube-horizontal-weak} to
$\zeta\phi$ and $\psi$, and we move these normal charges from $\zeta$ to
the coefficients of $\mathcal Q_H$ by parts in $U$; the factors $\phi$ and
$\nabla_H\psi$ do not depend on $U$. The resulting terms vanish at
$U = 0$. Since $\zeta$ is arbitrary, the integral against $\dd\nu$ of
$\phi\,L_H(U)\psi + \mathcal Q_H(\phi, \psi)$ plus these terms vanishes
identically in $U$. At $U = 0$ only the first two terms remain, and we
conclude that the restriction to $U = 0$ is the
operator on $\mathcal M_k$ with the carr\'e du champ $\mathcal Q_H$ at
$U = 0$:
\[
 \int\phi\,L_H(0)\psi\dd\nu = -\int\mathcal Q_H(\phi, \psi)|_{U = 0}\dd\nu
 = -\frac{1}{4s_E^2}\int\Str(\nabla_H\phi\,\nabla_H\psi)\dd\nu .
\]
In the second step we used that $\operatorname{ad}_{R_*}A = -2\iu s_E\Lambda A$
for $A \in \mathfrak m$, so that
$\operatorname{ad}_{R_*}^{-1}A = (\iu/2s_E)\Lambda A$ and, since
$\Lambda A\Lambda = -A$,
\[
 \Str(\operatorname{ad}_{R_*}^{-1}A\,\operatorname{ad}_{R_*}^{-1}B)
 = -\frac{1}{4s_E^2}\Str(\Lambda A\Lambda B) = \frac{1}{4s_E^2}\Str(AB) .
\]

Next, we express $\nabla_H$ through the symmetries $\widehat Y$ of
\zcref{l:sigma-action}. Let $Y \in \mathfrak g$ be homogeneous, with the
parameter $\vartheta_Y$ of \zcref{s:sigma-symmetries}. Applying the even
derivation $\vartheta_Y\widehat Y$ to $Q = T\Lambda T^{-1}$ and using
\eqref{e:sigma-action}, we find
$[(\vartheta_Y\widehat YT)T^{-1} - \vartheta_YY, Q] = 0$. Hence
$\mathfrak a(\vartheta_Y\widehat Y) - T^{-1}\vartheta_YYT$ commutes with
$\Lambda$. Its component in $\mathfrak m$ vanishes, and
$\mathfrak a_{\mathfrak m}(\vartheta_Y\widehat Y) = (T^{-1}\vartheta_YYT)_{\mathfrak m}$.
For an even function $f$ of $x$, \eqref{e:tube-derivation-split} with
$\nabla_{\rm nor}f = 0$ and the orthogonality of $\mathfrak k$ and
$\mathfrak m$ then imply that
\[
 \vartheta_Y\widehat Yf = \Str\bigl(\mathfrak a_{\mathfrak m}(\vartheta_Y\widehat Y)\nabla_Hf\bigr)
 = \Str\bigl(\vartheta_YY\,\widehat\nabla f\bigr) ,
\]
where we write $\widehat\nabla f = T(\nabla_Hf)T^{-1}$.
With $Y = E_{ij}$, this gives $(\widehat\nabla f)_{ji} = (-1)^{|i|}\widehat{E_{ij}}f$, and
therefore
\[
 \Str(\nabla_H\phi\,\nabla_H\psi) = \Str(\widehat\nabla\phi\,\widehat\nabla\psi)
 = \sum_{i, j}(-1)^{|j|}(\widehat{E_{ji}}\phi)(\widehat{E_{ij}}\psi) .
\]

Finally, by \zcref{s:tube-prelim} the volume $\nu$ is a constant multiple
of the integral of \zcref{d:sigma-integral}. Using the integration by
parts formula \eqref{e:sigma-ibp} with the even function $\phi$, and then
the definition \eqref{e:sigma-casimir}, we obtain
\[
\begin{aligned}
 \int\phi\,L_H(0)\psi\dd\nu
 &= -\frac{1}{4s_E^2}\sum_{i, j}(-1)^{|j|}\int(\widehat{E_{ji}}\phi)(\widehat{E_{ij}}\psi)\dd\nu \\
 &= \frac{1}{4s_E^2}\sum_{i, j}(-1)^{|j|}\int\phi\,\widehat{E_{ji}}\widehat{E_{ij}}\psi\dd\nu
 = -\frac{1}{2s_E^2}\int\phi\,\mathsf C_k\psi\dd\nu .
\end{aligned}
\]
Since $\phi$ is arbitrary, this proves \eqref{e:tube-casimir} for even
$\psi$, and the case of odd $\psi$ follows by applying it to
$\vartheta\psi$.
\end{proof}

Together with the time normalization of one link, this identity
determines the generator of the tangent motion of the chain; this is done
in \zcref{s:cons-tangent}.

The tangent Gaussian normalization is fixed by the same geometry. By
the proof of \zcref{l:tube-volume}, the linear map $Y \mapsto [Y, S]$ of
$\mathfrak m$ has Berezinian $\pm \varpi(S)^2$. The normalized Gaussian
integral of $e^{-\Str[Y, S]^2/2}$ over $\mathfrak m$ is therefore
$\varpi(S)^{-2}$ times its value for the flat metric, which cancels the
tubular density. Recall from \eqref{e:tube-exp-density} that the density
$j$ of $\nu$ in the exponential chart is even, with $j(0) = 1$; by the
invariance of $\nu$ under $G_0$, the same holds in the exponential chart
$g_0e^Y$ around every point $g_0\Sigma g_0^{-1}$. Consequently
$j(h^2 Y) = 1 + O(h^4|Y|^2)$ on a chart of fixed size.

\section{The normal oscillator}\label{s:tube-oscillator}

We now realize the normal variables on a Hilbert space, the positive Wick
realization, on which the frozen normal transfer of \zcref{s:tube-gauge}
will be a contraction.

We first consider one normal matrix coordinate, with real variables
$x$, $y$, which we treat as independent standard Gaussian variables, and
Grassmann variables $\alpha$, $\beta$. We let $\E_{\rm odd}$ denote the
Gaussian Berezin functional of the odd variables, the Berezin integral
against $e^{-\alpha\beta}$ normalized by $\E_{\rm odd}1 = 1$. For
$f = f_\emptyset + f_\alpha\alpha + f_\beta\beta + f_{\alpha\beta}\alpha\beta$,
we have
\[
 \E_{\rm odd}(f) = f_\emptyset - f_{\alpha\beta} .
\]
Since $\E_{\rm odd}(\alpha\beta) = -1$, it is not a positive functional,
and we use instead the following positive metric.

\begin{definition}\label{d:tube-wick}
Let $\mathcal H_{\rm odd}$ denote the four-dimensional space spanned by
$1$, $\alpha$, $\beta$, and $\alpha\beta + 1$, with these four vectors
declared orthonormal, and give the functions of $(x, y)$ the Gaussian
$L^2$ norm. We define the normal Hilbert space $\mathcal H_{\rm nor}$ to be
the tensor product of these spaces over the finitely many coordinates of
an orthonormal basis of normal Hermitian matrices and over the two roots,
and the Wick basis to be the product of the Hermite basis in the even
variables and the basis above in the odd variables. We call the inner
product $\langle \cdot, \cdot \rangle$ of $\mathcal H_{\rm nor}$, in which
the Wick basis is orthonormal, the positive Wick metric, and
$\mathcal H_{\rm nor}$ with this metric the positive Wick realization of
the normal variables.
\end{definition}

The degree of the Wick basis defines the normal number operator
$\mathbf N \ge 0$, which counts all excitations, even and odd. We let
$\mathbf N_\sigma$ denote the part of root $\sigma$ and $\mathbf N_F$ the
odd part. The vacuum $\Omega_0 = 1$ is the only Wick monomial of degree
zero.

We let $\ell_0$ denote the tensor product, over the coordinates, of the
Gaussian expectation of the even variables and of the functionals
$\E_{\rm odd}$, and we call it the Gaussian mean. It is the normalized
Gaussian Berezin integral against $e^{-\frac12\sum(x^2 + y^2 + 2\alpha\beta)}$.
We define the \emph{analytic Berezin pairing} of the normal variables by
\begin{equation}\label{e:tube-pairing}
 \mathcal B_{\rm nor}(f, g) = \ell_0(fg) , \qquad f, g \in \mathcal H_{\rm nor} .
\end{equation}
It is bilinear and indefinite, whereas the Wick metric is sesquilinear and
positive. For one coordinate, for instance, $\mathcal B_{\rm nor}(1, 1) = 1$,
$\mathcal B_{\rm nor}(\alpha, \beta) = -1$, and
$\mathcal B_{\rm nor}(\alpha\beta + 1, \alpha\beta + 1) = -1$, while all
three vectors have norm one. In general, $\mathcal B_{\rm nor}$ pairs each
Wick monomial with exactly one Wick monomial of the same degree, with a
sign, since the Hermite functions are real and orthonormal and
$\E_{\rm odd}$ pairs $1$ with $1$, $\alpha$ with $\beta$, and
$\alpha\beta + 1$ with itself. In this way, $\mathcal B_{\rm nor}(f, g)$ becomes the
inner product of $g$ with the vector obtained from $f$ by conjugating its
coefficients in the Wick basis and permuting them with these signs, an
antilinear bijective isometry of $\mathcal H_{\rm nor}$. In particular,
$|\mathcal B_{\rm nor}(f, g)| \le \|f\|\|g\|$.

We use the two forms for different purposes, and we fix the
corresponding words. Let $X$ be a bounded operator on
$\mathcal H_{\rm nor}$, or on a space of which $\mathcal H_{\rm nor}$ is a
tensor factor, with the corresponding pairing and metric. We call the
operator $X^*$ with $\langle X^*f, g\rangle = \langle f, Xg\rangle$ the
(Hilbert) adjoint of $X$, and the operator $X^{\rm tr}$ with
$\mathcal B(X^{\rm tr}f, g) = \mathcal B(f, Xg)$ its (analytic) transpose.
If a linear form on the vectors is written as $\mathcal B(g, \cdot)$, we
call $g$ its dual vector. For an operator on $\mathcal H_{\rm nor}$, the
transpose is the conjugate of the adjoint by the antilinear isometry
above, so that the two have the same norm. The transpose is defined without complex conjugation, so that
it depends analytically on analytic parameters of $X$, while the adjoint
appears in all norm estimates. We let $\mathbf P_0$ denote the
orthogonal projection onto $\C\Omega_0$ and set
$\mathbf P_0^\perp = \Id - \mathbf P_0$. Since every Wick monomial of
positive degree has Gaussian mean zero, we have
$\mathbf P_0f = \ell_0(f)\Omega_0$ for all $f \in \mathcal H_{\rm nor}$. For
an operator $X$ on a Hilbert space of which $\mathcal H_{\rm nor}$ is a
tensor factor, with $\mathbf P_0$ acting on this factor, we call
$\mathbf P_0^\perp X\mathbf P_0^\perp$ its \emph{fast block},
$\mathbf P_0X\mathbf P_0^\perp$ and $\mathbf P_0^\perp X\mathbf P_0$ its
\emph{vacuum row} and \emph{vacuum column}, and $\mathbf P_0X\mathbf P_0$
its \emph{vacuum scalar}.

For the analytic computations it is convenient to also use flat
coordinates. For a single species of $d$ real even coordinates, we call
$L^2(\R^d) \otimes \mathcal H_{\rm odd}$ the flat realization, with
\[
 \mathbf N = \tfrac12(-\Delta + |x|^2 - d) + \mathbf N_F ,
\]
and the two realizations are related by the ground state
$\Omega_B(x) = \pi^{-d/4}e^{-|x|^2/2}$. Since $|\Omega_B|^2$ has variance
$1/2$ and the Wick variables have variance one, the flat coordinate is
the Wick coordinate divided by $\sqrt2$. Mehler's formula
\cite{mehler1866entwicklung} gives the kernel of $e^{-z\mathbf N}$ on the
even variables,
\begin{equation}\label{e:tube-mehler}
 k_z(x, y) = \frac{e^{dz/2}}{(2\pi\sinh z)^{d/2}}
 \exp\Bigl\{-\frac14\coth(z/2)|x - y|^2 - \frac14\tanh(z/2)|x + y|^2\Bigr\} ,
\end{equation}
for $\Re z > 0$. The ground-state transform
$\Omega_B^{-1}e^{-z\mathbf N}\Omega_B$ on the even variables is the
Ornstein--Uhlenbeck semigroup at the complex time $z$. For real $z$ its
kernel is the Gaussian density in $y$ with mean $e^{-z}x$ and covariance
$\frac12(1 - e^{-2z})\Id$, and by analytic continuation the same formula
holds for $\Re z > 0$, with the bilinear square in the exponent.

\section{The adapted transfer operator and the normal gauge}
\label{s:tube-gauge}

We fix the normalization of the transfer operator in tubular
coordinates. Let $w_\Gamma$ be the onsite weight of \zcref{s:rep} with
the source supermatrix $\Gamma$, and let $w_0$ be its value at $\Gamma = 0$.
We set $s_\Gamma = w_\Gamma/w_0$ and call it the source factor. Recall
from \eqref{e:tube-volume} that $\dd R = \varpi^2\dd U\dd\nu$ in tubular
coordinates.

In the balanced signature, the tangent variable $x$ runs over the balanced component, with the points $\kappa_E - \iu s_E Q$ for $Q \in \mathcal M_k$, and by \zcref{s:tube-prelim} the volume $\nu$ agrees with the integral of \zcref{d:sigma-integral} up to a constant factor. The normalization of $\nu$ at the root assigns unit Gaussian mass to the ambient metric, which on the tangent space at the root is a positive multiple of $\Str Y^2$, $Y \in \mathfrak m$. Since $d_k(\Lambda e^{-2Y}) = \Str Y^2 + O(|Y|^4)$, the normalization \eqref{e:sigma-integral-normalization} also gives unit Gaussian mass at the root to a positive multiple of $\Str Y^2$. The Gaussian mass of $e^{-c \Str Y^2}$ does not depend on $c > 0$, since $\mathfrak m$ has superdimension zero, and the constant factor is therefore $\pm 1$. With the orientation of $G_0/K_0$ fixed before \zcref{l:tube-volume}, it is $+1$. Hence $\dd\nu$ is the invariant measure of $\mathcal M_k$ with the orientation of $\mathcal B_k$; \zcref{s:assembly} uses this in the proofs of \zcref{p:asm-adapted,p:asm-jets}.

We let $K^\varpi$ denote the operator
$\varpi K_{\tau_{\rm phys}}\varpi^{-1}$, acting on functions of $(x, U)$
with the flat measure $\dd U\dd\nu$. Its kernel is
\begin{equation}\label{e:tube-raw-kernel}
 K^\varpi(x, U; y, U') = \varpi(U)\varpi(U')K_{\tau_{\rm phys}}\bigl(R(x, U), R(y, U')\bigr) ,
\end{equation}
where we write $\varpi(U) = \varpi(R_* + U)$. The two factors $\varpi$
come from the half-density change. Indeed, multiplying functions by
$\varpi$ turns the pulled-back measure $\varpi(U')^2\dd U'\dd\nu(y)$ into
the flat measure. We let $K^\varpi_{\rm nor}$ denote the
flat normal heat kernel, the operator in the normal variable $U$ with
the kernel $c_{\rm nor}\exp\{-\Str(U - U'')^2/(2h^4)\}$, where $c_{\rm nor}$ is the
constant for which this operator maps the constant function $1$ to itself;
in the balanced signature $c_{\rm nor} = 1$, since the normal space has
superdimension zero. We call it the frozen normal heat kernel of
$K^\varpi$.
Setting $x = y$ in $K^\varpi$ and integrating out the tangent increment
against its normalized Gaussian, we obtain $K^\varpi_{\rm nor}$ up to the
factor $\varpi(U)\varpi(U'')\varpi(S)^{-2} = 1 + O(\delta_W|V|^2)$, with
$S = R_* + (U + U'')/2$ and $V = (U - U'')/h^2$; this factor is treated
in \zcref{s:stab-uncharged}. We compute the spectral decomposition of
$K^\varpi_{\rm nor}$ in \zcref{l:tube-quadratic}.

\begin{definition}\label{d:tube-raw}
We call the realization of the chain on functions of the tubular
coordinates $(x, U)$, with the flat measure $\dd U\dd\nu$, in which one
link acts by $K^\varpi$ and the constant function $1$ is represented by
$\varpi$, the \emph{raw realization}.
\end{definition}

The gauged realization below is obtained from the raw realization by
conjugation with $w_0^{1/2}\gamma_h$, with the Gaussian gauge $\gamma_h$
of \eqref{e:tube-gamma}.

We call the square root $w_0^{1/2}$ of the source-free weight the
half-weight. On the normal tube, we write it as
\begin{equation}\label{e:tube-half-weight}
 w_0^{1/2} = w_{\rm quad}^{1/2}\, w_{\rm anh}^{1/2} ,
\end{equation}
where $w_{\rm quad}^{1/2}$ contains the constant and quadratic Taylor
terms of $\log w_0^{1/2}$ in the normal variables and
$w_{\rm anh}^{1/2}$ is the remaining anharmonic part. We retain the
physical weight $w_0$ in every signature and set
\[
 \zeta_p=w_0(R_*)=
 \left(e^{2\iu\kappa_Es_E}\frac{\kappa_E-\iu s_E}{\kappa_E+\iu s_E}\right)^{k-p},
 \qquad |\zeta_p|=1,\qquad \zeta_k=1.
\]
This follows by evaluating $e^{-\Str(R_*^2)/2}\Sdet(E-R_*)^{-1}$ at the
root of signature $p$. Choose a continuous branch of $\zeta_p^{1/2}$
on the energy interval, with $\zeta_k^{1/2}=1$ in the balanced signature, and fix
$w_0^{1/2}(R_*)=w_{\rm quad}^{1/2}(0)=\zeta_p^{1/2}$ and
$w_{\rm anh}^{1/2}(0)=1$. Thus the two quadratic half-weights retain
one factor $\zeta_p$ per step. The endpoint factors below use the same
physical half-weight, with its inverse at the right endpoint. For
operator norms, we extend $\log w_0^{1/2}$ and
$\log w_{\rm anh}^{1/2}$ from the tube by a fixed smooth invariant cutoff
on a slightly larger tube. The exponentials of the extended functions are
bounded invertible multipliers that agree with the analytic ones on the
tube.

We define the \emph{Gaussian gauge} to be the function
\begin{equation}\label{e:tube-gamma}
 \gamma_h(U) = \exp\Bigl\{-\frac12\sum_\sigma c_\sigma\Str(U_\sigma^2)\Bigr\} ,
\end{equation}
where $U_\sigma$ is the normal block of root $\sigma$ and $c_\sigma$ is the
number of \eqref{e:tube-c}. On the adapted real normal space of
\zcref{d:tube-cycle}, we have $U_\sigma = e^{-\iu\theta_\sigma}X_\sigma$
with $X_\sigma \in \mathfrak k_\sigma^\R$, and
$c_\sigma\Str(U_\sigma^2) = |c_\sigma|\Str(X_\sigma^2)$, since
$e^{-2\iu\theta_\sigma}c_\sigma = |c_\sigma|$. In particular, $\gamma_h$ is real on
the real tube, and its body is a Gaussian whose precision is of order $W$
in each even coordinate. We show in \zcref{l:tube-quadratic} that
conjugation by $\gamma_h$ maps the flat realization of the exact quadratic
normal transfer to the positive Wick realization of
\zcref{s:tube-oscillator}, in the standardized coordinates
$Z_\sigma = (2c_\sigma)^{1/2}U_\sigma$, which are real on the adapted real
normal space. In these coordinates $\gamma_h^2 = e^{-\Str(Z^2)/2}$, the
Gaussian of the Gaussian mean $\ell_0$. We define the analytic Berezin
pairing on the adapted tube by
\begin{equation}\label{e:tube-pairing-ad}
 \mathcal B_{\rm ad}(f, g) = \int f g\,\gamma_h^2\dd U\dd\nu .
\end{equation}
In the balanced signature, $\int\gamma_h^2\dd U = 1$, since the change of
variables to $Z$ has Berezinian one on a space of superdimension zero and
the Gaussian $e^{-\Str(U^2)/2}$ has the integral one for $\dd U$. The normal
part of $\mathcal B_{\rm ad}$ is then the pairing $\mathcal B_{\rm nor}$ of
\eqref{e:tube-pairing}: for normal vectors $u$ and $u'$, with $u'$ even,
and functions $f$ and $f'$ of the tangent variables,
\begin{equation}\label{e:tube-pairing-factor}
 \mathcal B_{\rm ad}(uf, u'f') = \mathcal B_{\rm nor}(u, u')\int ff'\dd\nu .
\end{equation}
In an unbalanced signature, $\int\gamma_h^2\dd U$ is a nonzero constant, a
fixed power of the $c_\sigma$.

We define the adapted transfer operator $A_h$, the exact quadratic
normal transfer $\mathbf M_h^{\rm q}$, the frozen normal transfer
$\mathbf F_h$, and the right and left endpoint factors $g_R$, $g_L$ by
\begin{equation}\label{e:tube-table}
\begin{aligned}
 A_h &= \gamma_h^{-1}w_0^{-1/2}\,T_\Gamma\,w_0^{1/2}\gamma_h
      = s_\Gamma\,\gamma_h^{-1}w_0^{1/2}K^\varpi w_0^{1/2}\gamma_h , \\
 \mathbf M_h^{\rm q} &= \gamma_h^{-1}w_{\rm quad}^{1/2}K^\varpi_{\rm nor}w_{\rm quad}^{1/2}\gamma_h ,
 \qquad
 \mathbf F_h = w_{\rm anh}^{1/2}\,\mathbf M_h^{\rm q}\,w_{\rm anh}^{1/2} , \\
 g_R &= \varpi\,w_0^{-1/2}\gamma_h^{-1} ,
 \qquad
 g_L = \varpi\,w_0^{1/2}\gamma_h^{-1} ,
\end{aligned}
\end{equation}
where $T_\Gamma$ is written in tubular coordinates with the half-density
change, that is, $T_\Gamma = w_\Gamma K^\varpi$. The second expression
for $A_h$ uses $w_\Gamma w_0^{-1/2} = s_\Gamma w_0^{1/2}$. The
source factor $s_\Gamma$ stands on the left. We call the normalization
\eqref{e:tube-table} the symmetric normal gauge.

The two endpoint factors represent the two ends of the chain. In the raw
realization, both ends are the half-density form $\varpi$ of the constant
function $1$, a vector at the right end and the linear form
$F \mapsto \int\varpi F\dd U\dd\nu$ at the left end. In the gauged
realization, vectors $F$ become $\gamma_h^{-1}w_0^{-1/2}F$, so that
$g_R = \gamma_h^{-1}w_0^{-1/2}\varpi$, and
\begin{equation}\label{e:tube-endpoint-duality}
 \int\varpi F\dd U\dd\nu = \mathcal B_{\rm ad}\bigl(g_L, \gamma_h^{-1}w_0^{-1/2}F\bigr)
\end{equation}
for all raw vectors $F$. This identity says that $g_L$ is the dual vector, for the analytic
Berezin pairing, of the linear form that ends the chain, and we call it
the analytic dual of $g_R$. It is not the Hilbert adjoint of $g_R$. The
frozen normal transfer $\mathbf F_h$ is symmetric for the analytic Berezin
pairing, $\mathbf F_h^{\rm tr} = \mathbf F_h$, since
\[
 \gamma_h\mathbf F_h\gamma_h^{-1}
 = w_{\rm anh}^{1/2}w_{\rm quad}^{1/2}K^\varpi_{\rm nor}w_{\rm quad}^{1/2}w_{\rm anh}^{1/2}
\]
and $K^\varpi_{\rm nor}$ has a symmetric kernel. All transposes in Part IV
are transposes for the analytic Berezin pairing, in the sense of
\zcref{s:tube-oscillator}.

\begin{lemma}\label{l:tube-class}
The functions $\varpi^{\pm 1}$, $w_0^{\pm 1/2}$, $w_{\rm quad}^{\pm 1/2}$,
$w_{\rm anh}^{\pm 1/2}$ and $\gamma_h^{\pm 1}$ on the normal tube are normal
class functions. In particular, the endpoint factors $g_R$ and $g_L$ are
normal class functions, and they are annihilated by the normal charges.
\end{lemma}

\begin{proof}
Let $k$ be an even invertible supermatrix with Grassmann entries that
commutes with $\Sigma$. Then $k = \diag(k_+, k_-)$ and
$k(R_* + U)k^{-1} = R_* + kUk^{-1}$. For $\varpi$, conjugation of $S$ by
$k$ conjugates $L_S$ by $\lambda_{k_+}\rho_{k_-^{-1}}$, and
\zcref{l:grass-sdet}\ref{i:grass-sdet-mult} shows that $\varpi$ is
unchanged. The weight $w_0$ is invariant under conjugation by
\zcref{r:rep-symmetry}, and the same holds for $w_0^{1/2}$, whose branch
is fixed at $U = 0$. Since $U \mapsto kUk^{-1}$ is linear, it maps the Taylor part of
each degree of $\log w_0^{1/2}$ at $U = 0$ to the Taylor part of the same
degree. Hence the constant and quadratic terms $\log w_{\rm quad}^{1/2}$ are invariant,
and therefore also $w_{\rm anh}^{1/2} = w_0^{1/2}/w_{\rm quad}^{1/2}$. Finally,
\[
 \Str\bigl((kUk^{-1})_\sigma^2\bigr) = \Str(k_\sigma U_\sigma^2k_\sigma^{-1}) = \Str(U_\sigma^2)
\]
by \zcref{l:grass-sdet}\ref{i:grass-sdet-trace}, so that $\gamma_h$ is
invariant. The products $g_R$ and $g_L$ of \eqref{e:tube-table} are
therefore invariant, and the normal charges, which are derivatives along
conjugations by elements of this kind, annihilate them.
\end{proof}

We keep the name $\mathbf F_h$ for the frozen normal transfer with the
normal cutoffs of \zcref{s:tube-cutoff}, and \zcref{s:tube-powers,s:tube-gap}
study it.

\begin{remark}\label{r:tube-transport}
On the tube, $w_0^{\pm 1/2}$ and $w_{\rm anh}^{\pm 1/2}$ are bounded
analytic multipliers, and the identities \eqref{e:tube-table} are exact
for all odd coefficients and all source jets. Indeed, every normal
determinant in $w_0$ has nonzero body on the tube. Its square root,
its inverse and its finite nilpotent completion are therefore analytic
and bounded there. In the standardized coordinates $U = hZ$, each
derivative of a coefficient carries a factor $h$, and the product rule
gives bounds in the graph norms $\|(\mathbf N + 1)^m f\|$ of the number
operator of \zcref{s:tube-oscillator}, which we use from \zcref{s:tube-cutoff} on. Setting $B_h = \gamma_h^{-1}T_\Gamma\gamma_h$, we have
\[
 A_h = w_0^{-1/2}B_hw_0^{1/2} , \qquad B_h^n = w_0^{1/2}A_h^nw_0^{-1/2} .
\] The condition numbers of the
half-weight therefore appear once in each power. All source and cutoff
multipliers are even functions, and they commute with these scalar
normal multipliers. In the balanced signature the equal even and odd
dimensions cancel the standardizing Berezinians and fix the Gaussian
vacuum pairing at one. In an unbalanced signature the constant
$\varpi(R_*)$ is kept separately until it is suppressed in
\zcref{p:tube-gap}.
\end{remark}

The transfer operator of \zcref{p:rep-exact} applies the onsite weight
after the heat factor. Its analytic transpose ends with a heat factor,
and the identities \eqref{e:tube-table} transport this endpoint without
changing the order of the factors.

\section{The quadratic normal transfer and the supercharge}\label{s:tube-quadratic}

We now compute the exact quadratic normal transfer of \eqref{e:tube-table}
in the positive Wick realization of \zcref{s:tube-oscillator}, and we
introduce the supercharge of the normal variables.

\subsection{The exact quadratic normal transfer}

Recall the roots $r_\sigma$ and the numbers $m_\sigma$, $c_\sigma$ and
$\theta_\sigma$ of \eqref{e:tube-c}, and set
\begin{equation}\label{e:tube-mu}
 A_\sigma = W^2 + \tfrac12 m_\sigma , \qquad
 \mu_\sigma = \frac{W^2}{A_\sigma + c_\sigma} , \qquad
 z_\sigma = -\log\mu_\sigma ,
\end{equation}
with the branches of positive real part, which are complex conjugate
for the two roots. We have $z_\sigma = 2\operatorname{arsinh}(m_\sigma^{1/2}/(2W))$,
so that $\Re z_\sigma \asymp W^{-1} = h^2$ and
$|\Im z_\sigma| \le C|E|\Re z_\sigma$. Recall the standardized
coordinates $Z_\sigma = (2c_\sigma)^{1/2}U_\sigma$ of \zcref{s:tube-gauge},
which scale the even and odd coordinates of each root block by the same
factor. Since $2|c_\sigma|h^2 = 2|m_\sigma|^{1/2}(1 + O(h^4))$
lies between two positive constants, $Z$ is comparable to $U/h$. We write
$U = hZ$ for this relation, absorbing the bounded factors
$(2c_\sigma h^2)^{1/2}$ into constants and cutoff radii, and we call $U$
the unscaled normal coordinate.

We also fix coordinates on a normal block. In the balanced signature, we
write a root block $U_\sigma$ through its even blocks $u_{11}$ and
$u_{22}$ and its odd blocks $\xi_1$ and $\xi_2$, all of size $k \times k$,
and we set
\begin{equation}\label{e:tube-normal-coordinates}
\begin{gathered}
 U_\sigma = \begin{pmatrix} u_{11} & \xi_1 \\ \xi_2 & u_{22}\end{pmatrix} ,
 \qquad
 \Str U_\sigma^2 = \sum_e\bigl(x_e^2 + y_e^2 + 2\alpha_e\beta_e\bigr) , \\
 u_{11} = \sum_ex_ee , \quad u_{22} = \iu\sum_ey_ee , \quad
 \xi_1 = \sum_e\alpha_ee , \quad \xi_2 = \sum_e\beta_ee ,
\end{gathered}
\end{equation}
where $\{e\}$ is a basis of the Hermitian $k \times k$ matrices that is
orthonormal for the form $\Tr(ee')$, the coordinates $x_e$ and $y_e$ are
even, and $\alpha_e$ and $\beta_e$ are odd. The identity for
$\Str U_\sigma^2$ follows from
$\Str U_\sigma^2 = \Tr(u_{11}^2) - \Tr(u_{22}^2) + 2\Tr(\xi_1\xi_2)$. On
the adapted real normal space of \zcref{d:tube-cycle}, the coordinates
$x_e$ and $y_e$ are $e^{-\iu\theta_\sigma}$ times real numbers. In an
unbalanced signature, the two even blocks have different sizes. We then
expand $u_{11}$ and $-\iu u_{22}$ in orthonormal bases of the Hermitian
matrices of their sizes, and we take the pairs of odd coordinates
$\alpha = (\xi_1)_{ij}$ and $\beta = (\xi_2)_{ji}$, so that
$\Str U_\sigma^2$ has the same form.

\begin{lemma}\label{l:tube-quadratic}
In the balanced signature, the exact quadratic normal transfer of
\eqref{e:tube-table} is
\[
 \mathbf M_h^{\rm q} = \mu_+^{\mathbf N_+}\mu_-^{\mathbf N_-}
\]
on the positive Wick realization. In the signature $p \ne k$, it is
$\lambda\,\mu_+^{\mathbf N_+}\mu_-^{\mathbf N_-}$ on the normal space of
that signature, where
\[
 \lambda=\zeta_p(\mu_+\mu_-)^{(p-k)^2/2},
 \qquad |\lambda| = e^{-(p - k)^2\Re z_+}.
\]
We use the same notation $\lambda=1$ in the balanced signature.
\end{lemma}

\begin{proof}
The two constant factors $\zeta_p^{1/2}$ in the quadratic half-weights
contribute $\zeta_p$ once. We first compute the quadratic transfer with
this scalar removed. We treat one even coordinate of root $\sigma$, and write it as
$U = e^{-\iu\theta_\sigma}x$ with $x$ real, as in \zcref{d:tube-cycle}. In
this coordinate, the kernel of one step of the exact quadratic normal
transfer, with the quadratic half-weights, is the symmetric Gaussian kernel
\[
 \frac{We^{-\iu\theta_\sigma}}{\sqrt{2\pi}}\exp\bigl\{-\tfrac12W^2e^{-2\iu\theta_\sigma}(x - y)^2 - \tfrac14m_\sigma e^{-2\iu\theta_\sigma}(x^2 + y^2)\bigr\}
\]
with respect to $\dd y$. We set
\[
 A_\sigma' = e^{-2\iu\theta_\sigma}A_\sigma , \qquad
 c_\sigma' = e^{-2\iu\theta_\sigma}c_\sigma = |c_\sigma| > 0 ,
\]
where the last identity is the definition of $\theta_\sigma$ in \eqref{e:tube-c}. Completing the
square in $y$, we find that
\[
\begin{aligned}
 &\frac{We^{-\iu\theta_\sigma}}{\sqrt{2\pi}}\int_\R e^{-\frac12W^2e^{-2\iu\theta_\sigma}(x - y)^2 - \frac14m_\sigma e^{-2\iu\theta_\sigma}(x^2 + y^2) - \frac12c_\sigma'y^2}\dd y \\
 &\qquad = \Bigl(\frac{W^2}{A_\sigma + c_\sigma}\Bigr)^{1/2}e^{-c_\sigma'x^2/2}
 = \mu_\sigma^{1/2}e^{-|c_\sigma|x^2/2} ,
\end{aligned}
\]
where we used the identity
\[
 \frac{W^4e^{-4\iu\theta_\sigma}}{A_\sigma' + c_\sigma'} = A_\sigma' - c_\sigma' ,
\]
which follows from $A_\sigma^2 - c_\sigma^2 = W^4$.

The same Gaussian integral with an additional linear term $e^{ty}$,
expanded in $t$, shows that the
kernel acts on the $n$th Hermite function of the real Gaussian
$e^{-|c_\sigma|x^2/2}$ by the factor $\mu_\sigma^{n + 1/2}$. These Hermite
functions form an orthonormal basis, so the kernel is diagonal in a real
orthonormal basis, and the corresponding ground state, the Gaussian gauge
$\gamma_h$, is real.

We now add the odd coordinates, which appear in $\Str U_\sigma^2$ in pairs
$(\alpha, \beta)$, through $2\alpha\beta$, as in
\eqref{e:tube-normal-coordinates}. This step is the supersymmetric cancellation
of the zero-point factors.

For one pair, the odd parts of the heat kernel,
of the two quadratic half-weights and of the Gaussian gauge
\eqref{e:tube-gamma} are
\[
 -W^{-2}\exp\{-W^2(\alpha - \alpha')(\beta - \beta')\} , \qquad
 e^{-m_\sigma\alpha\beta/2} , \quad e^{-m_\sigma\alpha'\beta'/2} , \qquad
 e^{-c_\sigma\alpha\beta} ,
\]
where the factor $-W^{-2}$ is the one for which the odd heat kernel maps
$1$ to $1$, with the Berezin integral of \zcref{d:grass-berezin} in
$(\alpha', \beta')$. Collecting the exponents, we find that the odd factor
of $\mathbf M_h^{\rm q}$ acts on functions of $(\alpha', \beta')$ by
\[
 f \longmapsto - W^{-2}e^{(c_\sigma - A_\sigma)\alpha\beta}
 \int\exp\bigl\{-(A_\sigma + c_\sigma)\alpha'\beta' + W^2(\alpha\beta' + \alpha'\beta)\bigr\}f(\alpha', \beta')\dd\alpha'\dd\beta' .
\]
Since the three terms in the last exponent are even and have square zero,
we have
\[
 \exp\bigl\{-(A_\sigma + c_\sigma)\alpha'\beta' + W^2(\alpha\beta' + \alpha'\beta)\bigr\}
 = 1 - (A_\sigma + c_\sigma)\alpha'\beta' + W^2\alpha\beta' + W^2\alpha'\beta - W^4\alpha'\beta'\alpha\beta ,
\]
and we obtain
\begin{equation}\label{e:tube-odd-wick}
\begin{gathered}
 1 \longmapsto W^{-2}(A_\sigma + c_\sigma) = \mu_\sigma^{-1} , \qquad
 \alpha \longmapsto \alpha , \qquad \beta \longmapsto \beta , \\
 \alpha\beta + (2c_\sigma)^{-1} \longmapsto W^{-2}(A_\sigma - c_\sigma)\bigl(\alpha\beta + (2c_\sigma)^{-1}\bigr)
 = \mu_\sigma\bigl(\alpha\beta + (2c_\sigma)^{-1}\bigr) ,
\end{gathered}
\end{equation}
where we used $A_\sigma^2 - c_\sigma^2 = W^4$, which cancels the term
with $\alpha\beta$ in the image of $1$ and gives
$W^{-2}(A_\sigma - c_\sigma) = \mu_\sigma$. The supplementary script
\texttt{tube\_odd\_wick.py} confirms the four images in
\eqref{e:tube-odd-wick} in exact arithmetic, with all their Grassmann
components.

In the standardized odd coordinates
$\tilde\alpha = (2c_\sigma)^{1/2}\alpha$ and
$\tilde\beta = (2c_\sigma)^{1/2}\beta$, these four vectors become $1$,
$\tilde\alpha$, $\tilde\beta$ and $(2c_\sigma)^{-1}(\tilde\alpha\tilde\beta + 1)$,
multiples of the odd Wick basis of \zcref{s:tube-oscillator}.
Hence the odd factor of one pair acts as $\mu_\sigma^{-1}\mu_\sigma^{\mathbf N_F}$
on the Wick realization. This is the Wick identity for the odd
coordinates: each odd coordinate carries the zero-point factor
$\mu_\sigma^{-1/2}$, which cancels the zero-point factor $\mu_\sigma^{1/2}$
of an even coordinate.

Tensoring over an orthonormal basis of normal Hermitian matrices, we obtain
$\mu_\sigma^{\mathbf N_\sigma}$ times the zero-point factor
$\mu_\sigma^{\operatorname{sdim}/2}$, where $\operatorname{sdim}$ is the
superdimension of the normal space of root $\sigma$. In the balanced
signature these superdimensions vanish. In the signature $p$, the normal
blocks $\operatorname{End}(V_+) \cong \mathfrak{gl}(k|p)$ and
$\operatorname{End}(V_-) \cong \mathfrak{gl}(k|2k - p)$ both have the
superdimension $(p - k)^2$, by \eqref{e:tube-sdim-hom}, and the
zero-point factors are $\mu_\sigma^{(p - k)^2/2}$. Their product
$(\mu_+\mu_-)^{(p - k)^2/2}$ has modulus $e^{-(p - k)^2\Re z_+}$,
since $z_- = \bar z_+$. Restoring the scalar $\zeta_p$ gives the stated
$\lambda$ and leaves its modulus unchanged.
\end{proof}

\begin{remark}\label{r:stab-fock}\label{r:tube-two-descriptions}
We use two descriptions of one step of the chain, and only one of them
leads to stability. The differential description \eqref{e:tube-decomposition}
identifies the generator without an expansion around the marginal, and
\zcref{s:cons} turns it into consistency on smooth vectors. The kernel
description, through the midpoint formula of \zcref{s:stab}, bounds the
marginals of the kernels by $C\delta_W$ and thereby verifies, for each step,
the hypothesis of \zcref{l:tools-defect}, which can be iterated over the
$h^{-4}$ steps of the chain on arbitrary inputs.

It is natural to try to prove stability from an energy bound for the
heat generator in the positive Wick metric. \zcref[S]{l:cons-short-heat}
transports this metric through the full Gaussian gauge to a flat positive
coefficient metric and estimates the normal charges and their Hilbert
adjoints there. The ordinary normal Laplacian supplies the gradient
energy needed to absorb the charge terms on a sufficiently small fixed
tube. This gives the bound $\exp(Ct h^{-2})$ at time $t$, which is
$1+O(h^2)$ over one link of duration $h^4/2$, but grows like
$\exp(C h^{-2})$ over a fixed macroscopic time. It therefore does not
give the iterable bound $1+O(h^4)$ per link. Invariance of the Gaussian
Berezin density is not used to assert skew-adjointness of odd charges in
the positive metric.

The obstruction is in the odd normal variables, whose heat has a nilpotent generator, which is
dissipative in no metric. By \eqref{e:tube-odd-wick}, the odd factor of one
step has the eigenvalues $\mu_\sigma^{-1}$, $1$, $1$, and $\mu_\sigma$, and
$|\mu_\sigma|^{-1} = e^{\Re z_\sigma} \ge 1 + ch^2$. The eigenvalue
$\mu_\sigma^{-1}$ is compensated by the even zero-point factor $\mu_\sigma$,
which appears only in the product of the heat with the half-weight. Since a
norm is at least the spectral radius, in every metric of tensor-product
form the odd heat and the odd part of the half-weight cannot both have norm
$1 + O(\delta_W)$. In rank one there are even invariant vectors
$u = \varphi(\Str U_\sigma^2)$, annihilated by the horizontal operator, on
which the real part of the quadratic form of the gauged generator is at
least $ch^{-2}\|u\|^2$; a numerical model in the supplementary material,
\texttt{fock\_dissipativity.py}, finds about $0.2h^{-2}$. For this reason we
integrate the odd normal variables against the complete Mehler factor,
which contains the half-weight, before taking any norm.
\end{remark}

\subsection{The supercharge and localization}

\begin{lemma}\label{l:tube-supercharge}
On the span of the Wick polynomials, let $\mathfrak q_{\rm nor}$ be the sum over
all balanced normal coordinates of the odd differential operators
\[
 \beta(\partial_x - \iu\partial_y) - (x - \iu y)\partial_\alpha .
\]
Then $\mathfrak q_{\rm nor}^2 = 0$ and $\mathfrak q_{\rm nor}\mathfrak q_{\rm nor}^* + \mathfrak q_{\rm nor}^*\mathfrak q_{\rm nor} = 2\mathbf N$,
and $\mathfrak q_{\rm nor}$ preserves the number of each coordinate. Its direct
sum over the number spaces is a closed operator, $\ker\mathfrak q_{\rm nor}$ is
closed, the spectral projections of $\mathbf N$ commute with
$\mathfrak q_{\rm nor}$, and the Wick polynomials in $\ker\mathfrak q_{\rm nor}$ are dense in
$\ker\mathfrak q_{\rm nor}$.
\end{lemma}

The operator $\mathfrak q_{\rm nor}$ is a supercharge of the supersymmetric
harmonic oscillator with number operator $\mathbf N$, in the sense of
these two identities. It is one of the odd normal charges of
\zcref{s:tube-operator}, and therefore every invariant function of $U$
is annihilated by it. To verify this, we write a balanced root block
$U$ through its blocks $u_{11}$, $\xi_1$, $\xi_2$, and $u_{22}$ as in
\eqref{e:tube-normal-coordinates}, and we take
$\mathfrak e = \zeta\begin{pmatrix} 0 & \Id \\ 0 & 0\end{pmatrix} \in \mathfrak k$ with an
odd parameter $\zeta$. For this $\mathfrak e$, we have
\[
 [\mathfrak e, U] = \zeta\begin{pmatrix} \xi_2 & u_{22} - u_{11} \\ 0 & \xi_2\end{pmatrix} ,
\]
so the variations of $u_{11}$, $u_{22}$, $\xi_1$, and $\xi_2$ are $\zeta\xi_2$,
$\zeta\xi_2$, $\zeta(u_{22} - u_{11})$, and $0$. In the coordinates of
\eqref{e:tube-normal-coordinates}, the induced derivation
on functions of $U$ therefore takes the form
\[
 \zeta\sum_e\bigl[\beta_e(\partial_{x_e} - \iu\partial_{y_e}) - (x_e - \iu y_e)\partial_{\alpha_e}\bigr] = \zeta\mathfrak q_{\rm nor} .
\]
The rotation and the standardization of
\zcref{d:tube-cycle} preserve this form, since the field is homogeneous
of degree zero. In the coordinates of the remark after
\zcref{c:grass-normalization}, $\mathfrak q_{\rm nor}$ is the half
$\mathfrak q_+$ of the supercharge $\mathfrak q$ of
\zcref{d:grass-supercharge}; unlike $\mathfrak q$, whose square is a
rotation generator, it squares to zero.

\begin{proof}
For one coordinate, let $a = (\partial_x - \iu\partial_y)/\sqrt2$ and
$b = (\partial_x + \iu\partial_y)/\sqrt2$. Together with their Gaussian
adjoints, they form two independent pairs of bosonic creation and
annihilation operators.
In the odd basis above, set
\[
 f_\alpha = \partial_\alpha , \quad f_\alpha^* = \alpha + \partial_\beta ,
 \qquad
 f_\beta = \partial_\beta , \quad f_\beta^* = \beta - \partial_\alpha .
\]
Their action on the four basis vectors verifies the canonical
anticommutation relations, and that $f_\alpha^*$ and $f_\beta^*$ are the
adjoints of $f_\alpha$ and $f_\beta$ in the positive metric. Since
$x - \iu y = \sqrt2(a + b^*)$ on Gaussian functions, the terms $\beta \cdot \sqrt2a$ and $-\sqrt2a\,\partial_\alpha$
combine into $\sqrt2f_\beta^*a$, and for one coordinate
\[
 \mathfrak q_{\rm nor} = \sqrt2(f_\beta^* a - f_\alpha b^*) .
\]
Each term exchanges one even and one odd excitation of the same
coordinate. From the canonical relations we obtain, for one coordinate,
\[
 \mathfrak q_{\rm nor}^2 = 0 , \qquad
 \mathfrak q_{\rm nor}\mathfrak q_{\rm nor}^* + \mathfrak q_{\rm nor}^*\mathfrak q_{\rm nor}
 = 2(a^*a + b^*b + f_\alpha^*f_\alpha + f_\beta^*f_\beta) ,
\]
and the cross terms between different coordinates cancel by
graded anticommutation. Summing over the coordinates proves the two
identities.

Let $\mathcal H_{\rm nor} = \bigoplus_{n \ge 0}\mathcal E_n$ be the
decomposition into the finite-dimensional eigenspaces of $\mathbf N$,
and let $\mathfrak q_{{\rm nor}, n}$ be the restriction of $\mathfrak q_{\rm nor}$ to
$\mathcal E_n$. We define $\mathfrak q_{\rm nor}$ by
\[
 \mathfrak q_{\rm nor}f = \sum_{n \ge 0}\mathfrak q_{{\rm nor}, n}f_n
 \quad\text{on the domain}\quad
 \Bigl\{f = \sum_{n \ge 0}f_n : \sum_{n \ge 0}\|\mathfrak q_{{\rm nor}, n}f_n\|^2 < \infty\Bigr\} .
\] Componentwise limits show that
this operator is closed, $\ker\mathfrak q_{\rm nor} = \bigoplus_n\ker\mathfrak q_{{\rm nor}, n}$
is closed, and the truncations to finitely many $n$ commute with
$\mathfrak q_{\rm nor}$ and converge strongly to the identity. On the domain of $\mathbf N$, this operator agrees with the differential operator, since the two operators are continuous for the graph norm of $\mathbf N$ and agree on
Wick polynomials.
\end{proof}

\begin{lemma}\label{l:tube-localization}
Let $U$ be a balanced normal supermatrix, and let
$\Str U^2 = \sum_a(x_a^2 + y_a^2 + 2\alpha_a\beta_a)$ in the coordinates
of \eqref{e:tube-normal-coordinates}. Let $f$ be a smooth function of $U$, with
Grassmann coefficients, such that $\mathfrak q_{\rm nor}f = 0$ and such that $f$
and its derivatives are bounded by $Ce^{a|U|^2}$ for some $a < 1/2$; for
instance, $f$ may be a Wick polynomial. Then the normalized Gaussian
Berezin integral of $f$ is the value $f_{\rm body}(0)$ of its body at the
origin. The same holds for a uniformly accretive complex Gaussian
precision, that is, for the Gaussian
$\exp\{-\frac12\sum_a\lambda_a(x_a^2 + y_a^2 + 2\alpha_a\beta_a)\}$ with one
complex number $\lambda_a$ per normal coordinate and $\Re\lambda_a \ge c > 0$,
provided that $a < c/2$;
each term of this exponent is annihilated by $\mathfrak q_{\rm nor}$.
\end{lemma}

\begin{proof}
This is the localization of an integral under a $\mathfrak q_{\rm nor}$-exact
deformation \cite{parisi1979random,schwarz1997supersymmetry}, in the form of \zcref{c:grass-normalization}. We use the coordinates $\zeta_a = x_a + \iu y_a$, $\bar\chi_a = \alpha_a$, and $\chi_a = 2\beta_a$ of the remark after that corollary, in which $\zeta^*\zeta + \chi^*\chi = \Str U^2$ and $\mathfrak q_+ = \mathfrak q_{\rm nor}$. Linear changes of coordinates multiply the Berezin integral by a constant, by \zcref{l:grass-berezin}\ref{i:grass-berezin-linear} for the odd coordinates, so normalized Gaussian integrals are the same in both coordinate systems. We apply \zcref{c:grass-normalization} with $\mathfrak q' = \mathfrak q_+$, $A = \frac12 \Id$, and $\gamma = a$, coefficientwise in the Grassmann coefficients of $f$. Its hypothesis $\gamma < \lambda_A = 1/2$ is our growth bound, and the corollary implies the first claim. For the complex precision, we take the diagonal matrix $A$ with entries $\lambda_a/2$, for which $\lambda_A \ge c/2 > a$.
\end{proof}

In particular, every function of $\Str V^2$, such as the invariant
cutoff of \zcref{s:tube-cutoff}, is annihilated by $\mathfrak q_{\rm nor}$,
including all its nilpotent terms.

\section{Cutoffs and Mehler defects}\label{s:tube-cutoff}

We now prove the estimates for the frozen normal transfer that the comparison of
\zcref{s:stab} needs. They concern the Mehler operator with complex times of order $h^2$, a normal cutoff at a radius $r$ that does not depend on $h$, and the normal charges.

\subsection{Setting}

Let $\mathcal H_{\rm nor} = L^2(\R^d) \otimes \mathcal H_{\rm odd}$ in
the flat realization, with $\mathcal H_{\rm odd}$ a fixed
finite-dimensional fermionic Fock space, and let the coordinates and
odd modes be grouped into finitely many species $\sigma$, with
$\mathbf N = \sum_\sigma\mathbf N_\sigma$. We consider
\[
 \mathbf M = \lambda\prod_\sigma e^{-z_\sigma\mathbf N_\sigma} ,
 \qquad
 c_0h^2 \le \Re z_\sigma \le C_0h^2 ,
 \qquad
 |\Im z_\sigma| \le C_0\Re z_\sigma ,
\]
where $0<|\lambda|\le1$ and $1-|\lambda|^2\le C_0h^2$. We set
$\underline z = \min_\sigma\Re z_\sigma$ and
$D_{\rm nor} = \Id - \mathbf M^*\mathbf M$. We call $\mathbf M$ the Mehler
operator and $D_{\rm nor}$ the normal defect. Since the
$\mathbf N_\sigma$ commute, $\mathbf M$ is a normal contraction,
$\mathbf M^* = \bar\lambda\prod_\sigma e^{-\bar z_\sigma\mathbf N_\sigma}$, and
\[
 D_{\rm nor} = \Id - \mathbf M\mathbf M^*
 = \Id - |\lambda|^2\prod_\sigma e^{-2\Re z_\sigma\mathbf N_\sigma} .
\]
Recall from \zcref{l:tube-quadratic} that the exact quadratic transfer
$\mathbf M_h^{\rm q}$ is of this form, with $z_\sigma$ as in
\eqref{e:tube-mu} and the full scalar $\lambda$, including $\zeta_p$,
of that lemma. In particular, $\mathbf M\Omega_0=\lambda\Omega_0$.
On $\mathbf P_0^\perp$, its defect is comparable to $D_+$ below:
the phase-free defect is bounded below by $ch^2\mathbf P_0^\perp$,
while $1-|\lambda|^2=O(h^2)$ adds at most a fixed multiple of that
defect. The scalar $\lambda$ therefore preserves these comparisons.
The proofs below use only the moduli
$|e^{-z_\sigma n}| = e^{-n\Re z_\sigma}$ and the positive real parts of
the Mehler precisions, and for this reason every statement also holds
for $\mathbf M^*$.
The zero eigenspace of $\mathbf N$ is spanned by $\Omega_0$. We fix
$0 < h \le r \le r_*$. Constants may depend on the dimension, on
$\mathcal H_{\rm odd}$, on $c_0$ and $C_0$, and on the indicated finite
data, but not on $h$, and we indicate dependence on $r$ explicitly. For an
integer $m \ge 0$ we let $\mathcal G^m$ denote the domain of
$(\mathbf N + 1)^m$ with the graph norm $\|(\mathbf N + 1)^mf\|$, and we
say that an operator is bounded in the graph norm of order $m$ if it is
bounded on $\mathcal G^m$.

Let $\eta$ be a smooth function on $[0, \infty)$, with $0 \le \eta \le 1$,
equal to one on $[0, 1]$ and to zero on $[4, \infty)$, and set
$\chi(x) = \eta(|x|^2)$ for $x \in \R^d$. Thus $\chi$ is radial, equals
one on the unit ball, and is supported in the ball of radius two.
We set $\chi_{r/h}(x) = \chi(hx/r) = \eta(h^2|x|^2/r^2)$ and
\[
\begin{gathered}
 \mathbf M^\chi = \chi_{r/h}\mathbf M\chi_{r/h} , \\
 \bar D_R = \Id - (\mathbf M^\chi)^*\mathbf M^\chi , \\
 \bar D_L = \Id - \mathbf M^\chi(\mathbf M^\chi)^* , \\
 D_+ = \Id - e^{-2\underline z(\mathbf N + 1)} .
\end{gathered}
\]
We call $\mathbf M^\chi$ the cutoff Mehler operator; it is a contraction,
since $0 \le \chi_{r/h} \le 1$ and $\|\mathbf M\| \le 1$. We define the invariant cutoff by
\[
 \chi_{\rm inv}(Z) = \eta\Bigl(\frac{h^2\Str(Z^2)}{2r^2}\Bigr) .
\]
Here $x$ is the even flat coordinate: the even coordinates of the
standardized normal supermatrix $Z$ are $\sqrt2 x$, by
\zcref{s:tube-oscillator}. Thus $\frac12\Str(Z^2)$ has body $|x|^2$,
and $\chi_{\rm inv}$ has exactly the body $\chi_{r/h}$. The invariant cutoff differs from
$\chi_{r/h}$ by finitely many nilpotent terms, which we estimate in
\zcref{l:tube-faces}.

\begin{lemma}\label{l:tube-slow}
Let $b$ be a bounded scalar or matrix-valued multiplier with bounded
first derivatives. Then
\[
 \|D_+^{-1/2}bD_+^{1/2}\| + \|D_+^{1/2}bD_+^{-1/2}\|
 \le C(\|b\|_\infty + \|\nabla b\|_\infty) .
\]
If $a$ is a multiplier bounded by one and supported in $|x| \ge cr/h$, then
\[
 \|aD_+^{-1/2}\| + \|D_+^{-1/2}a^*\| \le C_c(1 + r^{-1}) .
\]
Finally, $D_{\rm nor} \le 2\bar D_R$ and $D_{\rm nor} \le 2\bar D_L$ as
quadratic forms.
\end{lemma}

\begin{proof}
The function $u \mapsto (1 - e^{-2u})^{-1}$ is comparable, with absolute
constants, to $1 + u^{-1}$ on $u > 0$. By spectral calculus, it follows
that
\[
 \|D_+^{-1/2}f\|^2 \asymp \|f\|^2 + \underline z^{-1}\|(\mathbf N + 1)^{-1/2}f\|^2 .
\]
The form norm $\|(\mathbf N + 1)^{1/2}f\|$ is equivalent to
$\|\nabla f\| + \||x|f\| + \|f\|$, and the product rule bounds
multiplication by $b$ on the form domain by
$C(\|b\|_\infty + \|\nabla b\|_\infty)$. By duality the same bound
holds on the dual space, with the norm $\|(\mathbf N + 1)^{-1/2}f\|$, and
the first estimate follows from the displayed equivalence.

The form inequality $|x|^2 \le C_d(\mathbf N + 1)$ implies that
$\|a(\mathbf N + 1)^{-1/2}\| \le C_ch/r$. Combining this with
$D_+^{-1/2} \le C(\Id + \underline z^{-1/2}(\mathbf N + 1)^{-1/2})$, which
follows from the scalar inequality above by spectral calculus, we
obtain the second estimate.

For the last assertion we use the identity
\[
 \bar D_R = (1 - \chi_{r/h}^2)
 + \chi_{r/h}\mathbf M^*(1 - \chi_{r/h}^2)\mathbf M\chi_{r/h}
 + \chi_{r/h}D_{\rm nor}\chi_{r/h} ,
\]
and the same identity for $\bar D_L$ with $\mathbf M$ and $\mathbf M^*$
exchanged, which holds since $\mathbf M\mathbf M^* = \mathbf M^*\mathbf M$.
Since $0 \le D_{\rm nor} \le \Id$, we have
\[
 \|D_{\rm nor}^{1/2}f\| \le \|D_{\rm nor}^{1/2}\chi_{r/h}f\| + \|(1 - \chi_{r/h})f\| .
\]
Squaring and using $(1 - \chi_{r/h})^2 \le 1 - \chi_{r/h}^2$, we obtain
$D_{\rm nor} \le 2\bar D_R$, and likewise $D_{\rm nor} \le 2\bar D_L$.
\end{proof}

We call the operators $x_j$ and $\partial_j$ letters. An oscillator
polynomial of degree $s$ is a finite sum of products of at most $s$
letters with fixed finite matrices on $\mathcal H_{\rm odd}$ as
coefficients, and we let $O_s$ denote such a polynomial. All bounds below
are uniform over a fixed bounded set of coefficients.

\begin{lemma}\label{l:tube-polynomial}
For every oscillator polynomial $O_s$ of degree at most $s$,
\[
 \|D_+^{-1/2}O_s\mathbf MD_+^{-1/2}\| \le C_s\underline z^{-\max(1, s/2)} ,
\]
and the same bound holds with the factors in the opposite order.
\end{lemma}

\begin{proof}
In creation and annihilation coordinates, $O_s$ changes the number by
one of finitely many integers, bounded in terms of $s$ and
$\mathcal H_{\rm odd}$, and its norm on the eigenspace of $\mathbf N$
with eigenvalue $n$ is at most $C_s(n + 1)^{s/2}$, since
$\|a_jP_n\| \le \sqrt n$ and $\|a_j^*P_n\| \le \sqrt{n + 1}$ for the
spectral projections $P_n$ of $\mathbf N$. The finitely many shifted
values $n' + 1$ are comparable to $n + 1$, and so are the scalar weights
$1 - e^{-2\underline z(n + 1)}$. On the eigenspace with eigenvalue $n$,
$\mathbf M$ has norm at most $e^{-\underline zn}$. Each component of
fixed number shift is bounded by a constant times
\[
 \sup_{n \ge 0}\frac{(n + 1)^{s/2}e^{-\underline zn}}{1 - e^{-c_s\underline z(n + 1)}} .
\]
For $\underline z(n + 1) \le 1$ this supremum is bounded by
$C_s\underline z^{-1}(n + 1)^{s/2 - 1}$, and for the complementary range
the exponential gives $C_s\underline z^{-s/2}$. Taking the maximum
proves the bound, and taking adjoints proves the opposite order.
\end{proof}

We will also use the following interpolation inequality. If $D$ is a
bounded positive operator with bounded inverse and $X$ is bounded, then
\begin{equation}\label{e:tube-interpolation}
 \|D^{-1/2}XD^{-1/2}\| \le \max\bigl(\|D^{-1}X\|, \|XD^{-1}\|\bigr) .
\end{equation}
Indeed, the function $\xi \mapsto D^{-\xi}XD^{\xi - 1}$ is bounded and
analytic on the strip $0 \le \Re\xi \le 1$, and its norm is at most
$\|XD^{-1}\|$ on $\Re\xi = 0$ and at most $\|D^{-1}X\|$ on $\Re\xi = 1$;
the three-lines theorem gives \eqref{e:tube-interpolation} at
$\xi = 1/2$. It applies to $D = D_+$, since $D_+ \ge 1 - e^{-2\underline z}$.

\subsection{Normal charges and words}

We call an oscillator polynomial $\mathfrak q_a$ of degree at most one
with finite fermionic coefficients an odd charge, and an operator
\[
 \mathfrak j_a = \sum_{i, j}a_{ij}x_i\partial_j + \mathfrak j_{a, F} ,
 \qquad a_{ij} = -a_{ji} ,
\]
with a fixed finite matrix $\mathfrak j_{a, F}$, a compact charge. We
assume that the charges are the normal charges of
\zcref{s:tube-operator}, that is, the actions of the stabilizer
generators. Under this assumption they preserve every $\mathbf N_\sigma$.
Hence they commute with $\mathbf M$ and with $\mathbf P_0$, they annihilate
$\Omega_0$ and its dual, and they commute with the invariant cutoff
$\chi_{\rm inv}$, which is a function of the invariant $\Str(hZ)^2$. We call a
finite product $\mathbf w$ of charges a word, and its number of factors
its degree. Since $\mathfrak j_a$ is quadratic in the letters, its norm on
the eigenspace with eigenvalue $n$ grows like $n$, and the cutoff is
needed to bound its coordinate factor.

We now count, heuristically, the powers of $h$ in a word; the next
lemma makes the count precise. In \zcref{s:stab}, each charge carries the factor
$h^2$, which is the size of the endpoint increment of one link. On the
number levels $n \lesssim h^{-2}$, where the Mehler factor is not small,
an odd charge costs $h^{-1}$, and a compact charge costs
$(r/h)h^{-1} = rh^{-2}$, since the cutoff bounds its coordinate factor
by $r/h$ and its derivative costs $h^{-1}$. A Mehler factor between two
inverse half-defects $D_+^{-1/2}$ absorbs a polynomial of degree $s$ at
the cost $h^{-\max(2, s)}$, by \zcref{l:tube-polynomial}. It thus supplies
the two inverse half-defects, each of size $h^{-1}$, at no extra cost
once $s \ge 2$. For a word with $a$ odd and $b$ compact charges and
$a + b \ge 2$, the count is
\[
 h^{2(a + b)}h^{-a}(rh^{-2})^b = h^ar^b .
\]

\begin{lemma}\label{l:tube-word}
Let $\mathbf w$ be a fixed word with $a$ odd charges and $b$ compact
charges, and let $n = a + b \ge 2$. Then
\[
 \|D_+^{-1/2}h^{2n}\chi_{\rm inv}\,\mathbf w\,\mathbf M\chi_{\rm inv}D_+^{-1/2}\|
 \le C_\mathbf w h^ar^b + C_\mathbf w(r)h ,
\]
and the adjoint satisfies the same bound. On the range of $\mathbf P_0^\perp$, the
same estimate holds with $D_{\rm nor}^{-1/2}\mathbf P_0^\perp$ in place of
$D_+^{-1/2}$. The vacuum row and column vanish:
\begin{equation}\label{e:tube-word-vacuum}
 \mathbf P_0\chi_{\rm inv}\,\mathbf w\,\mathbf M\chi_{\rm inv}
 = \chi_{\rm inv}\,\mathbf w\,\mathbf M\chi_{\rm inv}\mathbf P_0 = 0 .
\end{equation}
For a single odd charge with the factor $h^4$,
$\|D_+^{-1/2}h^4\chi_{\rm inv}\mathfrak q_a\mathbf M\chi_{\rm inv}D_+^{-1/2}\| \le Ch^2$,
and for a single compact charge the corresponding bound is $C(rh + h^2)$.
\end{lemma}

\begin{proof}
We move the coordinate factor of each compact charge to the left, using
$[\partial_i, x_j] = \delta_{ij}$, and we leave the coordinate factors of
the odd charges in place. Every resulting term is of the form
$x^\alpha O_s$ with $|\alpha| = j \le b$ and $s \le a + j$, where the finite
matrix terms of the compact charges only lower these degrees.
Commuting a coordinate past a derivative removes one coordinate and one
derivative. It therefore preserves this relation, and induction on the degree
of the word proves the expansion.

We now define the multiplier $b_\alpha$ by
\[
 \chi_{\rm inv}x^\alpha = (r/h)^j\,b_\alpha .
\] The matrix-valued
multiplier $b_\alpha$ and its first derivatives are bounded, since
$r/h \ge 1$ and each nilpotent term of $\chi_{\rm inv}$ is a multiplier
of the same kind times a power of $(h/r)^2$. Using \zcref{l:tube-slow} at
both ends and \zcref{l:tube-polynomial}, we bound the contribution of
this term by
\[
 C_\mathbf w h^{2n}(r/h)^jh^{-\max(2, a + j)} .
\]
For $j = b$, we have $\max(2, a + j) = n$, since $a + b = n \ge 2$, and
the bound reduces to $C_\mathbf w h^ar^b$. For $j < b$, the bound carries
the power $h^{a + 2(b - j)}$ with $a + 2(b - j) \ge 2$ if $a + j \ge 2$, and
the power $h^{2n - j - 2}$ with $2n - j - 2 \ge 1$ if $a + j < 2$; thus every such term
is at most $C_\mathbf w(r)h$. The opposite order follows from the same
proof, or by taking adjoints. On the range of $\mathbf P_0^\perp$, the scalar weights of
$D_{\rm nor}$ and $D_+$ are comparable, which gives the assertion with
$D_{\rm nor}^{-1/2}\mathbf P_0^\perp$.

Since every charge commutes with $\chi_{\rm inv}$ and $\mathbf M$, we have
$\mathbf w\mathbf M\chi_{\rm inv} = \chi_{\rm inv}\mathbf M\mathbf w$ and
$\chi_{\rm inv}\mathbf w = \mathbf w\chi_{\rm inv}$. Together with
$\mathbf w \mathbf P_0 = \mathbf P_0\mathbf w = 0$, these identities give \eqref{e:tube-word-vacuum}. For a
single odd charge, the same argument with $s = 1$ and $j = 0$ gives
$h^4\underline z^{-1} \le Ch^2$. A compact charge gives a term with
$j = s = 1$ and a bounded finite matrix term, which are bounded by
$h^4(r/h)\underline z^{-1} \le Crh$ and by $Ch^2$.
\end{proof}

The reference $\mathbf M^\chi$ uses the scalar cutoff $\chi_{r/h}$, since
$\chi_{\rm inv}$ is not a contraction in the positive metric. The next
lemma bounds the difference between the two cutoffs relative to the
normal defect.

\begin{lemma}\label{l:tube-faces}
There is a decomposition
\[
\begin{gathered}
 [\chi_{r/h}, \mathbf M] = \mathbf P_0^\perp \mathbf K_h\mathbf P_0^\perp + \mathbf R_h , \\
 \|D_{\rm nor}^{-1/2}\mathbf P_0^\perp \mathbf K_h\mathbf P_0^\perp D_{\rm nor}^{-1/2}\| \le C(r)h^2 , \\
 \|\mathbf R_h\| \le C(r)h^{-L}e^{-cr^2/h^2} ,
\end{gathered}
\]
for some $L$. The same holds for the operators $b_h\mathbf M\chi_{r/h}$
and $\chi_{r/h}\mathbf Mb_h$, where $b_h$ is a fixed matrix-valued
multiplier supported in a fixed enlargement of the transition annulus
of $\chi_{r/h}$ such that $\|b_h\|_\infty \le C(r)h^2$. In particular, it
holds for the nilpotent terms of $\chi_{\rm inv}$.
\end{lemma}

\begin{proof}
For one even coordinate of species $\sigma$, the kernel of
$e^{-z_\sigma\mathbf N_\sigma}$ is \eqref{e:tube-mehler}, and the even
kernel of $\mathbf M$ is the product of these factors. In the sector we
have $\Re\coth(z/2) \ge c/\underline z$, $\Re\tanh(z/2) \ge c\underline z$
and $|z| \le C\underline z$. Completing the squares, we find that the
absolute row and column integrals of the kernel are bounded, and that
with an additional factor $|x - y|$ they are bounded by
$C\underline z^{1/2}$. The finite odd Mehler factor is bounded.

Let $a$ be an annular multiplier, equal to one on a fixed neighborhood
of the transition annulus of $\chi_{r/h}$. If
$\chi_{r/h}(x) \ne \chi_{r/h}(y)$ and $x$ or $y$ lies outside the support
of $a$, then $|x - y| \ge cr/h$. The part of the kernel with
$|x - y| \ge cr/h$ has Schur norm at most $C(r)h^{-L}e^{-cr^2/(h^2\underline z)}$,
by the Gaussian bound. For the remaining part,
$|\chi_{r/h}(x) - \chi_{r/h}(y)| \le C(h/r)|x - y|$. We therefore have
\[
 [\chi_{r/h}, \mathbf M] = aS_ha + \mathbf R'_h ,
 \qquad
 \|S_h\| \le C(h/r)\underline z^{1/2} \le Ch^2/r ,
\]
with a remainder $\mathbf R'_h$ of the stated Gaussian size. Applying the annulus estimate of
\zcref{l:tube-slow} on both sides, we obtain
\[
 \|D_+^{-1/2}aS_haD_+^{-1/2}\| \le C(h^2/r)(1 + r^{-1})^2 .
\]
On the range of $\mathbf P_0^\perp$ the defects $D_{\rm nor}$ and $D_+$ are
comparable, which implies the bound on
$D_{\rm nor}^{-1/2}\mathbf P_0^\perp \mathbf K_h\mathbf P_0^\perp D_{\rm nor}^{-1/2}$. The vacuum row and
column are Gaussian-small, because
$[\chi_{r/h}, \mathbf M]\mathbf P_0 = (\lambda\chi_{r/h} - \mathbf M\chi_{r/h})\mathbf P_0$,
$\mathbf P_0[\chi_{r/h}, \mathbf M] = \mathbf P_0(\chi_{r/h}\mathbf M - \lambda\chi_{r/h})$, and
$(1 - \chi_{r/h})\Omega_0$ is a Gaussian tail. We put them and $\mathbf R'_h$
into $\mathbf R_h$.

For $b_h\mathbf M\chi_{r/h}$, we localize the input of the Mehler kernel
to an enlarged annulus. The discarded part again has separation $cr/h$
and the same Gaussian bound. The retained kernel has operator norm at
most $C(r)h^2$ by Schur's test. Its output and its input are both
supported in annuli, so the annulus estimate of \zcref{l:tube-slow} on
each side gives the bound with inverse half-defects on both sides, as for
the commutator, and the opposite order follows by taking adjoints. For the
invariant cutoff, finite Taylor expansion in the nilpotent part gives
terms $(h/r)^{2j}\eta^{(j)}(h^2|x|^2/r^2)\,F_j$ with $j \ge 1$, fixed
finite matrices $F_j$ and the same annular support. These terms satisfy
the hypothesis, since $(h/r)^{2j} \le C(r)h^2$.
\end{proof}

\section{Mehler kernels with amplitudes}\label{s:tube-amplitude}

The transfer kernel of \zcref{s:stab} inserts into the Mehler kernel
amplitudes that need not preserve the normal number. We treat them
through exact identities for their kernels. For simplicity we take one
species and first remove the constant scalar $\lambda$, so that
$\lambda^{-1}\mathbf M = e^{-z\mathbf N}$. The scalar is restored by
multiplying the amplitude by $\lambda$; all bounds below are unchanged
since $|\lambda|\le1$. For several species the
Gaussian below is replaced by the product of the Gaussians of the
species. In the midpoint and increment variables
\[
 U = \frac{h(x + y)}{2} , \qquad V = \frac{x - y}{h} ,
\]
the even kernel \eqref{e:tube-mehler} is
\[
\begin{gathered}
 k_z(x, y) = \frac{e^{dz/2}}{(2\pi\sinh z)^{d/2}}
 \exp\bigl\{-\tfrac12c_z|V|^2 - t_z|U|^2\bigr\} , \\
 c_z = \tfrac12h^2\coth(z/2) , \quad t_z = h^{-2}\tanh(z/2) .
\end{gathered}
\]
In the sector we have $\Re c_z, \Re t_z \ge c$ and $|c_z| + |t_z| \le C$.
Here $U$ is the unscaled normal midpoint and $V$ the normalized
increment, and both are of order one under the kernel.

For integers $k, L \ge 0$ and numbers $\varkappa_0, \varkappa_1 \ge 0$, we
let $\mathcal A_{k, L}(\varkappa_0, \varkappa_1)$ denote the class of
$C^k$ maps $a \colon \R^d \times \R^d \to \operatorname{End}(\mathcal H_{\rm odd})$
such that for all $|\alpha| + |\beta| \le k$,
\[
 \|\partial_U^\alpha\partial_V^\beta a(U, V)\| \le \varkappa_1\langle U\rangle^L\langle V\rangle^L ,
 \qquad
 \|\partial_V^\beta a(U, V)\| \le \varkappa_0\langle U\rangle^L\langle V\rangle^L ,
\]
where $\langle u\rangle = (1 + |u|^2)^{1/2}$. We call such maps
amplitudes. Since the second bound includes $\beta = 0$, the parameter $\varkappa_0$
bounds the amplitude itself, while derivatives in the midpoint may cost
$\varkappa_1$. For an amplitude $a$ we define the operator
\[
 (\mathbf M[a]f)(x) = \int k_z(x, y)\,a\Bigl(\frac{h(x + y)}{2}, \frac{x - y}{h}\Bigr)f(y)\dd y .
\]
The odd Mehler factor $e^{-z\mathbf N_F}$ and fixed finite odd
coefficients are absorbed into $a$. For instance, $\mathbf M = \mathbf M[a]$
with $a = \lambda e^{-z\mathbf N_F}$. Finite sums of such operators are treated
in the same way.

\begin{lemma}\label{l:tube-amplitude}
Let $a \in \mathcal A_{k, L}(\varkappa_0, \varkappa_1)$, where $k$ is large
enough depending on the orders $m$ and $s$ below. Constants depend on
$k$, $L$, $m$, $s$, the dimension, $\mathcal H_{\rm odd}$, and the sector.
\begin{enumerate}[label=(\roman*)]
\item We have
$\|\mathbf M[a]\| \le C\sup_{U, V}\langle U\rangle^{-L}\langle V\rangle^{-L}\|a(U, V)\| \le C\varkappa_0$,
and $\mathbf M[a]^* = \mathbf M[a^\sharp]$ with $z$ replaced by $\bar z$
and $a^\sharp(U, V) = a(U, -V)^*$.
\item For all $j$, the following identities hold:
\begin{align*}
 [x_j, \mathbf M[a]] &= h\,\mathbf M[V_ja] ,
 &
 [\partial_j, \mathbf M[a]] &= \mathbf M[b_j] ,
 \\
 x_j\mathbf M[a] &= \mathbf M[(h^{-1}U_j + hV_j/2)a] ,
 &
 \partial_j\mathbf M[a] &= \mathbf M[a^{(j)}] ,
\end{align*}
where $b_j = h\partial_{U_j}a - 2ht_zU_ja$ and
\[
 a^{(j)} = h^{-1}(\partial_{V_j}a - c_zV_ja) + h(\tfrac12\partial_{U_j}a - t_zU_ja) ,
\]
and $[\mathbf N_F, \mathbf M[a]] = \mathbf M[[\mathbf N_F, a]]$.
\item There exists $a_0 \in \operatorname{End}(\mathcal H_{\rm odd})$ such that
\[
 \Bigl\|a_0 - \int\mathfrak g_z(V)\,a(0, V)\dd V\Bigr\| \le Ch^2\varkappa_1 ,
 \qquad
 \|(\mathbf N + 1)^m(\mathbf M[a]\Omega_0 - a_0\Omega_0)\| \le Ch(\varkappa_0 + \varkappa_1)
\]
for every $m \ge 0$, where $\mathfrak g_z$ is the normalized complex
Gaussian \eqref{e:tube-vacuum-gaussian} below and $a_0\Omega_0$ is the
even vacuum times $a_0$ applied to the odd vacuum. In particular, if
$a(0, \cdot)$ has vanishing Gaussian moment, then
$\|(\mathbf N + 1)^m\mathbf M[a]\Omega_0\| \le Ch(\varkappa_0 + \varkappa_1)$.
\item For all integers $m$ and oscillator polynomials $O_s$ of degree at
most $s$,
\begin{gather*}
 \|(\mathbf N + 1)^mO_s\mathbf M[a](\mathbf N + 1)^{-m}\| \le Ch^{-s}(\varkappa_0 + h\varkappa_1) ,
 \\
 \|D_+^{-1/2}O_s\mathbf M[a]\| + \|O_s\mathbf M[a]D_+^{-1/2}\| \le Ch^{-\max(1, s)}(\varkappa_0 + h\varkappa_1) ,
 \\
 \|D_+^{-1/2}O_s\mathbf M[a]D_+^{-1/2}\| \le Ch^{-\max(2, s)}(\varkappa_0 + h\varkappa_1) .
\end{gather*}
In particular, the estimate of \zcref{l:tube-word} on the range of
$\mathbf P_0^\perp$ remains true with $\mathbf M$ replaced by $\mathbf M[a]$ and
multiplied by $C(\varkappa_0 + h\varkappa_1)$, and its vacuum row and
column are given by part (iii).
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with (i). The row and column integrals of
$|k_z(x, y)|\langle U\rangle^L\langle V\rangle^L$ are bounded, since the
increment Gaussian has width $h$ in $x - y$, the midpoint Gaussian
$e^{-c|U|^2}$ absorbs $\langle U\rangle^L$, and
$|e^{dz/2}(2\pi\sinh z)^{-d/2}| \le Ch^{-d}$. Schur's test gives the bound.
The kernel of $\mathbf M[a]^*$ is
\[
 \overline{k_z(y, x)}\,a(U, -V)^* = k_{\bar z}(x, y)\,a^\sharp(U, V) ,
\]
where we used that $k_z$ is symmetric and $\overline{k_z} = k_{\bar z}$.

We now prove (ii). The kernels of $x_j\mathbf M[a]$ and $\mathbf M[a]x_j$ are
the kernel of $\mathbf M[a]$ multiplied by $x_j$ and by $y_j$, and
$x_j = h^{-1}U_j + hV_j/2$, $y_j = h^{-1}U_j - hV_j/2$. The kernel of
$\partial_j\mathbf M[a]$ is the $x_j$-derivative of the kernel, and
integration by parts shows that the kernel of $\mathbf M[a]\partial_j$ is
minus its $y_j$-derivative. We have
\[
 \partial_{x_j}k_z = -(h^{-1}c_zV_j + ht_zU_j)\,k_z ,
 \qquad
 (\partial_{x_j} + \partial_{y_j})k_z = -2ht_zU_j\,k_z ,
\]
and $\partial_{x_j} = \frac h2\partial_{U_j} + h^{-1}\partial_{V_j}$,
$\partial_{x_j} + \partial_{y_j} = h\partial_{U_j}$ on functions of $(U, V)$.
The identities follow from these relations. All of them are algebraic in $z$,
so they hold in the complex sector.

Next, we prove (iii). We write $\Omega_0 = \Omega_B \otimes \Omega_F$. By the
description of the ground-state transform after \eqref{e:tube-mehler},
substituting $y = x - hV$, we obtain
\[
 \frac{(\mathbf M[a]\Omega_0)(x)}{\Omega_B(x)} = \beta_a(x)\Omega_F ,
 \qquad
 \beta_a(x) = \int\mathfrak g_z(V - \lambda_zx)\,a\bigl(hx - \tfrac12h^2V, V\bigr)\dd V ,
\]
where
\begin{equation}\label{e:tube-vacuum-gaussian}
 \mathfrak g_z(w) = (\pi s_z)^{-d/2}\exp\{-w \cdot w/s_z\} ,
 \qquad s_z = (1 - e^{-2z})/h^2 ,
 \qquad \lambda_z = (1 - e^{-z})/h = O(h) .
\end{equation}
In the sector $\Re(1/s_z) \ge c$, so
$|\mathfrak g_z(V - \lambda_zx)| \le Ce^{-c|V|^2 + Ch^2|x|^2}$. We set
$a_0 = \beta_a(0)$. The first bound in (iii) follows from
$|U| \le h^2|V|$ at $x = 0$. Each derivative of $\beta_a$ brings out a
factor $\lambda_z$ or $h\partial_U$, which gives, for $|\nu| \ge 1$,
\[
 |\partial_x^\nu\beta_a(x)| \le Ch(\varkappa_0 + \varkappa_1)\langle x\rangle^Le^{Ch^2|x|^2} .
\]
Writing
\[
 \beta_a(x) - \beta_a(0) = \int_0^1x \cdot \nabla\beta_a(tx)\dd t ,
\]
we find the same bound for $\beta_a - \beta_a(0)$, with $L + 1$ in place
of $L$. Since $(\mathbf N + 1)^m$ is a differential operator of order $2m$
with polynomial coefficients and $e^{-|x|^2/2 + Ch^2|x|^2} \le e^{-|x|^2/4}$
for small $h$, the second bound in (iii) follows.

It remains to prove (iv). We first record how the identities of (ii)
change the class. Let
$b \in \mathcal A_{k, L}(\varkappa_0', \varkappa_1')$ and let $\ell$ be a
letter. A commutator gains a factor $h$:
\[
 [\ell, \mathbf M[b]] = \mathbf M[b'] ,
 \qquad
 b' \in \mathcal A_{k - 1, L + 1}\bigl(Ch(\varkappa_0' + \varkappa_1'), Ch\varkappa_1'\bigr) ,
\]
and $[\mathbf N_F, \mathbf M[b]] = \mathbf M[[\mathbf N_F, b]]$ with
$[\mathbf N_F, b] \in \mathcal A_{k, L}(C\varkappa_0', C\varkappa_1')$. A
letter absorbed into the kernel on the left costs a factor $h^{-1}$:
\[
 \ell\,\mathbf M[b] = \mathbf M[b''] ,
 \qquad
 b'' \in \mathcal A_{k - 1, L + 1}\bigl(C(h^{-1}\varkappa_0' + h\varkappa_1'), Ch^{-1}\varkappa_1'\bigr) ,
\]
and the same holds on the right, since $\mathbf M[b]\ell = \ell\mathbf M[b] - [\ell, \mathbf M[b]]$.

We first bound $(\mathbf N + 1)^m\mathbf M[b](\mathbf N + 1)^{-m}$ for an
integer $m \ge 1$. Writing $\operatorname{ad}_X(Y) = [X, Y]$, we have
\[
 (\mathbf N + 1)^m\mathbf M[b](\mathbf N + 1)^{-m}
 = \sum_{i \le m}\binom mi\operatorname{ad}_{\mathbf N + 1}^i(\mathbf M[b])(\mathbf N + 1)^{-i} .
\]
Since $[\mathbf N, x_j] = -\partial_j$ and $[\mathbf N, \partial_j] = -x_j$,
the commutator rule shows by induction that
$\operatorname{ad}_{\mathbf N + 1}^i(\mathbf M[b])$ is a finite sum of terms
$\Lambda_1\mathbf M[b_\Lambda]\Lambda_2$, where $\Lambda_1$ and $\Lambda_2$
are products of letters of total degree at most $i$ and the
coefficients of $b_\Lambda$ satisfy
$\varkappa_0(b_\Lambda) + h\varkappa_1(b_\Lambda) \le C(\varkappa_0' + h\varkappa_1')$.
Moving the letters of $\Lambda_1$ to the right by the commutator rule
preserves this form with $\Lambda_1 = \Id$. Since a product of at most
$2i$ letters is bounded relative to $(\mathbf N + 1)^i$, part (i) implies
that
\[
 \|(\mathbf N + 1)^m\mathbf M[b](\mathbf N + 1)^{-m}\| \le C(\varkappa_0' + h\varkappa_1') .
\]
For negative $m$ we apply this to $\mathbf M[b]^* = \mathbf M[b^\sharp]$
and take adjoints.

Now let $O_s$ be given. Absorbing its letters on the left, we have
$O_s\mathbf M[a] = \mathbf M[a_s]$ with
$\varkappa_0(a_s) \le Ch^{-s}(\varkappa_0 + h^2\varkappa_1)$ and
$\varkappa_1(a_s) \le Ch^{-s}\varkappa_1$. The first bound in (iv) then
follows from the previous paragraph. For the third, we use
\eqref{e:tube-interpolation} with $X = O_s\mathbf M[a]$, the bound
$\|D_+^{-1}Y\| \le C(\|Y\| + h^{-2}\|(\mathbf N + 1)^{-1}Y\|)$, which
holds by spectral calculus, and its mirror image on the right. We have
\[
 \|O_s\mathbf M[a]\| \le Ch^{-s}(\varkappa_0 + h^2\varkappa_1) ,
 \qquad
 \|(\mathbf N + 1)^{-1}O_s\mathbf M[a]\| \le Ch^{-\max(s - 2, 0)}(\varkappa_0 + h^2\varkappa_1) ,
\]
where the second bound uses that $(\mathbf N + 1)^{-1}$ times a product
of two letters is bounded.

We now bound $\|O_s\mathbf M[a](\mathbf N + 1)^{-1}\|$.
We move the letters of
$O_s$ to the right through $\mathbf M[a]$, one at a time, by
$\ell\mathbf M[b] = \mathbf M[b]\ell + [\ell, \mathbf M[b]]$. This writes
$O_s\mathbf M[a]$ as a sum of terms $\mathbf M[b]\Lambda$, where $\Lambda$
is a product of $p \le s$ letters and $b$ has gone through $s - p$
commutators, so that $\varkappa_0(b) + h^2\varkappa_1(b) \le Ch^{s - p}(\varkappa_0 + \varkappa_1)$
if $p < s$, while $b = a$ if $p = s$. In each term $(\mathbf N + 1)^{-1}$
absorbs the last two letters of $\Lambda$, and the other letters are
absorbed into $\mathbf M[b]$ on the right, at the cost $h^{-\max(p - 2, 0)}$.
Since $s - p - \max(p - 2, 0) \ge 1 - \max(s - 2, 0)$ for $p < s$, we
obtain
\[
 \|O_s\mathbf M[a](\mathbf N + 1)^{-1}\| \le Ch^{-\max(s - 2, 0)}(\varkappa_0 + h\varkappa_1) ,
\]
and the third bound in (iv) follows. The second bound follows in the
same way from
\[
 \|D_+^{-1/2}Y\| \le C\bigl(\|Y\| + h^{-1}\|(\mathbf N + 1)^{-1/2}Y\|\bigr) ,
\]
its mirror image, and the boundedness of $(\mathbf N + 1)^{-1/2}$ times
one letter. The last assertion of (iv) follows from the proof
of \zcref{l:tube-word}, with this bound in place of
\zcref{l:tube-polynomial}.
\end{proof}

For a word with interleaved amplitudes, part (ii) gives explicit
formulas for the commutators. For a compact charge, the Gaussian factor
of $k_z$ is invariant under simultaneous rotations of $x$ and $y$, and
we have
\begin{equation}\label{e:tube-compact-commutator}
 \Bigl[\sum_{i, j}a_{ij}x_i\partial_j, \mathbf M[a]\Bigr]
 = \frac h2\sum_{i, j}a_{ij}\bigl(x_i\mathbf M[\partial_{U_j}a] + \mathbf M[\partial_{U_j}a]x_i
 + \partial_j\mathbf M[V_ia] + \mathbf M[V_ia]\partial_j\bigr) .
\end{equation}
To prove this, note that by (ii) the left side equals $\mathbf M[b]$ with
$b = \sum_{i, j}a_{ij}(U_i\partial_{U_j} + V_i\partial_{V_j})a$, since the
terms $t_zU_iU_ja$, $c_zV_iV_ja$, and $\delta_{ij}a$ cancel by
antisymmetry. Also by (ii), we have
\[
 \mathbf M[U_ib'] = \tfrac h2(x_i\mathbf M[b'] + \mathbf M[b']x_i) ,
 \qquad
 \mathbf M[\partial_{V_j}b' - c_zV_jb'] = \tfrac h2(\partial_j\mathbf M[b'] + \mathbf M[b']\partial_j) .
\]
Applying these with $b' = \partial_{U_j}a$ and $b' = V_ia$, and using
antisymmetry once more to remove the terms with $c_z$, we obtain
\eqref{e:tube-compact-commutator}. For an odd charge
$\mathfrak q_a = \sum_j(F_jx_j + G_j\partial_j)$ with finite matrices
$F_j$, $G_j$, part (ii) gives
\begin{equation}\label{e:tube-odd-commutator}
 [\mathfrak q_a, \mathbf M[a]] = \sum_j\bigl(hF_j\mathbf M[V_ja] + \mathbf M[[F_j, a]]x_j
 + G_j\mathbf M[b_j] + \mathbf M[[G_j, a]]\partial_j\bigr) ,
\end{equation}
where $[\cdot, \cdot]$ is the graded commutator. In both cases the
commutator is $h$ times operators of the same kind, with at most one
letter on either side, except for the matrix commutators $[F_j, a]$ and
$[G_j, a]$, which \zcref{l:stab-moment} controls in \zcref{s:stab} for the
amplitudes that occur there.

\subsection{Finite odd Gaussian increments}

The odd increments in these kernels are handled by one finite Gaussian
computation, which we carry out before taking any norm. Multiplying the
Berezin kernel of an operator $X$ of parity $|X|$ by $\theta - \theta'$,
where $\theta$ and $\theta'$ are the copies of an odd coordinate at the
two endpoints, gives the kernel of the graded commutator
$[\theta, X] = \theta X - (-1)^{|X|}X\theta$. A product of normalized
odd increments $(\theta_a - \theta_a')/\kappa_{\rm o}$ corresponds to
an iterated graded commutator divided by a power of $\kappa_{\rm o}$. We will
use $\kappa_{\rm o} = h$ for the normal odd variables, whose Mehler factor
runs for a time of order $h^2$, and $\kappa_{\rm o} = h^2$ for the tangent odd
variables, whose Gaussian is the odd heat over the time $\delta_W$.

\begin{lemma}\label{l:tube-odd-gaussian}
Let $\mathcal H_0$ be a finite-dimensional fermionic Fock space, let
$0 < \kappa_{\rm o} \le 1$, and let $\mathbf M_0 = e^{-\mathfrak h_0}$, where
$\mathfrak h_0$ is an even element of the algebra of canonical
anticommutation relations of $\mathcal H_0$, quadratic in the creation
and annihilation operators, with coefficients bounded by
$C_0\kappa_{\rm o}^2$. Let $\theta_1, \dots, \theta_n$ be pairwise
anticommuting linear forms in these operators, with coefficients bounded
by $C_0$. For a sequence $\mathbf a = (a_1, \dots, a_l)$ of indices we set
\[
 \Delta_{\mathbf a}\mathbf M_0
 = \kappa_{\rm o}^{-l}\operatorname{ad}_{\theta_{a_1}}\cdots\operatorname{ad}_{\theta_{a_l}}\mathbf M_0 ,
\]
with graded commutators. Then $\Delta_{\mathbf a}\mathbf M_0$ is a finite
sum, over the partial pairings $\pi$ of $\{1, \dots, l\}$, of terms
\[
 \pm \prod_{\{b, b'\} \in \pi}c_{a_ba_{b'}} \cdot \prod_{d \notin \cup \pi}\lambda_{a_d} \cdot \mathbf M_0 ,
\]
where the $c_{ab}$ are numbers with $|c_{ab}| \le C$, the $\lambda_a$ are
linear forms with coefficients bounded by $C\kappa_{\rm o}$, the unpaired
factors are ordered as in $\mathbf a$, and $C$ depends only on $C_0$, $n$
and $\dim\mathcal H_0$. Moreover $\|\mathbf M_0 - \Id\| \le C\kappa_{\rm o}^2$. In
particular, $\|\Delta_{\mathbf a}\mathbf M_0\| \le C_l$,
$\|\Delta_{\mathbf a}\mathbf M_0\| \le C_l\kappa_{\rm o}$ if $l$ is odd, and
$\Delta_{\mathbf a}\mathbf M_0 = c_{\mathbf a}\Id + O(\kappa_{\rm o})$ with a
number $c_{\mathbf a}$.
\end{lemma}

Thus a pair of normalized odd increments has a bounded covariance, and
every unpaired normalized increment carries a factor $\kappa_{\rm o}$.

\begin{proof}
We introduce Grassmann sources $\xi_1, \dots, \xi_n$ that anticommute
with the $\theta_a$, and we set
\[
 L_\xi = \sum_a\xi_a\theta_a ,
\]
which is even. Then
\[
 \operatorname{ad}_{L_\xi}X = \sum_a\xi_a[\theta_a, X]
\]
for all $X$. Hence the coefficient of $\xi_{a_1}\cdots\xi_{a_l}$ in
\[
 e^{L_\xi/\kappa_{\rm o}}\mathbf M_0e^{-L_\xi/\kappa_{\rm o}}
 = \sum_{l \ge 0}\frac1{l!}\kappa_{\rm o}^{-l}\operatorname{ad}_{L_\xi}^l\mathbf M_0
\]
is $\pm \Delta_{\mathbf a}\mathbf M_0$, where we used that the iterated
commutators are antisymmetric in their indices, since the $\theta_a$
anticommute.

We now compute this conjugation. Since $\mathfrak h_0$ is quadratic, the
operator
\[
 L_\xi' = \mathbf M_0L_\xi\mathbf M_0^{-1} = e^{-\operatorname{ad}_{\mathfrak h_0}}L_\xi
\]
is again linear in the creation and annihilation operators, and the
coefficients of $L_\xi - L_\xi'$ are $O(\kappa_{\rm o}^2)$. The anticommutator of two linear
forms is a number. Therefore $[L_\xi, L_\xi']$ is a quadratic polynomial
in the sources with numerical coefficients, it is central, and
$[L_\xi, L_\xi'] = [L_\xi, L_\xi' - L_\xi]$ has coefficients
$O(\kappa_{\rm o}^2)$. The Baker--Campbell--Hausdorff formula with a central
commutator gives
\[
 e^{L_\xi/\kappa_{\rm o}}\mathbf M_0e^{-L_\xi/\kappa_{\rm o}}
 = e^{L_\xi/\kappa_{\rm o}}e^{-L_\xi'/\kappa_{\rm o}}\mathbf M_0
 = \exp\Bigl\{\frac{L_\xi - L_\xi'}{\kappa_{\rm o}} - \frac{[L_\xi, L_\xi']}{2\kappa_{\rm o}^2}\Bigr\}\mathbf M_0 .
\]
We write the first term in the exponent as $\sum_a\xi_a\lambda_a$, with
$\lambda_a = O(\kappa_{\rm o})$, and the second as
$\frac12\sum_{a, b}c_{ab}\xi_a\xi_b$, with numbers $c_{ab} = O(1)$.
Expanding the exponential, which is a polynomial in the finitely many
sources, and extracting the coefficient of $\xi_{a_1}\cdots\xi_{a_l}$,
we obtain the sum over partial pairings. Finally,
$\|\mathbf M_0 - \Id\| \le C\kappa_{\rm o}^2$ since $\mathfrak h_0 = O(\kappa_{\rm o}^2)$
on the finite-dimensional space $\mathcal H_0$.
\end{proof}

\section{Graph powers of the frozen normal transfer}\label{s:tube-powers}

\subsection{Four-term bounds}

All perturbation estimates in this section and the next have the same
form. Let $C$ be a contraction on a Hilbert space with the defect
operators $D_R = \Id - C^*C$ and $D_L = \Id - CC^*$, as in
\zcref{l:tools-defect}, and let $\mathbf T$ be a bounded operator. We say that
$\mathbf T$ satisfies a four-term bound relative to $C$, with the parameters
$a, A_1 \ge 0$ and $0 < \delta_0 \le 1$, if for all vectors $f$ and $g$,
\begin{equation}\label{e:tube-four-term}
 |\langle g, (\mathbf T - C)f\rangle|
 \le a\|D_L^{1/2}g\|\|D_R^{1/2}f\|
 + A_1\sqrt{\delta_0}\bigl(\|g\|\|D_R^{1/2}f\| + \|D_L^{1/2}g\|\|f\|\bigr)
 + A_1\delta_0\|g\|\|f\| .
\end{equation}
We call the first term the bilateral term, the second the one-sided
terms, and the third the scalar term.

\begin{remark}\label{r:tube-four-term-reduction}
The bound \eqref{e:tube-four-term}
is the hypothesis \eqref{e:tools-placements} of \zcref{c:tools-placements}
with $\mathbf T$ in place of $T$ and $A_0 = A_1$, and we use that corollary
in this form. Its constant $A$
of \eqref{e:tools-placements-B} is then $B = \max\{1, 2304A_1^2\}$. If
$a \le 1/16$ and $B\delta_0 \le 1$, the corollary shows that $\mathbf T$ satisfies
\eqref{e:tools-defect-B} with $B/2$ in place of $A_1$, that is,
\[
 \mathbf T^*\mathbf T \le (1 + B\delta_0/2)\Id - \tfrac12D_R ,
 \qquad
 \mathbf T\mathbf T^* \le (1 + B\delta_0/2)\Id - \tfrac12D_L ,
\]
and \zcref{l:tools-defect}(b) then gives $\|\mathbf T^n\| \le e^{Bt/4}$ whenever
$n\delta_0 \le t$.
\end{remark}

\subsection{The frozen normal transfer with cutoffs}

In the normal gauge \eqref{e:tube-table}, the frozen normal
transfer with cutoffs is
\[
 \mathbf F_h = w_{\rm anh}^{1/2}\chi_{\rm inv}\mathbf M_h^{\rm q}\chi_{\rm inv}w_{\rm anh}^{1/2} .
\]
We call the left factor $\chi_{\rm inv}$ the \emph{output cutoff} and the right factor the \emph{input cutoff}; the same names are used for the cutoffs of $A_h$ in later sections. We write $\mathbf F_h$ as $(\Id + \mathfrak b_{+, h})\chi_{\rm inv}\mathbf M\chi_{\rm inv}(\Id + \mathfrak b_{-, h})$,
with $\mathbf M = \mathbf M_h^{\rm q}$, where
$\mathfrak b_{\pm, h} = w_{\rm anh}^{1/2} - 1$, extended as in
\zcref{s:tube-gauge}, are smooth matrix-valued multipliers supported in
$|hx| \le 3r$.

The structure of these multipliers comes from the Taylor expansion at
$U = 0$ of the phase $\phi_{\rm anh} = \log w_{\rm anh}^{1/2}$. Recall from
\zcref{s:rep-heuristics} that $w_0 = e^{-\mathcal F}$ with
$\mathcal F(S) = \frac12\Str S^2 + \Str\log(E - S)$, so that
\[
 \log w_0^{1/2}(R_* + U) = \log w_{\rm quad}^{1/2}(U) + \phi_{\rm anh}(U) .
\]
We claim that $\phi_{\rm anh}$ vanishes to third order at $U = 0$, in all normal
coordinates, even and odd. The term of degree zero vanishes because both physical half-weights
$w_0^{1/2}$ and $w_{\rm quad}^{1/2}$ have the same value
$\zeta_p^{1/2}$ at the root. The first variation
of $\mathcal F$ at $S$ in the direction $U$ satisfies
\[
 \frac{\dd}{\dd t}\mathcal F(S + tU)\Big|_{t = 0} = \Str\bigl((S - (E - S)^{-1})U\bigr) ,
\]
which vanishes at $S = R_*$, since
$(E - R_*)^{-1} = R_*$ by \eqref{e:rep-saddle-inverse}; hence the term of
degree one vanishes. By definition, $\log w_{\rm quad}^{1/2}$ contains
the constant term and the term of degree two. Since $w_0$ is even, $\phi_{\rm anh}$ contains only monomials of even
degree in the odd normal coordinates, and we write
$\phi_{\rm anh} = \sum_{j \ge 0}\phi_{{\rm anh}, 2j}$, where $\phi_{{\rm anh}, 2j}$ has degree $2j$ in them.
Each normal coordinate carries a factor $h$ in the standardized coordinates
$U = hZ$. Measuring the odd coefficients in the monomials of the
standardized odd coordinates, as in \zcref{d:grass-norm} with the weight
$h$, we therefore obtain
\begin{equation}\label{e:tube-phase}
 |\phi_{{\rm anh}, 0}| \le C|hx|^3 , \qquad |\phi_{{\rm anh}, 2}| \le Ch^2|hx| , \qquad
 |\phi_{{\rm anh}, 2j}| \le Ch^4 \quad (j \ge 2) ,
\end{equation}
where $hx$ is the unscaled even normal coordinate. In words, the remaining
body phase $\phi_{{\rm anh}, 0}$ starts in degree three, its coefficient of degree two
in the normal odd variables starts with $h^2$ times one body coordinate,
and its terms of higher odd degree are of order $h^4$. Since
$\mathfrak b_{\pm, h} = e^{\phi_{\rm anh}} - 1$ and $\phi_{\rm anh}$ is bounded on the tube,
\zcref{l:grass-norm}\ref{i:grass-norm-sub} gives the same bounds for the
coefficients of $\mathfrak b_{\pm, h}$. The next lemma states the
consequences that we need as hypotheses, and the paragraph after its proof
verifies them.

\begin{lemma}\label{l:tube-powers}
Let $\mathbf F_h = (\Id + \mathfrak b_{+, h})\chi_{\rm inv}\mathbf M\chi_{\rm inv}(\Id + \mathfrak b_{-, h})$,
and suppose that for each integer $m \ge 0$ the multipliers
$\mathfrak b_h \in \{\mathfrak b_{+, h}, \mathfrak b_{-, h}, \mathfrak b_{+, h}^*, \mathfrak b_{-, h}^*\}$
satisfy
\begin{gather*}
 \|(\mathbf N + 1)^m\mathfrak b_h(\mathbf N + 1)^{-m}\| \le Cr^3 + C_m(r)h ,
 \\
 \|(\mathbf N + 1)^m\mathfrak b_h(\mathbf N + 1)^{-m - 1}\| \le Crh^2 + C_m(r)h^3 ,
 \\
 \|(\mathbf N + 1)^m\mathfrak b_h\Omega_0\| \le C_mh^3 ,
 \qquad
 |\langle\Omega_0, \mathfrak b_h\Omega_0\rangle| \le Ch^4 .
\end{gather*}
Fix a finite set of graph orders. Then for all sufficiently small $r$,
and then all sufficiently small $h$, the operators
$\mathbf F_{m, h} = (\mathbf N + 1)^m\mathbf F_h(\mathbf N + 1)^{-m}$ satisfy
\begin{equation}\label{e:tube-graph-defect}
 \|\mathbf F_{m, h}f\|^2 \le (1 + C_m(r)h^4)\|f\|^2 - c_m\|\bar D_R^{1/2}f\|^2 ,
\end{equation}
where $\bar D_R$ is the right defect of the cutoff Mehler operator and
$D_{\rm nor} \le 2\bar D_R$. Consequently
\[
 \|(\mathbf N + 1)^m\mathbf F_h^j(\mathbf N + 1)^{-m}\| \le e^{C_m(r)jh^4}
 \qquad (jh^4 \le T) ,
\]
with a constant depending also on $T$, and
\begin{equation}\label{e:tube-vacuum-residual}
 \|(\mathbf N + 1)^m(\mathbf F_h\Omega_0 - \lambda\Omega_0)\| \le C_mh^3 .
\end{equation}
Moreover, $\mathbf F_{m, h}$ satisfies \eqref{e:tube-four-term} relative to
$\mathbf M^\chi$ with $\delta_0 = h^4$, $a = Cr + C_m(r)h$, and $A_1 = C_m(r)$.
The opposite graph order and the Hilbert adjoint satisfy the
corresponding bounds with the left defect $\bar D_L$.
\end{lemma}

\begin{proof}
We first show that conjugation by $(\mathbf N + 1)^m$ changes the cutoff
only by a small bilateral perturbation. For an integer $m$,
$(\mathbf N + 1)^m\chi_{r/h}(\mathbf N + 1)^{-m} - \chi_{r/h}$ is a finite
sum of the terms $\operatorname{ad}_{\mathbf N}^l(\chi_{r/h})(\mathbf N + 1)^{-l}$
with $1 \le l \le m$. Every such term contains a derivative of
$\chi_{r/h}$, has its output supported in the transition annulus, and
has norm at most $C_mh/r$. This follows from
$[\mathbf N, \chi_{r/h}] = -(\nabla\chi_{r/h}) \cdot \nabla - \frac12\Delta\chi_{r/h}$
and the bound of oscillator polynomials by powers of $\mathbf N + 1$.
The further commutators with $|x|^2$ insert coordinates, which the
factor $(\mathbf N + 1)^{-l}$ pays, and they do not remove the first
factor $h/r$.

After composition with $\mathbf M\chi_{r/h}$, these terms can be
localized on both sides to enlarged transition annuli, up to an error
$C_m(r)h^{-L_m}e^{-c_mr^2/h^2}$. To see this, we use the representation
\[
 (\mathbf N + 1)^{-l} = \frac1{\Gamma(l)}\int_0^\infty t^{l - 1}e^{-t(\mathbf N + 1)}\dd t ,
\]
whose integrand has Mehler kernels at positive times. If an annular
endpoint at distance of order $r/h$ from the origin is separated by
$cr/h$ from the other endpoint, the Mehler Gaussian has exponent at most
$-cr^2/h^2$ after integration over $t$. (For $t \le 1$ we use the
increment exponent, and for $t \ge 1$ the confining exponent
$-c(|x|^2 + |y|^2)$.) Polynomial
factors are absorbed by reducing $c$, and Schur's test gives the
operator bound. Applying \zcref{l:tube-slow} at both annular ends, we
find that the graph-conjugated cutoff differs from the cutoff Mehler
operator by a bilateral perturbation of size $C_m(r)h$ on the range of
$\mathbf P_0^\perp$, plus Gaussian-small vacuum rows. The invariant cutoff
differs from its body by the nilpotent terms of \zcref{l:tube-faces}.
Every graph commutator of such a term keeps its first factor $h^2$.
The corresponding estimate follows from the product rule and the same
localization, and the vacuum rows of these terms are Gaussian-small.

Next, we bound the multipliers. We set
\[
 \mathfrak b_m = (\mathbf N + 1)^m\mathfrak b_h(\mathbf N + 1)^{-m} .
\]
By spectral calculus, we have
$\|D_+^{-1}Y\| \le C(\|Y\| + h^{-2}\|(\mathbf N + 1)^{-1}Y\|)$ and the
mirror bound on the right. Together with the assumed bounds and their
adjoint versions, this implies
\[
 \|\mathfrak b_mD_+^{-1}\| + \|D_+^{-1}\mathfrak b_m\| \le Cr + C_m(r)h ,
 \qquad
 \|D_+^{-1/2}\mathfrak b_mD_+^{-1/2}\| \le Cr + C_m(r)h ,
\]
where the second bound follows from the first and
\eqref{e:tube-interpolation}. The operator
$D_+^{1/2}\mathbf M^\chi D_+^{-1/2}$ is bounded by \zcref{l:tube-slow},
since $\mathbf M$ commutes with $D_+$. Expanding
$\mathfrak b_{+, m}\mathbf M^\chi + \mathbf M^\chi\mathfrak b_{-, m} + \mathfrak b_{+, m}\mathbf M^\chi\mathfrak b_{-, m}$
and adding the cutoff error of the previous paragraph, we find that the
part of $\mathbf F_{m, h} - \mathbf M^\chi$ between two vectors in the range
of $\mathbf P_0^\perp$ satisfies
\[
 |\langle \mathbf P_0^\perp g, (\mathbf F_{m, h} - \mathbf M^\chi)\mathbf P_0^\perp f\rangle|
 \le (Cr + C_m(r)h)\|D_+^{1/2}\mathbf P_0^\perp g\|\|D_+^{1/2}\mathbf P_0^\perp f\| .
\] On the
range of $\mathbf P_0^\perp$, $D_+$ is comparable to $D_{\rm nor}$, and
$D_{\rm nor} \le 2\bar D_L$, $D_{\rm nor} \le 2\bar D_R$ by
\zcref{l:tube-slow}.

The parts $\mathbf P_0(\cdot)\mathbf P_0^\perp$ and $\mathbf P_0^\perp(\cdot)\mathbf P_0$ of
$\mathbf F_{m, h} - \mathbf M^\chi$ have norm
$C_mh^3$ by the assumed vacuum bounds and the Gaussian-small cutoff
rows, and its vacuum scalar $\mathbf P_0(\cdot)\mathbf P_0$ has size $C_mh^4$. Since
$D_{\rm nor} \ge ch^2\mathbf P_0^\perp$, we have
$\|\mathbf P_0^\perp f\| \le Ch^{-1}\|\bar D_R^{1/2}f\|$, and similarly on the
left. Therefore $\mathbf F_{m, h}$ satisfies the four-term bound
\eqref{e:tube-four-term} relative to $\mathbf M^\chi$ with
\[
 \delta_0 = h^4 , \qquad a = Cr + C_m(r)h , \qquad A_1 = C_m(r) ,
\]
up to a Gaussian-small error, which we add to the scalar term. We choose
$r$ and then $h$ so small that $a \le 1/16$ and $Bh^4 \le 1$, with the
constant $B = \max\{1, 2304A_1^2\}$ of \zcref{r:tube-four-term-reduction}.
We then apply \zcref{r:tube-four-term-reduction} with
$\mathbf T = \mathbf F_{m, h}$, $C = \mathbf M^\chi$, $\delta_0 = h^4$, and
$A_1 = C_m(r)$. Since
the right defect of $\mathbf M^\chi$ is $\bar D_R$, its first inequality is
\eqref{e:tube-graph-defect}, with $c_m = 1/2$ and the constant $B/2$ in the
first term, and its power bound with $t = jh^4$ implies the power bound of
the lemma. The
inequality $D_{\rm nor} \le 2\bar D_R$ is \zcref{l:tube-slow}.

For \eqref{e:tube-vacuum-residual}, we expand $\mathbf F_h\Omega_0 - \lambda\Omega_0$
into the two terms with $\mathfrak b_{\pm, h}$ and the term
$\chi_{\rm inv}\mathbf M\chi_{\rm inv}\Omega_0 - \lambda\Omega_0$. The last is a
Gaussian cutoff tail, since $\mathbf M\Omega_0 = \lambda\Omega_0$. By the assumed
bounds, each multiplier term has the size $O_m(h^3)$, and the boundedness of
the other factors in the graph norm of order $m$ preserves this order.
The opposite graph order follows by the same argument for the adjoint,
since
\[
 \bigl((\mathbf N + 1)^m\mathbf F_h^*(\mathbf N + 1)^{-m}\bigr)^* = (\mathbf N + 1)^{-m}\mathbf F_h(\mathbf N + 1)^m .
\]
\end{proof}

\paragraph{Verification of the hypotheses.}
For the analytic half-weight of the onsite weight, the hypotheses of
\zcref{l:tube-powers} reduce to a finite computation at each graph
order. By \eqref{e:tube-phase}, the coefficients satisfy
\[
 |\mathfrak b_h(x)| \le C\bigl(|hx|^3 + h^2|hx| + h^4\bigr) .
\]
On the tube we have $|hx|^3 \le Crh^2|x|^2$, and the bound of oscillator
polynomials by $\mathbf N + 1$ implies the second hypothesis at $m = 0$. In a
commutator with $\mathbf N$, the first derivative of the cubic remainder
carries the factor $h$ times a quadratic unscaled coordinate, its second
derivative the factor $h^2$ times a linear one, and its higher derivatives
carry at least three powers of $h$. The additional factor
$(\mathbf N + 1)^{-1}$ in each graph commutator pays its differential
order. We obtain the leading bound $Crh^2$, and the bound $C_m(r)h^3$ for
all differentiated terms. The commutators with fixed odd matrices have the same
order, since every nonconstant normal odd coefficient of the remainder
starts with $h^2|hx|$. The smooth extension off the tube and the
derivatives of its cutoff satisfy the same bounds with constants that
depend on $r$. Gaussian vacuum moments give $O_m(h^3)$ for the vacuum
column. Since the Gaussian expectation of the term of degree three vanishes by
parity, the vacuum scalar starts with $h^4$.

\section{The normal contraction and the Ward identity}\label{s:tube-gap}

We now prove that the frozen normal transfer contracts the
complement of the Gaussian mean at the rate $h^2$, and that it preserves
the Gaussian mean exactly on the kernel of the supercharge.

Recall from \zcref{s:ov-averaging} why the exact preservation, the Ward
identity, is needed. By \zcref{l:tube-powers}, $\mathbf F_h$ differs from
the Mehler operator by vacuum rows of order $h^3$ and a vacuum scalar of
order $h^4$, so that a perturbative argument places its top eigenvalue
only at $1 + O(h^4)$, an error of order one over the $h^{-4}$ steps of the
chain. The identity $\mathbf P_0\mathbf F_hf = \mathbf P_0f$ for
$f \in \ker\mathfrak q_{\rm nor}$, proved below, removes this error. As for
the transfer operator of \cite{disertori2021density} (see
\zcref{s:intro-sources}), supersymmetry fixes an eigenvalue at one; here
the supercharge acts only on the normal variables. It is used only to
make the closed subspace $\ker\mathfrak q_{\rm nor} \cap \ker\ell_0$
invariant, since the contraction holds on the whole kernel of the Gaussian
mean.

\begin{proposition}\label{p:tube-gap}
Let $\mathbf F_h$ be the frozen normal transfer of
\zcref{s:tube-powers}, including all nilpotent terms of the invariant
cutoff and the analytic normal half-weight. Let $\mathbf P_0$, $\ell_0$ and
$\Omega_0$ be as in \zcref{s:tube-oscillator}, and fix a finite set of
graph orders $m \ge 0$. For a sufficiently small tube and then all
sufficiently small $h$, the following holds in the balanced signature.
The operator $\mathbf F_h$ maps $\ker\mathfrak q_{\rm nor}$ into itself, and
\begin{equation}\label{e:tube-closed-contraction}
\begin{gathered}
 \mathbf P_0\mathbf F_hf = \mathbf P_0f \quad (f \in \ker\mathfrak q_{\rm nor}) , \\
 \mathbf F_h(\ker\mathfrak q_{\rm nor} \cap \ker\ell_0) \subset \ker\mathfrak q_{\rm nor} \cap \ker\ell_0 , \\
 \|\mathbf F_h^jf\| \le e^{-cjh^2}\|f\| \quad (f \in \ker\mathfrak q_{\rm nor} \cap \ker\ell_0) .
\end{gathered}
\end{equation}
For every prescribed graph order $m$,
\begin{equation}\label{e:tube-graph-contraction}
 \|(\mathbf N + 1)^m\mathbf F_h^jf\| \le e^{-c_mjh^2}\|(\mathbf N + 1)^mf\| ,
 \qquad f \in \ker\mathfrak q_{\rm nor} \cap \ker\ell_0 \cap \mathcal G^m ,
\end{equation}
and $\|(\mathbf N + 1)^m\mathbf F_hf\| \le e^{-c_mh^2}\|(\mathbf N + 1)^mf\|$ for
all $f \in \mathcal G^m$ with $\ell_0(f) = 0$. In every signature
$p \ne k$, the exact quadratic transfer is $\lambda\mu_+^{\mathbf N_+}\mu_-^{\mathbf N_-}$ as in
\zcref{l:tube-quadratic}, its defect satisfies
\begin{equation}\label{e:tube-unbalanced-defect}
 \Id - (\mathbf M_h^{\rm q})^*\mathbf M_h^{\rm q} \ge (1 - |\lambda|^2)\Id \ge ch^2\Id
\end{equation}
on the whole normal space of that signature, and
$\|\mathbf F_h^j\| \le Ce^{-cjh^2}$ there. All constants are uniform for
$E$ in a compact subset of $(-2, 2)$, and the tube and the threshold
for $h$ may depend on $k$ and on the chosen graph orders.
\end{proposition}

In \zcref{s:cons}, we obtain from \zcref{p:tube-gap} and Banach's fixed
point theorem the fixed state $\Omega_h$ of $\mathbf F_h$ in $\ker\mathfrak q_{\rm nor}$ with
$\ell_0(\Omega_h) = 1$.

\begin{proof}
We first show that $\mathbf F_h$ preserves $\ker\mathfrak q_{\rm nor}$. Every factor
of $\mathbf F_h$ commutes with $\mathfrak q_{\rm nor}$ on smooth functions with
Gaussian decay. Indeed, the half-weight and the invariant cutoff are
invariant even multipliers, and $\mathfrak q_{\rm nor}$ is an odd derivation that
annihilates invariant functions. The Mehler operator $\mathbf M_h^{\rm q} = \mu_+^{\mathbf N_+}\mu_-^{\mathbf N_-}$
commutes with $\mathfrak q_{\rm nor}$, since $\mathfrak q_{\rm nor}$ preserves the number of
each coordinate by \zcref{l:tube-supercharge}. Now let $g$ be a Wick
polynomial in $\ker\mathfrak q_{\rm nor}$. By the Gaussian kernel and the
graph bounds of \zcref{l:tube-powers}, we have $\mathbf F_hg \in \mathcal G^1$,
and \zcref{l:tube-supercharge} implies that
\[
 \mathfrak q_{\rm nor}\mathbf F_hg = \mathbf F_h\mathfrak q_{\rm nor}g = 0 .
\]
Since $\ker\mathfrak q_{\rm nor}$ is closed, such polynomials are dense in it, and
$\mathbf F_h$ is bounded, $\mathbf F_h$ preserves $\ker\mathfrak q_{\rm nor}$.

Next, we show that $\mathbf F_h$ preserves the Gaussian mean on
$\ker\mathfrak q_{\rm nor}$. Let $f$ be a Wick polynomial in $\ker\mathfrak q_{\rm nor}$. Then
$w_{\rm anh}^{1/2}\chi_{\rm inv}f$ is in $\ker\mathfrak q_{\rm nor}$ and has Gaussian
decay, and \zcref{l:tube-localization} identifies its Gaussian mean with
its value at the origin, which equals $f_{\rm body}(0) = \ell_0(f)$,
since the invariant multipliers equal one at the origin. The Mehler
operator preserves the Gaussian mean, since $\mathbf P_0\mathbf M_h^{\rm q} = \mathbf P_0$.
Applying the same argument to the output multipliers, we obtain
$\mathbf P_0\mathbf F_hf = \mathbf P_0f$. By density and the boundedness of $\mathbf P_0\mathbf F_h$,
this identity extends to $\ker\mathfrak q_{\rm nor}$, and in particular
$\ker\mathfrak q_{\rm nor} \cap \ker\ell_0$ is invariant.

We now prove the contraction, using the graph defect estimate. Recall from \eqref{e:tube-graph-defect} that
\[
 \|\mathbf F_{m, h}f\|^2 \le (1 + C_mh^4)\|f\|^2 - c_m\|\bar D_R^{1/2}f\|^2 ,
\]
and that $D_{\rm nor} \le 2\bar D_R$. Using $\Re z_\sigma \ge ch^2$, we also find that
\[
 D_{\rm nor} = \Id - \mathbf M^*\mathbf M \ge c_0h^2\mathbf P_0^\perp .
\]
Together these give
\begin{equation}\label{e:tube-normal-defect}
 \|\mathbf F_{m, h}f\|^2 \le (1 + C_mh^4 - c_m'h^2)\|f\|^2 \le e^{-2c_mh^2}\|f\|^2 ,
 \qquad \mathbf P_0f = 0 ,
\end{equation}
for small $h$, after renaming $c_m$. Since $\mathbf N$ commutes with $\mathbf P_0$,
the operator $(\mathbf N + 1)^m$ preserves $\ker\ell_0$, and
\eqref{e:tube-normal-defect} implies the one-step bound for all
$f \in \mathcal G^m$ with $\ell_0(f) = 0$. For
$f \in \ker\mathfrak q_{\rm nor} \cap \ker\ell_0 \cap \mathcal G^m$, the iterates
$\mathbf F_h^if$ remain in $\ker\mathfrak q_{\rm nor} \cap \ker\ell_0$ by the
invariance proved above, and in $\mathcal G^m$ since $\mathbf F_{m, h}$ is
bounded. Iterating the one-step bound proves
\eqref{e:tube-graph-contraction}, and the case $m = 0$ completes
\eqref{e:tube-closed-contraction}.

It remains to treat the unbalanced signatures. By
\zcref{l:tube-quadratic}, the scalar of $\mathbf M_h^{\rm q}$ satisfies
$|\lambda| = e^{-(p - k)^2\Re z_+}$. Its Mehler factor is a contraction,
and $(p - k)^2\Re z_+ \ge ch^2$, which proves
\eqref{e:tube-unbalanced-defect}. Thus the normal defect of the physical
quadratic transfer satisfies $D_{\rm nor}\ge ch^2\Id$.
Applying \eqref{e:tube-graph-defect} with $m=0$ and using
$D_{\rm nor}\le2\bar D_R$, we obtain
\[
 \|\mathbf F_h^j\| \le (1 + Ch^4-c'h^2)^{j/2} \le e^{-cjh^2}
\]
for small $h$, as desired.
\end{proof}

\chapter{Stability of the transfer kernel}\label{s:stab}

In this section we prove that the powers of the adapted transfer
operator $A_h$ of \zcref{s:tube-gauge} stay bounded over $h^{-4}$ steps,
on arbitrary inputs and uniformly in $h$. This is the stability
hypothesis of the approximation theorem used in \zcref{s:cons}, and
\zcref{s:end,s:assembly} use the underlying four-term bound for one step.
The main result is \zcref{t:stab-main}.

We compare $A_h$ with the product $C_h$ of the cutoff Mehler operator of
\zcref{s:tube-cutoff} and the heat semigroup of the saddle manifold over
the time of one link. Since $A_h - C_h$ is not small in norm, we measure
it relative to the defects of $C_h$, in the form \eqref{e:tube-four-term},
which \zcref{c:tools-placements} turns into the hypothesis of
\zcref{l:tools-defect}. The comparison is made through the kernel of
$A_h$, written in coordinates centered at the midpoint of the two
endpoints of a link, and it rests on three structural facts. First, the
chordal Gaussian of a link is exactly even under the reversal of the
tangent increment (\zcref{l:stab-chord}). Second, once the action of the
stabilizer on the normal variables is factored out, the remaining kernel
is a scalar superfunction of the unscaled normal coordinates. The odd
normal variables, integrated against the odd Mehler factor, therefore
produce a multiple of the identity up to $O(h)$
(\zcref{l:stab-frame,l:stab-moment}). Third, we control differences
across a link by the heat semigroup of the saddle manifold, through a
difference energy along geodesics (\zcref{l:stab-energy}), and the
marginals of kernels that are odd under the reversal gain a factor $h^2$
(\zcref{l:stab-parity}). Recall that $h^2 = W^{-1}$ is the size of the
increment of one link and $\delta_W = h^4$ its variance. By \zcref{r:stab-fock}, an energy estimate in a metric of product form
cannot control the odd normal variables, and the proof below
integrates them out against the full Mehler factor of the step, half-weight
included, before any norm is taken.

\section{The reference contraction and the main theorem}
\label{s:stab-main}

\subsection{The underlying manifold, the coefficient bundle, and the body heat}

We let $|\mathcal M|$ denote the underlying manifold of the saddle manifold through
$R_*$, with the invariant Riemannian metric that
$g_{R_*}(Y, Z) = 4s_E^2\Str(YZ)$ induces on the real form of the even
tangent directions. (On the fermion--fermion block, the sign of the
supertrace is compensated by the real form, as in \zcref{s:sigma}.) We
let $\mu$ denote its Riemannian volume and $n_b$ its dimension. In the
balanced signature, $|\mathcal M|$ is the product of the hyperbolic and
the compact symmetric spaces that form the underlying manifold of $\mathcal M_k$ (see
\zcref{s:sigma}). Recall from \zcref{s:tube-prelim} that $U(k, k|2k)$
denotes the pair of the group
$G_0 = \{\diag(g_{\rm B} \,|\, g_{\rm F}) : g_{\rm B} \in U(k, k), \ g_{\rm F} \in U(2k)\}$
and the Lie superalgebra $\mathfrak{gl}(2k|2k)$, so that $G_0$ is the
underlying manifold of this supergroup. In every signature, $|\mathcal M|$
is a complete Riemannian symmetric space on which $G_0$ acts transitively
by isometries, with compact stabilizer $K_0$. We fix $\varrho_0 > 0$ smaller
than half the injectivity radius of $|\mathcal M|$. For
$d(x, y) < 2\varrho_0$ there exists a unique minimal geodesic from $y$ to
$x$, and we let $m(x, y)$ denote its midpoint.

We let $\Lambda_T$ denote the exterior algebra of the odd tangent
coordinates of the saddle manifold. We measure its elements in the
coefficient norm $| \cdot |_{2; \omega}$ of \zcref{d:grass-norm}, taken in an
orthonormal basis of the odd tangent coordinates, with a scalar weight
$0 < \omega \le 1$:
\[
 |c|_{2; \omega}^2 = \sum_{j \ge 0}\omega^{2j}|c_j|^2 ,
\]
where $c_j$ is the component of $c$ of odd degree $j$ and $|c_j|$ its
invariant norm. This is the norm of the continuum model in
\zcref{s:sigma-weighted}. By \zcref{l:grass-norm}, multiplication by a
nilpotent even element has norm $O(\omega^2)$ in this norm, and an odd
derivative has norm $O(\omega^{-1})$. The compact group $K_0$ acts
unitarily on $\mathcal H_{\rm nor} \otimes \Lambda_T$, by rotations of the
normal and odd tangent coordinates, and this action preserves
$\mathbf N$. We let $\mathcal E$ denote the associated Hilbert bundle over
$|\mathcal M|$ with fiber $\mathcal H_{\rm nor} \otimes \Lambda_T$, and
$\nabla$ its canonical connection, induced by the
$\mathfrak k_0$-component of the Maurer--Cartan form. For
$d(x, y) < 2\varrho_0$ we let $\tau_{xy}$ denote the parallel transport of
$\mathcal E$ along the minimal geodesic from $y$ to $x$. This transport is unitary, it commutes with $\mathbf N$, and
\[
 \tau_{yx} = \tau_{xy}^{-1} .
\]

We let $\Delta_\nabla$ denote the Friedrichs extension of
$-\nabla^*\nabla$ from the smooth compactly supported sections. On each
summand of $\mathcal E$ of finite rank (an eigenspace of $\mathbf N$
tensored with $\Lambda_T$), $\Delta_\nabla$ is essentially self-adjoint on
these sections, since $|\mathcal M|$ is complete \cite{chernoff1973essential}.
For $q \in \R$ we set
\[
 \mathcal H^{\rm tube}_q = L^2\bigl(|\mathcal M|, v^{2q}\dd\mu; \mathcal E\bigr) ,
 \qquad
 \mathbf H_h = e^{\delta_W\Delta_\nabla/2} ,
\]
where $v$ is the weight \eqref{e:sigma-weight}. Since $v$ is a function
of the BB block of the point, and the BB factor of $|\mathcal M|$ is the
hyperbolic space $H_k$ of \zcref{s:sigma} in every signature, $v$ is
defined on $|\mathcal M|$. By \zcref{l:sigma-body}\ref{i:sigma-body-derivatives},
$\log v$ is Lipschitz with bounded second derivatives. We call $\mathbf H_h$ the body heat. In terms of a Brownian
motion on $|\mathcal M|$ with generator $\frac12\Delta$, it is the
semigroup at time $\delta_W$. With the generator $\Delta$ it is the
semigroup at time $\tau_{\rm phys} = \delta_W/2$, which is the time of one
link: by \eqref{e:tube-heat-kernel} and the discussion after
\eqref{e:tube-decomposition}, the tangent part of one link is the heat
semigroup of $L_H(0)$ at time $\tau_{\rm phys}$.

\subsection{The reference contraction}

We now define the frozen source kick. In the normalization of
\zcref{s:hist}, \eqref{e:hist-normalized} gives the bosonic part
$e^{-\iu\eta\Tr(S^{\rm BB}\Gamma_{BB})}$ of the source factor $s_\Gamma$
at a point $S$, where $\eta = \eps\eta_0$ is of order $W^{-2} = \delta_W$.
Since the BB factor of $|\mathcal M|$ is the hyperbolic space $H_k$, the body of the BB block
of the point $R(x, 0)$ of the saddle manifold has the form
$\kappa_E\Id - \iu s_EQ_B$ with $Q_B \in H_k$, and we write
$Q_B = Q_B(x)$. The body of the bosonic part of $s_\Gamma$ at this point is
then
\[
 e^{-\iu\eta\Tr((\kappa_E\Id - \iu s_EQ_B)\Gamma_{BB})}
 = c_\Gamma \, e^{-\eta s_E\Tr(Q_B\Gamma_{BB})} ,
 \qquad
 c_\Gamma = e^{-\iu\eta\kappa_E\Tr\Gamma_{BB}} .
\]
We define the \emph{frozen source kick} $\mathbf S_h$ to be the
multiplication by $e^{-\eta s_E\Tr(Q_B\Gamma_{BB})}$. By the last display,
it is the multiplication by the body of the bosonic part of
$c_\Gamma^{-1}s_\Gamma$ at $U = 0$. We keep the constant $c_\Gamma$ out of the kick,
since $\Tr\Gamma_{BB}$ is not real in general on the parameter ball
$\mathcal U_2$ of \eqref{e:end-damping}, and $|c_\Gamma|$ may then exceed
one. Since $\Tr\Lambda = 0$ and $\|\Gamma_{BB} - \Lambda\|_{\rm op} \le 1/4$
on $\mathcal U_2$, we have $|\Tr\Gamma_{BB}| \le k/2$. Since $\eta$ is of
order $\delta_W$, this implies
\begin{equation}\label{e:stab-scalar}
 |c_\Gamma - 1| \le C\delta_W .
\end{equation}
We account for $c_\Gamma$ in the bound for the source,
\zcref{l:stab-src}.

When the damping is real, we have $\Gamma_{BB} = \Lambda$ and
$c_\Gamma = 1$, and \zcref{l:rep-kick} gives $0 < \mathbf S_h \le 1$. For
complex $\Gamma \in \mathcal U_2$, the kick is complex, and we have
\begin{equation}\label{e:stab-kick}
 |\mathbf S_h| \le e^{-c\delta_Wv} \le 1 ,
 \qquad
 |\nabla\mathbf S_h| + |\nabla^2\mathbf S_h| \le C\delta_Wv\,e^{-c\delta_Wv} .
\end{equation}
Indeed, by \eqref{e:sigma-weight} and
\zcref{l:sigma-body}\ref{i:sigma-body-trace}, we have $\Lambda Q_B \ge 0$ and
$\Tr(\Lambda Q_B) = 2(v - 1) \ge 2k$. Together with these relations,
\eqref{e:end-damping} implies that
\[
 \Re\Tr(Q_B\Gamma_{BB}) = \Re\Tr\bigl(\Lambda Q_B \, \Gamma_{BB}\Lambda\bigr)
 \ge c_\eps\Tr(\Lambda Q_B) = 2c_\eps(v - 1) \ge c_\eps v .
\]
The derivatives of $\Tr(Q_B\Gamma_{BB})$ along the orbit are bounded by
$Cv$, since a unit tangent generator acts on $Q_B$ by a commutator of
size $O(v)$ and $\|\Gamma\|$ is bounded, and the second bound in
\eqref{e:stab-kick} follows as in the proof of \zcref{l:rep-kick}. We
define the reference step
\[
 C_h = \mathbf M^\chi \otimes \mathbf S_h\mathbf H_h ,
\]
where $\mathbf M^\chi$ is the cutoff Mehler operator of
\zcref{s:tube-cutoff} with $\mathbf M = \mathbf M_h^{\rm q}$. Thus
$\mathbf M^\chi$ already contains the full scalar $\lambda$ of
\zcref{l:tube-quadratic}, including the physical root phase $\zeta_p$,
exactly once. Since the scalar cutoff
$\chi_{r/h}$ is invariant under $K_0$, it commutes with the parallel
transport, with $\mathbf S_h$, and with $\mathbf H_h$. Since $\|\mathbf M^\chi\| \le 1$,
$|\mathbf S_h| \le 1$ and $\|\mathbf H_h\| \le 1$ on
$\mathcal H^{\rm tube}_0$, the operator $C_h$ is a contraction of
$\mathcal H^{\rm tube}_0$, and we let
\[
 D_R = \Id - C_h^*C_h , \qquad D_L = \Id - C_hC_h^*
\]
denote its defects. We also set
\[
 D_{\rm body, R} = \Id - \mathbf H_h^2 + \mathbf H_h(\Id - |\mathbf S_h|^2)\mathbf H_h ,
 \qquad
 D_{\rm body, L} = \Id - |\mathbf S_h|^2 + \mathbf S_h(\Id - \mathbf H_h^2)\mathbf S_h^* ,
\]
so that $D_{\rm body, R} = \Id - \mathbf H_h|\mathbf S_h|^2\mathbf H_h$ and
$D_{\rm body, L} = \Id - \mathbf S_h\mathbf H_h^2\mathbf S_h^*$.

We now compare these defects. The normal factor
$(\mathbf M^\chi)^*\mathbf M^\chi$ and the body factor
$\mathbf H_h|\mathbf S_h|^2\mathbf H_h$ act on different tensor factors,
so they commute. For commuting operators $a$, $b$ with $0 \le a, b \le \Id$
we have
\[
 \Id - ab - \tfrac12(\Id - a) - \tfrac12(\Id - b) = \tfrac12\bigl(a(\Id - b) + b(\Id - a)\bigr) \ge 0 .
\]
Combining this inequality with $D_{\rm nor} \le 2\bar D_R$ from
\zcref{l:tube-slow}, and arguing in the same way on the left, we obtain
\begin{equation}\label{e:stab-product-defects}
 D_{\rm nor} + D_{\rm body, R} \le 4D_R ,
 \qquad
 D_{\rm nor} + D_{\rm body, L} \le 4D_L .
\end{equation}

The weighted spaces need a conjugated reference. Multiplication by $v^q$
is a unitary map from $\mathcal H^{\rm tube}_q$ onto
$\mathcal H^{\rm tube}_0$. We set
\[
 C_{h, q} = v^{-q}C_hv^{q} .
\]
Since $C_h$ is a contraction of $\mathcal H^{\rm tube}_0$, the operator
$C_{h, q}$ is a contraction of $\mathcal H^{\rm tube}_q$, with the defects
$v^{-q}D_Rv^q$ and $v^{-q}D_Lv^q$. Note that $C_h$ itself is in general
not a contraction of $\mathcal H^{\rm tube}_q$ for $q \ne 0$, since the
conjugate $v^q\mathbf H_hv^{-q}$ has norm $1 + O(q^2\delta_W)$, as the model
case $e^{qx}e^{t\partial_x^2}e^{-qx} = e^{t(\partial_x - q)^2}$ on $\R$
shows.

\subsection{The main theorem}

We consider the adapted transfer operator $A_h$ of \eqref{e:tube-table},
with the invariant cutoff $\chi_{\rm inv}$ at radius $r$ on both sides and
all odd coefficients retained. It acts on functions on the real tube
of \zcref{d:tube-cycle}. The Sch\"afer--Wegner cycle of
\zcref{s:rep} is different, and the two are connected in
\zcref{s:end,s:assembly}.

\begin{theorem}\label{t:stab-main}
Let $T > 0$ and $q \in \R$. There exist $\omega \in (0, 1]$, then
$r \in (0, r_*]$, then $h_0 > 0$ and constants $A_1$ and $B$, depending on
$k$, $q$, $T$, the compact sets of energies, of $\eps$ and of $X$, and the
damping ball $\mathcal U_2$, with the following property.
For $0 < h \le h_0$, in every signature, and uniformly for the damping
$\Gamma$ in the parameter ball $\mathcal U_2$ of \eqref{e:end-damping},
the operator $A_h$ on $\mathcal H^{\rm tube}_q$ satisfies the four-term
bound
\begin{multline}\label{e:stab-four-term}
 |\langle g, (A_h - C_{h, q})f\rangle|
 \le a\|D_{L, q}^{1/2}g\|\|D_{R, q}^{1/2}f\| \\
 + A_1\sqrt{\delta_W}\bigl(\|g\|\|D_{R, q}^{1/2}f\| + \|D_{L, q}^{1/2}g\|\|f\|\bigr)
 + A_1\delta_W\|g\|\|f\|
\end{multline}
relative to the contraction $C_{h, q} = v^{-q}C_hv^q$, with its defects
$D_{R, q} = v^{-q}D_Rv^q$ and $D_{L, q} = v^{-q}D_Lv^q$ and with
$a \le 1/16$. Consequently
\[
\begin{gathered}
 A_h^*A_h \le (1 + B\delta_W/2)\Id - \tfrac12D_{R, q} , \\
 A_hA_h^* \le (1 + B\delta_W/2)\Id - \tfrac12D_{L, q} , \\
 \sup_{n\delta_W \le T}\|A_h^n\|_{\mathcal H^{\rm tube}_q \to \mathcal H^{\rm tube}_q} \le e^{BT/4} ,
\end{gathered}
\]
with adjoints in $\mathcal H^{\rm tube}_q$. The same holds for every step
of the same form with a smaller damping in $\mathcal U_2$. The conclusion
remains true, with the same $r$, if $\omega$ is replaced by any
$\omega' \in (0, \omega]$, with $h_0$, $A_1$ and $B$ depending also on
$\omega'$.
\end{theorem}

The second part of the theorem follows from the first by the reduction
to \zcref{c:tools-placements} in \zcref{r:tube-four-term-reduction},
applied on $\mathcal H^{\rm tube}_q$ with $\mathbf T = A_h$,
$C = C_{h, q}$, $\delta_0 = \delta_W$, and $t = T$. Recall that this
reduction takes $B = \max\{1, 2304A_1^2\}$ and requires $a \le 1/16$ and
$B\delta_0 \le 1$. We therefore choose $h_0$ so small that
$Bh_0^4 \le 1$.

Since multiplication by $v^q$ is unitary from $\mathcal H^{\rm tube}_q$
onto $\mathcal H^{\rm tube}_0$, \eqref{e:stab-four-term} is equivalent to
the four-term bound for $A_{h, q} = v^qA_hv^{-q}$ on $\mathcal H^{\rm tube}_0$
relative to $C_h$. This is the form in which we prove it. The constants
$\omega$ and $r$ are fixed before $h \to 0$. We write $A_h - C_h$ as a sum
of terms in \zcref{s:stab-kernel,s:stab-frame}, prove the three tools of
\zcref{s:stab-energy,s:stab-parity}, bound the terms in
\zcref{s:stab-uncharged,s:stab-words}, and collect the bounds, together
with the weights, in \zcref{s:stab-proof}.

\section{The kernel in midpoint coordinates}\label{s:stab-kernel}

By \eqref{e:tube-table} and \eqref{e:tube-raw-kernel}, the kernel of $A_h$
with respect to $\dd U'\dd\nu(y)$ is
\begin{equation}\label{e:stab-kernel}
 A_h(x, U; y, U')
 = s_\Gamma\bigl(R(x, U)\bigr)\,w_{\rm out}(U)\,
 K_{\tau_{\rm phys}}\bigl(R(x, U), R(y, U')\bigr)\,w_{\rm in}(U') ,
\end{equation}
where we set
\[
 w_{\rm out} = \chi_{\rm inv}\varpi w_0^{1/2}\gamma_h^{-1} ,
 \qquad
 w_{\rm in} = \chi_{\rm inv}\varpi w_0^{1/2}\gamma_h .
\]
Both normal multipliers are invariant under conjugation by $K$, since
$\varpi$, $w_0$, $\gamma_h$, and $\chi_{\rm inv}$ are. This is an identity
of all Grassmann coefficients. The kernel decays like a Gaussian at scale
$h^2$ in the distance between the endpoints, so that up to an error of
size $e^{-c/\delta_W}$ in every norm used below we may restrict to
$d(x, y) < \varrho_0$.

\subsection{Midpoint frames}

We now introduce coordinates in which the reversal of a link is
explicit. For $d(x, y) < \varrho_0$, with all odd coordinates retained by
finite nilpotent expansion around the body, let $m = m(x, y)$ be the
midpoint and let $Y = Y(x, y) \in \mathfrak m$ be such that
\[
 x = T(m)e^{h^2Y/2} \cdot R_* , \qquad y = T(m)e^{-h^2Y/2} \cdot R_* ,
\]
where $g \cdot R_*$ denotes the point $gR_*g^{-1}$ of the saddle
manifold. Here $Y$ is the full tangent increment, with its even part
$Y_0$ and its odd part. These coordinates exist and are unique near the
diagonal by the inverse function theorem for supermanifolds
\cite{leites1980introduction,varadarajan2004supersymmetry}, applied to
the map $(m, Y) \mapsto (x, y)$. The body of this map is a
diffeomorphism near the diagonal, by the geodesic midpoint of the
symmetric space for $d(x, y) < 2\varrho_0$. Its odd differential at
$Y = 0$ is the invertible map
\[
 (\delta m, \delta Y) \mapsto (\delta m + h^2\delta Y/2, \delta m - h^2\delta Y/2) ,
\]
and the differential stays invertible for $|h^2Y|$ small. We define
the stabilizer elements
\begin{equation}\label{e:stab-midframe}
 k_+(x, y) = e^{-h^2Y/2}T(m)^{-1}T(x) , \qquad
 k_-(x, y) = e^{h^2Y/2}T(m)^{-1}T(y) ,
\end{equation}
which lie in $K$ by the choice of $Y$. Exchanging $x$ and $y$ fixes $m$
and replaces $Y$ by $-Y$. By \eqref{e:stab-midframe}, this implies
\begin{equation}\label{e:stab-swap}
 k_+(y, x) = k_-(x, y) , \qquad k_-(y, x) = k_+(x, y) ,
\end{equation}
and $k_\pm(x, x) = \Id$. We call $(m, Y)$ the midpoint coordinates of the
pair $(x, y)$. By homogeneity, all bounds below on these coordinates hold
on uniformly sized charts.

\begin{lemma}\label{l:stab-chord}
Let $U$ and $U''$ be normal, and write $U = U_m + h^2V/2$ and
$U'' = U_m - h^2V/2$, with $S = R_* + U_m$. Then
\begin{equation}\label{e:stab-midpoint}
\begin{aligned}
 &e^{h^2\operatorname{ad}_Y/2}(R_* + U) - e^{-h^2\operatorname{ad}_Y/2}(R_* + U'') \\
 &\qquad = 2\sinh(h^2\operatorname{ad}_Y/2)S + h^2\cosh(h^2\operatorname{ad}_Y/2)V \\
 &\qquad = h^2(V + [Y, S]) + h^6\bigl([Y, [Y, V]]/8 + [Y, [Y, [Y, S]]]/24\bigr) + O(h^{10})
\end{aligned}
\end{equation}
as a convergent series, where $O(h^{10})$ is bounded by
$Ch^{10}(|V| + |Y|)^5$ on the tube. The function
\[
 \zeta(U, U''; Y) = \Str\bigl(e^{h^2\operatorname{ad}_Y/2}(R_* + U) - e^{-h^2\operatorname{ad}_Y/2}(R_* + U'')\bigr)^2
\]
satisfies $\zeta(U, U''; -Y) = \zeta(U, U''; Y)$ exactly, and
\[
 \zeta = h^4\bigl(\Str V^2 + \Str[Y, S]^2\bigr) + O\bigl(h^8(|V| + |Y|)^4\bigr) .
\]
\end{lemma}

\begin{proof}
The identity \eqref{e:stab-midpoint} follows from
$e^{\pm h^2\operatorname{ad}_Y/2}(S \pm h^2V/2)$ and the definitions of
$\sinh$ and $\cosh$, and the expansion is the Taylor series. Since $\Sigma$
commutes with the block-diagonal $S$ and $V$, and $\Sigma Y\Sigma^{-1} = -Y$
for off-diagonal $Y$, we have
\[
 \Sigma(\operatorname{ad}_Y^jX)\Sigma^{-1} = (-1)^j\operatorname{ad}_Y^jX
\]
for block-diagonal $X$. Conjugating the left side of
\eqref{e:stab-midpoint} by $\Sigma$ replaces $Y$ by $-Y$, and
$\zeta$ is invariant under this conjugation, since $\Str$ is. Finally,
$V$ is block diagonal and $[Y, S]$ is off diagonal, and the cross term in
$\Str(V + [Y, S])^2$ vanishes.
\end{proof}

The leading Gaussian of a link is thus the flat normal increment
Gaussian times the conditional tangent Gaussian with the quadratic form
$\Str[Y, S]^2$, whose body is uniformly elliptic on the tube by root
separation. By the end of \zcref{s:tube-operator}, its normalized integral
over $\mathfrak m$ is $\varpi(S)^{-2}$ times the flat one.

\section{The frame factorization and scalar amplitudes}\label{s:stab-frame}

We now factor out the way in which the stabilizer acts on the normal variables.
For $k \in K$ and a function $f$ of $U$, we set
\[
 (\pi(k)f)(U) = f(k^{-1}Uk) .
\]
For the body $k_0$ of $k$, the operator $\pi(k_0)$ is unitary on
$\mathcal H_{\rm nor}$ and preserves $\mathbf N$. We write $k = k_0k_{\rm rem}$,
where $k_{\rm rem}$ has positive Grassmann degree. Then
$\pi(k_{\rm rem}) = \exp(\mathrm d\pi(\log k_{\rm rem}))$ is a finite sum,
since $\log k_{\rm rem}$ is nilpotent, and for $\mathfrak e \in \mathfrak k$ the
operator $\mathrm d\pi(\mathfrak e)$ is the odd or compact charge of $\mathfrak e$ of
\zcref{s:tube-operator}.

\begin{lemma}\label{l:stab-frame}
For $d(x, y) < \varrho_0$, let $(m, Y)$ be the midpoint coordinates and
$k_\pm = k_\pm(x, y)$. Let $\widetilde\Pi(Y)$ be the operator on functions
of the normal variable with the kernel
\[
 \Pi(U, U''; Y) = w_{\rm out}(U)\exp\Bigl\{-\frac{\zeta(U, U''; Y)}{2h^4}\Bigr\}w_{\rm in}(U'')
\]
with respect to $\dd U''$. Then the kernel \eqref{e:stab-kernel}, as an
operator from functions of $U'$ at $y$ to functions of $U$ at $x$, is
\begin{equation}\label{e:stab-frame}
 s_\Gamma\bigl(R(x, \cdot)\bigr)\,\pi(k_+)^{-1}\,\widetilde\Pi(Y)\,\pi(k_-) .
\end{equation}
The kernel $\Pi$ is a scalar superfunction, in the following sense. It
is a function of the normal coordinates $U$ and $U''$ and of $Y$ with
values in the Grassmann algebra generated by their odd coordinates, and
its coefficients are smooth in the even coordinates on the tube and
analytic on regions where the cutoffs are locally constant. It
does not depend on $m$, and $\widetilde\Pi(-Y) = \widetilde\Pi(Y)$.
\end{lemma}

\begin{proof}
By \eqref{e:stab-midframe}, we have $T(x) = T(m)e^{h^2Y/2}k_+$ and
$T(y) = T(m)e^{-h^2Y/2}k_-$. The elements $k_\pm$ stabilize $R_*$, and hence
\[
 R(x, U) = T(m)e^{h^2Y/2}(R_* + k_+Uk_+^{-1})e^{-h^2Y/2}T(m)^{-1} ,
\]
and similarly for $R(y, U')$ with $k_-$ and $e^{-h^2Y/2}$. Using the
invariance of the supertrace under conjugation by $T(m)$, we obtain
\[
 \Str\bigl(R(x, U) - R(y, U')\bigr)^2 = \zeta(k_+Uk_+^{-1}, k_-U'k_-^{-1}; Y) .
\]

We now substitute $U'' = k_-U'k_-^{-1}$ in the integral over $U'$. The
multipliers $w_{\rm out}$ and $w_{\rm in}$ are invariant under conjugation
by $K$. On each block of $\mathfrak k$, we have
$k_-U'k_-^{-1} = \lambda_{k_-}\rho_{k_-^{-1}}U'$, with the left and right
multiplications $\lambda$ and $\rho$. Using $\Sdet = \exp\Str\log$,
\eqref{e:tube-tensor-trace}, and the fact that $k_-$ is close to the
identity, we find
\[
 \Sdet\lambda_{k_-} = \Sdet(k_-)^{\operatorname{sdim}} ,
 \qquad
 \Sdet\rho_{k_-^{-1}} = \Sdet(k_-)^{-\operatorname{sdim}} ,
\]
where $\operatorname{sdim}$ is the superdimension of the block. Hence the
Berezinian of the substitution is one, and we obtain \eqref{e:stab-frame}.

The geometric factors of $\Pi$ are exponentials, Berezinians, and analytic
functions of the supermatrices $U$, $U''$, and $Y$. The invariant cutoffs
are smooth, so their finite nilpotent expansions give smooth
coefficients, which are analytic where the cutoffs are locally constant.
None of these factors involves $m$. This proves the second assertion. The evenness of
$\widetilde\Pi$ in $Y$ follows from \zcref{l:stab-chord}.
\end{proof}

The next lemma rests on \zcref{l:stab-frame}. All non-scalar structure of the kernel in the odd
normal variables comes from the frame actions $\pi(k_\pm)$, which are
finite sums of words in the normal charges. Without the factorization, a
constant matrix on $\mathcal H_{\rm odd}$, such as an odd creation
operator, could not be excluded from the amplitude, and the conclusion of
\zcref{l:stab-moment} would fail for it.

\begin{lemma}\label{l:stab-moment}
In the standardized coordinates $U = hZ$ and $U'' = hZ''$ and the positive
Wick realization, let $V = (Z - Z'')/h$ and $U_m = h(Z + Z'')/2$, and let
$\Pi(U, U''; Y) = k_z(Z, Z'')\,a(U_m, V; Y)$ with the phase-free even Mehler kernel $k_z$ of
\eqref{e:tube-mehler}; the scalar $\lambda$ of $\mathbf M_h^{\rm q}$ is
included in $a$. Let $b$ be a polynomial in the normalized normal
increments, with coefficients that are scalar superfunctions of the same
kind as $\Pi$. After the finite integration over the odd normal
variables, the operator with the kernel $b\,\Pi$ is $\mathbf M[c]$, in the
notation of \zcref{l:tube-amplitude}, with
\[
 c(U_m, V; Y) = c^{\rm sc}(U_m, V; Y)\,\Id_{\mathcal H_{\rm odd}} + h\,c^{\rm rem}(U_m, V; Y) ,
\]
where $c^{\rm sc}$ is scalar, and $c^{\rm sc}$ and $c^{\rm rem}$ are
amplitudes with bounded seminorms, times a polynomial envelope in $Y$.
Consequently its vacuum column and the vacuum column of its adjoint are
scalar multiples of $\Omega_0$ up to $O(h)$ in every graph norm.
\end{lemma}

\begin{proof}
We first express the odd normal dependence. Let $\theta$ and $\theta''$
be the copies of a standardized odd normal coordinate at the two
endpoints. The corresponding odd coordinates of the unscaled midpoint and
of the unscaled increment, normalized by $h^2$, are
\[
 \tfrac h2(\theta + \theta'') , \qquad h^{-1}(\theta - \theta'') .
\]
Since $\Pi$ and $b$ are scalar superfunctions of
the unscaled coordinates, $a$ and $b$ are polynomials in
$h(\theta + \theta'')/2$ and $(\theta - \theta'')/h$, with coefficients that
are smooth functions of the even variables with the bounds of the
amplitude class. For $a$, this follows from \zcref{l:stab-chord} after
division by the quadratic exponent of $k_z$, restricted to
$|V| + |Y| \le h^{-\alpha}$ for a small fixed $\alpha > 0$, with a
Gaussian-small complement.

Next, we integrate the odd variables. Multiplying the Berezin kernel of
an operator $X$ of parity $|X|$ by $(\theta + \theta'')/2$ corresponds to
the bounded map $X \mapsto \frac12(\theta X + (-1)^{|X|}X\theta)$, and
multiplying by $\theta - \theta''$ corresponds to the graded commutator
with $\theta$. Every nonconstant monomial in the midpoint odd variables
carries an explicit factor $h$. By \zcref{l:tube-odd-gaussian}
with $\kappa_{\rm o} = h$, applied to the odd Mehler factor
$e^{-z\mathbf N_F}$, every product of normalized increments acting on this
factor is a number times the identity plus $O(h)$, and
$e^{-z\mathbf N_F} = \Id + O(h^2)$. We conclude that at every point
$(U_m, V)$ the coefficient is a scalar times the identity plus $O(h)$. The
same holds for every derivative in $(U_m, V)$, since the odd computation
does not involve these variables. This proves the decomposition.

Finally, applying part (iii) of \zcref{l:tube-amplitude} to $c^{\rm sc}$
and to $c^{\rm rem}$, we obtain $\mathbf M[c]\Omega_0 = c_0^{\rm sc}\Omega_0 + O(h)$
in every graph norm, with a scalar $c_0^{\rm sc}$. The same argument
applies to $\mathbf M[c]^* = \mathbf M[c^\sharp]$.
\end{proof}

In particular, for an odd charge
$\mathfrak q_a = \sum_j(F_jx_j + G_j\partial_j)$, the matrix commutators in
\eqref{e:tube-odd-commutator} satisfy $[F_j, c] = h[F_j, c^{\rm rem}]$ and
$[G_j, c] = h[G_j, c^{\rm rem}]$. Together with
\eqref{e:tube-odd-commutator}, this implies that
$[\mathfrak q_a, \mathbf M[c]]$ is $h$ times a sum of operators
$\mathbf M[c']$ with at most one letter on either side.
By \eqref{e:tube-compact-commutator}, the same holds for the even part of
a compact charge, and its finite matrix part gives
$[\mathfrak j_{a, F}, \mathbf M[c]] = h\mathbf M[[\mathfrak j_{a, F}, c^{\rm rem}]]$.

\subsection{Words in the charges}

\begin{lemma}\label{l:stab-words}
For $d(x, y) < \varrho_0$, write $k_\pm = k_{\pm, 0}k_{\pm, \rm rem}$.
Then
\[
 \log k_{\pm, \rm rem} = h^2\sum_\alpha c_{\pm, \alpha}\mathfrak e_\alpha ,
\]
where the $\mathfrak e_\alpha$ run over a basis of the even and odd generators of
$\mathfrak k$, and the $c_{\pm, \alpha}$ are analytic superfunctions of the
midpoint coordinates and of the odd coordinates of $m$, with every fixed
covariant derivative bounded on uniformly sized charts, times a
polynomial in $Y$. By \eqref{e:stab-swap},
$c_{+, \alpha}(y, x) = c_{-, \alpha}(x, y)$. The expansion
\[
 \pi(k_{\pm, \rm rem})
 = \sum_{n = 0}^D\frac{h^{2n}}{n!}\Bigl(\sum_\alpha c_{\pm, \alpha}\,\mathrm d\pi(\mathfrak e_\alpha)\Bigr)^n
\]
terminates at an order $D$ depending only on $k$. It is a finite sum of
words in the odd and compact charges in which a word of degree $n$
carries the factor $h^{2n}$, and after the integration over the odd
tangent increments, normalized by $h^2$, no negative power of $h$ arises.
\end{lemma}

\begin{proof}
By the construction of the midpoint coordinates above, $k_\pm$ are
analytic functions of the pair $(x, y)$, with all derivatives of fixed order
bounded on uniformly sized translated charts, and $k_\pm = \Id$ at
coincident endpoints. The factor $k_{\pm, \rm rem} = k_{\pm, 0}^{-1}k_\pm$
has positive Grassmann degree, and its logarithm is a finite Grassmann
polynomial. Since every nonzero coefficient of this polynomial vanishes
at coincident endpoints, it contains at least one even or odd endpoint
difference. Such a difference is of size $h^2$, and this gives the
factor $h^2$. The odd
coordinates of $m$ are not small; they occur only in the bounded
coefficients.

The induced action of $\mathfrak e_\alpha$ on the normal variable is linear with
Berezinian one, and its differential $\mathrm d\pi(\mathfrak e_\alpha)$ is an odd
charge $\mathfrak q_a$ or a compact charge $\mathfrak j_a$. The
exponential series terminates since each coefficient has positive degree
in a finite Grassmann algebra, and the noncommuting products of charges
are kept in every term. Finally, the odd tangent endpoint differences,
normalized by $h^2$, are integrated against the odd tangent Gaussian,
which is the odd heat over the time $\delta_W$. By
\zcref{l:tube-odd-gaussian} with $\kappa_{\rm o} = h^2$, pairs of them
have bounded covariance and an unpaired one gains $h^2$, so that the
explicit factor of a word survives the integration.
\end{proof}

\subsection{The decomposition of the step}

We define, for $d(x, y) < \varrho_0$,
\[
 \tau_{xy}' = \pi(k_{+, 0})^{-1}\pi(k_{-, 0}) ,
 \qquad
 \Pi_x(x, y) = \pi(k_{+, 0})^{-1}\widetilde\Pi(Y)\pi(k_{+, 0}) ,
 \qquad
 L_\pm = \mathrm d\pi(\log k_{\pm, \rm rem}) ,
\]
where $L_+$ acts on the fiber at $x$ and $L_-$ on the fiber at $y$. By
\eqref{e:stab-midframe}, the transvection $T(m)e^{h^2Y}T(m)^{-1}$ (the
isometry of the saddle manifold that translates along the geodesic
through $m$ and transports frames in parallel along it) carries the frame
$T(y)$ to the frame $T(x)k_+^{-1}k_-$ at $x$. The body of $\tau_{xy}'$ is therefore the parallel
transport along the minimal geodesic in the frames $T$, and we identify
it with $\tau_{xy}$ on the normal factor. Note also that, by the
conjugation invariance of $\Str$ and of the multipliers,
$\pi(k)^{-1}\widetilde\Pi(Y)\pi(k) = \widetilde\Pi(k^{-1}Yk)$ for
$k \in K_0$. Thus
\begin{equation}\label{e:stab-Pi-x}
 \Pi_x(x, y) = \widetilde\Pi(Y_x) ,
\end{equation}
where $Y_x = k_{+, 0}^{-1}Yk_{+, 0}$ is the increment written in the frame
$T(x)$. By \zcref{l:stab-frame}, the kernel of $A_h$ at $(x, y)$ is
\[
 s_\Gamma\,\pi(k_{+, \rm rem})^{-1}\Pi_x(x, y)\tau_{xy}\pi(k_{-, \rm rem})
 = s_\Gamma\Bigl(\sum_{n \le D}\frac{(-L_+)^n}{n!}\Bigr)\Pi_x(x, y)\tau_{xy}\Bigl(\sum_{n \le D}\frac{L_-^n}{n!}\Bigr) .
\]
We call the term with $n = 0$ on both sides the uncharged part, the two
terms with one charge factor the degree-one part, and the rest the
higher words. We set $L_-^{\rm out} = \tau_{xy}L_-\tau_{xy}^{-1}$, which
acts on the fiber at $x$. The degree-one part is then
\begin{equation}\label{e:stab-degree-one}
 \Pi_x\tau_{xy}L_- - L_+\Pi_x\tau_{xy}
 = \tfrac12\bigl\{\Pi_x, L_-^{\rm out} - L_+\bigr\}\tau_{xy}
 + \tfrac12\bigl[\Pi_x, L_-^{\rm out} + L_+\bigr]\tau_{xy} ,
\end{equation}
with the anticommutator $\{X, X'\} = XX' + X'X$ and the commutator.

The reference $C_h$ has the kernel $\mathbf S_h(x)\,\mathbf M^\chi\,p^\nabla_h(x, y)$,
where $p^\nabla_h(x, y)$ is the kernel of $\mathbf H_h$, an operator from
the fiber at $y$ to the fiber at $x$. We let $\mathbf F_h$ be the frozen
normal transfer with cutoffs of \zcref{s:tube-powers}, and we let $p_h$
be the scalar heat kernel of $e^{\delta_W\Delta/2}$ on $|\mathcal M|$. We
write
\[
 A_h - C_h = \mathbf E_{\rm src} + \mathbf E_{\rm nor} + \mathbf E_0 + \mathbf E_{\rm hol} + \mathbf E_1 + \mathbf E_{\ge 2} ,
\]
where, with kernels on $d(x, y) < \varrho_0$ and with the Gaussian-small
remainder included in $\mathbf E_0$, we set
\begin{gather*}
 \mathbf E_{\rm src} = (s_\Gamma - \mathbf S_h)\,\mathcal K_h ,
 \qquad
 \mathbf E_{\rm nor} = (\mathbf F_h - \mathbf M^\chi) \otimes \mathbf S_h\mathbf H_h ,
 \\
 \mathbf E_0(x, y) = \mathbf S_h(x)\bigl(\Pi_x(x, y) - \mathbf F_hp_h(x, y)\bigr)\tau_{xy} ,
 \\
 \mathbf E_{\rm hol}(x, y) = \mathbf S_h(x)\mathbf F_h\bigl(p_h(x, y)\tau_{xy} - p^\nabla_h(x, y)\bigr) ,
\end{gather*}
where $\mathcal K_h$ denotes $A_h$ without the source factor, and where
$\mathbf E_1$ and $\mathbf E_{\ge 2}$ are $\mathbf S_h$ times the degree-one
part and the higher words. The sum telescopes, since $\mathbf F_h$
commutes with the transports and with $\mathbf S_h$. Each of
$\mathbf E_{\rm nor}$, $\mathbf E_0$, $\mathbf E_{\rm hol}$, $\mathbf E_1$, and
$\mathbf E_{\ge 2}$ has the form $\mathbf S_hX$ with an operator $X$ that does
not depend on the damping, and these five operators $X$ add up to
$\mathcal K_h - \mathbf M^\chi \otimes \mathbf H_h$.

We bound each term in the following form. For an operator $X$ on
$\mathcal H^{\rm tube}_0$ and numbers $a', A' \ge 0$, we say that $X$
\emph{satisfies the four-term bound with parameters} $a'$ and $A'$ if
$C_h + X$ satisfies \eqref{e:tube-four-term} relative to $C_h$ with
$\delta_0 = \delta_W$, $a = a'$, and $A_1 = A'$, that is, if
\eqref{e:stab-four-term} holds with $q = 0$, with $X$ in place of
$A_h - C_h$, $a'$ in place of $a$, and $A'$ in place of $A_1$. If two
operators satisfy such bounds, then their sum satisfies the four-term
bound whose parameters are the sums of theirs. For an operator $X$ on
$\mathcal H^{\rm tube}_0$, recall from \zcref{s:tube-oscillator} its fast
block $\mathbf P_0^\perp X\mathbf P_0^\perp$, its vacuum row $\mathbf P_0X\mathbf P_0^\perp$ and
vacuum column $\mathbf P_0^\perp X\mathbf P_0$, and its vacuum scalar $\mathbf P_0X\mathbf P_0$,
where $\mathbf P_0$ acts on the normal factor. We will need the following
block criterion for $\mathbf E_1$ and $\mathbf E_{\ge 2}$.

\begin{lemma}\label{l:stab-blocks}
Let $X$ be an operator on $\mathcal H^{\rm tube}_0$, and let
$b_0, b, b_1, b_2 \ge 0$. Suppose that the fast block of $X$ satisfies
\eqref{e:tube-four-term}, with $\mathbf P_0^\perp X\mathbf P_0^\perp$ in place of
$\mathbf T - C$, with $D_{\rm nor} + D_{\rm body, L}$ and $D_{\rm nor} + D_{\rm body, R}$
in place of $D_L$ and $D_R$, with $\delta_0 = \delta_W$, $a = b_0$, and
$A_1 = b$, and that
\begin{equation}\label{e:stab-blocks}
 \|\mathbf P_0X\mathbf P_0^\perp\| + \|\mathbf P_0^\perp X\mathbf P_0\| \le b_1h^3 ,
 \qquad
 \|\mathbf P_0X\mathbf P_0\| \le b_2h^4 .
\end{equation}
Then $X$ satisfies the four-term bound with parameters $4b_0$ and
$C(b + b_1 + b_2)$.
\end{lemma}

\begin{proof}
We write $X$ as the sum of its fast block, its vacuum row and column, and
its vacuum scalar. By \eqref{e:stab-product-defects}, we have
$\|(D_{\rm nor} + D_{\rm body, R})^{1/2}f\| \le 2\|D_R^{1/2}f\|$, and similarly
on the left, so that the fast block satisfies the four-term bound with
parameters $4b_0$ and $2b$. Since $\Re z_\sigma \ge c_0h^2$ for all
$\sigma$, we have $D_{\rm nor} \ge c_0h^2\mathbf P_0^\perp$ for $h$ small. This
implies
\[
 \|\mathbf P_0^\perp f\| \le Ch^{-1}\|D_{\rm nor}^{1/2}f\| \le 2Ch^{-1}\|D_R^{1/2}f\| .
\]
Using \eqref{e:stab-blocks} and $h^2 = \sqrt{\delta_W}$, we obtain
\[
 |\langle g, \mathbf P_0X\mathbf P_0^\perp f\rangle| \le b_1h^3\|g\|\|\mathbf P_0^\perp f\|
 \le 2Cb_1\sqrt{\delta_W}\|g\|\|D_R^{1/2}f\| ,
\]
the same bound with the roles of $f$ and $g$ exchanged for the vacuum
column, and
$|\langle g, \mathbf P_0X\mathbf P_0f\rangle| \le b_2\delta_W\|g\|\|f\|$. Adding these
bounds proves the lemma.
\end{proof}

\section{The geodesic difference energy}\label{s:stab-energy}

We measure the difference across one link of a section of $\mathcal E$
by the following energy. For $c > 0$ and $0 < t \le 1$, we set
\[
 \mathfrak D_{c, t}(f) = \iint_{d(x, y) < \varrho_0}t^{-n_b/2}e^{-c\,d(x, y)^2/t}
 \|f(x) - \tau_{xy}f(y)\|^2\dd\mu(x)\dd\mu(y) ,
\]
and we write $\mathfrak D_c = \mathfrak D_{c, \delta_W}$. The next lemma
bounds this energy by the defect of the body heat. It holds for every
fiber, uniformly, and in particular for the normal fiber, on which the
connection acts through the compact charges, which are unbounded.

\begin{lemma}\label{l:stab-energy}
Let $(\mathcal Y, g)$ be a Riemannian manifold of dimension $n$ on which a
group of isometries acts transitively, let $\varrho_0$ be smaller than its
injectivity radius, and let $\mathcal E = \bigoplus_j\mathcal E_j$ be an
orthogonal sum of Hermitian vector bundles of finite rank over
$\mathcal Y$ with a metric connection $\nabla$ that preserves the
summands. Let $\tau_{xy}$ be the parallel transport along the minimal
geodesic from $y$ to $x$, let $\Delta_\nabla$ be the Friedrichs extension of
$-\nabla^*\nabla$, and define $\mathfrak D_{c, t}$ as above with $n$ in place
of $n_b$. Then for every $c > 0$ there exists $C$, depending only on $c$,
$n$, $\varrho_0$, and the geometry of $\mathcal Y$, such that for all
$0 < t \le 1$ and all $f \in L^2(\mathcal Y; \mathcal E)$,
\begin{equation}\label{e:stab-energy}
 \mathfrak D_{c, t}(f) \le C\langle f, (\Id - e^{t\Delta_\nabla})f\rangle .
\end{equation}
\end{lemma}

With $\mathcal Y = |\mathcal M|$, the bundle of \zcref{s:stab-main}
decomposed into the eigenspaces of $\mathbf N$ and $t = \delta_W$, we have
$e^{t\Delta_\nabla} = \mathbf H_h^2$, so that the right side of
\eqref{e:stab-energy} becomes $C\langle f, (\Id - \mathbf H_h^2)f\rangle$.
In the proof, we bound the energy of a smooth section by its gradient
along geodesics, extend this bound to the form domain, and pass to all
of $L^2$ by the spectral theorem.

\begin{proof}
We first prove that for every smooth compactly supported section $f$,
\begin{equation}\label{e:stab-energy-gradient}
 \mathfrak D_{c, t}(f) \le Ct\|\nabla f\|^2 .
\end{equation}
Let $d(x, y) < \varrho_0$, let $u = \exp_x^{-1}(y)$, so that
$|u| = d(x, y)$, and let $\gamma(s) = \exp_x(su)$ for $s \in [0, 1]$. The
section $\sigma(s) = \tau_{x\gamma(s)}f(\gamma(s))$ of the fiber at $x$
satisfies $\sigma(0) = f(x)$ and $\sigma(1) = \tau_{xy}f(y)$, and
$\sigma'(s) = \tau_{x\gamma(s)}(\nabla_{\gamma'(s)}f)(\gamma(s))$, since
$\tau$ is the parallel transport of $\nabla$ along $\gamma$. By the
Cauchy--Schwarz inequality,
\begin{equation}\label{e:stab-energy-pointwise}
 \|f(x) - \tau_{xy}f(y)\|^2 \le d(x, y)^2\int_0^1\|\nabla f(\gamma(s))\|^2\dd s .
\end{equation}

We now insert \eqref{e:stab-energy-pointwise} into $\mathfrak D_{c, t}(f)$,
and we set $G = \|\nabla f\|^2$. Let $J_x(u)$ be the Jacobian of $\exp_x$,
so that $\dd\mu(\exp_xu) = J_x(u)\dd u$. The isometries act transitively,
so $J_x$ is the same function for all $x$ in isometric frames; it is
continuous and positive on $|u| \le \varrho_0$, and hence bounded above
and below by positive constants there.

For $s \in [1/2, 1]$, we fix $x$ and substitute
$z = \exp_x(su)$ for $y = \exp_x(u)$. Then
\[
 \dd\mu(y) = \frac{J_x(u)}{J_x(su)s^n}\dd\mu(z) \le C\dd\mu(z) ,
 \qquad
 d(x, z) \le d(x, y) = d(x, z)/s \le 2d(x, z) .
\]
These bounds imply
\begin{multline*}
 \int_{d(x, y) < \varrho_0}t^{-n/2}e^{-c\,d(x, y)^2/t}d(x, y)^2G(\exp_x(su))\dd\mu(y) \\
 \le C\int_{d(x, z) < \varrho_0}t^{-n/2}e^{-c\,d(x, z)^2/t}d(x, z)^2G(z)\dd\mu(z) .
\end{multline*}
Integrating over $x$ and exchanging the integrals, we bound the
contribution of $s \in [1/2, 1]$ by
\[
 C\int G(z)\int_{d(x, z) < \varrho_0}t^{-n/2}e^{-c\,d(x, z)^2/t}d(x, z)^2\dd\mu(x)\dd\mu(z)
 \le Ct\int G\dd\mu ,
\]
where we used the bound on $J$ and the identity
\[
 \int_{\R^n}t^{-n/2}e^{-c|u|^2/t}|u|^2\dd u = C_ct .
\]
For $s \in [0, 1/2]$
we use $\gamma(s) = \exp_y((1 - s)\exp_y^{-1}x)$ and exchange the roles of
$x$ and $y$, which is allowed since the weight is symmetric. This proves
\eqref{e:stab-energy-gradient}.

Next, we extend \eqref{e:stab-energy-gradient} to the form domain. Using
$\|a - b\|^2 \le 2\|a\|^2 + 2\|b\|^2$ and the bound on $J$, we have
$\mathfrak D_{c, t}(f) \le C_0\|f\|^2$, with $C_0$ depending on $c$, $n$,
$\varrho_0$, and the geometry. By the definition of the Friedrichs
extension, the smooth compactly supported sections are a core for its
form $\|\nabla f\|^2$. Approximating in the form norm and using the
continuity of $\mathfrak D_{c, t}$ on $L^2$, we obtain
\eqref{e:stab-energy-gradient} for all $f$ in the form domain of
$-\Delta_\nabla$, with $\|\nabla f\|^2 = \langle f, -\Delta_\nabla f\rangle$.

Finally, let $f \in L^2$, and set
\[
 f_1 = \mathbf 1_{[0, 1/t]}(-\Delta_\nabla)f , \qquad f_2 = f - f_1 .
\]
Since $\lambda \mapsto 1 - e^{-\lambda}$ is concave and vanishes at zero,
we have $\lambda \le (1 - e^{-1})^{-1}(1 - e^{-\lambda})$ for
$0 \le \lambda \le 1$, and $1 \le (1 - e^{-1})^{-1}(1 - e^{-\lambda})$ for
$\lambda \ge 1$. By the spectral theorem,
\[
 t\|\nabla f_1\|^2 \le (1 - e^{-1})^{-1}\langle f_1, (\Id - e^{t\Delta_\nabla})f_1\rangle ,
 \qquad
 \|f_2\|^2 \le (1 - e^{-1})^{-1}\langle f_2, (\Id - e^{t\Delta_\nabla})f_2\rangle .
\]
We use $\mathfrak D_{c, t}(f) \le 2\mathfrak D_{c, t}(f_1) + 2\mathfrak D_{c, t}(f_2)$,
\eqref{e:stab-energy-gradient} for $f_1$, the bound
$\mathfrak D_{c, t}(f_2) \le C_0\|f_2\|^2$, and the orthogonality of $f_1$
and $f_2$ for the spectral measure of $\Delta_\nabla$, and we obtain
\eqref{e:stab-energy}. The constants do not depend on the summands
$\mathcal E_j$, and both sides of \eqref{e:stab-energy} are sums over $j$,
since $\tau$ and $\Delta_\nabla$ preserve the decomposition.
\end{proof}

We use \zcref{l:stab-energy} through the symmetrization identity in the
proof of \zcref{l:tools-dirichlet}(b). Let $R(x, y)$, for
$d(x, y) < \varrho_0$, be operators on the fiber at $x$ such that
\[
 R(y, x) = \tau_{yx}R(x, y)\tau_{xy} ,
 \qquad
 \|R(x, y)\| \le b\,\delta_W^{-n_b/2}e^{-c\,d(x, y)^2/\delta_W} ,
\]
let $T$ have the kernel $R(x, y)\tau_{xy}$, and let
$R_{\rm marg}(x) = \int R(x, y)\dd\mu(y)$ be its marginal. Exchanging $x$ and $y$ and
averaging, as in that proof, we have
\[
 \langle g, (T - R_{\rm marg})f\rangle
 = -\frac12\iint\bigl\langle g(x) - \tau_{xy}g(y), R(x, y)\bigl(f(x) - \tau_{xy}f(y)\bigr)\bigr\rangle\dd\mu(x)\dd\mu(y) .
\]
The Cauchy--Schwarz inequality and \eqref{e:stab-energy} now imply
\begin{equation}\label{e:stab-dirichlet}
 |\langle g, (T - R_{\rm marg})f\rangle|
 \le Cb\,\|(\Id - \mathbf H_h^2)^{1/2}g\|\,\|(\Id - \mathbf H_h^2)^{1/2}f\| .
\end{equation}
This identity uses the symmetry of the kernel, and \eqref{e:stab-energy}
takes the place of the positivity hypothesis of \zcref{l:tools-dirichlet}(b).
Without the symmetry, we write
\[
 \langle g, (T - R_{\rm marg})f\rangle
 = \iint\bigl\langle R(x, y)^*g(x), \tau_{xy}f(y) - f(x)\bigr\rangle\dd\mu(x)\dd\mu(y) ,
\]
and applying the Cauchy--Schwarz inequality with the weight
$\delta_W^{\pm n_b/2}e^{\mp c'd(x, y)^2/\delta_W}$, where $c' = c/2$, we
obtain the one-sided version
\begin{multline}\label{e:stab-dirichlet-one}
 |\langle g, (T - R_{\rm marg})f\rangle| \\
 \le \Bigl(\iint\delta_W^{n_b/2}e^{c'd(x, y)^2/\delta_W}\|R(x, y)^*g(x)\|^2\dd\mu(x)\dd\mu(y)\Bigr)^{1/2}
 \mathfrak D_{c'}(f)^{1/2} .
\end{multline}
By \eqref{e:stab-energy}, its last factor satisfies
$\mathfrak D_{c'}(f)^{1/2} \le C\|(\Id - \mathbf H_h^2)^{1/2}f\|$.

\section{Marginals and midpoint parity}\label{s:stab-parity}

The marginal of a kernel of size one is of size one. The next lemma shows that
the marginal of a kernel that is odd under the reversal of the link gains a
factor $h^2$. This is the source of the factor $\delta_W$ on the marginals of
the degree-one words.

\begin{lemma}\label{l:stab-parity}
Let $\mathcal X$ be a Banach space, let $x \in |\mathcal M|$, and let
$F(w, u) \in \mathcal X$ be defined for $w, u$ in the tangent space at $x$
with $|w| < \varrho_0$. Suppose that $s \mapsto F(su, u)$ is continuously
differentiable and that
\[
 F(0, -u) = -F(0, u) ,
 \qquad
 \|F(su, u)\| + \Bigl\|\frac{\dd}{\dd s}F(su, u)\Bigr\| \le Ae^{-c|u|^2} .
\]
Then for $0 < t \le 1$,
\[
 \Bigl\|\int_{|u| < \varrho_0/t}F(tu/2, u)J_x(tu)\dd u\Bigr\| \le CAt ,
\]
where $J_x$ is the Jacobian of $\exp_x$, and $C$ depends on $c$, $n_b$, and
the geometry.
\end{lemma}

\begin{proof}
Since the geodesic symmetry at $x$ is an isometry with differential
$-\Id$ at $x$, we have $J_x(-w) = J_x(w)$. Substituting $u \mapsto -u$ in half
of the integral, we can replace $F(tu/2, u)$ by
$\frac12(F(tu/2, u) + F(-tu/2, -u))$. Since $F(0, u) + F(0, -u) = 0$,
\[
 F(tu/2, u) + F(-tu/2, -u)
 = \int_0^{t/2}\Bigl(\frac{\dd}{\dd s}F(su, u) + \frac{\dd}{\dd s}F(-su, -u)\Bigr)\dd s ,
\]
and by the hypothesis, the norm of the right side is bounded by
$tAe^{-c|u|^2}$. Since $J_x$ is bounded, integrating over $u$ proves the
lemma.
\end{proof}

\begin{corollary}\label{c:stab-parity}
Let $\mathcal X_x$ be a Banach space of operators on the fiber at $x$
whose norm is invariant under conjugation by the transports, as is the
case for the operator norm and for $X \mapsto \|D_+^{-1/2}XD_+^{-1/2}\|$.
Let $R(x, y)$, for $d(x, y) < \varrho_0$, be of the form
$R(x, y) = h^{-2n_b}\tau_{xm}\widetilde R(m, Y)\tau_{mx}$ in the midpoint
coordinates $(m, Y)$, with $\widetilde R(m, -Y) = -\widetilde R(m, Y)$
and
\[
 \|\widetilde R(m, Y)\| + \bigl\|(\nabla_Y\widetilde R)(m, Y)\bigr\| \le Ae^{-c|Y|^2} ,
\]
where $(\nabla_Y\widetilde R)(m, Y)$ is the covariant derivative of
$\widetilde R$ in $m$ along the geodesic through $m$ in the direction $Y$,
with $Y$ parallel. Then $\|\int R(x, y)\dd\mu(y)\| \le CAh^2$ for all $x$.
\end{corollary}

\begin{proof}
We write $y = \exp_x(h^2u)$, so that
\[
 \dd\mu(y) = h^{2n_b}J_x(h^2u)\dd u , \qquad m = \exp_x(h^2u/2) ,
\]
and $Y = -P_{x \to m}u$, where $P_{x \to m}$ is the parallel transport of
tangent vectors along the radial geodesic. Indeed, $x = \exp_m(h^2Y/2)$,
and the geodesic from $x$ to $y$ passes through $m$ with direction
$P_{x \to m}u$. Thus $h^{2n_b}R(x, y) = F(h^2u/2, u)$ with
\[
 F(w, u) = \tau_{x, \exp_xw}\widetilde R\bigl(\exp_xw, -P_{x \to \exp_xw}u\bigr)\tau_{\exp_xw, x} .
\]
Since $\widetilde R$ is odd in $Y$, the function $F$ satisfies
\[
 F(0, -u) = \widetilde R(x, u) = -F(0, u) .
\]
Along $w = su$, set $z(s) = \exp_x(su)$ and
$Y(s) = -P_{x \to z(s)}u$. Then $z'(s) = -Y(s)$, while $Y(s)$ and the
fiber transports are parallel along this geodesic. Hence
$\frac{\dd}{\dd s}F(su, u)$ is the negative of the transported derivative
$(\nabla_Y\widetilde R)(z(s), Y(s))$. Its norm has the bound required in
\zcref{l:stab-parity}. Applying
\zcref{l:stab-parity} with $t = h^2$, we obtain the claim.
\end{proof}

We now apply \zcref{c:stab-parity} to the degree-one part of the step.
We let $W^{\rm a}$ denote the anticommutator part of
\eqref{e:stab-degree-one}, the operator with the kernel
$W^{\rm a}(x, y)\tau_{xy}$, where
\[
 W^{\rm a}(x, y) = \tfrac12\bigl\{\Pi_x(x, y), (L_-^{\rm out} - L_+)(x, y)\bigr\} ,
\]
and we let $W^{\rm a}_{\rm marg}(x) = \int W^{\rm a}(x, y)\dd\mu(y)$ denote its
marginal. The next lemma is the source of
the factor $\delta_W$ on the marginal of the degree-one part. It measures
operators on the fiber at $x$ in the norm
\[
 \|X\|_{\rm f} = \bigl\|D_{\rm nor}^{-1/2}\mathbf P_0^\perp X\mathbf P_0^\perp D_{\rm nor}^{-1/2}\bigr\| ,
\]
which bounds the fast block of $X$ bilaterally in the normal defect, and
in which \zcref{l:tube-word} measures words.

\begin{lemma}\label{l:stab-degree-one-parity}
Before the odd tangent integration, the full superkernel satisfies
\begin{equation}\label{e:stab-anti-odd}
 W^{\rm a}(y, x) = -\tau_{yx}W^{\rm a}(x, y)\tau_{xy} ,
\end{equation}
where the reversal changes the signs of both the even and the odd
tangent increments. For the resulting operator kernel on the body,
for all $x$,
\begin{equation}\label{e:stab-anti-marg}
 \|W^{\rm a}_{\rm marg}(x)\|_{\rm f} \le C(rh + h^2) .
\end{equation}
\end{lemma}

\begin{proof}
We begin with \eqref{e:stab-anti-odd}. By \eqref{e:stab-swap}, we have
$L_-(y, x) = L_+(x, y)$ and $L_+(y, x) = L_-(x, y)$, as operators on the
fibers at $x$ and $y$, respectively. Recall that
$L_-^{\rm out} = \tau_{xy}L_-\tau_{xy}^{-1}$ and $\tau_{yx} = \tau_{xy}^{-1}$.
Therefore
\[
 (L_-^{\rm out} - L_+)(y, x)
 = \tau_{yx}L_+(x, y)\tau_{xy} - L_-(x, y)
 = -\tau_{yx}(L_-^{\rm out} - L_+)(x, y)\tau_{xy} .
\]
On the other hand, before the odd tangent integration,
$\Pi_x(y, x) = \tau_{yx}\Pi_x(x, y)\tau_{xy}$. Indeed,
\eqref{e:stab-Pi-x} gives $\Pi_x(x, y) = \widetilde\Pi(Y_x)$, with the
increment $Y_x$ in the frame $T(x)$. The transport changes this frame to
$T(y)$, the reversal changes the sign of the increment, and
$\widetilde\Pi(-Y) = \widetilde\Pi(Y)$ by \zcref{l:stab-frame}. Inserting the
two superkernel identities into the definition of $W^{\rm a}$, we obtain
\eqref{e:stab-anti-odd}. This is not a reversal identity for the
operator-valued body kernel: an odd tangent increment becomes an odd
derivative after integration, and that derivative does not change sign
when only the body endpoints are exchanged.

For \eqref{e:stab-anti-marg}, we write the kernel in the midpoint
coordinates of $(x, y)$, as in \zcref{c:stab-parity}:
\[
 W^{\rm a}(x, y) = h^{-2n_b}\tau_{xm}\widetilde W(m, Y)\tau_{mx} .
\]
The pair $(y, x)$ has the midpoint $m$ and the increment $-Y$, and the
transports along one geodesic compose. By \eqref{e:stab-anti-odd}, we
have $\widetilde W(m, -Y) = -\widetilde W(m, Y)$, where $Y$ is the full
tangent increment, and the reversal changes the sign of its even part
$Y_0$ and of its odd part. We expand $\widetilde W$ in the normalized odd
tangent increments. A term of even degree in these increments is then
odd in $Y_0$, and a term of odd degree is even in $Y_0$.

We next bound the size of these terms. The norm $\| \cdot \|_{\rm f}$ is
invariant under conjugation by the transports, since they commute with
$\mathbf N$. By \zcref{l:stab-words}, $h^{-2}L_\pm$ is a sum of odd and
compact charges, with coefficients that are bounded, with bounded
covariant derivatives, times a polynomial in $Y$. By
\zcref{l:stab-moment}, $\Pi_x$ is an operator $\mathbf M[c]$ whose
amplitude carries the tangent Gaussian of the link, which absorbs these
polynomials. The single-charge bounds at the end of
\zcref{l:tube-word}, which part (iv) of \zcref{l:tube-amplitude} extends
from $\mathbf M$ to $\mathbf M[c]$, give
$\|h^4\mathfrak q_a\mathbf M[c]\|_{\rm f} \le Ch^2$ and
$\|h^4\mathfrak j_a\mathbf M[c]\|_{\rm f} \le C(rh + h^2)$, and the adjoint
version bounds the products with the charge on the right. Since
$\widetilde\Pi$ does not depend on $m$, by \zcref{l:stab-frame}, the same
bounds hold for the covariant derivative along the geodesic. Since
$\widetilde W$ is a sum of such products of a charge with $\Pi_x$, with
the factor $h^2$ of $L_\pm$, every coefficient of its expansion, and its
covariant derivative, has norm $\| \cdot \|_{\rm f}$ at most
$Ae^{-c|Y_0|^2}$, with
\[
 A = Ch^{-2}(rh + h^2) = C(r/h + 1) .
\]

Finally, we integrate. For a term of even degree, which is odd in $Y_0$,
the full-pairing part of the finite odd Gaussian computation is a
scalar on $\Lambda_T$, and its coefficient remains odd in $Y_0$.
\zcref[S]{c:stab-parity}, applied in the norm $\| \cdot \|_{\rm f}$,
bounds its marginal by $CAh^2$. The remaining even-degree terms are
$O(Ah^4)$: every non-full pairing leaves at least two factors of size
$h^2$, and the odd heat differs from the identity by $O(h^4)$.
A term of odd degree contains an odd number of
normalized odd tangent increments. As in the proof of
\zcref{l:stab-words}, its integration over the odd tangent coordinates is
the computation of \zcref{l:tube-odd-gaussian} with $\kappa_{\rm o} = h^2$,
and it gives an extra factor $h^2$. The marginal of such a term is again
bounded by $CAh^2$. Since $Ah^2 = C(rh + h^2)$, we obtain \eqref{e:stab-anti-marg}.
Odd midpoint coordinates are retained as bounded midpoint
multiplications throughout this computation; the precise finite
operator rules, including their covariance and derivative bounds, are
given in \zcref{l:stab-body-parity} below.
\end{proof}

The proof of \eqref{e:stab-anti-marg} also shows that the marginal of
the first variation of a weight or of the source factor across a link,
which is antisymmetric under the reversal and carries the factor $h^2$,
is of order $\delta_W$.

\section{The uncharged part}\label{s:stab-uncharged}

\begin{lemma}\label{l:stab-schur}
Let $a(U_m, V; Y)$ be a normal amplitude in the unscaled midpoint and the
normalized increment, as in \zcref{l:stab-moment}, with
$\|a(U_m, V; Y)\| \le e_0(1 + |V| + |Y|)^l$ on the tube. After the
integration over the odd normal variables, the operator with the kernel
$k_z\,a$ has norm at most $Ce_0(1 + |Y|)^l$ on $\mathcal H_{\rm nor}$, and
so does its adjoint. With the tangent Gaussian included, the bound is
$Ce_0(1 + |Y|)^le^{-c|Y|^2}$.
\end{lemma}

\begin{proof}
By \zcref{l:tube-odd-gaussian} with $\kappa_{\rm o} = h$, every word of fixed length
in the normalized odd increments acting on the odd Mehler factor is a
bounded matrix, and the odd midpoint variables carry their factor $h$.
The odd integration thus costs no power of $h$, and we obtain an operator $\mathbf M[c]$
with $\|c(U_m, V; Y)\| \le Ce_0(1 + |V| + |Y|)^l$ at fixed $Y$. By part (i)
of \zcref{l:tube-amplitude}, the norm of this operator and that of its
adjoint are bounded by $Ce_0(1 + |Y|)^l$. The anharmonic normal multipliers in $w_{\rm out}$ and
$w_{\rm in}$ are bounded on the tube.
\end{proof}

\begin{lemma}\label{l:stab-body-parity}
Consider a scalar midpoint superkernel of the kind in
\zcref{l:stab-frame}, with its complete normal Mehler factor, and factor
out its body Gaussian at scale $h^2$. Suppose that its amplitude and
the finitely many derivatives used below, including two midpoint
covariant derivatives, have polynomial Gaussian envelopes bounded by
$A$. The same hypothesis may be imposed in the
fast-block norm $\|\cdot\|_{\rm f}$ when normal charges are present and
their bounds have already been applied. Suppose that full link reversal
has sign $\sigma\in\{1,-1\}$. After the normal and odd tangent
integrations, the operator-valued body kernel has a decomposition
\begin{equation}\label{e:stab-body-parity}
 \begin{gathered}
 R=R^{(0)}+R^{(1)}+R^{(2)},\\
 R^{(j)}(y,x)=\sigma(-1)^j\tau_{yx}R^{(j)}(x,y)\tau_{xy}
 \quad(j=0,1),
 \end{gathered}
\end{equation}
where, for a slightly widened body Gaussian
$w_h(x,y)=\delta_W^{-n_b/2}e^{-c d(x,y)^2/\delta_W}$,
\begin{equation}\label{e:stab-body-parity-bounds}
 \|R^{(j)}(x,y)\|\le CAh^{2j}w_h(x,y)\quad(j=0,1,2).
\end{equation}
The corresponding midpoint amplitudes have the same bounds after up to
two covariant derivatives in $m$ in the direction $Y_0$, with $Y_0$ parallel.
Here and below the constants may depend on the fixed degree metric
$\omega$. In particular, when $\sigma=1$,
\begin{equation}\label{e:stab-body-odd-marg}
 \sup_x\Bigl\|\int R^{(1)}(x,y)\dd\mu(y)\Bigr\|\le CAh^4 .
\end{equation}
\end{lemma}

\begin{proof}
Use body midpoint frames, transporting the two endpoint odd tangent
coordinates to $m$. Denote their odd midpoint by $\vartheta$ and their
difference divided by $h^2$ by $\eta$. The change from the full
supermidpoint coordinates to these endpoint coordinates has bounded
scaled coefficients. Indeed, if $\Phi(m,\Delta)=(x,y)$ is the analytic
midpoint map, then $x-y=0$ at $\Delta=0$, and
\[
 \frac{x-y}{h^2}
 =\int_0^1D_\Delta(x-y)(m,t h^2Y)[Y]\dd t .
\]
Together with the endpoint average, this map has an invertible
differential at $h=0$. Its analytic inverse, expanded in the finitely
many odd coordinates, therefore has bounded coefficients with polynomial
increment envelopes. Retain the full finite Berezinian of the endpoint
measure in the kernel coefficients. After removing the Gaussian scale
factors, it too has bounded analytic coefficients and inherits the full
reversal covariance, with the fixed Berezin orientation retained.
For the kernels here this uses the invariant measure $\nu$ and the
even exponential density $j$ of \eqref{e:tube-exp-density}; geodesic
symmetry preserves the endpoint measure.
Nilpotent even coordinate shifts are Taylor
expanded in the kernel coefficients in the fixed endpoint body
coordinates, before applying the kernel to a vector. Equivalently,
each unscaled endpoint difference supplies $h^2$, cancelling the
$h^{-2}$ of a derivative of the normalized body Gaussian. No derivative
of the input, and no negative power of $h$, is introduced by this change.
The change intertwines endpoint interchange with
$(Y_0,\eta)\mapsto(-Y_0,-\eta)$ and fixes $\vartheta$. Normal frame
actions remain in the charged factors of
\eqref{e:stab-degree-one} and \eqref{e:stab-higher-term}; no normal
change of variables or charge is inserted in this coefficient conversion.

Factor out the frozen odd tangent heat $H_F$, whose quadratic generator
and its required coefficient derivatives are $O(h^4)$. Expand the
remaining amplitude in $\vartheta$ and $\eta$. The coefficient of
$\vartheta^J\eta^I$ has reversal parity $\sigma(-1)^{|I|}$ in $Y_0$.
First integrate the full normal Mehler factor, retaining the order of
all coefficient operators. By \zcref{l:stab-schur}, this costs no power
of $h$: an odd normal midpoint carries $h$, and normalized odd normal
increments are treated with $\kappa_{\rm o}=h$ in
\zcref{l:tube-odd-gaussian}. The same applies to normal-amplitude
derivatives, which differentiate bounded unscaled midpoint coefficients,
and to the stated fast-block bounds. Thus the coefficient operators and
their midpoint covariant derivatives have the assumed envelopes.

For the tangent integration, write
$\Delta_IH_F=h^{-2|I|}\operatorname{ad}_{\theta_{i_1}}\cdots
\operatorname{ad}_{\theta_{i_{|I|}}}H_F$, with graded commutators.
The partial-pairing formula of \zcref{l:tube-odd-gaussian}, now with
$\kappa_{\rm o}=h^2$, gives the sharper even-degree assertion
\[
 \Delta_IH_F=
 \begin{cases}
  c_I\Id_{\Lambda_T}+O(h^4),& |I|\text{ even},\\
  O(h^2),& |I|\text{ odd}.
 \end{cases}
\]
For even $|I|$, every non-full pairing leaves at least two linear factors
of size $h^2$, and $H_F-\Id=O(h^4)$; this also covers $I=\emptyset$.
For odd $|I|$, at least one such factor remains. Differentiating the
finite formula preserves these orders. Tangent midpoint coordinates
act by the bounded maps
\[
 J_\theta(X)=\tfrac12\bigl(\theta X+(-1)^{|X|}X\theta\bigr).
\]
In particular, applying the midpoint maps to $c_I\Id$ gives multiplication
by the corresponding midpoint monomial. These maps preserve both error
orders. They act in the graded tensor product with the normal coefficient
operators in their original order; only fixed signs arise, and none
depends on $Y_0$.

Let $R^{(0)}$ consist of the full-pairing terms of even $|I|$, let
$R^{(1)}$ consist of all odd-$|I|$ terms, and put the even-degree
$O(h^4)$ terms in $R^{(2)}$. The moment and midpoint maps are independent
of the sign of $Y_0$ and covariant under $K_0$. The coefficient parities
therefore give the genuine body-kernel identities
\eqref{e:stab-body-parity}, while the Gaussian envelope bounds give
\eqref{e:stab-body-parity-bounds}, including the covariant derivatives.
For $\sigma=1$, the midpoint amplitude of $R^{(1)}$ is odd in $Y_0$ and
has size and derivative $CAh^2$. Applying \zcref{c:stab-parity} proves
\eqref{e:stab-body-odd-marg}.
\end{proof}

We now bound $\mathbf E_0$, which has the kernel
$\mathbf S_h(x)R_0(x, y)\tau_{xy}$ with $R_0 = \Pi_x - \mathbf F_hp_h$. Recall that $w_{\rm out}$ and
$w_{\rm in}$ contain the same half-weights and cutoffs as $\mathbf F_h$,
so that $R_0$ is the difference of two normal operators with the same
outer multipliers. We compare their exponents. By \eqref{e:stab-Pi-x},
$\Pi_x(x, y) = \widetilde\Pi(Y_x)$, and by \zcref{l:stab-chord},
\begin{equation}\label{e:stab-exponent}
\begin{gathered}
 \frac{\zeta}{2h^4}
 = \frac12\Str V^2 + \frac12\Str[Y, R_*]^2 + \mathcal Q_\zeta(U_m; Y) + h^4\mathcal R_h(V, Y; U_m) ,
 \\
 \mathcal Q_\zeta = \Str\bigl([Y, R_*][Y, U_m]\bigr) + \frac12\Str[Y, U_m]^2 ,
\end{gathered}
\end{equation}
where $\mathcal R_h$ retains the full analytic remainder obtained by
squaring the convergent series in \eqref{e:stab-midpoint}; its leading
term is quartic in $(V, Y)$. Write $V_0$ and $Y_0$ for the even increments.
On the local increment domain $|h^2Y_0| < \varrho_0$, with the normal
endpoints in the tube, every Grassmann coefficient of
$\mathcal R_h$, and every fixed derivative of that coefficient in the
even variables, is bounded by a fixed polynomial envelope in $(V_0, Y_0)$,
uniformly for small $h$. Indeed, after the leading quadratic terms are
removed, the convergent series has an overall factor $h^4$; the remaining
analytic functions of $h^2Y_0$ and their derivatives are bounded on this
domain. Finite expansion in the odd variables preserves polynomial
envelopes. The $\cosh$ term in \eqref{e:stab-midpoint} is block diagonal
and the $\sinh$ term is off diagonal, so their cross term has zero
supertrace. The body remainder therefore satisfies the sharper bound
$|\mathcal R_{h,\emptyset}| \le C|Y_0|^2(|V_0|^2 + |Y_0|^2)$.
\begin{enumerate}[label=(\alph*)]
\item The body part of $\mathcal Q_\zeta$ is $O(r|Y|^2)$ on the tube,
 where the body of $U_m$ has norm less than $2r$. Its odd parts come from the
 odd normal midpoint coordinates in $[Y_0, U_m]$, which carry the factor
 $h$, and from $[Y_{\rm odd}, U_{m, \rm body}]$, which carries $r$.
 Differentiating the normalized Gaussian in $\mathcal Q_\zeta$ and using
 \zcref{l:stab-schur}, we find that replacing $\mathcal Q_\zeta$ by zero
 changes the normal operator by at most $C(r + h)$ times a slightly
 widened Gaussian in $Y$. The normalized Gaussians with and without
 $\mathcal Q_\zeta$ have the same integral in $Y$.
\item The odd tangent Gaussian $e^{-\frac12\Str[Y_{\rm odd}, R_*]^2}$ is the
 odd heat over the time $\delta_W$. In the norm $| \cdot |_{2; \omega}$
 of $\Lambda_T$, which is the degree metric of \zcref{s:sigma-weighted},
 odd derivatives cost $\omega^{-1}$, and by \zcref{l:tube-odd-gaussian} with
 $\kappa_{\rm o} = h^2$ this factor differs from the identity of
 $\Lambda_T$ by $O(\delta_W\omega^{-2})$, which gives a scalar term with
 constant $C(\omega)$.
\item The factor $\varpi(U_m + h^2V/2)\varpi(U_m - h^2V/2)\varpi(S)^{-2}$,
 which combines the half-density with the normalization of the tangent
 Gaussian of \zcref{s:tube-operator}, differs from one by
 $O(\delta_W|V|^2)$, since it is even in $V$ and equals one at $V = 0$.
\item The term $h^4\mathcal R_h$, the density $j(h^2Y) = 1 + O(\delta_W|Y|^2)$ of the
 measure in midpoint coordinates, and the difference between $p_h$ and
 the Gaussian $(2\pi\delta_W)^{-n_b/2}e^{-d(x, y)^2/(2\delta_W)}$ with
 $d(x, y) = h^2|Y|_{g_{R_*}}$ change the kernel by $\delta_W$ times a
 polynomial envelope against a slightly widened Gaussian in $(V_0, Y_0)$.
 For the remainder in the exponent, decrease $\varrho_0$ if necessary:
 its body bound gives
 $h^4|\mathcal R_{h,\emptyset}| \le C\varrho_0^2(|V_0|^2 + |Y_0|^2)$,
 so the interpolated exponents remain uniformly coercive. The identity
 $e^{-A-B} - e^{-A} = -B\int_0^1e^{-A-tB}\dd t$ and the finite nilpotent
 expansion then give this bound, with the coefficient and derivative
 envelopes just established.
\end{enumerate}
Apply \zcref{l:stab-body-parity} with $\sigma=1$ to the uncharged
superkernel, and subtract the symmetric body kernel $\mathbf F_hp_h$
from its leading part. This gives body operator kernels
\begin{equation}\label{e:stab-R0}
\begin{gathered}
 R_0=R_{\rm ev}+R_{\rm odd}+R_{\rm rem},\\
 R_{\rm ev}(y,x)=\tau_{yx}R_{\rm ev}(x,y)\tau_{xy},\\
 R_{\rm odd}(y,x)=-\tau_{yx}R_{\rm odd}(x,y)\tau_{xy},\\
 \|R_{\rm ev}(x,y)\|\le C(r+\omega^2+h)w_h(x,y),\\
 \|R_{\rm odd}(x,y)\|\le C(r,\omega)h^2w_h(x,y),\\
 \|R_{\rm rem}(x,y)\|\le C(r,\omega)\delta_Ww_h(x,y),\\
 \sup_x\Bigl\|\int R_{\rm odd}(x,y)\dd\mu(y)\Bigr\|
 \le C(r,\omega)\delta_W .
\end{gathered}
\end{equation}
The midpoint covariant derivatives through order two have the same
Gaussian envelopes, by the bounded fixed-order derivatives of the
geometric factors and the smooth cutoffs in the unscaled normal variables,
and by the homogeneous midpoint frames. To see the small coefficient in the
leading even part, items (a), (c), and (d) give $C(r+h)$ before the
endpoint coefficient conversion. Its body is unchanged by that
conversion. In the leading even normal contractions, a new tangent
midpoint soul has even degree at least two, so its multiplication norm
is $O(\omega^2)$. A term with an unscaled odd normal midpoint factor,
or with odd normal parity after contraction, is $O(h)$ by
\zcref{l:stab-moment}. Paired normalized odd normal increments remain
in the bounded even coefficient; no small factor is attributed to such
a pair. Terms with an
unpaired odd tangent increment belong to $R_{\rm odd}$, and the
even-degree moment remainders belong to $R_{\rm rem}$. Fixed positive
powers of $h^2$ from the analytic coefficient conversion are absorbed in
$Ch$ by decreasing $h_0$ after $r$ and $\omega$ are fixed. Thus $C$ in
the leading bound may be chosen independently of these small parameters;
the remaining constants are allowed to depend on $r$ and $\omega$.

We also need the marginal as an operator on all of $\Lambda_T$.
Freeze the tangent midpoint when taking its leading even contractions.
They act by multiplication in the odd midpoint, and the normalized
tangent super-Gaussian has integral $\varpi(S)^{-2}$ times the flat
one, independently of that midpoint. Its leading mass is therefore
$\varpi(S)^{-2}\Id_{\Lambda_T}$, not merely its value on the constant
tangent coefficient. The half-density cancellation in item (c) then
gives $\mathbf F_h$. The variation of an even midpoint amplitude has
first term $h^2\nabla_{Y_0}$, which is odd in $Y_0$ and integrates to
zero when the midpoint is frozen; its second-order Taylor remainder is
$O(h^4)$ with a polynomial Gaussian envelope. For the odd-degree terms,
\eqref{e:stab-body-odd-marg} supplies the same order. The even-degree
moment remainders, the odd heat minus the identity, the density
$j-1$, and item (d) are already $O(\delta_W)$. Applying
\zcref{l:stab-schur} to these errors and using
$\int p_h(x,y)\dd\mu(y)=1$, we obtain
\begin{equation}\label{e:stab-R0-row}
 \Bigl\|\int R_0(x, y)\dd\mu(y)\Bigr\| \le C(r, \omega)\delta_W .
\end{equation}
Subtracting the last two parts of \eqref{e:stab-R0} shows that the
marginal of $R_{\rm ev}$ is also $O(\delta_W)$. The full body operator
kernel $R_0$ need not be symmetric: full superkernel reversal and
ordinary body-kernel reversal differ on the odd-degree moment terms.

\begin{lemma}\label{l:stab-uncharged}
Let $h$ be small enough, depending on $r$ and $\omega$. Then for all $f$ and
$g$ in $\mathcal H^{\rm tube}_0$,
\begin{multline*}
 |\langle g, \mathbf E_0f\rangle|
 \le C(r+\omega^2+h)\|D_{\rm body, L}^{1/2}g\|\|D_{\rm body, R}^{1/2}f\|\\
 +C(r,\omega)\sqrt{\delta_W}\|g\|\|D_{\rm body,R}^{1/2}f\|
 + C(r, \omega)\delta_W\|g\|\|f\| .
\end{multline*}
\end{lemma}

\begin{proof}
We have $\langle g, \mathbf E_0f\rangle = \langle\mathbf S_h^*g, T_0f\rangle$,
where $T_0$ has the kernel $R_0(x,y)\tau_{xy}$. Decompose it by
\eqref{e:stab-R0}. The kernel $R_{\rm ev}$ is genuinely symmetric on
the body, so \eqref{e:stab-dirichlet}, applied after subtracting its
marginal, gives
\begin{multline*}
 |\langle\mathbf S_h^*g,(T_{\rm ev}-R_{{\rm ev},\rm marg})f\rangle|
 \\
 \le C(r+\omega^2+h)
 \|(\Id-\mathbf H_h^2)^{1/2}\mathbf S_h^*g\|
 \|(\Id-\mathbf H_h^2)^{1/2}f\| .
\end{multline*}
For $R_{\rm odd}$ use \eqref{e:stab-dirichlet-one} instead. Its
Gaussian bound in \eqref{e:stab-R0} makes the first factor there at
most $C(r,\omega)h^2\|\mathbf S_h^*g\|$, while
\zcref{l:stab-energy} bounds the second by
$C\|(\Id-\mathbf H_h^2)^{1/2}f\|$. Its marginal is
$O(\delta_W)$ by \eqref{e:stab-R0}. The remainder has operator norm
$C(r,\omega)\delta_W$ by Schur's test, and the even marginal has the
same bound by \eqref{e:stab-R0-row} and the paragraph following it.
Finally,
$\mathbf S_h(\Id - \mathbf H_h^2)\mathbf S_h^* \le D_{\rm body, L}$ and
$\Id - \mathbf H_h^2 \le D_{\rm body, R}$, while
$\|\mathbf S_h^*g\|\le\|g\|$ and $h^2=\sqrt{\delta_W}$.
These observations give the stated three terms.
\end{proof}

\section{Holonomy, charged words, the frozen normal transfer and the source}
\label{s:stab-words}

\subsection{Holonomy}

We now compare the body heat $\mathbf H_h$ with the operator with kernel
$p_h(x, y)\tau_{xy}$, which uses the geodesic transport. Recall that $p_h$
is the scalar heat kernel of $e^{\delta_W\Delta/2}$ on $|\mathcal M|$. Let $(X_t)$ be a
Brownian motion on $|\mathcal M|$ with generator $\frac12\Delta$, started at
$x$, and let $/\!/_t$ be the stochastic parallel transport of $\mathcal E$
along $X$, from the fiber at $x$ to the fiber at $X_t$. On each summand
of $\mathcal E$ of finite rank, $\Delta_\nabla$ is essentially self-adjoint,
as noted in \zcref{s:stab-main}, and the Feynman--Kac--It\^o formula for
the Bochner Laplacian \cite{guneysu2017covariant} gives
\begin{equation}\label{e:stab-fki}
 (\mathbf H_hf)(x) = \E_x\bigl[/\!/_{\delta_W}^{-1}f(X_{\delta_W})\bigr] .
\end{equation}
The law of $X_{\delta_W}$ has the density $p_h(x, \cdot)$, and the operator
with kernel $p_h(x, y)\tau_{xy}$ acts by $f \mapsto \E_x[\tau_{xX_{\delta_W}}f(X_{\delta_W})]$,
up to the Gaussian-small part of the kernel with $d(x, y) \ge \varrho_0$.
We define the holonomy
\[
 \gamma_x = /\!/_{\delta_W}^{-1}\tau_{X_{\delta_W}x} \in K_0 ,
\]
of the loop that goes from $x$ to $X_{\delta_W}$ along the geodesic and
returns along the Brownian path. Then
\begin{equation}\label{e:stab-hol-formula}
 (\mathbf E_{\rm hol}f)(x) = -\mathbf S_h(x)\mathbf F_h\,\E_x\bigl[(\pi(\gamma_x) - \Id)\tau_{xX_{\delta_W}}f(X_{\delta_W})\bigr]
\end{equation}
up to a Gaussian-small error.

\begin{lemma}\label{l:stab-holonomy}
Let $\tau_x$ be the exit time of $X$ from the ball $B(x, \varrho_0/2)$, and
let $| \cdot |$ be the norm in a fixed faithful unitary representation of
$K_0$. For every $j \ge 1$ there exists $C_j$, and there exist $C, c > 0$,
such that for all $x$ and $0 < t \le 1$,
\[
 \E_x\bigl[|\gamma_x(t) - \Id|^j ; \tau_x > t\bigr] \le C_jt^j ,
 \qquad
 \Prob_x(\tau_x \le t) \le Ce^{-c/t} ,
\]
where $\gamma_x(t)$ is the holonomy defined above with $\delta_W$ replaced by
$t$.
\end{lemma}

\begin{proof}
On $B(x, \varrho_0)$ we use the radial gauge: the frame of the principal
$K_0$-bundle obtained by parallel transport along the geodesics from
$x$. By homogeneity, it is uniform in $x$. The connection form $A$ of this
frame, with values in $\mathfrak k_0$, satisfies $A_x = 0$ and $|A(z)| \le Cd(x, z)$,
with all derivatives bounded. Since the transport along radial geodesics
is trivial in this gauge, $\gamma_x(t) = g_t^{-1}$, where $g_t$ solves the
Stratonovich equation $\dd g = -A(X)\circ\dd X\,g$ with $g_0 = \Id$.

In normal coordinates at $x$, we have
$\dd X^i = \sigma^i_a(X)\dd\beta^a + \frac12b^i(X)\dd s$, with $\sigma$ and $b$
bounded uniformly in $x$, where $\beta$ is a Brownian motion in
$\R^{n_b}$. In It\^o form,
\[
 g_t - \Id = -\int_0^tA_i\sigma^i_a(X_s)g_s\dd\beta^a_s + \int_0^t\widetilde B(X_s)g_s\dd s ,
\]
with $|\widetilde B| \le C$ on the ball, since $A$, $\partial A$, and $\sigma$
are bounded there and $|g_s| = 1$. By the
Burkholder--Davis--Gundy inequality,
\[
 \E_x\sup_{s \le t \wedge \tau_x}\Bigl|\int_0^sA\sigma g\dd\beta\Bigr|^j
 \le C_j\E_x\Bigl(\int_0^{t \wedge \tau_x}|A(X_s)|^2\dd s\Bigr)^{j/2}
 \le C_jt^{j/2}\E_x\sup_{s \le t \wedge \tau_x}d(x, X_s)^j
 \le C_jt^j ,
\]
where the last step is the same inequality for the coordinate
martingale. The drift term is bounded by $Ct$. The exit bound follows from
the exponential martingale inequality for the coordinate martingale,
whose quadratic variation grows at a bounded rate.
\end{proof}

We now bound $\mathbf E_{\rm hol}$ through \eqref{e:stab-hol-formula}.

\begin{lemma}\label{l:stab-hol}
For all $f$ and $g$ in $\mathcal H^{\rm tube}_0$,
\begin{equation}\label{e:stab-hol}
 |\langle g, \mathbf E_{\rm hol}f\rangle|
 \le C(r + h)\sqrt{\delta_W}\,\|g\|\|D_{\rm nor}^{1/2}f\| + C\delta_W\|g\|\|f\| .
\end{equation}
In particular, $\mathbf E_{\rm hol}$ satisfies the four-term bound with
parameters $0$ and $C$.
\end{lemma}

\begin{proof}
We first consider the event
\[
 \mathcal A_x = \{\tau_x > \delta_W, \ |\gamma_x - \Id| \le 1/2\} .
\]
On $\mathcal A_x$, we set $\mathfrak e = \log\gamma_x \in \mathfrak k_0$, so that
$|\mathfrak e| \le 2|\gamma_x - \Id|$ and
\[
 \pi(\gamma_x) - \Id = \int_0^1\pi(e^{s\mathfrak e})\,\mathrm d\pi(\mathfrak e)\dd s ,
 \qquad
 \mathrm d\pi(\mathfrak e) = \sum_a\mathfrak e^a(\mathfrak j_a \otimes \Id + \Id \otimes m_a) ,
\]
where the $m_a$ are bounded matrices on $\Lambda_T$. The operator
$\pi(e^{s\mathfrak e})$ is unitary and commutes with $\mathbf F_h$ and with $\mathbf N$,
and $\mathfrak j_a\mathbf P_0 = 0$. By part (iv) of \zcref{l:tube-amplitude},
in which the cutoff bounds the coordinate factor of a compact charge by
$r/h$, we have
\[
 \|\mathbf F_h\mathfrak j_aD_{\rm nor}^{-1/2}\mathbf P_0^\perp\| \le C(r/h + 1)h^{-1} .
\]
Therefore, on $\mathcal A_x$ and for every vector $u$ in the fiber at $x$,
\[
 \bigl\|\mathbf F_h(\pi(\gamma_x) - \Id)u\bigr\|
 \le C|\gamma_x - \Id|\bigl((r/h + 1)h^{-1}\|D_{\rm nor}^{1/2}u\| + \|u\|\bigr) ,
\]
where the second term comes from the matrices $m_a$ on $\Lambda_T$. On the
complementary event, we use $\|\pi(\gamma_x) - \Id\| \le 2$. By
\zcref{l:stab-holonomy} with $j = 2$ and Chebyshev's inequality, this
event has probability at most $C\delta_W^2 + Ce^{-c/\delta_W}$, and
\zcref{l:stab-holonomy} with $j = 2$ also gives
\[
 \E_x\bigl[|\gamma_x - \Id|^2 ; \tau_x > \delta_W\bigr] \le C\delta_W^2 .
\]

We insert these bounds into \eqref{e:stab-hol-formula} with
$u = \tau_{xX_{\delta_W}}f(X_{\delta_W})$, and we apply the Cauchy--Schwarz
inequality in $\E_x \otimes \dd\mu(x)$. The invariance of $\mu$ for $X$,
\[
 \int\E_x\varphi(X_{\delta_W})\dd\mu(x) = \int\varphi\dd\mu
 \qquad \text{for all measurable } \varphi \ge 0 ,
\]
and the fact that the transports commute with $D_{\rm nor}$ then give
\[
 |\langle g, \mathbf E_{\rm hol}f\rangle|
 \le C\delta_W(r/h + 1)h^{-1}\|g\|\|D_{\rm nor}^{1/2}f\| + C\delta_W\|g\|\|f\| + C\delta_W\|g\|\|f\| ,
\]
where the last term comes from the complementary event, on which we take
the square root of its probability in the Cauchy--Schwarz inequality. Since
$\delta_W(r/h + 1)h^{-1} = \sqrt{\delta_W}(r + h)$, this proves
\eqref{e:stab-hol}. The last assertion follows from
$D_{\rm nor} \le 4D_R$, which is \eqref{e:stab-product-defects}, and from
$r + h \le 2$.
\end{proof}

\subsection{The degree-one part}

\begin{lemma}\label{l:stab-degree-one}
The operator $\mathbf E_1$ satisfies the four-term bound with parameters
$C(r + h)$ and $C$.
\end{lemma}

\begin{proof}
We have $\mathbf E_1 = \mathbf S_hX$, where $X$ is the degree-one part, the
operator with the kernel \eqref{e:stab-degree-one} on $d(x, y) < \varrho_0$.
Since $\mathbf S_h$ is a function on $|\mathcal M|$ with $|\mathbf S_h| \le 1$,
it commutes with $D_{\rm nor}$ and $\mathbf P_0$, and
$\|D_{\rm nor}^{1/2}\mathbf S_h^*g\| \le \|D_{\rm nor}^{1/2}g\|$. We verify the
hypotheses of \zcref{l:stab-blocks} for $\mathbf E_1$, and to this end we
bound $\langle g', Xf\rangle$ for a vector $g'$ in the place of
$\mathbf S_h^*g$. Throughout, $w(x, y) = C\delta_W^{-n_b/2}e^{-c\,d(x, y)^2/\delta_W}$
denotes a slightly widened body Gaussian. It absorbs the polynomials in
$Y$, and $\int w(x, y)\dd\mu(y)$ and $\int w(x, y)\dd\mu(x)$ are bounded.

We begin with the fast block of the commutator part
$X^{\rm c} = \frac12[\Pi_x, L_-^{\rm out} + L_+]\tau_{xy}$ of
\eqref{e:stab-degree-one}. \zcref[S]{l:stab-words} shows that
$h^{-2}(L_-^{\rm out} + L_+)$ is a sum of charges, with coefficients bounded by a polynomial in $Y$.
The remark after \zcref{l:stab-moment} shows that the commutator of a
charge with $\Pi_x$ is $h$ times a sum of operators $\mathbf M[c']$ with at most
one letter on either side. By part (iv) of \zcref{l:tube-amplitude} with
$s \le 1$, and by its adjoint for a letter on the right, each of these
operators has norm $\| \cdot \|_{\rm f}$ at most $Ch^{-2}$, where
$\| \cdot \|_{\rm f}$ is the norm of \zcref{s:stab-parity}; here we used that
$D_+$ and $D_{\rm nor}$ are comparable on the range of $\mathbf P_0^\perp$. The
kernel of the fast block of $X^{\rm c}$ has norm $\| \cdot \|_{\rm f}$ at
most $Ch^2h \cdot h^{-2}w(x, y) = Ch\,w(x, y)$. Since the transports
commute with $D_{\rm nor}$, the Cauchy--Schwarz inequality implies
\[
 |\langle g', \mathbf P_0^\perp X^{\rm c}\mathbf P_0^\perp f\rangle|
 \le Ch\|D_{\rm nor}^{1/2}g'\|\|D_{\rm nor}^{1/2}f\| .
\]

Next, we treat the fast block of the anticommutator part $W^{\rm a}$, with
the one-sided form \eqref{e:stab-dirichlet-one} of the energy, applied to
$R(x, y) = \mathbf P_0^\perp W^{\rm a}(x, y)\mathbf P_0^\perp$, whose marginal is
$\mathbf P_0^\perp W^{\rm a}_{\rm marg}\mathbf P_0^\perp$. Using part (iv) of
\zcref{l:tube-amplitude} with one inverse half-defect, we find
\[
 \|W^{\rm a}(x, y)^*\mathbf P_0^\perp u\| \le C(r + h)w(x, y)\|D_{\rm nor}^{1/2}u\|
\]
for vectors $u$ in the fiber at $x$. Indeed, for an odd charge, part (iv) with
$s = 1$ gives the factor $h^2h^{-1} = h$, and for a compact charge the
coordinate factor, cut off at $r/h$, and one derivative give
$h^2(r/h)h^{-1} = r$.

With $c' = c/2$ in \eqref{e:stab-dirichlet-one},
where $c$ is the constant in $w$, the first factor there is therefore at
most $C(r + h)\|D_{\rm nor}^{1/2}g'\|$. Since $\mathbf P_0^\perp$ commutes with
$\mathbf H_h$, \eqref{e:stab-energy} implies that the second factor
satisfies
$\mathfrak D_{c'}(\mathbf P_0^\perp f)^{1/2} \le C\|(\Id - \mathbf H_h^2)^{1/2}f\|$.
We obtain
\[
 |\langle g', \mathbf P_0^\perp(W^{\rm a} - W^{\rm a}_{\rm marg})\mathbf P_0^\perp f\rangle|
 \le C(r + h)\|D_{\rm nor}^{1/2}g'\|\|(\Id - \mathbf H_h^2)^{1/2}f\| .
\]
By \eqref{e:stab-anti-marg} of \zcref{l:stab-degree-one-parity}, the
marginal satisfies
\[
 |\langle g', \mathbf P_0^\perp W^{\rm a}_{\rm marg}\mathbf P_0^\perp f\rangle|
 \le C(rh + h^2)\|D_{\rm nor}^{1/2}g'\|\|D_{\rm nor}^{1/2}f\| .
\]
We add the three bounds, take $g' = \mathbf S_h^*g$, and use
$\Id - \mathbf H_h^2 \le D_{\rm body, R}$. The fast block of $\mathbf E_1$
then satisfies the hypothesis of \zcref{l:stab-blocks} with
$b_0 = C(r + h)$ and $b = 0$.

It remains to bound the vacuum blocks. The degree-one part has the kernel
$\Pi_x\tau_{xy}L_- - L_+\Pi_x\tau_{xy}$, the left side of
\eqref{e:stab-degree-one}. The
charges commute with $\mathbf P_0$ and annihilate $\Omega_0$, so that
$\mathbf P_0L_\pm = L_\pm\mathbf P_0 = 0$. Hence the vacuum scalar of $X$
vanishes, and its vacuum row has the kernel
$\mathbf P_0(\Pi_x - c_\Pi)\tau_{xy}L_-$, where $c_\Pi$ is the scalar of the
vacuum row of $\Pi_x$ given by \zcref{l:stab-moment}. That lemma also shows
that $\mathbf P_0(\Pi_x - c_\Pi)$ is $O(h)$ in every graph norm. Since $h^{-2}L_-$ is
a sum of charges, which are bounded relative to $\mathbf N + 1$, the norm of
this kernel is bounded by $Ch^3w(x, y)$. The vacuum column is bounded in the same
way, and Schur's test gives
$\|\mathbf P_0X\mathbf P_0^\perp\| + \|\mathbf P_0^\perp X\mathbf P_0\| \le Ch^3$. The same bounds
hold for $\mathbf E_1 = \mathbf S_hX$, and \zcref{l:stab-blocks} with $b_1 = C$
and $b_2 = 0$ proves the lemma.
\end{proof}

\subsection{Higher words}

\begin{lemma}\label{l:stab-higher}
The operator $\mathbf E_{\ge 2}$ satisfies the four-term bound with
parameters $Cr^2 + C(r)h$ and $C$.
\end{lemma}

\begin{proof}
We have $\mathbf E_{\ge 2} = \mathbf S_hX$, where $X$ is the sum of the higher
words. As in the proof of \zcref{l:stab-degree-one}, we bound
$\langle g', Xf\rangle$ for a vector $g'$ in the place of $\mathbf S_h^*g$, and
$w(x, y)$ denotes the widened body Gaussian of that proof.

We first write out the terms. By the expansion of the kernel of $A_h$
after \eqref{e:stab-Pi-x}, the kernel of $X$ on $d(x, y) < \varrho_0$ is
the sum, over $0 \le n_1, n_2 \le D$ with $n = n_1 + n_2 \ge 2$, of
\begin{equation}\label{e:stab-higher-term}
 \frac{(-1)^{n_1}}{n_1!\,n_2!}L_+^{n_1}\,\Pi_x(x, y)\,\tau_{xy}L_-^{n_2}
 = \frac{(-1)^{n_1}}{n_1!\,n_2!}L_+^{n_1}\,\Pi_x(x, y)\,(L_-^{\rm out})^{n_2}\tau_{xy} .
\end{equation}
The transported charges are again charges, since the transport acts on
the normal variables through $K_0$. Then \zcref{l:stab-words} shows that
$h^{-2n}L_+^{n_1}(L_-^{\rm out})^{n_2}$ is a finite sum of products
$\mathbf w_+\mathbf w_-$, with coefficients bounded by polynomials in $Y$,
where $\mathbf w_+$ is a word of degree $n_1$ and $\mathbf w_-$ a word of
degree $n_2$. The number of terms depends only on $k$, and we fix one of
them. We let $a$ and $b$ denote the numbers of odd and compact charges in
$\mathbf w_+\mathbf w_-$, so that $a + b = n$.

Next, we bound the vacuum blocks. The charges commute with $\mathbf P_0$ and
annihilate $\Omega_0$, so that $\mathbf P_0\mathbf w = \mathbf w\mathbf P_0 = 0$ for every
word $\mathbf w$ of positive degree. All vacuum blocks of the term thus
vanish if $n_1 \ge 1$ and $n_2 \ge 1$. If $n_2 = 0$, its vacuum row
and vacuum scalar vanish, and its vacuum column has the kernel
$h^{2n}\mathbf w_+(\Pi_x - c_\Pi')\mathbf P_0\tau_{xy}$ times a coefficient, where
$c_\Pi'$ is the scalar of the vacuum column of $\Pi_x$ given by
\zcref{l:stab-moment}. That lemma also shows that $(\Pi_x - c_\Pi')\Omega_0$ is $O(h)$ in
every graph norm, and a word of degree $n$ is bounded relative to
$(\mathbf N + 1)^n$. The norm of this kernel is therefore bounded by
$Ch^{2n + 1}w(x, y) \le Ch^5w(x, y)$. The case $n_1 = 0$ is symmetric. Schur's test gives \eqref{e:stab-blocks} with $b_1 = Ch^2$ and
$b_2 = 0$.

We now turn to the fast block, in the norm $\| \cdot \|_{\rm f}$ of
\zcref{s:stab-parity}. We move the charges of $\mathbf w_-$ to the left of
$\Pi_x$. Writing $\mathbf w_- = \mathfrak c_1\cdots\mathfrak c_{n_2}$ with charges
$\mathfrak c_i$, we have
\begin{equation}\label{e:stab-higher-move}
 \mathbf w_+\Pi_x\mathbf w_-
 = \mathbf w_+\mathbf w_-\Pi_x
 + \sum_{i = 1}^{n_2} \pm \,\mathbf w_+\mathfrak c_1\cdots\mathfrak c_{i - 1}\,[\Pi_x, \mathfrak c_i]\,\mathfrak c_{i + 1}\cdots\mathfrak c_{n_2} ,
\end{equation}
with graded commutators. Recall from \zcref{l:stab-moment} that $\Pi_x$ is an operator
$\mathbf M[c]$ between the invariant cutoffs contained in $w_{\rm out}$ and
$w_{\rm in}$, which commute with the charges, and the tangent Gaussian in
its amplitude absorbs the polynomials in $Y$. For the first term of
\eqref{e:stab-higher-move}, \zcref{l:tube-word}, which part (iv) of
\zcref{l:tube-amplitude} extends to $\mathbf M[c]$ on the range of
$\mathbf P_0^\perp$, gives
\[
 \|h^{2n}\mathbf w_+\mathbf w_-\Pi_x\|_{\rm f} \le \bigl(Ch^ar^b + C(r)h\bigr)w(x, y) \le \bigl(Cr^2 + C(r)h\bigr)w(x, y) ,
\]
where we used $h \le r \le 1$ and $a + b \ge 2$ in the second
inequality.

For the other terms of \eqref{e:stab-higher-move}, we count the letters.
The word $\mathbf w_+\mathbf w_-$ is a sum of products of at most $a + 2b$
letters, with fixed matrices as coefficients. The commutator
$[\Pi_x, \mathfrak c_i]$ is $h$ times a sum of operators $\mathbf M[c']$ with
at most one letter. For the terms of $\mathfrak c_i$ that contain letters,
this follows from the remark after \zcref{l:stab-moment} and from
\eqref{e:tube-compact-commutator}. For a finite matrix $F$, it follows from
$[F, \mathbf M[c]] = h\mathbf M[[F, c^{\rm rem}]]$, which holds by
\zcref{l:stab-moment}. Replacing $\mathfrak c_i$ by its commutator with
$\Pi_x$ therefore produces the factor $h$ and does not increase the
number of letters.

We then move the remaining charges and letters to the left
of the amplitude operator, one at a time. By part (ii) of
\zcref{l:tube-amplitude} and by \eqref{e:tube-odd-commutator} and
\eqref{e:tube-compact-commutator}, each such move produces commutators
that either carry a factor $h$ and remove a letter or keep the number of
letters. Every resulting term is $h^{2n + 1}$ times an oscillator
polynomial of degree $s \le a + 2b$ applied to an operator $\mathbf M[c'']$,
and part (iv) of \zcref{l:tube-amplitude} bounds it in the norm
$\| \cdot \|_{\rm f}$ by
\[
 Ch^{2n + 1}h^{-\max(2, s)}w(x, y) \le Ch^{a + 1}w(x, y) \le Ch\,w(x, y) ,
\]
since $2n - (a + 2b) = a$.

Combining the bounds for the fast block and using the Cauchy--Schwarz
inequality as in the proof of \zcref{l:stab-degree-one}, we obtain
\[
 |\langle g', \mathbf P_0^\perp X\mathbf P_0^\perp f\rangle|
 \le \bigl(Cr^2 + C(r)h\bigr)\|D_{\rm nor}^{1/2}g'\|\|D_{\rm nor}^{1/2}f\| .
\]
With $g' = \mathbf S_h^*g$, this is the hypothesis of \zcref{l:stab-blocks}
for $\mathbf E_{\ge 2}$ with $b_0 = Cr^2 + C(r)h$ and $b = 0$, and the lemma
follows from \zcref{l:stab-blocks}.
\end{proof}

\subsection{The frozen normal transfer}

\begin{lemma}\label{l:stab-nor}
The operator $\mathbf E_{\rm nor}$ satisfies the four-term bound with
parameters $Cr + C(r)h$ and $C(r)$.
\end{lemma}

\begin{proof}
By \zcref{l:tube-powers} with $m = 0$, $\mathbf F_h - \mathbf M^\chi$
satisfies \eqref{e:tube-four-term} relative to $\mathbf M^\chi$, with the
defects $\bar D_L$ and $\bar D_R$, the parameter $\delta_0 = \delta_W$, the
bilateral coefficient $Cr + C(r)h$ and $A_1 = C(r)$, including the
nilpotent terms of the invariant cutoff. This is a bound on the normal
factor. It extends to the operator $(\mathbf F_h - \mathbf M^\chi) \otimes \Id$,
which acts on each fiber, with $\bar D_L \otimes \Id$ and
$\bar D_R \otimes \Id$ in place of $\bar D_L$ and $\bar D_R$. To see this,
we apply the bound at each point of $|\mathcal M|$ to the components of
$f$ and $g$ in an orthonormal basis of $\Lambda_T$, and we sum with the
Cauchy--Schwarz inequality. Let $C_{\rm body} = \mathbf S_h\mathbf H_h$
denote the body factor of $C_h$, a contraction that commutes with the
normal operators. Then
\[
\begin{gathered}
 \langle g, \mathbf E_{\rm nor}f\rangle
 = \bigl\langle(\Id \otimes C_{\rm body}^*)g, \bigl((\mathbf F_h - \mathbf M^\chi) \otimes \Id\bigr)f\bigr\rangle ,
 \\
 \|(\bar D_L \otimes \Id)^{1/2}(\Id \otimes C_{\rm body}^*)g\| \le \|(\bar D_L \otimes \Id)^{1/2}g\| .
\end{gathered}
\]
Moreover,
$(\mathbf M^\chi)^*\mathbf M^\chi \otimes \mathbf H_h|\mathbf S_h|^2\mathbf H_h
\le (\mathbf M^\chi)^*\mathbf M^\chi \otimes \Id$ gives $\bar D_R \otimes \Id \le D_R$,
since these positive operators commute, and likewise
$\bar D_L \otimes \Id \le D_L$. Inserting these bounds into the four-term
bound for $(\mathbf F_h - \mathbf M^\chi) \otimes \Id$ proves the lemma.
\end{proof}

\subsection{The source}

Let $s_\Gamma^{\rm BB}$ and $s_\Gamma^{\rm FF}$ denote the bosonic and the
fermionic part of the source factor. Since $\Gamma$ is block diagonal,
\eqref{e:hist-normalized} gives, at a point $S$ of the tube,
\begin{equation}\label{e:stab-src-parts}
 s_\Gamma = s_\Gamma^{\rm BB}s_\Gamma^{\rm FF} ,
 \qquad
 s_\Gamma^{\rm BB}(S) = e^{-\iu\eta\Tr(S^{\rm BB}\Gamma_{BB})} ,
 \qquad
 s_\Gamma^{\rm FF}(S) = e^{\iu\eta\Tr(S^{\rm FF}\Gamma_{FF})} .
\end{equation}
We let $D_S = \Id - |\mathbf S_h|^2$ denote the defect of the frozen source
kick. It is the multiplication by a function on $|\mathcal M|$, and
\eqref{e:stab-kick} gives $D_S \ge 1 - e^{-2c\delta_Wv}$, where $c$ is the
constant of \eqref{e:stab-kick}. The soul of the BB block in the odd
tangent coordinates contributes the term $\omega^2$ to the bilateral
parameter in the next lemma. For this reason $\omega$ must be small in
\zcref{t:stab-main}, as in the continuum model, where the soul of the
potential is bounded in \eqref{e:sigma-potential-bounds}.

\begin{lemma}\label{l:stab-src}
There exists $C_1$ such that the following holds if
$C_1(r + \omega^2) \le c/4$, where $c$ is the constant of
\eqref{e:stab-kick}. For $h$ small enough, depending on $r$ and $\omega$,
the operator $\mathbf E_{\rm src}$ satisfies the four-term bound with
parameters $C(r + \omega^2) + C(r, \omega)h$ and $C(r, \omega)$.
\end{lemma}

\begin{proof}
We first prove that, on the tube and in the operator norm on the fiber,
\begin{equation}\label{e:stab-src-multiplier}
 \bigl\|c_\Gamma^{-1}s_\Gamma^{\rm BB} - \mathbf S_h\bigr\|
 \le C_1(r + \omega^2 + h)\,\delta_Wv\,e^{-c\delta_Wv/2} .
\end{equation}
Let $S = R(x, U)$ be a point of the tube. As in \zcref{d:sigma-target} and
the proof of \zcref{l:sigma-multipliers}, we write the frame as
$T(x) = ge^{\Theta}$, where $g = \diag(g_{\rm B} \,|\, g_{\rm F})$ is a body
element with $g_{\rm B}$ positive definite and
$\|g_{\rm B}\|\|g_{\rm B}^{-1}\| \le 2v$, and where $\Theta$ is an odd tangent
supermatrix whose entries are the odd tangent coordinates. Then
$S^{\rm BB} = g_{\rm B}\bigl(e^{\Theta}(R_* + U)e^{-\Theta}\bigr)^{\rm BB}g_{\rm B}^{-1}$,
and we split
\begin{equation}\label{e:stab-src-split}
 S^{\rm BB} = \kappa_E\Id - \iu s_EQ_B + \mathcal N_T + \mathcal N_U ,
 \qquad
 \mathcal N_U = g_{\rm B}\bigl(e^{\Theta}Ue^{-\Theta}\bigr)^{\rm BB}g_{\rm B}^{-1} ,
\end{equation}
where $\kappa_E\Id - \iu s_EQ_B$ is the body of the BB block of $R(x, 0)$,
and $\mathcal N_T$ is its soul.

We bound the two parts in turn. Since $g$ is block diagonal and the odd
powers of $\Theta$ have vanishing diagonal blocks, the entries of
$\mathcal N_T$ are polynomials of even degree at least two in the odd
tangent coordinates, with coefficients bounded by
$C\|g_{\rm B}\|\|g_{\rm B}^{-1}\| \le Cv$. Multiplication by $\mathcal N_T$
therefore has norm at most $C\omega^2v$, by \zcref{l:grass-norm}(a) and (d). The body of
$\mathcal N_U$ is $g_{\rm B}U^{\rm BB}g_{\rm B}^{-1}$, and on the tube
\[
 \|g_{\rm B}U^{\rm BB}g_{\rm B}^{-1}\| \le 2v|U^{\rm BB}| \le 4rv .
\]
Every term of its soul contains two
odd tangent coordinates and an even entry of $U$, or one odd tangent
coordinate and one odd entry of $U$. In the standardized coordinates
$U = hZ$, an odd entry of $U$ is $h$ times a bounded operator on
$\mathcal H_{\rm odd}$, and the soul of $\mathcal N_U$ therefore has norm at
most $C(\omega^2r + \omega h)v \le C(\omega^2 + h)v$.

By the definitions of $c_\Gamma$ and $\mathbf S_h$ in \zcref{s:stab-main}, the
body of the BB block of $R(x, 0)$ contributes $c_\Gamma\mathbf S_h$ to
$s_\Gamma^{\rm BB}$. All these terms are even and commute, and we obtain
\[
 c_\Gamma^{-1}s_\Gamma^{\rm BB} = \mathbf S_he^{\psi} ,
 \qquad
 \psi = -\iu\eta\Tr\bigl((\mathcal N_T + \mathcal N_U)\Gamma_{BB}\bigr) .
\]
Using $\eta \le C\delta_W$, $|\Tr A| \le 2k\|A\|$, and $\|\Gamma_{BB}\| \le 2$ on
$\mathcal U_2$, we find from the bounds above that
$\|\psi\| \le C_1(r + \omega^2 + h)\delta_Wv$. Together with
$\|e^{\psi} - \Id\| \le \|\psi\|e^{\|\psi\|}$ and \eqref{e:stab-kick}, this gives
\[
 \bigl\|c_\Gamma^{-1}s_\Gamma^{\rm BB} - \mathbf S_h\bigr\|
 = \|\mathbf S_h(e^{\psi} - \Id)\|
 \le C_1(r + \omega^2 + h)\,\delta_Wv\,e^{(C_1(r + \omega^2 + h) - c)\delta_Wv} .
\]
By the hypothesis of the lemma, and for $h$ so small that
$C_1h \le c/4$, the exponent is at most $-c\delta_Wv/2$, which proves
\eqref{e:stab-src-multiplier}.

Next, we factor the difference through $D_S$. For $y \ge 0$, we have
$ye^{-cy/2} \le C(1 - e^{-2cy})$, since the quotient of the two sides is
continuous on $(0, \infty)$ and tends to $(2c)^{-1}$ as $y \to 0$ and to
zero as $y \to \infty$. Since $D_S \ge 1 - e^{-2c\delta_Wv}$, the bound
\eqref{e:stab-src-multiplier} implies that
\begin{equation}\label{e:stab-src-factor}
 c_\Gamma^{-1}s_\Gamma^{\rm BB} - \mathbf S_h = D_S^{1/2}b_SD_S^{1/2} ,
 \qquad
 b_S = D_S^{-1}\bigl(c_\Gamma^{-1}s_\Gamma^{\rm BB} - \mathbf S_h\bigr) ,
 \qquad
 \|b_S\| \le C(r + \omega^2 + h) ,
\end{equation}
and $b_S$ commutes with $D_S$. The FF block of $S$ is bounded on the tube, with all its
coefficients, since $g_{\rm F}$ is unitary, and therefore
$\|s_\Gamma^{\rm FF} - \Id\| \le C\delta_W$. Using \eqref{e:stab-src-parts},
\eqref{e:stab-src-factor}, and \eqref{e:stab-scalar}, we obtain
\begin{equation}\label{e:stab-src-decomposition}
 s_\Gamma - \mathbf S_h = D_S^{1/2}b_S'D_S^{1/2} + \mathbf S_h\bigl(c_\Gamma s_\Gamma^{\rm FF} - \Id\bigr) ,
 \qquad
 b_S' = c_\Gamma s_\Gamma^{\rm FF}b_S ,
\end{equation}
with $\|b_S'\| \le 2\|b_S\|$ and $\|c_\Gamma s_\Gamma^{\rm FF} - \Id\| \le C\delta_W$
for $h$ small.

We also need a bound for the step without the frozen kick. Recall that
$\mathcal K_h - \mathbf M^\chi \otimes \mathbf H_h$ is the sum of the five
operators $X$ with $\mathbf S_hX \in \{\mathbf E_{\rm nor}, \mathbf E_0, \mathbf E_{\rm hol}, \mathbf E_1, \mathbf E_{\ge 2}\}$.
In the proofs of \zcref{l:stab-uncharged}, \zcref{l:stab-hol},
\zcref{l:stab-degree-one}, \zcref{l:stab-higher}, and \zcref{l:stab-nor},
the vector $g$ enters only through $\mathbf S_h^*g$, or through
$(\Id \otimes C_{\rm body}^*)g$ for $\mathbf E_{\rm nor}$, and only through the norm of
this vector and its norms with $D_{\rm nor}$, $\Id - \mathbf H_h^2$, and
$\bar D_L \otimes \Id$, which are at most its norm. These proofs
therefore apply with this vector replaced by an arbitrary vector of norm
one. Adding the resulting bounds, and using
\eqref{e:stab-product-defects} on the right, we find that for $h$ small
enough, depending on $r$ and $\omega$,
\begin{equation}\label{e:stab-right}
 \bigl\|(\mathcal K_h - \mathbf M^\chi \otimes \mathbf H_h)f\bigr\|
 \le C\|D_R^{1/2}f\| + C(r, \omega)\sqrt{\delta_W}\|f\| .
\end{equation}
In particular, $\|\mathcal K_h\| \le C$.

We now bound $\mathbf E_{\rm src} = (s_\Gamma - \mathbf S_h)\mathcal K_h$. The
second term of \eqref{e:stab-src-decomposition} has norm at most
$C\delta_W$, and together with $\|\mathcal K_h\| \le C$ it contributes a
scalar term $C\delta_W\|g\|\|f\|$. For the first term, we have
\[
 |\langle g, D_S^{1/2}b_S'D_S^{1/2}\mathcal K_hf\rangle|
 \le \|b_S'\|\,\|D_S^{1/2}g\|\,\|D_S^{1/2}\mathcal K_hf\| .
\]
We have $\|D_S^{1/2}g\| \le 2\|D_L^{1/2}g\|$, since $D_S \le D_{\rm body, L}$
and by \eqref{e:stab-product-defects}. The multiplier $D_S^{1/2}$ commutes
with $\mathbf M^\chi$, and $\mathbf H_hD_S\mathbf H_h \le D_{\rm body, R}$. Therefore
\[
 \|D_S^{1/2}(\mathbf M^\chi \otimes \mathbf H_h)f\|
 \le \langle f, \mathbf H_hD_S\mathbf H_hf\rangle^{1/2}
 \le \|D_{\rm body, R}^{1/2}f\|
 \le 2\|D_R^{1/2}f\| ,
\]
and \eqref{e:stab-right} bounds the remaining part of
$\|D_S^{1/2}\mathcal K_hf\|$. Combining these bounds with
\eqref{e:stab-src-factor}, we obtain
\[
 |\langle g, \mathbf E_{\rm src}f\rangle|
 \le C(r + \omega^2 + h)\|D_L^{1/2}g\|\bigl(\|D_R^{1/2}f\| + C(r, \omega)\sqrt{\delta_W}\|f\|\bigr)
 + C\delta_W\|g\|\|f\| ,
\]
which is the four-term bound with the stated parameters.
\end{proof}

\section{Proof of the main theorem}\label{s:stab-proof}

We first treat the weights. Let $q \in \R$, and set
\[
 \Delta_v(x, y) = \log v(x) - \log v(y) ,
\]
which is exactly antisymmetric under the reversal and satisfies
$|\Delta_v(x, y)| \le Cd(x, y)$, since $\log v$ is Lipschitz with bounded
second derivatives. The kernel of $A_{h, q} = v^qA_hv^{-q}$ is
$e^{q\Delta_v(x, y)}$ times the kernel of $A_h$, and we write
\begin{equation}\label{e:stab-weight-split}
 A_{h, q} - C_h = v^q(A_h - C_h)v^{-q} + \bigl(v^qC_hv^{-q} - C_h\bigr) .
\end{equation}
The second term comes from the conjugation of the reference:
\[
 v^qC_hv^{-q} - C_h = \mathbf M^\chi \otimes \mathbf S_h\bigl(v^q\mathbf H_hv^{-q} - \mathbf H_h\bigr) ,
\]
with the kernel $\mathbf S_h(x)\mathbf M^\chi(e^{q\Delta_v(x, y)} - 1)p_h^\nabla(x, y)$.
We expand
\[
 e^{q\Delta_v} - 1 = q\Delta_v + O\bigl(q^2d(x, y)^2e^{C|q|d(x, y)}\bigr) ,
\]
and we write $p_h^\nabla = p_h\tau + (p_h^\nabla - p_h\tau)$. The term
$q\Delta_vp_h\tau$ is antisymmetric under the reversal and of size
$C|q|\sqrt{\delta_W}$ times a widened Gaussian. By
\eqref{e:stab-dirichlet-one}, its part without its marginal gives a one-sided
term with coefficient $C|q|$, and its marginal is $O(\delta_W)$ by
\zcref{c:stab-parity}. The remainder is $O(q^2\delta_W)$ by Schur's test,
and the part with $p_h^\nabla - p_h\tau$ is bounded as $\mathbf E_{\rm hol}$,
with the factor $\E_x[e^{2q\Delta_v(x, X_{\delta_W})}] \le C(q)$. For the
first term of \eqref{e:stab-weight-split}, we conjugate each of the terms
$\mathbf E_{\rm src}$, $\mathbf E_{\rm nor}$, $\mathbf E_0$, $\mathbf E_{\rm hol}$,
$\mathbf E_1$, $\mathbf E_{\ge 2}$. The factor $e^{q\Delta_v}$ is absorbed by
widening the Gaussians, and its first variation $q\Delta_v$, which carries
$h^2$ and is antisymmetric, produces one-sided terms through
\eqref{e:stab-dirichlet-one} and marginals of order $\delta_W$ through
\zcref{c:stab-parity}. In $\mathbf E_{\rm nor}$, the operator
$v^qC_{\rm body}v^{-q}$, with $C_{\rm body} = \mathbf S_h\mathbf H_h$ as in the proof of
\zcref{l:stab-nor}, has norm at most $1 + C(q)\delta_W$ by Schur's test, since
$e^{q\Delta_v} > 0$ and its marginal is $1 + O(\delta_W)$ by the same parity
argument. The argument for $\mathbf E_{\rm nor}$ then applies with this
constant.

\begin{proof}[Proof of \zcref{t:stab-main}]
It suffices, by the reduction after the theorem, to prove the four-term
bound for $A_{h, q}$ on $\mathcal H^{\rm tube}_0$ relative to $C_h$. The
reference $C_h$ is a contraction for every $\Gamma \in \mathcal U_2$, by
\eqref{e:stab-kick}, as \zcref{c:tools-placements} requires. We first
collect the bounds for the terms of $A_h - C_h$. Using
\zcref{l:stab-uncharged}, for $h$ small enough depending on $r$ and
$\omega$, and \eqref{e:stab-product-defects}, we see that
the term $\mathbf E_0$, which contains the Gaussian-small remainder from
$d(x, y) \ge \varrho_0$, satisfies the four-term bound with parameters
$C(r+\omega^2+h)$ and $C(r,\omega)$. The operators $\mathbf E_{\rm hol}$,
$\mathbf E_1$, $\mathbf E_{\ge 2}$, $\mathbf E_{\rm nor}$, and $\mathbf E_{\rm src}$
satisfy the four-term bound with the parameters stated in
\zcref{l:stab-hol}, \zcref{l:stab-degree-one}, \zcref{l:stab-higher},
\zcref{l:stab-nor}, and \zcref{l:stab-src}, for $h$ small enough,
depending on $r$ and $\omega$, if $C_1(r + \omega^2) \le c/8$. For
$q \ne 0$, the paragraph above adds the weight terms of
\eqref{e:stab-weight-split}, with constants that depend also on $q$. All
of these bounds hold uniformly for $\Gamma \in \mathcal U_2$, since they use
the damping only through \eqref{e:stab-kick} and \eqref{e:stab-scalar}.
Adding them, we find that $A_{h, q}$ satisfies \eqref{e:stab-four-term}
relative to $C_h$ with
\[
 a = C_k(r + \omega^2) + C_k(r, \omega)h , \qquad A_1 = C_k(r, \omega, q) .
\]

We choose $\omega$ so small that $C_k\omega^2 \le 1/64$ and
$C_1\omega^2 \le c/16$, and then $r$ so small that $C_kr \le 1/64$ and
$C_1r \le c/16$. We let $h_0$ be so small that
$C_k(r, \omega)h_0 \le 1/32$, that $Bh_0^4 \le 1$ for the constant $B$
recalled after the theorem, and that the lemmas above apply for
$h \le h_0$. Then $a \le 1/16$ and $B\delta_W \le 1$ for $h \le h_0$. By
\zcref{r:tube-four-term-reduction}, applied on
$\mathcal H^{\rm tube}_0$ with $\mathbf T = A_{h, q}$, $C = C_h$,
$\delta_0 = \delta_W$, and $t = T$, we obtain the two operator
inequalities of the theorem for $A_{h, q}$, with the defects of $C_h$,
and the power bound $\|A_{h, q}^n\| \le e^{BT/4}$ on
$\mathcal H^{\rm tube}_0$ for $n\delta_W \le T$. Since multiplication by
$v^q$ is unitary, these statements are equivalent to those on
$\mathcal H^{\rm tube}_q$. The constant $B$
depends on $k$, $q$, $r$, and $\omega$, which are fixed before $h \to 0$.
The constant $c$ of \eqref{e:stab-kick}, which enters the choices of
$\omega$ and $r$, can be taken to be $s_Ec_\eps\eta/\delta_W$, by the
derivation of \eqref{e:stab-kick}, where
$\eta/\delta_W = \eps/((4 - E^2)X_N(E)\rho(E))$ and $c_\eps$ is the
constant of \eqref{e:end-damping} on $\mathcal U_2$. It therefore depends on
the compact sets of energies, of $\eps$ and of $X$, and on
$\mathcal U_2$, as stated.

The two conditions on $\omega$ above hold for every
$\omega' \in (0, \omega]$ as well, and the conditions on $r$ do not involve
$\omega$. The argument above with $\omega'$ in place of $\omega$, and with
$h_0$ chosen depending on $\omega'$, therefore proves the theorem for
$\omega'$ with the same $r$.

In a signature $p \ne k$, the reference contains the full factor
$\lambda=\zeta_p(\mu_+\mu_-)^{(p-k)^2/2}$ through $\mathbf M^\chi$,
as defined in \zcref{l:tube-quadratic}. The bounds above are unchanged, and the defect
of the reference contains $(1 - |\lambda|^2)\Id$, which by
\eqref{e:tube-unbalanced-defect} is bounded below by a positive multiple
of $h^2\Id$. A smaller damping changes only
$\mathbf S_h$ and $c_\Gamma$. It preserves \eqref{e:stab-scalar}, and it
preserves \eqref{e:stab-kick}, possibly with $c/2$ in place of $c$. Since
we chose $C_1(r + \omega^2) \le c/8$, the hypothesis of
\zcref{l:stab-src} holds with $c/2$ in place of $c$, and the proof applies
without change.
\end{proof}

\section{Gain of body weights}\label{s:stab-weight-gain}

We now deduce from \zcref{t:stab-main} that the adapted step improves polynomial body weights; \zcref{s:end,s:assembly} use this. Recall from \zcref{s:stab-main} that the weighted space $\mathcal H^{\rm tube}_p$ carries the weight $v^{2p}$, where $v$ is the weight \eqref{e:sigma-weight}, so that
\begin{equation}\label{e:asm-weights}
 \|v^{1/2} f\|_{\mathcal H^{\rm tube}_p} = \|f\|_{\mathcal H^{\rm tube}_{p + 1/2}} .
\end{equation}

The continuum semigroup improves polynomial body weights by \zcref{p:sigma-regular}(b), because its potential contains a positive BB damping term, which grows like the weight $v$ of \eqref{e:sigma-weight}. The following lemma is the discrete analogue for the adapted chain. Its proof is an energy estimate followed by the pigeonhole principle. The idea is to set aside part of the BB damping of the source factor, and the defect sums of \zcref{l:tools-defect} then show that this part dissipates the weight $\delta_W v$ on average over the steps.

\begin{lemma}\label{l:asm-weight-gain}
Let $p \in \R$, let $m \ge 1$ be an integer and let $T > 0$. There exists $C = C_{p, m, T}$ such that for all integers $1 \le n \le T/\delta_W$,
\begin{equation}\label{e:asm-weight-gain}
 \|A_h^n\|_{\mathcal H^{\rm tube}_p \to \mathcal H^{\rm tube}_{p + m/2}} \le C (n \delta_W)^{-m/2} .
\end{equation}
The constant may depend on the tube.
\end{lemma}

\begin{proof}
We begin by setting aside part of the BB damping. Let $c_1$ denote the constant $c$ of \eqref{e:stab-kick}, so that the frozen kick $\mathbf S_h$ of $A_h$ has modulus at most $e^{-c_1 \delta_W v}$. Recall that $\mathbf S_h$ is the frozen kick of $c_\Gamma^{-1} s_\Gamma$, with the constant $c_\Gamma$ of \eqref{e:stab-scalar}. Let $0 < c \le c_1/2$, and set
\[
 \mathbf S_\flat = e^{-c \delta_W v/2} ,
 \qquad
 A_h^\flat = \mathbf S_\flat^{-2} A_h ,
 \qquad
 A_h^\sharp = \mathbf S_\flat A_h^\flat \mathbf S_\flat .
\]
Then $A_h^\flat$ differs from $A_h$ only through its frozen source kick. Indeed, $\mathbf S_\flat$ depends only on the tangent variables, so that the normal part of the source factor of $A_h^\flat$ is that of $A_h$, and its frozen kick is $\mathbf S_\flat^{-2} \mathbf S_h$, where $\mathbf S_h$ is the frozen kick of $A_h$ in \eqref{e:stab-kick}. Since $c \le c_1/2$, the kick $\mathbf S_\flat^{-2} \mathbf S_h$ has modulus at most $e^{-(c_1 - c) \delta_W v} \le e^{-c_1 \delta_W v/2}$, and it satisfies \eqref{e:stab-kick} with $c_1/2$ in place of $c_1$. Moreover, $A_h^n = \mathbf S_\flat (A_h^\sharp)^{n - 1} \mathbf S_\flat A_h^\flat$ for all $n \ge 1$.

We apply the stability theorem \zcref{t:stab-main} in $\mathcal H^{\rm tube}_p$ to the step $A_h^\flat$. This is allowed by the last paragraph of its proof, since $A_h^\flat$ differs from $A_h$ only through its frozen kick, which satisfies \eqref{e:stab-kick} with half the constant. By the theorem, $A_h^\flat$ satisfies the four-term bound \eqref{e:stab-four-term} relative to a contraction
\[
 C_\flat = v^{-p} C_{h, \flat} v^p
\]
of $\mathcal H^{\rm tube}_p$, where $C_{h, \flat}$ is the reference of $A_h^\flat$ on $\mathcal H^{\rm tube}_0$, with $a \le 1/16$. Since multiplication by $v^p$ is unitary from $\mathcal H^{\rm tube}_p$ onto $\mathcal H^{\rm tube}_0$, the operator $C_\flat$ is a contraction of $\mathcal H^{\rm tube}_p$. The first part of the proof of \zcref{c:tools-placements}, applied with $A_0$ equal to the constant $A_1$ of \eqref{e:stab-four-term}, shows that the four-term bound implies \eqref{e:tools-form-bound} relative to $C_\flat$, with $\delta_0 = \delta_W$, $\theta = 1/8$, and $A = A_\flat = \max\{1, 2304 A_1^2\}$, since $A_\flat \delta_W \le 1$ for $h \le h_0$. Let $D_{R, \flat}$ and $D_{L, \flat}$ denote the defects of $C_\flat$ in $\mathcal H^{\rm tube}_p$.

We first show that for all $f \in \mathcal H^{\rm tube}_p$ and $n \le T/\delta_W$,
\begin{equation}\label{e:asm-killing-sum}
 \sum_{j = 0}^{n - 1} \|(\Id - \mathbf S_\flat^2)^{1/2} (A_h^\sharp)^j f\|_{\mathcal H^{\rm tube}_p}^2 \le C_{p, T} \|f\|_{\mathcal H^{\rm tube}_p}^2 .
\end{equation}
We use $C' = \mathbf S_\flat C_\flat \mathbf S_\flat$, which is a contraction since $0 < \mathbf S_\flat \le 1$, as the reference for $A_h^\sharp$. Its defects satisfy
\begin{equation}\label{e:asm-sandwich}
\begin{aligned}
 D_R' = \Id - C'^* C'
 &= (\Id - \mathbf S_\flat^2) + \mathbf S_\flat D_{R, \flat} \mathbf S_\flat + \mathbf S_\flat C_\flat^* (\Id - \mathbf S_\flat^2) C_\flat \mathbf S_\flat 
 \ge (\Id - \mathbf S_\flat^2) + \mathbf S_\flat D_{R, \flat} \mathbf S_\flat, \\
 D_L' = \Id - C' C'^*
 &= (\Id - \mathbf S_\flat^2) + \mathbf S_\flat D_{L, \flat} \mathbf S_\flat + \mathbf S_\flat C_\flat (\Id - \mathbf S_\flat^2) C_\flat^* \mathbf S_\flat 
 \ge (\Id - \mathbf S_\flat^2) + \mathbf S_\flat D_{L, \flat} \mathbf S_\flat .
\end{aligned}
\end{equation}

Observe that $A_h^\sharp - C' = \mathbf S_\flat (A_h^\flat - C_\flat) \mathbf S_\flat$. Since $\mathbf S_\flat$ is self-adjoint, the form bound for $A_h^\flat$ implies
\[
 |\langle g, (A_h^\sharp - C') f \rangle|
 \le \tfrac18 \, \|(D_{L, \flat} + A_\flat \delta_W)^{1/2} \mathbf S_\flat g\| \, \|(D_{R, \flat} + A_\flat \delta_W)^{1/2} \mathbf S_\flat f\| .
\]
Using \eqref{e:asm-sandwich} and $\mathbf S_\flat^2 \le \Id$, we find
\[
 \|(D_{R, \flat} + A_\flat \delta_W)^{1/2} \mathbf S_\flat f\|^2
 = \langle f, (\mathbf S_\flat D_{R, \flat} \mathbf S_\flat + A_\flat \delta_W \mathbf S_\flat^2) f \rangle
 \le \|(D_R' + A_\flat \delta_W)^{1/2} f\|^2 ,
\]
and similarly on the left. Therefore $A_h^\sharp$ satisfies \eqref{e:tools-form-bound} relative to $C'$, with the same constants. Since $D_R' \ge \Id - \mathbf S_\flat^2$, the defect sums \eqref{e:tools-defect-sums} of \zcref{l:tools-defect} imply \eqref{e:asm-killing-sum}.

We now convert \eqref{e:asm-killing-sum} into a gain of weight. By the elementary inequality $x e^{-c x} \le c^{-1} (1 - e^{-c x})$ for $x \ge 0$, we have $\delta_W v \mathbf S_\flat^2 \le c^{-1} (\Id - \mathbf S_\flat^2)$ pointwise. Using $A_h^{j + 1} = \mathbf S_\flat (A_h^\sharp)^j \mathbf S_\flat A_h^\flat$, \eqref{e:asm-weights}, and the fact that $\mathbf S_\flat$ commutes with $v$, we obtain
\[
 \sum_{j = 1}^{n} \delta_W \|A_h^j f\|_{\mathcal H^{\rm tube}_{p + 1/2}}^2
 \le c^{-1} \sum_{j = 0}^{n - 1} \|(\Id - \mathbf S_\flat^2)^{1/2} (A_h^\sharp)^j \mathbf S_\flat A_h^\flat f\|_{\mathcal H^{\rm tube}_p}^2
 \le C_{p, T}' \|f\|_{\mathcal H^{\rm tube}_p}^2 ,
\]
where in the last inequality we used \eqref{e:asm-killing-sum} and the boundedness of $\mathbf S_\flat A_h^\flat$ on $\mathcal H^{\rm tube}_p$.

The interval $[\lceil n/2 \rceil, n]$ contains at least $n/2$ integers. By the pigeonhole principle, there exists $j$ in this interval such that
\[
 \|A_h^j f\|_{\mathcal H^{\rm tube}_{p + 1/2}}^2 \le 2 C_{p, T}' (n \delta_W)^{-1} \|f\|_{\mathcal H^{\rm tube}_p}^2 .
\]
Since $(n - j) \delta_W \le T$, the power bound of \zcref{t:stab-main} in $\mathcal H^{\rm tube}_{p + 1/2}$ bounds $A_h^{n - j}$ on that space, and we conclude that
\[
 \|A_h^n f\|_{\mathcal H^{\rm tube}_{p + 1/2}} \le C (n \delta_W)^{-1/2} \|f\|_{\mathcal H^{\rm tube}_p} .
\]
This is \eqref{e:asm-weight-gain} for $m = 1$.

Let $m \ge 2$, and suppose first that $n \ge m$. We split the $n$ steps into $m$ consecutive blocks of lengths at least $n/(2m)$, and we apply the case $m = 1$ on the $i$-th block, from $\mathcal H^{\rm tube}_{p + (i - 1)/2}$ to $\mathcal H^{\rm tube}_{p + i/2}$. The product of the $m$ bounds is bounded by $C (n \delta_W)^{-m/2}$.

Now suppose that $1 \le n < m$. We write $A_h = \mathbf S_\flat^2 A_h^\flat$, where $\mathbf S_\flat^2 = e^{-c \delta_W v}$ and $A_h^\flat$ is bounded on $\mathcal H^{\rm tube}_p$ by \zcref{t:stab-main}. Then
\[
\begin{aligned}
 \|A_h^n f\|_{\mathcal H^{\rm tube}_{p + m/2}}
 &= \|v^{m/2} \mathbf S_\flat^2 A_h^\flat A_h^{n - 1} f\|_{\mathcal H^{\rm tube}_p} \\
 &\le \Bigl( \sup_{x > 0} x^{m/2} e^{-c \delta_W x} \Bigr) \|A_h^\flat A_h^{n - 1} f\|_{\mathcal H^{\rm tube}_p}
 \le C_m \delta_W^{-m/2} \|f\|_{\mathcal H^{\rm tube}_p} ,
\end{aligned}
\]
and $\delta_W^{-m/2} \le m^{m/2} (n \delta_W)^{-m/2}$ since $n < m$.
\end{proof}

The last step of the proof applies to all $n \ge 1$ and gives
\begin{equation}\label{e:asm-weight-crude}
 \|A_h^n\|_{\mathcal H^{\rm tube}_p \to \mathcal H^{\rm tube}_{p + m/2}} \le C_{p, m, T} W^m ,
 \qquad 1 \le n \le T/\delta_W .
\end{equation}
In \zcref{s:assembly}, this bound is used for the first steps after the right block of the chain, where a cost polynomial in $W$ is acceptable.

\chapter{Consistency on the invariant normal line}\label{s:cons}

In this section we prove that, in the balanced root signature $p=k$, the adapted chain of \zcref{s:tube} converges to the continuum semigroup on vectors of the form $\Omega_h \otimes f$, where $\Omega_h$ is the invariant state of the frozen normal transfer and $f$ is a function on the saddle manifold. The precise statement is \zcref{t:cons-limit}. We call a set of consecutive steps of the chain a \emph{leg}. The result will be used in \zcref{s:assembly} for the legs of macroscopic length, after the initial layers in which the endpoints relax to $\Omega_h$. The endpoints themselves are treated in \zcref{s:end}.

\paragraph{Fast and slow variables.}
We first recall the heuristic of \zcref{s:ov-averaging}, which leads to the consistency relation \eqref{e:ov-consistency}. By \zcref{p:tube-gap}, the frozen normal transfer $\mathbf F_h$, which is the adapted step $A_h$ with the tangent motion and the source removed, contracts closed normal vectors of zero mean by the factor $e^{-c h^2}$ per step, while one step moves the tangent variables, which parametrize the saddle manifold, by a heat flow of duration $\tau_{\rm phys} = \delta_W/2$. The normal variables therefore equilibrate after about $h^{-2}$ steps, long before the tangent variables move over the $h^{-4}$ steps of the chain, and to first order the tangent variables should see them only through their equilibrium state. This is first-order averaging, or adiabatic elimination of fast variables, for operator semigroups, in the sense of Kurtz's limit theorem for perturbed semigroups \cite{kurtz1973limit}; see also \cite[Chapter~1]{ethier1986markov}.

One also expects first order to suffice. Let $\Pi$ be the projection onto the line of vectors $\Omega_h \otimes f$, and let $L_H$ be the tangent generator. The fast resolvent on the complement of the line has norm of order $h^{-2}$ in units of steps. The second-order averaging correction to the generator is then of order $\delta_W h^{-2} \|(\Id - \Pi) L_H \Pi\|^2$ per unit of tangent time. We will see in \eqref{e:cons-horizontal-vacuum} that the tangent generator leaves the line only at order $h$, which makes this correction of order $\delta_W = h^4$.

\paragraph{The argument.}
This picture is only a heuristic, and we do not use an averaging theorem in the proof. Instead, we verify the two hypotheses of the Trotter--Kurtz approximation theorem, which we state in the form we need as \zcref{l:cons-product}. The first is stability of the powers of $A_h$ on all inputs, which is the main result of \zcref{s:stab}, \zcref{t:stab-main}. The second is consistency on the line $\iota_h f = \Omega_h \otimes f$ for $f$ in an operator core, \zcref{p:cons-consistency}.

We construct the normal state $\Omega_h$ in \zcref{s:cons-state} by Banach's fixed point theorem, from the contraction of \zcref{p:tube-gap}. The consistency calculation of \zcref{s:cons-consistency} is a Duhamel expansion of one heat link around its frozen normal heat kernel. It needs only a bound for the heat semigroup on the tube over the duration of one link. This bound is of order one and cannot be iterated over the chain; the iterable bound is the stability estimate of \zcref{s:stab}, which is proved from the kernel of the step. The one-link bound rests on two facts that \zcref{s:end} also uses: the horizontal operator is sectorial in group charts, and the actual Gaussian kernel agrees with the Dirichlet heat on the tube, also when the normal coordinates are moved to complex graphs that change in time. We prove both in \zcref{s:cons-heat}. In \zcref{s:cons-tangent}, we combine \zcref{l:tube-casimir}, which identifies the horizontal operator on the saddle manifold as $-(2 s_E^2)^{-1} \mathsf C_k$, with the duration of one link, and we identify the generator that the chain produces on the tangent variables with the generator of the sigma model, which fixes the limit semigroup of \zcref{t:cons-limit} and its time scale.

\paragraph{Inputs from Sections~\ref{s:tube} and~\ref{s:stab}.}
For the normal fixed state and the normal-line consistency statements, we fix the balanced root signature $p=k$ and work on the real tube of \zcref{d:tube-cycle}, of radius $r$, where $r \le r_*$ is fixed before $h \to 0$. The abstract approximation results of \zcref{s:cons-product} do not depend on a root signature. The analytic heat estimates of \zcref{s:cons-heat} apply in every signature, as specified there. Recall that the points of the tube are
\[
 R(x, U) = T(x)(R_* + U)T(x)^{-1} ,
\]
where $x$ runs over the saddle manifold $U(k, k|2k)/K$, $T(x)$ is a local section, $R_* = \kappa_E \Id - \iu s_E \Sigma$ is the root matrix, and $U$ is a normal coordinate in the adapted real normal space of \zcref{d:tube-cycle}, with standardized form $U = hZ$. Recall also the normal Wick space $\mathcal H_{\rm nor}$ of \zcref{s:tube-oscillator}, with vacuum $\Omega_0 = 1$, number operator $\mathbf N$, and Gaussian mean $\ell_0$, so that the orthogonal projection onto $\C\Omega_0$ is $\mathbf P_0 f = \ell_0(f)\Omega_0$. We let $\mathcal G^m$ denote the domain of $(\mathbf N + 1)^m$, with the norm $\|f\|_{\mathcal G^m} = \|(\mathbf N + 1)^m f\|$. By \zcref{l:tube-supercharge}, the supercharge $\mathfrak q_{\rm nor}$ is a closed operator. We let $\mathcal K = \ker \mathfrak q_{\rm nor}$ denote the closed subspace of closed normal vectors, and we set $\mathcal K_0 = \mathcal K \cap \ker \ell_0$. Let $\mathbf F_h$ be the frozen normal transfer of \eqref{e:tube-table} and \zcref{s:tube-powers}. Inputs \ref{i:cons-contraction}--\ref{i:cons-localization} below concern the balanced signature; the stability input \ref{i:cons-stability} also holds in every other signature.
\begin{enumerate}[label=(N\arabic*)]
\item\label{i:cons-contraction} By \zcref{p:tube-gap}, $\mathbf F_h$ maps $\mathcal K$ and $\mathcal K_0$ into themselves, satisfies $\ell_0(\mathbf F_h f) = \ell_0(f)$ for $f \in \mathcal K$, and contracts $\mathcal K_0 \cap \mathcal G^m$ by the factor $e^{-c_m h^2}$ per step in the norm of $\mathcal G^m$, for each of the finitely many prescribed graph orders $m$, as in \eqref{e:tube-graph-contraction}. The exact preservation of the mean is the Ward identity of \zcref{s:ov-averaging}, and \zcref{s:tube-gap} explains why a perturbative argument would not suffice.
\item\label{i:cons-graph} By \zcref{l:tube-powers}, $\mathbf F_h$ is bounded on each $\mathcal G^m$, and its vacuum residual satisfies $\|\mathbf F_h \Omega_0 - \Omega_0\|_{\mathcal G^m} \le C_m h^3$, which is \eqref{e:tube-vacuum-residual}.
\item\label{i:cons-localization} Localization, \zcref{l:tube-localization}: for a closed normal function $g$ with compactly supported body, the normalized Gaussian Berezin integral of $g$ is the value of its body at the origin.
\item\label{i:cons-stability} Stability, \zcref{t:stab-main}: for all $T > 0$ and $q \in \R$, $\sup_{0 \le n \delta_W \le T} \|A_h^n\| \le e^{BT/4}$ on the weighted space $\mathcal H^{\rm tube}_q$ of \zcref{s:stab}, on all inputs, uniformly for the damping in $\mathcal U_2$ and on compact energy sets.
\end{enumerate}
By \eqref{e:tube-table}, we have $A_h = s_\Gamma T_h$, where $s_\Gamma$ is the multiplication by the physical source factor and $T_h$ is the unsourced step in the symmetric normal gauge. We define the \emph{source potential} $V_h$ on the tube by $s_\Gamma = e^{-\delta_W V_h}$. The frozen normal transfer $\mathbf F_h$ is the normal part of $T_h$; below \eqref{e:cons-steps} we compare these Gaussian steps with their Dirichlet versions.

\section{The Trotter--Kurtz approximation theorem}\label{s:cons-product}

The following lemma is the discrete-time approximation theorem of Trotter and Kurtz \cite{trotter1958approximation,kurtz1969extensions}, in the core form of \cite[Chapter~1, Section~6]{ethier1986markov}. That theorem assumes contractions. Trotter's Theorem~5.3 \cite{trotter1958approximation} already allows powers that are bounded but not contractive, but it uses hypotheses on the limit of the generators and proves convergence for each fixed time. Since we need the core form of the consistency hypothesis and uniformity in time, we deduce the lemma from the contractive theorem by an equivalent renorming.

\begin{lemma}\label{l:cons-product}
Let $\mathcal H$ be a Banach space, and let $(U_t)_{t \ge 0}$ be a strongly continuous semigroup on $\mathcal H$ with generator $L$. Let $\mathcal D \subset D(L)$ be a linear subspace that is a core for $L$. For $0 < h \le h_0$, let $\mathcal H_h$ be Banach spaces, let $\iota_h \colon \mathcal H \to \mathcal H_h$ be bounded linear maps with $\sup_h \|\iota_h\| < \infty$, let $A_h$ be bounded operators on $\mathcal H_h$, and let $\delta_h > 0$ with $\delta_h \to 0$ as $h \to 0$. Suppose that for all $T > 0$,
\begin{equation}\label{e:cons-power}
 \sup_{0 < h \le h_0} \ \sup_{0 \le n \delta_h \le T} \|A_h^n\| \le C_T < \infty ,
\end{equation}
and that for all $f \in \mathcal D$,
\begin{equation}\label{e:cons-hyp}
 \lim_{h \to 0} \bigl\| \delta_h^{-1} (A_h \iota_h f - \iota_h f) - \iota_h L f \bigr\| = 0 .
\end{equation}
Then for all $f \in \mathcal H$ and $T > 0$,
\begin{equation}\label{e:cons-conclusion}
 \lim_{h \to 0} \ \sup_{0 \le n \delta_h \le T} \|A_h^n \iota_h f - \iota_h U_{n \delta_h} f\| = 0 .
\end{equation}
\end{lemma}

We first recall the cited theorem. Let $L_n$ and $L$ be Banach spaces and $\pi_n \colon L \to L_n$ bounded linear maps with $\sup_n \|\pi_n\| < \infty$. Let $T_n$ be linear contractions on $L_n$, let $\eps_n > 0$ with $\eps_n \to 0$, and let $T(t)$ be a strongly continuous contraction semigroup on $L$ whose generator $A$ has a core $D$. Suppose that for each $f \in D$ there exist $f_n \in L_n$ such that $\|f_n - \pi_n f\| \to 0$ and $\|\eps_n^{-1}(T_n - \Id) f_n - \pi_n A f\| \to 0$. Then the theorem of \cite[Chapter~1, Section~6]{ethier1986markov} states that for all $f \in L$ and $T > 0$,
\[
 \sup_{0 \le t \le T} \|T_n^{\lfloor t/\eps_n \rfloor} \pi_n f - \pi_n T(t) f\| \longrightarrow 0 .
\]

\begin{proof}[Proof of \zcref{l:cons-product}]
It suffices to prove \eqref{e:cons-conclusion} along an arbitrary sequence $h_n \downarrow 0$. We write $A = A_{h_n}$, $\delta = \delta_{h_n}$, and $\iota = \iota_{h_n}$ when the index is clear.

We begin by renorming. Let $C_1 \ge 1$ be the constant of \eqref{e:cons-power} with $T = 1$, suppose that $\delta \le 1/2$, and let $n_1 = \lfloor 1/\delta \rfloor$, so that $n_1 \delta \ge 1/2$. Writing $n = j n_1 + i$ with $0 \le i < n_1$, we have $j \le 2 n \delta$, and therefore
\[
 \|A^n\| \le \|A^{n_1}\|^j \|A^i\| \le C_1^{1 + 2 n \delta}
 \qquad \text{for all } n \ge 0 .
\]

Let $M_0 \ge 1$ and $\alpha_0 \in \R$ be such that $\|U_t\| \le M_0 e^{\alpha_0 t}$ for all $t \ge 0$, and fix $\alpha \ge \max(2 \log C_1, \alpha_0)$. We define the norms
\[
 \|g\|_\sharp = \sup_{n \ge 0} e^{-\alpha n \delta} \|A^n g\| ,
 \qquad
 \|f\|_* = \sup_{t \ge 0} e^{-\alpha t} \|U_t f\| .
\]
By the two growth bounds,
\[
 \|g\| \le \|g\|_\sharp \le C_1 \|g\| ,
 \qquad
 \|f\| \le \|f\|_* \le M_0 \|f\| ,
\]
uniformly along the sequence. In these norms, $e^{-\alpha \delta} A$ is a contraction, and $e^{-\alpha t} U_t$ is a strongly continuous contraction semigroup. Its generator is $L - \alpha$, with the same domain, and $\mathcal D$ is a core for it. The maps $\iota$ remain uniformly bounded.

Next, we verify the hypothesis of the cited theorem with $L_n = \mathcal H_{h_n}$, $\pi_n = \iota_{h_n}$, $\eps_n = \delta_{h_n}$, $T_n = e^{-\alpha \delta} A$, the generator $L - \alpha$, the core $\mathcal D$, and $f_n = \iota f$. For $f \in \mathcal D$, a direct computation gives
\[
 \begin{aligned}
 \delta^{-1}(e^{-\alpha \delta} A - \Id)\iota f - \iota (L - \alpha) f
 &= e^{-\alpha \delta} \bigl[\delta^{-1}(A \iota f - \iota f) - \iota L f\bigr]\\
 &\quad + \bigl[\delta^{-1}(e^{-\alpha \delta} - 1) + \alpha\bigr] \iota f
 + (e^{-\alpha \delta} - 1) \iota L f .
 \end{aligned}
\]
The first term tends to zero by \eqref{e:cons-hyp}, and the other two tend to zero since $\iota$ is uniformly bounded. The cited theorem therefore applies. Since $\lfloor t/\delta \rfloor = n$ at $t = n\delta$, its conclusion implies that
\[
 \sup_{0 \le n \delta \le T} e^{-\alpha n \delta} \|A^n \iota f - \iota U_{n\delta} f\|_\sharp \longrightarrow 0 .
\]
Multiplying by $e^{\alpha n \delta} \le e^{\alpha T}$ and using $\| \cdot \| \le \| \cdot \|_\sharp$, we obtain \eqref{e:cons-conclusion}.
\end{proof}

We also need the conclusion uniformly in parameters. Let $\mathcal X$ be a compact metric space of parameters (in our application, energies, sources, and aspect ratios). In the application the spaces depend on the parameters, but they can be identified with one another: we say that a family of Banach spaces $\mathcal H_{h, \mathfrak p}$, $\mathfrak p \in \mathcal X$, is \emph{uniformly identified} with a Banach space $\mathcal H_h$ if there exist linear isomorphisms $J_{h, \mathfrak p} \colon \mathcal H_{h, \mathfrak p} \to \mathcal H_h$ with $\sup_{h, \mathfrak p} (\|J_{h, \mathfrak p}\| + \|J_{h, \mathfrak p}^{-1}\|) < \infty$.

\begin{corollary}\label{c:cons-product-param}
For $\mathfrak p \in \mathcal X$, let $(U^\mathfrak p_t)$, $L_\mathfrak p$, $\iota_{h, \mathfrak p}$, and $A_{h, \mathfrak p}$ be as in \zcref{l:cons-product}, on a fixed space $\mathcal H$ and on spaces $\mathcal H_{h, \mathfrak p}$ that are uniformly identified with spaces $\mathcal H_h$. Suppose that $\|U^\mathfrak p_t\| \le M_0 e^{\alpha_0 t}$ for all $\mathfrak p$ and $t$, that \eqref{e:cons-power} holds uniformly in $\mathfrak p$, that $\sup_{h, \mathfrak p} \|\iota_{h, \mathfrak p}\| < \infty$, that $\mathcal D$ is a common core on which $\mathfrak p \mapsto L_\mathfrak p f$ is continuous, and that \eqref{e:cons-hyp} holds uniformly in $\mathfrak p$ for each $f \in \mathcal D$. Then \eqref{e:cons-conclusion} holds uniformly in $\mathfrak p \in \mathcal X$.
\end{corollary}

\begin{proof}
Transporting by $J_{h, \mathfrak p}$ changes all the norms by bounded factors, and we may assume that $\mathcal H_{h, \mathfrak p} = \mathcal H_h$. Suppose that the conclusion fails. Then there exist $f \in \mathcal H$, $T > 0$, $\gamma > 0$, $h_n \downarrow 0$, and $\mathfrak p_n \in \mathcal X$ such that the supremum in \eqref{e:cons-conclusion} at $(h_n, \mathfrak p_n)$ is at least $\gamma$. By compactness we may assume that $\mathfrak p_n \to \mathfrak p$. Along this sequence, the consistency \eqref{e:cons-hyp} holds with the fixed generator $L_\mathfrak p$, since
\[
 \|\iota_{h_n, \mathfrak p_n}(L_{\mathfrak p_n} f - L_\mathfrak p f)\| \le C \|L_{\mathfrak p_n} f - L_\mathfrak p f\| \longrightarrow 0 , \qquad f \in \mathcal D .
\]
Applying the proof of \zcref{l:cons-product} to the sequence $(A_{h_n, \mathfrak p_n}, \iota_{h_n, \mathfrak p_n})$ and the semigroup $U^\mathfrak p$, we obtain
\[
 \sup_{0 \le j \delta_{h_n} \le T} \|A_{h_n, \mathfrak p_n}^j \iota_{h_n, \mathfrak p_n} f - \iota_{h_n, \mathfrak p_n} U^\mathfrak p_{j \delta_{h_n}} f\| \longrightarrow 0 .
\]

The generators $L_{\mathfrak p_n}$ converge to $L_\mathfrak p$ on the common core $\mathcal D$, and the semigroups satisfy a common exponential bound. By the Trotter--Kato theorem for semigroups with a common exponential bound \cite{trotter1958approximation,kato1995perturbation}, whose conclusion is uniform for $t$ in bounded intervals, we have $\sup_{t \le T} \|U^{\mathfrak p_n}_t f - U^\mathfrak p_t f\| \to 0$. Since the maps $\iota_{h_n, \mathfrak p_n}$ are uniformly bounded, the supremum in \eqref{e:cons-conclusion} at $(h_n, \mathfrak p_n)$ tends to zero, which is a contradiction.
\end{proof}

\section{The normal fixed state}\label{s:cons-state}

In this section we construct the invariant state $\Omega_h$ of the frozen normal transfer. It is the vector in the embedding $\iota_h f = \Omega_h \otimes f$, and the initial layer of \zcref{s:assembly} moves both endpoints of the chain to it. The idea is simple. Since $\mathbf F_h$ preserves the mean on closed vectors and contracts closed vectors of zero mean, its restriction to the closed vectors of mean one is a contraction of a complete metric space, and $\Omega_h$ is the fixed point of this restriction.

\begin{lemma}\label{l:cons-fixed-state}
In the balanced signature $p=k$, there exists a unique $\Omega_h \in \mathcal K$ such that $\ell_0(\Omega_h) = 1$ and $\mathbf F_h \Omega_h = \Omega_h$. It is annihilated by every normal charge. For each prescribed graph order $m$,
\begin{equation}\label{e:cons-state-bounds}
 \mathbf P_0 \Omega_h = \Omega_0 ,
 \qquad
 \|\Omega_h - \Omega_0\|_{\mathcal G^m} \le C_m h .
\end{equation}
For all $f \in \mathcal K \cap \mathcal G^m$ and $j \ge 0$,
\begin{equation}\label{e:cons-relaxation}
 \|\mathbf F_h^j f - \ell_0(f) \Omega_h\|_{\mathcal G^m}
 \le e^{-c_m j h^2} \|f - \ell_0(f) \Omega_h\|_{\mathcal G^m} ,
\end{equation}
where $c_m$ is the rate in \eqref{e:tube-graph-contraction}. The same bound holds for $\mathbf F_h \otimes \Id$ on vectors with values in a fixed auxiliary Hilbert space. For each $h$, the vector $\Omega_h$ is smooth and supported in the support of the output cutoff of $\mathbf F_h$, and its normalized analytic Berezin pairing with itself in the normal variables satisfies
\begin{equation}\label{e:cons-pairing}
 \mathcal B_{\rm nor}(\Omega_h, \Omega_h) = 1 .
\end{equation}
\end{lemma}

\begin{proof}
We first construct $\Omega_h$. By \ref{i:cons-contraction}, $\mathbf F_h$ maps $\mathcal K$ into itself and preserves $\ell_0$ there. Since $\mathfrak q_{\rm nor} \Omega_0 = 0$ and $\ell_0(\Omega_0) = 1$, it maps the closed affine subset
\[
 \Omega_0 + \mathcal K_0 = \{ f \in \mathcal K : \ell_0(f) = 1 \}
\]
into itself. Fix a prescribed graph order $m$. Note that $(\Omega_0 + \mathcal K_0) \cap \mathcal G^m$ is closed in $\mathcal G^m$, since $\mathfrak q_{\rm nor}$ is closed and $\ell_0$ is bounded, and that $\mathbf F_h$ maps it into itself by \ref{i:cons-graph}. The difference of two of its points lies in $\mathcal K_0 \cap \mathcal G^m$. Using \eqref{e:tube-graph-contraction} with $j = 1$, we obtain
\[
 \|\mathbf F_h f - \mathbf F_h g\|_{\mathcal G^m} \le e^{-c_m h^2} \|f - g\|_{\mathcal G^m} ,
 \qquad f, g \in (\Omega_0 + \mathcal K_0) \cap \mathcal G^m .
\]

By Banach's fixed point theorem, $\mathbf F_h$ has a unique fixed point $\Omega_h$ in this set, and
\[
 \|\Omega_h - \Omega_0\|_{\mathcal G^m}
 \le \frac{\|\mathbf F_h \Omega_0 - \Omega_0\|_{\mathcal G^m}}{1 - e^{-c_m h^2}}
 \le \frac{C_m h^3}{c_m h^2/2} ,
\]
where we used \ref{i:cons-graph} and $1 - e^{-x} \ge x/2$ for $0 \le x \le 1$. The fixed point is unique already in $\Omega_0 + \mathcal K_0$, by the case $m = 0$, and it does not depend on $m$. Finally, we have $\mathbf P_0 \Omega_h = \ell_0(\Omega_h) \Omega_0 = \Omega_0$, which completes the proof of \eqref{e:cons-state-bounds}.

Next, we prove that the normal charges annihilate $\Omega_h$. Fix a prescribed order $m \ge 1$. The normal charges are first-order differential operators in the normal variables with linear coefficients, hence bounded from $\mathcal G^1$ to $\mathcal H_{\rm nor}$. The vectors of $(\Omega_0 + \mathcal K_0) \cap \mathcal G^m$ that they all annihilate therefore form a closed subset of $\mathcal G^m$. This subset contains $\Omega_0$, and $\mathbf F_h$ maps it into itself, since the normal Gaussian, the half-weight, and the invariant cutoff commute with the normal charges. By uniqueness, the fixed point of $\mathbf F_h$ in this subset is $\Omega_h$.

We now prove the relaxation bound. For $f \in \mathcal K \cap \mathcal G^m$, we have $f - \ell_0(f)\Omega_h \in \mathcal K_0 \cap \mathcal G^m$ and
\[
 \mathbf F_h^j f - \ell_0(f)\Omega_h = \mathbf F_h^j \bigl(f - \ell_0(f)\Omega_h\bigr) ,
\]
The bound \eqref{e:cons-relaxation} therefore follows from \eqref{e:tube-graph-contraction}, applied to $f - \ell_0(f)\Omega_h$. For vectors with values in an auxiliary Hilbert space, the same argument applies to $(\mathbf F_h|_{\mathcal K_0})^j \otimes \Id$, which has the same norm as $(\mathbf F_h|_{\mathcal K_0})^j$.

Finally, we prove \eqref{e:cons-pairing}. For fixed $h > 0$, the Gaussian kernel of $\mathbf F_h$ maps $\mathcal H_{\rm nor}$ into smooth functions, and its output cutoff is smooth. The identity $\Omega_h = \mathbf F_h \Omega_h$ therefore shows that $\Omega_h$ is smooth and supported in the support of that cutoff. Then $\Omega_h^2$ is smooth, compactly supported and closed, since $\mathfrak q_{\rm nor}$ is an odd derivation. Applying \ref{i:cons-localization} to $\Omega_h$ and to $\Omega_h^2$, we find that $\ell_0(\Omega_h)$ and $\mathcal B_{\rm nor}(\Omega_h, \Omega_h)$ are the values at the origin of the bodies of $\Omega_h$ and $\Omega_h^2$. Since the body of $\Omega_h^2$ is the square of the body of $\Omega_h$, we obtain
\[
 \mathcal B_{\rm nor}(\Omega_h, \Omega_h) = \ell_0(\Omega_h)^2 = 1 . \qedhere
\]
\end{proof}

Only finitely many graph orders are used. They supply the normal moments needed in the consistency calculation, and they make the contributions of the annular parts of cutoffs smaller than every prescribed power of $h$. Indeed, let $a$ be a smooth function of the unscaled normal coordinate with bounded derivatives, supported where $|U| \ge r_1$ for some $r_1 > 0$. On its support we have $|Z| \ge W^{1/2} r_1 = r_1/h$, and every commutator of multiplication by $a$ with $\mathbf N$ is again supported there. For every $L \ge 1$ such that $m + L$ is among the prescribed orders, it follows that
\begin{equation}\label{e:cons-annuli}
 \|a \, \Omega_h\|_{\mathcal G^m}
 \le C_{m, L}(r_1) \, h^{2L} \|\Omega_h\|_{\mathcal G^{m + L}}
 \le C_{m, L}(r_1) \, h^{2L} .
\end{equation}
We include these orders before the tube is chosen. The same bound holds after finitely many derivatives of $a$, and for the nilpotent coefficients of a smooth invariant cutoff.

\section{The heat semigroup on the tube}\label{s:cons-heat}

The analytic estimates in this section hold in every root signature $p\in\{0,\dots,2k\}$.

In this section we prove three facts about one heat link on the adapted tube. First, \zcref{l:cons-sectorial} shows that the coefficients of the horizontal operator are uniform in group charts and that its form is sectorial. Second, \zcref{l:cons-identification} shows that the Gaussian kernel of the link agrees, on vectors supported inside the tube, with the evolution of the Dirichlet problem on a slightly larger tube, also on moving complex normal graphs. Third, \zcref{l:cons-short-heat} bounds this evolution uniformly over the duration of one link. The first two facts are also the analytic inputs of the weighted energy estimate of \zcref{s:end}. The identification uses a lower bound for the real part of the Gaussian exponent between points of the tube, \zcref{l:cons-separation}.

\subsection{The generator}

Recall from \zcref{s:rep} that the ambient heat semigroup $K_t$ has the kernel $\exp(-\Str(S - S')^2/(4t))$. Its generator is the ambient flat Laplacian $\Delta_{\rm amb}$ of the bilinear form $\Str(\dd S^2)$, in the sense that the kernel satisfies $\partial_t k_t = \Delta_{\rm amb} k_t$, and one link is $K_{\tau_{\rm phys}}$. Recall from \zcref{l:tube-volume} that the tubular map has Berezinian $\varpi^2$, where the half-density $\varpi$ is analytic and normal-harmonic on the tube by \zcref{l:tube-harmonic}. By \eqref{e:tube-decomposition}, the half-density conjugation of $\Delta_{\rm amb}$ is the exact decomposition
\begin{equation}\label{e:cons-decomposition}
 \varpi \Delta_{\rm amb} \varpi^{-1} = \Delta_{\rm nor} + L_H(U) .
\end{equation}
Here $\Delta_{\rm nor}$ is the flat Laplacian of the normal variables, ordinary and odd, and $L_H(U) = \operatorname{div}_{\nu, \mathbb D}(g_S^{-1} \mathbb D)$ is the horizontal operator of \eqref{e:tube-decomposition}, where $g_S$ denotes the orbit metric
\begin{equation}\label{e:cons-orbit-metric}
 g_S(Y, Y') = \Str\bigl([Y, S][Y', S]\bigr) , \qquad S = R_* + U ,
\end{equation}
on the tangent directions $Y \in \mathfrak m$. By \zcref{l:cons-sectorial}\ref{i:cons-sect-chart} below, the ordinary second-order part of $L_H(U)$ is given by the inverse of $g_S$. All normal derivatives in $L_H(U)$ come from the normal charges of \zcref{s:tube-operator}, which form the infinitesimal action of the stabilizer $K$ on the normal variables. Since $\varpi$ is normal-harmonic, the decomposition has no additional scalar potential.

We now fix the chart in which the coefficients are uniform along the noncompact directions of the saddle manifold. Recall that the group $G_0$ of \zcref{s:sigma-target} is the body of the symmetry supergroup $U(k, k|2k)$; it is a real reductive group and hence unimodular. Let $K_0$ be the body of the stabilizer $K$ of \zcref{s:tube-geometry}, and let $\mathfrak m_0$ and $\mathfrak m_1$ be the even and odd parts of the tangent space $\mathfrak m$. We call the coordinates
\begin{equation}\label{e:cons-homogeneous-chart}
 (g_0, \xi, U) \longmapsto R\bigl(g_0 \exp(\xi) K, U\bigr) ,
 \qquad g_0 \in G_0 , \ \xi \in \mathfrak m_1 , \ U \text{ normal},
\end{equation}
the \emph{group chart} of the tube; it is the analogue for the tube of the translated charts of \zcref{s:sigma-weighted}. Functions on the tube are functions of $(g_0, \xi, U)$ that are invariant under the right action of $K_0$, which acts on $g_0$ by right multiplication and on $(\xi, U)$ by conjugation. Let $(Y_a)$ be a basis of $\mathfrak m_0$ that is orthonormal for the positive form $4 s_E^2 \Str(Y Y')$ on the real tangent space, and let $X_a$ be the corresponding left-invariant vector fields on $G_0$, so that $X_a f(g_0)$ is the derivative of $t \mapsto f(g_0 e^{t Y_a})$ at $t = 0$.

\begin{lemma}\label{l:cons-sectorial}
At fixed rank $k$, there exist $r_k > 0$, a degree-metric parameter $\varkappa_k \in (0, 1]$ and a constant $C_k$ such that the following holds for every block-diagonal normal coordinate $U$, real or complex, with $|U| \le r_k$, and for all sufficiently small $h$. Give the coefficient space the positive metric in which the standardized odd normal monomials and the monomials $\varkappa_k^{-|I|}\xi^I$ in the odd tangent coordinates are orthonormal. Then
\begin{enumerate}[label=(\alph*)]
\item\label{i:cons-sect-chart} in the group chart, the coefficients of $L_H(U)$ do not depend on $g_0 \in G_0$, and its ordinary second-order part is $\sum_{a, b} X_a \, g^{ab}(U, \xi) \, X_b$, where the matrix $g^{ab}$ is the inverse of the orbit metric \eqref{e:cons-orbit-metric} in the basis $(Y_a)$ and its body at $U = 0$ is the identity;
\item\label{i:cons-sect-form} for all $u$ in the form domain of the Dirichlet problem on the tube of radius $r_k$, writing $\mathcal E_{\rm tan}(u) = \sum_a \|X_a u\|^2$ and $\mathcal E_{\rm nor}(u) = \|\nabla_U u\|^2$ for the ordinary tangent and normal energies in physical units,
\begin{equation}\label{e:cons-sectorial}
\begin{aligned}
 \Re \langle u, L_H(U) u\rangle &\le - \tfrac12 \mathcal E_{\rm tan}(u) + C_k r_k \, \mathcal E_{\rm nor}(u) + C_k h^{-2} \|u\|^2 , \\
 |\Im \langle u, L_H(U) u\rangle| &\le C_k (r_k + \varkappa_k + h) \, \mathcal E_{\rm tan}(u) + C_k r_k \, \mathcal E_{\rm nor}(u) + C_k h^{-2} \|u\|^2 .
\end{aligned}
\end{equation}
\end{enumerate}
The constants do not depend on $h$ or on the point of the saddle manifold. The same bounds hold in every fixed polynomial body weight $v^p$, with $C_k$ replaced by $C_{k, p}$. They also hold if the squared norm of each standardized odd normal monomial of degree $j$ is multiplied by a prescribed positive number $d_j$, with the constants and the choices of $r_k$ and $\varkappa_k$ allowed to depend on these fixed degree weights. A common choice may be made for any prescribed finite collection of such metrics.
\end{lemma}

The term $C_k h^{-2}\|u\|^2$ comes from the odd normal variables, which also give the odd part of $\Delta_{\rm nor}$ its norm $C_k h^{-2}$. In every application this lower-order term is integrated over at most $O(W)$ links of duration $\tau_{\rm phys}$, where it contributes a factor $e^{C_k}$. Only the normal block of the generator needs a margin that does not depend on the rank, and we treat that block explicitly where it is used.

\begin{proof}
We begin with \ref{i:cons-sect-chart}. The operator $\Delta_{\rm amb}$ commutes with conjugation by $G$, since the bilinear form $\Str(\dd S^2)$ and the measure $\dd S$ are invariant under it. The tubular map is equivariant, $g R(x, U) g^{-1} = R(g x, U)$, and the half-density $\varpi$ depends only on $U$. Therefore $\varpi \Delta_{\rm amb} \varpi^{-1}$, and with it $L_H(U) = \varpi \Delta_{\rm amb} \varpi^{-1} - \Delta_{\rm nor}$, commutes with the left action of $G_0$, which is $g_0 \mapsto g_1 g_0$ in the group chart. In the frame of left-invariant fields, an operator that commutes with all left translations has coefficients that do not depend on $g_0$. In this frame, the horizontal part of the tubular differential in the direction $Y_a$ is $[Y_a, S]$, and the ordinary principal part is the inverse of the matrix $g_S(Y_a, Y_b)$.

The first-order part consists of the fields $X_a$, the odd tangent derivatives, and the infinitesimal stabilizer action on $U$, which is given by the even normal charges $[\mathfrak e, U] \cdot \nabla_U$ with even $\mathfrak e \in \mathfrak k$, and by odd ones that exchange ordinary and odd normal coordinates. All coefficients are polynomial in the odd variables, since there are finitely many of them. They are analytic in $U$, since \eqref{e:cons-orbit-metric} is analytic in $S$ and root separation keeps it invertible on the tube.

It remains to compute the principal part at $U = 0$. The scalar part $\kappa_E \Id$ of $R_*$ commutes with $Y$, and for off-diagonal $Y$ we have $\Sigma Y = -Y \Sigma$. Hence
\[
 [Y, R_*] = 2 \iu s_E \Sigma Y ,
 \qquad
 [Y, R_*][Y', R_*] = -4 s_E^2 \Sigma Y \Sigma Y' = 4 s_E^2 Y Y' ,
\]
and on the body, the metric \eqref{e:cons-orbit-metric} at $U = 0$ satisfies $g_{R_*}(Y, Y') = 4 s_E^2 \Str(Y Y')$. On the real tangent space of the saddle manifold, the body of $\Str(Y Y')$ is positive definite. Indeed, for $Y_{BB} = \bigl(\begin{smallmatrix} 0 & B \\ B^* & 0 \end{smallmatrix}\bigr)$ in the BB block and $Y_{FF} = \bigl(\begin{smallmatrix} 0 & B \\ -B^* & 0 \end{smallmatrix}\bigr)$ in the FF block, we have
\[
 \Tr(Y_{BB}^2) = 2 \Tr(B B^*) ,
 \qquad
 -\Tr(Y_{FF}^2) = 2 \Tr(B B^*) .
\]
In our basis the body of $g^{ab}(0, 0)$ is therefore the identity matrix, which proves \ref{i:cons-sect-chart}.

Next, we bound the coefficients on a fixed analytic tube supplied by root separation, before decreasing its radius. By analyticity, the body of $g^{ab}(U, 0)$ differs from the identity by at most $C_k |U|$; this covers its imaginary part as well, since $U$ may be complex. The nonbody part of $g^{ab}$ is a polynomial without constant term in the odd variables. Multiplication by an odd tangent coordinate has norm $\varkappa_k$, while multiplication by an unscaled odd normal coordinate has norm $C_d h$ in either of the stated normal metrics. Thus the nonbody principal coefficient has norm at most $C_{k,d}(\varkappa_k+h)$. An odd tangent derivative has norm $\varkappa_k^{-1}$, which is fixed before the final tube radius is chosen.

We estimate normal charges using their positive Hilbert adjoints. Writing $U$ for the ordinary normal coordinates in the following formulas, an even charge and an odd charge have, respectively, the forms
\[
 R_{\rm even}=\sum_{i,j} U_i C_{ij}\partial_{U_j}+D,
 \qquad
 R_{\rm odd}=h\sum_j A_j\partial_{U_j}+h^{-1}\sum_j U_j B_j,
\]
with fixed finite coefficient matrices; the matrix $D$ includes the action on the odd normal coordinates. Their formal Hilbert adjoints in the flat positive metric satisfy the same estimates. If $a$ is a coefficient matrix with bounded ordinary derivatives, then, on the tube of radius $r$,
\begin{equation}\label{e:cons-charge-adjoint}
 \|R(au)\|+\|R^*(au)\|
 \le C\bigl((r+h)\|\nabla_Uu\|+(1+r/h)\|u\|\bigr).
\end{equation}
The constants are uniform as $r$ decreases inside the initial analytic tube. In particular, on compactly supported smooth vectors,
\[
 \langle u,aR_1R_2u\rangle=\langle R_1^*(a^*u),R_2u\rangle,
\]
so a product of two charges contributes at most $C(r+h)^2\mathcal E_{\rm nor}(u)+C h^{-2}\|u\|^2$ for $r,h\le1$. Mixed terms with one $X_a$ and one charge are estimated by the same inequality and Young's inequality. No skew-adjointness of odd charges is used.

Each $X_a$ is skew-adjoint on $L^2(G_0)$, since $G_0$ is unimodular. Expand the products of horizontal fields in \eqref{e:tube-horizontal-weak} before integrating by parts in the ordinary variables. We obtain
\[
 \langle u, L_H(U) u\rangle
 = - \sum_{a, b} \langle X_a u, g^{ab} X_b u\rangle + \mathcal R(u) ,
\]
where $\mathcal R(u)$ contains the terms involving charges, odd tangent derivatives, and derivatives of coefficients. By the principal coefficient bounds,
\[
\begin{gathered}
 \Re \sum_{a, b} \langle X_a u, g^{ab} X_b u\rangle \ge \bigl(1 - C_k r_k - C_k(\varkappa_k + h)\bigr) \mathcal E_{\rm tan}(u) , \\
 \Bigl|\Im \sum_{a, b} \langle X_a u, g^{ab} X_b u\rangle\Bigr| \le C_k(r_k + \varkappa_k + h) \mathcal E_{\rm tan}(u) ,
\end{gathered}
\]
and, for every fixed $\varepsilon>0$, \eqref{e:cons-charge-adjoint} and Young's inequality give
\[
 |\mathcal R(u)| \le \varepsilon\mathcal E_{\rm tan}(u)
 +C_{\varepsilon,k,d,\varkappa_k}(r+h)^2\mathcal E_{\rm nor}(u)
 +C_{\varepsilon,k,d,\varkappa_k}h^{-2}\|u\|^2 .
\]
Fix $\varkappa_k$ sufficiently small for the ordinary tangent principal part. Use $\varepsilon=1/4$ for the real part and $\varepsilon=\varkappa_k$ for the imaginary part, then decrease $r_k$ and take $h\le r_k$ sufficiently small. Since $(r_k+h)^2\le4r_k^2\le4r_k$, this proves \eqref{e:cons-sectorial}, with the constants chosen after the coefficient metric and uniformly as the tube is decreased. In particular, its normal-energy loss can be absorbed by the flat normal Laplacian after a further decrease of $r_k$. A body weight $v^p$ adds first- and zeroth-order terms with bounded coefficients, since $\log v$ has bounded derivatives along the saddle manifold; the same estimates apply. Fixed degree weights $d_j$ change only the constants in odd multiplication, odd differentiation, and their adjoints, which proves the assertion about those metrics.
\end{proof}

\subsection{Gaussian separation}

To identify the actual heat with the Dirichlet heat, we need a lower bound for the real part of the Gaussian exponent between a point near the core of the tube and a point near its boundary. The bound must hold uniformly along the noncompact directions, and it must allow complex normal coordinates of small height, since \zcref{s:end} moves the normal coordinates to complex graphs. Recall from \zcref{d:tube-cycle} that the adapted real normal space of root $\sigma$ is $e^{-\iu \theta_\sigma}$ times the real form, which consists of the Hermitian matrices in the BB block, of $\iu$ times the Hermitian matrices in the FF block, and of free odd entries. Here $\theta_\sigma = \frac12 \arg c_\sigma$ is the phase of \eqref{e:tube-c}, and $|\theta_\sigma| \le C|E|$. For the body of a normal coordinate $U$ we write
\[
 U = e^{-\iu \theta_\sigma}(u + \iu w)
\]
on each root block, with $u$ and $w$ in the real form, and we call $u$ the real part and $w$ the height of $U$.

\begin{lemma}\label{l:cons-separation}
There exist universal constants $r_{\rm sep}, E_{\rm sep}, c > 0$ such that the following holds for $|E| \le E_{\rm sep}$. Let $x, x'$ be points of the real saddle manifold, and let $U, U'$ be normal coordinates with zero odd part, with real parts $u, u'$ and heights $w, w'$, such that $|U|, |U'| \le r_{\rm sep}$. Then
\begin{equation}\label{e:cons-separation}
 \Re \Str\bigl(R(x, U) - R(x', U')\bigr)^2
 \ge \tfrac14 \bigl(|u| - |u'|\bigr)^2 - 4 \bigl(|w|^2 + |w'|^2\bigr) + c \, s_E^2 \, \mathfrak d(x, x') ,
\end{equation}
where $\mathfrak d(x, x') \ge 0$ is a function that vanishes only for $x = x'$ and grows exponentially in the distance between the BB parts of $x$ and $x'$.
\end{lemma}

\begin{proof}
The scalar part $\kappa_E \Id$ of $R_*$ cancels in the difference, and we may replace $R_*$ by $-\iu s_E \Sigma$. It suffices to treat the two blocks separately, since the body of $\Str$ is the trace of the BB block minus the trace of the FF block.

We begin with the BB block, which carries the noncompact directions. Let $g, g' \in U(k, k)$ be representatives of the BB parts of $x$ and $x'$, and write $S = R_* + U$ and $S' = R_* + U'$ for the BB blocks, so that $R(x, U)^{\mathrm{BB}} = g S g^{-1}$. Conjugation by $g^{-1}$ does not change the trace, and we have
\[
 \Tr\bigl(g S g^{-1} - g' S' g'^{-1}\bigr)^2 = \Tr\bigl(S - g'' S' g''^{-1}\bigr)^2 , \qquad g'' = g^{-1} g' .
\]
We use the Cartan decomposition $g'' = k_1 e^A k_2$, with $k_1, k_2$ in the stabilizer $U(k) \times U(k)$ and $A$ Hermitian and off-diagonal. Replacing $S$ by $k_1^{-1} S k_1$ and $S'$ by $k_2 S' k_2^{-1}$ preserves $|u|$, $|u'|$, $|w|$, $|w'|$ and the block structure, and we may assume that $g'' = e^A$. Since $\Tr(S'^2) = \Tr((e^A S' e^{-A})^2)$, and since in $\Tr(S \, e^{\operatorname{ad}_A} S')$ only the even powers of $\operatorname{ad}_A$ contribute (odd powers map block-diagonal matrices to off-diagonal ones), we have
\begin{equation}\label{e:cons-sep-expansion}
 \Tr\bigl(S - e^A S' e^{-A}\bigr)^2 = \Tr(S - S')^2 - 2 \Tr\bigl(S (\cosh(\operatorname{ad}_A) - 1) S'\bigr) .
\end{equation}

We now compute the main term. On the BB block we have $R_* = -\iu s_E \Lambda$. Since $A \Lambda = -\Lambda A$, we have $\operatorname{ad}_A^2 \Lambda = 4 \Lambda A^2$, and by induction $(\cosh(\operatorname{ad}_A) - 1)\Lambda = \Lambda(\cosh(2A) - \Id)$. Therefore
\[
 - 2 \Tr\bigl(R_* (\cosh(\operatorname{ad}_A) - 1) R_*\bigr)
 = 2 s_E^2 \Tr\bigl(\cosh(2A) - \Id\bigr) = 2 s_E^2 \, \mathfrak d_B(A) ,
\]
where we define
\[
 \mathfrak d_B(A) = \Tr\bigl(\cosh(2A) - \Id\bigr) .
\]
The quantity $\mathfrak d_B(A)$ is real and nonnegative, since $A$ is Hermitian, and it vanishes only for $A = 0$ and grows exponentially in $\|A\|$.

Next, we bound the cross terms in \eqref{e:cons-sep-expansion}. Using that the operator $\operatorname{ad}_A^2$ is symmetric for the bilinear form $\Tr(Y Y')$, we find that the two terms that contain one factor $R_*$ are $2 \iu s_E \Tr(\Lambda(\cosh(2A) - \Id)U')$ and the same expression with $U$. The matrix $\Lambda(\cosh(2A) - \Id)$ is a positive matrix times a unitary one, with trace norm $\mathfrak d_B(A)$. It follows that
\[
 \begin{aligned}
 &\bigl|2 \iu s_E \Tr\bigl(\Lambda(\cosh(2A) - \Id)U'\bigr)\bigr|
 + \bigl|2 \iu s_E \Tr\bigl(\Lambda(\cosh(2A) - \Id)U\bigr)\bigr|\\
 &\qquad \le 2 s_E \bigl(\|U\| + \|U'\|\bigr) \mathfrak d_B(A) .
 \end{aligned}
\]
For the last term, we use that as an operator on Hilbert--Schmidt matrices,
\[
 \|\cosh(\operatorname{ad}_A) - 1\| \le \cosh(2\|A\|) - 1 \le \mathfrak d_B(A) ,
\]
which bounds that term by $2 \|U\| \|U'\| \mathfrak d_B(A)$. For $r_{\rm sep} \le s_0/8$, where $s_0 = \inf_{|E| \le 1/2} s_E$, the cross terms are at most $s_E^2 \mathfrak d_B(A)$ in absolute value.

It remains to bound $\Re \Tr(S - S')^2 = \Re \Tr(U - U')^2$. On a root block of type $\sigma$, we have
\[
 \begin{aligned}
 \Re \Tr\bigl(e^{-\iu \theta_\sigma}((u - u') + \iu (w - w'))\bigr)^2
 &= \cos(2\theta_\sigma) \bigl(\|u - u'\|^2 - \|w - w'\|^2\bigr)\\
 &\quad + 2 \sin(2\theta_\sigma) \Tr\bigl((u - u')(w - w')\bigr)\\
 &\ge \tfrac12 \|u - u'\|^2 - 2 \|w - w'\|^2 ,
 \end{aligned}
\]
where the inequality holds once $|\theta_\sigma| \le 1/10$, which follows from $|\theta_\sigma| \le C|E|$ for $E_{\rm sep}$ small. Since $\|u - u'\| \ge |\,|u| - |u'|\,|$, the BB block satisfies \eqref{e:cons-separation} with $\mathfrak d = \mathfrak d_B$, with the BB parts of $u$, $u'$, $w$, and $w'$.

The FF block is compact, and the argument is the same. The points of the FF block are $\iu$ times Hermitian matrices up to the shift by $\kappa_E$, and on the FF block $-\Tr$ is the positive part of $\Str$. In the Cartan decomposition of $U(2k)$ relative to the FF stabilizer, $A$ is anti-Hermitian, $A = \iu B$ with $B$ Hermitian, and $\cosh(2A) = \cos(2B)$. The main term becomes $2 s_E^2 \Tr(\Id - \cos(2B)) \ge 0$. The Cartan decomposition can be chosen with $\|B\| \le \pi/2$, and the cross terms are then bounded by a small multiple of the main term, as before. Adding the BB and FF blocks, and using $(x + y)^2 \le 2x^2 + 2y^2$ to combine the norms of the two blocks, we conclude that \eqref{e:cons-separation} holds.
\end{proof}

\subsection{Identification with the Dirichlet heat}

We now compare one link of the actual kernel with the Dirichlet evolution of the same generator. We state the comparison on moving normal graphs, which is the form used in \zcref{s:end}; the static case is the case of zero velocity.

Let $\psi$ be a smooth nonincreasing function on $[0, \infty)$, equal to one on $[0, 1]$ and to zero on $[4, \infty)$, let $\bar r > 0$, and set $\psi_{\bar r}(U) = \psi(\|U\|_{\rm HS}^2/\bar r^2)$. For a real normal direction $b$ and $\lambda \in [0, 1]$, we define the \emph{compact normal graph}
\begin{equation}\label{e:cons-graph}
 U_\lambda = U + \iu \lambda \psi_{\bar r}(U) b ,
 \qquad \rho_\lambda = \det \frac{\partial U_\lambda}{\partial U} .
\end{equation}
It moves only the body of the normal coordinate and is the identity outside a compact set; we evaluate functions of the normal variable at the complex points $U_\lambda$ instead of $U$. This is an analytic distortion of the kind used by Hunziker \cite{hunziker1986distortion}. The derivative $D\psi_{\bar r}$ has Hilbert--Schmidt operator norm at most $C/\bar r$, with $C$ independent of the matrix dimension, and $\partial U_\lambda/\partial U - \Id$ has rank one and norm at most $C|b|/\bar r$.

Fix a link $[t_0, t_0 + \tau_{\rm phys}]$ and numbers $\lambda_0, \lambda_1 \in [0, 1]$, and let $\lambda(t)$ interpolate linearly between them over the link. Let $\mathcal T_{\rm in} \subset \mathcal T_{\rm out}$ be the tubes of normal radii $r_{\rm in} < r_{\rm out}$, and suppose that $r_{\rm in} \le 3 r_{\rm out}/4$ and $16 \bar r \le r_{\rm out}$, $4\bar r \le r_{\rm in}$, so that the graphs are the identity outside $\mathcal T_{\rm in}$. Let $y = (g_0, \xi, U)$ denote a point of the group chart and $\dd y$ the chart measure, and set
\[
 R_\lambda(y) = R\bigl(g_0 \exp(\xi) K, U_\lambda\bigr) ,
 \qquad
 (\varpi \rho^{1/2})_\lambda(y) = \varpi(U_\lambda) \, \rho_\lambda(U)^{1/2}
\]
for the corresponding point of the complexified tube on the graph of parameter $\lambda$ and for the half-density of that graph. For a coefficient function $f$ supported in $\mathcal T_{\rm in}$, we define the \emph{pulled Gaussian evolution}
\begin{equation}\label{e:cons-pulled}
 u(t, y) = \int k_{t - t_0}\bigl(R_{\lambda(t)}(y), R_{\lambda_0}(y')\bigr) \,
 (\varpi \rho^{1/2})_{\lambda(t)}(y) \, (\varpi \rho^{1/2})_{\lambda_0}(y') \, f(y') \dd y' ,
 \qquad t > t_0 .
\end{equation}
To specify the half-density convention, write $\Phi_\lambda(U)=U_\lambda$ and define the graph pull on raw half densities by
\[
 (\mathcal P_\lambda F)(g_0,\xi,U)
 =\rho_\lambda(U)^{1/2}F(g_0,\xi,\Phi_\lambda(U)).
\]
For $\lambda_0>0$, the input in \eqref{e:cons-pulled} has the form $f=\mathcal P_{\lambda_0}F$, where $F$ is holomorphic in the normal variables wherever the graph is deformed. Thus $f/\rho_{\lambda_0}^{1/2}$ is the raw graph value; the second half-Jacobian needed for the graph measure is supplied by $f$. For $\lambda_0=0$ there is no holomorphy requirement on the input. This is the convention used in \zcref{l:end-energy}. The factor $\varpi$ has already been incorporated into the raw half density and into the generator $L_{\rm raw}=\Delta_{\rm nor}+L_H$ of \eqref{e:cons-decomposition}.

We let $v(t)$ solve the Dirichlet problem on $\mathcal T_{\rm out}$ for the pulled operator,
\begin{equation}\label{e:cons-moving}
 \begin{aligned}
 \partial_t v&=(L_t+V_t)v,\qquad v(t_0)=f,\\
 L_t&=\mathcal P_{\lambda(t)}L_{\rm raw}\mathcal P_{\lambda(t)}^{-1},\\
 V_t&=\mathsf v_t\cdot\nabla_U+\tfrac12\operatorname{div}_U\mathsf v_t,
 \qquad
 \mathsf v_t=(D\Phi_{\lambda(t)})^{-1}\partial_t\Phi_{\lambda(t)}.
 \end{aligned}
\end{equation}
Here the expression for $L_t$ means the differential operator obtained by the chain rule, including conjugation by $\rho_{\lambda(t)}^{1/2}$, and is extended coefficientwise to the real graph coordinate $U$.

\begin{lemma}\label{l:cons-identification}
At fixed rank $k$, let $2 r_{\rm out} \le \min(r_k, r_{\rm sep})$ and $|E| \le E_{\rm sep}$. There exist universal constants $c_1, c > 0$ such that the following holds for $|b| \le c_1 \bar r$. The forms of $L_t + V_t$ are sectorial on $\mathcal T_{\rm out}$, uniformly in $t$, and the Dirichlet problem \eqref{e:cons-moving} has a unique weak solution. For all $f$ as above and $t_0 \le t \le t_0 + \tau_{\rm phys}$,
\begin{equation}\label{e:cons-identification}
 \|\1_{\mathcal T_{\rm in}} (u(t) - v(t))\| \le C_k W^{C_k} e^{- c \, r_{\rm out}^2 W^2} \|f\| .
\end{equation}
The same holds in every fixed polynomial body weight, with $C_k$ depending on the weight.
\end{lemma}

\begin{proof}
We first derive the transport of a half density. Set $q(U)=b\cdot\nabla_U\psi_{\bar r}(U)$, which is real. The rank-one determinant and inverse identities give
\begin{equation}\label{e:cons-graph-velocity}
 \rho_\lambda=1+\iu\lambda q,
 \qquad
 \mathsf v_t=\frac{\iu\lambda'(t)\psi_{\bar r}b}{1+\iu\lambda(t)q},
 \qquad
 \|\mathsf v_t\|_\infty\le|\lambda'(t)b|.
\end{equation}
In particular $\Re\rho_\lambda=1$, so its square root is the branch continuous from $\rho_0^{1/2}=1$. The Jacobian identity $\partial_t\rho_\lambda=\operatorname{div}_U(\rho_\lambda\mathsf v_t)$ implies
\[
 \dot{\mathcal P}_\lambda\mathcal P_\lambda^{-1}
 =\mathsf v_t\cdot\nabla_U+
 \tfrac12\bigl(\partial_t\log\rho_\lambda
              -\mathsf v_t\cdot\nabla_U\log\rho_\lambda\bigr)
 =V_t.
\]
The second term in parentheses is required because the transport field also differentiates the half-Jacobian. The full ambient half-density pull is $\mathcal P_\lambda M_\varpi$; $M_\varpi$ is independent of $t$, so it adds no term to $\dot{\mathcal P}_\lambda\mathcal P_\lambda^{-1}$.

For $s>0$, the integral of $k_s(S,\cdot)$ against the fixed input graph in \eqref{e:cons-pulled} is coefficientwise holomorphic in a sufficiently small complex neighborhood of each output point $S_0=R_{\lambda(t)}(y)$ of the tube. To see this, let $x$ be the saddle coordinate of $S_0$. By \zcref{l:cons-separation} and the smallness of the graph height, the real part of $\Str(S_0-R_{\lambda_0}(y'))^2$ is bounded below by $c\mathfrak d(x,x')-C$. A sufficiently small complex perturbation of $S_0$ preserves this bound with a smaller positive coefficient of $\mathfrak d$: its additional terms are bounded by $C|S-S_0|(1+\mathfrak d(x,x'))$. Every fixed derivative in $S$ or $s$, including the finite odd expansion, introduces only a polynomial in $\mathfrak d$ and is absorbed by this orbit decay. Since the input has bounded normal support and the tangent measure grows at most exponentially in distance, the resulting kernels are locally uniformly in $L^2$ in the input variable, also in each fixed polynomial body weight. Cauchy--Schwarz therefore permits differentiation under the integral for the allowed $L^2$ inputs, uniformly for $s$ in compact subsets of $(0,\infty)$. The integral solves $\partial_s=\Delta_S$ on these neighborhoods. Apply the preceding chain rule to this integral, first absorbing $\varpi$ into its raw half density. We obtain $\partial_tu=(L_t+V_t)u$ classically on $\mathcal T_{\rm out}$.

We will also use the exact velocity form. In an orthonormal coefficient frame, ordinary integration by parts gives, for compactly supported $f,g$,
\begin{equation}\label{e:cons-velocity-form}
 \int\sum_I\overline{f_I}(V_tg)_I\dd y
 =\tfrac12\int\mathsf v_t\cdot\sum_I
 \bigl(\overline{f_I}\nabla_Ug_I
       -(\nabla_U\overline{f_I})g_I\bigr)\dd y.
\end{equation}
This identity extends to $H^1_0$ coefficient vectors. It is valid for the complex field $\mathsf v_t$ and any of our fixed positive coefficient metrics. A body weight commutes with $V_t$. By \eqref{e:cons-graph-velocity}, for every $\varepsilon>0$,
\begin{equation}\label{e:cons-velocity-bound}
 |\langle u,V_tu\rangle|
 \le\varepsilon\mathcal E_{\rm nor}(u)
       +\frac{|\lambda'b|^2}{4\varepsilon}\|u\|^2.
\end{equation}
Thus differentiating the Jacobian introduces no separate loss in this energy estimate.

We now bound $u$ near the boundary of $\mathcal T_{\rm out}$. We set $d = r_{\rm out} - r_{\rm in}$, and we note that $d \ge r_{\rm out}/4$, since $r_{\rm in} \le 3 r_{\rm out}/4$. Let $\tilde \chi$ be a smooth real function of $|U|$, equal to one where $|U| \le r_{\rm in} + d/3$ and to zero where $|U| \ge r_{\rm in} + 2d/3$, and let $\mathcal A$ be the collar where $\nabla \tilde \chi \ne 0$. For an output point in $\mathcal A$ and an input point in the support of $f$, the real parts of the normal coordinates satisfy $|u| - |u'| \ge d/3$. The output point has height zero, since the graph is the identity there, and the input point has height at most $|b| \le c_1 \bar r \le c_1 r_{\rm out}/16$. By \zcref{l:cons-separation}, the real part of the exponent $\Str(\cdot)^2/(4s)$ of $k_s$ is at least
\[
 \frac{1}{4s}\Bigl(\frac{d^2}{36} - \frac{c_1^2 r_{\rm out}^2}{64} + c s_E^2 \mathfrak d(x, x')\Bigr)
 \ge \frac{1}{4s}\Bigl(\frac{r_{\rm out}^2}{1200} + c s_E^2 \mathfrak d(x, x')\Bigr)
\]
for $c_1 \le 1/10$.

The nilpotent part of the exponent is a polynomial in the odd variables whose coefficients are bounded by $C_k(1 + \mathfrak d)$. Its exponential is a finite sum, bounded by $C_k s^{-C_k}$ times a polynomial in $\mathfrak d$, and a fraction of $e^{-c s_E^2 \mathfrak d/(4s)}$ absorbs the polynomial. The same holds for one derivative of the kernel in the output variable. Once $W$ is large, the function $s \mapsto s^{-C_k} e^{-r_{\rm out}^2/(9600 s)}$ is increasing on $(0, \tau_{\rm phys}]$, and $\mathfrak d$ grows exponentially in the distance on the saddle manifold while the invariant measure grows at most exponentially. Combining these bounds with Schur's test, we obtain
\begin{equation}\label{e:cons-collar}
 \sup_{t_0 < t \le t_0 + \tau_{\rm phys}} \bigl(\|\1_{\mathcal A} u(t)\| + \|\1_{\mathcal A} \nabla u(t)\|\bigr)
 \le C_k W^{C_k} e^{-r_{\rm out}^2 W^2/4800} \|f\| ,
\end{equation}
where we used $\tau_{\rm phys} = (2W^2)^{-1}$. A body weight $v^p$ changes only the constant, since $v$ grows at most exponentially in the distance.

Next, we show that the forms are sectorial. The ordinary part of $\Delta_{\rm nor}$ has constant coefficient matrix $D_E=\bigoplus_\sigma e^{2\iu\theta_\sigma}\Id$. If $J_\lambda=D\Phi_\lambda$, its principal coefficient on the graph is $J_\lambda^{-1}D_EJ_\lambda^{-T}$; this formula also allows the graph to mix root blocks. Its distance from $D_E$ is at most $C|b|/\bar r\le Cc_1$, so its form has real part at most $-\frac12\mathcal E_{\rm nor}(u)$ for $c_1$ and $|E|$ small. Differentiating $J_\lambda^{-1}$ and the half-Jacobian also gives first-order and zeroth-order coefficients. All derivatives required here are bounded at fixed $\bar r$, uniformly for $|b|\le c_1\bar r$, and their lower-order form costs are included in $C_k(\bar r)$ below.

The horizontal part satisfies \eqref{e:cons-sectorial}, since the normal coordinates of the graph have norm at most $r_{\rm out} + |b| \le 2 r_{\rm out} \le r_k$, and its normal energy term $C_k r_k \mathcal E_{\rm nor}$ is at most $\frac14 \mathcal E_{\rm nor}$ once $r_k$ is small. The odd normal part of $\Delta_{\rm nor}$ is a finite matrix of norm $C_k h^{-2}$ in the standardized metric. Since $|\lambda'|\le\tau_{\rm phys}^{-1}$, \eqref{e:cons-velocity-bound} with $\varepsilon=1/8$ gives
\[
 |\langle u,V_tu\rangle|
 \le\tfrac18\mathcal E_{\rm nor}(u)
       +C\tau_{\rm phys}^{-2}|b|^2\|u\|^2.
\]
The forms are therefore bounded on the form domain of the Dirichlet problem, which is $H^1_0(\mathcal T_{\rm out})$ with coefficients in the finite exterior space, and satisfy a G\aa rding inequality with constant
\[
 C_{\rm G} \le C_k(\bar r) h^{-2} + C\tau_{\rm phys}^{-2}|b|^2,
 \qquad C_{\rm G} \tau_{\rm phys} \le C_k(\bar r) + C W^2 |b|^2 ,
\]
where the static lower-order graph terms are absorbed into $C_k(\bar r)$. The form identity \eqref{e:cons-velocity-form} also bounds the sesquilinear velocity form on $H^1_0$, without a derivative-of-Jacobian term. By the theorem of Lions on evolution equations for time-dependent forms \cite{lions1961equations}, the Dirichlet problem \eqref{e:cons-moving} has a unique weak solution, and its evolution operators $\mathcal D(t, s)$ satisfy the energy inequality $\|\mathcal D(t, s)\| \le e^{C_{\rm G} (t - s)}$.

We now compare, first for smooth $f$. The function $w = \tilde \chi u$ lies in the form domain and satisfies
\[
 \partial_t w = (L_t + V_t) w - [L_t + V_t, \tilde \chi] u ,
\]
where the commutator is a first-order operator with coefficients supported in $\mathcal A$. The graph and its velocity are the identity and zero, respectively, on this outer collar, so $[V_t,\tilde\chi]=0$ there.

We next check that $w(t) \to f$ as $t \downarrow t_0$. Let $\mathbf Q_\lambda = D R_\lambda^T \, D R_\lambda$ denote the pullback of the bilinear form $\Str$ by the parametrization $y \mapsto R_\lambda(y)$ of the graph of the tube, and let $s = t - t_0$. In the integral \eqref{e:cons-pulled}, the exponent is $-(y - y')^T \mathbf Q_\lambda(y) (y - y')/(4s)$ up to cubic terms in $y - y'$. The real part of $\mathbf Q_\lambda$ is positive definite near the real tube, and the Laplace method shows that the integral tends to $f(y) \, (\varpi^2 \rho)(y) \Ber(\mathbf Q_\lambda(y))^{-1/2}$, where the branch is fixed by continuity from the real tube and the constants of the Gaussian are the normalized ambient ones, since the flat Gaussian has integral one. By \zcref{l:tube-volume}, the holomorphic Jacobian of the parametrization in the chart satisfies
\[
 \Ber(\mathbf Q_\lambda)^{1/2} = \Ber(D R_\lambda) = \varpi^2 \rho_\lambda ,
\]
and the limit is $f(y)$, in $L^2$ for smooth $f$.

By uniqueness of weak solutions, Duhamel's formula holds,
\[
 w(t) - v(t) = - \int_{t_0}^t \mathcal D(t, s) [L_s + V_s, \tilde \chi] u(s) \dd s .
\]
Using \eqref{e:cons-collar} and the energy inequality, we obtain
\[
 \|w(t) - v(t)\| \le C_k W^{C_k} e^{C W^2 |b|^2 - r_{\rm out}^2 W^2/4800} \|f\| .
\]
The exponent is at most $-r_{\rm out}^2 W^2/9600$ once $c_1$ is small enough, since $|b| \le c_1 r_{\rm out}/16$. The last display implies \eqref{e:cons-identification} for smooth $f$, since $w = u$ on $\mathcal T_{\rm in}$.

For general $f$, we approximate by smooth functions $f_n$. The evolutions $v$ depend continuously on $f$, by the energy inequality. Applied to $f_n$, the bound \eqref{e:cons-identification} implies that
\[
 \|\1_{\mathcal T_{\rm in}} u_n(t)\| \le \|v_n(t)\| + C_k W^{C_k} e^{-c r_{\rm out}^2 W^2} \|f_n\| ,
\]
and the operators $f \mapsto \1_{\mathcal T_{\rm in}} u(t)$ are therefore uniformly bounded on smooth functions and extend by continuity. This completes the proof of \eqref{e:cons-identification} for all $f$.
\end{proof}

\subsection{The heat over one link}

We now prove the one-link bound for the gauged generator used in the consistency calculation. In the symmetric normal gauge of \zcref{s:tube}, vectors carry the Wick metric of \zcref{s:tube-oscillator}, and the Gaussian gauge $\gamma_h$ relates it to the flat metric. We define the gauged generator
\begin{equation}\label{e:cons-gauged}
 \mathcal L_h = \gamma_h^{-1} \bigl(\Delta_{\rm nor} + L_H(U)\bigr) \gamma_h = L_{N, h} + L_{H, h} ,
 \qquad
 L_{N, h} = \gamma_h^{-1} \Delta_{\rm nor} \gamma_h ,
 \quad
 L_{H, h} = L_H(U) .
\end{equation}
The second identity holds because all normal derivatives of $L_H(U)$ come from the normal charges, which annihilate the normal class function $\gamma_h$ of \zcref{l:tube-class}. We let $L_{H, 0}$ denote the operator $L_H(0)$ acting on tangent functions. On vectors that are invariant under the normal charges, all normal derivatives of $L_H(0)$ vanish, and by \zcref{l:cons-sectorial}\ref{i:cons-sect-chart}, the ordinary second-order part of $L_{H, 0}$ is given by the inverse of the orbit metric $4 s_E^2 \Str(Y Y')$ at the saddle manifold. In the balanced signature, \zcref{l:tube-casimir} shows that $L_{H, 0} = -(2 s_E^2)^{-1} \mathsf C_k$ as operators on superfunctions on $\mathcal M_k$, odd coefficients included.

With the half-weight $w_0^{1/2}$ and the invariant cutoff $\chi = \chi_{\rm inv}$ of \zcref{s:tube-cutoff}, define the Dirichlet versions of the unsourced and frozen symmetric steps by
\begin{equation}\label{e:cons-steps}
 T_h^{\rm D} = \chi w_0^{1/2} \, e^{\tau_{\rm phys} \mathcal L_h} \, w_0^{1/2} \chi ,
 \qquad
 \mathbf F_h^{\rm D} = \chi w_0^{1/2} \, e^{\tau_{\rm phys} L_{N, h}} \, w_0^{1/2} \chi .
\end{equation}
Here $e^{t \mathcal L_h}$ and $e^{t L_{N, h}}$ denote the Dirichlet evolutions on a fixed tube slightly larger than the support of $\chi$. We retain $T_h$ and $\mathbf F_h$ for the actual Gaussian steps of \eqref{e:tube-table}. Write $B_h(t)$ for the free frozen normal heat on the whole normal space, with the same differential expression $L_{N,h}$. Thus
\[
 \mathbf F_h=\chi w_0^{1/2} B_h(\tau_{\rm phys})w_0^{1/2}\chi .
\]

The fixed gap between $\operatorname{supp}\chi$ and the Dirichlet boundary gives
\[
 \|\mathbf F_h-\mathbf F_h^{\rm D}\|+\|T_h-T_h^{\rm D}\|
 \le C_k W^{C_k}e^{-cW^2+CW},
\]
in every fixed body weight. For the normal step this is the Gaussian boundary estimate; for the full step it is \zcref{l:cons-identification} with the static graph $\lambda_0=\lambda_1=0$, applied between the cutoffs. The factor $e^{CW}$ bounds the Gaussian gauges on the fixed tube. These errors are smaller than every power of $h$. We keep them in the consistency calculation so that the exact fixed-state identity for the original $\mathbf F_h$ remains available.

\begin{lemma}\label{l:cons-short-heat}
At fixed rank and fixed cutoff radius $r \le r_k$, for every body weight $p$ there exists $C_p$ such that, in the Wick metric with body weight $v^p$,
\begin{equation}\label{e:cons-short-heat}
 \sup_{0 \le t \le \tau_{\rm phys}} \|e^{t \mathcal L_h}\| \le \exp\bigl(C_p \tau_{\rm phys} h^{-2}\bigr) \le 2
\end{equation}
for all sufficiently small $h$. The same base-norm bound holds for the Dirichlet frozen normal heat $e^{t L_{N,h}}$ and for the free frozen normal heat $B_h(t)$. The free heat also satisfies
\begin{equation}\label{e:cons-free-graph}
 \|B_h(t)\|_{\mathcal G^m\to\mathcal G^m}\le e^{C_m t h^{-2}},
 \qquad 0\le t\le\tau_{\rm phys},
\end{equation}
for each fixed prescribed graph order $m$. Consequently, for every vector $g$ in the domain of $\mathcal L_h$ and $0 \le t \le \tau_{\rm phys}$,
\begin{equation}\label{e:cons-generator-bound}
 \|(e^{t \mathcal L_h} - \Id) g\| \le 2 t \, \|\mathcal L_h g\| .
\end{equation}
\end{lemma}

\begin{proof}
We transport the positive Wick metric through the full Gaussian gauge. For one standardized odd pair, write $F=a+b\alpha+c\beta+d\alpha\beta$. By \zcref{d:tube-wick},
\[
 \|F\|_{\rm W}^2=|a-d|^2+|b|^2+|c|^2+|d|^2.
\]
The odd Gaussian factor is $\gamma_F=1-\alpha\beta/2$, so
\[
 \|\gamma_F^{-1}F\|_{\rm W}^2
 =\tfrac12|a|^2+|b|^2+|c|^2+2|d|^2.
\]
For $M$ odd pairs the tensor product of these metrics is the flat positive coefficient metric
\begin{equation}\label{e:cons-raw-metric}
 |F|_*^2=\sum_I2^{|I|-M}|F_I|^2
\end{equation}
in standardized odd normal monomials; the tangent degree metric is unchanged. Multiplication by $\gamma_h$ is therefore unitary from the positive Wick space to flat ordinary $L^2$ with metric \eqref{e:cons-raw-metric}, after a common scalar normalization of the ordinary measure. It also preserves the Dirichlet boundary condition and commutes with the body weight $v^p$. Thus $\mathcal L_h$ is unitarily equivalent to $\Delta_{\rm nor}+L_H(U)$ in this flat positive metric.

We apply the degree-weighted version of \zcref{l:cons-sectorial}; this uses its coefficient and adjoint estimates directly in \eqref{e:cons-raw-metric}, rather than transferring a numerical-range bound by equivalence of norms. The ordinary part of $\Delta_{\rm nor}$ has form bounded above by $-c_0\mathcal E_{\rm nor}$, since its root coefficients are $e^{2\iu\theta_\sigma}$ with $\cos 2\theta_\sigma$ bounded below. Its odd part is a finite matrix of norm $C_kh^{-2}$. Fix a common coefficient metric and then decrease the fixed tube radius using the unweighted estimates, so that the normal-energy loss in \zcref{l:cons-sectorial} is at most $c_0\mathcal E_{\rm nor}/2$. Conjugating by $v^p$ adds only first-order and zeroth-order terms, since $\log v$ has bounded tangent derivatives and is independent of $U$. By \eqref{e:cons-charge-adjoint} and Young's inequality, these terms are bounded by any fixed small fraction of the two gradient energies plus $C_ph^{-2}\|F\|_*^2$. Thus the tube radius remains independent of $p$, and in every fixed body weight we obtain
\[
 \Re\langle F,(\Delta_{\rm nor}+L_H)F\rangle_*
 \le -c\bigl(\mathcal E_{\rm nor}(F)+\mathcal E_{\rm tan}(F)\bigr)
       +C_ph^{-2}\|F\|_*^2.
\]
Unitary transport and the Dirichlet energy inequality give $\|e^{t\mathcal L_h}\|\le e^{C_pth^{-2}}$, with no norm-equivalence prefactor. Omitting $L_H$ gives the same base estimate for both frozen normal evolutions, on the tube and on the whole normal space. Since $\tau_{\rm phys}=h^4/2$, this proves \eqref{e:cons-short-heat}.

For the free normal heat on $\mathcal G^m$, work first on the whole-space Schwartz core. The generator is $h^{-2}$ times a quadratic oscillator polynomial. Each monomial changes the number $n$ by at most two with amplitude $O(n+1)$. Consequently
\[
 \bigl\|[(\mathbf N+1)^m,L_{N,h}](\mathbf N+1)^{-m}\bigr\|\le C_mh^{-2}.
\]
Conjugating by $(\mathbf N+1)^m$ adds this bounded operator to the base generator. The base energy estimate, followed by closure, proves \eqref{e:cons-free-graph}. This graph-space argument concerns the free heat and uses no Dirichlet boundary integration. Finally, \eqref{e:cons-generator-bound} follows from
\[
 (e^{t \mathcal L_h} - \Id) g = \int_0^t e^{\sigma \mathcal L_h} \mathcal L_h g \dd \sigma
\]
and \eqref{e:cons-short-heat}.
\end{proof}

The bound \eqref{e:cons-short-heat} is of order one for a single link and cannot be iterated over the $h^{-4}$ links of the chain. The reason is that the generator of the heat in the finitely many odd normal coordinates is nilpotent; \zcref{r:stab-fock} explains why no metric makes the gauged generator dissipative. The iterable bound \ref{i:cons-stability} comes instead from the kernel of the step.

\section{The tangent generator}\label{s:cons-tangent}

We return to the balanced signature $p=k$ for the remainder of this chapter.

In this section we identify the generator that the adapted chain produces on the tangent variables. The product limit of \zcref{t:cons-limit} needs this identification. The consistency estimate of \zcref{s:cons-consistency} expresses one adapted step on the invariant normal line through the horizontal operator $L_{H, 0}$ and the source potential, combined into the operator $L^{\rm tan}_h$ below. \zcref[S]{p:sigma-regular} constructs the limit semigroup once $L^{\rm tan}_h$ is known to be a multiple of the generator of the sigma model. The identification rests on \zcref{l:tube-casimir}, which shows that $L_{H, 0} = -(2 s_E^2)^{-1} \mathsf C_k$. \zcref[S]{l:asm-time} below combines this identity with the time $\tau_{\rm phys}$ of one link and with the source factor. As a consequence, $j$ steps of the chain run the semigroup of the sigma model for the time $j/N$.

Recall the generator of the sigma model from \eqref{e:sigma-generator},
\begin{equation}\label{e:asm-generator}
 \mathsf G_{X, \Gamma} = X \mathsf C_k + \pi \Str(Q \Gamma) ,
\end{equation}
where $\mathsf C_k$ is the Casimir operator of \zcref{d:sigma-casimir}, $Q$ is the field of \zcref{d:sigma-target}, $\Gamma$ is the source supermatrix, and the second term acts by multiplication. Recall also the operator $L_{H, 0}$, defined after \eqref{e:cons-gauged} as $L_H(0)$ acting on tangent functions, and the source potential $V_h$, defined by $s_\Gamma = e^{-\delta_W V_h}$ on the tube. We let $V_0$ denote the value of $V_h$ at $U = 0$, a function of the tangent variables that acts on tangent functions by multiplication, and we set
\[
 L^{\rm tan}_h = \frac{\tau_{\rm phys}}{\delta_W} L_{H, 0} - V_0 = \tfrac12 L_{H, 0} - V_0 .
\]
We will show in \zcref{p:cons-consistency} that, for compactly supported smooth tangent functions $f$,
\[
 A_h (\Omega_h \otimes f) = \Omega_h \otimes f + \delta_W \, \Omega_h \otimes L^{\rm tan}_h f + O(\delta_W h) \|f\|_{p', m} ,
\]
where $\|f\|_{p', m}$ is the tangent norm of \zcref{s:cons-consistency}. In this expansion, the term $\tau_{\rm phys} L_{H, 0}$ comes from one heat link, which acts on $\Omega_h \otimes f$ as $\Omega_h \otimes e^{\tau_{\rm phys} L_{H, 0}} f$ up to the error, and the term $\delta_W V_0$ comes from the source factor $e^{-\delta_W V_0}$ of one onsite weight on the saddle manifold.

\begin{lemma}\label{l:asm-time}
In the balanced signature $p=k$, we have
\begin{equation}\label{e:asm-time}
 N \delta_W L^{\rm tan}_h = - \mathsf G_{X_N(E), \Gamma} .
\end{equation}
Consequently, $j$ steps of the adapted chain correspond to the macroscopic time $j/N$ of the semigroup $e^{-t \mathsf G_{X_N(E), \Gamma}}$.
\end{lemma}

\begin{proof}
We begin with the tangent part. As in \zcref{s:tube-operator}, we identify the tangent functions with the superfunctions on $\mathcal M_k$ through $Q$, so that $R(x, 0) = \kappa_E \Id - \iu s_E Q$ on the balanced saddle manifold. By \zcref{l:tube-casimir}, applied to $L_{H, 0} = L_H(0)$ on these functions, and since $\tau_{\rm phys} = (2 W^2)^{-1}$, we have
\begin{equation}\label{e:cons-casimir-multiple}
 L_{H, 0} = -\frac{1}{2 s_E^2} \, \mathsf C_k ,
 \qquad
 \tau_{\rm phys} L_{H, 0} = -\frac{1}{4 s_E^2 W^2} \, \mathsf C_k .
\end{equation}
Using $4 s_E^2 = 4 - E^2$, we obtain
\[
 N \tau_{\rm phys} L_{H, 0} = - \frac{N}{(4 - E^2) W^2} \, \mathsf C_k = - X_N(E) \mathsf C_k ,
\]
where in the last step we used the definition of $X_N(E)$ in \eqref{e:scaling}.

We next compute the source term. Recall from \eqref{e:rep-weight} that one onsite weight carries the source factor $e^{-\iu \eta_0 \Str(S \Gamma)}$, where $\eta_0 = a_N^{-1}$ by \zcref{d:rep-sources}. On the saddle manifold we have $S = \kappa_E \Id - \iu s_E Q$, and $\Str \Gamma = 0$, since $\sum_j u_j = 0$ for the source supermatrix $\Gamma = \Gamma(\mathbf u, \mathbf b)$. Therefore
\[
\begin{gathered}
 \delta_W V_0 = \iu \eta_0 \Str\bigl( (\kappa_E \Id - \iu s_E Q) \Gamma \bigr) = \frac{s_E}{a_N} \Str(Q \Gamma) , \\
 N \delta_W V_0 = \frac{N s_E}{a_N} \Str(Q \Gamma) = \pi \Str(Q \Gamma) ,
\end{gathered}
\]
where we used $a_N = N \rho(E)$ and $\pi \rho(E) = s_E$. Combining the two computations with $N \delta_W L^{\rm tan}_h = N \tau_{\rm phys} L_{H, 0} - N \delta_W V_0$ and \eqref{e:asm-generator}, we obtain \eqref{e:asm-time}.
\end{proof}

\begin{remark}\label{r:cons-link-variance}
The constant in \eqref{e:cons-casimir-multiple} can also be read off, heuristically, from the variance of a single link, which explains the time $(4 s_E^2 W^2)^{-1}$ of \zcref{s:sigma-heuristic}. In one bosonic retarded--advanced plane, write $Q = e^{2Y} \Lambda$ with $Y = \bigl(\begin{smallmatrix} 0 & z \\ \bar z & 0 \end{smallmatrix}\bigr)$ and $z \in \C$. By \eqref{e:sigma-body-metric}, the real and imaginary parts of $2z$ are orthonormal coordinates at $\Lambda$. To first order, the saddle point $\kappa_E \Id - \iu s_E Q$ moves by $-2 \iu s_E Y \Lambda$, and since $\Lambda Y \Lambda = -Y$, the link factor of \zcref{d:rep-chain} restricted to this displacement is
\[
 \exp\Bigl( -\frac{W^2}{2} \Str\bigl( (2 \iu s_E Y \Lambda)^2 \bigr) \Bigr) = \exp\bigl( -4 s_E^2 W^2 |z|^2 \bigr) .
\]
Each real component of $2z$ therefore has variance $(2 s_E^2 W^2)^{-1}$ under one link. This is the variance $2t$ of the heat semigroup of $-\mathsf C_k$, whose body is $\Delta_{\mathcal M_k^0}$, at the time $t = (4 s_E^2 W^2)^{-1}$ of \eqref{e:cons-casimir-multiple}.
\end{remark}

\section{Consistency}\label{s:cons-consistency}

We now prove consistency on the line of vectors $\iota_h f = \Omega_h \otimes f$. Since $\Omega_h$ is invariant under the normal charges by \zcref{l:cons-fixed-state}, the product $\Omega_h(U) f(g_0, \xi)$ is invariant under the body stabilizer in the group chart, and $\Omega_h \otimes f$ is a well-defined function on the tube. For $p' \in \R$ and an integer $m \ge 0$, we define the tangent norm
\[
 \|f\|_{p', m} = \sum_{j \le m} \ \sum_{a_1, \dots, a_j} \|v^{p'} \mathbf D_{a_1} \cdots \mathbf D_{a_j} f\| ,
\]
where the $\mathbf D_a$ run over the left-invariant fields $X_a$ and the odd tangent derivatives. It is finite for compactly supported smooth tangent functions.

We will need the following bounds for the normal heat applied to the fixed state. Choose a second invariant normal cutoff $\rho$ equal to one on a neighborhood of $\operatorname{supp}\chi$, with support strictly inside the enlarged Dirichlet tube. It includes its nilpotent terms, as do the cutoffs of \zcref{s:tube-cutoff}. We localize the free heat with $\rho$ so that normal-charge invariance and oscillator graph norms are retained, while every vector used below has compact Dirichlet support.

\begin{lemma}\label{l:cons-inner-normal}
For $0 \le s \le \tau_{\rm phys}$, set $g_h=w_0^{1/2}\chi\Omega_h$ and $\Omega_{h,s}=\rho B_h(s)g_h$. Then $\Omega_{h,s}$ is invariant under the normal charges, has compact support in the enlarged tube, and for each fixed prescribed graph order $m$,
\begin{equation}\label{e:cons-inner-normal}
 \|U \Omega_{h, s}\|_{\mathcal G^m} \le C h ,
 \qquad
 \|\Omega_{h, s} - \Omega_h\|_{\mathcal G^m} \le C h^2 .
\end{equation}
Here $U$ denotes an ordinary or odd unscaled normal coordinate.
Moreover, with $L_{N,h}$ acting by its differential expression on these compactly supported vectors,
\begin{equation}\label{e:cons-normal-defect}
 (\partial_s-L_{N,h})\Omega_{h,s}=R_{h,s},
 \qquad
 R_{h,s}=-[L_{N,h},\rho]B_h(s)g_h,
 \qquad
 \sup_{0\le s\le\tau_{\rm phys}}\|R_{h,s}\|_{\mathcal G^m}=O(h^L)
\end{equation}
for every prescribed $m$ and $L$.
\end{lemma}

\begin{proof}
The free normal heat, the half-weight $w_0^{1/2}$, and the invariant cutoffs commute with the normal charges. Since $\Omega_h$ is invariant, so is $\Omega_{h,s}$. For the second bound, recall that $w_0^{1/2}(0) = 1$ and that $w_0^{1/2}$ has a critical point at the origin, since the onsite weight $w_0$ has one at the saddle. Hence $w_0^{1/2} - 1 = O(|U|^2)$ on the tube, and since $U = O(h |Z|)$,
\[
 \|(w_0^{1/2} \chi - 1) \Omega_h\|_{\mathcal G^m}
 \le C \bigl\| |U|^2 \Omega_h\bigr\|_{\mathcal G^m} + \|(\chi - 1) \Omega_h\|_{\mathcal G^m}
 \le C h^2 \|\Omega_h\|_{\mathcal G^{m + 1}} + C h^{2} ,
\]
where in the last step we used \eqref{e:cons-annuli} for the cutoff. The whole-space generator $L_{N,h}$ is bounded from $\mathcal G^{m+1}$ to $\mathcal G^m$ by $C_mh^{-2}$. By \eqref{e:cons-free-graph}, for sufficiently small $h$,
\[
 \|(B_h(s)-\Id)g\|_{\mathcal G^m}
 \le 2s\|L_{N,h}g\|_{\mathcal G^m}
 \le C_m s h^{-2}\|g\|_{\mathcal G^{m+1}}.
\]
The fixed physical cutoff $\rho$ is uniformly bounded on each prescribed $\mathcal G^m$: its standardized derivatives gain powers of $h$, and its nilpotent coefficients are finite cutoff derivatives. Since $\rho g_h=g_h$, we have $\Omega_{h,s}-\Omega_h=\rho(B_h(s)-\Id)g_h+(g_h-\Omega_h)$. The preceding bounds and \eqref{e:cons-state-bounds} therefore give the second estimate. For the first, each unscaled normal coordinate is $h$ times a standardized one, which is bounded from $\mathcal G^{m + 1}$ to $\mathcal G^m$. Using the second estimate with $m + 1$ in place of $m$, we obtain
\[
 \|U \Omega_{h, s}\|_{\mathcal G^m} \le C h \|\Omega_{h, s}\|_{\mathcal G^{m + 1}} \le C h .
\]

Differentiating $\rho B_h(s)g_h$ gives the defect identity. Its commutator is supported where $\rho$ varies, at a fixed positive normal distance from $\operatorname{supp}g_h\subset\operatorname{supp}\chi$. The differentiated free Gaussian kernel there is bounded by a fixed power of $h^{-1}$ times $e^{-c/h^4}$, uniformly for $0<s\le h^4/2$. Gaussian gauge factors on the fixed tube cost at most $e^{C/h^2}$. The same bounds hold after the finitely many derivatives and polynomial factors that define a prescribed graph norm. Thus the defect is $O(h^L)$ for every prescribed $m,L$; at $s=0$ it vanishes by the separation of supports. This proves \eqref{e:cons-normal-defect}.
\end{proof}

The horizontal operator leaves the invariant normal line only at order $h$, as the following lemma shows.

\begin{lemma}\label{l:cons-horizontal-vacuum}
Let $\Omega$ be a normal vector that is invariant under the normal charges, with $\|U\Omega\|_{\mathcal G^m} \le C h$ and $\|\Omega\|_{\mathcal G^{m}} \le C$, for a sufficiently large prescribed order $m$. Then for all compactly supported smooth tangent functions $f$,
\begin{equation}\label{e:cons-horizontal-vacuum}
 L_{H, h} (\Omega \otimes f) = \Omega \otimes L_{H, 0} f + O(h) \|f\|_{p', 2} ,
\end{equation}
in every body weight $p$ with $p' = p + C$. In particular this holds for $\Omega = \Omega_h$ and for $\Omega = \Omega_{h, s}$.
\end{lemma}

\begin{proof}
We use the structure of $L_H(U)$ described in the proof of \zcref{l:cons-sectorial}\ref{i:cons-sect-chart}. Its normal derivatives are normal charges, which annihilate $\Omega$. When a normal charge falls instead on a coefficient of $L_H(U)$, the result is the derivative of that coefficient along $[\mathfrak e, U]$ for some $\mathfrak e \in \mathfrak k$, which carries one factor of $U$. By analyticity in $U$, each remaining coefficient differs from its value at $U = 0$ by a function that carries one factor of an ordinary or odd normal coordinate. Every term of $L_{H, h}(\Omega \otimes f) - \Omega \otimes L_{H, 0} f$ is therefore a sum of products
\[
 (\phi(U) U_j \Omega) \otimes (\mathbf D f) ,
\]
where $\phi$ is bounded with bounded derivatives on the tube, $U_j$ is a normal coordinate and $\mathbf D$ is a product of at most two tangent derivatives. Each term is $O(h) \|f\|_{p', 2}$, since multiplication by $\phi$ is bounded on $\mathcal G^m$ and $\|U_j \Omega\|_{\mathcal G^m} \le C h$. The body weight accounts for the coefficients of the odd tangent part, which are bounded in the group chart. For $\Omega = \Omega_h$, the hypotheses follow from \zcref{l:cons-fixed-state}, since $U = O(h |Z|)$, and for $\Omega = \Omega_{h, s}$ they follow from \zcref{l:cons-inner-normal}.
\end{proof}

\begin{proposition}
In\label{p:cons-consistency} the balanced signature, for every body weight $p$ there exist $p'$, an integer $m$ and $C$ such that for all compactly supported smooth tangent functions $f$,
\begin{equation}\label{e:cons-target}
 A_h \iota_h f = \iota_h f + \delta_W \, \iota_h \Bigl(\frac{\tau_{\rm phys}}{\delta_W} L_{H, 0} - V_0\Bigr) f + O(\delta_W h) \|f\|_{p', m} ,
\end{equation}
where $V_0$ is the source potential at $U = 0$ and the error is measured in the adapted space with body weight $p$. The constant is uniform on compact sets of energies, sources, and aspect ratios.
\end{proposition}

\begin{proof}
We first expand the unsourced step around the exact frozen normal transfer. Use the Dirichlet full heat of \eqref{e:cons-steps} and the localized free normal path $\Omega_{h,s}$ of \zcref{l:cons-inner-normal}. This path has compact Dirichlet support and starts at $g_h$. Differentiating $e^{(\tau_{\rm phys}-s)\mathcal L_h}(\Omega_{h,s}\otimes f)$ and using \eqref{e:cons-normal-defect} gives
\[
 (T_h^{\rm D}-\mathbf F_h)\iota_h f
 =\chi w_0^{1/2}\int_0^{\tau_{\rm phys}}
 e^{(\tau_{\rm phys}-s)\mathcal L_h}
 \bigl(L_{H,h}(\Omega_{h,s}\otimes f)-R_{h,s}\otimes f\bigr)\dd s.
\]
At the right endpoint we used $\chi\rho=\chi$ and the free-heat expression for the original $\mathbf F_h$. The full heat has norm at most two by \zcref{l:cons-short-heat}, so the defect term is $O(h^L)\|f\|_{p',0}$ for every prescribed $L$. The same is true of $T_h-T_h^{\rm D}$. Consequently,
\begin{equation}\label{e:cons-duhamel}
 (T_h - \mathbf F_h) \iota_h f
 = \chi w_0^{1/2} \int_0^{\tau_{\rm phys}} e^{(\tau_{\rm phys} - s) \mathcal L_h} L_{H, h} (\Omega_{h, s} \otimes f) \dd s
 +O(h^L)\|f\|_{p',0}.
\end{equation}
All vectors $\Omega_{h,s}\otimes f$ in this formula have compact support in the enlarged tube. Choose $L$ sufficiently large to absorb the finitely many derivatives and factors $h^{-2}$ below into the final $O(\delta_Wh)$ remainder.

Next, we evaluate the integrand. By \zcref{l:cons-horizontal-vacuum} with $\Omega = \Omega_{h, s}$, followed by \eqref{e:cons-inner-normal},
\[
 L_{H, h}(\Omega_{h, s} \otimes f) = \Omega_{h, s} \otimes L_{H, 0} f + O(h)\|f\|_{p', 2} = \Omega_h \otimes L_{H, 0} f + O(h) \|f\|_{p', 2} .
\]
The outer evolution has norm at most $2$ by \zcref{l:cons-short-heat}, and it maps the error to an error of the same order. Applying \eqref{e:cons-generator-bound} to the main term, we obtain
\[
 \begin{aligned}
 \bigl\|\bigl(e^{(\tau_{\rm phys} - s) \mathcal L_h} - \Id\bigr)(\Omega_h \otimes L_{H, 0} f)\bigr\|
 &\le 2 \tau_{\rm phys} \|\mathcal L_h(\Omega_h \otimes L_{H, 0} f)\|\\
 &\le C \tau_{\rm phys} h^{-2} \|f\|_{p', 4} = O(h^2) \|f\|_{p', 4} ,
 \end{aligned}
\]
where we used that $L_{N, h}$ is $h^{-2}$ times a second-order polynomial in the standardized normal variables, which is bounded from $\mathcal G^1$ to $\mathcal H_{\rm nor}$. Finally, $\|(\chi w_0^{1/2} - \Id)\Omega_h\| = O(h^2)$, as in the proof of \zcref{l:cons-inner-normal}. The integrand in \eqref{e:cons-duhamel} is therefore $\iota_h L_{H, 0} f + O(h) \|f\|_{p', 4}$, uniformly in $s$. Integrating over an interval of length $\tau_{\rm phys} = \delta_W/2$, we obtain
\begin{equation}\label{e:cons-kinetic}
 T_h \iota_h f = \mathbf F_h \iota_h f + \tau_{\rm phys} \, \iota_h L_{H, 0} f + O(\delta_W h) \|f\|_{p', 4}
 = \iota_h f + \tau_{\rm phys} \, \iota_h L_{H, 0} f + O(\delta_W h) \|f\|_{p', 4} ,
\end{equation}
where in the second step we used $\mathbf F_h \iota_h f = (\mathbf F_h \Omega_h) \otimes f = \iota_h f$.

We now add the source. Recall that $s_\Gamma = e^{-\delta_W V_h}$, where $V_h$ is analytic in $U$ and $V_h - V_0$ carries one factor of a normal coordinate. Using this factor and \eqref{e:cons-state-bounds}, we obtain
\[
 V_h \iota_h f = \iota_h V_0 f + O(h) \|f\|_{p', 0} .
\]
The real part of the BB part of $\delta_W V_h$ is a positive damping, and its FF part is bounded, so that $\Re(\delta_W V_h) \ge -C\delta_W$ on the tube. Therefore $|s_\Gamma| \le e^{C\delta_W}$, and the Euler remainder satisfies
\[
 \|(s_\Gamma - \Id + \delta_W V_h) g\| \le e^{C\delta_W} \delta_W^2 \|V_h^2 g\| .
\]
For $g = T_h \iota_h f$, the right side is $O(\delta_W^2) \|f\|_{p', 0}$, after finitely many stronger body weights, since $V_h$ grows at most linearly in $v$. Combining these bounds with \eqref{e:cons-kinetic}, and using $\delta_W \tau_{\rm phys} = O(\delta_W^2)$, we conclude that \eqref{e:cons-target} holds with $m = 4$. The bound is uniform on compact parameter sets, since every constant above depends continuously on the parameters.
\end{proof}

\begin{remark}\label{r:cons-transpose}
The same consistency holds for the analytic transpose $A_h^{\rm tr} = T_h s_\Gamma$ of the adapted step, with the same limit generator. Indeed, applying $s_\Gamma$ before $T_h$ changes the proof above only in the order of the two expansions, and the errors are of the same order. The powers of the transpose are also stable, since the identity $(A_h^{\rm tr})^n = T_h A_h^{n - 1} s_\Gamma$ implies that $\|(A_h^{\rm tr})^n\| \le \|T_h\| \|A_h^{n - 1}\| \|s_\Gamma\|$. \zcref{t:cons-limit} below therefore also holds for $A_h^{\rm tr}$.
\end{remark}

We now state the product limit. Let $\mathcal H^{\rm tan}_p$ be the space $L^2_p$ of \zcref{s:sigma-weighted}, with the degree-metric parameter $\omega$ of \zcref{t:stab-main}, chosen with $\omega \le \min(\varkappa_k, \omega_0)$, where $\omega_0$ is the parameter of \zcref{p:sigma-regular}. This choice is possible since \zcref{t:stab-main} remains true for smaller $\omega$, and the spaces $\mathcal H^{\rm tube}_p$ below carry the same $\omega$. The odd frames of \zcref{s:sigma-weighted} and of the group chart \eqref{e:cons-homogeneous-chart} differ by a linear change that is equivariant under $K_0$ and bounded in the translated charts, and the two coefficient norms are equivalent. Recall from \zcref{s:cons-tangent} that $L^{\rm tan}_h = (\tau_{\rm phys}/\delta_W) L_{H, 0} - V_0$ is the operator in \eqref{e:cons-target}. By \zcref{l:asm-time}, we have $L^{\rm tan}_h = -(N\delta_W)^{-1} \mathsf G_{X_N(E), \Gamma}$, with the generator $\mathsf G_{X, \Gamma}$ of \eqref{e:asm-generator}. By \zcref{p:sigma-regular}, the closure of $L^{\rm tan}_h$ on compactly supported smooth superfunctions generates a strongly continuous semigroup $(U_t)$ on $\mathcal H^{\rm tan}_p$, and these superfunctions form a core for it in every body weight.

\begin{theorem}\label{t:cons-limit}
In the balanced signature, for every body weight $p$, all $f \in \mathcal H^{\rm tan}_p$ and all $T > 0$,
\[
 \lim_{h \to 0} \ \sup_{0 \le n \delta_W \le T} \|A_h^n \iota_h f - \iota_h U_{n \delta_W} f\| = 0 ,
\]
uniformly on compact sets of energies, sources, and aspect ratios.
\end{theorem}

\begin{proof}
We apply \zcref{l:cons-product} with $\mathcal H = \mathcal H^{\rm tan}_p$, the weighted space $\mathcal H^{\rm tube}_p$ of \zcref{t:stab-main} as $\mathcal H_h$, $\delta_h = \delta_W$, the maps $\iota_h f = \Omega_h \otimes f$, and the core $\mathcal D$ of compactly supported smooth superfunctions. The maps $\iota_h$ are uniformly bounded, since $\|\Omega_h\| \le 1 + C h$ by \eqref{e:cons-state-bounds} and the coefficient norms of the odd tangent coordinates in the two frames are equivalent, with constants that do not depend on $h$. The power bound \eqref{e:cons-power} is the stability estimate \ref{i:cons-stability}. For $f \in \mathcal D$, the norm $\|f\|_{p', m}$ is finite, and \eqref{e:cons-target} implies \eqref{e:cons-hyp}, since its error term divided by $\delta_W$ is $O(h) \|f\|_{p', m}$. The conclusion of \zcref{l:cons-product} is the limit at fixed parameters.

For the uniformity, we apply \zcref{c:cons-product-param}. The adapted spaces for different parameters are identified with one space through the chart $(g_0, \xi, Z)$, and their norms are uniformly equivalent on compact parameter sets, since $c_\sigma$, $\theta_\sigma$, and $\gamma_h$ depend continuously on $E$. The generators depend continuously on the parameters on the common core, and the semigroups obey a common exponential bound on compact parameter sets, by \zcref{p:sigma-regular} with constants that are uniform for $X$, $\eps$, and $\Gamma$ in compact sets. Finally, the stability and consistency estimates are uniform there.
\end{proof}

\section{The initial layer}\label{s:cons-layer}

\zcref[S]{t:cons-limit} applies to vectors on the invariant normal line, but the endpoints of the chain are not of this form. In \zcref{s:assembly}, \zcref{l:asm-initial-layer} moves both endpoints onto the line in an initial layer of order $h^{-2} \log(1/h)$ steps, whose tangent time tends to zero. Its proof relaxes the frozen path with the bound \eqref{e:cons-relaxation} of \zcref{l:cons-fixed-state}. We record here a second property of $\mathbf F_h$, which concerns the left endpoint.

The original frozen normal transfer $\mathbf F_h$ of \eqref{e:tube-table}, with its cutoffs, is its own analytic transpose for the analytic Berezin pairing in the normal variables (a transpose for this indefinite pairing, not a Hilbert adjoint for the positive Wick metric). Indeed, the Wick density $\gamma_h^2$ of the pairing cancels the two Gaussian gauges in its free-heat kernel. This leaves the kernel $w_0^{1/2}(U) K^\varpi_{\rm nor}(U, U') w_0^{1/2}(U')$ between identical cutoffs, which is symmetric under the interchange of its endpoints, with the Berezin orientation retained. The transposed chain, which carries the left endpoint $g_L$, therefore has the same frozen normal transfer as the chain itself, and $g_L$ relaxes under the same contraction \eqref{e:cons-relaxation} as $g_R$.

\chapter{The endpoints of the chain}\label{s:end}

In this section we attach the endpoints of the chain to the adapted tube. In the one-sided form of \zcref{s:asm-one-sided}, the chain integral is the pairing of the constant function $1$ with $T_\Gamma^{N - m} f_m$, where $f_m = T_\Gamma^m 1$ and $m = \lceil C_0 W \rceil$. We prove that the right block $f_m$ is, up to an error $C_k W^{A_k} e^{-\gamma_k W}$, a sum over the root signatures of local reference vectors on the tube (\zcref{t:end-entrance}), and that these references, and every family obtained from them by adapted steps, can be compared with the physical chain on the cycle with an exponentially small error (\zcref{c:end-residual}). The comparison itself is carried out in \zcref{s:assembly}. As explained in \zcref{s:ov-ends}, both errors must be of order $e^{-\gamma W}$ for some $\gamma > 0$, since every change of integration cycle at an endpoint is paired in \zcref{s:assembly} with a physical partial chain, whose norm we only know to be $e^{o(W)}$ by \zcref{t:hist-bound}.

\paragraph{The two steps.}
We proceed in two steps. In the first, the block $f_m$ is replaced by local references on the tube with an error $e^{-\gamma_k W}$. Its main ingredients are an Agmon estimate with a time-dependent weight for the physical chain on the cycle, which concentrates $f_m$ near the saddle manifold (\zcref{p:end-escape}), and a Davies--Gaffney estimate on the tube, which compares the physical chain with the references there (\zcref{t:end-entrance}). In the second step, a block of adapted steps with Gaussian weights that increase from $e^{-a|Z|^2}$ to $e^{a|Z|^2}$ turns the negative Gaussian weight of the references into a positive one (\zcref{c:end-ramp}). Both steps are over a block of $m = \lceil C_0 W \rceil$ steps, whose physical heat time $m \tau_{\rm phys} \approx C_0/(2W)$ is short. A term of order $C_k W$ in the generator changes norms by at most a factor $e^{C_k C_0}$ over the block, and plain weighted energy estimates in the raw realization suffice (\zcref{l:end-energy}). The joint normal--tangent analysis of the kernel in \zcref{s:stab} is needed only for the legs of macroscopic length. The point that needs care is the coefficient of $|b|^2$ per step on a complex normal graph of height $b$, which must not depend on the rank; \zcref{r:end-universal} explains why and checks it.

\paragraph{Conventions.}
Three conventions hold throughout this section. First, we assert analytic continuation only for the families generated from the endpoint (\zcref{d:end-generated}) and their finite jets, while the operator bounds hold on arbitrary inputs. Second, real cutoffs are evaluated only at real points. We call the set where a real cutoff takes values strictly between zero and one its \emph{collar}. Every complex deformation and every submean ball lies where the relevant real cutoffs equal one, and the collar of each cutoff is estimated separately on the real cycle. Third, adjoints are positive Hilbert adjoints for the fixed positive coefficient metric. They differ from the analytic Berezin transpose, which defines the left endpoint. Throughout, $h = W^{-1/2}$, $\tau = \tau_{\rm phys} = (2W^2)^{-1}$, and $\eta = \eps \eta_0 \asymp W^{-2}$ is the physical imaginary part. Constants with a subscript $k$ may depend on the rank, on finitely many prescribed jets and polynomial weights, and on every quantity chosen before them in \zcref{tab:end-constants}. The table and the next paragraphs also use three terms, which we define precisely before \zcref{c:end-ramp}. Recall that $Z$ is the standardized normal coordinate, defined after \eqref{e:tube-mu} by $U = hZ$. Roughly, a function $f$ on the tube has Gaussian margin $a$ if $e^{a|Z|^2} f$ has finite norm, a signed ramp is a sequence of such Gaussian weights that increases from $e^{-a|Z|^2}$ to $e^{a|Z|^2}$ in steps of size $O(h^2)$, and a prepared family is one with a positive Gaussian margin.

\paragraph{The order of the constants.}
\zcref{tab:end-constants} lists the constants and radii of this section in the order in which they are chosen. The constants in the first group are universal and are chosen before the rank $k$. At fixed $k$, we then choose the coefficient metric of \zcref{l:cons-sectorial}, the radii in the second group, and finally the lower threshold on $W$. The radii $R_k$, $d_{\rm col}$, $\rho_{\rm pd}$, $r_{\rm phys}$, and $r_1$ are chosen in the order listed, while $r_{\rm esc}$ is subject only to the constraints shown.

\begingroup
\footnotesize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.13\linewidth}>{\raggedright\arraybackslash}p{0.56\linewidth}>{\raggedright\arraybackslash}p{0.23\linewidth}@{}}
\caption{The constants of \zcref{s:end}, in the order in which they are chosen. Here $s_0 = \inf_{|E| \le 1/2} s_E$.}
\label{tab:end-constants}\\
\toprule
Quantity & Role and constraint & Introduced in\\\midrule
\endfirsthead
\multicolumn{3}{c}{\tablename~\thetable\ (continued)}\\[4pt]
\toprule
Quantity & Role and constraint & Introduced in\\\midrule
\endhead
\midrule
\multicolumn{3}{r}{\emph{Continued on next page}}\\
\endfoot
\bottomrule
\endlastfoot
\multicolumn{3}{@{}l}{\emph{Universal, chosen before $k$}}\\[2pt]
$a_0$, $v_0$ & largest amplitude of the signed weights $w_a = e^{a|Z|^2}$, and largest change per step in units of $h^2$ & \zcref{l:end-energy}\\
$c_1$, $C_1$ & largest relative graph height $|b|/R_k$, and coefficient of $|\beta_j|^2 + W^2 |\beta_j - \beta_{j - 1}|^2$ per step & \zcref{l:end-energy}\\
$a$ & positive Gaussian margin of prepared families, $0 < a < a_0$ & \zcref{c:end-ramp}\\
$\varrho$ & the shortest signed ramp has $\varrho W$ steps, $\varrho > 2a/v_0$ & \zcref{c:end-ramp}\\
$C_0$ & block length $m = \lceil C_0 W \rceil$, $C_0 \ge \max(1, \varrho)$ & this table\\
$C_n$ & coefficient of $C_0 W |b|^2$ in the exponent of the bound \eqref{e:end-normal-block} for a block of adapted steps on a graph of height $b$, $C_n = 3 C_1$ & \zcref{p:end-coupled}\\
$C_*$ & coefficient of $\|D\|^2 + \|D_F\|^2$ in the shifted onsite bound & \eqref{e:end-strip}\\
$C_{\rm geo}$ & canonical normal height & \zcref{l:end-height}\\
$a_{\rm esc}$ & amplitude of the escape ramp, chosen after $C_0$ & \zcref{p:end-escape}\\
$c_{\rm D}$ & rate of the Davies--Gaffney estimate & \zcref{l:end-davies}\\
$C_{\rm gau}$ & coefficient of $W|b|^2$ from conversion to the physical norm on a normal graph, $C_{\rm gau}=C_Z/4$ & \eqref{e:end-gauge-growth}\\
$c_{\rm sh}$ & rate of the Gaussian decay $e^{-c_{\rm sh} W r_1^2}$ on the support of $\nabla \chi_{\rm phys}$, $c_{\rm sh} = c_{\rm ann}/4$, proportional to $a$ & \zcref{l:end-shell}\\
$E_{\rm geom}$ & energy threshold & \eqref{e:end-Egeom}\\[2pt]
$E_{\rm sep}$, $r_{\rm sep}$ & energy and radius of the Gaussian separation & \zcref{l:cons-separation}\\[2pt]
\multicolumn{3}{@{}l}{\emph{Chosen at fixed rank $k$}}\\[2pt]
$r_k$, $\varkappa_k$ & radius and degree metric of the sectorial bound & \zcref{l:cons-sectorial}\\
$\omega$ & degree-metric parameter of the stability theorem, $\omega \le \min(\varkappa_k, \omega_0)$ with $\omega_0$ of \zcref{p:sigma-regular} & \zcref{t:stab-main}\\
$r$ & cutoff radius of the stability theorem, $r \le r_k$ & \zcref{t:stab-main}\\
graph orders & the finitely many prescribed orders $m$ & \zcref{s:cons-state}\\
$\mathcal U_0 \Subset \mathcal U_1 \Subset \mathcal U_2$ & complex damping balls about $\Lambda$; the closure of $\mathcal U_0$ lies in the open ball of radius $\rho/2$ about $\Lambda$, where $\rho$ is the radius of a ball about $\Lambda$ inside $\mathcal U_2$; the tube is then chosen so that conjugated dampings stay in $\mathcal U_1$ & \eqref{e:end-damping}\\
$\rho$, $\rho_{\rm out}$ & Hardy radii of the escape ramp, with $\rho$ as in the previous row and $\rho_{\rm out} = \rho/2$ & \zcref{p:end-escape}\\
$R_k$ & outer root tube, which carries the normal cutoffs, the normal graphs, and the Taylor remainders; $C_k R_k$ below fixed universal fractions; $R_k \le R_{\rm s}$; $C R_k \le c_0/2$ for the rate $c_0$ of the BB damping and the constant $C$ of the proof of \zcref{l:end-kick}; the identification lemma is applied with $16 R_k \le r_{\rm out}$, $4R_k \le r_{\rm in} \le 3 r_{\rm out}/4$, and $2 r_{\rm out} \le \min(r_k, r_{\rm sep})$ & \zcref{l:end-energy,l:end-kick,p:end-coupled,l:cons-identification,p:end-shifted}\\
$d_{\rm col} = R_k/8$ & distance between the collar of the barrier cutoff and the inner region & \zcref{l:end-barrier}\\
$\rho_{\rm pd} \asymp R_k$ & radius of the polydisk that carries the continued error & \zcref{l:end-continuation}\\
$r_{\rm phys}$ & support radius of the physical cutoffs, $r_{\rm phys}/R_k$ small at fixed $k$ & \zcref{t:end-entrance}\\
$r_1$ & inner radius of the annulus $r_1 \le |U| \le r_{\rm phys}$ on which the physical cutoff varies, $r_1 < r_{\rm phys}$ & \zcref{l:end-shell}\\
$A_{\rm sh}$ & exponent of $W$ in the residual bound \eqref{e:end-residual-bound}, $A_{\rm sh} = A_{\rm ann} + A_1$, depending on $k$, the body weight, the orders of the shell jets, and the prescribed local jets of the family & \eqref{e:end-commutator}\\
$r_{\rm esc}$ & saturation radius of the escape function $\vartheta_B$; $r_{\rm esc} < s_0/2$ and $C_k a_{\rm esc} C_0 r_{\rm esc}$ small & \zcref{s:end-onsite}\\
\end{longtable}
\endgroup

The block length $C_0$ is chosen once and has three roles. In the signed preparation, \zcref{c:end-ramp} and \zcref{p:end-coupled} need $C_0 \ge \max(1, \varrho)$, so that the signed ramp fits into one block. In the escape ramp of \zcref{p:end-escape}, $C_0$ fixes the number of steps over which the escape weight is raised, and the amplitude $a_{\rm esc}$ is chosen afterward with $3 a_{\rm esc}/C_0 < c/4$. In the barrier of \zcref{l:end-barrier}, the physical duration $C_0/(2W)$ of the block gives the decay factor $e^{-c_{\rm D} W d_{\rm col}^2/C_0}$ of the Davies--Gaffney estimate across the collar, which must dominate the growth factor $e^{16 C_{\rm geo}^2 C_* C_0 W (E^2 R_k^2 + R_k^4)}$ that comes from the height of the canonical graph over the collar; this is the second condition in \eqref{e:end-Egeom}. Only the first role constrains $C_0$ itself, and the other two constrain constants chosen after it.

We use the coordinates on the cycle of \zcref{s:hist-step}: the boost $\mathsf g$, the physical normal $\widetilde P = \operatorname{ch}_{\mathsf g} P_0$ of \eqref{e:end-boost-conj}, the escape function $\vartheta$ of \eqref{e:end-escape}, and the parameter balls of \eqref{e:end-damping}, together with the kinetic and onsite bounds \zcref{l:end-kinetic,l:end-onsite}. Recall from \eqref{e:hist-transported} that the transported odd frame consists of the entries of $O_1 = \mathsf g^{-1} \Lambda_B S_{BF}$ and $O_2 = S_{FB} \mathsf g^{-1}$, and that the norms of $\mathcal H_p(\mathcal S)$ are taken in its monomials. We abbreviate $s = s_E$ and $\kappa = \kappa_E$, and in this section all norms of matrices are Hilbert--Schmidt norms unless stated otherwise. The first step of the chain starts from the constant function, which has no finite norm in $\mathcal H_p(\mathcal S)$. Since $K_\tau 1 = 1$, we have $f_1 = w_\Gamma$, and we integrate this first factor directly with a fixed fraction of its BB and FF Gaussians and its damping $e^{-c \eta v}$. Since $v^q e^{-c \eta v} \le C_q \eta^{-q}$ for $q \ge 0$, we obtain $\|w_\Gamma\|_{\mathcal H_p(\mathcal S)} \le C_k \eta^{-A_k}$, also in the parameter Hardy norm used below.

\section{Families generated from the endpoint and their equivariance}\label{s:end-families}

The comparison of \zcref{s:assembly} continues certain functions on the tube from real to complex points. Such a continuation is legitimate only for functions with a known holomorphic structure, and we now describe the class of functions for which we assert it, together with their equivariance under conjugation, which controls their continuation along the complexified orbit.

\paragraph{The realizations on the tube.}
Recall from \zcref{d:tube-raw} that the raw realization is the realization of the chain on functions of the tubular coordinates $(x, U)$ of \eqref{e:tube-map} with the flat measure $\dd U \dd\nu$, in which one link acts by the operator $K^\varpi$ with the kernel \eqref{e:tube-raw-kernel}. The symmetric normal gauge \eqref{e:tube-table} is obtained from it by conjugation with $w_0^{1/2} \gamma_h$. Recall that $w_0$ denotes the source-free onsite weight, that the half-weight $w_0^{1/2}$ factors as in \eqref{e:tube-half-weight} into its exact Gaussian and anharmonic parts, and that the Gaussian gauge $\gamma_h$ is the Gaussian function \eqref{e:tube-gamma} of $U$, which is real on the real tube. By \zcref{l:tube-quadratic}, conjugation by $\gamma_h$ turns the exact quadratic normal transfer, written in the flat realization, into its positive Wick realization. In the symmetric normal gauge we use the positive Wick metric of \zcref{d:tube-wick}, the norm $\| \cdot \|$ in which the Wick basis is orthonormal, together with the orbit measure.

\paragraph{Parameters.}
Recall the linear damping direction $\Gamma$ and the nested complex balls $\mathcal U_0 \Subset \mathcal U_1 \Subset \mathcal U_2$ of \eqref{e:end-damping}. Local inverse-resolvent sources are treated differently. Their directions $\mathbf V = (V_1, \dots, V_d)$ are used only through finite derivatives at zero. We choose a basis of the corresponding finite jet tensor space, and for a family $f_{\Gamma, \mathbf V}$ we write $f_{\Gamma, \ell}$ for its components in this basis. We define the \emph{family norm}
\begin{equation}\label{e:end-family-norm}
 \|f\|_{\mathcal U; p, a}^2 = \int_{\mathcal U} \sum_\ell \bigl\| e^{a|Z|^2} v^p f_{\Gamma, \ell} \bigr\|^2 \dd\Gamma ,
\end{equation}
where $\dd\Gamma$ is the complex volume on the parameter space and all finite odd coefficients are retained in the norm. A family norm on a larger ball controls every fixed parameter derivative on a smaller ball, by Cauchy's formula.

\begin{definition}\label{d:end-generated}
We say that a family $f_{\Gamma, \mathbf V}$ of coefficient functions on the tube is \emph{generated from the endpoint} if it is obtained from the right endpoint $g_R$ of \eqref{e:tube-table}, or from its representative in the raw realization $\varpi$, by applying finitely many of the following operations in chronological order: adapted steps $A_{\Gamma, h}$; the two factors $s_\Gamma$ and $T_h$ of such a step; the half-weights $w_0^{\pm 1/2}$; invariant normal input and output cutoffs; partial heats of duration at most $\tau_{\rm phys}$; and a prescribed finite number of complete local jets.
\end{definition}

The comparison of the physical and adapted chains in \zcref{s:assembly} uses exactly this class. By \eqref{e:end-left} below, the families obtained from $g_L$ by the transposed steps are also generated from the endpoint.

The next lemma states the equivariance of these families under simultaneous conjugation of the matrix point and of the parameters, in its finite and infinitesimal forms, together with its standard consequence: holomorphic continuation along complexified conjugation orbits is the same as continuation in the parameters.

\begin{lemma}\label{l:end-ward}
Let $f_{\Gamma, \mathbf V}$ be a family generated from the endpoint, written in pushed-forward normal and tangent frames, or the physical family $f_{j, \Gamma} = T_\Gamma^j 1$ on the cycle, for which $\mathbf V$ is absent.
\begin{enumerate}[label=(\alph*)]
\item\label{i:end-ward-a} For all real even matrices $S$ near the identity,
\begin{equation}\label{e:end-covariance}
 f_{\Gamma, \mathbf V}(S R S^{-1}) = f_{S^{-1} \Gamma S, \, S^{-1} \mathbf V S}(R) .
\end{equation}
Equivalently, for all constant even matrices $\mathfrak e$, the generator $\mathcal W_{\mathfrak e}$ of the conjugation $R \mapsto e^{t\mathfrak e} R e^{-t\mathfrak e}$ satisfies
\begin{equation}\label{e:end-ward}
 \mathcal W_{\mathfrak e} f_{\Gamma, \mathbf V} = \langle [\Gamma, \mathfrak e], \partial_\Gamma \rangle f_{\Gamma, \mathbf V} + \langle [\mathbf V, \mathfrak e], \partial_{\mathbf V} \rangle f_{\Gamma, \mathbf V} .
\end{equation}
\item\label{i:end-ward-b} For complex $S$, as long as $S^{-1} \Gamma S \in \mathcal U_1$ and the normal point stays in the tube, the right side of \eqref{e:end-covariance} is holomorphic in $S$. At every real output in the interior of the set where the output cutoffs of the family equal one, it is the holomorphic continuation of $R \mapsto f_{\Gamma, \mathbf V}(R)$ along the complexified orbit $\{S R S^{-1}\}$.
\item\label{i:end-ward-c} Let $f$ be generated from the endpoint, let $\Gamma \in \mathcal U_0$, and let $R \mapsto S(R)$ be measurable with $\|S(R)^{\pm 1} - \Id\| \le c_k$ for a sufficiently small $c_k > 0$. Write $f^S_\ell(R)$ for the components of the selected values $f_{S(R)^{-1} \Gamma S(R), \, S(R)^{-1} \mathbf V S(R)}(R)$. Then
\begin{equation}\label{e:end-selected}
 \int \sum_\ell \bigl\| e^{a|Z|^2} v^p f^S_\ell(R) \bigr\|^2 \dd R \le C_k \|f\|_{\mathcal U_2; p, a}^2 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We first prove \eqref{e:end-covariance} for a family generated from the endpoint. We change the body integration variables and use the pushed-forward frame $T \mapsto S T$. The ambient Gaussian and the tubular measure are invariant. The normal coordinates, the half-density, the Gaussian gauge, and the invariant cutoffs, including their nilpotent terms, are unchanged, and $g_R$ and $w_0^{1/2}$ are normal class functions by \zcref{l:tube-class}. The identities $\Str(S R S^{-1} \Gamma) = \Str(R S^{-1} \Gamma S)$ and $\det(E - S R S^{-1} - tV) = \det(E - R - t S^{-1} V S)$ imply \eqref{e:end-covariance} for one step and one complete jet, and by induction it holds for their ordered products and for partial heats. The positive source and a fixed part of the weight margin justify the change of variables over the noncompact body.

For the physical family the substitution $R \mapsto S R S^{-1}$ moves the cycle, and we argue infinitesimally, by induction on $j$. The idea is that simultaneous conjugation of the two arguments leaves the heat kernel invariant, and that the conjugation field $\mathcal W_{\mathfrak e}$ can be moved from one argument to the other by an integration by parts over the cycle, since it is holomorphic and has divergence zero. For $j = 0$, the identity \eqref{e:end-ward} is trivial. Let $j \ge 1$, and write $f_{j, \Gamma} = w_\Gamma \, g$ with $g = K_\tau f_{j - 1, \Gamma}$. The factors $w_\Gamma$ and $g$ are holomorphic near $\mathcal S$, the first since $E - R$ is invertible on $\mathcal S$ by \zcref{l:rep-cycle}\ref{i:rep-cycle-inverse}, and the second by the Gaussian bound of the link kernel from complex output points in \zcref{p:end-shifted}\ref{i:end-shifted-cont}. That proposition, and the formula \eqref{e:end-graph-defect} for $d(X, X')$ used below, are proved in \zcref{s:end-canonical} without the present lemma. By the identities used above for one step, we have $w_\Gamma(S R S^{-1}) = w_{S^{-1} \Gamma S}(R)$, and differentiating at $S = e^{t\mathfrak e}$, we obtain \eqref{e:end-ward} for $w_\Gamma$. By the Leibniz rule for the even derivation $\mathcal W_{\mathfrak e}$, it suffices to prove \eqref{e:end-ward} for $g$. The case $j = 1$ is trivial, since $g = K_\tau 1 = 1$, and we let $j \ge 2$.

The kernel $k_\tau(R, R')$ is invariant under the simultaneous conjugation $(R, R') \mapsto (S R S^{-1}, S R' S^{-1})$, since $\Str(S R S^{-1} - S R' S^{-1})^2 = \Str(R - R')^2$. Let $\mathcal W_{\mathfrak e}^{(1)}$ and $\mathcal W_{\mathfrak e}^{(2)}$ denote the field acting on $R$ and on $R'$. Then $\mathcal W_{\mathfrak e}^{(1)} k_\tau = - \mathcal W_{\mathfrak e}^{(2)} k_\tau$, and differentiating under the integral, we find
\begin{equation}\label{e:end-ward-heat}
 \mathcal W_{\mathfrak e} g(R) = - \int_{\mathcal S} \bigl( \mathcal W_{\mathfrak e}^{(2)} k_\tau(R, R') \bigr) f_{j - 1, \Gamma}(R') \dd R' .
\end{equation}

We now integrate by parts on the cycle. We use linear coordinates $(z, \zeta)$ of the ambient space, given by the even and the odd entries, and we write
\[
 \mathcal W_{\mathfrak e} = \sum_\mu a^\mu \partial_{z_\mu} + \sum_b a^b \partial_{\zeta_b} ,
\]
where the coefficients $a^\mu$ and $a^b$ are those of the linear map $Z \mapsto [\mathfrak e, Z]$. This map has divergence zero, since
\[
 [\mathfrak e, Z]_{i l} = (\mathfrak e_{i i} - \mathfrak e_{l l}) Z_{i l} + \sum_{m \ne i} \mathfrak e_{i m} Z_{m l} - \sum_{m \ne l} Z_{i m} \mathfrak e_{m l} ,
\]
and the supertrace of its diagonal part vanishes by the antisymmetry of $\mathfrak e_{i i} - \mathfrak e_{l l}$ in $(i, l)$. It follows that every superfunction $F$ that is holomorphic near $\mathcal S$ satisfies
\[
 \mathcal W_{\mathfrak e} F = \sum_\mu \partial_{z_\mu}(a^\mu F) - \sum_b \partial_{\zeta_b}(a^b F) .
\]
The Berezin integral of the second sum vanishes. Coefficientwise in $\zeta$, the first sum times $\dd z$ is the exterior derivative of the holomorphic form $\sum_\mu \pm a^\mu F \, \iota_{\partial_{z_\mu}} \dd z$. Let $\rho$ be a smooth function on $[0, \infty)$ that equals one on $[0, 1]$ and zero on $[2, \infty)$, and set
\[
 \rho_n(R') = \rho(|y'|/n) ,
\]
where $y' = (P_0', X', M')$ are the body coordinates of $R' \in \mathcal S$. The coefficients $a^\mu$ are linear in $R'$, and the parametrization of $\mathcal S$ has bounded derivatives by \eqref{e:end-divided}. Stokes' theorem on the body of $\mathcal S$, as in the proof of \zcref{l:contour-stokes}, gives
\begin{equation}\label{e:end-ward-ibp}
 \Bigl| \int_{\mathcal S} \rho_n \, \mathcal W_{\mathfrak e} F \dd R' \Bigr| \le C \int_{n \le |y'| \le 2 n} |F|_1 \dd y' ,
\end{equation}
where $|F|_1$ is the sum of the moduli of the coefficients of $F$ in $\zeta$.

We apply \eqref{e:end-ward-ibp} with $F = k_\tau(R, \cdot) \, f_{j - 1, \Gamma}$, for fixed $R \in \mathcal S$. As in the proof of \zcref{l:end-kinetic}, the body of the kernel satisfies
\[
 \bigl| k_\tau(R, R')_\emptyset \bigr| = \exp\Bigl\{ - \frac{W^2}{2} \bigl( \|P_0 - P_0'\|^2 + d(X, X') + \|M - M'\|^2 \bigr) \Bigr\} ,
\]
and its other coefficients carry polynomial factors. The formula \eqref{e:end-graph-defect} implies that $d(X, X') \ge c_X \|X'\| - C_X$, and therefore $k_\tau(R, \cdot)$, times every polynomial in $|y'|$, is square integrable. The function $f_{j - 1, \Gamma}$ lies in $\mathcal H_0(\mathcal S)$, since $j \ge 2$, and the transported odd frame changes coefficient norms only by polynomial factors in $v_{\mathcal S}$. By the Cauchy--Schwarz inequality, $F$ and $\mathcal W_{\mathfrak e} F$ are integrable; for $\mathcal W_{\mathfrak e} f_{j - 1, \Gamma}$ we use the induction hypothesis and Cauchy's formula in $\Gamma$. Letting $n \to \infty$ in \eqref{e:end-ward-ibp}, we find
\[
 \int_{\mathcal S} \bigl( \mathcal W_{\mathfrak e}^{(2)} k_\tau(R, R') \bigr) f_{j - 1, \Gamma}(R') \dd R'
 = - \int_{\mathcal S} k_\tau(R, R') \, \mathcal W_{\mathfrak e} f_{j - 1, \Gamma}(R') \dd R' .
\]
Inserting this into \eqref{e:end-ward-heat}, and using the induction hypothesis and the fact that $k_\tau$ does not depend on $\Gamma$, we obtain $\mathcal W_{\mathfrak e} g = \langle [\Gamma, \mathfrak e], \partial_\Gamma \rangle g$. This is \eqref{e:end-ward} on the cycle. Each side of \eqref{e:end-ward} is holomorphic near $\mathcal S$, which is totally real of maximal dimension, and the identity extends there.

The two forms in \ref{i:end-ward-a} are equivalent. Differentiating \eqref{e:end-covariance} at $S = e^{t\mathfrak e}$, $t = 0$, we obtain \eqref{e:end-ward}. Conversely, \eqref{e:end-ward} at every $(\Gamma, \mathbf V, R)$ implies that the function
\[
 t \mapsto f_{e^{t\mathfrak e} \Gamma e^{-t\mathfrak e}, \, e^{t\mathfrak e} \mathbf V e^{-t\mathfrak e}}(e^{t\mathfrak e} R e^{-t\mathfrak e})
\]
has zero derivative, which is \eqref{e:end-covariance} for $S = e^{t\mathfrak e}$, and products of such $S$ cover a neighborhood of the identity.

For \ref{i:end-ward-b}, the right side of \eqref{e:end-covariance} is holomorphic in complex $S$ by \zcref{l:end-real-family} below, whose proof does not use the present lemma, since the dependence on $\mathbf V$ is a finite multilinear tensor. Fix a real output $R$ in the interior of the set where the output cutoffs equal one. There the output of the last heat is real analytic, and its germ at $R$ extends holomorphically to $S R S^{-1}$ for $S$ in a small complex ball $\mathcal B$ about the identity. The two sides of \eqref{e:end-covariance} are holomorphic on the connected set $\mathcal B$ and agree for real $S$, which form a totally real subspace of maximal dimension. By the identity theorem they agree on $\mathcal B$.

For \ref{i:end-ward-c}, a small ambient $S$ keeps the damping in $\mathcal U_1$ and transforms each jet into a bounded combination of basis jets. We apply \zcref{l:tools-submean} with $\zeta = \Gamma$, with the real body point $R$ as the variable $x$, with the measure $m$ given by the coefficient measure with weight $e^{2a|Z|^2} v^{2p}$, with the selection $\zeta_*(R) = S(R)^{-1} \Gamma S(R)$, and with $\rho$ the distance from $\mathcal U_1$ to the complement of $\mathcal U_2$. The right side of that lemma is at most $|B_\rho|^{-1} \|f\|_{\mathcal U_2; p, a}^2$, which proves \eqref{e:end-selected}. Conjugation by a full supermatrix may create formal BF and FB entries of $\Gamma$ and odd entries of the jet directions. We keep their finite coefficient expansion, using the same finite Duhamel and cofactor identities as for complete source jets; this changes the bound only by fixed powers of $W$ and requires fixed stronger Gaussian and body weights. Only the ordinary BB and FF entries belong to the parameter balls.
\end{proof}

\section{The escape ramp}\label{s:end-escape}

In this section we show that, after one block of $m = \lceil C_0 W \rceil$ steps, the partial chain $f_m = T_\Gamma^m 1$ is concentrated near the saddle manifold, with a Gaussian tail $e^{-c W r^2}$ at distance $r$. The tool is an Agmon estimate with a time-dependent weight \cite{agmon1982lectures}. We conjugate the heat by $e^{A \vartheta}$, where $\vartheta$ is the escape function of \eqref{e:end-escape} and $A$ is a real coefficient of size $O(a_{\rm esc} W)$. The coefficient decreases during each heat interval and is raised over the block using the onsite factors. The time derivative of the weight supplies a negative term, which dominates the positive term that the conjugation creates. Since the heat is not selfadjoint on the cycle, the first-order term of the conjugated generator in the BB block is not skew, and we control it with the equivariance of \zcref{l:end-ward}. In the FF block the cycle is flat and this difficulty does not arise (\zcref{l:end-ff-current}).

\paragraph{The conjugated generator.}
Let $L$ be the generator of the ambient heat pulled to the cycle, as in the proof of \zcref{l:end-kinetic}. The cycle has unit holomorphic Jacobian, so $L$ has divergence form. We first compute its principal part in the BB block. Write $B = DF_X$ for the derivative of $X \mapsto -\Lambda f_0(X)$. Expanding the body of $\Str(\dd S_B^2)$ in the coordinates $(P_0, X)$, we find
\[
 \|\dd P_0\|^2 + \|\dd X\|^2 - \|B \, \dd X\|^2 + 2\iu \langle \dd P_0, B \, \dd X\rangle .
\]
The inverse of this form gives the principal coefficient of the BB body of $L = \nabla \cdot a \nabla$, namely
\begin{equation}\label{e:end-principal}
 a = \begin{pmatrix} \Id - B B^* & -\iu B \\ -\iu B^* & \Id \end{pmatrix} ,
 \qquad
 \Re a = \begin{pmatrix} D_N & 0 \\ 0 & \Id \end{pmatrix} ,
 \qquad
 \Im a = - \begin{pmatrix} 0 & B \\ B^* & 0 \end{pmatrix} ,
\end{equation}
where $D_N = \Id - B B^* = \operatorname{ch}_{\mathsf g}^{-2}$ is the normal real diffusion metric; one checks $a \cdot (\text{form}) = \Id$ by multiplying the block matrices. For a real function $\vartheta$ and a real constant $A$, we have $e^{A\vartheta} \nabla e^{-A\vartheta} = \nabla - A \nabla\vartheta$, and therefore
\begin{equation}\label{e:end-conjugated}
 e^{A\vartheta} L e^{-A\vartheta} = L - A\bigl(\nabla\vartheta \cdot a \nabla + \nabla \cdot (a \nabla\vartheta \, \cdot \,)\bigr) + A^2 \, \nabla\vartheta \cdot a \nabla\vartheta .
\end{equation}
In the first-order part, the term with $\Re a$ is $Y \cdot \nabla + \nabla \cdot (Y \, \cdot \,)$ with the real field $Y = \Re a \nabla\vartheta$, which is exactly skew-adjoint for the flat measure, with no zeroth-order remainder. The term with $\Im a$ is $\iu(2 \mathcal Z \cdot \nabla + \operatorname{div} \mathcal Z)$ with the real field
\[
 \mathcal Z = \Im a \, \nabla\vartheta = -(T_P, V) ,
 \qquad
 T_P = B \nabla_X \vartheta ,
 \quad
 V = B^* \nabla_{P_0} \vartheta .
\]
Taking real parts, we obtain
\begin{equation}\label{e:end-conjugated-form}
 \Re \bigl\langle u, e^{A\vartheta} L e^{-A\vartheta} u\bigr\rangle
 = \Re \langle u, L u\rangle + 2A \Im \langle u, \mathcal Z \cdot \nabla u\rangle + A^2 \int \nabla\vartheta \cdot \Re a \nabla\vartheta \, |u|^2 .
\end{equation}
The last term is the squared gradient of $\vartheta$ in the real diffusion metric. We will see that it is at most $C\vartheta$, and that the current term $\mathcal Z \cdot \nabla$ is the delicate one.

\paragraph{The FF part of the current.}
On the FF block of the cycle, the Hermitian matrices $M$ form a flat Cartesian space, and the FF part of the generator is a real symmetric diffusion. The next lemma computes the FF part of the conjugated form exactly, so that the equivariance is needed only in the BB block.

\begin{lemma}\label{l:end-ff-current}
In the coordinates $(P_0, X, M)$ of the cycle and the transported odd frame, the generator decomposes as $L = L_B + \Delta_M + L_{\rm odd}$, where $\Delta_M$ is the flat Laplacian of the Hilbert--Schmidt metric on Hermitian $2k \times 2k$ matrices, $L_B$ acts only in $(P_0, X)$ and in the odd coordinates through the frame, and $L_{\rm odd}$ acts only in the odd coordinates, with coefficients depending only on $X$. Consequently, for every real constant $A$ and every $u$ in the form domain,
\begin{equation}\label{e:end-ff-current}
 \Re \bigl\langle u, e^{A\vartheta_F} \Delta_M e^{-A\vartheta_F} u\bigr\rangle
 = -\|\nabla_M u\|^2 + A^2 \int |\nabla_M \vartheta_F|^2 |u|^2
 \le -\|\nabla_M u\|^2 + C_F A^2 \int \vartheta_F |u|^2 ,
\end{equation}
where the inner product is that of $\mathcal H_p(\mathcal S)$, of the parameter Hardy space $\mathcal A_\rho(\mathcal H_p(\mathcal S))$ introduced below, or of their weighted versions with any weight that does not depend on $M$, and $C_F$ is the universal constant of \eqref{e:end-escape-gradient}. Moreover, $e^{A \vartheta_F}$ commutes with $L_B$, $L_{\rm odd}$, the body weights $v^p$, the parameter structure, and the BB escape weight.
\end{lemma}

\begin{proof}
We first prove the decomposition. The FF block of a point $S$ of the cycle satisfies $S_{FF} = \kappa \Id + \iu M$, and its holomorphic derivatives are $-\iu$ times the derivatives in $M$. The FF part of the ambient Laplacian of $\Str$ carries the sign $-1$ of the supertrace, which cancels the factor $(-\iu)^2$. The FF part of the generator is therefore $+\Delta_M$, where $\Delta_M$ is the Laplacian of the metric $-\Tr(\iu \, \dd M)^2 = \|\dd M\|^2$, that is, the flat Laplacian for the Hilbert--Schmidt metric in an orthonormal basis of Hermitian matrices. The measure of the cycle is Lebesgue measure in $M$. The ambient Laplacian has no mixed second derivatives between different entries, and the transported odd frame is defined by congruence with the BB boost $\mathsf g = \mathsf g(X)$, which does not depend on $M$. In particular, no derivative in $M$ acts on the frame, and $\Delta_M$ commutes with $L_B$ and $L_{\rm odd}$.

Next, we compute the conjugation. For real $A$ and the real function $\vartheta_F$ of $M$, we have
\[
 e^{A\vartheta_F} \Delta_M e^{-A\vartheta_F} u = \Delta_M u - 2A \nabla_M \vartheta_F \cdot \nabla_M u - A (\Delta_M \vartheta_F) u + A^2 |\nabla_M \vartheta_F|^2 u .
\]
Here $\Delta_M$ acts on coefficient vectors componentwise, since the frame does not depend on $M$, and the coefficient metric is positive. Integrating by parts in $M$, we find that $\Re\langle u, \Delta_M u\rangle = -\|\nabla_M u\|^2$ and
\[
 \Re \bigl\langle u, -2A \nabla_M \vartheta_F \cdot \nabla_M u\bigr\rangle
 = -A \int \nabla_M \vartheta_F \cdot \nabla_M |u|^2
 = A \int (\Delta_M \vartheta_F) |u|^2 ,
\]
which cancels the contribution of $-A(\Delta_M \vartheta_F) u$. This is the identity in \eqref{e:end-ff-current}, and the inequality follows from \eqref{e:end-escape-gradient}. The weights of the norms are independent of $M$ and do not change the integration by parts. The commutation statements hold since $\vartheta_F$ depends only on $M$, while $L_B$, $L_{\rm odd}$, $v$, $\vartheta_B$, and the parameter $\Gamma$ do not involve $M$.
\end{proof}

The identity \eqref{e:end-ff-current} is the Davies--Agmon identity for a real weight and a real symmetric diffusion. The divergence term of the current cancels exactly, which is why the constant is universal. For the rigorous argument below we replace $\vartheta_F$ by $\zeta_n(\vartheta_F)$, where $\zeta_n$ is bounded, smooth, increasing, and concave with $\zeta_n(0) = 0$, $\zeta_n' \le 1$, and $\zeta_n(x) \uparrow x$. Since $\zeta_n' \le 1$ and $x \zeta_n'(x) \le \zeta_n(x)$ by concavity, \eqref{e:end-escape-gradient} implies that
\[
 |\nabla_M \zeta_n(\vartheta_F)|^2 = \zeta_n'(\vartheta_F)^2 |\nabla_M \vartheta_F|^2 \le C_F \zeta_n'(\vartheta_F)^2 \vartheta_F \le C_F \zeta_n(\vartheta_F) .
\] Hence \eqref{e:end-ff-current} holds for the saturated weights with the same constant.

\paragraph{The BB part of the current.}
In the BB block the field $\mathcal Z$ is not small, since $\|V\|$ grows like the boost. We now show that, up to a remainder bounded by the real gradient energy, it is the generator of a conjugation, to which the equivariance \eqref{e:end-ward} applies. Write $G = \nabla_{\widetilde P} \vartheta_B$ and $\Xi = \operatorname{ch}_{\mathsf g} G$. Since $\vartheta_B$ depends on $P_0$ through $\widetilde P = \operatorname{ch}_{\mathsf g} P_0$, we have $\nabla_{P_0} \vartheta_B = \Xi$ and $V = B^* \Xi$, and
\begin{equation}\label{e:end-real-gradient}
 \nabla\vartheta_B \cdot \Re a \nabla\vartheta_B = \langle \Xi, D_N \Xi\rangle + \|\nabla_X \vartheta_B\|^2 = \|G\|^2 + \|\nabla_X \vartheta_B\|^2 .
\end{equation}
Let $\mathcal M = \lambda_f + \rho_f$, where $\lambda_f$ and $\rho_f$ are left and right multiplication by $f_0(X)$, so that $\mathcal M = 2s \cosh(\lambda_{\log \mathsf g} + \rho_{\log \mathsf g}) \operatorname{ch}_{\mathsf g}$. Substituting into \eqref{e:end-divided} in an eigenbasis of $\log \mathsf g$, we obtain
\begin{equation}\label{e:end-M-bounds}
 \|\operatorname{ch}_{\mathsf g} \mathcal M^{-1} V\| \le \|G\|/(2s) ,
 \qquad
 \operatorname{ch}_{\mathsf g} \mathcal M^{-1} \Lambda = \Lambda \operatorname{ch}_{\mathsf g}^{-1}/(2s) .
\end{equation}
Let $\mathfrak e$ be the off-diagonal solution of the dissipative Sylvester equation
\begin{equation}\label{e:end-sylvester}
 -\mathcal M \mathfrak e + \iu \Lambda [\mathfrak e, P_0] = V ,
\end{equation}
whose unweighted inverse has norm at most $(2s)^{-1}$.

We first identify the conjugation field of $\mathfrak e$. On restrictions to $\mathcal S$ of holomorphic functions, the generator $\mathcal W_{\mathfrak e}$ of the conjugation $S \mapsto e^{t\mathfrak e} S e^{-t\mathfrak e}$ acts as $\delta P \cdot \nabla_{P_0} + \delta X \cdot \nabla_X$ plus terms in the odd variables, which we denote by $\mathcal W_{\mathfrak e}^{\rm odd}$, where $(\delta P, \delta X)$ is the tangent vector of $\mathcal S$ whose image under the complexified tangent map $(\delta P, \delta X) \mapsto \delta P - \iu \Lambda (Df_0 \, \delta X + \delta X)$ is $[\mathfrak e, S_B]$. Comparing off-diagonal and block-diagonal parts, we have
\[
 \delta X = \iu \Lambda [\mathfrak e, S_B]_{\rm off} ,
 \qquad
 \delta P = [\mathfrak e, S_B]_{\rm diag} + \iu \Lambda Df_0(\delta X) .
\]
Since $\mathfrak e$ is off-diagonal, $[\mathfrak e, S_B]_{\rm off} = [\mathfrak e, P_0] - \iu [\mathfrak e, \Lambda f_0]$ and $[\mathfrak e, S_B]_{\rm diag} = -\iu [\mathfrak e, \Lambda X] = \iu \Lambda \{\mathfrak e, X\}$, and since $\Lambda \mathfrak e \Lambda = -\mathfrak e$, we have $\Lambda [\mathfrak e, \Lambda f_0] = -\{\mathfrak e, f_0\} = -\mathcal M \mathfrak e$. The Sylvester equation \eqref{e:end-sylvester} implies that $\delta X = V$. Next, differentiating $f_0^2 = s^2 + X^2$ shows that $Df_0(\{\mathfrak e, f_0\}) = \{\mathfrak e, X\}$, so the anticommutator terms cancel, and
\[
 \delta P = -\Lambda Df_0\bigl(\Lambda [\mathfrak e, P_0]\bigr) = \operatorname{th}_{\mathsf g} [\mathfrak e, P_0] .
\]
For the last identity, note that in an eigenbasis of $X$ we have $(Df_0 Y)_{ab} = \tanh((r_a + r_b)/2) Y_{ab}$ by \eqref{e:end-divided}, and that $\Lambda$ maps the eigenvector of $r_a$ to that of $-r_a$, since $\Lambda X \Lambda = -X$; hence $-\Lambda Df_0(\Lambda Y) = \operatorname{th}_{\mathsf g} Y$ for block-off-diagonal $Y$, in particular for $Y = [\mathfrak e, P_0]$. Since $\mathcal Z = -(T_P, V)$, we conclude that
\begin{equation}\label{e:end-current-identity}
 \mathcal Z \cdot \nabla = -\mathcal W_{\mathfrak e} + \mathcal W_{\mathfrak e}^{\rm odd} - (T_P - \delta P) \cdot \nabla_{P_0} .
\end{equation}

We now bound the pieces of \eqref{e:end-current-identity}; all constants are dimension-free. Assume $\|\widetilde P\| \le s/2$, which holds on the support of $\nabla\vartheta_B$ when $r_{\rm esc} < s_0/2$. Multiplying \eqref{e:end-sylvester} by $\operatorname{ch}_{\mathsf g} \mathcal M^{-1}$, and using \eqref{e:end-M-bounds} and $\|[\mathfrak e, P_0]\| \le 2 \|\operatorname{ch}_{\mathsf g} \mathfrak e\| \|\widetilde P\|$, we find
\begin{equation}\label{e:end-ward-current}
 \|\operatorname{ch}_{\mathsf g} \mathfrak e\| \le s^{-1} \|G\| \le C \|\widetilde P\| .
\end{equation}
The inequality $\cosh(a - c) \le 2 \cosh(a - b) \cosh(b - c)$ implies $\|\operatorname{ch}_{\mathsf g}(A_1 A_2)\| \le 2 \|\operatorname{ch}_{\mathsf g} A_1\| \|\operatorname{ch}_{\mathsf g} A_2\|$, and therefore
\[
 \|\operatorname{ch}_{\mathsf g} \delta P\| \le 4 \|\operatorname{ch}_{\mathsf g} \mathfrak e\| \|\widetilde P\| \le 4 s^{-1} \|G\| \|\widetilde P\| .
\]
For $T_P$ we use duality. For a unit block-diagonal $B'$, the direction $V' = DF_X^* \operatorname{ch}_{\mathsf g} B'$ has defect $d_X(\operatorname{ch}_{\mathsf g} B') = \|B'\|^2 = 1$, and $\nabla_X \vartheta_B$ involves the derivative of $\|\widetilde P\|^2 = (\|P_0\|^2 + \|\mathsf g P_0 \mathsf g^{-1}\|^2)/2$. By the second line of \eqref{e:end-connection}, we have
\[
 \|\operatorname{ch}_{\mathsf g} T_P\| = \sup_{\|B'\| = 1} \langle V', \nabla_X \vartheta_B\rangle \le 8 \sup|\chi_0'| \, \|\widetilde P\|^2 \sup_{\|B'\| = 1} \|D\mathsf g(V') \mathsf g^{-1}\|_{\rm op} \le C \|\widetilde P\|^2 .
\]
Combining the last two bounds with $D_N^{-1/2} = \operatorname{ch}_{\mathsf g}$ and $\|G\| \le C \|\widetilde P\|$, we obtain
\begin{equation}\label{e:end-remainder-current}
 \|D_N^{-1/2}(T_P - \delta P)\| \le C \|\widetilde P\|^2 ,
 \qquad
 \langle \Xi, D_N \Xi\rangle = \|G\|^2 .
\end{equation}
Since $\nabla\vartheta_B$ vanishes where $\|\widetilde P\| \ge r_{\rm esc}$, the squared remainder satisfies $\|\widetilde P\|^4 \le C r_{\rm esc}^2 \vartheta_B$, and by \eqref{e:end-real-gradient} the squared gradient of the weight in the real diffusion metric satisfies $\nabla\vartheta_B \cdot \Re a \nabla\vartheta_B \le C(\|G\|^2 + \|\widetilde P\|^4) \le C \vartheta_B$. The same argument gives the bound on the commutator of the conjugation field with $\vartheta_B$,
\[
\begin{aligned}
 |\mathcal W_{\mathfrak e} \vartheta_B|
 &\le |\langle \delta P, \Xi\rangle| + |\langle V, \nabla_X \vartheta_B\rangle| \\
 &\le \|\operatorname{ch}_{\mathsf g} \delta P\| \|G\| + 8 \sup|\chi_0'| \|\widetilde P\|^2 \|D\mathsf g(V) \mathsf g^{-1}\| \le C r_{\rm esc} \vartheta_B ,
\end{aligned}
\]
where for the middle term we used the second line of \eqref{e:end-connection} for $V = DF_X^* \Xi$, whose defect is $\|G\|^2$. Finally, in the transported frame, $\mathcal W_{\mathfrak e}^{\rm odd}$ acts on the odd coordinates by $O_1 \mapsto -\mathsf g^{-1} \mathfrak e \mathsf g \, O_1$ plus the frame term $\mathsf g^{-1} D\mathsf g(V)$. Since $\|\mathsf g^{-1} \mathfrak e \mathsf g\|^2 = 2 \|\operatorname{ch}_{\mathsf g} \mathfrak e\|^2 - \|\mathfrak e\|^2$, this action has norm at most $C \|G\|$ by \eqref{e:end-ward-current} and \eqref{e:end-connection}.

\paragraph{The parameter Hardy space.}
Let $\mathcal A_\rho$ be the Hardy space of holomorphic functions on the parameter ball of radius $\rho$ about the normalized base point $\Lambda$, with values in $\mathcal H_p(\mathcal S)$, and let $\mathbf N_\Gamma$ count the homogeneous degree in the parameter. A homogeneous polynomial $p$ of degree $n$ satisfies $\|p\|_{\mathcal A_\rho}^2 = \rho^{2n} \|p\|_{\mathcal A_1}^2$, so for fixed $u$,
\begin{equation}\label{e:end-ovsyannikov}
 \frac{\dd}{\dd t} \|u\|_{\mathcal A_{\rho(t)}}^2 = \frac{2 \rho'(t)}{\rho(t)} \langle u, \mathbf N_\Gamma u\rangle .
\end{equation}
Decreasing the radius $\rho$ during the evolution therefore supplies a negative number form. This is the device of a scale of Banach spaces of Ovsyannikov and Nirenberg--Nishida \cite{ovsjannikov1971nonlinear,nirenberg1972abstract,nishida1977note}. A bounded affine parameter field moves the degree by at most one, and Cauchy--Schwarz between neighboring degrees bounds its quadratic form by $C_k \langle u, (\mathbf N_\Gamma + 1) u\rangle$.

\paragraph{The weighted heat form.}
Let $u = e^{A \vartheta} f_\Gamma$, where $f_\Gamma$ is the physical family and $|A| \le 2 a_{\rm esc} W + C$. We insert \eqref{e:end-current-identity} into the current term of \eqref{e:end-conjugated-form}. The field $\mathfrak e = \mathfrak e(S)$ depends on the point, but $\mathcal W_{\mathfrak e(S)} f(S)$ involves only the value $\mathfrak e(S)$, so the equivariance \eqref{e:end-ward} applies pointwise and gives
\[
 \mathcal W_{\mathfrak e} u = \bigl\langle [\Gamma, \mathfrak e(S)], \partial_\Gamma \bigr\rangle u + A (\mathcal W_{\mathfrak e} \vartheta) u ,
\]
since $\vartheta$ does not depend on $\Gamma$.
By \eqref{e:end-ward-current}, $\|\mathfrak e\| \le \|\operatorname{ch}_{\mathsf g} \mathfrak e\| \le C r_{\rm esc}$, so the parameter field has form at most $C r_{\rm esc} \langle u, (\mathbf N_\Gamma + 1) u\rangle$ on $\mathcal A_\rho$, and the scalar commutator contributes at most $C A^2 r_{\rm esc} \int \vartheta_B |u|^2$. By \eqref{e:end-remainder-current} and Young's inequality in the metric $D_N$, the contribution of the remainder $(T_P - \delta P) \cdot \nabla_{P_0}$ is at most a fraction of the real gradient energy plus $C A^2 r_{\rm esc}^2 \int \vartheta_B |u|^2$, and $\mathcal W_{\mathfrak e}^{\rm odd}$ has norm $C \|G\|$. Collecting these bounds with the real-form calculation of \zcref{l:end-kinetic} and with \zcref{l:end-ff-current} for the FF part, we obtain
\begin{equation}\label{e:end-weighted-heat}
 \Re \bigl\langle u, e^{A\vartheta} L e^{-A\vartheta} u\bigr\rangle_{\mathcal A_\rho}
 \le - c \, \mathcal E_{\rm real}(u) + C_k W \|u\|^2 + C A^2 \int \vartheta |u|^2 + C_k |A| r_{\rm esc} \langle u, (\mathbf N_\Gamma + 1) u\rangle ,
\end{equation}
where $\mathcal E_{\rm real}(u)$ is the real gradient energy of the proof of \zcref{l:end-kinetic} and $C$ is universal. The last term comes from the parameter field. By \eqref{e:end-ovsyannikov}, it is absorbed when $\rho$ decreases at the logarithmic speed $C_k |A| r_{\rm esc}$.

\begin{proposition}\label{p:end-escape}
There exist universal constants $c, a_{\rm esc} > 0$ with $3 a_{\rm esc}/C_0 < c/4$ such that the following holds at fixed rank $k$ after choosing $r_{\rm esc}$ so small that $C_k a_{\rm esc} C_0 r_{\rm esc} \le \log 2$, where $C_k$ is the constant of the last term of \eqref{e:end-weighted-heat}. Let $\rho$ be the radius of a parameter ball about $\Lambda$ inside $\mathcal U_2$, and set $\rho_{\rm out} = \rho/2$. For $m = \lceil C_0 W \rceil$, every body weight $p$ and all large $W$,
\begin{equation}\label{e:end-tail}
 \bigl\| e^{2 a_{\rm esc} W \vartheta} f_{m, \Gamma} \bigr\|_{\mathcal A_{\rho_{\rm out}}(\mathcal H_p(\mathcal S))} \le C_k \eta^{-A_k} .
\end{equation}
\end{proposition}

\begin{proof}
Let $c$ be the onsite gain of \zcref{l:end-onsite}, and choose $a_{\rm esc}$ so small that $C(2a_{\rm esc} W + C)^2 \le \frac{c}{8} W^2$ for the constant $C$ of \eqref{e:end-weighted-heat}, and $3 a_{\rm esc}/C_0 < c/4$. We raise the escape coefficient along the block. We set
\[
 a_1 = -a_{\rm esc} ,
 \qquad
 a_m = 2 a_{\rm esc} ,
 \qquad
 a_j - a_{j - 1} = \frac{3 a_{\rm esc}}{m - 1} \quad (2 \le j \le m) .
\] Since $K_\tau 1 = 1$, we have $f_1 = w_\Gamma$, and since $a_1 < 0$, the bound on $w_\Gamma$ at the start of this section gives $\|e^{W a_1 \vartheta} f_1\|_{\mathcal A_\rho(\mathcal H_p(\mathcal S))} \le \|w_\Gamma\|_{\mathcal A_\rho(\mathcal H_p(\mathcal S))} \le C_k \eta^{-A_k}$; we start the induction at $j = 1$, since the raw constant function has no coefficient Hilbert norm.

For $2 \le j \le m$, during the heat interval of step $j$ we interpolate the coefficient $A(t)$ linearly from $W a_{j - 1}$ to $W a_j - c/2$. Since $m-1=C_0W+O(1)$ and $3a_{\rm esc}/C_0<c/4$, we have $W(a_j-a_{j-1})=(3a_{\rm esc}/C_0)(1+O(W^{-1}))\le c/4$ for all sufficiently large $W$. Its derivative therefore satisfies
\[
 A'(t) = \frac{W(a_j - a_{j - 1}) - c/2}{\tau} \le \Bigl(\frac c4 - \frac c2\Bigr) 2 W^2 = - \frac c2 W^2 .
\]
In the energy identity for $\|e^{A(t)\vartheta} u(t)\|^2_{\mathcal A_{\rho(t)}}$, the term $A'(t) \int \vartheta |u|^2$ is therefore at most $-\frac c2 W^2 \int \vartheta |u|^2$. By our choice of $a_{\rm esc}$, we have $C A^2 \le \frac c8 W^2$, and therefore this term dominates the term $C A^2 \int \vartheta |u|^2$ of \eqref{e:end-weighted-heat}.

The other terms of \eqref{e:end-weighted-heat} are lower order. The term $C_k W \|u\|^2$ integrates over the heat interval to the factor $e^{C_k W \tau} = e^{C_k/W}$, and the number form is absorbed by the decrease of $\rho$. After the heat, the function is bounded in the weight $e^{(W a_j - c/2)\vartheta}$. By \eqref{e:end-onsite}, the whole onsite factor satisfies $|w_\Gamma|_{1; h} \le e^{C_k/W + C_k \eta} e^{-c\vartheta}$, and therefore multiplication by it restores the weight $e^{W a_j \vartheta}$, up to the factor $e^{C_k/W + C_k \eta}$. The order of the factors is the actual onsite-after-heat order of $T_\Gamma$.

Iterating over the $m - 1 \le 2 C_0 W$ steps, these factors multiply to at most $e^{C_k C_0}$, and the total decrease of $\log \rho$ is at most $C_k a_{\rm esc} C_0 r_{\rm esc} \le \log 2$, so the final radius is at least $\rho_{\rm out}$. The universal $a_{\rm esc}$ is not shrunk with the rank, and this completes the proof of \eqref{e:end-tail}.

The calculation above is formal in two respects, which we now remove. First, we saturate $\vartheta_F$ by the bounded concave functions $\zeta_n$ described after \zcref{l:end-ff-current}, whose gradient and current bounds are uniform in $n$. Second, we carry out the calculation for the physical family with compact spatial cutoffs and on a larger parameter ball, retaining the boundary terms. Fixed unscaled derivatives and polynomial moments of the family are finite after the first step, because of the positive damping, and they dominate each cutoff error. We pass to the limit by spatial exhaustion and then by Fatou's lemma in the saturation. The equivariance \eqref{e:end-ward} is used only for the actual family, and the truncations enter only through these boundary terms.
\end{proof}

The zero set of $\vartheta$ is the union of the $2k + 1$ FF signatures of the saddle manifold. Since $\vartheta \ge c r^2$ outside the union of the normal cores of radius $r$, \eqref{e:end-tail} implies the global tail bound $C_k W^{A_k} e^{-c W r^2}$ for $f_m$ outside any fixed sufficiently small union of such cores.

\section{The endpoint factors on the tube}\label{s:end-raw}

We now turn to the adapted tube, with the tubular coordinates $(x, U)$ of \eqref{e:tube-map}, in one root signature. Recall the right endpoint $g_R$ and its analytic dual $g_L$ from \eqref{e:tube-table}, and the rotation phases $e^{-\iu \theta_\sigma}$ of the root supermatrices, with $\theta_\sigma = \frac12 \arg c_\sigma$ as in \eqref{e:tube-c} and $|\theta_\sigma| \le C|E|$. We write $U$ for the coordinate on the adapted real normal space of \zcref{d:tube-cycle} and $Z$ for its standardized version, so that $c_Z W |U|^2 \le |Z|^2 \le C_Z W|U|^2$ with universal constants $c_Z, C_Z$, and we set $w_a = e^{a|Z|^2}$ for $a \in \R$. Let $\widetilde\chi$ be a real invariant normal cutoff with $0 \le \widetilde\chi \le 1$, supported in the tube, such as $\chi_{\rm inv}$.

\begin{lemma}\label{l:end-raw-norms}
In the balanced signature, for every sufficiently small fixed $a > 0$,
\[
 \|e^{-a|Z|^2} \widetilde\chi g_R\| + \|e^{-a|Z|^2} \widetilde\chi g_L\| \le C_{k, a} .
\]
At every other signature the same norms are at most $C_{k, a} W^{A_k}$. The tangent part of the endpoint is the constant function, and for some sufficiently negative $p_0 = p_0(k)$ the same bounds hold in the body weight $v^{p_0}$.
\end{lemma}

\begin{proof}
We compute the quadratic parts first; the full endpoints differ from them by the bounded factors $w_{\rm anh}^{\mp 1/2}$ on the tube (\zcref{r:tube-transport}). In one even coordinate of root $\sigma$, write $U=e^{-\iu\theta_\sigma}x$ with $x$ real. The proof of \zcref{l:tube-quadratic} gives the quadratic half-weight $w_{\rm quad}^{1/2}=e^{-m_\sigma e^{-2\iu\theta_\sigma}x^2/4}$, while the Gaussian gauge maps the flat ground state $e^{-|c_\sigma|x^2/2}$ to the Wick vacuum $\Omega_0=1$. Here $Z=\sqrt{2|c_\sigma|}\,x$, so that $\gamma_h^2=e^{-|Z|^2/2}$. Against this Gaussian density of the positive Wick metric of \zcref{d:tube-wick}, the squared moduli of the quadratic parts of $g_R$ and $g_L$ therefore carry the residual real exponents
\[
 \pm \frac{\Re\bigl(m_\sigma e^{-2\iu\theta_\sigma}\bigr)}{4 |c_\sigma|} |Z|^2 = O(W^{-1}) |Z|^2 ,
\]
since $|c_\sigma| \asymp W$ by \eqref{e:tube-mu}. The odd coefficients contain the factors $(c_\sigma \pm m_\sigma/2) e^{-2\iu\theta_\sigma}/(2|c_\sigma|)$, which are bounded. In the balanced signature each normal root has equal even and odd dimensions, and the standardizing change of variables has canceling Berezinians. The norm is therefore bounded by a constant depending on $k$ times $\int e^{-(2a - C/W)|Z|^2} \dd Z$, uniformly for large $W$. The half-density $\varpi$ and the factors $w_{\rm anh}^{\pm 1/2}$ have bounded coefficients on the tube and preserve this estimate. In an unbalanced signature the same scaling calculation leaves a fixed power of $|c_\sigma|$, hence a fixed power of $W$, and the Gaussian estimate is unchanged; these powers of $W$ are kept until the unbalanced signature is suppressed in \zcref{s:assembly}. The tangent part is the constant function, whose norm is finite in the body weight $v^{p_0}$ for $p_0$ sufficiently negative.
\end{proof}

\paragraph{The left endpoint.}
The analytic left endpoint reduces to the right one. By \eqref{e:tube-table}, we have $g_L = w_0 g_R$ and $A_h = s_\Gamma T_h$, where $T_h$ and $s_\Gamma$ are symmetric for the analytic Berezin pairing. Thus $A_h^{\rm tr} = T_h s_\Gamma$, and
\begin{equation}\label{e:end-left}
 (A_h^{\rm tr})^n g_L = T_h A_h^{n - 1} (s_\Gamma w_0 g_R) ,
 \qquad
 \ell_m = (T_\Gamma^{\rm tr})^m 1 = K_{\tau_{\rm phys}} f_m .
\end{equation}
The second identity is \zcref{p:rep-exact}. Every family obtained from the left endpoint is therefore obtained from the right one, with the input $s_\Gamma w_0 g_R$ in place of $g_R$, followed by one extra unsourced step. Since $w_0^{\pm 1/2}$ are bounded multipliers on the tube and $s_\Gamma$ is the source factor of an adapted step, all the estimates below for families obtained from the right endpoint apply to those obtained from the left endpoint, and we state only the former.

\section{A weighted energy estimate for short blocks}\label{s:end-energy}

A block of $\lceil C_0 W \rceil$ steps has physical heat time of order $C_0/W$, which is why, as explained at the start of this section, we can work with energy estimates in the raw realization. We prove one such estimate, \zcref{l:end-energy}, for signed Gaussian weights and compact normal graphs, and transport it to the symmetric normal gauge by the similarity of \eqref{e:tube-table}, where it gives the signed ramp \zcref{c:end-ramp} and the bound \zcref{p:end-coupled} for a block on a normal graph. Its input on the onsite factor is \zcref{l:end-kick}. In the raw realization, the coefficient of $|b|^2$ per step on a graph of height $b$ comes only from the flat normal metric, the signed weight, the quadratic part of the onsite factor, and the velocity of the graph, and \zcref{r:end-universal} checks that it does not depend on the rank. We also prove the Davies--Gaffney estimate \zcref{l:end-davies}, which \zcref{s:end-attach} uses.

\paragraph{The raw steps.}
We work on the tube of one signature, in the raw realization of \zcref{d:tube-raw}, in which one link acts by the operator $K^\varpi$ of \eqref{e:tube-raw-kernel}, and in the coefficient metric of \zcref{l:cons-sectorial}, in which the odd normal coordinates carry their standardized scaling and the odd tangent coordinates a small degree metric. The adapted step and the frozen normal transfer, with their cutoffs, in the raw realization are
\begin{equation}\label{e:end-raw-steps}
 S_\Gamma = \chi_{\rm inv} \, s_\Gamma w_0 K^\varpi \chi_{\rm inv} ,
 \qquad
 S_N = \chi_{\rm inv} \, w_0 K^\varpi_{\rm nor} \chi_{\rm inv} .
\end{equation}
Here $w_0$ is the physical source-free weight, including its saddle value $\zeta_p=w_0(R_*)$ in signature $p$. Each raw step retains this scalar phase; since $|\zeta_p|=1$, it does not change the norm estimates below.
All the multipliers involved commute, and by \eqref{e:tube-table} we have, for all $n \ge 0$,
\begin{equation}\label{e:end-similarity}
 A_h^n = \gamma_h^{-1} w_0^{-1/2} \, S_\Gamma^n \, w_0^{1/2} \gamma_h ,
 \qquad
 \mathbf F_h^n = \gamma_h^{-1} w_0^{-1/2} \, S_N^n \, w_0^{1/2} \gamma_h ,
\end{equation}
where $A_h$ and $\mathbf F_h$ carry the same cutoffs. Let $\| \cdot \|_{\rm raw}$ be the norm of $L^2$ with respect to $\dd Z$ and the orbit measure, in the coefficient metric above. Recall from \eqref{e:tube-gamma} that the body of $\gamma_h$ is a Gaussian in $U$; multiplication by the body of $\gamma_h^{-1}$ is unitary from the raw metric onto the Wick metric up to a constant factor, and $w_0^{\pm 1/2}$ and the odd part of $\gamma_h^{\pm 1}$ are bounded coefficient multipliers on the tube. It follows that for all $|a| \le 1$,
\begin{equation}\label{e:end-conversion}
 C_k^{-1} \|w_a g\|_{\rm raw} \le \|w_a \gamma_h^{-1} w_0^{-1/2} g\| \le C_k \|w_a g\|_{\rm raw} ,
\end{equation}
where the constant factor of $\gamma_h$ cancels in \eqref{e:end-similarity}. The upper bound also holds for values on a compact normal graph $U \mapsto U_\lambda$ as in \eqref{e:cons-graph}, supported where the cutoffs equal one. Indeed, $w_0^{-1/2}$ is analytic and bounded on the complex tube, and if $Z_\beta$ denotes the standardized version of the height $\beta = \lambda \psi_{R_k}(U) b$, then the Gaussian body of $\gamma_h^{-1}$ satisfies
\[
 |\gamma_h^{-1}(Z + \iu Z_\beta)|^2 e^{-|Z|^2/2} = e^{-|Z_\beta|^2/2} \le 1 .
\]

\paragraph{Graph norms.}
We use the compact normal graphs \eqref{e:cons-graph} with radius $\bar r = R_k$, with $\psi_{R_k}$ supported where $\chi_{\rm inv} = 1$. In the applications the heights are canonical heights at radius at most $r_{\rm phys}$, and \zcref{l:end-height} below gives $|b|/R_k \le C_{\rm geo}(|E| + r_{\rm phys}) r_{\rm phys}/R_k$, which is small once $r_{\rm phys}/R_k$ is small. For $f$ holomorphic in the normal variables where $\psi_{R_k} \ne 0$, we define
\begin{equation}\label{e:end-graph-norm}
 \|f\|_{\lambda; p, a} = \bigl\| w_a(U_\lambda) \, v^p \rho_\lambda^{1/2} \, f(U_\lambda) \bigr\|_{\rm raw} ,
\end{equation}
where $w_a(U_\lambda) = e^{a Z_\lambda^T Z_\lambda}$ is the signed weight evaluated holomorphically, $Z_\lambda$ being the standardized version of $U_\lambda$. For $\lambda = 0$, the norm \eqref{e:end-graph-norm} is $\|w_a v^p f\|_{\rm raw}$ for all $f$.

\paragraph{Onsite factors and jet steps.}
Recall from \zcref{d:grass-norm,l:grass-norm} that the $\ell^1$ coefficient norm $|w|_1$, in the normalized monomials of the coefficient metric, bounds the norm of multiplication by $w$. Besides $S_\Gamma$ and $S_N$, we use the jet steps
\begin{equation}\label{e:end-jet-step}
 S^{(\alpha)} = \chi_{\rm inv} \, s_\Gamma w_0 J_\alpha K^\varpi \chi_{\rm inv} ,
\end{equation}
where $J_\alpha = w_\Gamma^{-1} \partial_Y^\alpha w_{\Gamma, Y} |_{Y = 0}$ is the ratio of a complete local jet of degree $d_\alpha$, a derivative at $Y = 0$ of the marked onsite weight $w_{\Gamma, Y}$ of \eqref{e:rep-weight}, to the onsite weight.

We first record the damping that the source factor $s_\Gamma$ provides on the parameter ball $\mathcal U_2$. It needs only the coercivity \eqref{e:end-damping} of the parameter balls. Recall from \zcref{s:stab-main} that, at the point $R(x, 0)$ of the saddle manifold, the BB block has the body $\kappa_E \Id - \iu s_E Q_B$, where $Q_B = Q_B(x)$ lies in the BB factor $H_k$ of the underlying manifold, and recall the body weight $v$ of \eqref{e:sigma-weight}.

\begin{lemma}\label{l:end-coercivity}
Let $\Gamma \in \mathcal U_2$. For every $Q_B \in H_k$, with body weight $v = 1 + \Tr(\Lambda_B Q_B)/2$,
\begin{equation}\label{e:end-coercivity}
 \Re \Tr(Q_B \Gamma_{BB}) \ge c_\eps \Tr(\Lambda_B Q_B) \ge c_\eps v ,
\end{equation}
where $c_\eps$ is the constant of \eqref{e:end-damping}. Moreover, there exists $c_0 > 0$, depending on $\mathcal U_2$, such that the source factor satisfies $|s_\Gamma|_1 \le e^{C_k \eta - c_0 \eta v}$ on the real tube.
\end{lemma}

\begin{proof}
We first prove \eqref{e:end-coercivity}. Write $Q_B = g \Lambda_B g^{-1}$ with $g \in U(k, k)$, as in the proof of \zcref{l:sigma-body}. Since $g^{-1} = \Lambda_B g^* \Lambda_B$, the matrix $\Lambda_B Q_B = (\Lambda_B g)(\Lambda_B g)^*$ is positive definite. Using $\Lambda_B^2 = \Id$, we write $\Tr(Q_B \Gamma_{BB}) = \Tr(\Lambda_B Q_B \, \Gamma_{BB} \Lambda_B)$, and the real part of this trace is the trace of $(\Lambda_B Q_B)^{1/2} \Re(\Gamma_{BB} \Lambda_B) (\Lambda_B Q_B)^{1/2}$, where $\Re(\Gamma_{BB} \Lambda_B)$ is the Hermitian part of $\Gamma_{BB} \Lambda_B$. Using \eqref{e:end-damping}, we obtain
\[
 \Re \Tr(Q_B \Gamma_{BB}) \ge c_\eps \Tr(\Lambda_B Q_B) = 2 c_\eps (v - 1) .
\]
By \zcref{l:sigma-body}\ref{i:sigma-body-trace}, we have $v - 1 \ge k \ge 1$, and therefore $2(v - 1) \ge v$. This proves \eqref{e:end-coercivity}.

We now bound the source factor. By \eqref{e:hist-normalized}, the body of the bosonic part of $s_\Gamma$ at $R(x, 0)$ is
\[
 e^{-\iu \eta \Tr((\kappa_E \Id - \iu s_E Q_B) \Gamma_{BB})} = c_\Gamma \, e^{-\eta s_E \Tr(Q_B \Gamma_{BB})} ,
 \qquad
 c_\Gamma = e^{-\iu \eta \kappa_E \Tr \Gamma_{BB}} .
\]
The imaginary part of $\Tr(Q_B \Gamma_{BB})$ gives a factor of modulus one, and $|c_\Gamma| \le e^{C_k \eta}$, since $|\Tr \Gamma_{BB}| \le k/2$ on $\mathcal U_2$. By \eqref{e:end-coercivity}, the modulus of this body is at most $e^{C_k \eta - c_\eps s_0 \eta v}$. The normal remainder of the source has size $\delta_W O_k(|U|) v$, which is bounded by a fixed fraction of the same damping on the tube. The nilpotent source terms carry the factors of the degree metric and damped envelopes of the form $\delta_W v$, and the compact FF terms contribute only a scalar error $O_k(\delta_W)$. These bounds give $|s_\Gamma|_1 \le e^{C_k \eta - c_0 \eta v}$ for some $c_0 > 0$ that depends on $\mathcal U_2$.
\end{proof}

The following lemma bounds the onsite factors $s_\Gamma w_0$, $w_0$ and $s_\Gamma w_0 J_\alpha$ of $S_\Gamma$, $S_N$ and $S^{(\alpha)}$ on the compact normal graphs.

\begin{lemma}\label{l:end-kick}
There exist universal constants $c_{\rm kick}, C_2 > 0$ such that the following holds at fixed rank $k$, after choosing $R_k$ sufficiently small and then $W$ sufficiently large. Let $\Gamma \in \mathcal U_2$, let $b$ be a real normal direction with $|b| \le R_k$, let $\lambda \in [0, 1]$, and let $w$ be one of the onsite factors $s_\Gamma w_0$ and $w_0$. Then at every point $(x, U)$ of the tube with $U$ real and in the support of $\chi_{\rm inv}$,
\begin{equation}\label{e:end-kick}
 |w(U_\lambda)|_1 \le \exp\bigl\{ C_k/W - c_{\rm kick} |U|^2 + C_2 |\beta|^2 + C_k R_k |\beta|^2 \bigr\} ,
 \qquad \beta = \lambda \psi_{R_k}(U) b .
\end{equation}
Moreover, the ratio $J_\alpha$ of \eqref{e:end-jet-step} satisfies $|J_\alpha|_1 \le C_k v^{d_\alpha}$ at the points $T(x)(R_* + U)T(x)^{-1}$ with $U$ complex in the tube and $T(x)$ a complex frame near a real one, and the onsite factor $s_\Gamma w_0 J_\alpha$ satisfies \eqref{e:end-kick} with the additional factor $C_k v^{d_\alpha}$.
\end{lemma}

\begin{proof}
We first bound the body of $w_0$. Recall that the weight $w_0$ is invariant under conjugation, so that on the tube it is a function of $R_* + U$ alone. By the proof of \zcref{l:tube-quadratic}, its normal Hessian at $R_*$ is $m_\sigma \Str(U^2)$ on a root block of type $\sigma$, and on the adapted real normal space of \zcref{d:tube-cycle} this form is $m_\sigma e^{-2\iu\theta_\sigma} |U|^2$. Since $|m_\sigma| \ge 2 s_0^2$ and $|\arg(m_\sigma e^{-2\iu\theta_\sigma})| \le C|E|$, its real part is at least $4 c_{\rm kick} |U|^2$ for a universal $c_{\rm kick} > 0$.

Let $q_2$ be this quadratic form, and write the body of $\log w_0(R_* + U) - \log w_0(R_*)$ as $-q_2(U)/2 + r_{\rm T}(U)$. The remainder $r_{\rm T}$ is analytic on the tube, and
\[
 r_{\rm T}(0) = Dr_{\rm T}(0) = D^2 r_{\rm T}(0) = 0 ,
 \qquad
 \|D^3 r_{\rm T}\| \le C_k .
\]
Taylor's formula gives
\begin{equation}\label{e:end-taylor}
 |r_{\rm T}(U + \iu\beta) - r_{\rm T}(U) - \iu Dr_{\rm T}(U)\beta| \le C_k (R_k + |\beta|) |\beta|^2 ,
 \qquad |Dr_{\rm T}(U)| \le C_k |U|^2 .
\end{equation}
Let $U$ and $\beta$ be real, with $|\beta| \le R_k$ and $C_k R_k \le c_{\rm kick}/4$. Using Young's inequality on the cross term $\Im(m_\sigma e^{-2\iu\theta_\sigma}) \langle U, \beta\rangle$, together with \eqref{e:end-taylor} and $|r_{\rm T}(U)| \le C_k R_k |U|^2$, we obtain
\[
 \begin{gathered}
 \Re\Bigl(-\frac{q_2(U + \iu\beta)}{2}\Bigr) \le -\frac{3 c_{\rm kick}}{2} |U|^2 + C |\beta|^2 , \\
 \Re\Bigl(-\frac{q_2(U + \iu\beta)}{2} + r_{\rm T}(U + \iu\beta)\Bigr) \le -c_{\rm kick} |U|^2 + C_2 |\beta|^2 + 2 C_k R_k |\beta|^2 .
 \end{gathered}
\]
Since $|w_0(R_*)| = 1$ by the saddle normalization, the second bound controls the body of $w_0$ on the graph.

We now bound the remaining factors in \eqref{e:end-kick}. The nonbody coefficients of $w_0$, divided by its body, are analytic and bounded on the tube, since every normal determinant has nonzero body there (\zcref{r:tube-transport}). Each of them contains at least two standardized odd normal coordinates, and hence a factor $h^2$. Next, by \zcref{l:end-coercivity}, the source factor satisfies $|s_\Gamma|_1 \le e^{C_k \eta - c_0 \eta v}$ on the real tube, with $c_0 > 0$ depending on the damping ball $\mathcal U_2$. Moving to complex normal points changes the exponent of $s_\Gamma$ by at most $C \eta |\beta| v \le C R_k \eta v$. We choose $R_k$ so small that $C R_k \le c_0/2$. Then half of the damping absorbs this change, and $|s_\Gamma(U_\lambda)|_1 \le e^{C_k \eta - c_0 \eta v/2}$. Since $\eta \le C W^{-2}$ and $1 + C_k h^2 \le e^{C_k/W}$, these bounds give \eqref{e:end-kick}. Since $|e^{c' \eta v} s_\Gamma(U_\lambda)|_1 \le e^{C_k \eta}$ for $0 \le c' \le c_0/2$, the same argument shows that \eqref{e:end-kick} also holds with $s_\Gamma$ replaced by $e^{c' \eta v} s_\Gamma$, for every $0 \le c' \le c_0/2$.

Finally, we treat a jet step. The ratio $J_\alpha$ is a polynomial of degree $d_\alpha$ in the entries of
\[
 (E - S)^{-1} = T(x) (E - R_* - U)^{-1} T(x)^{-1} .
\]
At the points of the statement, $E - R_* - U$ has a bounded inverse and $\|T(x)\| \|T(x)^{-1}\| \le C v$ by \eqref{e:hist-boost-props}, and therefore these entries are bounded by $C v$. We conclude that $|J_\alpha|_1 \le C_k v^{d_\alpha}$, with no growth in $\langle Z \rangle$, and $s_\Gamma w_0 J_\alpha$ satisfies \eqref{e:end-kick} with the additional factor $C_k v^{d_\alpha}$.
\end{proof}

\begin{lemma}\label{l:end-energy}
There exist universal constants $a_0, v_0, c_1, C_1 > 0$ such that the following holds at fixed rank $k$, after choosing $R_k$ sufficiently small and then $W$ sufficiently large. Let $1 \le n \le C_0 W$, let each of $S_1, \dots, S_n$ be $S_\Gamma$ or $S_N$, with $\Gamma \in \mathcal U_2$, and let $p$ be fixed. Let $a_0', \dots, a_n'$ satisfy $|a_j'| \le a_0$ and $|a_j' - a_{j - 1}'| \le v_0 h^2$, let $b$ be a real normal direction with $|b| \le c_1 R_k$, let $\lambda_0, \dots, \lambda_n \in [0, 1]$, and set $\beta_j = \lambda_j b$. Then
\begin{equation}\label{e:end-energy}
 \|S_n \cdots S_1 f\|_{\lambda_n; p, a_n'}
 \le C_k \exp\Bigl\{ \sum_{j = 1}^n \bigl[ C_1 \bigl(|\beta_j|^2 + W^2 |\beta_j - \beta_{j - 1}|^2\bigr) + C_k R_k |\beta_j|^2 \bigr] \Bigr\} \|f\|_{\lambda_0; p, a_0'}
\end{equation}
for all $f$ if $\lambda_0 = 0$, and for all $f$ that are holomorphic in the normal variables where $\psi_{R_k} \ne 0$ if $\lambda_0 > 0$. The constant $C_k$ may also depend on $C_0$. Moreover, let a fixed number $J$ of the $S_j$ be replaced by jet steps $S^{(\alpha_1)}, \dots, S^{(\alpha_J)}$ of \eqref{e:end-jet-step}, and let $d = d_{\alpha_1} + \dots + d_{\alpha_J}$ be their total degree. Then, for the same $f$,
\begin{equation}\label{e:end-jet-constant}
 \|S_n \cdots S_1 f\|_{\lambda_n; p, a_n'}
 \le C_k^{1 + J} \exp\Bigl\{ \sum_{j = 1}^n \bigl[ C_1 \bigl(|\beta_j|^2 + W^2 |\beta_j - \beta_{j - 1}|^2\bigr) + C_k R_k |\beta_j|^2 \bigr] \Bigr\} \|f\|_{\lambda_0; p + d, a_0'} .
\end{equation}
\end{lemma}

\begin{proof}
We first represent the block by evolutions on moving graphs. The kernel of $S_n \cdots S_1$ is an iterated integral over the integration variables between consecutive steps, which we call the \emph{nodes}. Where the cutoffs equal one, its integrand is holomorphic in the normal variables of each node, since the onsite factors are analytic on the tube and the ambient Gaussian is entire in the matrix point, which is affine in $U$ at each point of the saddle manifold. By Cauchy's theorem, we may move the normal integration at node $j$ to the graph of parameter $\lambda_j$, for $1 \le j < n$, without changing the kernel. The output is holomorphic where its cutoff equals one, and we evaluate it on the graph of parameter $\lambda_n$.

Fix $1 \le j \le n$, let $\lambda(t)$ interpolate linearly from $\lambda_{j - 1}$ to $\lambda_j$ over $0 \le t \le \tau = \tau_{\rm phys}$, and set $\beta(t) = \lambda(t) b$. We use the graph pull $\mathcal P_\lambda$ defined before \eqref{e:cons-moving}: the initial vector for the pulled heat is $\mathcal P_{\lambda_{j-1}}F$, including its half-Jacobian, where $F$ is the raw input of this step. Evaluating the output with $\mathcal P_{\lambda(t)}$ gives \eqref{e:cons-pulled}. By \zcref{l:cons-identification}, it agrees on the support of the cutoffs with the Dirichlet evolution of \eqref{e:cons-moving} on a slightly larger tube, up to an error $C_k W^{C_k} e^{-c R_k^2 W^2}$ times the input norm. The weights below are bounded by $e^{C W}$ on the tube. We may therefore neglect this error, and we work with the Dirichlet evolution $u(t)$ of $\partial_t u = (L_t + V_t) u$, which satisfies the energy identity \cite{lions1961equations}. For $S_N$ the operator $L_t$ is replaced by its normal part; the bounds below hold for both.

We now bound the forms. The ordinary part of $\Delta_{\rm nor}$ has constant coefficients: on a root block of type $\sigma$ it is $e^{2\iu \theta_\sigma}$ times the flat Laplacian of the real coordinate, and on the graph its coefficient matrix differs from this by at most $C|b|/R_k$. The horizontal part satisfies \eqref{e:cons-sectorial} by \zcref{l:cons-sectorial}, and its normal-energy term is absorbed by the normal part for $R_k$ small. The horizontal coefficients at $U + \iu \beta$ differ from those at $U$ by $O_k(|\beta|)$. The odd normal part of $\Delta_{\rm nor}$ has norm $C_k h^{-2}$. The first- and zeroth-order coefficients from the half-densities, the graph Jacobian, and the body weight $v^p$ are bounded by $C_k(R_k)$.

Next, we conjugate by the real norm weights $\psi_t$ specified below, which satisfy $|\nabla_U\psi_t|\le C W|U|$ with universal $C$. Outside the deformed region they are linear combinations of the rootwise Gaussian quadratics $|Z_\sigma|^2$ and $|U|^2$. The holomorphic Gaussian factor in \eqref{e:end-graph-norm} has modulus $e^{a\Re(Z_\lambda^TZ_\lambda)}$. We therefore apply this real multiplier directly to the pulled solution; its evolution contains $\partial_t\psi_t+e^{\psi_t}(L_t+V_t)e^{-\psi_t}$, without any need to conjugate by the complex phase.

The body weight $v^p$ commutes with the normal velocity. Writing $z=e^{\psi_t}v^pu$, we have
\[
 e^{\psi_t}V_te^{-\psi_t}=V_t-\mathsf v_t\cdot\nabla_U\psi_t.
\]
By \eqref{e:cons-velocity-bound}, \eqref{e:cons-graph-velocity}, and Young's inequality, for all $\varepsilon,\mu>0$,
\begin{equation}\label{e:end-moving-velocity}
 \begin{aligned}
 |\langle z,e^{\psi_t}V_te^{-\psi_t}z\rangle|
 &\le\varepsilon\mathcal E_{\rm nor}(z)
      +\mu W^2\||U|z\|^2\\
 &\qquad+C_{\varepsilon,\mu}|\lambda'b|^2\|z\|^2.
 \end{aligned}
\end{equation}
All constants in this velocity estimate are independent of rank, dimension, and the graph radius. In particular, no term proportional to $|\lambda'b|/R_k$ is introduced.

The normal charges require separate weight estimates. Outside $\{|U|\le2R_k\}$ the graph is the identity, its half-Jacobian is one, and every compact even normal charge annihilates the rootwise quadratics in $\psi_t$. Thus the even-charge weight commutators are supported where $|U|\le2R_k$. There their ordinary derivative coefficients are bounded by $C_k(|U|+|\beta|)\le C_kR_k$, giving a commutator bound $C_kR_k|\nabla_U\psi_t|$. An odd charge has ordinary derivative coefficients $O_k(h)$, also after the uniformly bounded graph change, so its weight commutator is $O_k(h|\nabla_U\psi_t|)=O_k(h^{-1}|U|)$ throughout the fixed enlarged tube. Estimate these commutators and their products by the adjoint bounds \eqref{e:cons-charge-adjoint}. Their forms are bounded by a small fraction of the gradient energies, $C_kR_k^2W^2\||U|z\|^2$, and $C_kh^{-2}\|z\|^2$. Fix the universal value of $\mu$ used below before decreasing $R_k$ at fixed rank, and absorb the middle term into a prescribed fraction of $\mu W^2\||U|z\|^2$. The enlarged Dirichlet tube need not have radius comparable to $R_k$. This uses direct odd-charge bounds, rather than invariance of an ordinary radial weight under odd charges.

Combining these estimates with the normal diffusion form, and choosing $c_1$ and $R_k$ sufficiently small, gives
\begin{equation}\label{e:end-energy-form}
\begin{aligned}
 \frac{\dd}{\dd t} \|e^{\psi_t} v^p u\|^2
 &\le 2 \bigl\langle e^{\psi_t} v^p u, \bigl(\partial_t \psi_t + C_5 |\nabla_U \psi_t|^2 + \mu W^2 |U|^2\bigr) e^{\psi_t} v^p u \bigr\rangle\\
 &\qquad + C_\mu \bigl(|\lambda' b|^2 + W^2 |\beta(t)|^2 + C_k h^{-2}\bigr) \|e^{\psi_t} v^p u\|^2 ,
\end{aligned}
\end{equation}
where $C_5$ is universal and $C_\mu$ depends only on $\mu$. The constant $C_5$ is universal because the normal metric is flat. Indeed, for the operator $a \Delta$ with a complex constant $a$ of positive real part and a real weight, the divergence terms in $e^{\psi} a \Delta e^{-\psi}$ cancel exactly, and
\[
 \Re \langle u, e^{\psi} a \Delta e^{-\psi} u\rangle
 \le -(\Re a - |\Im a|) \|\nabla u\|^2 + (\Re a + |\Im a|) \|(\nabla \psi) u\|^2 .
\]
Here $a = e^{2\iu\theta_\sigma}$, and the graph changes the coefficient of $|\nabla_U \psi|^2$ by a factor $1 + C(|E| + |b|/R_k)$. We may thus take $C_5 = 3$, after reserving the small gradient fractions in the preceding estimates. The velocity contribution is \eqref{e:end-moving-velocity}; the rank-dependent weight commutators enter only the allotted $\mu W^2|U|^2$ term and $C_kh^{-2}$ term. Thus the coefficient of $|\lambda'b|^2$ remains universal.

We next choose the weight on the heat interval of step $j$. Let $\alpha(t)$ interpolate linearly from $a_{j - 1}'$ to $a_j'$, and define
\[
 \psi_t = \alpha(t) \, \Re\bigl(Z_{\lambda(t)}^T Z_{\lambda(t)}\bigr) - \frac{c_{\rm kick} t}{2\tau} |U|^2 ,
\]
where $c_{\rm kick} > 0$ is the universal constant of \zcref{l:end-kick}. Since $\Re(Z_\lambda^T Z_\lambda) = |Z|^2 - \lambda^2 \psi_{R_k}^2 |Z_b|^2$, $|b| \le c_1 R_k$ and $|\alpha'| \le 2 v_0 W$, we have $|\nabla_U \psi_t| \le C a_0 W |U| + c_{\rm kick} |U|$ and
\[
 \partial_t \psi_t + C_5 |\nabla_U \psi_t|^2 + \mu W^2 |U|^2
 \le (6 v_0 + C a_0^2 + 2\mu - c_{\rm kick}) W^2 |U|^2 + C \bigl(|\lambda' b|^2 + W^2 |\beta(t)|^2\bigr)
\]
for $W$ large. We choose $\mu = c_{\rm kick}/8$, and $a_0$ and $v_0$ so small that $6 v_0 + C a_0^2 \le c_{\rm kick}/4$; the coefficient of $W^2 |U|^2$ is then negative. Inserting this bound into \eqref{e:end-energy-form} and integrating over $[0, \tau]$, we obtain
\begin{equation}\label{e:end-heat-step}
 \|e^{\psi_\tau} v^p u(\tau)\|
 \le \exp\bigl\{ C \bigl(W^2 |\beta_j - \beta_{j - 1}|^2 + |\beta_{j - 1}|^2 + |\beta_j|^2\bigr) + C_k/W \bigr\} \|e^{\psi_0} v^p u(0)\| ,
\end{equation}
where we used $W^2 \tau = 1/2$, $C_k h^{-2} \tau = C_k/(2W)$ and
\[
 \int_0^\tau |\lambda'|^2 \dd t = \frac{|\lambda_j - \lambda_{j - 1}|^2}{\tau} = 2 W^2 |\lambda_j - \lambda_{j - 1}|^2 .
\] At $t = 0$ the weight is that of $\| \cdot \|_{\lambda_{j - 1}; p, a_{j - 1}'}$, and at $t = \tau$ it is the weight of $\| \cdot \|_{\lambda_j; p, a_j'}$ divided by $e^{c_{\rm kick} |U|^2/2}$. At a shared node the output and input use the same pull $\mathcal P_{\lambda_j}$, so their half-Jacobian conventions agree exactly. No comparison of distinct coefficient metrics is made there. These estimates hold for arbitrary, including nonmonotone, choices of the $\lambda_j$.

The onsite factor $w \in \{s_\Gamma w_0, w_0\}$ of $S_j$ makes up this deficit. By \zcref{l:end-kick}, which applies since $|b| \le c_1 R_k \le R_k$, multiplication by $w$ and by the cutoff of $S_j$ maps the weight $e^{\psi_\tau}$ at $t = \tau$, which is the weight of $\| \cdot \|_{\lambda_j; p, a_j'}$ divided by $e^{c_{\rm kick} |U|^2/2}$, to the weight of $\| \cdot \|_{\lambda_j; p, a_j'}$, and it changes the norm by at most $\exp\{C_k/W + C_2 |\beta_j|^2 + C_k R_k |\beta_j|^2\}$. Multiplying the resulting bounds over $j$, and using $|\beta_{j - 1}|^2 \le 2 |\beta_j|^2 + 2 |\beta_j - \beta_{j - 1}|^2$ and $\sum_j C_k/W \le C_k C_0$, we obtain \eqref{e:end-energy}.

For a jet step $S^{(\alpha_i)}$, \zcref{l:end-kick} gives the additional factor $C_k v^{d_{\alpha_i}}$. We absorb it by lowering the body weight by $d_{\alpha_i}$ from that step on, and the rest of the argument is unchanged. The input then carries the body weight $p + d$, and the $J$ jet steps contribute the factor $C_k^J$, which proves \eqref{e:end-jet-constant}.
\end{proof}

The same energy method with an exponential weight in the normal coordinate gives a Davies--Gaffney estimate \cite{davies1989heat}, which \zcref{s:end-attach} uses to show that a disturbance created at normal distance of order one from the saddle manifold is exponentially small near it after one block. We state it on the tube of one signature $\alpha$, as in \zcref{s:end-attach}.

\begin{lemma}\label{l:end-davies}
There exists a universal constant $C > 0$ such that the following holds at fixed rank $k$, after choosing $R_k$ sufficiently small and then $W$ sufficiently large. Let $\alpha$ be a signature and $p \in \R$. Let $L_\alpha^{\rm raw}$ be the generator of the raw local heat, that is, of the ambient heat in the raw realization on a slightly larger Dirichlet tube of the signature $\alpha$, with all odd coordinates scaled by $h$, and let $\mathcal E_\alpha^{\rm real}(u) = \mathcal E_{\rm tan}(u) + \mathcal E_{\rm nor}(u)$ be the real gradient energy of \zcref{l:cons-sectorial}. Let $d_{\rm n}$ be a real function of the normal coordinate with Lipschitz constant one whose gradient $\nabla_U d_{\rm n}$ vanishes outside $\{|U| \le 2 R_k\}$, and let $a_{\rm D} \in \R$. Then there exists $c > 0$ such that, in the raw norm with the body weight $v^p$, for all $u$ in the form domain and all $t \ge 0$,
\begin{equation}\label{e:end-davies}
 \Re \langle u, L_\alpha^{\rm raw} u\rangle \le -c \, \mathcal E_\alpha^{\rm real}(u) + C_k W \|u\|^2 ,
 \qquad
 \|e^{a_{\rm D} d_{\rm n}} e^{t L_\alpha^{\rm raw}} e^{-a_{\rm D} d_{\rm n}}\| \le e^{(C_k W + C a_{\rm D}^2) t} .
\end{equation}
Moreover, for the onsite factors $w \in \{s_\Gamma w_0, w_0\}$ with $\Gamma \in \mathcal U_2$, the local step satisfies
\[
 \|e^{a_{\rm D} d_{\rm n}} w \, e^{\tau_{\rm phys} L_\alpha^{\rm raw}} e^{-a_{\rm D} d_{\rm n}}\| \le e^{C_k/W + (C_k W + C a_{\rm D}^2) \tau_{\rm phys}} .
\]
\end{lemma}

\begin{proof}
We first prove the form bound, using the orthogonal normal and horizontal decomposition \eqref{e:cons-decomposition}. By \zcref{l:cons-sectorial}, the ordinary principal part is a uniformly accretive perturbation of the flat normal metric and of the orbit metric of the group chart, with a universal margin in the normal block. A nilpotent ordinary principal coefficient contains two odd coordinates, so that it is $O(h^2)$, and it is absorbed in that margin. In the coordinates scaled by $h$, one odd normal derivative has norm $h^{-1}$, and the odd second-order part has norm at most $C_k h^{-2} = C_k W$. By Young's inequality, the remaining finite matrix terms and the terms of the transported frame are bounded by a small multiple of $\mathcal E_\alpha^{\rm real}(u)$ plus $C_k W \|u\|^2$, and so are the terms that the body weight $v^p$ adds, with constants depending on $p$. This proves the first bound in \eqref{e:end-davies}.

For the second bound we use Davies' method of exponential weights \cite{davies1989heat}. The weight $e^{a_{\rm D} d_{\rm n}}$ depends only on the normal coordinate. On the flat normal part, which is $e^{2\iu\theta_\sigma}$ times the flat Laplacian on a root block of type $\sigma$, the divergence terms cancel exactly, as in the proof of \zcref{l:end-energy}, and since $|\nabla_U d_{\rm n}| \le 1$ we have
\[
 \Re \langle u, e^{a_{\rm D} d_{\rm n}} e^{2\iu\theta_\sigma} \Delta e^{-a_{\rm D} d_{\rm n}} u\rangle
 \le -(\cos 2\theta_\sigma - |\sin 2\theta_\sigma|) \|\nabla u\|^2 + 2 a_{\rm D}^2 \|u\|^2 .
\]
In $L_H(U)$, the normal derivatives come only from the normal charges, which are first-order operators in $U$ with coefficients of size $O(|U|)$. In the form of the conjugated operator, their action on $e^{\pm a_{\rm D} d_{\rm n}}$ produces terms that carry the factor $a_{\rm D} \nabla_U d_{\rm n}$. By hypothesis, this factor vanishes outside $\{|U| \le 2 R_k\}$, where the coefficients of the normal charges are at most $C_k R_k$. By Young's inequality, these terms are therefore bounded by a small multiple of $\mathcal E_{\rm tan}(u)$ plus $C_k (2 R_k)^2 a_{\rm D}^2 \|u\|^2$, and $4 C_k R_k^2 \le 1$ once $R_k$ is small. Therefore
\[
 \Re \langle u, e^{a_{\rm D} d_{\rm n}} L_\alpha^{\rm raw} e^{-a_{\rm D} d_{\rm n}} u\rangle \le C_k W \|u\|^2 + C a_{\rm D}^2 \|u\|^2
\]
with a universal $C$, and the energy inequality for $e^{a_{\rm D} d_{\rm n}} e^{t L_\alpha^{\rm raw}} e^{-a_{\rm D} d_{\rm n}} u$ gives the second bound in \eqref{e:end-davies}. Finally, multiplication by $e^{a_{\rm D} d_{\rm n}}$ commutes with every onsite multiplier, and by \zcref{l:end-kick} with $b = 0$, multiplication by $w$ has norm at most $e^{C_k/W}$. This implies the bound for the local step.
\end{proof}

We set $c_{\rm D} = 1/(4C)$, with the universal constant $C$ of \zcref{l:end-davies}. It is the rate of the Gaussian decay in the barrier \eqref{e:end-barrier} below.

Since the energy interval of \zcref{t:interface} depends on the coefficient $C_1$ of \zcref{l:end-energy} through \eqref{e:end-Egeom} below, we now list its sources and check that it does not depend on the rank.

\begin{remark}\label{r:end-universal}
Summing \eqref{e:end-heat-step} and \eqref{e:end-kick} over the steps, with $|\beta_{j - 1}|^2 \le 2|\beta_j|^2 + 2|\beta_j - \beta_{j - 1}|^2$, shows that we may take $C_1 = 3C + C_2$, where $C$ is the constant of \eqref{e:end-heat-step} and $C_2$ that of \eqref{e:end-kick}. The constant $C$ comes from the time derivative of the weight, with the universal parameters $a_0$, $v_0$, and $c_{\rm kick}$, from the velocity term, through Young's inequality against the flat normal energy, and from the flat normal metric through $C_5$. The constant $C_2$ comes from the quadratic part $q_2$ of $\log w_0$, which is the scalar $m_\sigma$ times $\Str(U^2)$, and from Young's inequality with the universal $c_{\rm kick}$.

None of these involves the dimension of the normal space: the flat normal metric and the scalar Hessian act on the Hilbert--Schmidt norm, and the half-divergence in the moving-graph velocity cancels exactly in \eqref{e:cons-velocity-form}. The rank-one inverse bound \eqref{e:cons-graph-velocity} makes the velocity cost in \eqref{e:end-moving-velocity} universal, with no loss proportional to the total variation of the graph heights. The rank appears only in three ways: through the cubic Taylor remainder $r_{\rm T}$ and the horizontal coefficients at complex points, which come with a factor $R_k$ and appear as $C_k R_k |\beta_j|^2$; through the smallness of $|b|/R_k$ and $R_k$ needed to absorb the graph terms of the horizontal operator; and through prefactors $e^{C_k/W}$ per step, which include the odd-charge weight commutators and give $C_k$ over a block. The constants $c_1$, $a_0$, and $v_0$ are universal for the same reasons.

Consequently the constant $C_n = 3 C_1$ of \eqref{e:end-normal-block} below is universal. The constants $C_{\rm geo}$, $C_*$, and $c_{\rm D}$ are dimension-free as well, by \zcref{l:end-height}, by \zcref{p:end-shifted}, whose FF part rests on \zcref{l:end-ff-strip}, and by \zcref{l:end-davies}, whose constant comes from the flat normal metric and from the normal charges. The normal charges act on the Davies weight only where its gradient is nonzero, which by the hypothesis of that lemma is inside $\{|U| \le 2 R_k\}$, and there they contribute at most $C_k R_k^2 a_{\rm D}^2 \le a_{\rm D}^2$, for the parameter $a_{\rm D}$ of that lemma, once $R_k$ is small. Therefore the energy threshold $E_{\rm geom}$ of \eqref{e:end-Egeom} is universal.
\end{remark}

We now introduce the terms in which the rest of Part IV states its Gaussian bounds. Let $a \in \R$. We say that a function $f$ on the tube has \emph{Gaussian margin} $a$ if $\|w_a f\| = \|e^{a|Z|^2} f\|$ is finite, in the body weights at hand. By \zcref{l:end-raw-norms}, the endpoint factors $g_R$ and $g_L$ have every sufficiently small negative margin $-a$, but no positive margin. We call a sequence $a_0', \dots, a_n'$ with $a_0' = -a$, $a_n' = a$, and $|a_j' - a_{j - 1}'| \le v_0 h^2$, as in \zcref{l:end-energy}, a \emph{signed ramp} of length $n$, and we call a family \emph{prepared} if it has a positive Gaussian margin $a$ with $0 < a < a_0$. In the symmetric normal gauge, \zcref{l:end-energy} gives the following bound along a signed ramp, which turns a negative margin into a positive one.

\begin{corollary}\label{c:end-ramp}
Choose $0 < a < a_0$ and $\varrho > 0$ so that $2a/\varrho < v_0$. For $\varrho W \le n \le C_0 W$,
\[
 \|w_a \mathbf F_h^n w_a\| + \|w_a A_h^n w_a\| \le C_{k, a, \varrho, C_0} ,
\]
uniformly for $\Gamma \in \mathcal U_2$ and in every fixed body weight. Constant Gaussian weights $w_{a'}$ with $|a'| \le a_0$ are likewise stable over $0 \le n \le C_0 W$. If a fixed local source multiplier $m_{\rm src}$ has coefficient growth $C_k v^d \langle Z \rangle^{d'}$, then for $0 < a' < a$ it maps the input norm with Gaussian weight $w_a$ and body weight $v^{p + d}$ to the norm with $w_{a'}$ and body weight $v^p$, with a norm that does not depend on $h$. If $d' = 0$, we may take $a' = a$.
\end{corollary}

\begin{proof}
We take $a_j' = -a + 2aj/n$, so that
\[
 |a_j' - a_{j - 1}'| = \frac{2a}{n} \le \frac{2a}{\varrho W} \le v_0 h^2 .
\] Applying \zcref{l:end-energy} with $b = 0$, we obtain $\|w_a S_\Gamma^n w_a\|_{\rm raw} \le C_k$ and the same bound for $S_N$, in every body weight $v^p$. By \eqref{e:end-similarity} and \eqref{e:end-conversion}, the same bounds hold for $A_h^n$ and $\mathbf F_h^n$. The assertion for constant weights uses $a_j' = a'$ for all $j$. Finally, $\sup_Z \langle Z\rangle^{d'} e^{-(a - a')|Z|^2} < \infty$, which proves the multiplier bound, and for $d' = 0$ the multiplier commutes with $w_a$.
\end{proof}

We now separate the positive margin produced by the signed ramp from the negative Gaussian norms of the endpoint factors $g_R$ and $g_L$.

\begin{corollary}\label{c:end-margin}
Let $a$ and $\varrho$ be as in \zcref{c:end-ramp}, and let $\varrho W \le n \le C_0 W$. In the balanced signature,
\[
 \|w_a \mathbf F_h^n g_R\| + \|w_a \mathbf F_h^n g_L\| \le C_{k, a, \varrho, C_0} ,
\]
and at every other signature the same norms are at most $C_{k, a, \varrho, C_0} W^{A_k}$. The same bounds hold in the body weight $v^{p_0}$ of \zcref{l:end-raw-norms}.
\end{corollary}

\begin{proof}
Let $\widetilde\chi$ be a real cutoff as in \zcref{l:end-raw-norms} that equals one on the support of $\chi_{\rm inv}$, so that $\mathbf F_h = \mathbf F_h \widetilde\chi$. Then
\[
 \|w_a \mathbf F_h^n g\| \le \|w_a \mathbf F_h^n w_a\| \, \|e^{-a|Z|^2} \widetilde\chi g\| ,
\]
and \zcref{c:end-ramp} and \zcref{l:end-raw-norms} give the bounds. The weight $v^{p_0}$ commutes with $\mathbf F_h$.
\end{proof}

We now state the bound for a block of adapted steps on a normal graph in the symmetric normal gauge. Let $b$ be a real normal direction with $|b| \le c_1 R_k$, and let $U_1 = U + \iu \psi_{R_k}(U) b$ be the compact normal graph \eqref{e:cons-graph} with $\bar r = R_k$ and $\lambda = 1$. It has the constant height $b$ on the inner tube $\{|U| \le R_k\}$, and it is the identity wherever $\chi_{\rm inv} \ne 1$. For $a \in \R$, a body weight $p$, and a function $f$ on the tube that is holomorphic in the normal variables where $\psi_{R_k} \ne 0$, we define the graph norm in the symmetric normal gauge
\begin{equation}\label{e:end-gauge-graph-norm}
 \|f\|_{b; p, a} = \bigl\| w_a(U_1) \, v^p \rho_1^{1/2} \, f(U_1) \bigr\| ,
\end{equation}
where the norm on the right is the positive Wick metric of \zcref{d:tube-wick}. For $b = 0$, the norm \eqref{e:end-gauge-graph-norm} is $\|w_a v^p f\|$. By the version of \eqref{e:end-conversion} on graphs, $\|f\|_{b; p, a} \le C_k \|w_0^{1/2} \gamma_h f\|_{1; p, a}$, with the raw graph norm \eqref{e:end-graph-norm}.

\begin{proposition}\label{p:end-coupled}
There exist universal constants $a, C_n > 0$ and a universal $C_0$ such that, after choosing the coefficient metric and $R_k$ at fixed rank, the following holds for the adapted kernel. Let $m = \lceil C_0 W \rceil$, let $\Gamma \in \mathcal U_2$, let $p \in \R$, and let $b$ be a real normal direction with $|b| \le c_1 R_k$. Then for all $g$ on the real tube,
\begin{equation}\label{e:end-normal-block}
 \|A_h^m g\|_{b; p, a} \le C_k(R_k) \exp\bigl\{ C_n C_0 W |b|^2 + C_k W R_k |b|^2 \bigr\} \|w_{-a} v^p g\| ,
\end{equation}
with $C_n = 3 C_1$. The input has the Gaussian margin $-a$, and the output has the Gaussian margin $a$, on the real tube ($b = 0$) and on the graph. The estimates are uniform on the nested damping balls. For an input $f$ in the raw realization that is holomorphic in the normal variables where $\psi_{R_k} \ne 0$ and has $\|f\|_{1; p, a} < \infty$, using the same normal graph at every node gives, for every $0 \le j \le C_0 W$, including $j = 0$,
\[
 \|S_\Gamma^j f\|_{1; p, a} \le C_k \exp\bigl\{ (C_1 + C_k R_k) j |b|^2 \bigr\} \|f\|_{1; p, a} .
\]
If a prescribed finite number of complete local jets are inserted as jet steps \eqref{e:end-jet-step}, these bounds hold with the changes of \eqref{e:end-jet-constant}.
\end{proposition}

\begin{proof}
We keep every body variable on its real cycle and deform only the normal coordinates of the intermediate nodes, as in the proof of \zcref{l:end-energy}, with $\lambda_j = j/m$ for $0 \le j \le m$. The graph vanishes wherever an original real cutoff varies, so the input is real. We use the signed weights $a_j' = -a + 2aj/m$, running from $-a$ to $a$; this is possible since $m \ge \varrho W$. The heights $\beta_j = \lambda_j b$ satisfy
\[
 \sum_{j = 1}^m \bigl(|\beta_j|^2 + W^2 |\beta_j - \beta_{j - 1}|^2\bigr) \le \Bigl(m + \frac{W^2}{m}\Bigr) |b|^2 \le 3 C_0 W |b|^2 ,
\]
where we used $m \le 2 C_0 W$ and $W^2/m \le W/C_0 \le C_0 W$, since $C_0 \ge 1$. Similarly,
\[
 \sum_{j = 1}^m R_k |\beta_j|^2 \le 2 C_0 R_k W |b|^2 .
\]
Inserting these bounds into \eqref{e:end-energy}, we obtain the raw form of \eqref{e:end-normal-block}, for $S_\Gamma^m$ applied to $w_0^{1/2} \gamma_h g$. By \eqref{e:end-similarity}, we have $A_h^m g = \gamma_h^{-1} w_0^{-1/2} S_\Gamma^m (w_0^{1/2} \gamma_h g)$. The lower bound in \eqref{e:end-conversion} bounds the raw input norm by $C_k \|w_{-a} v^p g\|$, and its version on graphs bounds $\|A_h^m g\|_{b; p, a}$ by $C_k$ times the raw output norm on the graph. This proves \eqref{e:end-normal-block} with $C_n = 3 C_1$. The source appears only in the onsite bound \zcref{l:end-kick}, which holds uniformly for $\Gamma \in \mathcal U_2$, and it adds no rank-dependent term proportional to $W |b|^2$. By \zcref{r:end-universal}, the constants $C_1$ and $C_n = 3 C_1$ are universal.

For the assertion with the same graph at all nodes, we use \zcref{l:end-energy} with $\lambda_j = 1$ for all $j$, including the input, and with $a_j' = a$ for all $j$. The velocity terms vanish, and the exponent in \eqref{e:end-energy} reduces to $(C_1 + C_k R_k) j |b|^2$, for every $0 \le j \le C_0 W$. A complete local jet enters as a jet step, and in both arguments \eqref{e:end-jet-constant} replaces \eqref{e:end-energy} for blocks with jet steps. Finally, normal derivatives of order $\ell$ of the output, obtained by Cauchy's estimates on polydisks of radius $c/W$ in the normal variables, are bounded with an additional factor $C W^\ell$, and body derivatives require fixed stronger polynomial weights. This completes the proof.
\end{proof}

The estimates above use the source factor only through \eqref{e:end-kick}. The following lemma shows that all of them are uniform on the damping balls.

\begin{lemma}\label{l:end-real-family}
The power bounds of \zcref{t:stab-main}, the body-weight gain of \zcref{l:asm-weight-gain} and the signed normal preparation of \zcref{c:end-ramp} and \zcref{p:end-coupled} hold uniformly for $\Gamma \in \mathcal U_2$, in every fixed body weight, with the fixed changes of body weight that each finite jet requires. In particular, a leg of macroscopic length with positive damping, followed by a final block of $C_0 W$ steps, gives a family with a positive Gaussian margin in the family norm \eqref{e:end-family-norm}. For the even damping family and the finite BB and FF jet components of the original sources, this bound is $O(1)$ in the balanced signature. For the odd components of these jets, the bound holds with additional fixed powers of $W$ and fixed losses of body weight, and the polynomial factors of the unbalanced signatures are kept until they are suppressed in \zcref{s:assembly}. Moreover, multiplication by $s_\Gamma$ is holomorphic in $\Gamma \in \mathcal U_2$ as a map into the bounded operators on each weighted space, and every finite product of the operations of \zcref{d:end-generated} is holomorphic in $\Gamma \in \mathcal U_2$ as a Banach-space-valued function.
\end{lemma}

\begin{proof}
For the power bounds there is nothing to prove, since \zcref{t:stab-main} holds uniformly for complex damping in $\mathcal U_2$, with the complex frozen kick of \eqref{e:stab-kick} in its reference contraction; the constant $c_\Gamma$ of \eqref{e:stab-scalar} is kept out of the kick and gives a scalar term of the four-term bound. The other estimates use the source factor only through the onsite bound \eqref{e:end-kick} and through the damping, and we now check that these are uniform on $\mathcal U_2$.

By \zcref{l:end-coercivity}, the source factor has the damping $|s_\Gamma|_1 \le e^{C_k \eta - c_0 \eta v}$ uniformly on $\mathcal U_2$. The fixed derivatives of the exponent $\Tr(Q_B \Gamma_{BB})$ of \eqref{e:end-coercivity} along the orbit are bounded by $C_{k, j} v$, since conjugated unit tangent generators insert bounded commutators and $\|\Gamma\|$ is bounded. The onsite bound \eqref{e:end-kick} is thus uniform on the parameter ball, as \zcref{l:end-kick} states, and so are the estimates of \zcref{c:end-ramp} and \zcref{p:end-coupled}, which use the source only through it. The same positive damping proves the body-weight gain of \zcref{l:asm-weight-gain}, for the step and for its adjoint. A finite jet uses its fixed changes of body weight and Gaussian margin once, and the raw inputs have the bounds of \zcref{l:end-raw-norms}.

We next prove that $s_\Gamma$ is holomorphic. By \eqref{e:rep-weight}, $s_\Gamma = e^{-\iu \eta_0 \Str(S \Gamma)}$, and the exponent is linear in $\Gamma$. For a small even matrix $\delta$ the quotient $s_{\Gamma + \delta}/s_\Gamma$ is the exponential of a function that is linear in $\delta$. In the normalization \eqref{e:hist-normalized}, this function is at most $C \eta |\delta| v$ on the tube, as is the damping exponent, since $\|S_{BB}\| \le C v$ by \eqref{e:hist-boost-props}. By \zcref{l:end-coercivity}, we have $|s_\Gamma|_1 \le e^{C_k \eta - c_0 \eta v}$, and therefore
\[
 |s_{\Gamma + \delta} - s_\Gamma|_1
 \le |s_\Gamma|_1 \, C \eta |\delta| v \, e^{C \eta |\delta| v}
 \le C |\delta| \, e^{C_k \eta} \sup_{v \ge 1} \eta v \, e^{-(c_0 - C|\delta|) \eta v} ,
\]
which is at most $C' |\delta|$, uniformly in $v$, for $C|\delta| \le c_0/2$. The same expansion to second order in $\delta$ shows that the multiplication by $s_\Gamma$ is complex differentiable in the operator norm. The heat factors, the half-weights, and the cutoffs do not depend on $\Gamma$. It follows that every finite product of the operations of \zcref{d:end-generated} is holomorphic in the ordinary damping entries, with values in the weighted spaces. Integrating the uniform bounds over the ball proves the bound for \eqref{e:end-family-norm}. All local BB sources remain formal finite derivatives at zero.
\end{proof}

\section{Canonical coordinates near the saddle manifold}\label{s:end-canonical}

The physical chain lives on the cycle $\mathcal S$ and the adapted chain on the tube. To compare them near the saddle manifold, we write each point of the cycle in tubular coordinates. In the FF block, the cycle and the real tube share the compact orbit and differ only by the rotation $e^{-\iu\theta_\sigma}$ of the normal axes. In the BB block, the point of the cycle does not lie on the real tube, and a small complex conjugation, which we call the canonical gauge, brings it to a complex point of the tube. The normal height of that complex point must be bounded by $C_{\rm geo}(|E| R + R^2)$ at normal radius $R$, with a constant $C_{\rm geo}$ that does not depend on the rank, the dimension, or the boost.

\paragraph{The canonical equation.}
We use the coordinates of \zcref{s:end-cycle}. By \eqref{e:end-boost-conj}, the BB block of a point of the cycle satisfies $S_B = \mathsf g^{-1} R_{\mathsf g}(\widetilde P) \mathsf g$, where for a block-diagonal $n_B$ we write
\[
 R_{\mathsf g}(n_B) = R_{*, B} + n_B + \operatorname{th}_{\mathsf g} n_B .
\]
For an off-diagonal matrix $T$ we set $Y_{\mathsf g}(T) = \operatorname{ch}_{\mathsf g}^{-1} T$ and $T^\natural = \operatorname{Ad}_{\mathsf g} Y_{\mathsf g}(T) = T + \operatorname{th}_{\mathsf g} T$. Since $\operatorname{ad}_{\log \mathsf g}$ is selfadjoint for the Hilbert--Schmidt inner product, $\|\operatorname{ch}_{\mathsf g}^{-1}\| \le 1$ and $\|\operatorname{th}_{\mathsf g}\| \le 1$. Hence $\|Y_{\mathsf g}(T)\| \le \|T\|$, and $\|T^\natural\| \le \sqrt 2 \|T\|$ since its two block parities are orthogonal. Let $\Pi_{\rm off}$ and $\Pi_{\mathfrak k}$ be the projections onto off-diagonal and block-diagonal matrices. We look for an off-diagonal $T = T_{\mathsf g}(n_B)$ such that
\begin{equation}\label{e:end-canonical-equation}
 \Pi_{\rm off}\bigl(e^{T^\natural} R_{\mathsf g}(n_B) e^{-T^\natural}\bigr) = 0 ,
 \qquad
 U_{\mathsf g}(n_B) = \Pi_{\mathfrak k}\bigl(e^{T^\natural} R_{\mathsf g}(n_B) e^{-T^\natural}\bigr) - R_{*, B} .
\end{equation}
We call $U_{\mathsf g}(n_B)$ the canonical normal coordinate of the BB block. Since $e^{T^\natural} = \mathsf g e^{Y_{\mathsf g}(T)} \mathsf g^{-1}$, the BB block of the point of the cycle is then
\begin{equation}\label{e:end-canonical-frame}
 S_B = T_{\rm can}(R_{*, B} + U_{\mathsf g}(n_B)) T_{\rm can}^{-1} ,
 \qquad
 T_{\rm can} = S_{\mathsf g}^{-1} \mathsf g^{-1} ,
 \quad S_{\mathsf g} = e^{Y_{\mathsf g}(T_{\mathsf g}(n_B))} ,
\end{equation}
so that the canonical frame differs from the real frame $\mathsf g^{-1}$ by the small complex gauge $S_{\mathsf g}^{-1}$.

\begin{lemma}\label{l:end-height}
Let $E_0 \le 1/2$. There exist universal constants $r_{\rm c}, C > 0$ and $C_{\rm geo}$ such that the following holds for all $|E| \le E_0$.
\begin{enumerate}[label=(\alph*)]
\item\label{i:end-height-bb} \textup{(BB block.)} For every Hermitian off-diagonal $X$ and every block-diagonal $n_B$ with $\|n_B\| \le r_{\rm c}$, there exists a unique off-diagonal $T_{\mathsf g}(n_B)$ with $\|T_{\mathsf g}(n_B)\| \le s^{-1}\|n_B\|$ that solves \eqref{e:end-canonical-equation}. It is holomorphic in $n_B$, and
\[
 \|U_{\mathsf g}(n_B) - n_B\| \le C \|n_B\|^2 , \qquad \|S_{\mathsf g}^{\pm 1} - \Id\| \le C \|n_B\| .
\]
If moreover $n_B$ is Hermitian with $\|n_B\| \le R \le r_{\rm c}$, then the height of $U_{\mathsf g}(n_B)$ above the real tube satisfies $\|w_B\| \le C_{\rm geo}(|E| R + R^2)$.
\item\label{i:end-height-ff} \textup{(FF block.)} Let $M$ be Hermitian and $p \in \{0, \dots, 2k\}$, and suppose that $M = V(-s\Sigma_F + n_F)V^*$ with $V$ unitary, $\Sigma_F = \diag(\Id_p, -\Id_{2k - p})$ and $n_F$ Hermitian and block diagonal with $\|n_F\| \le R \le r_{\rm c}$. Then the FF block of the point of the cycle is the point of the complexified tube with the real orbit coordinate $V$ and the normal coordinate $U_F = \iu n_F$, and its height above the real tube satisfies $\|w_F\| = |\sin \theta_\sigma| \, \|n_F\| \le C_{\rm geo} |E| R$, blockwise for the roots $\sigma$.
\end{enumerate}
Consequently, the body of the canonical normal coordinate of a point of the cycle at normal radius $R \le r_{\rm c}$ has height at most $C_{\rm geo}(|E| R + R^2)$. The constants do not depend on $k$, on $X$ or on the matrix dimension.
\end{lemma}

Part \ref{i:end-height-ff} computes the rotation of the FF normal axes, which is of order $|E| R$. In the FF block no complex gauge is needed. Indeed, a Hermitian matrix $M = V(-s\Sigma_F + n_F)V^*$ as in \ref{i:end-height-ff}, whose eigenvalues are close to $\pm s$, is block diagonalized exactly by the unitary matrix $V$. The cycle point is therefore a point of the tube with a real orbit coordinate, and its normal coordinate $\iu n_F$ lies on the unrotated real form. Its height above the adapted real form $e^{-\iu\theta_\sigma} \iu \operatorname{Herm}$ comes only from the rotation, which is of order $|E|$ since the FF normal Hessian $m_\sigma$ has argument of order $|E|$.

\begin{proof}
We begin with \ref{i:end-height-bb}, which is a quantitative implicit function theorem in the Hilbert--Schmidt norm; we check that every constant is independent of the dimension and of the boost. Write $T^\natural$ as above and $\tilde n_B = n_B + \operatorname{th}_{\mathsf g} n_B$, so that $R_{\mathsf g}(n_B) = R_{*, B} + \tilde n_B$ and $\|\tilde n_B\| \le \sqrt 2 \|n_B\|$. The matrix $\operatorname{th}_{\mathsf g} T$ is block diagonal and commutes with $\Lambda$, which gives
\[
 [T^\natural, R_{*, B}] = [T, R_{*, B}] = 2\iu s \Lambda T .
\] The linear map $\mathcal L T = 2 \iu s \Lambda T$ preserves the off-diagonal matrices, and $\|\mathcal L^{-1}\| = (2s)^{-1}$.

Expanding $e^{T^\natural} R_{\mathsf g} e^{-T^\natural} = e^{\operatorname{ad}_{T^\natural}} R_{\mathsf g}$, we have
\[
 \Pi_{\rm off}\bigl(e^{\operatorname{ad}_{T^\natural}} R_{\mathsf g}(n_B)\bigr) = \mathcal L T + \operatorname{th}_{\mathsf g} n_B + \mathcal R(T, n_B) ,
 \]
 where
 \[
 \mathcal R(T, n_B) = \Pi_{\rm off}\Bigl([T^\natural, \tilde n_B] + \sum_{n \ge 2} \frac{\operatorname{ad}_{T^\natural}^n R_{\mathsf g}(n_B)}{n!}\Bigr) .
\]
Since $\|\operatorname{ad}_{T^\natural}^n R_{*, B}\| \le (2\|T^\natural\|)^{n - 1} 2s \|T\|$ and $\|T^\natural\| \le \sqrt 2 \|T\|$, there exists a universal $C_{\mathcal R}$ such that for $\|T\|, \|n_B\| \le 1$,
\[
 \begin{gathered}
 \|\mathcal R(T, n_B)\| \le C_{\mathcal R}(\|T\| \|n_B\| + \|T\|^2) , \\
 \|\mathcal R(T, n_B) - \mathcal R(T', n_B)\| \le C_{\mathcal R}(\|T\| + \|T'\| + \|n_B\|)\|T - T'\| .
 \end{gathered}
\]

The equation \eqref{e:end-canonical-equation} is therefore the fixed point equation
\[
 T = -\mathcal L^{-1}\bigl(\operatorname{th}_{\mathsf g} n_B + \mathcal R(T, n_B)\bigr) .
\]
For $\|n_B\| \le r_{\rm c}$ with $r_{\rm c}$ small, depending only on $C_{\mathcal R}$ and $s_0$, the right side maps the ball $\{\|T\| \le s^{-1}\|n_B\|\}$ into itself and is a contraction there. This gives $T_{\mathsf g}(n_B)$, which is holomorphic in $n_B$ as a locally uniform limit of holomorphic iterates.

Next, we compare $U_{\mathsf g}(n_B)$ with $n_B$. We have $\Pi_{\mathfrak k} \tilde n_B = n_B$, and $\Pi_{\mathfrak k}[T^\natural, R_{*, B}] = 0$ since $\mathcal L T$ is off-diagonal. Hence
\[
 U_{\mathsf g}(n_B) - n_B = \Pi_{\mathfrak k}\Bigl([T^\natural, \tilde n_B] + \sum_{n \ge 2} \frac{\operatorname{ad}_{T^\natural}^n R_{\mathsf g}(n_B)}{n!}\Bigr) ,
\]
whose norm is at most $C(\|T\| \|n_B\| + \|T\|^2) \le C\|n_B\|^2$. The bound on $S_{\mathsf g}^{\pm 1} - \Id$ follows from $\|Y_{\mathsf g}(T)\| \le \|T\| \le s^{-1}\|n_B\|$.

For the height, let $n_B$ be Hermitian. Since $s^2 = 1 - E^2/4$, we have $m_\sigma = 1 - r_\sigma^2 = 2s^2 - \iu \sigma E s$ and $c_\sigma^2 = m_\sigma(W^2 + m_\sigma/4)$ by \eqref{e:tube-mu}, so that
\[
 |\arg c_\sigma| \le \tfrac12 \arctan\frac{|E|}{2s} + \frac{C|E|}{W^2} \le C|E| , \qquad |\theta_\sigma| \le C|E| .
\]
On the root block of type $\sigma$, $n_B = e^{-\iu\theta_\sigma}(e^{\iu\theta_\sigma} n_B)$, and $e^{\iu\theta_\sigma} n_B = \cos\theta_\sigma n_B + \iu \sin\theta_\sigma n_B$, and the height of $n_B$ is $\sin\theta_\sigma$ times its block of type $\sigma$. Therefore the height $w_B$ of $U_{\mathsf g}(n_B)$ satisfies
\[
 \|w_B\| \le |\sin\theta_\sigma| \|n_B\| + \|U_{\mathsf g}(n_B) - n_B\| \le C|E| \|n_B\| + C \|n_B\|^2 ,
\]
which proves \ref{i:end-height-bb}. Every constant depends only on $s_0$ and on the inequality $\|[A, Y]\| \le 2\|A\|_{\rm op}\|Y\|$, which does not depend on the dimension.

We now prove \ref{i:end-height-ff}. The FF block of the point of the cycle is $\kappa \Id + \iu M = V(\kappa \Id - \iu s \Sigma_F + \iu n_F)V^*$, and $\kappa \Id - \iu s\Sigma_F$ is the FF block $R_{*, F}$ of the root matrix of signature $p$. Thus the point is $V(R_{*, F} + U_F)V^{-1}$ with $V$ in the real compact orbit group and the block-diagonal normal coordinate $U_F = \iu n_F$, which is the tubular form \eqref{e:tube-map} of the point; no complex conjugation is needed. The real form of the FF normal coordinates is $\iu$ times the Hermitian matrices, and on the root block of type $\sigma$ we have $\iu n_F = e^{-\iu\theta_\sigma}\bigl(\cos\theta_\sigma \, \iu n_F + \iu \sin\theta_\sigma \, \iu n_F\bigr)$. The real part of $U_F$ is $\cos\theta_\sigma \, \iu n_F$, and its height is $w_F = \sin\theta_\sigma \, \iu n_F$. Thus $\|w_F\| = |\sin\theta_\sigma| \|n_F\| \le C|E| R$, with the universal constant of the bound on $\theta_\sigma$ above. This proves \ref{i:end-height-ff}.

Finally, the body of the full supermatrix splits into its BB and FF blocks, and the body of the canonical map is the product of the two constructions above. Taking $C_{\rm geo}$ larger than the constants in \ref{i:end-height-bb} and \ref{i:end-height-ff}, and using $\|w\|^2 = \|w_B\|^2 + \|w_F\|^2$, we obtain the last assertion with $\sqrt 2 C_{\rm geo}$ in place of $C_{\rm geo}$, and we rename the constant.
\end{proof}

The construction extends to the full supermatrix by induction in the total odd degree. First apply the body frames of \zcref{l:end-height}, so that the transformed supermatrix is $R_*+U_{\rm b}+N$, where $U_{\rm b}$ is the body normal coordinate, $[\Sigma,U_{\rm b}]=0$, $\|U_{\rm b}\|\le C r_{\rm c}$, and $N$ has zero body. We seek an additional even nilpotent conjugation $e^Y$, with $\Sigma Y=-Y\Sigma$, that removes all entries between the two root spaces. At each positive degree, its unknown component satisfies a linear equation with the full body Jacobian
\[
 \mathcal J_{\rm b}Y=[Y,R_*+U_{\rm b}]
 =\mathcal L_\Sigma Y+[Y,U_{\rm b}],
 \qquad \mathcal L_\Sigma Y=2\iu s\Sigma Y .
\]
This formula applies to the BB, FF, BF and FB entries between the root spaces. In the Hilbert--Schmidt coefficient norm, $\|\mathcal L_\Sigma^{-1}\|=(2s)^{-1}$ and $\|\mathcal J_{\rm b}-\mathcal L_\Sigma\|\le2\|U_{\rm b}\|_{\rm op}\le C r_{\rm c}$. After a universal decrease of $r_{\rm c}$, a Neumann series therefore gives $\|\mathcal J_{\rm b}^{-1}\|\le(2s-Cr_{\rm c})^{-1}$. The right side at each degree is a polynomial in coefficients already determined. There are finitely many degrees at fixed rank, and this constructs every nilpotent normal shift and odd frame entry, with fixed-rank polynomial bounds in the body weight on each smaller tube. The body map is unchanged, so only its heights enter the energy threshold; the nilpotent parts are finite coefficient jets with rank-dependent bounds.

To fix the full frame, let $T_{\rm b}$ be the product of the BB canonical body frame and the FF unitary frame, and let $T_{\rm r}$ be the corresponding real body frame. We include the correction just constructed by setting $\widehat T_{\rm can}=T_{\rm b}e^{-Y}$ and $\widehat S=T_{\rm r}\widehat T_{\rm can}^{-1}$. Then the original supermatrix is $\widehat T_{\rm can}(R_*+U)\widehat T_{\rm can}^{-1}$ with $[\Sigma,U]=0$, and $\widehat T_{\rm can}=\widehat S^{-1}T_{\rm r}$. The body of $\widehat S$ is $S_{\mathsf g}$ in the BB block and the identity in the FF block.

We let $\Can$ denote the resulting canonical map, which takes a function on the tube, with its half-density, its Gaussian gauge, and its full nilpotent structure, to a function near the saddle manifold on the cycle. By \zcref{l:end-ward}\ref{i:end-ward-b} and the full frame identity above, for a family generated from the endpoint the composition with $\Can$ is the family at the conjugated damping $\widehat S\Gamma\widehat S^{-1}$ and directions $\widehat S\mathbf V\widehat S^{-1}$, evaluated at the real frame; the pushed frame keeps the normal coordinates unchanged. The body selection uses $S_{\mathsf g}$ as in \eqref{e:end-canonical-frame}, and the nilpotent corrections are retained through their finite coefficient expansion, as in \zcref{l:end-ward}\ref{i:end-ward-c}.

\paragraph{The physical cutoff.}
We now fix the real physical cutoff $\chi_{\rm phys}$ on the cycle, which equals one near the saddle manifold and vanishes at normal distance $r_{\rm phys}$ from it. Its body is a radial function of the real part of the canonical normal coordinate. Its nilpotent part is obtained by transporting a cutoff on the real tube along a homotopy of body cycles from the cycle to the real tube, which \zcref{s:assembly} also uses to return the cycle of integration to the tube.

Let $\chi$ be a smooth function on $[0, \infty)$ with values in $[0, 1]$, equal to one on $[0, r_1]$ and to zero on $[r_{\rm phys}, \infty)$. For a complex normal coordinate $U$ we write $U = U^{\rm re} + \iu U^{\rm im}$, where $U^{\rm re}$ and $U^{\rm im}$ lie in the real normal space of the adapted tube, so that $U^{\rm im}$ is the height of \zcref{l:end-height}. On the real tube we write $\chi_{\rm tube} = \chi(|U|)$.

We parametrize $\mathcal S$ near the saddle manifold by $y = (X, \widetilde P, M)$ as in \zcref{s:end-cycle}, together with the odd entries of the supermatrix, which we call the ambient odd coordinates, and we let $\mathcal Y$ be the parameter domain of $y$. We write $n_B = \widetilde P$, we let $T^\natural$ and $U_{\mathsf g}(n_B)$ be as in \zcref{l:end-height}\ref{i:end-height-bb}, and we write $M = V(-s \Sigma_F + n_F) V^*$ as in \zcref{l:end-height}\ref{i:end-height-ff}. For $0 \le t \le 1$, let $\Phi_t(y)$ be the body point with the blocks
\begin{equation}\label{e:asm-homotopy}
\begin{aligned}
 \Phi_t(y)_{\rm BB} &= \mathsf g^{-1} e^{-t T^\natural} \bigl( R_{*, B} + U_{\mathsf g}(n_B)^{\rm re} + \iu t \, U_{\mathsf g}(n_B)^{\rm im} \bigr) e^{t T^\natural} \mathsf g , \\
 \Phi_t(y)_{\rm FF} &= V \bigl( R_{*, F} + (\iu n_F)^{\rm re} + \iu t \, (\iu n_F)^{\rm im} \bigr) V^* ,
\end{aligned}
\end{equation}
and write $\Phi(t, y) = \Phi_t(y)$. We write $U_{\rm can}$ for the canonical normal coordinate of the point $y$ of the cycle, which is $U_{\mathsf g}(n_B)$ in the BB block and $\iu n_F$ in the FF block, and $U^{\rm re}_{\rm can}$ for its real part.

\begin{lemma}\label{l:asm-homotopy}
Let $0 \le t \le 1$ and $y \in \mathcal Y$, and write $U = U_{\mathsf g}(n_B)$.
\begin{enumerate}[label=(\alph*)]
\item\label{i:asm-homotopy-frame} The BB block of $\Phi_t(y)$ has the frame $S_{\mathsf g}^{-t} \mathsf g^{-1}$ and the normal coordinate $U^{\rm re} + \iu t \, U^{\rm im}$, and its FF block has the frame $V$ and the normal coordinate $(\iu n_F)^{\rm re} + \iu t \, (\iu n_F)^{\rm im}$.
\item\label{i:asm-homotopy-ends} The point $\Phi_1(y)$ is the body of the point $y$ of $\mathcal S$, and $\Phi_0$ is a diffeomorphism from a neighborhood of the saddle manifold in $\mathcal S$ onto a neighborhood of the saddle manifold in the real tube.
\item\label{i:asm-homotopy-bounds} There exists $A_\Phi$ such that $|\partial_t \Phi_t(y)|$ and $\|D \Phi_t(y)\|^{\dim - 1}$ are bounded by $C_k v_{\mathcal S}^{A_\Phi}$, where $D \Phi_t$ is the derivative in $y$ and $\dim$ is the real dimension of the body of $\mathcal S$.
\end{enumerate}
\end{lemma}

\begin{proof}
Recall that $S_{\mathsf g} = e^{Y_{\mathsf g}}$, with $Y_{\mathsf g} = Y_{\mathsf g}(T_{\mathsf g}(n_B))$, and that $e^{T^\natural} = \mathsf g e^{Y_{\mathsf g}} \mathsf g^{-1}$. Hence $\mathsf g^{-1} e^{-t T^\natural} = S_{\mathsf g}^{-t} \mathsf g^{-1}$, and \ref{i:asm-homotopy-frame} follows from \eqref{e:asm-homotopy}. At $t = 1$, the BB block has the canonical frame
\[
 T_{\rm can} = S_{\mathsf g}^{-1} \mathsf g^{-1} = \mathsf g^{-1} e^{-T^\natural}
\]
of \eqref{e:end-canonical-frame} and the normal coordinate $U^{\rm re} + \iu U^{\rm im} = U$. Therefore \eqref{e:end-canonical-frame} and \zcref{l:end-height}\ref{i:end-height-ff} show that $\Phi_1(y)$ is the body of the point $y$ of $\mathcal S$. At $t = 0$, the frames $\mathsf g^{-1}$ and $V$ and the normal coordinates are real, and \zcref{l:end-height} implies that $\Phi_0$ is a diffeomorphism onto a neighborhood of the saddle manifold in the real tube. This proves \ref{i:asm-homotopy-ends}.

For \ref{i:asm-homotopy-bounds}, recall that $\Phi_t$ is built from $\mathsf g^{\pm 1}$, whose norms are at most $(3 v_{\mathcal S})^{1/2}$ by \eqref{e:hist-boost-props} and whose logarithmic derivatives are bounded by \eqref{e:end-connection}, and from $T^\natural$ and $U_{\mathsf g}(n_B)$, which are holomorphic in $n_B$ with bounds uniform in the boost by \zcref{l:end-height}. For instance, we have
\[
 \partial_t \Phi_t(y)_{\rm BB} = \mathsf g^{-1} e^{-t T^\natural} \bigl( -[T^\natural, R_{*, B} + U^{\rm re} + \iu t U^{\rm im}] + \iu U^{\rm im} \bigr) e^{t T^\natural} \mathsf g ,
 \qquad
 \|T^\natural\| \le \sqrt 2 \, s^{-1} \|n_B\| .
\]
The other derivatives are products of the same factors, and each factor is bounded by a power of $v_{\mathcal S}$.
\end{proof}

We fix the nilpotent part of the physical cutoff by transporting $\chi_{\rm tube}$ along the homotopy. In the ambient odd coordinates, the nilpotent coefficients of $\chi_{\rm tube} = \chi(|U|)$ are polynomials in the nilpotent part of $U$ with coefficients $\chi^{(j)}(|U|)$, $j \ge 1$. On $[0, 1] \times \mathcal Y$ we set
\begin{equation}\label{e:asm-cutoff}
 \chi_\Phi(t, y) = \chi_{\rm tube}(\Phi_0(y)) ,
 \qquad
 \chi_{\rm phys}(y) = \chi_\Phi(1, y) ,
\end{equation}
coefficientwise in the ambient odd coordinates. By \zcref{l:asm-homotopy}\ref{i:asm-homotopy-frame} at $t = 0$, the cutoff $\chi_{\rm phys}$ has the body $\chi(|U^{\rm re}_{\rm can}|)$. Therefore $\chi_{\rm phys} = 1$ where $|U_{\rm can}| \le r_1$, and $\chi_{\rm phys}$, together with all its nilpotent coefficients, vanishes where $|U^{\rm re}_{\rm can}| \ge r_{\rm phys}$. The nilpotent coefficients of $\chi_\Phi$ and the derivatives of all its coefficients are supported in the annulus $\{y : r_1 \le |U^{\rm re}_{\rm can}(y)| \le r_{\rm phys}\}$, which we call the annulus where $\chi_{\rm phys}$ varies.

\paragraph{The strip of the actual cycle.}
The physical chain on the cycle is compared with the references on the tube through normal graphs of the cycle itself. For a constant small Hermitian block-diagonal matrix $D$, we shift the physical normal $\widetilde P$ to $\widetilde P + \iu D$, that is, $P_0$ to $P_0 + \iu P_D$ at fixed $X$, where we write $P_D = \operatorname{ch}_{\mathsf g}^{-1} D$. This shift has unit Jacobian, since only the block-diagonal coordinate is translated. For a Hermitian $D_F$, we also shift the FF block from $\kappa \Id + \iu M$ to $\kappa \Id + \iu M + D_F$. We write $\mathcal S_D$ for the shifted cycle, and we define $w_{\Gamma, D, D_F}$ to be the onsite weight at the shifted point, as a function of the coordinates $(P_0, X, M)$ and the odd coordinates. Recall the defect $d_X(\Xi)$ of \eqref{e:end-defect}, and let
\[
 d(X, X') = \|X - X'\|^2 - \|f_0(X) - f_0(X')\|^2
\]
denote the defect of the BB graph between $X$ and $X'$, which is nonnegative by \eqref{e:contour-edge-identity}. The following proposition shows that the partial chains continue to the shifted cycles, with bounds that grow like $e^{C_* j (\|D\|^2 + \|D_F\|^2)}$, and it gives the resulting bound near the saddle manifold in the coordinates of the tube.

\begin{proposition}\label{p:end-shifted}
There exist universal constants $r_{\rm s} \in (0, s_0/4]$, $R_{\rm s}, C, C_*, c' > 0$ such that the following holds at fixed rank $k$ for all sufficiently large $W$. Let $\Gamma \in \mathcal U_2$, let $p \in \R$, and let $D$ be a block-diagonal Hermitian matrix and $D_F$ a Hermitian matrix with $\|D\| + \|D_F\| \le r_{\rm s}$.
\begin{enumerate}[label=(\alph*)]
\item\label{i:end-shifted-defect} For every block-diagonal Hermitian matrix $\Xi$,
\begin{equation}\label{e:end-shifted-defect}
 \|D P_D^* \Xi\| \le C \|D\| d_X(\Xi)^{1/2} ,
 \qquad
 |\langle DF_X^* \Xi, D P_D^* \Xi\rangle| \le C \|D\| d_X(\Xi) ,
\end{equation}
and the ambient heat pulled to $\mathcal S_D$ satisfies the bound $\exp[(C_k W + C_{k, p}) t]$ of \zcref{l:end-kinetic} on $\mathcal H_p(\mathcal S)$, for $0 \le t \le \tau_{\rm phys}$.
\item\label{i:end-shifted-onsite} The shifted onsite weight satisfies
\begin{equation}\label{e:end-strip}
 |w_{\Gamma, D, D_F}|_{1; h} \le e^{C_*(\|D\|^2 + \|D_F\|^2) + C_k/W + C_k \eta} \, e^{-c' \vartheta - c' \eta v_{\mathcal S}} .
\end{equation}
\item\label{i:end-shifted-cont} For every $j \ge 1$, the partial chain $f_j = T_\Gamma^j 1$ extends holomorphically from $\mathcal S$ to a neighborhood of $\mathcal S$ that contains $\mathcal S_D$, and $f_{j + 1}|_{\mathcal S_D}$ is the image of $f_j|_{\mathcal S_D}$ under the shifted transfer operator, the heat on $\mathcal S_D$ followed by multiplication by $w_{\Gamma, D, D_F}$. For $1 \le j \le C_0 W$,
\begin{equation}\label{e:end-rough-strip}
 \|f_j|_{\mathcal S_D}\|_{\mathcal H_p(\mathcal S)} \le C_k W^{A_k} \exp\bigl[C_k C_0 + C_* j (\|D\|^2 + \|D_F\|^2)\bigr] .
\end{equation}
\item\label{i:end-shifted-collar} Let $0 < R \le R_{\rm s}$ and $1 \le j \le C_0 W$. The partial chain $f_j$, written in the coordinates of the tube through the canonical map, has norm on the set $\{|U| \le R\}$ of the tube at most
\begin{equation}\label{e:end-actual-collar}
 C_k W^{A_k} \exp\bigl[C_k C_0 + 16 C_{\rm geo}^2 C_* C_0 W (E^2 R^2 + R^4)\bigr] ,
\end{equation}
uniformly for $\Gamma$ in a compact parameter ball strictly inside the parameter ball of \zcref{p:end-escape}.
\end{enumerate}
\end{proposition}

\begin{proof}
We first prove \ref{i:end-shifted-defect}. Let $\Xi$ be the Fourier variable of $P_0$, as in \zcref{l:end-kinetic}. Since $\operatorname{ch}_{\mathsf g} = \frac12(\operatorname{Ad}_{\mathsf g} + \operatorname{Ad}_{\mathsf g^{-1}})$, its derivative in a direction $V$ is
\[
 (D_V \operatorname{ch}_{\mathsf g}) Y = \tfrac12\bigl([D_V\mathsf g \, \mathsf g^{-1}, \mathsf g Y \mathsf g^{-1}] + [\mathsf g^{-1} Y \mathsf g, \mathsf g^{-1} D_V \mathsf g]\bigr) .
\]
For block-diagonal $Y$ we have $\|\operatorname{Ad}_{\mathsf g^{\pm 1}} Y\|^2 = 2 \|\operatorname{ch}_{\mathsf g} Y\|^2 - \|Y\|^2$, and therefore
\[
 \|(D_V \operatorname{ch}_{\mathsf g}) P_D\| \le \sqrt 2 \bigl(\|D_V\mathsf g \, \mathsf g^{-1}\| + \|\mathsf g^{-1} D_V \mathsf g\|\bigr) \|D\| .
\]
Differentiating $\operatorname{ch}_{\mathsf g} P_D = D$, we obtain $\langle \Xi, D_V P_D\rangle = -\langle \operatorname{ch}_{\mathsf g}^{-1} \Xi, (D_V \operatorname{ch}_{\mathsf g}) P_D\rangle$. Using the first line of \eqref{e:end-connection} for unit directions $V$, and the second line for $V = DF_X^* \Xi$, we obtain \eqref{e:end-shifted-defect}. The second, stronger bound is needed for the directions $\Xi$ whose defect $d_X(\Xi)$ is small compared with $\|\Xi\|^2$. In the Fourier variable the shift replaces $\phi_\Xi$ by $\phi_\Xi - \langle \Xi, P_D(X)\rangle$, which is still real, and \eqref{e:end-shifted-defect} implies that the shifted defect satisfies
\[
 \|\Xi\|^2 - \|D(F_X + P_D)^* \Xi\|^2 \ge \bigl(1 - 2C\|D\| - C^2\|D\|^2\bigr) d_X(\Xi) .
\]
For $r_{\rm s}$ small, the right side is at least $d_X(\Xi)/2 \ge 0$, and the proof of \zcref{l:end-kinetic} gives the shifted kinetic estimate in \ref{i:end-shifted-defect}.

We next prove \ref{i:end-shifted-onsite}, beginning with the shifted BB onsite factor. Let $\kappa = E/2$ and set
\[
 L = \mathsf g^{-1}\Lambda P_0 \mathsf g^{-1} ,
 \qquad
 L_D = \mathsf g^{-1}\Lambda P_D \mathsf g^{-1} = \Lambda \operatorname{Ad}_{\mathsf g}(P_D) ,
 \qquad
 A_\kappa = s\Id + \iu(L - \kappa\Lambda) .
\]
The holomorphic BB phase is, up to its saddle constant, $\widetilde V_\kappa(P_0) = \frac12 \Tr P_0^2 + \kappa \Tr P_0 - \iu s \Tr L + \Tr \log A_\kappa$, with real part $V_\kappa$. Its derivative in the direction $\iu P_D$ has real part $\Tr[(s\Id - \Re A_\kappa^{-1}) L_D]$. Let $A = \Id + L^2$ and $\mathcal M_L = A^{-1/2}\{\Lambda, L\}A^{-1/2}$. The inequality $2|\langle \Lambda u, L u\rangle| \le \|u\|^2 + \|L u\|^2$ implies that $\|\mathcal M_L\|_{\rm op} \le 1$. With $H_L = L - \kappa\Lambda$, we have $\Re A_\kappa^{-1} = s(s^2 + H_L^2)^{-1}$ and $s^2 + H_L^2 = A^{1/2}(\Id - \kappa \mathcal M_L)A^{1/2}$, by $\kappa^2 + s^2 = 1$. Therefore
\[
 \Re A_\kappa^{-1} = s A^{-1/2}(\Id - \kappa \mathcal M_L)^{-1} A^{-1/2} .
\]

We also use $\|\Id - A^{-1}\|^2 \le \Tr \log A$ and $\|L A^{-1/2}\|^2 \le \Tr \log A$, which follow from $x/(1 + x) \le \log(1 + x)$, so that $\|\mathcal M_L\| \le 2 (\Tr \log A)^{1/2}$. It follows that
\[
\begin{aligned}
 \|s\Id - \Re A_\kappa^{-1}\|
 &\le s\|\Id - A^{-1}\| + s\bigl\|A^{-1/2}\bigl((\Id - \kappa \mathcal M_L)^{-1} - \Id\bigr)A^{-1/2}\bigr\| \\
 &\le \Bigl(1 + \frac{2|\kappa|}{1 - |\kappa|}\Bigr) (\Tr \log A)^{1/2} .
\end{aligned}
\]
By the concavity bound \eqref{e:hist-coercive} for the first relation, and since $L_D = \Lambda(D + \operatorname{th}_{\mathsf g} D)$ is an orthogonal sum with $\|\operatorname{th}_{\mathsf g} D\|^2 = \|D\|^2 - \|P_D\|^2$ for the second, we have
\[
 \Tr \log A = 2\Bigl(V_0 - \frac12 \Tr P_0^2\Bigr) \le 4 V_\kappa ,
 \qquad
 \|L_D\|^2 = 2\|D\|^2 - \|P_D\|^2 \le 2\|D\|^2 ,
\]
and Young's inequality bounds the first variation by $\mu V_\kappa + C_\mu \|D\|^2$. Let $0 \le t \le 1$. Since $\sqrt 2 \|D\| \le s_0/2$ and $\|L_D\|_{\rm op} \le \|L_D\| \le \sqrt 2 \|D\|$, the Hermitian part $s\Id - t L_D$ of $A_\kappa - t L_D$ is at least $s\Id/2$; in particular the BB block stays invertible on $\mathcal S_D$, so the shifted factor has no poles. The second variation of the logarithm is bounded by $C \|L_D\|^2 \le 2C\|D\|^2$, and the Gaussian second variation is $-\|P_D\|^2$. Taylor's formula yields, with dimension-free constants,
\[
 \Re \widetilde V_\kappa(P_0 + \iu P_D) \ge (1 - \mu) V_\kappa(P_0) - C_\mu \|D\|^2 .
\]

For the FF block, \zcref{l:end-ff-strip} with the shift $D_F$ bounds the body. For the nonbody coefficients we use, as in the proof of \zcref{l:end-ff-strip}, Hadamard's bound by the column norms $y_i^{1/2}$ in the eigenbasis of $M$, since the joint diagonalization used in \zcref{l:end-onsite} is not available for the shifted factor; the damping is treated as in \zcref{l:end-onsite}. Combining these bounds, we obtain \eqref{e:end-strip}.

We now prove \ref{i:end-shifted-cont}, that is, we identify the partial chains on the shifted cycle with the holomorphic continuation of the partial chains on $\mathcal S$. Let $f$ be one of the partial chains $f_j = T_\Gamma^j 1$. For a point $S$ of $\mathcal S_D$, we define $f(S)$ by the same iterated integral over $\mathcal S$, with the complex output point $S$. The link Gaussian from the complex output $S$ to a point $S' \in \mathcal S$ has, up to the FF and odd parts, the real exponent
\[
 \|P_0 - P_0'\|^2 - \|P_D\|^2 + d(X, X') + 2 \Tr\bigl(P_D \Lambda (f_0(X) - f_0(X'))\bigr) .
\]
The defect and the cross term grow at the same exponential rate as $X'$ moves away from $X$, and the integral converges because $\|D\|$ is small.

To see this, we write $\mathsf g = \mathsf g_X$ and $\mathsf g' = \mathsf g_{X'}$, and we let $\mathsf g \mathsf g'^{-1} = k_1 e^Y k_2$ be the Cartan decomposition of this element of $U(k, k)$, with $k_1$ and $k_2$ block diagonal and unitary, and with $Y$ Hermitian and off-diagonal, with eigenvalues $\pm y_j$ for $1 \le j \le k$. By \eqref{e:contour-edge-identity}, we have
\begin{equation}\label{e:end-graph-defect}
 d(X, X') = s^2 \Tr\bigl(\mathsf g^2 \mathsf g'^{-2} + \mathsf g^{-2} \mathsf g'^2 - 2 \Id\bigr) = 4 s^2 \sum_{j = 1}^k (\cosh 2 y_j - 1) .
\end{equation}
The matrix $f_0(X')$ is the block-diagonal part of $s \mathsf g'^2$, by \eqref{e:end-boost}. Since $P_D$ is block diagonal, $\mathsf g \Lambda = \Lambda \mathsf g^{-1}$ and $\operatorname{Ad}_{\mathsf g} P_D = D + \operatorname{th}_{\mathsf g} D$, we find
\[
 2 \Tr\bigl(P_D \Lambda (f_0(X) - f_0(X'))\bigr) = 2 s \Tr\bigl((D + \operatorname{th}_{\mathsf g} D)(\Lambda - k_1 \Lambda e^{-2 Y} k_1^{-1})\bigr) .
\]
We have $\|D + \operatorname{th}_{\mathsf g} D\| \le \sqrt 2 \|D\|$, the matrix $k_1$ commutes with $\Lambda$, and
\[
 \|\Lambda - \Lambda e^{-2 Y}\|^2 = 4 \sum_{j = 1}^k \cosh 2 y_j \, (\cosh 2 y_j - 1) \le \frac{d(X, X')}{s^2} + \frac{d(X, X')^2}{4 s^4} .
\]
By the Cauchy--Schwarz inequality for the Hilbert--Schmidt inner product, it follows that
\[
 \bigl|2 \Tr\bigl(P_D \Lambda (f_0(X) - f_0(X'))\bigr)\bigr| \le \sqrt 2 \|D\| \bigl(s^{-1} d(X, X') + 2 d(X, X')^{1/2}\bigr) ,
\]
uniformly in the boost. Since $\sqrt 2 \|D\| \le s_0/2$, Young's inequality and $\|P_D\| \le \|D\|$ show that the real exponent is at least $\|P_0 - P_0'\|^2 + d(X, X')/4 - 9 \|D\|^2$. In particular, the integral converges locally uniformly, and $f$ is holomorphic near $\mathcal S$.

Next, the heat on $\mathcal S_D$ applied to the restriction of $f$ is the restriction of $K_\tau f$. Indeed, at fixed $(X', M')$ and fixed odd coordinates, we may shift the $P_0'$-integral back by Cauchy's theorem, since the integrand is holomorphic in $P_0'$ on the strip $\|\Im \widetilde P'\| \le \|D\|$, has no poles there by the invertibility above, and has the Gaussian decay $e^{-\|P_0'\|^2/2 + \|P_D\|^2/2}$ uniformly on the strip. The FF shift is treated in the same way in $M'$. By induction on $j$, $f_{j + 1}|_{\mathcal S_D}$ is the shifted onsite weight times $(K_\tau f_j)|_{\mathcal S_D}$, which is the image of $f_j|_{\mathcal S_D}$ under the shifted transfer operator.

We start from $\|w_{\Gamma, D, D_F}\|_{\mathcal H_p(\mathcal S)} \le C_k \eta^{-A_k} e^{C_* \|D\|^2}$, and we apply the shifted kinetic estimate of \ref{i:end-shifted-defect} and the bound \eqref{e:end-strip} at each step. Since $e^{-c' \vartheta} \le 1$ and the factors $e^{C_k/W + C_k \eta}$ multiply to at most $e^{C_k C_0}$ over $j \le C_0 W$ steps, we obtain \eqref{e:end-rough-strip}.

Finally, we prove \ref{i:end-shifted-collar}. The canonical gauge and the normal height selected by the canonical map both depend on the output point. We control both selections by \zcref{l:tools-submean}, applied jointly in $\zeta = (\Gamma, D, D_F)$ before the real body is integrated, on a compact parameter ball strictly inside the Hardy ball of \zcref{s:end-escape}, on which the Bergman integral is bounded by the Hardy norm. If the selected heights have norm at most $B$, we use a ball of radius $B$ in $(D, D_F)$ about the selected heights and a fixed radius in $\Gamma$, after a linear rescaling as in \zcref{r:tools-ellipsoid}. For complex $D$, the imaginary part of $D$ is a real translation of $P_0$ with unit Jacobian at fixed $X$. It acts as a real magnetic potential, which does not change the real part of the form and preserves the norm of $\mathcal H_p(\mathcal S)$, and the genuine imaginary strip is $\Re D$, of norm at most $2B$. For $R_{\rm s}$ small, $2B \le r_{\rm s}/2$, and therefore \eqref{e:end-rough-strip} holds on that ball with $4B^2$ in place of $\|D\|^2 + \|D_F\|^2$. The volume ratio of the submean lemma is a constant that depends on $k$ but not on $B$ or $W$. Fubini's theorem bounds the norm of the selected values by that constant times $e^{4 C_* m B^2}$ times the bound \eqref{e:end-rough-strip}, where $m \le 2 C_0 W$. The nilpotent canonical corrections are kept coefficientwise, and they change the bound by fixed powers of $W$, once, at the output. By \zcref{l:end-height}, we have $B^2 \le 2C_{\rm geo}^2(E^2 R^2 + R^4)$ on the set $\{|U| \le R\}$, and therefore
\[
 4 C_* m B^2 \le 16 C_{\rm geo}^2 C_* C_0 W (E^2 R^2 + R^4) .
\]
This proves \eqref{e:end-actual-collar}.
\end{proof}

\paragraph{Curved graphs.}
Bounds at constant height imply bounds on curved graphs, with a prefactor that depends on $k$. Let $F$ be Hilbert-space valued and holomorphic in the complex normal coordinate $w \in \C^d$, with all half-densities included, and let $b(x)$ be measurable with $|b(x)| \le B$. Suppose that $\int \|F(x + \iu v)\|^2 \dd x \le M^2$ for all $|v| \le 2B$. We apply \zcref{l:tools-submean} with $\zeta = w$, the function $(w, x) \mapsto F(x + w)$, the selection $\zeta_*(x) = \iu b(x)$, and $\rho = B$. The ball $B(\iu b(x), B)$ lies in $\{|\Re w| < B, \, |\Im w| < 2B\}$, and Fubini's theorem in $y = x + \Re w$ and $v = \Im w$ gives
\begin{equation}\label{e:end-curved}
 \int \|F(x + \iu b(x))\|^2 \dd x \le \frac{\operatorname{vol}_{\R^d}(B) \operatorname{vol}_{\R^d}(2B)}{\operatorname{vol}_{\R^{2d}}(B)} M^2 .
\end{equation}
The ratio depends on $d$ but not on $B$ or $W$, and it enters once, at the output, and not at the nodes. On a chart where the cutoffs equal one the submean balls lie where the real cutoff equals one.

\section{The energy threshold and the physical residual}\label{s:end-residual}

We now fix the energy threshold and show that a family of finite prepared norm, continued to the cycle by the canonical map, has an exponentially small residual on the annulus $r_1 \le |U| \le r_{\rm phys}$, where the physical cutoff varies. We begin with the prepared norm.

\paragraph{The prepared norm.}
We fix the constant $C_k$ in the exponent of \eqref{e:end-normal-block}, and we set
\[
 C_{\rm prep} = C_n C_0 + C_k R_k ,
\]
so that this exponent is $C_{\rm prep} W |b|^2$. For a family $f_{\Gamma, \mathbf V}$ generated from the endpoint that is holomorphic in the normal variables where $\psi_{R_k} \ne 0$, for a parameter ball $\mathcal U$ and a body weight $p$, we define the \emph{prepared norm}
\begin{equation}\label{e:end-prep-norm}
 \|f\|_{{\rm prep}, \mathcal U; p}^2 = \sup_{|b| \le c_1 R_k} e^{-2 C_{\rm prep} W |b|^2} \int_{\mathcal U} \sum_\ell \|f_{\Gamma, \ell}\|_{b; p, a}^2 \dd\Gamma ,
\end{equation}
with the components $f_{\Gamma, \ell}$ of \eqref{e:end-family-norm} and the Gaussian margin $a$ of \zcref{p:end-coupled}. The term with $b = 0$ is the family norm \eqref{e:end-family-norm}, so that $\|f\|_{\mathcal U; p, a} \le \|f\|_{{\rm prep}, \mathcal U; p}$. Integrating \eqref{e:end-normal-block} over $\Gamma \in \mathcal U_2$ and summing over the components, we find that the output of a block of $m = \lceil C_0 W \rceil$ adapted steps satisfies
\begin{equation}\label{e:end-prep-block}
 \|A_h^m g\|_{{\rm prep}, \mathcal U_2; p} \le C_k(R_k) \|g\|_{\mathcal U_2; p, -a}
\end{equation}
for every family $g$ generated from the endpoint, where on the right is the family norm \eqref{e:end-family-norm} with the Gaussian margin $-a$. By the last assertion of \zcref{p:end-coupled}, \eqref{e:end-prep-block} also holds for a block that contains finitely many jet steps, with the changes of \eqref{e:end-jet-constant}.

The prepared norm controls the values of a family on the complex normal graphs of height $|b| \le c_1 R_k$. A positive Gaussian margin on the real tube, which makes a family prepared, does not bound these values. The residual bounds of this section use them, and they are therefore stated for families of finite prepared norm, such as the outputs of blocks in \eqref{e:end-prep-block}.

\paragraph{The energy threshold.}
The Gaussian weight $e^{a|Z|^2}$ of the prepared norm, evaluated at the complex normal point $U + \iu b$, has the real exponent
\[
 a(|Z|^2 - |Z_b|^2) \ge c_{\rm ann} W |U|^2 - C_{\rm ann} W |b|^2 ,
\]
with the universal constants $c_{\rm ann} = a c_Z$ and $C_{\rm ann} = a C_Z$. Conversion from the symmetric normal gauge to the physical image under $\Can$ also multiplies by $\gamma_h$, besides the bounded half-weight and half-density factors. The ordinary body of this Gaussian satisfies
\begin{equation}\label{e:end-gauge-growth}
 |\gamma_h(U+\iu b)_\emptyset|^2
 = e^{-(|Z|^2-|Z_b|^2)/2},
 \qquad
 e^{|Z_b|^2/4}\le e^{C_{\rm gau}W|b|^2},
 \qquad C_{\rm gau}=C_Z/4.
\end{equation}
Since the ordinary Wick density is $e^{-|Z|^2/2}$, the conversion of a norm on this graph therefore costs $e^{|Z_b|^2/4}$. The odd Gaussian factors are bounded coefficient multipliers; the other changes of half-density and frame require only fixed constants and polynomial body weights. Thus $C_{\rm gau}$ is a separate, universal height cost, while $C_{\rm ann}=aC_Z$ records only the signed Gaussian weight. Recall the universal rate $c_{\rm D}$ of the Davies--Gaffney estimate \zcref{l:end-davies}, which gives the decay term $-c_{\rm D} W d_{\rm col}^2/C_0$ in the exponent of the barrier \eqref{e:end-barrier} below, and recall that the collar distance of the barrier is $d_{\rm col} = R_k/8$. We choose $E_{\rm geom} > 0$ so small that
\begin{equation}\label{e:end-Egeom}
 4 (C_n C_0 + C_{\rm ann}+C_{\rm gau}) C_{\rm geo}^2 E_{\rm geom}^2 \le \frac{c_{\rm ann}}{4} ,
 \qquad
 8192 \, C_{\rm geo}^2 C_* C_0^2 E_{\rm geom}^2 \le c_{\rm D} .
\end{equation}
The first condition is used in the proof of \zcref{l:end-shell}. The second makes the term $16 C_{\rm geo}^2 C_* C_0 W E_{\rm geom}^2 R_k^2$ of the barrier \eqref{e:end-barrier} at most an eighth of the decay term $c_{\rm D} W d_{\rm col}^2/C_0 = c_{\rm D} W R_k^2/(64 C_0)$ of its exponent. Since $c_{\rm ann}$ is proportional to $a$, the two conditions amount to
\[
 E_{\rm geom} \lesssim C_{\rm geo}^{-1} \Bigl(\frac{a}{C_n C_0+C_{\rm ann}+C_{\rm gau}}\Bigr)^{1/2} ,
 \qquad
 E_{\rm geom} \lesssim \frac{1}{C_{\rm geo} C_0} \Bigl(\frac{c_{\rm D}}{C_*}\Bigr)^{1/2} ,
\]
where $0 < a < a_0$ and $C_0 \ge \varrho > 2a/v_0$. Every constant in this chain is universal and depends only on constants chosen before it in \zcref{tab:end-constants}: $C_n$ by \zcref{r:end-universal}, $C_{\rm gau}=C_Z/4$ by the standardized normal-coordinate bounds, $C_{\rm geo}$ by \zcref{l:end-height}, $C_*$ by \eqref{e:end-strip} and $c_{\rm D}$ by \zcref{l:end-davies}. Therefore $E_{\rm geom}$ is universal. We do not give it explicitly, since these universal constants are not computed. We set $c_{\rm sh} = c_{\rm ann}/4$.

\paragraph{The shell jets.}
Let $K_{{\rm ad}, s}$ denote the adapted heat over time $s$, and $\mathbf 1_{\rm ann}$ the indicator of the annulus $r_1 \le |U^{\rm re}_{\rm can}| \le r_{\rm phys}$ where the physical cutoff varies, defined after \eqref{e:asm-cutoff}. Let $\| \cdot \|_{\rm jets}$ be the sum of the $\mathcal H_p(\mathcal S)$ norms of the finitely many normal and tangent derivatives used in \zcref{s:assembly}, together with the derivatives of order at most one; we call these derivatives, restricted to the annulus, the \emph{shell jets}. Recall the canonical map $\Can$ of \zcref{s:end-canonical} and the physical cutoff $\chi_{\rm phys}$ of \eqref{e:asm-cutoff}, and set $\Can_{\rm phys} = \chi_{\rm phys} \Can$. The following proposition, with its two lemmas, shows that a family of finite prepared norm \eqref{e:end-prep-norm}, continued to the cycle by the canonical map, has an exponentially small heat residual: the physical step applied to its canonical image differs from the canonical image of the adapted step only through the commutator of the physical heat with $\chi_{\rm phys}$, which lives on the annulus, and there the family is exponentially small.

\begin{lemma}\label{l:end-shell}
Let $|E| \le E_{\rm geom}$, choose the nested radii of \zcref{tab:end-constants} at fixed rank, and let $p \in \R$. There exist $A_{\rm ann} \ge 0$ and $p_{\rm ann} \ge p$, depending only on $k$, $p$, the orders of the shell jets, and the prescribed local jets of the family, such that the following holds for all sufficiently large $W$. Let $f = f_{\Gamma, \mathbf V}$ be a family generated from the endpoint that is holomorphic in the normal variables where $\psi_{R_k} \ne 0$, and let $\Gamma \in \mathcal U_0$. Then
\begin{equation}\label{e:end-shell}
 \sup_{0 \le s \le \tau_{\rm phys}} \bigl\| \mathbf 1_{\rm ann} \, \Can K_{{\rm ad}, s}(\chi_{\rm inv} f_{\Gamma, \mathbf V}) \bigr\|_{\rm jets}
 \le C_k W^{A_{\rm ann}} e^{-c_{\rm sh} W r_1^2} \|f\|_{{\rm prep}, \mathcal U_2; p_{\rm ann}} .
\end{equation}
\end{lemma}

\begin{proof}
We first continue the family. By \zcref{l:end-height} and \eqref{e:end-canonical-frame}, $S_{\mathsf g} - \Id$ and its logarithm $Y_{\mathsf g}$ are $O(|U|)$ uniformly in the boost. The path $t \mapsto e^{t Y_{\mathsf g}}$, $t \in [0, 1]$, therefore stays in a neighborhood of the identity of size $O(|U|)$. By \zcref{l:end-ward}\ref{i:end-ward-b}, the continuation of the body along this path is the family on the real tube at damping $S_{\mathsf g} \Gamma S_{\mathsf g}^{-1}$ and directions $S_{\mathsf g} V_a S_{\mathsf g}^{-1}$. We choose the tube so small that these damping values stay in $\mathcal U_1$ for $\Gamma \in \mathcal U_0$.

We now evaluate at the canonical point. The parameter and the normal height that the canonical map selects both depend on the output, and we control the two selections together. We cover the annulus by the shells $\Omega_s = \{s \le |U| \le (1 + \theta)s\}$, where $(1 + \theta)^6 \le 2$. By \zcref{l:end-height}, the canonical height on $\Omega_s$ is at most
\[
 B_s = C_{\rm geo}\bigl(|E|(1 + \theta)s + (1 + \theta)^2 s^2\bigr) .
\]
The first condition in \eqref{e:end-Egeom} and $c_Z \le C_Z$ give $C_{\rm geo} |E| \le 1/4$, and therefore $B_s \le s$ for $s \le r_{\rm phys}$ once $r_{\rm phys}$ is small. On each shell we apply \zcref{l:tools-submean} jointly in $\zeta = (\Gamma, w)$, where $w$ is the complex normal coordinate, with the selection $\zeta_*(U) = (S_{\mathsf g}\Gamma S_{\mathsf g}^{-1}, \iu b(U))$, after rescaling $w$ so that the ball has radius $\theta B_s$ in $w$ and, in $\Gamma$, the radius equal to the distance from $\mathcal U_1$ to the complement of $\mathcal U_2$, as in \zcref{r:tools-ellipsoid}. The submean balls lie inside the region where $\chi_{\rm inv} = 1$ and $\psi_{R_k} = 1$. We apply the submean estimate to the physical half-densities, including the Gaussian gauge, so that their ordinary normal measure is Lebesgue measure. As in \eqref{e:end-curved}, Fubini's theorem reduces the estimate, up to a volume ratio depending only on $k$, to physical norms at constant heights $|b'| \le (1 + \theta) B_s$, restricted to the real points at distance at most $\theta B_s$ from $\Omega_s$. We compare these norms with the graph norms $\|f_{\Gamma', \ell}\|_{b'; p_{\rm ann}, a}$ of \eqref{e:end-gauge-graph-norm}, accounting for \eqref{e:end-gauge-growth} and the signed Gaussian weight below. By the definition \eqref{e:end-prep-norm}, the integrals of the squared graph norms over $\mathcal U_2$ are at most $e^{2 C_{\rm prep} W |b'|^2} \|f\|_{{\rm prep}, \mathcal U_2; p_{\rm ann}}^2$.

The derivatives in the shell jets change these bounds by fixed factors. By Cauchy's estimates on polydisks of radius $c/W$, normal derivatives of order $\ell$ are bounded with an additional factor $C W^\ell$, and the finite odd canonical corrections, which we retain as finite jets, give further fixed powers of $W$. Derivatives of the Gaussian gauge also cost only fixed powers of $W$ on the fixed tube. By the equivariance \eqref{e:end-ward}, tangent derivatives become parameter derivatives, and fixed body derivatives require fixed polynomial weights, which the body weight $p_{\rm ann} \ge p$ provides. These factors enter once, at the output, and not at the nodes. We take $A_{\rm ann}$ to be the sum of the resulting exponents of $W$ and of the exponent of the final partial heat below.

We now collect the exponents on $\Omega_s$. The real points $U'$ of the submean balls satisfy $|U'| \ge (1 - \theta) s$, since $B_s \le s$. At the point $U' + \iu b'$ of the inner tube, the Gaussian weight of the prepared norm has modulus $e^{a(|Z'|^2 - |Z_{b'}|^2)}$, where $Z'$ and $Z_{b'}$ are the standardized versions of $U'$ and $b'$, and $|Z'|^2 \ge c_Z W |U'|^2$, $|Z_{b'}|^2 \le C_Z W |b'|^2$. Removing this weight, converting to the physical norm by \eqref{e:end-gauge-growth}, and using the factor $e^{C_{\rm prep} W |b'|^2}$ contribute the factors
\[
\begin{gathered}
 \exp\bigl\{-c_{\rm ann} (1 - \theta)^2 W s^2 + (C_{\rm ann}+C_{\rm gau}) W (1 + \theta)^2 B_s^2\bigr\} ,
 \\
 \exp\bigl\{(C_n C_0 + C_k R_k) W (1 + \theta)^2 B_s^2\bigr\} ,
\end{gathered}
\]
where $c_{\rm ann} = a c_Z$, $C_{\rm ann} = a C_Z$, and $C_{\rm gau}=C_Z/4$. Since $(1 + \theta)^6 \le 2$, we have
\[
 (1 + \theta)^2 B_s^2 \le 2 C_{\rm geo}^2 (1 + \theta)^6 (E^2 s^2 + s^4) \le 4 C_{\rm geo}^2 (E^2 s^2 + s^4) ,
\]
and the first condition in \eqref{e:end-Egeom} implies that the part of the exponent proportional to $(C_n C_0 + C_{\rm ann}+C_{\rm gau}) E^2$ is at most $c_{\rm ann} W s^2/4$. The quartic part and the terms with $C_k R_k$ are at most $c_{\rm ann} W s^2/8$ once $r_{\rm phys}$ and $R_k$ are small at fixed rank. Since $(1 - \theta)^2 \ge 1 - 2\theta$ and $2\theta \le 3/8$, the exponent is at most
\[
 -c_{\rm ann} \Bigl(1 - 2\theta - \frac14 - \frac18\Bigr) W s^2 \le -\frac{c_{\rm ann}}{4} W s^2 \le -c_{\rm sh} W r_1^2
\]
on $\Omega_s$, and the finite number of shells changes only the constant. This bound is also uniform along the homotopy \eqref{e:asm-homotopy}: its selected heights are $t b(U)$ with $0\le t\le1$, hence no larger than $B_s$, and its conjugated dampings remain in $\mathcal U_1$.

A final partial heat satisfies the same bound. Indeed, its normalized Gaussian either stays in the region where $\chi_{\rm inv} = 1$, or makes a jump across a fixed gap, which contributes at most $C_k W^{A_{\rm ann}} e^{-c W^2 r_1^2}$. The bound is uniform down to zero heat time, since the input is holomorphic in the normal variables on polydisks of a fixed radius about the real points of the annulus. This proves \eqref{e:end-shell}. Since $W \ge 1$ and the prepared norm increases with the body weight, the bound remains true when $A_{\rm ann}$ and $p_{\rm ann}$ are replaced by larger numbers.
\end{proof}

\paragraph{The exponent and the body weight of the residual.}
Let $L$ denote the generator of the physical heat on the cycle, as in \zcref{s:end-escape}. By the construction of $\chi_{\rm phys}$ in \eqref{e:asm-cutoff}, the commutator $[L, \chi_{\rm phys}]$ is a first-order operator whose coefficients are supported on the annulus where $\chi_{\rm phys}$ varies. At fixed rank, these coefficients are bounded by fixed powers of $W$, from the odd coordinates, and by fixed powers of the body weight, from the boost, and the shell jets contain the derivatives of order at most one. Hence there exist $A_1 \ge 0$ and $q \ge 0$, depending only on $k$, such that
\begin{equation}\label{e:end-commutator}
 \|[L, \chi_{\rm phys}] u\|_{\mathcal H_p(\mathcal S)} \le C_k W^{A_1} \|\mathbf 1_{\rm ann} u\|_{{\rm jets}, p + q} ,
\end{equation}
where the norm on the right is that of the shell jets in the body weight $p + q$. Let $A_{\rm ann}$ and $p_{\rm ann}$ be the exponent and the body weight of \zcref{l:end-shell} for the body weight $p + q$. We set
\[
 A_{\rm sh} = A_{\rm ann} + A_1 ,
 \qquad
 p' = p_{\rm ann} .
\]
They depend only on $k$, $p$, the orders of the shell jets, and the prescribed local jets of the family, and $p' \ge p + q \ge p$. Since $v \ge 1$ and $q \ge 0$, the norm of the shell jets in the body weight $p$ is at most their norm in the body weight $p + q$. Therefore \eqref{e:end-shell} for $p + q$ implies \eqref{e:end-shell} for $p$ with $A_{\rm sh}$ and $p'$ in place of $A_{\rm ann}$ and $p_{\rm ann}$. We use these $A_{\rm sh}$ and $p'$ in the rest of this section.

\begin{lemma}\label{l:end-heat-residual}
Let $E$, the radii, $p$, $f$ and $\Gamma$ be as in \zcref{l:end-shell}, let $A_{\rm sh}$ and $p'$ be as defined before this lemma, and suppose that $\|f\|_{{\rm prep}, \mathcal U_2; p'} < \infty$. For $0 \le s \le \tau_{\rm phys}$, let $u_s = \Can K_{{\rm ad}, s}(\chi_{\rm inv} f)$. Then the physical step $T_\Gamma$ and the adapted step $A_h$ satisfy the coefficientwise identity
\begin{equation}\label{e:end-heat-residual}
 (T_\Gamma \Can_{\rm phys} - \Can_{\rm phys} A_h) f = M_{w_\Gamma} \int_0^{\tau_{\rm phys}} K_{\tau_{\rm phys} - s} \, [L, \chi_{\rm phys}] \, u_s \dd s ,
\end{equation}
where $L$ is the generator of the physical heat and $M_{w_\Gamma}$ is the multiplication by $w_\Gamma$.
\end{lemma}

\begin{proof}
We first say what $u_s$ means at the points of the cycle, which are complex points of the tube. Let
\[
 g = \varpi \, w_0^{1/2} \gamma_h \, \chi_{\rm inv} f
\]
be the raw input on the real tube, let $k_s$ be the kernel of the ambient heat over time $s$, and let $s > 0$. For a real frame $x$ and a complex normal coordinate $U$ with $|U| \le r_{\rm sep}$, we set
\begin{equation}\label{e:end-us}
 u_s(x, U) = \int k_s\bigl(R(x, U), R(y')\bigr) \, g(y') \dd y' ,
\end{equation}
where $y' = (x', U')$ runs over the real tube with the flat measure $\dd U' \dd\nu(x')$. By \eqref{e:cons-separation}, the real part of the exponent of $k_s$ is bounded above by $-c \, s_E^2 \, \mathfrak d(x, x')/(4s)$ plus $|\Im U|^2/s$, and the odd coordinates contribute only polynomial factors. Therefore the integral converges locally uniformly, and $u_s$ is holomorphic in $U$. To evaluate $u_s$ at the canonical point of a point of the cycle, we use \eqref{e:end-us} for the family at the conjugated damping $\widehat S \Gamma \widehat S^{-1}$ and directions $\widehat S \mathbf V \widehat S^{-1}$, including the finite nilpotent expansion, as in the definition of $\Can$. The partial heat $K_{{\rm ad}, s}(\chi_{\rm inv} f)$ is a family generated from the endpoint, and by \zcref{l:end-ward}\ref{i:end-ward-b} this is its canonical image $\Can K_{{\rm ad}, s}(\chi_{\rm inv} f)$. By the same lemma, $u_s$ is holomorphic along the complexified orbits. Together with its holomorphy in $U$, this makes $u_s$ a holomorphic function of the ambient point near the canonical points.

We now show that $u_s$ satisfies the heat equation $\partial_s u_s = \Delta_{\rm amb} u_s$ near the canonical points, where $\Delta_{\rm amb}$ acts on the holomorphic extension just described; the points $R(x, U)$ with $x$ real and $U$ complex do not form an open set. The real orbit directions and the complex normal directions at such a point span the ambient tangent space over $\C$. The holomorphic derivatives of a holomorphic function at the point are therefore determined by its derivatives in these directions, and $\Delta_{\rm amb}$ acts as the operator $\varpi^{-1}(\Delta_{\rm nor} + L_H(U)) \varpi$ of \eqref{e:tube-decomposition} in the coordinates $(x, U)$. Recall from \zcref{s:cons-heat} that $k_s$ is entire in its first argument and satisfies $\partial_s k_s = \Delta_{\rm amb} k_s$. We differentiate \eqref{e:end-us} under the integral sign in $s$, in $x$ and in $U$, which is justified by \eqref{e:cons-separation} locally uniformly for $s > 0$, and we obtain $\partial_s u_s = \Delta_{\rm amb} u_s$ at the points $R(x, U)$ with $x$ real and $|U| \le r_{\rm sep}$. The function $\partial_s u_s - \Delta_{\rm amb} u_s$ is holomorphic on the connected open set of points $S^{-1} R(x, U) S$ with $x$ real, $U$ complex and $S$ near the identity, and it vanishes on the real tube, which is a totally real submanifold of maximal dimension. By the identity theorem, it vanishes on this set, which contains the canonical points. The generator $L$ of the physical heat is the restriction of $\Delta_{\rm amb}$ to the cycle, so the chain rule gives $\partial_s u_s = L u_s$ on the cycle.

The identity at time $\tau = \tau_{\rm phys}$ is exact. By \eqref{e:tube-table} and \eqref{e:tube-raw-kernel}, with the cutoffs of \eqref{e:end-raw-steps},
\[
 A_h f = \chi_{\rm inv} \, s_\Gamma \gamma_h^{-1} w_0^{1/2} \varpi \cdot (u_\tau \circ R)
\]
on the real tube. The canonical map multiplies by the inverse half-density and the inverse gauge $\varpi^{-1} w_0^{1/2} \gamma_h$, every factor other than $\chi_{\rm inv}$ is holomorphic in the normal variables, and $\chi_{\rm inv} = 1$ on the support of $\chi_{\rm phys}$. Since $s_\Gamma w_0 = w_\Gamma$, we obtain
\begin{equation}\label{e:end-exact-tau}
 \Can_{\rm phys} A_h f = \chi_{\rm phys} \, w_\Gamma \, u_\tau .
\end{equation}
Both sides are continued to complex orbit points by \zcref{l:end-ward}\ref{i:end-ward-b}, so they agree there by the identity theorem.

We next apply Duhamel's formula on $[\eps, \tau]$, for $0 < \eps < \tau$. The explicit Gaussian form of $k_s$ bounds $u_s$ and its derivatives on the support of $\chi_{\rm phys}$, at fixed $W$ and uniformly for $\eps \le s \le \tau$. Hence $\chi_{\rm phys} u_s$ lies in the domain of $L$ in $\mathcal H_p(\mathcal S)$, and $s \mapsto \chi_{\rm phys} u_s$ is continuously differentiable there, with derivative $\chi_{\rm phys} L u_s$. Since $\partial_s (K_{\tau - s} \chi_{\rm phys} u_s) = -K_{\tau - s} [L, \chi_{\rm phys}] u_s$, we obtain
\begin{equation}\label{e:end-duhamel-eps}
 K_{\tau - \eps} (\chi_{\rm phys} u_\eps) - \chi_{\rm phys} u_\tau = \int_\eps^\tau K_{\tau - s} \, [L, \chi_{\rm phys}] \, u_s \dd s .
\end{equation}

It remains to let $\eps \downarrow 0$. We show that
\begin{equation}\label{e:end-initial-limit}
 \lim_{\eps \downarrow 0} \bigl\| \chi_{\rm phys} (u_\eps - \Can f) \bigr\|_{\mathcal H_p(\mathcal S)} = 0 .
\end{equation}
Fix a point of the cycle in the support of $\chi_{\rm phys}$, with canonical frame $x$ and canonical normal coordinate $U + \iu b$. In \eqref{e:end-us}, the orbit coordinate of the input is already in the real frame, at the conjugated damping. By Cauchy's theorem in the normal input variables, we move the normal input onto the constant-height graph through the output height $b$. This deformation takes place where $\chi_{\rm inv} = 1$ and the graph cutoff equals one, except for inputs at a normal distance at least $d > 0$ from the output, where $d$ depends only on the nested radii. By \eqref{e:cons-separation}, these inputs contribute $O(e^{-c d^2/\eps})$, which tends to zero.

After this deformation, $u_\eps$ is the pulled Gaussian evolution \eqref{e:cons-pulled} on the constant-height graph, with constant parameter and with the values of $f$ on the same graph as initial data. As $\eps \downarrow 0$ it tends to $f$ in $L^2$ of the graph. For smooth $f$ this is the Laplace method in the proof of \zcref{l:cons-identification}, and for general $f$ it follows by density, since that proof bounds the maps $f \mapsto \1_{\mathcal T_{\rm in}} u(t)$ uniformly in $t$. The damping and the height of the graph depend on the output. As in the proof of \zcref{l:end-shell}, we control this selection by \zcref{l:tools-submean} in $\zeta = (\Gamma, w)$, which bounds the selected values by an integral of graph norms over a ball in $(\Gamma, w)$. Each integrand tends to zero as $\eps \downarrow 0$. It is bounded by a constant times the squared graph norm of $f$, which is integrable over the ball since $\|f\|_{{\rm prep}, \mathcal U_2; p'} < \infty$. By dominated convergence, we obtain \eqref{e:end-initial-limit}.

We now let $\eps \downarrow 0$ in \eqref{e:end-duhamel-eps}. The left side converges by \eqref{e:end-initial-limit}, together with the uniform bound and the strong continuity of $K_t$ from \zcref{l:end-kinetic}. By \eqref{e:end-commutator} and \zcref{l:end-shell} in the body weight $p + q$, which applies since $\|f\|_{{\rm prep}, \mathcal U_2; p'} < \infty$ for the body weight $p' = p_{\rm ann}$ defined before this lemma, we have
\[
 \int_0^\tau \|[L, \chi_{\rm phys}] u_s\| \dd s < \infty ,
\]
and the right side converges. We obtain
\[
 K_\tau \Can_{\rm phys} f - \chi_{\rm phys} u_\tau = \int_0^\tau K_{\tau - s} \, [L, \chi_{\rm phys}] \, u_s \dd s .
\]
Multiplying by $w_\Gamma$, and using $T_\Gamma = M_{w_\Gamma} K_\tau$ and \eqref{e:end-exact-tau}, we obtain \eqref{e:end-heat-residual}.
\end{proof}

\begin{proposition}\label{c:end-residual}
Let $|E| \le E_{\rm geom}$, choose the nested radii of \zcref{tab:end-constants} at fixed rank, and let $p \in \R$. Let $A_{\rm sh} \ge 0$ and $p' \ge p$ be the exponent and the body weight defined before \zcref{l:end-heat-residual}, which depend only on $k$, $p$, the orders of the shell jets, and the prescribed local jets of the family. The following holds for all sufficiently large $W$. Let $f = f_{\Gamma, \mathbf V}$ be a family generated from the endpoint that is holomorphic in the normal variables where $\psi_{R_k} \ne 0$, with $\|f\|_{{\rm prep}, \mathcal U_2; p'} < \infty$, and let $\Gamma \in \mathcal U_0$. Then $f$ satisfies the shell bound \eqref{e:end-shell} with $A_{\rm sh}$ and $p'$ in place of $A_{\rm ann}$ and $p_{\rm ann}$, the identity \eqref{e:end-heat-residual}, and, with $u_s$ as in \zcref{l:end-heat-residual},
\begin{equation}\label{e:end-residual-bound}
\begin{aligned}
 &\Bigl\| \int_0^{\tau_{\rm phys}} K_{\tau_{\rm phys} - s} \, [L, \chi_{\rm phys}] \, u_s \dd s \Bigr\|_{\mathcal H_p(\mathcal S)}
 + \bigl\| (T_\Gamma \Can_{\rm phys} - \Can_{\rm phys} A_h) f \bigr\|_{\mathcal H_p(\mathcal S)} \\
 &\qquad \le C_k W^{A_{\rm sh}} e^{-c_{\rm sh} W r_1^2} \|f\|_{{\rm prep}, \mathcal U_2; p'} .
\end{aligned}
\end{equation}
In particular, the heat residual is exponentially small, with the full onsite weight $w_\Gamma$, including its nilpotent terms.
\end{proposition}

\begin{proof}
By the choice of $A_{\rm sh}$ and $p'$ before \zcref{l:end-heat-residual}, the shell bound \eqref{e:end-shell} holds with $A_{\rm sh}$ and $p'$ in place of $A_{\rm ann}$ and $p_{\rm ann}$, and \zcref{l:end-heat-residual} gives \eqref{e:end-heat-residual}.

It remains to prove \eqref{e:end-residual-bound}. By \eqref{e:end-commutator} and \zcref{l:end-shell} in the body weight $p + q$, we have
\[
 \sup_{0 \le s \le \tau} \|[L, \chi_{\rm phys}] u_s\|_{\mathcal H_p(\mathcal S)} \le C_k W^{A_1 + A_{\rm ann}} e^{-c_{\rm sh} W r_1^2} \|f\|_{{\rm prep}, \mathcal U_2; p'} .
\]
By \zcref{l:end-kinetic}, for $0 \le s \le \tau$ we have
\[
 \|K_{\tau - s}\|_{\mathcal H_p(\mathcal S) \to \mathcal H_p(\mathcal S)} \le e^{(C_k W + C_{k, p}) \tau} \le C_k ,
\]
and $\tau \le 1$. Integrating over $s$, we obtain the bound \eqref{e:end-residual-bound} for the first term. By \zcref{l:end-onsite}, multiplication by $w_\Gamma$, including its nilpotent terms, has norm at most $e^{C_k/W + C_k \eta}$ on $\mathcal H_p(\mathcal S)$, and therefore \eqref{e:end-heat-residual} gives the bound for the second term. This completes the proof.
\end{proof}

By \eqref{e:end-prep-block}, the hypotheses of \zcref{c:end-residual} hold for the output $f = A_h^m g$ of a block of $m = \lceil C_0 W \rceil$ adapted steps, for every family $g$ generated from the endpoint with $\|g\|_{\mathcal U_2; p', -a} < \infty$, and then $\|f\|_{{\rm prep}, \mathcal U_2; p'} \le C_k(R_k) \|g\|_{\mathcal U_2; p', -a}$. For a block with finitely many jet steps, the same holds with the changes of \eqref{e:end-jet-constant}. This is how \zcref{s:assembly} uses the proposition. The long partial chains with which these residuals are paired there stay on the real cycle at their original BB damping, and they are bounded there by the $e^{o(W)}$ estimate of \zcref{t:hist-bound} in the opposite body weight.

\section{The early barrier and the attachment of the endpoint}\label{s:end-attach}

In this section we compare the physical block $f_m = T_\Gamma^m 1$ with local references on the tube, and prove the attachment theorem. For each signature $\alpha \in \{0, \dots, 2k\}$ we choose disjoint normal neighborhoods of the corresponding FF orbit, with a common BB normal radius below the root gap. We work first in the raw realization, before the Gaussian gauge. Let $\varpi_\alpha$ be the half-density and $\Can_\alpha^{\rm raw}$ the canonical pullback with the inverse half-density and frame.

\paragraph{The domains of the comparison.}
In each of these neighborhoods we fix three nested normal neighborhoods of the orbit, defined through the norm $|U|$ of the normal coordinate. They are the \emph{inner region} $\{|U| \le R_k/2\}$, on which we compare the physical chain with the references; the larger \emph{comparison domain} $\{|U| < 7 R_k/8\}$; and the region where the cutoffs $\chi_{\rm inv}$ of the raw steps equal one. Recall from \zcref{s:end-energy} that the last region contains the support of $\psi_{R_k}$, and hence the neighborhood $\{|U| \le R_k\}$ of the comparison domain.

We also use the graph cutoff $\psi_{\bar r}$ of \eqref{e:cons-graph} with $\bar r = 15 R_k/16$. We have $\psi_{\bar r} = 1$ on the neighborhood $\{|U| \le 15 R_k/16\}$ of the comparison domain, and the support of $\psi_{\bar r}$ lies in that of $\psi_{R_k}$, at distance at least $R_k/16$ from the complement of the latter. We choose an invariant normal class cutoff $\xi_\alpha$, with all its nilpotent terms, equal to one on a neighborhood of the support of $\psi_{\bar r}$ and supported in the interior of the support of $\psi_{R_k}$, where $\chi_{\rm inv} = 1$. Its body takes values in $[0, 1]$, and it is fixed in the physical normal variable $U$. In particular, $\xi_\alpha$ differs from one only at distance at least $R_k/16$ from the comparison domain. We also choose a real normal cutoff $\phi_\alpha$, supported in the comparison domain and equal to one on the inner region, whose collar lies in $\{5 R_k/8 \le |U| \le 3 R_k/4\}$; we call it the \emph{barrier cutoff}. Its collar lies in $\{|U| \le R_k\}$, at normal distance at least $d_{\rm col} = R_k/8$ from the inner region.

We define the raw references
\[
 g_{\alpha, 0}^{\rm raw} = \xi_\alpha \varpi_\alpha ,
 \qquad
 g_{\alpha, j}^{\rm raw} = S_{\alpha, \Gamma}^j g_{\alpha, 0}^{\rm raw} ,
\]
where $S_{\alpha, \Gamma}$ is the adapted step with cutoffs of \eqref{e:end-raw-steps} in the signature $\alpha$, in its onsite-after-heat order. Then $\Can_\alpha^{\rm raw} g_{\alpha, 0}^{\rm raw} = 1$ throughout the comparison domain, with the physical orientation. In the symmetric normal gauge, these references become $\gamma_h^{-1} w_0^{-1/2} g_{\alpha, j}^{\rm raw}$; both endpoint factors are transported together. Let $f_{\alpha, j}^{\rm raw}$ denote the partial chain $f_j$ written in the raw chart of the signature $\alpha$ through the canonical map, as in \zcref{p:end-shifted}\ref{i:end-shifted-collar}. For a body weight $p$, we write $\| \cdot \|_{{\rm comparison}, \mathcal H_p}$ and $\| \cdot \|_{{\rm inner}, \mathcal H_p}$ for the raw norms in the body weight $v^p$ of the restrictions to the comparison domain and to the inner region, taken coefficientwise.

The main result of this section is the following attachment theorem.

\begin{theorem}\label{t:end-entrance}
Let $m = \lceil C_0 W \rceil$, let $\chi_\alpha^{\rm phys}$ be real physical normal cutoffs supported in the disjoint tubes of radius $r_{\rm phys}$, and set $\Can_{\alpha, {\rm phys}}^{\rm raw} = \chi_\alpha^{\rm phys} \Can_\alpha^{\rm raw}$. Let $p \in \R$, and let a finite family of derivatives in the damping parameter and in the local sources at zero be given. Then
\begin{equation}\label{e:end-full}
T_\Gamma^m 1 = \sum_{\alpha = 0}^{2k} \Can_{\alpha, {\rm phys}}^{\rm raw} g_{\alpha, m}^{\rm raw} + e_m^R ,
 \qquad
 \|e_m^R\|_{\mathcal H_p(\mathcal S)} \le C_k W^{A_k} e^{-\gamma_k W} ,
\end{equation}
and the same bound holds for the derivatives of $e_m^R$ in the given family, where $\gamma_k > 0$, $A_k$ and $C_k$ may depend on $p$ and on the family. The constants are uniform for $\Gamma$ in the smallest damping ball $\mathcal U_0$ of \eqref{e:end-damping}, for $|E| \le E_{\rm geom}$, and on compact sets of the aspect ratio and of the damping $\eps$.
\end{theorem}

We prove \zcref{t:end-entrance} at the end of this section. Near the saddle manifold, the physical chain and the references satisfy the same local equation and agree initially, so that their difference is created only on the collar of the barrier cutoff, at normal distance $d_{\rm col}$ from the inner region. The Davies--Gaffney estimate \zcref{l:end-davies} shows that over one block this difference reaches the inner region only with a factor $e^{-c_{\rm D} W d_{\rm col}^2/C_0}$. The proof uses five lemmas: the bound on the references near the collar (\zcref{l:end-early}), the first step (\zcref{l:end-first-step}), the barrier (\zcref{l:end-barrier}), the choice of the radii (\zcref{l:end-radii}), and the continuation of the error to the canonical graph (\zcref{l:end-continuation}).

\paragraph{Early annuli.}
The barrier below uses the raw references on the collar, where they need not be small, and it needs a bound there for every $0 \le j \le C_0 W$, including $j = 0$. We call the finitely many normal and tangent derivatives of a fixed order, restricted to the part of an annulus $|U| \ge r$ that lies in the comparison domain, the \emph{annular jets}, and we write $\| \cdot \|_{{\rm raw}, {\rm jets}}$ for the sum of their raw norms in the body weight $v^{p_0}$ of \zcref{l:end-raw-norms}. The annular jets are measured in raw norms of functions on the tube, on the part of $\{|U| \ge r\}$ in the comparison domain, whereas the shell jets of \zcref{s:end-residual} are measured in $\mathcal H_p(\mathcal S)$, for functions on the cycle, on the annulus where $\chi_{\rm phys}$ varies. The comparison domain contains the collar of the barrier cutoff, where the annular jets are used. Let $c_{\rm e} = \min(v_0, a_0/C_0)$.

\begin{lemma}\label{l:end-early}
For all $0 \le j \le C_0 W$ and $r > 0$, the raw references satisfy
\begin{equation}\label{e:end-early-annuli}
 \bigl\| \1_{\{|U| \ge r\}} \, g_{\alpha, j}^{\rm raw} \bigr\|_{{\rm raw}, {\rm jets}} \le C_k W^{A_k} e^{- c_{\rm e} c_Z j r^2} .
\end{equation}
For a positive body weight $v^p$, the same bound holds for $j \ge 1$ with a larger power of $W$.
\end{lemma}

\begin{proof}
The bound is a corollary of \zcref{l:end-energy}. Let $a_i' = c_{\rm e} i h^2$ for $0 \le i \le j$. Then
\[
 a_0' = 0 ,
 \qquad
 0 \le a_i' \le c_{\rm e} C_0 W h^2 \le a_0 ,
 \qquad
 |a_i' - a_{i - 1}'| = c_{\rm e} h^2 \le v_0 h^2 .
\]
We apply \zcref{l:end-energy} with $b = 0$ to the raw steps $S_{\alpha, \Gamma}$, in the body weight $v^{p_0}$. The input $\xi_\alpha \varpi_\alpha$ is bounded and supported in the tube, and its raw norm is at most $C_k W^{A_k}$, since the tube has volume $O(W^{A_k})$ in the standardized coordinates. Therefore
\[
 \|w_{a_j'} v^{p_0} g_{\alpha, j}^{\rm raw}\|_{\rm raw} \le C_k \|v^{p_0} \xi_\alpha \varpi_\alpha\|_{\rm raw} \le C_k W^{A_k} .
\]
Since $|Z|^2 \ge c_Z W |U|^2$ and $a_j' W = c_{\rm e} j$, we have $w_{a_j'} \ge e^{c_{\rm e} c_Z j r^2}$ where $|U| \ge r$, and this proves \eqref{e:end-early-annuli} without derivatives. For a positive body weight $v^p$ and $j \ge 1$, the damping $e^{-c \eta v}$ of the first onsite factor bounds the weight $v^{p - p_0}$, since $v^q e^{-c\eta v} \le C_q \eta^{-q}$ for $q \ge 0$, and $\eta^{-q}$ is a power of $W$.

For the normal derivatives we use the same graph at every node, with the graph cutoff $\psi_{\bar r}$, $\bar r = 15 R_k/16$, of the domains of the comparison in place of $\psi_{R_k}$. The proof of \zcref{l:end-energy} applies verbatim to this cutoff, for heights $|b| \le c_1 \bar r$. Indeed, since $R_k/2 \le \bar r \le R_k$, the support of $\psi_{\bar r}$ is contained in that of $\psi_{R_k}$, where the cutoffs equal one, and the bound on the graph Jacobian satisfies $C|b|/\bar r \le 2C|b|/R_k$. Let $b$ be a constant real normal direction with $|b| \le c/W$, and apply \zcref{l:end-energy} in this form with $\lambda_i = 1$ for all $i$, including the input, and with the same weights $a_i'$. This is allowed since $\xi_\alpha \varpi_\alpha$ is holomorphic in the normal variables on the support of $\psi_{\bar r}$, where $\xi_\alpha = 1$. There are no velocity terms, and the exponent in \eqref{e:end-energy} is at most
\[
 (C_1 + C_k R_k) C_0 W |b|^2 \le (C_1 + C_k R_k) \, C_0 c^2 / W = O(1) .
\]
Where $\psi_{\bar r} = 1$, the weight on such a graph satisfies
\[
 |w_{a_j'}(U_\lambda)| = e^{a_j'(|Z|^2 - |Z_b|^2)} ,
 \qquad
 a_j' |Z_b|^2 \le a_0 C_Z c^2/W ,
\]
and the last quantity is small. For $W$ large, the polydisks of radius $c/W$ about the real points of the annulus in the comparison domain lie where $\psi_{\bar r} = 1$, and Cauchy's estimates on them bound the normal derivatives of order $\ell$ with an additional factor $C W^\ell$. Shifting the annulus by $c/W$ changes $e^{-c_{\rm e} c_Z j r^2}$ only by a bounded factor, since $j \le C_0 W$. The tangent derivatives are derivatives in the parameters, by the equivariance \eqref{e:end-covariance}, since the references are generated from the endpoint. By Cauchy's formula on the larger damping ball, they are bounded in fixed stronger body weights. The comparison with the Dirichlet heat is contained in the proof of \zcref{l:end-energy}.
\end{proof}

At small $j$ the bound \eqref{e:end-early-annuli} gives no decay, since the raw references have no positive Gaussian margin at early times, and at $j = m$ it is exponentially small on each fixed annulus.

\paragraph{The first step.}
The partial chain and the reference satisfy the same local heat equation between steps and have the same onsite factor, including its nilpotent terms, and their initial data agree on the comparison domain. In a negative body weight this is literal agreement at time zero. For a positive body weight we start after the first step.

\begin{lemma}\label{l:end-first-step}
For every body weight $p$, coefficientwise, including every nilpotent term of the cutoff,
\begin{equation}\label{e:end-first-step}
 \|f_{\alpha, 1}^{\rm raw} - g_{\alpha, 1}^{\rm raw}\|_{{\rm comparison}, \mathcal H_p} \le C_k W^{A_k} e^{-c W^2} .
\end{equation}
\end{lemma}

\begin{proof}
The local heat of the constant function is one, and the input cutoff $\xi_\alpha$ differs from one only at a fixed distance from the comparison domain. Since the heat kernel of one link is a Gaussian of variance of order $W^{-2}$, the part of the input where $\xi_\alpha \ne 1$ contributes at most $C_k W^A e^{-c W^2}$ on the comparison domain. The two chains are then multiplied by the same onsite factor. In a positive body weight $v^p$, the fresh damping $e^{-c \eta v}$ of this factor bounds the weight, since $v^p e^{-c\eta v} \le C_p \eta^{-p}$, and $\eta^{-p}$ is a power of $W$. These two bounds imply \eqref{e:end-first-step}.
\end{proof}

\paragraph{The barrier.}
We now compare $f_{\alpha, j}^{\rm raw}$ and $g_{\alpha, j}^{\rm raw}$ on the inner region. Since the comparison takes place on the real raw chart, the difference is forced only on the collar of the barrier cutoff, through two collar norms. For the partial chain, which is pulled to the chart by the complex canonical map, the collar norm is bounded by \eqref{e:end-actual-collar}. For the reference, only its real collar norm enters, and \zcref{l:end-early} bounds it, including at $j = 0$. Neither bound needs a Gaussian margin, since the decay comes from the distance $d_{\rm col}$.

\begin{lemma}\label{l:end-barrier}
Let $p \in \R$, and suppose that $R_k \le R_{\rm s}$, with $R_{\rm s}$ as in \zcref{p:end-shifted}. Then, uniformly for $\Gamma \in \mathcal U_0$,
\begin{equation}\label{e:end-barrier}
 \|f_{\alpha, m}^{\rm raw} - g_{\alpha, m}^{\rm raw}\|_{{\rm inner}, \mathcal H_p}
 \le C_k W^{A_k} \exp\Bigl[- \frac{c_{\rm D} W d_{\rm col}^2}{C_0} + 16 C_{\rm geo}^2 C_* C_0 W (E^2 R_k^2 + R_k^4)\Bigr] .
\end{equation}
\end{lemma}

\begin{proof}
We write $\tau = \tau_{\rm phys}$, $L = L_\alpha^{\rm raw}$, and $\phi = \phi_\alpha$. Let $f^{\rm raw}(t)$ and $g^{\rm raw}(t)$ be the two chains on the heat intervals, so that $f^{\rm raw}(t) = e^{(t - j\tau) L} f_{\alpha, j}^{\rm raw}$ for $j\tau \le t < (j + 1)\tau$, and similarly for $g^{\rm raw}(t)$, and at the end of each heat interval both are multiplied by the onsite factor $w$ of the step. By \zcref{l:cons-identification}, the heat of the chains agrees with the Dirichlet heat $e^{tL}$ on the support of the cutoffs up to an error $C_k W^{C_k} e^{-c R_k^2 W^2}$ times the input norm. The input norms are at most $e^{C W}$ on the tube, and there are $O(W)$ steps, so that these errors are superexponentially small, and we omit them below.

We first derive the Duhamel formula. Let $\delta(t) = f^{\rm raw}(t) - g^{\rm raw}(t)$. On each heat interval we have $\partial_t \delta = L \delta$ on the comparison domain, and since $\phi$ is supported there,
\[
 \partial_t (\phi \delta) = L (\phi \delta) - [L, \phi] \delta .
\]
The commutator $[L, \phi]$ is of first order, and its coefficients vanish outside the collar of $\phi$. By Duhamel's formula on the heat interval of step $j + 1$, we have
\[
 \phi \delta\bigl((j + 1)\tau^-\bigr) = e^{\tau L} \phi \delta(j\tau) - \int_{j\tau}^{(j + 1)\tau} e^{((j + 1)\tau - t) L} [L, \phi] \delta(t) \dd t .
\]
At the end of the interval, both chains are multiplied by the same onsite factor $w$, which commutes with $\phi$. Let $S_{\rm loc} = w e^{\tau L}$ be the local step. Iterating from $j = 1$ to $j = m - 1$, we obtain
\begin{equation}\label{e:end-barrier-duhamel}
 \phi \, \delta_m = S_{\rm loc}^{m - 1} \phi \, \delta_1 - \sum_{j = 1}^{m - 1} \int_{j\tau}^{(j + 1)\tau} S_{\rm loc}^{m - j - 1} \, w \, e^{((j + 1)\tau - t) L} [L, \phi] \delta(t) \dd t ,
\end{equation}
where $\delta_j = f_{\alpha, j}^{\rm raw} - g_{\alpha, j}^{\rm raw}$. Since $\phi = 1$ on the inner region, we have $\phi \, \delta_m = \delta_m$ there.

Next, we insert a Davies weight. Let $d_{\rm n}$ be the normal distance to the collar of $\phi$, truncated at $d_{\rm col}$. It has Lipschitz constant one, it vanishes on the collar, and it equals $d_{\rm col}$ on the inner region. Since the collar lies in $\{5 R_k/8 \le |U| \le 3 R_k/4\}$, the gradient of $d_{\rm n}$ vanishes outside $\{R_k/2 \le |U| \le 7 R_k/8\}$, and \zcref{l:end-davies} therefore applies to $d_{\rm n}$. Let $a_{\rm D} \ge 0$. A function $F$ supported on the collar satisfies $e^{-a_{\rm D} d_{\rm n}} F = F$, and on the inner region $1 \le e^{-a_{\rm D} d_{\rm col}} e^{a_{\rm D} d_{\rm n}}$. By \zcref{l:end-davies}, the conjugated local step satisfies
\[
 \|e^{a_{\rm D} d_{\rm n}} S_{\rm loc} e^{-a_{\rm D} d_{\rm n}}\| \le e^{C_k/W + (C_k W + Ca_{\rm D}^2)\tau} ,
\]
and the conjugated heat satisfies the same bound without the factor $e^{C_k/W}$. Since $m \le 2 C_0 W$ and $m\tau \le C_0/W$, it follows that for $0 \le s \le \tau$ and $1 \le j < m$,
\[
 \bigl\| \1_{\rm inner} \, S_{\rm loc}^{m - j - 1} w \, e^{s L} F \bigr\|
 \le e^{-a_{\rm D} d_{\rm col}} \, e^{2 C_k C_0 + (C_k W + C a_{\rm D}^2) m\tau} \|F\|
 \le C_k \exp\Bigl[-a_{\rm D} d_{\rm col} + \frac{C C_0}{W} a_{\rm D}^2\Bigr] \|F\| ,
\]
where the terms $C_k W$ of \zcref{l:end-davies} contributed the factor $e^{C_k W m\tau} \le e^{C_k C_0}$.

We now bound the forcing. At each time $\tau \le t \le m\tau$, the function $[L, \phi] \delta(t)$ is bounded by $C_k W^{A_k}$ times the collar norms of $f^{\rm raw}(t)$ and $g^{\rm raw}(t)$ and of their derivatives of order one. For the partial chain, recall from the choice of the domains at the start of this section that the collar lies in $\{|U| \le R_k\}$. By the choice of $\rho$ in \zcref{tab:end-constants}, the closure of $\mathcal U_0$ is a compact subset of the open parameter ball of radius $\rho_{\rm out}$ about $\Lambda$ of \zcref{p:end-escape}, and $R_k \le R_{\rm s}$. Hence \zcref{p:end-shifted}\ref{i:end-shifted-collar} with $R = R_k$ applies uniformly for $\Gamma \in \mathcal U_0$. Together with the kinetic bound on the heat intervals, it bounds the collar norms of $f^{\rm raw}(t)$ and $\nabla f^{\rm raw}(t)$ by $C_k W^{A_k} \exp[16 C_{\rm geo}^2 C_* C_0 W (E^2 R_k^2 + R_k^4)]$. For the reference, let $j\tau \le t < (j + 1)\tau$ with $j \ge 1$. We apply \zcref{l:end-early} at the step $j$, the heat-step bound \eqref{e:end-heat-step} with $\lambda_i = 1$ on the interval $[j\tau, t]$, and Cauchy's estimates on polydisks of radius $c/W$, as in the proof of \zcref{l:end-early}. They bound the collar norms of $g^{\rm raw}(t)$ and $\nabla g^{\rm raw}(t)$ by $C_k W^{A_k}$. Therefore
\[
 \|[L, \phi] \delta(t)\| \le C_k W^{A_k} \exp\bigl[16 C_{\rm geo}^2 C_* C_0 W (E^2 R_k^2 + R_k^4)\bigr] .
\] For the first term of \eqref{e:end-barrier-duhamel}, the bound of \zcref{l:end-davies} with $a_{\rm D} = 0$ and \zcref{l:end-first-step} give $\|S_{\rm loc}^{m - 1} \phi \, \delta_1\| \le C_k W^{A_k} e^{-c W^2}$.

Inserting these bounds into \eqref{e:end-barrier-duhamel}, and using $m\tau \le 1$ for the total length of the heat intervals, we obtain
\[
 \|\delta_m\|_{{\rm inner}, \mathcal H_p}
 \le C_k W^{A_k} e^{-c W^2} + C_k W^{A_k} \exp\Bigl[-a_{\rm D} d_{\rm col} + \frac{C C_0}{W} a_{\rm D}^2 + 16 C_{\rm geo}^2 C_* C_0 W (E^2 R_k^2 + R_k^4)\Bigr] .
\]
We now choose the Davies parameter. The function $a_{\rm D} \mapsto -a_{\rm D} d_{\rm col} + C C_0 a_{\rm D}^2/W$ is minimal at
\[
 a_{\rm D} = \frac{W d_{\rm col}}{2 C C_0} ,
 \qquad
 \text{with the value} \quad - \frac{W d_{\rm col}^2}{4 C C_0} = - \frac{c_{\rm D} W d_{\rm col}^2}{C_0} ,
\]
since $c_{\rm D} = 1/(4C)$. The first term $e^{-c W^2}$ is smaller than the second for $W$ large, and the finite jets and the number of steps change only $W^{A_k}$. This proves \eqref{e:end-barrier}.
\end{proof}

\paragraph{The radii.}
The barrier decays at the rate $c_{\rm D} d_{\rm col}^2/C_0$, while the canonical heights over the collar produce the growth $16 C_{\rm geo}^2 C_* C_0 (E^2 R_k^2 + R_k^4)$. The second condition in \eqref{e:end-Egeom} and the choice of $R_k$ make the growth a small fraction of the decay. We set
\[
 \gamma_k^{\rm bar} = \frac{c_{\rm D} R_k^2}{128 \, C_0} .
\]

\begin{lemma}\label{l:end-radii}
Let $|E| \le E_{\rm geom}$. If $R_k$ is sufficiently small, then the exponent in \eqref{e:end-barrier} is at most $-3\gamma_k^{\rm bar} W/2$. This choice of $R_k$ at fixed rank does not change the energy threshold $E_{\rm geom}$.
\end{lemma}

\begin{proof}
Since $d_{\rm col} = R_k/8$, the decay term of \eqref{e:end-barrier} satisfies $c_{\rm D} W d_{\rm col}^2/C_0 = c_{\rm D} W R_k^2/(64 C_0) = 2\gamma_k^{\rm bar} W$. By the second condition in \eqref{e:end-Egeom},
\[
 16 C_{\rm geo}^2 C_* C_0 W E^2 R_k^2 \le \frac{16 \, c_{\rm D}}{8192 \, C_0} W R_k^2 = \frac{c_{\rm D} W R_k^2}{512 \, C_0} = \frac{\gamma_k^{\rm bar} W}{4} ,
\]
which is an eighth of the decay term. If $R_k^2 \le c_{\rm D}/(8192 \, C_{\rm geo}^2 C_* C_0^2)$, then the quartic term $16 C_{\rm geo}^2 C_* C_0 W R_k^4$ is at most $\gamma_k^{\rm bar} W/4$ as well. Adding these bounds, we see that the exponent is at most $-2\gamma_k^{\rm bar} W + \gamma_k^{\rm bar} W/2 = -3\gamma_k^{\rm bar} W/2$. The energy threshold was chosen in \eqref{e:end-Egeom} before the radii, and the condition on $R_k$ above does not involve it.
\end{proof}

\paragraph{Continuation to the canonical graph.}
The barrier bounds the error on the real chart. We also need it on the complex canonical graph and at the canonical frame, and we obtain it from the real bound and a rough bound on a polydisk by the two-constants theorem \cite{ransford1995potential}.

\begin{lemma}\label{l:end-continuation}
Let $|E| \le E_{\rm geom}$, let $R_k \le R_{\rm s}$ be as in \zcref{l:end-radii}, and let $p \in \R$. If $r_{\rm phys}/R_k$ is sufficiently small at fixed rank, then there exists $\gamma_k' > 0$ such that for every signature $\alpha$,
\[
 \bigl\| \chi_\alpha^{\rm phys} \bigl(f_m - \Can_\alpha^{\rm raw} g_{\alpha, m}^{\rm raw}\bigr) \bigr\|_{\mathcal H_p(\mathcal S)} \le C_k W^{A_k} e^{-\gamma_k' W} ,
\]
uniformly for $\Gamma \in \mathcal U_0$.
\end{lemma}

\begin{proof}
On the inner region the output cutoffs equal one, so the physical endpoint and the reference have holomorphic normal continuations to the polydisk of radius $\rho_{\rm pd}$ about each point of the inner region. Here $\rho_{\rm pd}$ is a fixed fraction of $R_k$, chosen so that the real parts of the points of the polydisk lie at distance less than $3 R_k/8$ from the inner region, hence in the comparison domain, so that the polydisk lies in the strip of \zcref{p:end-shifted}, and so that its heights satisfy $|b| \le c_1 \bar r$, with $\bar r = 15 R_k/16$ as in the domains of the comparison. The physical support lies in the inner region, since $r_{\rm phys}/R_k$ is small. Since there are finitely many normal coordinates, $\|D\|^2 + \|D_F\|^2 \le C_k R_k^2$ on the polydisk, and by \eqref{e:end-rough-strip} with $j \le m \le 2 C_0 W$, the physical endpoint is bounded there by $W^{A_k} e^{B_k W}$, with $B_k \le C_* C_0 C_k R_k^2$. For the reference we use the same constant normal graph at every node, with the graph cutoff $\psi_{\bar r}$, including the initial datum $\xi_\alpha \varpi_\alpha$, which is holomorphic on the support of $\psi_{\bar r}$, where $\xi_\alpha = 1$. Then \zcref{l:end-energy}, in the form with the cutoff $\psi_{\bar r}$ of the proof of \zcref{l:end-early}, applied to the raw steps $S_{\alpha, \Gamma}$ with $\lambda_j = 1$ for all $j$ and without Gaussian weight, gives a bound of the same form.

The real comparison \eqref{e:end-barrier} holds also after fixed finite real normal derivatives, by the same collar equation, and Sobolev embedding on a slightly smaller box makes its Hilbert-valued supremum on the real axis at most $W^{A_k} e^{-\gamma_k^{\rm bar} W}$, by \zcref{l:end-radii}.

We pass from the real box to the canonical graph by the two-constants theorem \cite{ransford1995potential}. In one normal coordinate, we slit a rectangle of size comparable to $\rho_{\rm pd}$ along its inner real interval. The logarithm of the norm of a holomorphic vector-valued function is subharmonic. Suppose that the norm is at most $M_0$ on the slit and at most $M_1$ on the rectangle. Then
\[
 \|f(z)\| \le M_0^{\omega(z)} M_1^{1 - \omega(z)} ,
\]
where $\omega$ is the harmonic measure of the slit; for vector-valued functions this follows by applying the scalar inequality to every unit dual functional and taking the supremum. Above every smaller real interval we have $1 - \omega(z) \le C|\Im z|/\rho_{\rm pd}$. We apply this successively to the finitely many normal coordinates, shrinking the real interval once each time, with $M_0 = W^{A_k} e^{-\gamma_k^{\rm bar} W}$ and $M_1 = W^{A_k} e^{B_k W}$. By \zcref{l:end-height}, on the physical support the canonical graph has height at most $C_{\rm geo}(|E| r_{\rm phys} + r_{\rm phys}^2)$, and the product $\omega$ of the harmonic measures satisfies $1 - \omega \le C_k r_{\rm phys}/R_k$. Since $\gamma_k^{\rm bar}$ and $B_k$ are both of order $R_k^2$, the condition
\[
 \omega \gamma_k^{\rm bar} > (1 - \omega) B_k
\]
holds once $r_{\rm phys}/R_k$ is small enough at fixed rank, and then the continued error is at most $W^{A_k} e^{-\gamma_k' W}$ on that graph, where, since $1 - \omega \le C_k r_{\rm phys}/R_k$,
\[
 \gamma_k' = \gamma_k^{\rm bar} - \frac{C_k r_{\rm phys}}{R_k} \bigl(\gamma_k^{\rm bar} + B_k\bigr) > 0 .
\]

It remains to pass from the real frame to the canonical frame. The partial chain and the raw reference satisfy the same equivariance \eqref{e:end-covariance}, by \zcref{l:end-ward}, and so does their difference. We apply \zcref{l:tools-submean} with $\zeta = \Gamma$ to the difference, with the selection given by \eqref{e:end-canonical-frame}, as in the proof of \zcref{l:end-ward}\ref{i:end-ward-c}. It keeps the exponential error on the body of the canonical image, and all nilpotent canonical corrections are retained as finite coefficient jets.
\end{proof}

\begin{proof}[Proof of \zcref{t:end-entrance}]
The exact identity
\[
 f_m - \sum_\alpha \chi_\alpha^{\rm phys} \Can_\alpha^{\rm raw} g_{\alpha, m}^{\rm raw}
 = \Bigl(1 - \sum_\alpha \chi_\alpha^{\rm phys}\Bigr) f_m + \sum_\alpha \chi_\alpha^{\rm phys} \bigl(f_m - \Can_\alpha^{\rm raw} g_{\alpha, m}^{\rm raw}\bigr)
\]
splits the error into two parts. The first term is supported away from the union of the normal cores, and the global tail of $f_m$ after \zcref{p:end-escape} bounds it by $C_k W^{A_k} e^{-c W r_0^2}$, where $r_0 > 0$ is the radius of these cores. By \zcref{l:end-continuation}, each remaining term is at most $C_k W^{A_k} e^{-\gamma_k' W}$, and their finite number changes only the constant. We obtain \eqref{e:end-full} with $\gamma_k = \min(\gamma_k', c r_0^2)$.

Transporting by $\gamma_h^{-1} w_0^{-1/2}$ once converts the raw references to the symmetric normal gauge without changing the identity; its endpoint factors are those of \eqref{e:tube-table}. Parameter derivatives follow from Cauchy's formula on the larger parameter ball. Local BB jets, if needed later, are taken as finite coefficients at zero before the return to the contour.
\end{proof}

\chapter{Proof of the interface theorem}\label{s:assembly}

In this section we prove \zcref{t:interface}. Part III uses this theorem and nothing else from Part IV, and with its proof the reduction of the band matrix to the sigma model of \zcref{s:sigma} is complete. The heuristics behind the argument are explained in \zcref{s:overview}. Here we combine the a priori bounds of \zcref{s:hist}, the normal tube and the normal oscillator of \zcref{s:tube}, the stability estimates of \zcref{s:stab}, the consistency estimates of \zcref{s:cons} and the endpoint estimates of \zcref{s:end}.

Recall from \zcref{p:rep-exact} and \eqref{e:rep-normalization} that the source ratio is, up to an explicit factor, a ratio of two chain integrals,
\begin{equation}\label{e:asm-ratio}
 T_N^{(k)}(\mathbf u, \mathbf b)
 = e^{N \eta_0^2 \Str(\Gamma^2)/2} \, \frac{\mathcal Z_N(\Gamma)}{\mathcal Z_N(\Gamma_0)} ,
\end{equation}
where $\Gamma = \Gamma(\mathbf u, \mathbf b)$ is the source supermatrix of \zcref{s:rep} and $\eta_0 = a_N^{-1}$. Our main task is to show that $\mathcal Z_N(\Gamma)$ converges to the partition function $\mathcal Z^{(k)}_{X, \eps}(\mathbf u, \mathbf b)$ of \zcref{d:sigma-partition}. The chain integral $\mathcal Z_N(\Gamma)$ is a chain of $N$ onsite weights and $N - 1$ heat links on the product of Sch\"afer--Wegner cycles. We compare it with the adapted chain of \zcref{s:tube}, which lives on a tube around the saddle manifold, and which converges to the continuum semigroup by the results of \zcref{s:cons}.

The main difficulty in this comparison is the one of exponential orders explained in \zcref{s:ov-ends}. Every change of integration cycle between the physical chain and the tube produces an error of order $e^{-\gamma W}$ for some $\gamma > 0$, while the physical powers are bounded in operator norm only by $e^{CW}$, and \zcref{t:hist-bound} bounds by $e^{o(W)}$ only the partial chains started from the constant function. We therefore use a one-sided telescoping identity, \zcref{l:asm-telescope}, in which each local error is paired directly with such a partial chain. Every comparison of the physical chain with the adapted chain below is an instance of this lemma. The limit of the adapted chain is then identified by the product approximation of \zcref{s:cons}, after an initial layer in which the normal variables relax.

The section is organized as follows. In \zcref{s:asm-choices}, we fix the order in which the constants are chosen and the two energy intervals of \zcref{t:interface}. In \zcref{s:asm-one-sided}, we write the chain integral in one-sided form. \zcref[S]{s:asm-adapted} collects three properties of the adapted chain, the first of which is proved in \zcref{s:stab-weight-gain}, and \zcref{s:asm-telescope} proves the telescoping lemma. Parts (a), (b), (c) and (d) of \zcref{t:interface} are proved in \zcref{s:asm-a,s:asm-b,s:asm-c,s:asm-d}, respectively. \zcref[S]{f:asm-chain} shows how the chain is decomposed.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, font=\small]
 \draw[thick] (0, 0) -- (13, 0);
 \foreach \x in {0, 0.25, ..., 13} \fill (\x, 0) circle (0.9pt);
 \draw[line width=2.2pt] (11.2, 0) -- (13, 0);
 \node[above] at (12.3, 0.12) {right block};
 \node[above] at (12.3, 0.55) {$m_W$ steps};
 \node[left] at (-0.1, 0) {constant $1$};
 \fill[black!30] (10.6, -0.08) rectangle (11.2, 0.08);
 \fill[black!30] (0, -0.08) rectangle (0.6, 0.08);
 \draw[thick] (5.5, -0.15) -- (5.5, 0.15);
 \draw[thick] (6.75, -0.15) -- (6.75, 0.15);
 \node[above] at (6.1, 0.15) {marks};
 \draw[->] (11.1, 1.05) -- (0.3, 1.05);
 \node[above] at (5.7, 1.05) {$N - m_W$ physical steps compared with adapted steps};
 \draw[decorate, decoration={brace, amplitude=5pt, mirror}] (8.6, -0.25) -- (11.2, -0.25)
   node[midway, below=6pt] {right outer portion};
 \draw[decorate, decoration={brace, amplitude=5pt, mirror}] (2.6, -0.25) -- (8.6, -0.25)
   node[midway, below=6pt] {middle portion};
 \draw[decorate, decoration={brace, amplitude=5pt, mirror}] (0, -0.25) -- (2.6, -0.25)
   node[midway, below=6pt] {left outer portion};
 \node[above] at (10.7, 0.08) {$n_h$};
 \node[above] at (0.3, 0.08) {$n_h$};
\end{tikzpicture}
\caption{The decomposition of the chain in \eqref{e:asm-one-sided}. The right block is attached to the tube by \zcref{t:end-entrance}, the remaining $N - m_W$ physical steps are compared with adapted steps by \zcref{l:asm-telescope}, and the left endpoint is the constant function $1$. In the balanced adapted chain, the shaded initial layers of $n_h$ steps (\zcref{l:asm-initial-layer}) move the endpoints to the normal fixed state. The outer portions of length about $\theta N$ suppress the unbalanced signatures and prepare body weights, and the balanced tangent variables converge to the continuum semigroup. The two ticks show sites that carry the local sources of \zcref{t:interface}(b), which \zcref{s:asm-b} calls marks.}
\label{f:asm-chain}
\end{figure}

\section{Conventions and the order of choices}\label{s:asm-choices}

Throughout this section, $k \ge 1$ is the rank, and we use the scales
\[
 h = W^{-1/2}, \qquad \delta_W = h^4 = W^{-2}, \qquad \tau_{\rm phys} = (2 W^2)^{-1}
\]
of Part IV. In one link of the chain, the normal variables relax by a factor $1 - c h^2$, while the tangent variables move by an amount of order $h^2$; their evolution per link has a generator of order $\delta_W$. Let $\eta = \eps \eta_0 = \eps/a_N$ denote the physical imaginary part. The damping $\eps$ and the parameter $X_N(E)$ take values in compact subsets of $(0, \infty)$, and the energy $E$ may depend on $N$ and $W$ within the intervals fixed below. Constants $C, c > 0$ may depend on $k$, on these compact sets, and on the choices listed below, but not on $N$, $W$, $E$, or the sites. Since $X_N(E) = N/((4 - E^2) W^2)$ and $|E| \le 1/2$ below, we have $N \asymp W^2$.

The constants are chosen in the following order. Each choice may depend on all choices made before it.
\begin{enumerate}[label=(\roman*)]
\item\label{i:asm-universal} The universal constants of \zcref{s:end}, in the order of \zcref{tab:end-constants}. Among them are the block length $C_0$, the Gaussian margin $a$ of the prepared families, the coefficient $C_n$ in the exponent of the prepared block bound \eqref{e:end-normal-block}, the coefficient $C_*$ of the shifted onsite bound in \eqref{e:end-strip}, the constant $C_{\rm geo}$ of the canonical normal height in \zcref{l:end-height}, the constants $c_{\rm ann} = a c_Z$ and $C_{\rm ann} = a C_Z$ of the Gaussian factor on the annulus, and the shell-gain constant $c_{\rm sh} = c_{\rm ann}/4$ of \eqref{e:end-shell}. We add to them the energy $E_{\rm sep}$ and the radius $r_{\rm sep}$ of the Gaussian separation in \zcref{l:cons-separation}. None of these constants depends on $k$, and \zcref{r:end-universal} explains why, in particular for the coefficient $C_n$ of $|b|^2$.
\item\label{i:asm-Egeom} The energy threshold $E_{\rm geom} > 0$ of \eqref{e:end-Egeom}. Its two conditions involve the constants of \ref{i:asm-universal} alone.
\item\label{i:asm-Eout} The outer energy bound
\begin{equation}\label{e:asm-Eout}
 E_{\rm out} = \min\bigl( \tfrac12, E_{\rm geom}, E_{\rm sep} \bigr) .
\end{equation}
Here $1/2$ is the energy bound of \zcref{t:hist-bound} and of \zcref{l:end-height}. The estimates of \zcref{s:tube,s:stab} are uniform on every compact set of energies, by \zcref{t:stab-main}, and we use them on $[-1/2, 1/2]$. Since $E_{\rm out} \le 1/2$, \zcref{l:iface-counts} and \zcref{l:iface-density} apply on $[-E_{\rm out}, E_{\rm out}]$.
\item\label{i:asm-Estar} The inner energy bound $E_*$, with $0 < E_* < E_{\rm out}$.
\item\label{i:asm-rank} The choices at rank $k$, in the order of \zcref{tab:end-constants}. These are the radius $r_k$ and the degree-metric parameter $\varkappa_k$ of \zcref{l:cons-sectorial}; the degree-metric parameter $\omega$ and the cutoff radius $r \le r_k$ of \zcref{t:stab-main}; the finitely many graph orders of \zcref{s:cons}; the damping balls $\mathcal U_0 \Subset \mathcal U_1 \Subset \mathcal U_2$ of \zcref{s:end-families}; the Hardy radii $\rho$ and $\rho_{\rm out}$ of \zcref{p:end-escape}; the radius $R_k$ of the root tube, which satisfies
\[
 16 R_k \le r_{\rm out} ,
 \qquad
 4 R_k \le r_{\rm in} \le \tfrac34 r_{\rm out} ,
 \qquad
 2 r_{\rm out} \le \min(r_k, r_{\rm sep})
\]
for the radii $r_{\rm in} < r_{\rm out}$ of \zcref{l:cons-identification}; the collar distance $d_{\rm col} = R_k/8$; the polydisk radius $\rho_{\rm pd}$; the support radius $r_{\rm phys}$ of the physical cutoffs; the inner radius $r_1 < r_{\rm phys}$ of the annulus on which they vary; and the saturation radius $r_{\rm esc}$ of the escape function. Each of them is constrained only as in \zcref{s:cons,s:end}.
\item\label{i:asm-radius} The source radius $r_{k, \eps}$ of \zcref{s:asm-one-sided}.
\item\label{i:asm-W0} The lower threshold $W_0$ on $W$.
\end{enumerate}
Since $E_{\rm out}$ and $E_*$ are chosen in \ref{i:asm-Eout} and \ref{i:asm-Estar}, before the choices at rank $k$ in \ref{i:asm-rank}, they do not depend on $k$. They do not depend on the number $m$ of marks or on the orders of the derivatives in \zcref{t:interface}(b) either. Indeed, a complete jet changes the block estimates of \zcref{s:end} only as \eqref{e:end-jet-constant} states, and we show in \zcref{l:asm-jet-block} that the margins and the shell gain therefore hold for the chain with jets with the same universal constants and under the same conditions \eqref{e:end-Egeom}. The rank, the number of marks, and the orders change only the constants, the tube, the source radius, $W_0$, and the rate of convergence, as \zcref{t:interface} asserts.

Parts (a) and (b) of \zcref{t:interface} are proved for $|E| \le E_{\rm out}$, and parts (c) and (d) for $|E| \le E_*$. The margin between the two intervals absorbs the change of energy $E \mapsto E + u/a_N(E)$ in parts (c) and (d), through the following lemma.

\begin{lemma}\label{l:asm-recenter}
Let $u_0 > 0$, let $|E| \le E_*$ and $|u| \le u_0$, and define
\begin{equation}\label{e:asm-recenter}
 E' = E + \frac{u}{a_N(E)} ,
 \qquad
 \eps' = \eps \, \frac{\rho(E')}{\rho(E)} .
\end{equation}
Then $E + (u + \iu \eps)/a_N(E) = E' + \iu \eps'/a_N(E')$. Moreover, there exist $C > 0$ and $N_0$, depending only on $u_0$, $E_*$, and $E_{\rm out}$, such that for all $N \ge N_0$,
\begin{equation}\label{e:asm-recenter-bounds}
 |E'| \le E_{\rm out} ,
 \qquad
 \Bigl| \frac{\eps'}{\eps} - 1 \Bigr| + \Bigl| \frac{X_N(E')}{X_N(E)} - 1 \Bigr| \le \frac{C}{N} .
\end{equation}
\end{lemma}

\begin{proof}
Recall that $a_N(E) = N \rho(E)$. The identity follows from
\[
 \frac{\eps'}{a_N(E')} = \frac{\eps}{N \rho(E)} = \frac{\eps}{a_N(E)} .
\]
Let $\rho_* > 0$ denote the minimum of $\rho$ on $[-E_{\rm out}, E_{\rm out}]$. Then
\[
 |E' - E| \le \frac{u_0}{N \rho_*} ,
 \qquad
 |E'| \le E_* + \frac{u_0}{N \rho_*} \le E_{\rm out}
 \quad \text{for } N \ge \frac{u_0}{\rho_* (E_{\rm out} - E_*)} .
\]
The functions $\rho$ and $x \mapsto (4 - x^2)^{-1}$ are smooth and positive on $[-E_{\rm out}, E_{\rm out}]$, and the second bound in \eqref{e:asm-recenter-bounds} follows from the first display and the mean value theorem.
\end{proof}

\section{The chain in one-sided form}\label{s:asm-one-sided}

Recall from \zcref{s:rep} the cycle $\mathcal S$, its bilinear pairing $\mathcal B_{\mathcal S}(f, g) = \int_{\mathcal S} f g \dd S$, the onsite weight $w_\Gamma$, the heat factor $K_\tau$, and the transfer operator $T_\Gamma = M_{w_\Gamma} K_{\tau_{\rm phys}}$, where $M_w$ denotes multiplication by $w$. Recall also that $K_\tau 1 = 1$, that the analytic transpose of $T_\Gamma$ for $\mathcal B_{\mathcal S}$ satisfies $T_\Gamma^{\rm tr} = K_{\tau_{\rm phys}} M_{w_\Gamma}$, and that by \zcref{p:rep-exact}, for all integers $1 \le m \le N/2$,
\begin{equation}\label{e:asm-endpoints}
 \mathcal Z_N(\Gamma) = \mathcal B_{\mathcal S}(\ell_m, T_\Gamma^{N - 2m} f_m) ,
 \qquad
 f_m = T_\Gamma^m 1 ,
 \qquad
 \ell_m = (T_\Gamma^{\rm tr})^m 1 = K_{\tau_{\rm phys}} f_m .
\end{equation}
We define the block length to be
\begin{equation}\label{e:asm-block}
 m_W = \lceil C_0 W \rceil ,
\end{equation}
with the constant $C_0$ of \zcref{s:end}. Taking $m = m_W$ in \eqref{e:asm-endpoints} and moving the $m_W$ factors of $\ell_{m_W}$ to the right by analytic transposition, we obtain
\begin{equation}\label{e:asm-one-sided}
 \mathcal Z_N(\Gamma) = \mathcal B_{\mathcal S}(1, T_\Gamma^{N - m_W} f_{m_W}) .
\end{equation}
In this form the chain is attached to the tube only at its right endpoint (see \zcref{f:asm-chain}). By \zcref{t:end-entrance}, the block $f_{m_W}$ is close to a sum of reference vectors on the tube, and the remaining $N - m_W$ steps are compared with adapted steps. The left endpoint is the constant function $1$. The point of this form is that the left factors produced by the comparison are the partial chains $T_\Gamma^j 1$ and their versions with local sources, which \zcref{t:hist-bound} bounds.

We now fix the source radius of \ref{i:asm-radius}. Recall from \zcref{s:end} the nested complex balls $\mathcal U_0 \Subset \mathcal U_1 \Subset \mathcal U_2$ of damping parameters around $\Gamma_0$, on which the estimates of that section are uniform. We choose $r_{k, \eps} > 0$ independent of $N$, $W$, and $E$ and so small that $b_j \ge \eps/2$ for all $j$ and $\Gamma(\mathbf u, \mathbf b) \in \mathcal U_0$ whenever $\mathbf u$ and $\mathbf b$ are real, $\sum_j u_j = 0$ and
\begin{equation}\label{e:asm-source-ball}
 \|\mathbf u\| + \|\mathbf b - \eps \1\| < r_{k, \eps} .
\end{equation}
This is possible since $\Gamma$ depends linearly on $(\mathbf u, \mathbf b)$ and $\Gamma(\mathbf 0, \eps \1) = \Gamma_0$. The radius depends on $k$ and on the compact range of $\eps$. The FF block of $\Gamma$ is the part that depends on $(\mathbf u, \mathbf b)$. It is traceless, as \zcref{t:hist-bound} requires.

\section{Three properties of the adapted chain}\label{s:asm-adapted}

We now prove two properties of the adapted transfer operator $A_h$ of \eqref{e:tube-table} that the comparison uses, and we recall a third. The adapted step improves polynomial body weights, by \zcref{l:asm-weight-gain}, it contracts exponentially in the unbalanced root signatures, and in the balanced signature it moves the right endpoint factor $g_R$ to the normal fixed state $\Omega_h$ over a short initial block. Recall the identity \eqref{e:asm-weights} for the weighted spaces $\mathcal H^{\rm tube}_p$.

We also record how the analytic transpose of the chain reduces to the chain itself. By \eqref{e:tube-table} and \eqref{e:cons-steps}, we have $A_h = s_\Gamma T_h$, where the source factor $s_\Gamma$ is a multiplier and $T_h$ is the unsourced symmetric step. Recall the analytic Berezin pairing $\mathcal B_{\rm ad}(f, g) = \int f g \, \gamma_h^2 \dd U \dd \nu$ of the adapted tube, defined in \eqref{e:tube-pairing-ad}. The step $T_h$ is symmetric for $\mathcal B_{\rm ad}$, since $\Delta_{\rm amb}$ is symmetric for the flat Berezin form $\varpi^2 \dd U \dd \nu$ of \eqref{e:tube-volume}, and since $\varpi$, $\gamma_h$, $w_0^{1/2}$, and the cutoffs are multipliers. Let $A_h^{\rm tr}$ denote the transpose of $A_h$ for $\mathcal B_{\rm ad}$. Since multipliers are symmetric, we have $A_h^{\rm tr} = T_h s_\Gamma$, and, as in \zcref{r:cons-transpose},
\begin{equation}\label{e:asm-transpose}
 (A_h^{\rm tr})^n = T_h \, A_h^{n - 1} \, s_\Gamma ,
 \qquad n \ge 1 .
\end{equation}
The factor $T_h$ is bounded on every space $\mathcal H^{\rm tube}_p$ by \zcref{l:cons-short-heat}, and $s_\Gamma$ is a bounded multiplier by the proof of \zcref{l:end-kick}. Every bound on the powers of $A_h$ below therefore holds for the powers of $A_h^{\rm tr}$, up to a constant factor, and every limit of the powers of $A_h$ implies the corresponding limit for $A_h^{\rm tr}$.

\subsection{Unbalanced signatures}

Recall from \zcref{s:tube} that the saddle manifold has $2k + 1$ components, indexed by the signature $p \in \{0, \dots, 2k\}$, and that the signature $p = k$ is balanced. \zcref[S]{t:end-entrance} retains all signatures. We now show that the unbalanced ones are exponentially small after an adapted leg of macroscopic length. We use the following lemma at each place below where an unbalanced signature occurs.

\begin{lemma}\label{l:asm-unbalanced}
Let $p \ne k$ be an unbalanced signature, and let $q \in \R$. There exist $C, c > 0$ such that, in this signature,
\begin{equation}\label{e:asm-unbalanced-gap}
 \|A_h^n\|_{\mathcal H^{\rm tube}_q} \le C e^{-c n h^2} ,
 \qquad n \ge 0 .
\end{equation}
In particular, for all $\theta > 0$ there exists $c' > 0$, depending on $\theta$ and on the compact range of $X_N(E)$, such that $\|A_h^n\|_{\mathcal H^{\rm tube}_q} \le C e^{-c' W}$ for all $n \ge \theta N$.
\end{lemma}

\begin{proof}
In the signature $p$, the reference contraction $C_h$ of \zcref{t:stab-main} on $\mathcal H^{\rm tube}_0$ carries the full scalar factor $\lambda$ of \zcref{p:tube-gap}, including the physical saddle phase $\zeta_p=w_0(R_*)$. The defects depend only on $|\lambda|$, so by \eqref{e:tube-unbalanced-defect} its right defect satisfies $D_R \ge c_1 h^2 \Id$. On $\mathcal H^{\rm tube}_q$ we use the reference $C_{h, q} = v^{-q} C_h v^q$. Since multiplication by $v^q$ is unitary from $\mathcal H^{\rm tube}_q$ onto $\mathcal H^{\rm tube}_0$, the right defect of $C_{h, q}$ in $\mathcal H^{\rm tube}_q$ satisfies
\[
 D_{R, q} = v^{-q} D_R v^q \ge c_1 h^2 \Id .
\]
Using the conclusion of \zcref{t:stab-main} in $\mathcal H^{\rm tube}_q$ and $\delta_W = h^4$, we find for $h$ small
\[
 A_h^* A_h \le (1 + B \delta_W/2) \Id - \tfrac12 D_{R, q} \le \bigl( 1 + B h^4/2 - \tfrac12 c_1 h^2 \bigr) \Id \le \bigl( 1 - \tfrac14 c_1 h^2 \bigr) \Id ,
\]
where the adjoint is taken in $\mathcal H^{\rm tube}_q$, and in the second inequality we used $D_{R, q} \ge c_1 h^2 \Id$. It follows that $\|A_h\|_{\mathcal H^{\rm tube}_q} \le e^{-c_1 h^2/8}$, which implies \eqref{e:asm-unbalanced-gap} with $c = c_1/8$ and $C = 1$.

We now prove the second assertion. Since $X_N(E)$ is bounded below and $|E| \le 1/2$, there exists $c_X > 0$ such that $N \ge c_X W^2$, and for $n \ge \theta N$ we obtain
\[
 n h^2 \ge \frac{\theta N}{W} \ge c_X \theta W . \qedhere
\]
\end{proof}

In our applications, the other factors of a pairing in an unbalanced signature are bounded by fixed powers of $W$. These are the endpoint norms of \zcref{l:end-raw-norms}, the bounds on the preparation in \zcref{l:end-real-family}, and the terminal bound of \zcref{l:asm-terminal}. We carry each unbalanced signature, with its phase and orientation, until an adapted leg of length at least $\theta N$ suppresses it by \zcref{l:asm-unbalanced}.

\subsection{The initial layer}\label{s:asm-initial-layer}

Throughout this subsection, we work in the balanced root signature $p=k$. The unbalanced signatures are treated by \zcref{l:asm-unbalanced}.

Recall the endpoint factors $g_R$ and $g_L$ and the frozen normal transfer $\mathbf F_h$ from \eqref{e:tube-table}. Recall from \zcref{l:cons-fixed-state} that the normal fixed state $\Omega_h$ is the unique closed vector with normalized Gaussian mean one such that $\mathbf F_h \Omega_h = \Omega_h$, that it satisfies the bounds \eqref{e:cons-state-bounds}, that closed vectors relax to multiples of it at rate $h^2$ per step by \eqref{e:cons-relaxation}, and that its analytic Berezin pairing in the normal variables satisfies
\begin{equation}\label{e:asm-normal-pairing}
 \mathcal B_{\rm nor}(\Omega_h, \Omega_h) = 1
\end{equation}
by \eqref{e:cons-pairing}. By \zcref{l:tube-class}, the endpoint factor is a normal class function times the constant function of the tangent variables, and we denote it by $g_R \otimes 1$. Let $c_{\rm lay} \ge 1$, and define the length of the initial layer to be
\begin{equation}\label{e:asm-layer-length}
 n_h = \bigl\lceil c_{\rm lay} h^{-2} \log(1/h) \bigr\rceil .
\end{equation}

\begin{lemma}\label{l:asm-initial-layer}
In the balanced signature $p=k$, let $\xi$ be either $1$ or a fixed smooth invariant normal class cutoff in the physical variable $U$, with its full nilpotent completion and equal to one near $U=0$. This includes the cutoff $\xi_k$ used in \zcref{t:end-entrance}. Let $c_{\rm lay}$ be sufficiently large. Then $n_h \delta_W \to 0$, and
\begin{equation}\label{e:asm-initial-layer}
 A_h^{n_h} ((\xi g_R) \otimes 1) = \Omega_h \otimes 1 + o(1)
\end{equation}
in the base normal norm and a sufficiently negative fixed body weight. The same holds for the analytic transpose of the chain, with $\xi g_L$ in place of $\xi g_R$.
\end{lemma}

We first explain the idea. On the tangent constant, the adapted step without its source factor reduces to the frozen normal transfer $\mathbf F_h \otimes \Id$, which relaxes at rate $h^2$ per step. The source factor changes each step by $O(\delta_W)$, and over $n_h$ steps the source error is $O(n_h \delta_W) = O(h^2 \log(1/h))$, whereas the relaxation error is $O(h^{c c_{\rm lay}})$.

\begin{proof}
We first note that
\[
 n_h \delta_W \le 2 c_{\rm lay} h^2 \log(1/h) \longrightarrow 0 .
\]
Set $u_R = \xi g_R$ and $u_L = \xi g_L$. By \zcref{l:tube-class}, the endpoint factors are invariant normal class functions. The cutoff $\xi$ has the same invariance, including its nilpotent terms, so $u_R$ and $u_L$ are annihilated by the normal charges and are $\mathfrak q_{\rm nor}$-closed. Since $\xi$ equals one near the origin, their body values at $U=0$ are one in the balanced signature. Normal localization \zcref{l:tube-localization} therefore gives $\ell_0(u_R) = \ell_0(u_L) = 1$. The bounds of \zcref{l:end-raw-norms} also hold for $u_R$ and $u_L$: the fixed cutoff has bounded coefficients in the standardized metric, and each of its nonbody terms carries the corresponding positive power of $h$. For an input $f \otimes 1$ with $f$ of this kind, the horizontal part of the decomposition \eqref{e:tube-decomposition} of the ambient generator vanishes, since the horizontal derivatives act on a constant and the normal stabilizer fields annihilate the class function $f$. Therefore the adapted step without its source factor agrees with $\mathbf F_h \otimes \Id$ on these inputs.

A larger normal cutoff changes this identity only by a Gaussian error from the separated boundary, which is $O(h^L)$ for all $L$. Indeed, a Gaussian input with negative margin grows at most like $e^{C h^{-2}}$ on the tube, while a jump to the separated boundary carries a factor $e^{-c h^{-4}}$.

Next, the source factor differs from one by $O(\delta_W v)$. We absorb the factor $v$ in a sufficiently negative body weight $p_0$ such that $v \in \mathcal H^{\rm tube}_{p_0}$. Writing $\|f\|_{p, a'} = \|e^{a' |Z|^2} f\|_{\mathcal H^{\rm tube}_p}$, where $Z$ is the standardized normal coordinate, we obtain
\begin{equation}\label{e:asm-layer-step}
 \bigl\| (A_h - \mathbf F_h \otimes \Id)(\mathbf F_h^j u_R \otimes 1) \bigr\|_{p_0, a_{j + 1}} \le C \delta_W ,
 \qquad j \ge 0 .
\end{equation}
Here $(a_j)$ is the signed Gaussian ramp of \zcref{c:end-ramp}, which increases from $-a$ to $a$ over the first $m_W$ steps, and $a_j = 0$ for $j > m_W$. The frozen path at step $j + 1$ has bounded norm in this signed weight, and the source factor commutes with the weight. This ramp uses real normal inputs, so its application to $u_R$ requires only the negative-margin bound and evaluates $\xi$ only on the real tube.

We now telescope. We have
\[
 A_h^{n_h} (u_R \otimes 1) - (\mathbf F_h^{n_h} u_R) \otimes 1
 = \sum_{j = 0}^{n_h - 1} A_h^{n_h - 1 - j} (A_h - \mathbf F_h \otimes \Id)(\mathbf F_h^j u_R \otimes 1) .
\]
For $j < m_W$, we use the signed weights at all steps. The weighted energy estimate \zcref{l:end-energy}, in the form of \zcref{c:end-ramp}, bounds the powers $A_h^{n_h - 1 - j}$ from the signed weight at step $j + 1$ to the base norm.

For $m_W \le j < n_h$, the inputs $\mathbf F_h^j u_R$ are closed normal class functions with bounded base norm, and we use the power bounds of \zcref{t:stab-main}. Inserting \eqref{e:asm-layer-step} into the telescoping sum, we obtain
\[
 \bigl\| A_h^{n_h} (u_R \otimes 1) - (\mathbf F_h^{n_h} u_R) \otimes 1 \bigr\|
 \le C m_W \delta_W + C n_h \delta_W \le C h^2 \log(1/h) .
\]

It remains to relax the frozen path. The closed-space Ward identity preserves the Gaussian mean one of $u_R$. After the signed block, $\mathbf F_h^{m_W} u_R$ is therefore closed, has Gaussian mean one and has bounded base norm. Using \eqref{e:cons-relaxation}, we obtain
\[
 \|\mathbf F_h^{n_h} u_R - \Omega_h\|
 \le e^{-c (n_h - m_W) h^2} \|\mathbf F_h^{m_W} u_R - \Omega_h\|
 = O(h^{c c_{\rm lay}}) ,
\]
where we used $(n_h - m_W) h^2 \ge c_{\rm lay} \log(1/h) - 2 C_0$. The three estimates together imply \eqref{e:asm-initial-layer}.

For the analytic transpose we use \eqref{e:asm-transpose}, which gives
\[
 (A_h^{\rm tr})^{n_h} (u_L \otimes 1) = T_h \, A_h^{n_h - 1} (s_\Gamma u_L \otimes 1) .
\]
The factor $u_L$ is a closed invariant normal class function with Gaussian mean one, like $u_R$, it has the negative Gaussian margins proved above, and $s_\Gamma - 1 = O(\delta_W v)$. The argument above therefore shows that $A_h^{n_h - 1} (s_\Gamma u_L \otimes 1) = \Omega_h \otimes 1 + o(1)$. Finally, $T_h$ is bounded, and $T_h (\Omega_h \otimes 1) = \Omega_h \otimes 1 + O(\delta_W h)$ by \eqref{e:cons-kinetic}, since $L_{H, 0} 1 = 0$.
\end{proof}

\section{The telescoping comparison}\label{s:asm-telescope}

We now compare the physical chain on the cycle with the adapted chain on the tube. Every comparison has the same three steps. We attach the right endpoint by \zcref{t:end-entrance}, we telescope the chain from the right so that all left factors are physical partial chains started from the constant function, and we return the final pairing with the constant function to the tube. The main result of this section is \zcref{l:asm-telescope}, which carries out the second step; the first and the third enter through its hypothesis (H4). We state it after introducing the objects that it uses, and we prove it after the lemmas that we use to verify its hypotheses.

Recall from \zcref{s:end-canonical} the physical cutoff $\chi_{\rm phys}$ of \eqref{e:asm-cutoff}, with the radial profile $\chi$, the decomposition $U = U^{\rm re} + \iu U^{\rm im}$, and the cutoff $\chi_{\rm tube} = \chi(|U|)$ on the real tube, and the map $\Can_{\rm phys} = \chi_{\rm phys} \Can$ of \zcref{s:end-residual}. We let $g_L^{\rm cut} = \chi_{\rm tube} \, g_L$ denote the left endpoint factor multiplied by the cutoff. Recall finally the families generated from $g_R$ of \zcref{d:end-generated}, their parameter-family norm $\| \cdot \|_{\mathcal U_2; p, a}$ of \eqref{e:end-family-norm}, with body weight $p$ and Gaussian margin $a$, and their prepared norm $\| \cdot \|_{{\rm prep}, \mathcal U_2; p}$ of \eqref{e:end-prep-norm}. The prepared norm is the supremum over the heights $|b| \le c_1 R_k$ of the family norms of the values on the complex normal graphs of height $b$, with the Gaussian margin $a$ of \zcref{p:end-coupled} and the factor $e^{-C_{\rm prep} W |b|^2}$ of \eqref{e:end-prep-norm}. Its term with $b = 0$ is the family norm, so that $\|f\|_{\mathcal U_2; p, a} \le \|f\|_{{\rm prep}, \mathcal U_2; p}$. The shell bound and the residual bound of \zcref{c:end-residual} are stated in the prepared norm, since their proofs use the values of the family on these graphs.

We now write the difference between a physical step and an adapted step. Let $T_i = M_{w_i} K_{\tau_{\rm phys}}$ denote a physical step, where $w_i$ is either the onsite weight $w_\Gamma$ or, at finitely many sites, a derivative of the onsite weight with respect to a local source, as in \zcref{s:asm-b}. The pullback to the tube and the gauge of \eqref{e:tube-table} give an adapted step $A_i = M_{w_i, {\rm ad}} K_{\rm ad}$ such that $M_{w_i} \Can_{\rm phys} = \Can_{\rm phys} M_{w_i, {\rm ad}}$, where $K_{\rm ad}$ is the gauged heat factor of the adapted tube. Therefore
\[
 T_i \Can_{\rm phys} - \Can_{\rm phys} A_i = M_{w_i} (K_{\tau_{\rm phys}} \Can_{\rm phys} - \Can_{\rm phys} K_{\rm ad}) .
\]
On the support of the cutoffs, the canonical map intertwines the two heat generators, and the difference of the heat factors comes only from the commutator of the physical heat generator $L_{\mathcal S}$ with the cutoff. On the families generated from $g_R$ of finite prepared norm, Duhamel's formula then yields the exact identity \eqref{e:end-heat-residual} of \zcref{l:end-heat-residual}, which we write as
\begin{equation}\label{e:asm-residual}
\begin{gathered}
 T_i \Can_{\rm phys} - \Can_{\rm phys} A_i = M_{w_i} \mathcal R , \\
 \mathcal R f = \int_0^{\tau_{\rm phys}} K_{\tau_{\rm phys} - s} \, [L_{\mathcal S}, \chi_{\rm phys}] \, \Can K_{{\rm ad}, s} (\chi_{\rm inv} f) \dd s ,
\end{gathered}
\end{equation}
where $\chi_{\rm inv}$ is the invariant normal input cutoff of the adapted step. We call $\mathcal R$ the heat residual. Its Duhamel forcing $[L_{\mathcal S},\chi_{\rm phys}]\,\Can K_{{\rm ad},s}(\chi_{\rm inv}f)$ is supported on the annulus where $\chi_{\rm phys}$ varies; the outer heat operator propagates this forcing beyond the annulus.

\begin{lemma}\label{l:asm-telescope}
Let $1 \le n \le N$, let $T_1, \dots, T_n$ and $A_1, \dots, A_n$ be physical and adapted steps as above, let $g$ be a family generated from $g_R$, and set $g_j = A_j \cdots A_1 g$ for $0 \le j \le n$. Let $f = \Can_{\rm phys} g + e$. Let $p$ be at least the body weight of \zcref{t:hist-bound} for the rank $k$ and the total order $d$ of the local derivatives among the steps, and let $A_{\rm sh}$ and $p'$ be as in \zcref{c:end-residual} for $p$. Suppose that there exist $A \ge 0$ and $C, c > 0$ such that the following hold, with these $p$ and $p'$ in all four hypotheses.
\begin{enumerate}
\item[(H1)] Every marked partial chain $F$ of \zcref{d:hist-marks} of length $1 \le j \le N$ whose onsite weights are the weights of $j$ consecutive given steps, in reversed order, satisfies $\|F\|_{\mathcal H_{-p}(\mathcal S)} + \|K_{\tau_{\rm phys}} F\|_{\mathcal H_{-p}(\mathcal S)} \le e^{o(W)}$.
\item[(H2)] For all $0 \le j \le n$, the state $g_j$ is a family generated from $g_R$ that is holomorphic in the normal variables where $\psi_{R_k} \ne 0$, and $\|g_j\|_{{\rm prep}, \mathcal U_2; p'} \le W^A$.
\item[(H3)] For all $0 \le j < n$, we have $\|\mathcal R g_j\|_{\mathcal H_p(\mathcal S)} \le C W^{A_{\rm sh}} e^{-c W} \|g_j\|_{{\rm prep}, \mathcal U_2; p'}$.
\item[(H4)] We have $\|e\|_{\mathcal H_p(\mathcal S)} \le W^A e^{-c W}$ and $c_{\rm sh} r_1^2 \ge c$, and
\[
 \bigl| \mathcal B_{\mathcal S}(1, \Can_{\rm phys} g_n) - \mathcal B_{\rm ad}(g_L^{\rm cut}, g_n) \bigr|
 \le C_k W^{A_{\rm sh} + 4 k^2} e^{-c_{\rm sh} r_1^2 W} \|g_n\|_{{\rm prep}, \mathcal U_2; p'} .
\]
\end{enumerate}
Then
\begin{equation}\label{e:asm-telescope}
 \bigl| \mathcal B_{\mathcal S}(1, T_n \cdots T_1 f) - \mathcal B_{\rm ad}(g_L^{\rm cut}, g_n) \bigr|
 \le C N W^{A_{\rm sh} + A} e^{-c W + o(W)} .
\end{equation}
\end{lemma}

Hypothesis (H1) is the a priori bound of \zcref{t:hist-bound}, which remains true when $p$ is increased, since $v_{\mathcal S} \ge 1$. In our applications, we take $p$ so large that \zcref{l:asm-return} below applies, and (H4) then follows from \zcref{t:end-entrance} and \zcref{l:asm-terminal}. There we also have $N \asymp W^2$, and the right side of \eqref{e:asm-telescope} tends to zero. The proof of the lemma is elementary. The work is in the verification of (H1)--(H4), which uses \zcref{s:hist,s:end}. The bound (H3) is available only on families generated from $g_R$, which is why (H2) asks for this structure and not only for a bound on the norm. We prove \zcref{l:asm-telescope} at the end of this section, and we begin with the return of the final pairing to the tube, in two steps.

The first step returns the cycle of integration from $\mathcal S$ to the real tube, by Stokes' theorem along the homotopy $\Phi_t$ of body cycles of \eqref{e:asm-homotopy}, defined in \zcref{s:end-canonical} on the parameter domain $\mathcal Y$ of the coordinates $y$ of $\mathcal S$, with the properties stated in \zcref{l:asm-homotopy}.

We use the orientation of the real tube fixed before \zcref{l:tube-volume}. Near each component of the saddle manifold, the domain of $\Phi_0$ is connected, so that $\Phi_0$ either preserves or reverses this orientation there. A reversal would multiply the integral in \eqref{e:asm-returned} below by $-1$, for all sources, and with it the term of that signature in each comparison below. Near the balanced component, $\Phi_0$ preserves the orientation, as we show in \zcref{s:asm-calibration} by comparing the limit of $\mathcal Z_N(\Gamma_0)$ with \eqref{e:rep-normalization}. The terms of the unbalanced signatures tend to zero, so that their signs play no role. In these signatures, the orientation of $G_0/K_0$ fixed before \zcref{l:tube-volume} is arbitrary, and by \eqref{e:tube-volume} the orientation of the real tube reverses with it. We take it such that $\Phi_0$ preserves the orientation.

Recall from \eqref{e:asm-cutoff} that $\chi_{\rm phys} = \chi_\Phi(1, \cdot)$, where $\chi_\Phi(t, y) = \chi_{\rm tube}(\Phi_0(y))$ coefficientwise in the ambient odd coordinates, and that the nilpotent coefficients of $\chi_\Phi$, and the derivatives of every coefficient of $\chi_\Phi$, vanish outside the annulus where $\chi_{\rm phys}$ varies. We denote this annulus by
\[
 \mathcal A = \bigl\{ y : r_1 \le |U^{\rm re}_{\rm can}(y)| \le r_{\rm phys} \bigr\} .
\]
We now state the first step.

\begin{lemma}\label{l:asm-return}
Let $p$ be sufficiently large, and let $A_{\rm sh}$ and $p' \ge p$ be the exponent and the body weight of \zcref{c:end-residual} for $p$. Let $f = f_{\Gamma, \mathbf V}$ be a family generated from $g_R$ in a fixed signature that is holomorphic in the normal variables where $\psi_{R_k} \ne 0$, with $\|f\|_{{\rm prep}, \mathcal U_2; p'} < \infty$, and let $\Gamma \in \mathcal U_0$. Then
\begin{equation}\label{e:asm-returned}
 \mathcal B_{\mathcal S}(1, \Can_{\rm phys} f)
 = \int \chi_{\rm tube} \, \Can f \, \varpi^2 \dd U \dd \nu
 + O\bigl( C_k W^{A_{\rm sh} + 4 k^2} e^{-c_{\rm sh} W r_1^2} \bigr) \|f\|_{{\rm prep}, \mathcal U_2; p'} ,
\end{equation}
and the integral on the right converges absolutely.
\end{lemma}

\begin{proof}
The function $\Can f$ is holomorphic, but the cutoff is not, and we apply Stokes' theorem to their product along the homotopy $\Phi$. The exterior derivative then falls only on the cutoff, which varies only on the annulus $\mathcal A$, and there the bound \eqref{e:end-shell} applies along the homotopy.

We begin by reducing to body cycles. We write both integrals in the ambient odd coordinates. On $\mathcal S$ these are free generators, and $\mathcal B_{\mathcal S}(1, \Can_{\rm phys} f)$ is the integral over the body of $\mathcal S$ of the top odd coefficient of $\Can_{\rm phys} f$. On the real tube we pass from the tubular to the ambient coordinates by Berezin's formula \zcref{t:grass-change}, which is exact for integrands with compact support; we apply it only after an exhaustion cutoff has been inserted. Let $U_{\rm can}$ be the canonical normal coordinate of \zcref{s:end-canonical} with its nilpotent part, which is obtained by solving \eqref{e:end-canonical-equation} in successive odd degree. It depends holomorphically on the body point, and on the real tube it is the tubular coordinate $U$. Consequently, by \zcref{l:end-ward}\ref{i:end-ward-b} and the normal holomorphy of $f$, the coefficients of $F = \Can f$ in the ambient odd coordinates are holomorphic functions of the body point $z$ on the region swept by $\Phi$.

We now apply Stokes' theorem with an exhaustion. Let $\varphi$ be a smooth function on $[0, \infty)$ that equals one on $[0, 1]$ and zero on $[2, \infty)$, and set
\[
 \varphi_R(y) = \varphi\bigl( \log v_{\mathcal S}(X)/R \bigr) ,
 \qquad R \ge 1 .
\]
Let $\dd z$ be the flat holomorphic volume form of the body of the ambient space, normalized as the body part of $\dd S$. Consider the form
\[
 \omega_R = \varphi_R \, \chi_\Phi \, (F \circ \Phi) \, \Phi^* \dd z
\]
on $[0, 1] \times \mathcal Y$, coefficientwise in the ambient odd coordinates. It has compact support, since $\chi_\Phi$ vanishes where $|U^{\rm re}_{\rm can}| \ge r_{\rm phys}$ and $\varphi_R$ vanishes where $v_{\mathcal S} \ge e^{2R}$. Since $F$ is holomorphic, $\dd F \wedge \dd z = 0$, and therefore $\dd \omega_R = \dd(\varphi_R \chi_\Phi) \wedge (F \circ \Phi) \, \Phi^* \dd z$. Stokes' theorem gives
\begin{equation}\label{e:asm-stokes}
 \int_{\{1\} \times \mathcal Y} \omega_R - \int_{\{0\} \times \mathcal Y} \omega_R
 = \int_{[0, 1] \times \mathcal Y} \bigl( \varphi_R \, \dd \chi_\Phi + \chi_\Phi \, \dd \varphi_R \bigr) \wedge (F \circ \Phi) \, \Phi^* \dd z
 = I_R + I\!I_R .
\end{equation}
The integrand of the second term on the left has compact support on the real tube. Using the definition \eqref{e:asm-cutoff} of $\chi_{\rm phys}$ for the first term, and \zcref{t:grass-change} and \eqref{e:tube-volume} for the second, we obtain
\[
 \int_{\{1\} \times \mathcal Y} \omega_R = \int_{\mathcal S} \varphi_R \, \Can_{\rm phys} f \dd S ,
 \qquad
 \int_{\{0\} \times \mathcal Y} \omega_R = \int \bigl( \varphi_R \circ \Phi_0^{-1} \bigr) \, \chi_{\rm tube} \, \Can f \, \varpi^2 \dd U \dd \nu .
\]
Since $\chi_\Phi$ and $\varphi_R$ do not depend on $t$, only the component $\dd t \wedge \iota_{\partial_t \Phi} \dd z$ of $\Phi^* \dd z$ contributes to $I_R$ and $I\!I_R$. The integrand of $I_R$ is supported in $[0, 1] \times \mathcal A$, and that of $I\!I_R$ where $e^R \le v_{\mathcal S} \le e^{2R}$.

We now bound $I_R$. Let $y \in \mathcal A$ and $0 \le t \le 1$. By \zcref{l:asm-homotopy}\ref{i:asm-homotopy-frame} and \zcref{l:end-ward}\ref{i:end-ward-b}, the value $F(\Phi_t(y))$ is the family at the conjugated damping $e^{t Y_{\mathsf g}} \Gamma e^{-t Y_{\mathsf g}}$, with the conjugated jet directions, evaluated at the real frame $\mathsf g^{-1}$ and at the normal coordinate $U^{\rm re} + \iu t U^{\rm im}$. These dampings lie in $\mathcal U_1$ for the tube of \zcref{s:end-canonical}, since $\|S_{\mathsf g}^{\pm t} - \Id\| \le C \|n_B\|$ by \zcref{l:end-height}, and on the shell $\Omega_s$ of the proof of \zcref{l:end-shell} the heights satisfy $t |U^{\rm im}| \le B_s$. That proof applies \zcref{l:tools-submean} jointly in the damping and in the complex normal coordinate on each shell, to selections of the damping in $\mathcal U_1$ and of heights at most $B_s$, and it bounds the selected values by the prepared norm. It therefore applies verbatim to the selections $(e^{t Y_{\mathsf g}} \Gamma e^{-t Y_{\mathsf g}}, \iu t U^{\rm im})$, which yields, uniformly in $t$,
\begin{equation}\label{e:asm-shell-homotopy}
 \int_{\mathcal A} v^{2p} \bigl| F(\Phi_t(y)) \bigr|^2 \dd y
 \le C_k W^{2A_{\rm sh}} e^{-2 c_{\rm sh} W r_1^2} \|f\|_{{\rm prep}, \mathcal U_2; p'}^2 ,
\end{equation}
where $| \cdot |$ is the coefficient norm and $v$ is the weight of the family at the real frame $\mathsf g^{-1}$, which is the weight of $Q_X$.

The remaining factors in $I_R$ are polynomial in $v_{\mathcal S}$. Indeed, \zcref{l:asm-homotopy}\ref{i:asm-homotopy-bounds} bounds $|\partial_t \Phi_t|$ and $\|D \Phi_t\|^{\dim - 1}$ by $C_k v_{\mathcal S}^{A_\Phi}$. The coefficients of $\dd \chi_\Phi$ are bounded at fixed rank, and the passage from the top coefficient in the ambient odd coordinates to the coefficient norm loses at most a factor $C_k W^{4 k^2}$, as in \zcref{l:hist-pairing}. Finally, $v_{\mathcal S} = 1 + 2 s (v(Q_X) - 1)$ by \zcref{s:hist}, so that $v_{\mathcal S}$ and $v$ are comparable. By the Cauchy--Schwarz inequality, with the weight $v_{\mathcal S}^{-p}$ on the first factor and $p$ so large that $v_{\mathcal S}^{2 A_\Phi - 2p}$ is integrable over $\mathcal A$, and by \eqref{e:asm-shell-homotopy}, we obtain
\[
 |I_R| \le C_k W^{A_{\rm sh} + 4 k^2} e^{-c_{\rm sh} W r_1^2} \|f\|_{{\rm prep}, \mathcal U_2; p'} ,
\]
uniformly in $R$.

We next show that $I\!I_R \to 0$ as $R \to \infty$. The same selection argument, without the smallness of the annulus and with heights at most $B_{\max} = C_{\rm geo}(|E| r_{\rm phys} + r_{\rm phys}^2)$ on the support of $\chi_\Phi$, shows that $v^p \, F \circ \Phi_t$ is square integrable there, uniformly in $t$; here a bound that depends on $W$ suffices. Since $|\dd \varphi_R| \le C/R$ and the integrand of $I\!I_R$ is supported where $v_{\mathcal S} \ge e^R$, the Cauchy--Schwarz inequality and dominated convergence give $I\!I_R \to 0$.

It remains to let $R \to \infty$ on the left of \eqref{e:asm-stokes}. By the case $t = 1$ of the selection argument, $\Can_{\rm phys} f \in \mathcal H_p(\mathcal S)$. We pair it with a compact normal cutoff rather than require the constant function to belong to the opposite weighted space. Indeed, \zcref{l:end-height} on the chosen small canonical chart bounds $n_B$ and $n_F$ uniformly on the support of $\chi_{\rm phys}$. Since $P_0 = \operatorname{ch}_{\mathsf g}^{-1}n_B$ with $\|\operatorname{ch}_{\mathsf g}^{-1}\| \le 1$, and $M = V(-s\Sigma_F+n_F)V^*$ with $V$ unitary, the physical normal coordinates $(P_0,M)$ lie in a fixed compact set, independently of $X$. The nilpotent coefficients of $\chi_{\rm phys}$ have the same body support. Choose a smooth scalar cutoff $\Theta(P_0,M)$, compactly supported in the physical normal variables and equal to one on a neighborhood of this set. Then $\Theta\Can_{\rm phys}f=\Can_{\rm phys}f$, and $\Theta\in\mathcal H_{-p}(\mathcal S)$ for $p$ sufficiently large: its normal fiber volume is bounded, while $v_{\mathcal S}(X)\ge c(1+|X|)$ and the real dimension of the $X$ space is $2k^2$.

Dominated convergence gives $(\varphi_R-1)\Can_{\rm phys}f\to0$ in $\mathcal H_p(\mathcal S)$. Applying \zcref{l:hist-pairing} with $\Theta$ therefore gives
\[
 \int_{\mathcal S} \varphi_R \, \Can_{\rm phys} f \dd S \longrightarrow \mathcal B_{\mathcal S}(1, \Can_{\rm phys} f) ,
 \qquad R \to \infty .
\]
In the tubular coordinates, $\varphi_R \circ \Phi_0^{-1} - 1$ and its nilpotent coefficients are bounded and supported where $v \ge e^R/C$, and the integrand $\chi_{\rm tube} \Can f \varpi^2$ is integrable. Indeed, on the adapted tube we have $\Can f = \varpi^{-1} w_0^{1/2} \gamma_h f$, and $g_L = \varpi w_0^{1/2} \gamma_h^{-1}$ by \eqref{e:tube-table}, so that
\begin{equation}\label{e:asm-returned-density}
 \chi_{\rm tube} \, \Can f \, \varpi^2 = g_L^{\rm cut} \, f \, \gamma_h^2 .
\end{equation}
The right side is integrable by the Cauchy--Schwarz inequality in the opposite body weights $-p$ and $p$ and the bound of \zcref{l:end-raw-norms} on $g_L$. Letting $R \to \infty$ in \eqref{e:asm-stokes}, we obtain \eqref{e:asm-returned}.
\end{proof}

We now identify the returned integral with the analytic Berezin pairing.

\begin{lemma}\label{l:asm-terminal}
Let $p$, $A_{\rm sh}$, $p'$, $f$, and $\Gamma$ be as in \zcref{l:asm-return}. There exists $C$ such that
\begin{equation}\label{e:asm-terminal}
\begin{gathered}
 \mathcal B_{\mathcal S}(1, \Can_{\rm phys} f)
 = \mathcal B_{\rm ad}(g_L^{\rm cut}, f) + O\bigl( C_k W^{A_{\rm sh} + 4 k^2} e^{-c_{\rm sh} W r_1^2} \bigr) \|f\|_{{\rm prep}, \mathcal U_2; p'} , \\
 |\mathcal B_{\rm ad}(g_L^{\rm cut}, f)| \le C \|f\|_{\mathcal U_2; p, a} .
\end{gathered}
\end{equation}
In the balanced signature $C$ is independent of $W$, and in an unbalanced signature $C \le C_k W^{A_k}$.
\end{lemma}

\begin{proof}
By \zcref{l:asm-return}, it remains to identify the returned integral and to bound it. Integrating \eqref{e:asm-returned-density}, we obtain
\[
 \int \chi_{\rm tube} \, \Can f \, \varpi^2 \dd U \dd \nu
 = \int g_L^{\rm cut} \, f \, \gamma_h^2 \dd U \dd \nu
 = \mathcal B_{\rm ad}(g_L^{\rm cut}, f) .
\]
Together with \eqref{e:asm-returned}, this gives the identity in \eqref{e:asm-terminal}.

It remains to bound $\mathcal B_{\rm ad}(g_L^{\rm cut}, f)$. The analytic Berezin pairing is represented, relative to the positive coefficient metric, by a bounded signed matrix on the exterior coefficients. The Cauchy--Schwarz inequality therefore implies that
\[
 |\mathcal B_{\rm ad}(g_L^{\rm cut}, f)|
 \le C \, \|e^{-a|Z|^2} v^{-p} \widetilde\chi g_L\| \, \|e^{a|Z|^2} v^{p} f_\Gamma\| ,
\]
where $\widetilde\chi$ is a real invariant normal cutoff as in \zcref{l:end-raw-norms} that equals one on the support of $\chi_{\rm tube}$.

Once $p$ is so large that $-p \le p_0$, \zcref{l:end-raw-norms} bounds the first factor by a constant in the balanced signature and by $C_k W^{A_k}$ otherwise. By \zcref{l:tools-submean}, applied with $\zeta = \Gamma$ and the constant selection $\zeta_* = \Gamma \in \mathcal U_0$, the second factor is bounded by $C \|f\|_{\mathcal U_2; p, a}$, where $C$ depends on the distance from $\mathcal U_0$ to the complement of $\mathcal U_2$.
\end{proof}

The hypotheses (H2) and (H3) of \zcref{l:asm-telescope} bound the states of the adapted chain in the prepared norm, since \zcref{c:end-residual} bounds the heat residual by it. Every state that we use is the output of a block of $m_W$ adapted steps, and \eqref{e:end-prep-block} bounds the prepared norm of such an output in the body weight of the input. The input of the first block is $(\xi_\mu g_R) \otimes 1$, with the invariant cutoff of \zcref{t:end-entrance}; \zcref{l:end-raw-norms} bounds it only in a negative body weight. The following lemma shows that a block also raises the body weight, at a cost polynomial in $W$, through the damping of its last source factor.

\begin{lemma}\label{l:asm-prep-gain}
Let $p \in \R$ and $q \ge 0$. There exists $C$, depending on $k$, $p$, and $q$, such that for every family $g$ generated from the endpoint,
\begin{equation}\label{e:asm-prep-gain}
 \|A_h^{m_W} g\|_{{\rm prep}, \mathcal U_2; p + q} \le C W^{2q} \|g\|_{\mathcal U_2; p, -a} .
\end{equation}
\end{lemma}

\begin{proof}
The source factor of the adapted step carries the BB damping $|s_\Gamma|_1 \le e^{C_k \eta - c_0 \eta v}$ of \zcref{l:end-coercivity}, for some $c_0 > 0$. As in the proof of \zcref{l:asm-weight-gain}, let $\mathbf S_\flat = e^{-c \delta_W v/2}$, where $c > 0$ is so small that $c \delta_W \le c_0 \eta/2$. The last of the $m_W$ steps is $A_h = s_\Gamma T_h$, with the multiplier $s_\Gamma$ on the left, and we write
\[
 A_h^{m_W} = \mathbf S_\flat^2 B^\flat ,
 \qquad
 B^\flat = (\mathbf S_\flat^{-2} s_\Gamma) \, T_h \, A_h^{m_W - 1} .
\]
The block $B^\flat$ differs from $A_h^{m_W}$ only in the source factor of its last step, and $\mathbf S_\flat^{-2} s_\Gamma = e^{c \delta_W v} s_\Gamma$ keeps at least half of the BB damping of $s_\Gamma$. The proof of \zcref{p:end-coupled} uses the source factor only through \zcref{l:end-kick}. The proof of \zcref{l:end-kick} shows that \eqref{e:end-kick} also holds with $s_\Gamma$ replaced by $e^{c' \eta v} s_\Gamma$, for every $0 \le c' \le c_0/2$. Applied with $c' = c \delta_W/\eta$, which is at most $c_0/2$ by our choice of $c$, this gives \eqref{e:end-kick} for the source factor $\mathbf S_\flat^{-2} s_\Gamma$. Hence \eqref{e:end-prep-block} holds for $B^\flat$,
\[
 \|B^\flat g\|_{{\rm prep}, \mathcal U_2; p} \le C_k(R_k) \|g\|_{\mathcal U_2; p, -a} .
\]
The multiplier $v^q \mathbf S_\flat^2$ depends only on the tangent variables, which the normal graphs of \eqref{e:end-gauge-graph-norm} leave unchanged, and, as in the derivation of \eqref{e:asm-weight-crude},
\[
 \sup_{x \ge 1} x^q e^{-c \delta_W x} \le C_q \delta_W^{-q} = C_q W^{2q} .
\]
Therefore $\|\mathbf S_\flat^2 F\|_{b; p + q, a} \le C_q W^{2q} \|F\|_{b; p, a}$ for all $|b| \le c_1 R_k$ and all $F$, and \eqref{e:asm-prep-gain} follows from the bound for $B^\flat$.
\end{proof}

\begin{proof}[Proof of \zcref{l:asm-telescope}]
By \eqref{e:asm-residual}, we have the telescoping identity
\[
 T_n \cdots T_1 \Can_{\rm phys} g - \Can_{\rm phys} g_n
 = \sum_{j = 1}^{n} T_n \cdots T_{j + 1} M_{w_j} \mathcal R g_{j - 1} .
\]
We pair it with $1$ and move all physical factors to the left by analytic transposition. Since $T_i^{\rm tr} = K_{\tau_{\rm phys}} M_{w_i}$ and multiplication is symmetric for the pairing, we obtain
\[
 \mathcal B_{\mathcal S}(1, T_n \cdots T_{j + 1} M_{w_j} \mathcal R g_{j - 1})
 = \mathcal B_{\mathcal S}(F_j, \mathcal R g_{j - 1}) ,
 \qquad
 F_j = M_{w_j} K_{\tau_{\rm phys}} M_{w_{j + 1}} \cdots K_{\tau_{\rm phys}} M_{w_n} 1 .
\]

Note that each $F_j$ is a marked partial chain as in (H1), with $n - j + 1$ onsite factors in reversed chronological order (this is where the one-sided form of the pairing is used). Without local sources, \eqref{e:asm-endpoints} gives
\[
 F_j = M_{w_\Gamma} (T_\Gamma^{\rm tr})^{n - j} 1 = M_{w_\Gamma} K_{\tau_{\rm phys}} T_\Gamma^{n - j} 1 = T_\Gamma^{n - j + 1} 1 .
\]
In particular, the last term also uses a partial chain with one onsite factor. Similarly, $\mathcal B_{\mathcal S}(1, T_n \cdots T_1 e) = \mathcal B_{\mathcal S}(K_{\tau_{\rm phys}} F_1, e)$.

\zcref[S]{l:hist-pairing} bounds the pairing $\mathcal B_{\mathcal S}$ on $\mathcal H_{-p}(\mathcal S) \times \mathcal H_p(\mathcal S)$ by $C_k W^{4k^2}$, and this factor is absorbed in $e^{o(W)}$. Hypotheses (H1), (H2) and (H3) bound the $n$ residual terms, and (H1) and (H4) bound the term with $e$. We find
\[
 \bigl| \mathcal B_{\mathcal S}(1, T_n \cdots T_1 f) - \mathcal B_{\mathcal S}(1, \Can_{\rm phys} g_n) \bigr|
 \le e^{o(W)} \bigl( n W^{A_{\rm sh} + A} e^{-c W} + W^A e^{-c W} \bigr) .
\]
Finally, (H4) and (H2) imply that
\[
\begin{aligned}
 |\mathcal B_{\mathcal S}(1, \Can_{\rm phys} g_n) - \mathcal B_{\rm ad}(g_L^{\rm cut}, g_n)|
 &\le C_k W^{A_{\rm sh} + 4 k^2} e^{-c_{\rm sh} r_1^2 W} \|g_n\|_{{\rm prep}, \mathcal U_2; p'} \\
 &\le C_k W^{4 k^2} W^{A_{\rm sh} + A} e^{-c W} ,
\end{aligned}
\]
where in the last inequality we used $c_{\rm sh} r_1^2 \ge c$. As above, the factor $W^{4 k^2}$ is absorbed in $e^{o(W)}$. Combining the last two displays, we obtain \eqref{e:asm-telescope}.
\end{proof}

\section{The source limit: proof of part (a)}\label{s:asm-a}

We prove \zcref{t:interface}(a) in two steps. The first step replaces $\mathcal Z_N(\Gamma)$ by a sum of adapted pairings, one for each signature, and the second identifies the limit of these pairings. In this section $\mathbf u$ and $\mathbf b$ are real, $\sum_j u_j = 0$, and \eqref{e:asm-source-ball} holds.

\subsection{Replacement of the physical chain}

Recall from \zcref{t:end-entrance} that the right block has the decomposition
\begin{equation}\label{e:asm-entrance}
 f_{m_W} = \sum_{\mu = 0}^{2k} \Can_{\mu, {\rm phys}} \, g_\mu + e_{m_W} ,
 \qquad
 \|e_{m_W}\|_{\mathcal H_p(\mathcal S)} \le C_k W^{A_k} e^{-\gamma_k W} ,
\end{equation}
for all required body weights $p$. Here $\mu$ runs over the signatures, $\Can_{\mu, {\rm phys}}$ is the canonical map of the component $\mu$ with its physical cutoff, and $g_\mu$ is the reference endpoint of that component, transported to the gauge \eqref{e:tube-table}. Let $A_{h, \mu}$ denote the adapted step in the signature $\mu$, and $g_{L, \mu}^{\rm cut}$ the corresponding left endpoint factor. The raw input in \zcref{s:end-attach} is $\xi_\mu \varpi_\mu$, so the exact similarity \eqref{e:end-similarity} gives
\[
 g_\mu = A_{h, \mu}^{m_W} ((\xi_\mu g_R) \otimes 1) .
\]
The invariant normal cutoff $\xi_\mu$ is retained in this input throughout the comparison and the initial layer. In particular, $g_\mu$ is a family generated from $g_R$ by \zcref{d:end-generated}.

\begin{proposition}\label{p:asm-physical}
Uniformly on compact subsets of the set \eqref{e:asm-source-ball},
\begin{equation}\label{e:asm-physical}
 \mathcal Z_N(\Gamma)
 = \sum_{\mu = 0}^{2k} \mathcal B_{\rm ad}(g_{L, \mu}^{\rm cut}, A_{h, \mu}^{N - m_W} g_\mu) + o(1) .
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{e:asm-one-sided} and \eqref{e:asm-entrance}, we have
\[
 \mathcal Z_N(\Gamma) = \sum_\mu \mathcal B_{\mathcal S}\bigl( 1, T_\Gamma^{N - m_W} (\Can_{\mu, {\rm phys}} g_\mu + e_{\mu}) \bigr) ,
\]
where we split $e_{m_W}$ into $2k + 1$ pieces $e_\mu$ with the same bound. For each $\mu$, we apply \zcref{l:asm-telescope} without local sources, with $T_i = T_\Gamma$, $A_i = A_{h, \mu}$, $n = N - m_W$, $g = g_\mu$, and $e = e_\mu$. We now verify its hypotheses.

Hypothesis (H1) is \zcref{t:hist-bound} without local sources. Its hypotheses hold, since $N \asymp W^2$, $|E| \le E_{\rm out} \le 1/2$, $\eta = \eps/a_N \asymp W^{-2}$, and the FF block of the source is traceless. The factor $(1 + \eta^{-1})^{A'}$ in that theorem, where $A'$ denotes its exponent, is therefore polynomial in $W$.

For (H2), we set $g_{-m_W} = (\xi_\mu g_R) \otimes 1$, with the invariant cutoff used to define $g_\mu$, and $g_j = A_{h, \mu}^{m_W + j} g_{-m_W}$ for $-m_W < j \le n$. Then $g_0 = g_\mu$ exactly, the states of \zcref{l:asm-telescope} are the $g_j$ with $0 \le j \le n$, and
\[
 g_j = A_{h, \mu}^{m_W} \, g_{j - m_W} ,
 \qquad 0 \le j \le n .
\]
These states are families generated from $g_R$, since intermediate powers, invariant normal cutoffs, and partial pure heats are among the operations of \zcref{d:end-generated}. For $j \ge 0$ they are outputs of adapted steps, and hence holomorphic in the normal variables where $\psi_{R_k} \ne 0$. Let $p_0$ be the body weight of \zcref{l:end-raw-norms}. For $-m_W \le j < 0$, \zcref{l:end-raw-norms} and the constant Gaussian weights of \zcref{c:end-ramp} bound $\|g_j\|_{\mathcal U_2; p_0, -a}$ by a constant in the balanced signature and by $C_k W^{A_k}$ otherwise, uniformly on $\mathcal U_2$ by \zcref{l:end-real-family}. Applying \zcref{l:asm-prep-gain} with the body weight $p_0$ and $q = p' - p_0$, we obtain
\[
 \|g_j\|_{{\rm prep}, \mathcal U_2; p'} \le C W^{2(p' - p_0)} \|g_{j - m_W}\|_{\mathcal U_2; p_0, -a} ,
 \qquad 0 \le j \le n .
\]
For $j < m_W$, the right side is bounded by a power of $W$. For $j \ge m_W$, the margin $-a$ is weaker than the base norm, and the power bounds of \zcref{t:stab-main}, which are uniform on $\mathcal U_2$ by \zcref{l:end-real-family}, bound the base norm of $g_{j - m_W} = A_{h, \mu}^{j - m_W} g_0$ in the body weight $p_0$ by a constant times $\|g_0\|_{{\rm prep}, \mathcal U_2; p'}$. Hence (H2) holds for all $0 \le j \le n$.

For (H3), \zcref{c:end-residual} applies to every $g_j$ with $0 \le j < n$, since $\Gamma \in \mathcal U_0$ and $g_j$ has finite prepared norm by (H2). Its residual bound \eqref{e:end-residual-bound} implies (H3) with the rate $c = c_{\rm sh} r_1^2$. The continuation of the families to the canonical body coordinates is made inside \zcref{c:end-residual}, by \zcref{l:end-ward}. Only the right states are continued analytically; the left factors are evaluated on the real cycle at the original real sources.

Hypothesis (H4) is \eqref{e:asm-entrance} together with \zcref{l:asm-terminal}, which applies by (H2). Applying \zcref{l:asm-telescope} with $c = \min(c_{\rm sh} r_1^2, \gamma_k)$ in each signature and summing over $\mu$, we obtain
\[
 \Bigl| \mathcal Z_N(\Gamma) - \sum_{\mu = 0}^{2k} \mathcal B_{\rm ad}(g_{L, \mu}^{\rm cut}, A_{h, \mu}^{N - m_W} g_\mu) \Bigr|
 \le C (2k + 1) N W^{A_{\rm sh} + A} e^{-c W + o(W)} ,
\]
and the right side is $o(1)$ since $N \asymp W^2$. The bounds are uniform on compact parameter sets by \zcref{l:end-real-family}.
\end{proof}

\subsection{The limit of the adapted chain}

In the balanced signature, recall from \zcref{l:asm-time} that $N \delta_W L^{\rm tan}_h = - \mathsf G_{X_N(E), \Gamma}$, where $L^{\rm tan}_h = \tfrac12 L_{H, 0} - V_0$ is the tangent generator of one adapted step and $\mathsf G_{X, \Gamma}$ is written as in \eqref{e:asm-generator}. Thus $j$ steps of this balanced chain correspond to the macroscopic time $j/N$ of the semigroup $e^{-t \mathsf G_{X_N(E), \Gamma}}$.

\begin{proposition}\label{p:asm-adapted}
Uniformly on compact subsets of the set \eqref{e:asm-source-ball},
\begin{equation}\label{e:asm-adapted}
 \sum_{\mu = 0}^{2k} \mathcal B_{\rm ad}(g_{L, \mu}^{\rm cut}, A_{h, \mu}^{N - m_W} g_\mu)
 \longrightarrow \mathcal Z^{(k)}_{X, \eps}(\mathbf u, \mathbf b) .
\end{equation}
\end{proposition}

\begin{proof}
The terms with $\mu \ne k$ are $O(W^A e^{-c W})$, by \zcref{l:asm-unbalanced} and the polynomial bounds of \zcref{l:asm-terminal} and \zcref{l:end-raw-norms}. We consider the balanced term and drop the index $\mu = k$. Fix $0 < \theta < 1/4$ (the limit will not depend on $\theta$), and split the $N - m_W$ adapted steps into a right outer portion, a middle portion, and a left outer portion, of lengths $n_R = \lfloor \theta N \rfloor$, $n_M$, and $n_L = \lfloor \theta N \rfloor$, so that $n_M = (1 - 2\theta) N + O(W)$. We treat the left portion in the analytic transpose order, so that
\begin{equation}\label{e:asm-three-pieces}
 \mathcal B_{\rm ad}(g_L^{\rm cut}, A_h^{N - m_W} g)
 = \mathcal B_{\rm ad}\bigl( (A_h^{\rm tr})^{n_L} g_L^{\rm cut}, A_h^{n_M} A_h^{n_R} g \bigr) .
\end{equation}

We begin with the right state. Since $n_h > m_W$ for $W$ large, \zcref{l:asm-initial-layer}, applied with $\xi = \xi_k$, implies that
\[
 A_h^{n_h - m_W} g = A_h^{n_h} ((\xi_k g_R) \otimes 1) = \Omega_h \otimes 1 + o(1)
\]
in the base normal norm and a sufficiently negative body weight. Its tangent time $n_h/N$ tends to zero. A base-norm error suffices, since the power bounds of \zcref{t:stab-main} propagate base-norm errors.

Next, we use the product limit \zcref{t:cons-limit} (the Trotter--Kurtz theorem \cite{trotter1958approximation,kurtz1969extensions}, in the form of \zcref{l:cons-product}), whose hypotheses are the power bounds of \zcref{t:stab-main} and the consistency relation of \zcref{p:cons-consistency}. It implies that
\[
 \sup_{n \delta_W \le T} \bigl\| A_h^n \iota_h f - \iota_h e^{n \delta_W L^{\rm tan}_h} f \bigr\| \longrightarrow 0
\]
for all $T > 0$ and all $f$ in the base space, uniformly on compact parameter sets. Recall that $e^{j \delta_W L^{\rm tan}_h} = e^{-(j/N) \mathsf G_{X_N(E), \Gamma}}$, by \zcref{l:asm-time}. Since $X_N(E) \to X$, the generators $\mathsf G_{X_N(E), \Gamma}$ converge to $\mathsf G_{X, \Gamma}$ on the common core, and the parameter version \zcref{c:cons-product-param} of the product limit gives
\begin{equation}\label{e:asm-segment-limit}
 \sup_{0 \le j \le T N} \bigl\| A_h^j (\Omega_h \otimes f) - \Omega_h \otimes e^{-(j/N) \mathsf G_{X, \Gamma}} f \bigr\| \longrightarrow 0 .
\end{equation}
The tangent constant $1$ belongs to the base space once its negative body weight is strong enough.

We now combine the two steps. Using the power bounds once more to propagate the error of the initial layer, together with \eqref{e:asm-segment-limit} on the right outer portion and then on the middle portion, we find
\[
 A_h^{n_R} g = \Omega_h \otimes e^{-\theta \mathsf G_{X, \Gamma}} 1 + o(1) ,
 \qquad
 A_h^{n_M} A_h^{n_R} g = \Omega_h \otimes e^{-(1 - \theta) \mathsf G_{X, \Gamma}} 1 + o(1) ,
\]
in a negative body weight, where we used the semigroup property and $(n_M + n_R)/N \to 1 - \theta$. Since $n_R \ge \theta N/2$, \zcref{l:asm-weight-gain} bounds $A_h^{n_R} g$ and $A_h^{n_M} A_h^{n_R} g$ in all positive body weights, and interpolation between the weighted $L^2$ norms promotes both convergences to every body weight.

For the left state, we first replace $g_L^{\rm cut}$ by $g_L$. The two differ only where $|U| \ge r_1$. There the right state $A_h^{N - m_W} g$ is exponentially small, by the positive Gaussian margin of \zcref{p:end-coupled}, and this replacement changes the pairing by $O(e^{-c W r_1^2})$. We next reduce the transposed chain to the chain itself. By \eqref{e:asm-transpose},
\[
 (A_h^{\rm tr})^{n_L} g_L = T_h \, A_h^{n_L - 1} (s_\Gamma g_L) .
\]
The factor $g_L$ has the structure of $g_R$ that the initial layer uses, with a constant tangent part, and $s_\Gamma - 1 = O(\delta_W v)$. The argument for the right state, with \zcref{l:asm-initial-layer} for $g_L$, therefore shows that $A_h^{n_L - 1} (s_\Gamma g_L) = \Omega_h \otimes e^{-\theta \mathsf G_{X, \Gamma}} 1 + o(1)$ in a negative body weight. The final factor $T_h$ is bounded by \zcref{l:cons-short-heat}, and by \eqref{e:cons-kinetic} it changes $\Omega_h \otimes F$ only by $O(\tau_{\rm phys})$ for $F$ in the operator core of \zcref{p:sigma-regular}. Hence
\[
 (A_h^{\rm tr})^{n_L} g_L = \Omega_h \otimes e^{-\theta \mathsf G_{X, \Gamma}} 1 + o(1)
\]
in a negative body weight, and, by \zcref{l:asm-weight-gain} applied to $A_h^{n_L - 1}$, in every body weight.

In the balanced signature, \eqref{e:tube-pairing-factor} with $u = u' = \Omega_h$, which is even, factors the adapted pairing of two vectors $\Omega_h \otimes f$ and $\Omega_h \otimes f'$ into the normal pairing $\mathcal B_{\rm nor}(\Omega_h, \Omega_h)$ and $\int f f' \dd \nu$. In the tubular measure of \zcref{s:tube-gauge}, the tangent measure $\dd \nu$ is the invariant measure of $\mathcal M_k$ with the orientation of $\mathcal B_k$, so that $\int f f' \dd \nu = \mathcal B_k(f, f')$. By \eqref{e:asm-three-pieces}, the convergence just proved in opposite body weights, and \eqref{e:asm-normal-pairing}, we conclude that
\[
 \mathcal B_{\rm ad}(g_L^{\rm cut}, A_h^{N - m_W} g)
 \longrightarrow \mathcal B_{\rm nor}(\Omega_h, \Omega_h) \, \mathcal B_k\bigl( e^{-\theta \mathsf G_{X, \Gamma}} 1, e^{-(1 - \theta) \mathsf G_{X, \Gamma}} 1 \bigr)
 = \mathcal Z^{(k)}_{X, \eps}(\mathbf u, \mathbf b) ,
\]
where the last equality is \zcref{d:sigma-partition}, and the pairing is finite and independent of $\theta$ by \zcref{p:sigma-regular}(d). Since every estimate above holds uniformly on compact parameter sets, so does the convergence.
\end{proof}

\subsection{Normalization}\label{s:asm-calibration}

By \zcref{c:sigma-normalization}, we have $\mathcal Z^{(k)}_{X, \eps}(\mathbf 0, \eps \1) = 1$, and \zcref{p:asm-physical,p:asm-adapted}, applied at $\Gamma = \Gamma_0$, give
\begin{equation}\label{e:asm-baseline}
 \mathcal Z_N(\Gamma_0) \longrightarrow 1 .
\end{equation}
This agrees with the exact identity $\mathcal Z_N(\Gamma_0) = 1$ of \eqref{e:rep-normalization}. The agreement also shows that $\Phi_0$ preserves the orientation of the real tube near the balanced component, as stated before \zcref{l:asm-return}. To see this, suppose that $\Phi_0$ reversed it there. Then the proofs of \zcref{l:asm-return}, \zcref{p:asm-physical} and \zcref{p:asm-adapted} would apply with the balanced term multiplied by $-1$, while the unbalanced terms would still tend to zero, and we would obtain $\mathcal Z_N(\Gamma_0) \to -1$. The proof of \zcref{t:interface} uses only that the limit is nonzero. Indeed, the source ratio \eqref{e:asm-ratio}, and its versions with local sources in \zcref{s:asm-b}, are chain integrals divided by $\mathcal Z_N(\Gamma_0)$. A constant factor $\lambda \ne 0$ in the normalizations of the adapted chain would multiply the limits of the numerator and of $\mathcal Z_N(\Gamma_0)$ alike and would cancel in every ratio. Such a factor would not depend on the sources, since the orientations, the half-weight $w_0^{1/2}$, the gauge $\gamma_h$, and the half-density $\varpi$ are built from the source-free weight.

\begin{proof}[Proof of \zcref{t:interface}(a)]
By \zcref{p:asm-physical} and \zcref{p:asm-adapted}, we have $\mathcal Z_N(\Gamma) \to \mathcal Z^{(k)}_{X, \eps}(\mathbf u, \mathbf b)$, uniformly on compact subsets of the set \eqref{e:asm-source-ball}, and in particular \eqref{e:asm-baseline} holds. The source supermatrix $\Gamma$ is bounded on this set, and since
\[
 N \eta_0^2 = \frac{1}{N \rho(E)^2} \longrightarrow 0 ,
\]
the prefactor in \eqref{e:asm-ratio} tends to one uniformly. Inserting these limits into \eqref{e:asm-ratio}, we obtain
\[
 T_N^{(k)}(\mathbf u, \mathbf b) \longrightarrow \mathcal Z^{(k)}_{X, \eps}(\mathbf u, \mathbf b) ,
\]
uniformly on compact subsets of the set \eqref{e:asm-source-ball}, for $|E| \le E_{\rm out}$. This is part (a), with the radius $r_{k, \eps}$ of \eqref{e:asm-source-ball}.
\end{proof}

\section{Local sources: proof of part (b)}\label{s:asm-b}

We now add finitely many local sources to the chain. Let $m \ge 1$, $\delta \in (0, 1/2)$, sites $i_1 < \dots < i_m$ with $\delta \le i_a/N \le 1 - \delta$, local sources $\mathbf Y = (Y_1, \dots, Y_m)$ and multi-indices $\alpha = (\alpha_1, \dots, \alpha_m)$ be as in \zcref{t:interface}(b). We call the sites $i_a$ the marks. We label the sites so that the right block of \eqref{e:asm-one-sided} consists of the sites $N - m_W + 1, \dots, N$, and the $j$-th step after it carries the onsite weight of the site $N - m_W + 1 - j$.

Recall from \zcref{s:iface-theorem} that the local source function of \zcref{d:iface-local} is the function $T_N^{(k)}(\Gamma; \mathbf Y)$ of \zcref{l:rep-dictionary}, in which the local sources are added to $E + \iu \eta_0 \Gamma$. By \eqref{e:rep-insertion}, the local source $Y_a$ multiplies the onsite weight at the site $i_a$ by
\[
 \Sdet\bigl( \Id + (E - S)^{-1} Y_a \bigr)^{-1} ,
\]
where $S$ is the chain variable at that site. We define the complete local jet at the mark $i_a$ and the differentiated chain integral by
\begin{equation}\label{e:asm-jet}
\begin{gathered}
 w^{(\alpha_a)}_\Gamma = \partial_{Y_a}^{\alpha_a} w_{\Gamma, Y_a} \big|_{Y_a = 0} = \partial_{Y_a}^{\alpha_a} \bigl( w_\Gamma \Sdet(\Id + (E - S)^{-1} Y_a)^{-1} \bigr) \big|_{Y_a = 0} , \\
 \mathcal Z_N(\Gamma; \alpha) = \mathcal Z_N\Bigl( \Gamma; \prod_{a = 1}^m \frac{w^{(\alpha_a)}_\Gamma(S_{i_a})}{w_\Gamma(S_{i_a})} \Bigr) ,
\end{gathered}
\end{equation}
in the notation \eqref{e:rep-partition}. In words, $\mathcal Z_N(\Gamma; \alpha)$ is the chain integral with the jets $w^{(\alpha_a)}_\Gamma$ in place of the onsite weights at the marks, and the jet $w^{(\alpha_a)}_\Gamma$ contains all the derivatives at the site $i_a$. By \eqref{e:rep-exact-marks} and \eqref{e:rep-normalization}, we have
\begin{equation}\label{e:asm-local-ratio}
 \partial_{\mathbf Y}^\alpha T_N^{(k)}(\mathbf u, \mathbf b; \mathbf Y) \big|_{\mathbf Y = 0}
 = e^{N \eta_0^2 \Str(\Gamma^2)/2} \, \frac{\mathcal Z_N(\Gamma; \alpha)}{\mathcal Z_N(\Gamma_0)} .
\end{equation}

We obtain the orbit value of a jet from the expansion of $(E - S)^{-1}$ on the tube. Recall from \eqref{e:tube-map} the tubular coordinates $S = T(x)(R_* + U) T(x)^{-1}$, where $R_* = \kappa_E \Id - \iu s_E \Sigma$, and set $Q = T(x) \Sigma T(x)^{-1}$, so that $\kappa_E \Id - \iu s_E Q$ runs over the saddle manifold as $x$ varies. Recall also the orbit resolvent $\mathcal G(Q) = -\kappa_E \Id + \iu s_E Q$ of \eqref{e:iface-orbit-resolvent} and the orbit multipliers $\mathfrak j^{(\alpha_a)}$ of \eqref{e:iface-multiplier}.

\begin{proposition}\label{p:asm-jets}
Let $k$, $\eps$, and the local sources be as above.
\begin{enumerate}[label=(\alph*)]
\item On a fixed root-separated tube, there exist $C$ and $M_0$ such that
\begin{equation}\label{e:asm-projection}
 (E - S)^{-1} = -\mathcal G(Q) + \mathcal E_h(S) ,
 \qquad
 \|v^{-1} \mathcal E_h\|_{\rm coeff} \le C h \langle Z \rangle^{M_0} ,
\end{equation}
as a multiplier from a space with finitely many stronger normal moments and body weights to the required space. Consequently, the adapted jet $w^{(\alpha_a)}_{\Gamma, {\rm ad}}/w_{\Gamma, {\rm ad}}$ and the orbit multiplier $\mathfrak j^{(\alpha_a)}$ differ by $O(h v^{d_a} \langle Z \rangle^{M_a})$ between such spaces, where $d_a = |\alpha_a|$.
\item In each signature, the chain with the jets satisfies the hypotheses (H1)--(H4) of \zcref{l:asm-telescope}, and
\[
 \mathcal Z_N(\Gamma; \alpha) = \mathcal B_{\rm ad}\bigl( g_L^{\rm cut}, A_{N - m_W} \cdots A_1 g \bigr) + o(1) ,
\]
where the right side is the term of the balanced signature, $g$ is its reference endpoint from \eqref{e:asm-entrance}, and $A_j$ is the adapted step of the $j$-th step after the right block, with the adapted jet at the marks.
\item As $N \to \infty$ with $i_a/N \to x_a$, the adapted pairing in (b) converges to
\[
 \mathcal B_k \bigl( 1, \, e^{-x_1 \mathsf G_{X, \Gamma}} \mathfrak j^{(\alpha_1)} e^{-(x_2 - x_1) \mathsf G_{X, \Gamma}} \mathfrak j^{(\alpha_2)} \cdots \mathfrak j^{(\alpha_m)} e^{-(1 - x_m) \mathsf G_{X, \Gamma}} 1 \bigr) ,
\]
uniformly on compact parameter sets. This holds also when some of the differences $x_{a + 1} - x_a$ vanish.
\end{enumerate}
\end{proposition}

We prove the three parts in turn. The order of the two replacements matters. The physical comparison in (b) retains the exact jets, and the algebraic $O(h)$ error of (a) is used only afterward, inside the stable adapted chain. In this way an algebraic error is never paired with a physical partial chain, whose norm is only $e^{o(W)}$.

\begin{proof}[Proof of \zcref{p:asm-jets}(a)]
Recall that $S$ is the shifted chain variable of \zcref{s:rep}. In particular, the inverse $(E - S)^{-1}$ contains no $\eta$. We first compute it on the saddle manifold. Using $E = 2 \kappa_E$, $\Sigma^2 = \Id$, and $\kappa_E^2 + s_E^2 = 1$, we find
\[
 (E - R_*)(\kappa_E \Id - \iu s_E \Sigma)
 = (\kappa_E \Id + \iu s_E \Sigma)(\kappa_E \Id - \iu s_E \Sigma)
 = (\kappa_E^2 + s_E^2) \Id = \Id ,
\]
so that $(E - R_*)^{-1} = -\mathcal G(\Sigma)$. Conjugation by $T(x)$ gives the leading term $-\mathcal G(Q)$ in \eqref{e:asm-projection}.

We now bound the remainder. We expand the uniformly invertible matrix $E - R_* - U$ on a smaller root-separated tube. Every term of the difference $(E - R_* - U)^{-1} - (E - R_*)^{-1}$ contains $U = hZ$, and the finite nilpotent part of the inverse retains the full normal and tangent exterior algebra.

Conjugation by the odd part of $T(x)$ is bounded in the degree metric, conjugation by the BB part of $T(x)$ is bounded by $C v$, and the FF part of $T(x)$ is unitary. The normal Gaussian margin bounds $\|\langle Z \rangle^{M_0} f\|$ uniformly on the prepared families, and only normal multiplication moments are needed. We conclude that \eqref{e:asm-projection} holds.

The jet $w^{(\alpha_a)}_{\Gamma, {\rm ad}}/w_{\Gamma, {\rm ad}}$ is the derivative $\partial_{Y_a}^{\alpha_a} \Sdet(\Id + (E - S)^{-1} Y_a)^{-1}|_{Y_a = 0}$, a polynomial of degree $d_a$ in the entries of $(E - S)^{-1}$ formed before this expansion, so that the terms that couple its several derivatives are retained. Its orbit value is
\[
 \partial_{Y_a}^{\alpha_a} \Sdet\bigl( \Id - \mathcal G(Q) Y_a \bigr)^{-1} \big|_{Y_a = 0} = \mathfrak j^{(\alpha_a)}(Q) ,
\]
by \eqref{e:iface-multiplier}. The bound on the difference follows from \eqref{e:asm-projection} and the product rule.
\end{proof}

\subsection{The chain with jets}\label{s:asm-post-mark}

We now prove \zcref{p:asm-jets}(b). Recall that the physical comparison retains the exact jets. At the mark $i_a$ we set $T_{i_a} = M_{w^{(\alpha_a)}_\Gamma} K_{\tau_{\rm phys}}$, and the pullback and the gauge give an adapted step $A_{i_a} = M_{w^{(\alpha_a)}_{\Gamma, {\rm ad}}} K_{\rm ad}$ such that $M_{w^{(\alpha_a)}_\Gamma} \Can_{\rm phys} = \Can_{\rm phys} M_{w^{(\alpha_a)}_{\Gamma, {\rm ad}}}$. Since the similarity of the normal metric is conjugated into $w^{(\alpha_a)}_{\Gamma, {\rm ad}}$, a step at a mark has the same heat residual $\mathcal R$ as in \eqref{e:asm-residual}, and the jet becomes part of the left factor $F_j$ in the proof of \zcref{l:asm-telescope}. Hypothesis (H1) is \zcref{t:hist-bound} with the given local derivatives, and (H4) is verified as in the proof of \zcref{p:asm-physical}. It remains to verify (H2) and (H3) for the states of the adapted chain with the jets.

The block estimates of \zcref{s:end} hold for blocks that contain jets, with the changes stated in \eqref{e:end-jet-constant}, and every state of the chain with jets has finite prepared norm \eqref{e:end-prep-norm}, as in the chain without marks, whatever the distance between the marks. We define the adapted jet ratio at the mark $i_a$ by
\begin{equation}\label{e:asm-jet-ratio}
 J_{\alpha_a} = \frac{w^{(\alpha_a)}_{\Gamma, {\rm ad}}}{w_{\Gamma, {\rm ad}}} = \partial_{Y_a}^{\alpha_a} \Sdet\bigl( \Id + (E - S)^{-1} Y_a \bigr)^{-1} \big|_{Y_a = 0} .
\end{equation}
It does not depend on $\Gamma$, and in the raw realization the step at the mark is the jet step $S^{(\alpha_a)}$ of \eqref{e:end-jet-step}. Recall that $d_a = |\alpha_a|$, and let $d = d_1 + \dots + d_m$ denote the total order. By \zcref{l:end-kick}, we have $|J_{\alpha_a}|_1 \le C_k v^{d_a}$ at the complex points of the tube, with no growth in $\langle Z \rangle$.

\begin{lemma}\label{l:asm-jet-block}
Let $p \in \R$, and let $B$ be the product of $m_W$ consecutive adapted steps of the chain with jets, in one signature, some of which may be steps at marks.
\begin{enumerate}[label=(\alph*)]
\item\label{i:asm-jet-block-a} The bounds of \zcref{c:end-ramp}, \eqref{e:end-normal-block}, and \eqref{e:end-prep-block} hold for $B$ in place of $A_h^{m_W}$, with the same universal constants $a$, $C_n$, and $C_0$, with an additional factor $C_k^m$, and with the body weight of the input raised by $d$. In particular, $B$ maps a family with the Gaussian margin $-a$ to a family with the Gaussian margin $a$, and for every family $g$ generated from the endpoint,
\begin{equation}\label{e:asm-jet-block}
 \|B g\|_{{\rm prep}, \mathcal U_2; p} \le C_k^{1 + m} \|g\|_{\mathcal U_2; p + d, -a} .
\end{equation}
\item\label{i:asm-jet-block-b} For all $q \ge 0$, the bound \eqref{e:asm-prep-gain} holds for $B$ in place of $A_h^{m_W}$, with an additional factor $C_k^m$ and with the body weight of the input raised by $d$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the raw realization of $B$, the steps at the marks are the jet steps $S^{(\alpha_a)}$ of \eqref{e:end-jet-step}, and there are at most $m$ of them. Therefore \eqref{e:end-jet-constant} bounds $B$ with the exponent of \eqref{e:end-energy}, up to a factor $C_k^m$, and with the body weight of the input raised by the total degree of these jet steps. Since $v \ge 1$, we may raise it by $d$ instead. The proofs of \zcref{c:end-ramp} and \zcref{p:end-coupled} use the steps only through \eqref{e:end-energy}, the similarity \eqref{e:end-similarity}, and the conversion \eqref{e:end-conversion}, and their universal constants $a$, $C_n$, and $C_0$ are those of \eqref{e:end-energy}. For \eqref{e:end-normal-block} and \eqref{e:end-prep-block}, this is the last assertion of \zcref{p:end-coupled}, in the graph norm \eqref{e:end-gauge-graph-norm}, as stated after \eqref{e:end-prep-block}. This proves \ref{i:asm-jet-block-a}.

For \ref{i:asm-jet-block-b}, the last step of $B$ has the multiplier $s_\Gamma$ on the left, also when it is a step at a mark, whose onsite factor is $s_\Gamma w_0 J_{\alpha_a}$. The proof of \zcref{l:asm-prep-gain} therefore applies, with \ref{i:asm-jet-block-a} in place of \eqref{e:end-prep-block}.
\end{proof}

Let $g_j$, $0 \le j \le n$, be the states of \zcref{l:asm-telescope} for the chain with jets, so that $g_0 = g_\mu$ is the image of $(\xi_\mu g_R) \otimes 1$ under the $m_W$ adapted steps of the right block, and set $g_{-m_W} = (\xi_\mu g_R) \otimes 1$ and $g_j = A_h^{m_W + j} g_{-m_W}$ for $-m_W < j < 0$, as in the proof of \zcref{p:asm-physical}. Then, for all $0 \le j \le n$,
\begin{equation}\label{e:asm-every-block}
 g_j = A_j A_{j - 1} \cdots A_{j - m_W + 1} \, g_{j - m_W} ,
\end{equation}
where $A_i$ for $i \le 0$ are the steps of the right block. Some of the $m_W$ steps in \eqref{e:asm-every-block} may be steps at marks. The right block contains no mark, since the marks are interior; in part (c) we place it at the endpoint farther from the mark.

\begin{proof}[Proof of \zcref{p:asm-jets}(b)]
It remains to verify (H2) and (H3). Every $g_j$ with $0 \le j \le n$ is a family generated from $g_R$, since \zcref{d:end-generated} includes complete local jets, and it is the output of an adapted step, hence holomorphic in the normal variables where $\psi_{R_k} \ne 0$. Let $p_0$ be the body weight of \zcref{l:end-raw-norms}. By \eqref{e:asm-every-block} and \zcref{l:asm-jet-block}\ref{i:asm-jet-block-b}, applied with the body weight $p_0 - d$ and $q = p' - p_0 + d$, we have
\[
 \|g_j\|_{{\rm prep}, \mathcal U_2; p'} \le C \, C_k^{1 + m} W^{2(p' - p_0 + d)} \|g_{j - m_W}\|_{\mathcal U_2; p_0, -a} ,
 \qquad 0 \le j \le n ,
\]
uniformly on $\mathcal U_2$ by \zcref{l:end-real-family}. For $j < m_W$, the input $g_{j - m_W} = A_h^j g_{-m_W}$ carries no jet, since the right block contains no mark, and \zcref{l:end-raw-norms} and the constant Gaussian weights of \zcref{c:end-ramp} bound its norm on the right by a power of $W$. For $j \ge m_W$, the margin $-a$ is weaker than the base norm. The adapted legs are bounded in every body weight by \zcref{t:stab-main}, and each jet maps $\mathcal H^{\rm tube}_{q + d_a}$ to $\mathcal H^{\rm tube}_q$ with norm at most $C_k$, by \zcref{l:end-kick}. Hence the base norm of $g_{j - m_W}$ in the body weight $p_0$ is at most $C \, C_k^m$ times that of $g_0$ in the body weight $p_0 + d$. This is at most $\|g_0\|_{{\rm prep}, \mathcal U_2; p_0 + d}$, which \zcref{l:asm-prep-gain} bounds by a power of $W$. This proves (H2).

For (H3), \zcref{c:end-residual} applies to every $g_j$ with $0 \le j < n$, since $\Gamma \in \mathcal U_0$ and $g_j$ has finite prepared norm by (H2). Its residual bound \eqref{e:end-residual-bound}, with the same shell gain $c_{\rm sh}$ and the original conditions \eqref{e:end-Egeom}, implies (H3) with the rate $c_{\rm sh} r_1^2$, for all states, including those immediately after a mark and those between marks that are fewer than $m_W$ steps apart. The constants depend on the number $m$ of marks and on the orders $d_a$ only through the factor $C_k^{1 + m}$, the exponent $A_{\rm sh}$, and the body weights.

We now apply \zcref{l:asm-telescope} in each signature. By \zcref{t:hist-bound} with local derivatives, the bound $e^{o(W)}$ of (H1) takes the form $W^{A'} (1 + \eta^{-1})^{A'} e^{\mathcal E_W(\eta)}$, where $A'$ denotes the exponent of that theorem. Then \eqref{e:asm-telescope} bounds the total replacement error by $C N W^{A_{\rm sh} + A} e^{-\gamma W + o(W)} = o(1)$, with $\gamma = \min(c_{\rm sh} r_1^2, \gamma_k)$. The unbalanced signatures are $O(W^A e^{-c W})$ by \zcref{l:asm-unbalanced}, since the leg before the first mark has length at least $\delta N/2$.
\end{proof}

The same argument bounds the Gaussian moments of the states at macroscopic times independently of $W$. We will use this in the proof of \zcref{p:asm-jets}(c).

\begin{lemma}\label{l:asm-incoming}
Let $g_j$, $0 \le j \le N - m_W$, be the states of the chain with jets in the balanced signature, and let $\delta' > 0$ and $p \in \R$. There exists $C_{p, a, \delta'}$, which does not depend on $W$ and depends on the marks only through their number $m$ and the orders $d_a$, such that
\begin{equation}\label{e:asm-incoming}
 \sup_{\delta' N \le j \le N - m_W} \bigl\| e^{a |Z|^2} g_j \bigr\|_{\mathcal H^{\rm tube}_p} \le C_{p, a, \delta'} .
\end{equation}
The same bound holds for the states of the chain with jets in the analytic transpose order.
\end{lemma}

\begin{proof}
Let $W$ be so large that $m_W \le \delta' N/2$, and let $\delta' N \le j \le N - m_W$. By \eqref{e:asm-every-block} and \zcref{l:asm-jet-block}\ref{i:asm-jet-block-a}, and since $e^{-a|Z|^2} \le 1$, we have
\[
 \bigl\| e^{a|Z|^2} g_j \bigr\|_{\mathcal H^{\rm tube}_p}
 \le C_k^{1 + m} \bigl\| e^{-a|Z|^2} g_{j - m_W} \bigr\|_{\mathcal H^{\rm tube}_{p + d}}
 \le C_k^{1 + m} \|g_{j - m_W}\|_{\mathcal H^{\rm tube}_{p + d}} ,
\]
with $j - m_W \ge \delta' N/2$. It suffices to bound the base norms $\|g_i\|_{\mathcal H^{\rm tube}_{p + d}}$ for $i \ge \delta' N/2$ independently of $W$.

Let $p_0$ be the body weight of \zcref{l:end-raw-norms}. In the balanced signature, \zcref{l:end-raw-norms} and \zcref{c:end-ramp}, combined as in the proof of \zcref{c:end-margin}, bound $\|e^{a|Z|^2} g_0\|_{\mathcal H^{\rm tube}_{p_0}}$ independently of $W$, and the power bounds of \zcref{t:stab-main} keep the base norm of $A_h^i g_0$ in $\mathcal H^{\rm tube}_{p_0}$ bounded for $i \le N$. The leg before the first mark has length $n_0 \ge \delta N/2$. For $\min(\delta, \delta') N/2 \le n \le N$, we have $n \delta_W \ge c$ for some $c > 0$, since $N \asymp W^2$, and \zcref{l:asm-weight-gain} bounds $A_h^n$ from $\mathcal H^{\rm tube}_{p_0}$ to $\mathcal H^{\rm tube}_{p + 2d}$ independently of $W$. This bounds $\|g_i\|_{\mathcal H^{\rm tube}_{p + 2d}}$ for $\delta' N/2 \le i \le n_0$. After the first mark, the jets map $\mathcal H^{\rm tube}_{q + d_a}$ to $\mathcal H^{\rm tube}_q$ with norm at most $C_k$, by the bound on $|J_{\alpha_a}|_1$, and the adapted legs between them are bounded in every fixed body weight by \zcref{t:stab-main}. The total loss of body weight is at most $d$, which bounds $\|g_i\|_{\mathcal H^{\rm tube}_{p + d}}$ for $i > n_0$.

For the analytic transpose order, recall that the multipliers commute and that $T_h$ is symmetric for $\mathcal B_{\rm ad}$. As in \eqref{e:asm-transpose}, the transposed chain with jets started from $g_L$ is therefore the chain with the jets in the reversed order, started from $s_\Gamma g_L$ and followed by one step $T_h$. The same argument applies, with \zcref{l:end-raw-norms} for $g_L$ and \zcref{l:cons-short-heat} for $T_h$.
\end{proof}

\begin{proof}[Proof of \zcref{p:asm-jets}(c)]
We work with the balanced pairing in (b). Recall that we use \eqref{e:asm-projection} only after the exact physical replacement of (b), inside the stable adapted chain. \zcref[S]{l:asm-incoming} supplies all the stronger body weights and normal moments with $O(1)$ norms for the finitely many $O(h)$ errors of \zcref{p:asm-jets}(a). Observe that the orbit multiplier $\mathfrak j^{(\alpha_a)}$ acts as the identity on the normal factor, so that it preserves $\Omega_h$.

The terms that a jet creates in the normal complement of $\Omega_h$ have real Hilbert norm $O(h)$, and they remain $O(h)$ under the power bounds of \zcref{t:stab-main}. We may therefore replace each jet by its orbit multiplier with an error $o(1)$.

It remains to identify the limit of the adapted chain with the orbit multipliers inserted. After the right initial layer, the state has the form $\Omega_h \otimes 1 + o(1)$ in the base norm, by \zcref{l:asm-initial-layer} with $\xi = \xi_k$. On a segment between two marks, \eqref{e:asm-segment-limit} holds, and we extend it to the inputs produced by the preceding segments. Suppose that $f_N \to f$ in a weighted base space. The power bounds imply that
\[
 \bigl\| A_h^j (\Omega_h \otimes f_N) - \Omega_h \otimes e^{-(j/N) \mathsf G_{X, \Gamma}} f \bigr\|
 \le C \|f_N - f\| + \bigl\| A_h^j (\Omega_h \otimes f) - \Omega_h \otimes e^{-(j/N) \mathsf G_{X, \Gamma}} f \bigr\| ,
\]
and both terms tend to zero uniformly for $j \le T N$.

An orbit multiplier of degree $d_a$ is bounded from $\mathcal H^{\rm tube}_{q + d_a}$ to $\mathcal H^{\rm tube}_q$, and there are finitely many marks. We start from convergence in a sufficiently strong body weight, which the leg before the first mark supplies by \zcref{l:asm-weight-gain}, and we lose $d_a$ weights at the mark $i_a$. A segment of length $o(N)$, including length one, acts as the identity in the limit, since $e^{-t \mathsf G_{X, \Gamma}} f \to f$ as $t \downarrow 0$.

Distinct sites remain separate jets, even when they are adjacent, while the complete jet at one site also contains the terms that couple its several derivatives, such as the term $\mathcal G^{\mathrm{BB}}_{\mathrm{RA}} \mathcal G^{\mathrm{BB}}_{\mathrm{AR}}$ of \zcref{r:iface-onsite}. Pairing with the left state as in the proof of \zcref{p:asm-adapted}, and using \eqref{e:asm-normal-pairing} and the symmetry of $e^{-t \mathsf G_{X, \Gamma}}$ for $\mathcal B_k$, we obtain the limit stated in \zcref{p:asm-jets}(c).
\end{proof}

\begin{proof}[Proof of \zcref{t:interface}(b)]
By \zcref{p:asm-jets}(b) and (c), the numerator $\mathcal Z_N(\Gamma; \alpha)$ converges to the pairing of semigroups and multipliers in \zcref{p:asm-jets}(c). The denominator converges to one by \eqref{e:asm-baseline}, and the prefactor tends to one, as in the proof of part (a). Inserting these limits into \eqref{e:asm-local-ratio}, we obtain \eqref{e:iface-jets} for $|E| \le E_{\rm out}$, uniformly for $(\mathbf u, \mathbf b)$ in compact subsets of \eqref{e:asm-source-ball}.
\end{proof}

\section{All-site moments: proof of part (c)}\label{s:asm-c}

We now bound the moments of the diagonal resolvent entries at all sites, including the sites near the endpoints of the chain. There is a single complete jet, at a site $i$ that may be anywhere in $\{1, \dots, N\}$, and the argument uses only the boundedness of the adapted pairing, not its limit.

\begin{proof}[Proof of \zcref{t:interface}(c)]
We first take $u = 0$ and $|E| \le E_{\rm out}$, and we fix $p \ge 1$. We take $k = 1$, $\mathbf u = 0$, and $\mathbf b = \eps$, so that $Z_{\rm F} = Z_{\rm B}$ in \zcref{d:iface-local}, and the local source $Y = \diag(Y^{\rm B} \mid 0)$ at the site $i$, with $Y^{\rm B} = \diag(y, y')$. Using
\[
 \det(z - H + y e_i e_i^*) = \det(z - H) \bigl( 1 - y G_{ii}(z) \bigr) ,
 \qquad
 G_{ii}(\bar z) = \overline{G_{ii}(z)} ,
\]
we obtain
\begin{equation}\label{e:asm-moment-identity}
\begin{aligned}
 \partial_y^p \partial_{y'}^p T_N^{(1)}(0, \eps; Y) \big|_{y = y' = 0}
 &= \partial_y^p \partial_{y'}^p \E \bigl[ (1 - y G_{ii}(z^{\rm B}_+))^{-1} (1 - y' G_{ii}(z^{\rm B}_-))^{-1} \bigr] \big|_{y = y' = 0} \\
 &= (p!)^2 \, \E |G_{ii}(E + \iu \eta)|^{2p} .
\end{aligned}
\end{equation}

We now bound the left side of \eqref{e:asm-moment-identity}. By the reflection $i \mapsto N + 1 - i$ of the chain, we may assume that $i \le (N + 1)/2$, and we write the chain in the one-sided form \eqref{e:asm-one-sided} with its right block at the farther endpoint. The leg from the right block to the site $i$ then carries no local source. Its length is at least $(N - 1)/2 - m_W$. By \zcref{l:end-real-family}, the signed preparation, the BB damping on this leg of macroscopic length and one final block of $m_W$ steps put the state arriving at $i$ in all prescribed positive body weights with a positive Gaussian margin, with an $O(1)$ norm, uniformly on $\mathcal U_2$. After this leg, the unbalanced signatures are $O(W^A e^{-c W})$, by \zcref{l:asm-unbalanced}.

The complete jet of \eqref{e:asm-moment-identity} has the multiplier bound $|J_\alpha|_1 \le C_p v^{2p}$ of \zcref{l:end-kick}, and the incoming state supplies these body weights. After the jet, adapted propagation over an arbitrary number of steps has bounded base norms, by \zcref{t:stab-main}. Every state after the jet, including the state immediately after it, is the image of the $m_W$ adapted steps that precede it, one of which may be the jet step, as in \eqref{e:asm-every-block}. \zcref[S]{l:asm-jet-block} therefore implies that it has the positive Gaussian margin $a$, with a norm bounded independently of $W$.

By \zcref{p:asm-jets}(b), with (H1)--(H4) verified as there for this single jet, the differentiated chain integral differs from $\mathcal B_{\rm ad}(g_L^{\rm cut}, g_{\rm out})$ by $o(1)$, where $g_{\rm out}$ denotes the adapted state after the last step. \zcref[S]{l:asm-terminal} implies that
\[
 |\mathcal B_{\rm ad}(g_L^{\rm cut}, g_{\rm out})| \le C \|g_{\rm out}\|_{\mathcal U_2; \bar p, a} \le C' ,
\]
where $\bar p$ denotes the body weight of \zcref{l:asm-terminal}, since $p$ is the order of the moment here.
For $i = 1$ there is no step after the jet, and the left factor of the last residual term in the proof of \zcref{l:asm-telescope} is the jet times the constant function. This is a partial chain of length one with a local derivative, which \zcref{t:hist-bound} covers.

By \eqref{e:asm-local-ratio}, the left side of \eqref{e:asm-moment-identity} is the differentiated chain integral divided by $\mathcal Z_N(\Gamma_0)$, at $\Gamma = \Gamma_0$, where the prefactor is one. Since $\mathcal Z_N(\Gamma_0) \to 1$ by \eqref{e:asm-baseline}, we conclude that $(p!)^2 \E |G_{ii}(E + \iu \eta)|^{2p} = O(1)$, uniformly in $i$. This is part (c) for $u = 0$, for all $|E| \le E_{\rm out}$.

The bound is uniform in the critical regime of \zcref{d:intro-critical}, with $E_{\rm out}$ in place of $E_*$. Fix $0 < X_- \le X_+ < \infty$ and $\eps$ in a compact subset of $(0, \infty)$. If the bound failed uniformly over all $(N, W, E)$ with $|E| \le E_{\rm out}$ and $X_- \le X_N(E) \le X_+$, there would be sequences of such parameters, of dampings, and of sites $i$ along which the left side of \eqref{e:asm-moment-identity} tends to infinity. Along a subsequence, $X_N(E)$ and $\eps$ converge, and $N \asymp W^2$. The argument above applies along this subsequence, with the energy depending on $N$ as \zcref{t:interface} allows, and shows that the left side stays bounded, which is a contradiction.

Now let $u_0 > 0$ be the bound on $|u|$ in \zcref{t:interface}(c), let $|u| \le u_0$ and $|E| \le E_*$, and let $E'$ and $\eps'$ be as in \eqref{e:asm-recenter}. By \zcref{l:asm-recenter}, we have
\[
 G_{ii}\bigl( E + (u + \iu \eps)/a_N(E) \bigr) = G_{ii}\bigl( E' + \iu \eps'/a_N(E') \bigr) ,
\]
and for $N \ge N_0$ we have $|E'| \le E_{\rm out}$, while $\eps'$ and $X_N(E')$ lie in slightly larger compact ranges, by \eqref{e:asm-recenter-bounds}. The case $u = 0$ at the energy $E'$ with the damping $\eps'$, which holds uniformly over these ranges, therefore implies \eqref{e:iface-allsite}, uniformly in the critical regime.
\end{proof}

\section{One-point normalization: proof of part (d)}\label{s:asm-d}

The last part of \zcref{t:interface} identifies the mean of the diagonal resolvent. It is the case of one site and one first derivative of part (b), evaluated by the localization lemma \zcref{l:sigma-localization}.

\begin{proof}[Proof of \zcref{t:interface}(d)]
We first take $u = 0$ and $|E| \le E_{\rm out}$. We take $k = 1$, $\mathbf u = 0$, and $\mathbf b = \eps$, and the local source $Y = \diag(0 \mid t E_{\rm RR})$ at the site $i$, where $E_{\rm RR}$ is the matrix unit of the retarded flavor. By \eqref{e:iface-examples}, we have
\[
 -\partial_t T_N^{(1)}(0, \eps; Y) \big|_{t = 0} = \E G_{ii}(E + \iu \eta) .
\]
The supermatrix $\Id - \mathcal G Y$ is block upper triangular with FF block $\Id - t \mathcal G^{\rm FF} E_{\rm RR}$, so that $\Sdet(\Id - \mathcal G Y)^{-1} = \det(\Id - t \mathcal G^{\rm FF} E_{\rm RR})$, and the corresponding orbit multiplier satisfies
\[
 -\partial_t \Sdet\bigl( \Id - \mathcal G(Q) Y \bigr)^{-1} \big|_{t = 0} = \mathcal G(Q)^{\rm FF}_{\rm RR} = -\kappa_E + \iu s_E Q^{\rm FF}_{\rm RR} .
\]
Let $i/N \to x \in [\delta, 1 - \delta]$, and write $\mathsf G = \mathsf G_{X, \Gamma_0}$ at rank one. By part (b) with $m = 1$, applied to $-\partial_t$, we have
\[
 \E G_{ii}(E + \iu \eta)
 = -\kappa_E \, \mathcal B_1\bigl( 1, e^{-\mathsf G} 1 \bigr)
 + \iu s_E \, \mathcal B_1\bigl( 1, e^{-x \mathsf G} Q^{\rm FF}_{\rm RR} e^{-(1 - x) \mathsf G} 1 \bigr) + o(1) .
\]
By \zcref{c:sigma-normalization} for the first pairing, and by the symmetry of $e^{-x \mathsf G}$ for $\mathcal B_1$ in \zcref{p:sigma-regular}(c) for the second, we have
\[
\begin{gathered}
 \mathcal B_1\bigl( 1, e^{-\mathsf G} 1 \bigr) = \mathcal Z^{(1)}_{X, \eps}(0, \eps) = 1 , \\
 \mathcal B_1\bigl( 1, e^{-x \mathsf G} Q^{\rm FF}_{\rm RR} e^{-(1 - x) \mathsf G} 1 \bigr) = \mathcal B_1\bigl( e^{-x \mathsf G} 1, Q^{\rm FF}_{\rm RR} e^{-(1 - x) \mathsf G} 1 \bigr) .
\end{gathered}
\]

We now evaluate the second pairing by localization. The two factors $e^{-x \mathsf G} 1$ and $e^{-(1 - x) \mathsf G} 1$ are invariant under $\mathfrak k$, by \zcref{c:sigma-normalization}, and $Q_{\rm RR}$ is advanced-invariant, by \eqref{e:sigma-action}. The integrand $(e^{-x \mathsf G} 1) \, Q^{\rm FF}_{\rm RR} \, (e^{-(1 - x) \mathsf G} 1)$ is therefore invariant under $\mathfrak k_{\rm A}$, hence $\mathfrak q_{\rm A}$-closed by \zcref{l:sigma-supercharge}, and its coefficients are polynomially integrable by \zcref{p:sigma-regular}. By \zcref{l:sigma-localization}, its integral is the value of its body at $Q = \Lambda$, where $Q^{\rm FF}_{\rm RR} = 1$. The two factors also have the body value one at $\Lambda$. Indeed, for $t \in \{x, 1 - x\}$, the superfunction $e^{-t \mathsf G} 1$ is invariant under $\mathfrak k$, hence $\mathfrak q_{\rm A}$-closed, and has polynomially integrable coefficients, by the same results. \zcref[S]{l:sigma-localization}, applied with $A = e^{-t \mathsf G} 1$, and \zcref{c:sigma-normalization}, applied with $z = 2 \pi \eps$ and $T = t$, since $\mathsf G = \mathsf G_{X, 2 \pi \eps}$, therefore give
\[
 \bigl( e^{-t \mathsf G} 1 \bigr)_\emptyset(\Lambda) = \int e^{-t \mathsf G} 1 = 1 .
\]
Therefore the second pairing is one, and
\[
 \E G_{ii}(E + \iu \eta) - (-\kappa_E + \iu s_E) \longrightarrow 0 .
\]

This convergence is uniform for $\delta \le i/N \le 1 - \delta$, for $\eps$ in compact subsets of $(0, \infty)$, and over all $(N, W, E)$ with $|E| \le E_{\rm out}$ and $X_- \le X_N(E) \le X_+$, for every $0 < X_- \le X_+ < \infty$. Indeed, otherwise there would exist $c > 0$ and sequences of sites and parameters along which the difference stays above $c$. Along a subsequence of these, $i/N$, $\eps$, and $X_N(E)$ converge, and part (b) applies along it, since the energy may depend on $N$ there. This contradicts the convergence just proved.

Now let $u_0 > 0$ be the bound on $|u|$ in \zcref{t:interface}(d), let $|u| \le u_0$ and $|E| \le E_*$, and let $E'$ and $\eps'$ be as in \eqref{e:asm-recenter}. By \zcref{l:asm-recenter} and the case $u = 0$ at the energy $E'$, we obtain
\[
 \E G_{ii}\bigl( E + (u + \iu \eps)/a_N \bigr) = \E G_{ii}\bigl( E' + \iu \eps'/a_N(E') \bigr) = -\kappa_{E'} + \iu s_{E'} + o(1) ,
\]
uniformly for $\delta \le i/N \le 1 - \delta$ and $|u| \le u_0$, and uniformly in the critical regime of \zcref{d:intro-critical}, since $|E'| \le E_{\rm out}$ and, by \eqref{e:asm-recenter-bounds}, $X_N(E')$ and $\eps'$ lie in slightly larger compact ranges. Since $|E' - E| \le C/N$, we have $-\kappa_{E'} + \iu s_{E'} = -\kappa_E + \iu s_E + o(1)$, which is the first limit in \eqref{e:iface-onepoint}.

Recall that $\ell_{i, N}^\eps(u) = s_E^{-1} \Im G_{ii}(E + (u + \iu \eps)/a_N)$. Taking imaginary parts, we conclude that $\E \ell_{i, N}^\eps(u) \to 1$. This is part (d), and the proof of \zcref{t:interface} is complete.
\end{proof}

\appendix

\chapter{General tools}\label{s:tools}

This appendix collects four general facts that are used in several sections. The first is a stability estimate for an operator that differs from a contraction by a perturbation that is small relative to the dissipation of the contraction; it is used in \zcref{s:tube,s:stab}. The second is a Dirichlet-form bound for integral operators whose kernels take values in operators on a Hilbert space, and is used in \zcref{s:stab}. The third concerns Poisson transforms of positive measures on the line, and is used in Part III to identify limiting pair and occupation measures. The fourth is a submean inequality for holomorphic families of Hilbert-space-valued functions, which is used in \zcref{s:end,s:assembly}. All four are elementary, and we give complete proofs. The letters used in this appendix are local to it, except for the defects $D_R$ and $D_L$ of \eqref{e:tools-defects}, which \zcref{s:tube,s:stab} also use, and for $P_a$ and $\| \cdot \|_{\mathrm{loc}}$ in \zcref{s:tools-poisson}.

\section{Perturbations of a contraction}\label{s:tools-defect}

Let $\mathcal H$ be a Hilbert space, and let $C$ be a contraction on $\mathcal H$ (a bounded operator with $\|C\| \le 1$). We define the \emph{right defect} and the \emph{left defect} of $C$ to be
\begin{equation}\label{e:tools-defects}
 D_R = \Id - C^* C, \qquad D_L = \Id - C C^*.
\end{equation}
These are positive operators of norm at most one, and their square roots are the defect operators of $C$ and $C^*$ in the sense of Sz.-Nagy and Foia\c{s} \cite{sznagy2010harmonic}. For all $f \in \mathcal H$, we have
\[
 \|Cf\|^2 = \|f\|^2 - \|D_R^{1/2} f\|^2.
\]
Thus $D_R$ measures how much $C$ dissipates the norm of $f$, and $D_L$ does the same for $C^*$.

In our applications, $C$ is an explicit model for one step of a transfer chain, and $T$ is the actual step. The difference $T - C$ is not small in norm. However, it is small relative to the defects of $C$, up to an error of the order of the step size $\delta_0$. The following lemma shows that $T$ then keeps half of the dissipation of $C$, up to a loss of order $\delta_0$ per step, so that the powers $T^j$ with $j \delta_0 \le t$ stay bounded.

\begin{lemma}\label{l:tools-defect}
Let $C$ be a contraction on a Hilbert space $\mathcal H$, with defects $D_R$ and $D_L$ as in \eqref{e:tools-defects}.
\begin{enumerate}[label=(\alph*)]
\item Let $0 < \delta_0 \le 1$, $A \ge 1$, and $0 < \theta \le 1/8$ be such that $A \delta_0 \le 1$, and let $T$ be a bounded operator on $\mathcal H$ such that
\begin{equation}\label{e:tools-form-bound}
 |\langle g, (T - C) f \rangle|
 \le \theta \, \|(D_L + A \delta_0)^{1/2} g\| \, \|(D_R + A \delta_0)^{1/2} f\|
 \qquad \text{for all } f, g \in \mathcal H.
\end{equation}
Then
\begin{equation}\label{e:tools-defect-conclusion}
 T^* T \le (1 + 4 \theta A \delta_0) \Id - \tfrac12 D_R,
 \qquad
 T T^* \le (1 + 4 \theta A \delta_0) \Id - \tfrac12 D_L.
\end{equation}
\item Let $0 < \delta_0 \le 1$ and $A_1 \ge 0$, and let $T$ be a bounded operator on $\mathcal H$ such that
\begin{equation}\label{e:tools-defect-B}
 T^* T \le (1 + A_1 \delta_0) \Id - \tfrac12 D_R,
 \qquad
 T T^* \le (1 + A_1 \delta_0) \Id - \tfrac12 D_L.
\end{equation}
Let $n \ge 1$ and $t > 0$ satisfy $n \delta_0 \le t$. Then $\|T^j\| \le e^{A_1 t/2}$ for $0 \le j \le n$, and for all $f, g \in \mathcal H$,
\begin{equation}\label{e:tools-defect-sums}
 \sum_{j = 0}^{n - 1} \|D_R^{1/2} T^j f\|^2
 + \sum_{j = 0}^{n - 1} \|D_L^{1/2} (T^*)^j g\|^2
 \le 2 \bigl(1 + A_1 t e^{A_1 t}\bigr) \bigl(\|f\|^2 + \|g\|^2\bigr).
\end{equation}
\end{enumerate}
In particular, under the hypotheses of part (a), the conclusions of part (b) hold with $A_1 = 4 \theta A$ for all $n$ and $t$ with $n \delta_0 \le t$.
\end{lemma}

\begin{proof}
We begin with part (a). For $f \in \mathcal H$, set
\[
 q(f) = \|(D_R + A \delta_0)^{1/2} f\|^2 = \|D_R^{1/2} f\|^2 + A \delta_0 \|f\|^2.
\]
Expanding $\|Cf + (T - C) f\|^2$ and using $\|Cf\|^2 = \|f\|^2 - \|D_R^{1/2} f\|^2$, we have
\begin{equation}\label{e:tools-defect-expansion}
 \|Tf\|^2 = \|f\|^2 - \|D_R^{1/2} f\|^2 + 2 \Re \langle Cf, (T - C) f \rangle + \|(T - C) f\|^2.
\end{equation}
We will bound the last two terms by multiples of $q(f)$.

To bound the cross term, we first note that
\[
 C^* C (\Id - C^* C) \le \Id - C^* C,
\]
since $0 \le C^* C \le \Id$. It follows that
\[
 \|D_L^{1/2} C f\|^2 = \langle Cf, (\Id - C C^*) C f \rangle = \langle f, C^* C (\Id - C^* C) f \rangle \le \|D_R^{1/2} f\|^2.
\]
Together with $\|Cf\| \le \|f\|$, this implies
\[
 \|(D_L + A \delta_0)^{1/2} Cf\|^2 = \|D_L^{1/2} C f\|^2 + A \delta_0 \|Cf\|^2 \le q(f).
\]
Taking $g = Cf$ in \eqref{e:tools-form-bound}, we obtain
\begin{equation}\label{e:tools-defect-cross}
 |\langle Cf, (T - C) f \rangle| \le \theta \, q(f).
\end{equation}

For the last term, we take the supremum in \eqref{e:tools-form-bound} over all $g$ with $\|g\| = 1$. Using $\|D_L\| \le 1$ and $A \delta_0 \le 1$, we find
\begin{equation}\label{e:tools-defect-square}
 \|(T - C) f\|^2 \le 2 \theta^2 q(f).
\end{equation}

Inserting \eqref{e:tools-defect-cross} and \eqref{e:tools-defect-square} into \eqref{e:tools-defect-expansion}, we find
\[
 \|Tf\|^2 \le \|f\|^2 - \|D_R^{1/2} f\|^2 + (2 \theta + 2 \theta^2) q(f)
 \le (1 + 4 \theta A \delta_0) \|f\|^2 - (1 - 4 \theta) \|D_R^{1/2} f\|^2,
\]
where we used $2 \theta^2 \le 2 \theta$ in the second inequality. By the assumption that $\theta \le 1/8$, we have $1 - 4 \theta \ge 1/2$, and the first inequality in \eqref{e:tools-defect-conclusion} follows.

For the second inequality, observe that
\[
 |\langle f, (T^* - C^*) g \rangle| = |\langle g, (T - C) f \rangle| \qquad \text{for all } f, g \in \mathcal H,
\]
and that the right and left defects of the contraction $C^*$ are $D_L$ and $D_R$. This shows that the pair $(T^*, C^*)$ satisfies \eqref{e:tools-form-bound}, with the roles of $f$ and $g$ exchanged. The first inequality in \eqref{e:tools-defect-conclusion} for $(T^*, C^*)$ is the second inequality for $(T, C)$.

We now prove part (b). Let $f \in \mathcal H$, and set $x_j = \|T^j f\|^2$. Applying the first inequality in \eqref{e:tools-defect-B} to $T^j f$, we obtain
\begin{equation}\label{e:tools-defect-step}
 x_{j + 1} \le (1 + A_1 \delta_0) x_j - \tfrac12 \|D_R^{1/2} T^j f\|^2.
\end{equation}
In particular, for $0 \le j \le n$, we have
\[
 x_j \le (1 + A_1 \delta_0)^j x_0 \le e^{A_1 \delta_0 j} \|f\|^2 \le e^{A_1 t} \|f\|^2,
\]
which is the bound $\|T^j\| \le e^{A_1 t/2}$.

Next, we bound the defect sums. Summing \eqref{e:tools-defect-step} over $0 \le j \le n - 1$, we find
\[
 \frac12 \sum_{j = 0}^{n - 1} \|D_R^{1/2} T^j f\|^2
 \le x_0 - x_n + A_1 \delta_0 \sum_{j = 0}^{n - 1} x_j
 \le \bigl(1 + A_1 \delta_0 n e^{A_1 t}\bigr) \|f\|^2
 \le \bigl(1 + A_1 t e^{A_1 t}\bigr) \|f\|^2.
\]
The same argument for $T^*$, with the second inequality in \eqref{e:tools-defect-B}, bounds the second sum in \eqref{e:tools-defect-sums} by $2(1 + A_1 t e^{A_1 t}) \|g\|^2$. The final claim of the lemma follows, since \eqref{e:tools-defect-conclusion} is \eqref{e:tools-defect-B} with $A_1 = 4 \theta A$.
\end{proof}

Most applications verify \eqref{e:tools-form-bound} through a bound with four terms: a term with a defect on each side, two terms that carry one defect and a factor $\sqrt{\delta_0}$, and a term of order $\delta_0$. The following corollary turns such a bound into the hypothesis \eqref{e:tools-defect-B} of \zcref{l:tools-defect}(b), with explicit constants.

\begin{corollary}\label{c:tools-placements}
Let $C$ be a contraction on a Hilbert space $\mathcal H$, with defects $D_R$ and $D_L$ as in \eqref{e:tools-defects}. Let $0 \le a \le 1/16$, $A_0 \ge 0$, and $0 < \delta_0 \le 1$, and let $T$ be a bounded operator on $\mathcal H$ such that for all $f, g \in \mathcal H$,
\begin{multline}\label{e:tools-placements}
 |\langle g, (T - C) f \rangle|
 \le a \|D_L^{1/2} g\| \, \|D_R^{1/2} f\| \\
 + A_0 \sqrt{\delta_0} \bigl(\|g\| \, \|D_R^{1/2} f\| + \|D_L^{1/2} g\| \, \|f\|\bigr)
 + A_0 \delta_0 \|g\| \, \|f\|.
\end{multline}
Set
\begin{equation}\label{e:tools-placements-B}
 A = \max\bigl\{1, 2304 A_0^2\bigr\},
 \qquad
 A_1 = A \bigl((1 + a + 3 A_0)^2 + 1\bigr).
\end{equation}
Then $T$ satisfies \eqref{e:tools-defect-B} with this $A_1$. If moreover $A \delta_0 \le 1$, then $T$ satisfies \eqref{e:tools-defect-B} with $A/2$ in place of $A_1$. In particular, the conclusions of \zcref{l:tools-defect}(b) hold for all $n$ and $t$ with $n \delta_0 \le t$, with $A/2$ in place of $A_1$ when $A \delta_0 \le 1$.
\end{corollary}

The bound \eqref{e:tools-placements} holds, for example, if
\[
 T - C = D_L^{1/2} Y_0 D_R^{1/2} + \sqrt{\delta_0} \bigl(Y_1 D_R^{1/2} + D_L^{1/2} Y_2\bigr) + \delta_0 Y_3
\]
for bounded operators $Y_0, \dots, Y_3$ with $\|Y_0\| \le a$ and $\|Y_1\|, \|Y_2\|, \|Y_3\| \le A_0$.

\begin{proof}
Suppose first that $A \delta_0 \le 1$. Let $f, g \in \mathcal H$, and set
\[
 q_R = \|(D_R + A \delta_0)^{1/2} f\|, \qquad q_L = \|(D_L + A \delta_0)^{1/2} g\|.
\]
Then
\[
 \|D_R^{1/2} f\| \le q_R, \qquad \sqrt{\delta_0} \, \|f\| \le A^{-1/2} q_R,
 \qquad
 \|D_L^{1/2} g\| \le q_L, \qquad \sqrt{\delta_0} \, \|g\| \le A^{-1/2} q_L.
\]

Inserting these bounds into \eqref{e:tools-placements}, we obtain
\[
 |\langle g, (T - C) f \rangle|
 \le \bigl(a + 2 A_0 A^{-1/2} + A_0 A^{-1}\bigr) q_L q_R
 \le \bigl(a + 3 A_0 A^{-1/2}\bigr) q_L q_R
 \le \tfrac18 \, q_L q_R,
\]
where we used $A \ge 1$ in the second inequality, and $a \le 1/16$ and $A^{1/2} \ge 48 A_0$, which follows from $2304 = 48^2$, in the third. Thus \eqref{e:tools-form-bound} holds with $\theta = 1/8$, and \zcref{l:tools-defect}(a) implies \eqref{e:tools-defect-B} with $4 \theta A = A/2$ in place of $A_1$. Since $A/2 \le A_1$, the bound \eqref{e:tools-defect-B} also holds with $A_1$ itself.

Suppose next that $A \delta_0 > 1$. We take the supremum in \eqref{e:tools-placements} over unit vectors $f$ and $g$. Since the defects have norm at most one and $\delta_0 \le 1$, we find
\[
 \|T - C\| \le a + 3 A_0, \qquad \|T\| \le 1 + a + 3 A_0.
\]
The second bound implies that
\[
 T^* T \le (1 + a + 3 A_0)^2 \Id \le \bigl(1 + A \delta_0 ((1 + a + 3 A_0)^2 + 1)\bigr) \Id - \tfrac12 D_R,
\]
where we used $A \delta_0 > 1$ and $D_R \le \Id$ in the second inequality. The same bound holds for $T T^*$, with $D_L$ in place of $D_R$, and \eqref{e:tools-defect-B} follows. The final claim is now a consequence of \zcref{l:tools-defect}(b).
\end{proof}

\section{An operator-valued Dirichlet-form bound}\label{s:tools-dirichlet}

We will need the following bound for a symmetric integral operator whose kernel takes values in bounded operators on a Hilbert space. In \zcref{s:stab}, these values are coefficient operators that need not commute with one another. The lemma bounds the difference between the integral operator and the multiplication by its marginal by the Dirichlet form of the underlying scalar kernel, uniformly in the operator values.

Throughout this section, $(\mathcal Y, \mu)$ is a $\sigma$-finite measure space and $\mathcal K$ is a separable Hilbert space. Let $L^2(\mathcal Y; \mathcal K)$ denote the space of square-integrable measurable functions from $\mathcal Y$ to $\mathcal K$. We call a measurable function $p \colon \mathcal Y \times \mathcal Y \to [0, \infty)$ a \emph{symmetric Markov kernel} if $p(x, y) = p(y, x)$ for all $x, y \in \mathcal Y$ and $\int p(x, y) \dd \mu(y) = 1$ for all $x \in \mathcal Y$. For such a kernel, we define
\begin{equation}\label{e:tools-Pi}
 \Pi f(x) = \int p(x, y) f(y) \dd \mu(y).
\end{equation}
Using the symmetry and the normalization of $p$, the Schur test shows that $\Pi$ is a self-adjoint operator on $L^2(\mathcal Y; \mathcal K)$ with $\|\Pi\| \le 1$. We call a family $(Y(x, y))_{x, y \in \mathcal Y}$ of bounded operators on $\mathcal K$ \emph{strongly measurable} if $(x, y) \mapsto Y(x, y) e$ is measurable for all $e \in \mathcal K$.

\begin{lemma}\label{l:tools-dirichlet}
Let $p$ be a symmetric Markov kernel on $\mathcal Y$, and let $(R(x, y))_{x, y \in \mathcal Y}$ be a strongly measurable family of bounded operators on $\mathcal K$. Let $c_R \ge 0$ be such that
\begin{equation}\label{e:tools-row-hyp}
 \|R(x, y)\| \le c_R \qquad \text{for all } x, y \in \mathcal Y.
\end{equation}
Define the operator $T$ on $L^2(\mathcal Y; \mathcal K)$ and the bounded operators $R_{\mathrm{marg}}(x)$ on $\mathcal K$ by
\begin{equation}\label{e:tools-row-T}
 T f(x) = \int p(x, y) R(x, y) f(y) \dd \mu(y),
 \qquad
 R_{\mathrm{marg}}(x) = \int p(x, y) R(x, y) \dd \mu(y),
\end{equation}
where the second integral is taken strongly. We call $R_{\mathrm{marg}}$ the \emph{marginal} of the kernel, and we let $R_{\mathrm{marg}}$ also denote the multiplication by $R_{\mathrm{marg}}(x)$ on $L^2(\mathcal Y; \mathcal K)$.
\begin{enumerate}[label=(\alph*)]
\item Suppose that $R(x, y) = R(y, x)$ for all $x, y \in \mathcal Y$. Then for all $f, g \in L^2(\mathcal Y; \mathcal K)$,
\begin{equation}\label{e:tools-row-identity}
 \langle g, (T - R_{\mathrm{marg}}) f \rangle
 = - \frac12 \int_{\mathcal Y^2} p(x, y) \bigl\langle g(x) - g(y), R(x, y) \bigl(f(x) - f(y)\bigr) \bigr\rangle \dd \mu(x) \dd \mu(y)
\end{equation}
and
\begin{equation}\label{e:tools-row-bound}
 |\langle g, (T - R_{\mathrm{marg}}) f \rangle|
 \le c_R \langle g, (\Id - \Pi) g \rangle^{1/2} \langle f, (\Id - \Pi) f \rangle^{1/2}.
\end{equation}
If moreover $\Pi \ge 0$, then for all $f \in L^2(\mathcal Y; \mathcal K)$,
\begin{equation}\label{e:tools-row-bound-square}
 \langle f, (\Id - \Pi) f \rangle \le \|(\Id - \Pi^2)^{1/2} f\|^2.
\end{equation}
\item \emph{Transported kernels.} Let $(\tau_{xy})_{x, y \in \mathcal Y}$ be a strongly measurable family of unitary operators on $\mathcal K$ such that $\tau_{yx} = \tau_{xy}^*$ for all $x, y$, and suppose that $R(y, x) = \tau_{yx} R(x, y) \tau_{xy}$ for all $x, y$. Define $T_\tau$ and $\Pi_\tau$ by replacing $f(y)$ with $\tau_{xy} f(y)$ in the definitions of $T$ and $\Pi$. Then part (a) holds for $T_\tau$ and $\Pi_\tau$ in place of $T$ and $\Pi$, with $f(x) - f(y)$ and $g(x) - g(y)$ replaced by $f(x) - \tau_{xy} f(y)$ and $g(x) - \tau_{xy} g(y)$ in \eqref{e:tools-row-identity}.
\end{enumerate}
\end{lemma}

Suppose that the operators $R(x, y)$ act on the fibers $\mathcal K_x$ of a Hilbert bundle over $\mathcal Y$, with unitary transports from $\mathcal K_y$ to $\mathcal K_x$, and that the fibers are identified with $\mathcal K$ by a measurable choice of unitary frames. Then the transports become operators $\tau_{xy}$ as in part (b). This is the form in which part (b) is applied.

\begin{proof}
We first check that all integrals converge absolutely. By \eqref{e:tools-row-hyp}, we have
\begin{equation}\label{e:tools-row-schur}
 \int p(x, y) \|R(x, y)\| \dd \mu(y) \le c_R \qquad \text{for all } x \in \mathcal Y,
\end{equation}
and the same bound holds for the integral in $x$, since $p$ is symmetric. By the Schur test, we have $\|T\| \le c_R$, and \eqref{e:tools-row-schur} also implies that $\|R_{\mathrm{marg}}(x)\| \le c_R$ for all $x$. Moreover,
\[
 \int_{\mathcal Y^2} p(x, y) \|R(x, y)\| \, \|g(x)\| \bigl(\|f(x)\| + \|f(y)\|\bigr) \dd \mu(x) \dd \mu(y) \le 2 c_R \|g\| \, \|f\|,
\]
which justifies the uses of Fubini's theorem below. Since the operators $\tau_{xy}$ in part (b) are unitary, the same bounds hold for the kernel $p(x, y) R(x, y) \tau_{xy}$ of $T_\tau$.

We now prove part (a). By the definitions of $T$ and $R_{\mathrm{marg}}$, we have
\[
 \langle g, (T - R_{\mathrm{marg}}) f \rangle
 = \int_{\mathcal Y^2} p(x, y) \bigl\langle g(x), R(x, y) \bigl(f(y) - f(x)\bigr) \bigr\rangle \dd \mu(x) \dd \mu(y).
\]
We exchange the names of $x$ and $y$. Using $p(x, y) = p(y, x)$ and $R(x, y) = R(y, x)$, we see that the same integral equals
\[
 \int_{\mathcal Y^2} p(x, y) \bigl\langle g(y), R(x, y) \bigl(f(x) - f(y)\bigr) \bigr\rangle \dd \mu(x) \dd \mu(y).
\]
Averaging the two expressions, we obtain \eqref{e:tools-row-identity}.

Next, we prove \eqref{e:tools-row-bound}. For $f \in L^2(\mathcal Y; \mathcal K)$, define
\begin{equation}\label{e:tools-dirichlet-form}
 \mathcal E_p(f) = \frac12 \int_{\mathcal Y^2} p(x, y) \|f(x) - f(y)\|^2 \dd \mu(x) \dd \mu(y).
\end{equation}

Expanding the square and using the symmetry and the normalization of $p$ and the self-adjointness of $\Pi$, we find
\begin{equation}\label{e:tools-dirichlet-identity}
 \mathcal E_p(f) = \|f\|^2 - \Re \langle f, \Pi f \rangle = \langle f, (\Id - \Pi) f \rangle.
\end{equation}

By the Cauchy--Schwarz inequality, \eqref{e:tools-row-identity} implies
\[
\begin{aligned}
 |\langle g, (T - R_{\mathrm{marg}}) f \rangle|
 &\le \frac{c_R}{2} \int_{\mathcal Y^2} p(x, y) \|g(x) - g(y)\| \, \|f(x) - f(y)\| \dd \mu(x) \dd \mu(y) \\
 &\le c_R \, \mathcal E_p(g)^{1/2} \mathcal E_p(f)^{1/2},
\end{aligned}
\]
which is \eqref{e:tools-row-bound}. If $\Pi \ge 0$, then $0 \le \Pi \le \Id$, since $\|\Pi\| \le 1$. The spectral theorem then yields $\Pi^2 \le \Pi$, which is \eqref{e:tools-row-bound-square}.

We now prove part (b). We have
\[
 \langle g, (T_\tau - R_{\mathrm{marg}}) f \rangle
 = \int_{\mathcal Y^2} p(x, y) \bigl\langle g(x), R(x, y) \bigl(\tau_{xy} f(y) - f(x)\bigr) \bigr\rangle \dd \mu(x) \dd \mu(y).
\]

We again exchange the names of $x$ and $y$. Recall that $\tau_{yx} = \tau_{xy}^*$, so that $\tau_{yx} = \tau_{xy}^{-1}$. Using also $R(y, x) = \tau_{yx} R(x, y) \tau_{xy}$, we find
\[
 \bigl\langle g(y), R(y, x) \bigl(\tau_{yx} f(x) - f(y)\bigr) \bigr\rangle
 = \bigl\langle \tau_{xy} g(y), R(x, y) \bigl(f(x) - \tau_{xy} f(y)\bigr) \bigr\rangle.
\]
Averaging the two expressions gives \eqref{e:tools-row-identity} with the transported differences.

To prove the transported versions of \eqref{e:tools-row-bound} and \eqref{e:tools-row-bound-square}, let $\mathcal E_{p, \tau}(f)$ be defined by \eqref{e:tools-dirichlet-form}, with $f(x) - \tau_{xy} f(y)$ in place of $f(x) - f(y)$. The operator $\Pi_\tau$ is self-adjoint, since $p$ is symmetric and $\tau_{yx} = \tau_{xy}^*$, and the Schur test gives $\|\Pi_\tau\| \le 1$. The expansion that gave \eqref{e:tools-dirichlet-identity}, together with $\|\tau_{xy} f(y)\| = \|f(y)\|$, yields
\[
 \mathcal E_{p, \tau}(f) = \langle f, (\Id - \Pi_\tau) f \rangle,
\]
and the rest of the proof is unchanged.
\end{proof}

\section{Poisson transforms of translation-bounded measures}\label{s:tools-poisson}

For $a > 0$, let $P_a(u) = a / (\pi (u^2 + a^2))$ denote the Poisson kernel; for $a = \eps$, this is the kernel $P_\eps$ of \zcref{s:intro}. For a positive Radon measure $\nu$ on $\R$, we set
\begin{equation}\label{e:tools-loc}
 \|\nu\|_{\mathrm{loc}} = \sup_{s \in \R} \nu([s, s + 1]),
\end{equation}
and when $\|\nu\|_{\mathrm{loc}} < \infty$, we define the \emph{Poisson transform} $P_a * \nu$ of $\nu$ by
\[
 (P_a * \nu)(u) = \int P_a(u - r) \, \nu(\dd r), \qquad u \in \R.
\]
This integral is finite by part (a) of the following lemma, which is used to identify limiting pair and occupation measures from their Poisson transforms.

\begin{lemma}\label{l:tools-poisson}
Let $\nu$ be a positive Radon measure on $\R$ with $\|\nu\|_{\mathrm{loc}} < \infty$.
\begin{enumerate}[label=(\alph*)]
\item For all $a > 0$, $R \ge 1$, and $u \in \R$ with $|u| \le R/2$,
\[
 \int_{|r| > R} P_a(u - r) \, \nu(\dd r) \le \frac{16 \, a \, \|\nu\|_{\mathrm{loc}}}{\pi R}.
\]
\item For all $f \in C_c(\R)$,
\[
 \lim_{a \downarrow 0} \int f(u) (P_a * \nu)(u) \dd u = \int f \dd \nu.
\]
In particular, $\nu$ is determined by the functions $P_a * \nu$ along every sequence $a \downarrow 0$.
\item For all $u \in \R$,
\[
 \nu(\{u\}) = \lim_{a \downarrow 0} \pi a \, (P_a * \nu)(u).
\]
\item Let $(\nu_n)_{n \ge 1}$ be positive Radon measures on $\R$ such that $\sup_n \|\nu_n\|_{\mathrm{loc}} \le C_0$, and suppose that there exists a function $\vartheta$ on $(0, \infty) \times \R$ such that $(P_a * \nu_n)(u) \to \vartheta(a, u)$ for all $a > 0$ and $u \in \R$. Then $\nu_n$ converges vaguely to a positive Radon measure $\nu$ with $\|\nu\|_{\mathrm{loc}} \le 2 C_0$ and $P_a * \nu = \vartheta(a, \cdot)$ for all $a > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with part (a). Let $|r| > R$. Since $R \ge 2|u|$, we have
\[
 |u - r| \ge |r| - |u| \ge |r|/2,
\]
and therefore
\begin{equation}\label{e:tools-poisson-decay}
 P_a(u - r) \le \frac{a}{\pi (u - r)^2} \le \frac{4a}{\pi r^2}.
\end{equation}

Covering $(R, \infty)$ by the intervals $[R + k, R + k + 1]$ with $k \ge 0$, we have
\begin{equation}\label{e:tools-poisson-tail}
 \int_{r > R} \frac{\nu(\dd r)}{r^2}
 \le \|\nu\|_{\mathrm{loc}} \sum_{k = 0}^\infty \frac{1}{(R + k)^2}
 \le \|\nu\|_{\mathrm{loc}} \Bigl(\frac{1}{R^2} + \frac1R\Bigr)
 \le \frac{2 \|\nu\|_{\mathrm{loc}}}{R},
\end{equation}
where we used $R \ge 1$ in the last step. The same bound holds for the integral over $r < -R$. Combining \eqref{e:tools-poisson-decay} and \eqref{e:tools-poisson-tail} proves part (a).

Next, we prove part (b). Let $\supp f \subset [-R_0, R_0]$, and set $R_1 = 2R_0 + 2$. If $|r| \ge R_1$ and $|u| \le R_0$, then $|r - u| \ge |r|/2$, which implies that
\begin{equation}\label{e:tools-poisson-test}
 |(P_a * f)(r)| \le \|f\|_{L^1} \sup_{|u| \le R_0} P_a(r - u) \le \frac{4 a \|f\|_{L^1}}{\pi r^2}.
\end{equation}

The bound \eqref{e:tools-poisson-tail} shows that the right side of \eqref{e:tools-poisson-test}, with $|f|$ in place of $f$, is integrable against $\nu$ over $|r| > R_1$. Therefore Fubini's theorem applies, and we obtain
\begin{equation}\label{e:tools-poisson-fubini}
 \int f(u) (P_a * \nu)(u) \dd u = \int (P_a * f) \dd \nu.
\end{equation}

We now let $a \downarrow 0$ in \eqref{e:tools-poisson-fubini}. As $a \downarrow 0$, we have $P_a * f \to f$ uniformly on $\R$, since $f$ is bounded and uniformly continuous and $(P_a)_{a > 0}$ is an approximate identity. Since $\nu([-R_1, R_1]) < \infty$, this implies
\[
 \lim_{a \downarrow 0} \int_{[-R_1, R_1]} (P_a * f - f) \dd \nu = 0.
\]

Outside $[-R_1, R_1]$, the function $f$ vanishes. By \eqref{e:tools-poisson-test} and by \eqref{e:tools-poisson-tail} with $R = R_1$, applied on both sides of the origin, we have
\[
 \Bigl| \int_{|r| > R_1} (P_a * f) \dd \nu \Bigr|
 \le \frac{4 a \|f\|_{L^1}}{\pi} \int_{|r| > R_1} \frac{\nu(\dd r)}{r^2}
 \le \frac{16 a \|f\|_{L^1} \|\nu\|_{\mathrm{loc}}}{\pi R_1},
\]
which tends to zero as $a \downarrow 0$. This proves the limit in part (b). The second claim of part (b) follows, since a positive Radon measure is determined by its integrals against $C_c(\R)$.

We now prove part (c). The functions
\[
 \pi a P_a(u - r) = \frac{a^2}{a^2 + (u - r)^2}
\]
are bounded by one and decrease to $\1_{\{r = u\}}$ as $a \downarrow 0$. Dominated convergence on $[u - 1, u + 1]$ shows that
\[
 \lim_{a \downarrow 0} \int_{[u - 1, u + 1]} \pi a P_a(u - r) \, \nu(\dd r) = \nu(\{u\}).
\]
Outside this interval, the covering argument of part (a) gives
\[
 \int_{|r - u| > 1} \pi a P_a(u - r) \, \nu(\dd r) \le a^2 \int_{|r - u| > 1} \frac{\nu(\dd r)}{(u - r)^2} \le 4 a^2 \|\nu\|_{\mathrm{loc}},
\]
which tends to zero.

Finally, we prove part (d). Note that $\nu_n([-m, m]) \le 2m C_0$ for all $m \ge 1$ and $n$. By Helly's selection theorem and a diagonal argument, every subsequence of $(\nu_n)$ has a further subsequence that converges vaguely to a positive Radon measure. Let $\nu$ be such a limit along a subsequence $(\nu_{n'})$. For every open interval $G$, we have
\[
 \nu(G) \le \liminf_{n' \to \infty} \nu_{n'}(G).
\]

Applying this bound with $G = (s - \gamma, s + 1 + \gamma)$, where $s \in \R$ and $0 < \gamma < 1/2$, we find
\[
 \nu([s, s + 1]) \le \nu((s - \gamma, s + 1 + \gamma)) \le \liminf_{n'} \nu_{n'}([s - \gamma, s + 1 + \gamma]) \le 2 C_0,
\]
so that $\|\nu\|_{\mathrm{loc}} \le 2 C_0$.

It remains to identify the Poisson transform of $\nu$. Fix $a > 0$ and $u \in \R$, and let $R \ge \max(1, 2|u|)$. Let $\chi \in C_c(\R)$ satisfy $0 \le \chi \le 1$, $\chi = 1$ on $[-R, R]$ and $\supp \chi \subset [-R - 1, R + 1]$. By vague convergence, we have
\[
 \lim_{n' \to \infty} \int P_a(u - r) \chi(r) \, \nu_{n'}(\dd r) = \int P_a(u - r) \chi(r) \, \nu(\dd r).
\]

By part (a), with $\|\nu_{n'}\|_{\mathrm{loc}} \le C_0$ and $\|\nu\|_{\mathrm{loc}} \le 2 C_0$, we have
\[
 \int P_a(u - r) (1 - \chi(r)) \, \nu_{n'}(\dd r) \le \frac{16 a C_0}{\pi R},
 \qquad
 \int P_a(u - r) (1 - \chi(r)) \, \nu(\dd r) \le \frac{32 a C_0}{\pi R}.
\]
Letting $n' \to \infty$ and then $R \to \infty$, we conclude that $(P_a * \nu)(u) = \vartheta(a, u)$. By part (b), all subsequential vague limits therefore coincide, and the full sequence converges vaguely to $\nu$.
\end{proof}

\section{A submean inequality for holomorphic families}\label{s:tools-submean}

We say that a function $f$ from an open set $\mathcal U \subset \C^n$ to a Hilbert space $\mathcal H$ is \emph{holomorphic} if $\zeta \mapsto \lambda(f(\zeta))$ is holomorphic on $\mathcal U$ for every continuous complex-linear functional $\lambda$ on $\mathcal H$. With the inner product linear in its first argument, this is equivalent to requiring $\zeta \mapsto \langle f(\zeta), e \rangle$ to be holomorphic for all $e \in \mathcal H$. Let $\dd^{2n} \zeta$ denote Lebesgue measure on $\C^n = \R^{2n}$, let $|S|$ denote the Lebesgue measure of a set $S \subset \C^n$, and let $B(\zeta, r)$ denote the open Euclidean ball of radius $r$ about $\zeta$. Recall that $|B(\zeta, r)| = \pi^n r^{2n}/n!$.

\begin{lemma}\label{l:tools-submean}
Let $\mathcal U \subset \C^n$ be open, let $\mathcal H$ be a separable Hilbert space, and let $(\mathcal Y, m)$ be a $\sigma$-finite measure space. Let $f \colon \mathcal U \times \mathcal Y \to \mathcal H$ be measurable and such that $\zeta \mapsto f(\zeta, y)$ is holomorphic on $\mathcal U$ for all $y \in \mathcal Y$. Let $\zeta_* \colon \mathcal Y \to \mathcal U$ be measurable, and let $r > 0$ be such that $B(\zeta_*(y), r) \subset \mathcal U$ for all $y \in \mathcal Y$. Then
\begin{equation}\label{e:tools-submean}
 \int_{\mathcal Y} \|f(\zeta_*(y), y)\|^2 \, m(\dd y)
 \le \frac{n!}{\pi^n r^{2n}} \int_{\mathcal Y} \int_{B(\zeta_*(y), r)} \|f(\zeta, y)\|^2 \dd^{2n} \zeta \, m(\dd y).
\end{equation}
\end{lemma}

\begin{proof}
Fix $y \in \mathcal Y$ and an orthonormal basis $(e_k)_{k \ge 1}$ of $\mathcal H$, and define the holomorphic functions
\[
 f_k(\zeta) = \langle f(\zeta, y), e_k \rangle, \qquad \zeta \in \mathcal U.
\]
Their real and imaginary parts are harmonic on $\mathcal U \subset \R^{2n}$. Let $0 < r' < r$, and write $B' = B(\zeta_*(y), r')$ and $B = B(\zeta_*(y), r)$, so that the closure of $B'$ lies in $\mathcal U$. The mean value property of harmonic functions and the Cauchy--Schwarz inequality give
\[
 |f_k(\zeta_*(y))|^2
 = \Bigl| \frac{1}{|B'|} \int_{B'} f_k(\zeta) \dd^{2n} \zeta \Bigr|^2
 \le \frac{1}{|B'|} \int_{B'} |f_k(\zeta)|^2 \dd^{2n} \zeta
 \le \frac{1}{|B'|} \int_{B} |f_k(\zeta)|^2 \dd^{2n} \zeta.
\]
Summing over $k$ and using the monotone convergence theorem, we obtain
\[
 \|f(\zeta_*(y), y)\|^2 \le \frac{1}{|B'|} \int_{B} \|f(\zeta, y)\|^2 \dd^{2n} \zeta.
\]
Letting $r' \uparrow r$ gives \eqref{e:tools-submean} without the integral over $y$.

It remains to integrate in $y$, and for this we check that the two sides are measurable functions of $y$. The left side is the composition of $f$ with the measurable map $y \mapsto (\zeta_*(y), y)$. After the change of variables $\zeta = \zeta_*(y) + w$, the right side is the integral over $w \in B(0, r)$ of the jointly measurable function $(w, y) \mapsto \|f(\zeta_*(y) + w, y)\|^2$, and Tonelli's theorem shows that it is measurable in $y$. Integrating in $y$ completes the proof.
\end{proof}

\begin{remark}\label{r:tools-ellipsoid}
The ball in \zcref{l:tools-submean} may be replaced by an ellipsoid. Let $A$ be an invertible complex-linear map of $\C^n$, and suppose that $\zeta_*(y) + A B(0, r) \subset \mathcal U$ for all $y$. We apply \zcref{l:tools-submean} to the function $(w, y) \mapsto f(A w, y)$ on $A^{-1} \mathcal U$, with the center $A^{-1} \zeta_*(y)$ and the same $r$. The change of variables $\zeta = A w$ multiplies Lebesgue measure by $|\det A|^2$, which is also the ratio of $|A B(0, r)|$ to $|B(0, r)|$. We obtain
\begin{equation}\label{e:tools-ellipsoid}
 \int_{\mathcal Y} \|f(\zeta_*(y), y)\|^2 \, m(\dd y)
 \le \frac{1}{|A B(0, r)|} \int_{\mathcal Y} \int_{\zeta_*(y) + A B(0, r)} \|f(\zeta, y)\|^2 \dd^{2n} \zeta \, m(\dd y).
\end{equation}
The same argument applies when $A = A(y)$ depends measurably on $y$, since the proof of \zcref{l:tools-submean} is pointwise in $y$ before the final integration.
\end{remark}

\chapter{The product contour}\label{s:contour}

In this appendix, we prove the contour statements used in \zcref{s:rep}. These are the Gaussian integral \eqref{e:rep-hs-flat} on the flat cycle, the deformation of \zcref{p:rep-contour} onto the translated product of Sch\"afer--Wegner cycles, the facts about the heat kernel in \zcref{l:rep-heat}, and the deformation used in the proof of \zcref{p:rep-anchored}. In \zcref{s:contour-kick}, we also bound the source factor of the onsite weight on the saddle manifold, which Part IV uses. As explained after \zcref{p:rep-contour}, the earlier results on the Sch\"afer--Wegner domain concern a single matrix variable, and the decay in the noncompact directions comes there from the coupling to the vector variables \cite{zirnbauer1996riemannian} or from the condition $A s > 0$ on the source \cite{fyodorov2008hyperbolic,mullerhill2011equivalence}. Here we need $N$ matrix variables coupled by a nearest-neighbor Laplacian, with a source of rank one at each site, and the decay must come from the damping, which translates the cycle. The new ingredients are the identity \eqref{e:contour-edge-identity} for the link terms, which shows that the map $X \mapsto f_0(X)$ is a contraction, and the bound of \zcref{l:contour-deform}, which is uniform along a deformation that ends on the translated cycle. All statements concern integrals of fixed finite dimension, and the constants may depend on all the parameters. The only delicate point is the integrability along the deformations, since on the untranslated cycle the Gaussian weight does not decay in the noncompact directions; the rest of the argument is elementary.

We use the notation of \zcref{s:rep}, in particular $f_0(X)$ and $\mathsf g_X$ of \eqref{e:rep-f0} and their properties in \zcref{l:rep-cycle}. We let $\mathcal S^{\mathrm B}$ denote the set of matrices $P - \iu \Lambda_{\mathrm B}(f_0(X) + X)$ with $P \in \mathrm{Herm}_{\rm d}(2k)$ and $X \in \mathrm{Herm}_{\rm o}(2k)$, which is the set of BB blocks of the cycle $\mathcal S$.

\section{A Stokes lemma for real cycles}\label{s:contour-stokes}

The deformations of this appendix move the BB and FF blocks of the integration variables in complex space and leave the odd variables unchanged. Each coefficient of the integrand, in the odd variables, is then an ordinary integral of a holomorphic function over a real cycle of half dimension. We will use the following form of Cauchy's theorem.

\begin{lemma}\label{l:contour-stokes}
Let $d \ge 1$, let $F$ be an entire function on $\C^d$, and let $(t, x) \mapsto \mathbf z_t(x)$ be a continuously differentiable map from $[0, 1] \times \R^d$ to $\C^d$. Let $D \mathbf z_t(x)$ denote the complex $d \times d$ matrix of partial derivatives of $\mathbf z_t$ in $x$, and set $j_t(x) = \det D \mathbf z_t(x)$. Suppose that there exists $F^\sharp \in L^1(\R^d)$ such that, for all $t \in [0, 1]$ and $x \in \R^d$,
\begin{equation}\label{e:contour-stokes-majorant}
|F(\mathbf z_t(x))| \big( |j_t(x)| + |\partial_t \mathbf z_t(x)| \, \|D \mathbf z_t(x)\|_{\rm op}^{d - 1} \big) \le F^\sharp(x) .
\end{equation}
Then $\int_{\R^d} F(\mathbf z_t(x)) j_t(x) \dd x$ does not depend on $t \in [0, 1]$.
\end{lemma}

\begin{proof}
The holomorphic $d$-form $F(z) \dd z_1 \wedge \dots \wedge \dd z_d$ on $\C^d$ is closed, and so is its pullback by $(t, x) \mapsto \mathbf z_t(x)$ to $[0, 1] \times \R^d$. We apply Stokes' theorem to this pullback on $[0, 1] \times \{|x| \le r\}$, where $r > 0$, and we obtain
\[
\int_{|x| \le r} F(\mathbf z_1) j_1 \dd x - \int_{|x| \le r} F(\mathbf z_0) j_0 \dd x = \pm \int_{[0, 1] \times \{|x| = r\}} \mathbf z^* \big( F \dd z_1 \wedge \dots \wedge \dd z_d \big) .
\]
Restricted to $[0, 1] \times \{|x| = r\}$, the pulled-back form is the product of $F(\mathbf z_t)$ and a sum of $d \times d$ minors of the derivative of $(t, x) \mapsto \mathbf z_t(x)$ that contain the column $\partial_t \mathbf z_t$. The density of this form with respect to $\dd t$ and the surface measure is therefore bounded by
\[
C_d |F(\mathbf z_t)| \, |\partial_t \mathbf z_t| \, \|D \mathbf z_t\|_{\rm op}^{d - 1} \le C_d F^\sharp .
\]
Let $\sigma_r$ denote the surface measure on the sphere $\{|x| = r\}$. Since
\[
\int_0^\infty \int_{\{|x| = r\}} F^\sharp \dd \sigma_r \dd r = \int_{\R^d} F^\sharp \dd x < \infty ,
\]
there exist $r_j \to \infty$ such that the integral of $F^\sharp$ over the sphere $\{|x| = r_j\}$ tends to zero. Letting $r = r_j \to \infty$ and using dominated convergence for the two integrals on the left, we find the claim.
\end{proof}

We apply \zcref{l:contour-stokes} to the BB and FF blocks of $N$ supermatrices, with $d = 8k^2 N$. We use the real coordinates of \zcref{d:rep-flat} on $\R^d$. On $\C^d$, we use at each site the complex coordinates introduced after \zcref{d:rep-cycle}, in which a BB block takes the form $P^{\C} - \iu \Lambda_{\mathrm B} X^{\C}$, with $P^{\C}$ complex block diagonal and $X^{\C}$ complex block off-diagonal, and an FF block the form $\iu M^{\C}$. These complex coordinates restrict to the real coordinates on the flat cycle $\mathcal S_\flat$, so that $j_t = 1$ there. A superfunction whose coefficients are entire functions of the BB and FF entries is integrated over a deformed cycle coefficientwise, and the integral of \zcref{d:rep-cycle} is the case in which $\mathbf z_t$ parametrizes $\mathcal S$.

\section{Gaussian integrals on the flat cycle}\label{s:contour-flat}

We first prove \eqref{e:rep-hs-flat}. This is the Gaussian Fourier transform on flat superspace, and we include the short proof because \zcref{p:rep-exact} and \zcref{p:rep-anchored} use the fact that its constant equals one. For families $R = (R_i)_{i \in [N]}$ and $B = (B_i)_{i \in [N]}$ of even $(2k|2k)$ supermatrices and a real symmetric $N \times N$ matrix $\mathbf M$, we set
\[
\langle R, \mathbf M B \rangle = \sum_{i, j = 1}^N \mathbf M_{ij} \Str(R_i B_j) .
\]
This form is symmetric, since $\Str(R_i B_j) = \Str(B_j R_i)$ for even supermatrices by \zcref{l:grass-sdet}\ref{i:grass-sdet-trace}.

\begin{lemma}\label{l:contour-flat}
Let $\mathbf M$ be a positive definite real symmetric $N \times N$ matrix, and let $B_1, \dots, B_N$ be even supermatrices whose entries lie in auxiliary generators, with complex bodies. Then
\[
\int_{\mathcal S_\flat^N} e^{-\langle R, \mathbf M R \rangle/2 - \iu \langle R, B \rangle} \dd R = e^{-\langle B, \mathbf M^{-1} B \rangle/2} .
\]
The same identity holds with $\mathcal S_\flat^N$ replaced by its translate by any family $(C_i)_{i \in [N]}$ of supermatrices with complex entries and vanishing odd blocks.
\end{lemma}

\begin{proof}
We first take $B = 0$. For $\mathbf M = \Id$, the identity is the $N$-fold product of \eqref{e:rep-flat-normalization}.

For general $\mathbf M$, we substitute
\[
R = (\mathbf M^{-1/2} \otimes \Id) R' ,
\]
which is a real linear change of the even coordinates and a linear change of the odd coordinates, given in each case by the matrix $\mathbf M^{-1/2}$ acting on the site index. This substitution turns $\langle R, \mathbf M R \rangle$ into $\langle R', R' \rangle$. Since each site carries $8k^2$ even and $8k^2$ odd coordinates, the Lebesgue integral over the even coordinates gains the factor $\det(\mathbf M)^{-4k^2}$, and by \zcref{l:grass-berezin}\ref{i:grass-berezin-linear} the Berezin integral over the odd coordinates gains the factor $\det(\mathbf M)^{4k^2}$. The two factors cancel, as in the direct computation after \eqref{e:rep-hs-flat}.

For general $B$, we complete the square,
\[
-\frac12 \langle R, \mathbf M R \rangle - \iu \langle R, B \rangle = -\frac12 \big\langle R + \iu \mathbf M^{-1} B, \mathbf M (R + \iu \mathbf M^{-1} B) \big\rangle - \frac12 \langle B, \mathbf M^{-1} B \rangle .
\]
The shift $R \mapsto R + \iu \mathbf M^{-1} B$ adds odd elements to the odd entries, even nilpotent elements to the even entries, and complex numbers to the even entries. Recall that on $\mathcal S_\flat$,
\[
\langle R, \mathbf M R \rangle_\emptyset = \sum_{i, j} \mathbf M_{ij} \big( \Tr(R_i^{\mathrm{BB}} R_j^{\mathrm{BB}}) + \Tr(M_i M_j) \big) ,
\]
so that the coefficients of the Gaussian are polynomials times $e^{-\langle R, \mathbf M R \rangle_\emptyset/2}$, and all their derivatives are integrable. By \zcref{l:grass-berezin}\ref{i:grass-berezin-odd-shift} and \ref{i:grass-berezin-even-shift}, the first two shifts do not change the integral.

For the shift by a family $c$ of complex constants, we apply \zcref{l:contour-stokes} with $\mathbf z_t(x) = x + t c$, coefficientwise. Here $j_t = 1$ and $|\partial_t \mathbf z_t| = |c|$. In the notation $| \cdot |_\emptyset$ of the proof of \zcref{p:rep-exact} for the modulus of the body, we have
\[
\Big| e^{-\langle R, \mathbf M R \rangle/2} \Big|_\emptyset \le e^{-\lambda_{\min}(\mathbf M) |x|^2/2 + C |x| + C} \qquad \text{at } R = x + t c ,
\]
uniformly in $t \in [0, 1]$. The other coefficients are bounded by polynomials times the right side, and \eqref{e:contour-stokes-majorant} holds. Together with the case $B = 0$, this implies the identity. The last assertion follows in the same way from the shift by $C$.
\end{proof}

\section{Real parts along the deformation}\label{s:contour-real}

We now compute the real parts of the Gaussian terms along the deformations. For $c \ge 0$, $t \in [0, 1]$, $P \in \mathrm{Herm}_{\rm d}(2k)$, and $X \in \mathrm{Herm}_{\rm o}(2k)$, we set
\begin{equation}\label{e:contour-homotopy}
R_t(P, X) = P - \iu \Lambda_{\mathrm B} \big( (1 - t)(f_0(X) - c) + X \big) .
\end{equation}
Thus $R_1(P, X) = P - \iu \Lambda_{\mathrm B} X$ is Hermitian, and $R_0(P, X)$ is the point of $\mathcal S^{\mathrm B} + \iu c \Lambda_{\mathrm B}$ with coordinates $(P, X)$. With $c = \eta$, the matrices $R_t(P, X)$ are the BB blocks of the cycle $\mathcal S_{\Gamma, t}$ of \zcref{s:rep-cycle}.

\begin{lemma}\label{l:contour-real}
Let $c \ge 0$ and $\eta' \ge 0$, let $\zeta \in \C^{2k}$, and let $t \in [0, 1]$.
\begin{enumerate}[label=(\alph*)]
\item\label{i:contour-real-vertex} For $m \ge 0$ and $R = R_t(P, X)$,
\begin{equation}\label{e:contour-vertex}
\begin{aligned}
& \Re \Big[ -\frac{m}{2} \Tr R^2 - \iu \Tr\big( R (\zeta \zeta^* + \eta') \Lambda_{\mathrm B} \big) \Big] \\
& \qquad = -\frac{m}{2} \Big( \|P\|^2 + \|X\|^2 - (1 - t)^2 \|f_0(X) - c\|^2 \Big) \\
& \qquad\quad - \zeta^* \big( (1 - t)(f_0(X) - c) + X \big) \zeta - (1 - t) \eta' \big( \Tr f_0(X) - 2kc \big) .
\end{aligned}
\end{equation}
If $m > 0$ and $\bar\eta = m c + \eta' > 0$, the right side is at most
\begin{equation}\label{e:contour-vertex-bound}
-\frac{m}{2} \|P\|^2 - \frac{\bar\eta}{4} \Tr f_0(X) + m k (s_E^2 + c^2) + 2k \eta' c + (s_E + c) |\zeta|^2 + \frac{|\zeta|^4}{m} + \frac{k \bar\eta s_E}{2} + \frac{k \bar\eta^2}{6m} .
\end{equation}
\item\label{i:contour-real-edge} For $w \ge 0$, $R = R_t(P, X)$, and $R' = R_t(P', X')$,
\begin{equation}\label{e:contour-edge}
\Re \Big[ -\frac{w}{2} \Tr(R - R')^2 \Big] = -\frac{w}{2} \Big( \|P - P'\|^2 + \|X - X'\|^2 - (1 - t)^2 \|f_0(X) - f_0(X')\|^2 \Big) ,
\end{equation}
and
\begin{equation}\label{e:contour-edge-identity}
\|X - X'\|^2 - \|f_0(X) - f_0(X')\|^2 = s_E^2 \Tr\big( \mathsf g_X^2 \mathsf g_{X'}^{-2} + \mathsf g_X^{-2} \mathsf g_{X'}^2 - 2 \Id \big) \ge 0 .
\end{equation}
In particular, the right side of \eqref{e:contour-edge} is at most $-\frac{w}{2} \|P - P'\|^2$, and $\|f_0(X) - f_0(X')\| \le \|X - X'\|$.
\item\label{i:contour-real-pinned} Let $c = 0$, $w \ge 0$, and $R_* = P_* - \iu \Lambda_{\mathrm B}(f_0(X_*) + X_*) \in \mathcal S^{\mathrm B}$. Then for $R = R_t(P, X)$,
\[
\Re \Big[ -\frac{w}{2} \Tr(R - R_*)^2 \Big] \le -\frac{w}{2} \|P - P_*\|^2 - \frac{w s_E}{2 \|\mathsf g_{X_*}^2\|_{\rm op}} \Tr f_0(X) + 2 w k s_E^2 + \frac{w}{2} \|f_0(X_*)\|^2 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with \eqref{e:contour-vertex}. We set
\[
Z = (1 - t)(f_0(X) - c) + X ,
\]
which is Hermitian, so that $R = P - \iu \Lambda_{\mathrm B} Z$. As in the proof of \zcref{l:rep-cycle}\ref{i:rep-cycle-gauss}, the trace $\Tr(P \Lambda_{\mathrm B} Z)$ is real, and
\[
\Lambda_{\mathrm B} Z \Lambda_{\mathrm B} = (1 - t)(f_0(X) - c) - X ,
\]
since $f_0(X)$ is block diagonal and $X$ block off-diagonal. We obtain
\[
\Re \Tr R^2 = \|P\|^2 - \Tr(\Lambda_{\mathrm B} Z \Lambda_{\mathrm B} Z) = \|P\|^2 + \|X\|^2 - (1 - t)^2 \|f_0(X) - c\|^2 .
\]
Moreover, $\Tr(P (\zeta \zeta^* + \eta') \Lambda_{\mathrm B})$ is real, since $\Lambda_{\mathrm B} P$ and $\zeta \zeta^* + \eta'$ are Hermitian, and
\[
\Tr\big( \Lambda_{\mathrm B} Z (\zeta \zeta^* + \eta') \Lambda_{\mathrm B} \big) = \zeta^* Z \zeta + \eta' \Tr Z, \qquad \Tr Z = (1 - t)(\Tr f_0(X) - 2kc) .
\]
Combining the last two displays yields \eqref{e:contour-vertex}.

We next prove \eqref{e:contour-vertex-bound}, and we begin with the Gaussian term. Since $f_0(X)^2 = s_E^2 + X^2$, we have
\[
\|f_0(X) - c\|^2 = 2k s_E^2 + \|X\|^2 - 2c \Tr f_0(X) + 2k c^2 ,
\]
and the Gaussian term in \eqref{e:contour-vertex} becomes
\[
-\frac{m}{2} \|P\|^2 - \frac{m}{2} t (2 - t) \|X\|^2 + (1 - t)^2 m k (s_E^2 + c^2) - (1 - t)^2 m c \Tr f_0(X) .
\]

We now bound the source term. We write
\[
Z = \big( f_0(X) + X \big) - t f_0(X) - (1 - t) c .
\]
Using $f_0(X) + X > 0$, $\|f_0(X)\|_{\rm op} \le s_E + \|X\|$, and Young's inequality, we find
\[
-\zeta^* Z \zeta \le t (s_E + \|X\|) |\zeta|^2 + c |\zeta|^2 \le (s_E + c) |\zeta|^2 + \frac{m t}{4} \|X\|^2 + \frac{|\zeta|^4}{m} .
\]

We now combine the two bounds. Since $t \le t(2 - t)$, the sum of the terms with $\|X\|^2$ and $\Tr f_0(X)$ is bounded by
\[
-\frac{m}{4} t (2 - t) \|X\|^2 - \big( (1 - t)^2 m c + (1 - t) \eta' \big) \Tr f_0(X) .
\]
When $t \le 1/2$, the second term is bounded by $-\frac{\bar\eta}{4} \Tr f_0(X)$. When $t \ge 1/2$, we have $t(2 - t) \ge 3/4$. Using $\Tr f_0(X) \le 2k s_E + \sqrt{2k} \|X\|$ and maximizing over $\|X\|$, we find
\[
\frac{\bar\eta}{4} \Tr f_0(X) - \frac{3m}{16} \|X\|^2 \le \frac{k \bar\eta s_E}{2} + \frac{k \bar\eta^2}{6m} .
\]
In each case, the last display but one is bounded by
\[
-\frac{\bar\eta}{4} \Tr f_0(X) + \frac{k \bar\eta s_E}{2} + \frac{k \bar\eta^2}{6m} .
\]
Collecting the terms gives \eqref{e:contour-vertex-bound}.

We now prove \ref{i:contour-real-edge}. The constant $c$ cancels in $R - R'$. The computation of \ref{i:contour-real-vertex} with $m = w$, $\zeta = 0$, and $\eta' = 0$, and with $f_0(X) - f_0(X')$ and $X - X'$ in place of $f_0(X) - c$ and $X$, gives \eqref{e:contour-edge}.

For \eqref{e:contour-edge-identity}, we use $s_E \mathsf g_X^2 = f_0(X) + X$ and $s_E \mathsf g_X^{-2} = f_0(X) - X$ to compute
\[
s_E^2 \Tr\big( \mathsf g_X^2 \mathsf g_{X'}^{-2} + \mathsf g_X^{-2} \mathsf g_{X'}^2 \big) = 2 \Tr\big( f_0(X) f_0(X') \big) - 2 \Tr(X X') .
\]
On the other hand, since $\|f_0(X)\|^2 = 2k s_E^2 + \|X\|^2$, we have
\[
\|X - X'\|^2 - \|f_0(X) - f_0(X')\|^2 = 2 \Tr\big( f_0(X) f_0(X') \big) - 2 \Tr(X X') - 4k s_E^2 ,
\]
and the identity follows. To see that its right side is nonnegative, note that for positive definite matrices $A$ and $A'$,
\[
\Tr\big( A A'^{-1} + A^{-1} A' - 2 \Id \big) = \sum_\lambda \big( \lambda + \lambda^{-1} - 2 \big) \ge 0 ,
\]
where $\lambda$ runs over the eigenvalues of $A'^{-1/2} A A'^{-1/2}$. Finally, the right side of \eqref{e:contour-edge} is nonincreasing in $t$, and \eqref{e:contour-edge-identity} bounds its value at $t = 0$ by $-\frac{w}{2} \|P - P'\|^2$.

Finally, we prove \ref{i:contour-real-pinned}. As in the computation of \ref{i:contour-real-edge}, we have
\[
\Re \Big[ -\frac{w}{2} \Tr(R - R_*)^2 \Big] = -\frac{w}{2} \Big( \|P - P_*\|^2 + \|X - X_*\|^2 - \|(1 - t) f_0(X) - f_0(X_*)\|^2 \Big) .
\]
Expanding the last norm, we see that this exceeds its value at $t = 0$ by
\[
\begin{aligned}
\frac{w}{2} \Big( -t(2 - t) \|f_0(X)\|^2 + 2t \Tr\big( f_0(X) f_0(X_*) \big) \Big) &\le \frac{w}{2} \sup_{y \ge 0} \big( -t y^2 + 2t y \|f_0(X_*)\| \big) \\
&= \frac{w}{2} t \|f_0(X_*)\|^2 .
\end{aligned}
\]
The identity \eqref{e:contour-edge-identity} shows that the value at $t = 0$ is
\begin{multline*}
-\frac{w}{2} \|P - P_*\|^2 - \frac{w s_E^2}{2} \Tr\big( \mathsf g_X^2 \mathsf g_{X_*}^{-2} + \mathsf g_X^{-2} \mathsf g_{X_*}^2 - 2 \Id \big) \\
\le -\frac{w}{2} \|P - P_*\|^2 - \frac{w s_E^2}{2} \Tr\big( \mathsf g_X^2 \mathsf g_{X_*}^{-2} \big) + 2 w k s_E^2 ,
\end{multline*}
and
\[
\Tr\big( \mathsf g_X^2 \mathsf g_{X_*}^{-2} \big) \ge \|\mathsf g_{X_*}^2\|_{\rm op}^{-1} \Tr \mathsf g_X^2 = \big( s_E \|\mathsf g_{X_*}^2\|_{\rm op} \big)^{-1} \Tr f_0(X) ,
\]
where we used $\Tr X = 0$.
\end{proof}

The main point of this appendix is the identity \eqref{e:contour-vertex} at $t = 0$, which explains the role of the translation discussed after \zcref{l:rep-cycle}. With $c = \eta' = 0$, its right side does not decay in $X$ at $t = 0$. On the untranslated cycle $\mathcal S^{\mathrm B}$, the Gaussian is flat in the noncompact directions, and the source $\zeta \zeta^*$ of rank one produces decay in only some of them. Either a translation $c > 0$ or a linear damping $\eta' > 0$ restores the decay, through the term $-\frac{\bar\eta}{4} \Tr f_0(X)$ in \eqref{e:contour-vertex-bound}. In the open chain, the damping enters as the translation $c = \eta$, and in the anchored chain as the linear term with $\eta' = \eta$.

\section{The deformation lemma}\label{s:contour-deform}

We now combine these computations for a finite graph. Let $n \ge 1$ and let $m_1, \dots, m_n \ge 0$ be masses. We fix edge weights $w_{ij} = w_{ji} \ge 0$ for $i \ne j$, and weights $w_{i *}, w_{i **} \ge 0$ of links to two fixed points $R_*, R_{**} \in \mathcal S^{\mathrm B}$. Fix also $c, \eta' \ge 0$ and $\zeta_1, \dots, \zeta_n \in \C^{2k}$. For $R = (R_1, \dots, R_n) \in (\C^{2k \times 2k})^n$, we set
\begin{equation}\label{e:contour-V}
\begin{aligned}
\mathcal E(R) = {} & - \sum_i \frac{m_i}{2} \Tr R_i^2 - \sum_{i < j} \frac{w_{ij}}{2} \Tr(R_i - R_j)^2 \\
& - \sum_i \Big( \frac{w_{i *}}{2} \Tr(R_i - R_*)^2 + \frac{w_{i **}}{2} \Tr(R_i - R_{**})^2 \Big) \\
& - \iu \sum_i \Tr\big( R_i (\zeta_i \zeta_i^* + \eta') \Lambda_{\mathrm B} \big) .
\end{aligned}
\end{equation}

\begin{lemma}\label{l:contour-deform}
Suppose that one of the following holds.
\begin{enumerate}[label=(\roman*)]
\item\label{i:contour-deform-massive} We have $m_i > 0$ for all $i$, $c + \eta' > 0$, and $c = 0$ if some $w_{i *}$ or $w_{i **}$ is positive.
\item\label{i:contour-deform-heat} We have $n = 1$, $m_1 = 0$, $\zeta_1 = 0$, $c = \eta' = 0$, and $w_{1 *} > 0$.
\end{enumerate}
Then there exist $C, c' > 0$, depending on all the data, such that for all $t \in [0, 1]$ and all $(P_i, X_i)_{i \in [n]}$,
\begin{equation}\label{e:contour-deform-bound}
\Re \mathcal E\big( (R_t(P_i, X_i))_{i \in [n]} \big) \le C - c' \sum_{i = 1}^n \big( \|P_i\|^2 + \Tr f_0(X_i) \big) .
\end{equation}
Consequently, for every polynomial $p$ in the entries of $R$, the integral $\int p(R_t) e^{\mathcal E(R_t)} \dd P \dd X$ over $(\mathrm{Herm}_{\rm d}(2k) \times \mathrm{Herm}_{\rm o}(2k))^n$, with $R_t = (R_t(P_i, X_i))_i$, converges absolutely and does not depend on $t \in [0, 1]$.
\end{lemma}

\begin{proof}
We begin with case \ref{i:contour-deform-massive}. We bound the vertex terms with \eqref{e:contour-vertex-bound}, where $\bar\eta_i = m_i c + \eta' > 0$, the edge terms with \zcref{l:contour-real}\ref{i:contour-real-edge}, and the links to $R_*$ and $R_{**}$, if present, with \zcref{l:contour-real}\ref{i:contour-real-pinned}, keeping only the constants. Summing these bounds, we obtain \eqref{e:contour-deform-bound} with $c' = \min_i \min(m_i/2, \bar\eta_i/4)$.

In case \ref{i:contour-deform-heat}, the vertex term vanishes. We use \zcref{l:contour-real}\ref{i:contour-real-pinned} for the link to $R_*$, together with
\[
\|P - P_*\|^2 \ge \frac12 \|P\|^2 - \|P_*\|^2 ,
\]
and we note that the link to $R_{**}$ contributes at most a constant.

For the second assertion, we apply \zcref{l:contour-stokes} with $\mathbf z_t(P, X) = R_t$ and with the entire function $F = p \, e^{\mathcal E}$. In the complex coordinates of \zcref{s:contour-stokes}, the map $\mathbf z_t$ is
\[
(P, X) \mapsto \big( P - \iu (1 - t) \Lambda_{\mathrm B} (f_0(X) - c), \, X \big) ,
\]
at each site. The Jacobian matrix of $\mathbf z_t$ is block triangular with identity blocks on the diagonal, and therefore $j_t = 1$. The bound $\|f_0(X) - f_0(X')\| \le \|X - X'\|$ of \zcref{l:contour-real}\ref{i:contour-real-edge} implies that $\|D \mathbf z_t\|_{\rm op} \le 2$. Moreover, there exist $C$ and $K$ such that for all $t \in [0, 1]$,
\[
\begin{gathered}
|\partial_t \mathbf z_t| = \Big( \sum_i \|f_0(X_i) - c\|^2 \Big)^{1/2} \le C \Big( 1 + \sum_i \|X_i\| \Big) , \\
|p(R_t)| \le C \Big( 1 + \sum_i \big( \|P_i\| + \|X_i\| \big) \Big)^K .
\end{gathered}
\]
Using \eqref{e:contour-deform-bound} and $\Tr f_0(X) \ge \|X\|$, we conclude that \eqref{e:contour-stokes-majorant} holds with an integrable $F^\sharp$.
\end{proof}

\section{Proof of \texorpdfstring{\zcref{p:rep-contour}}{the product-contour identity}}\label{s:contour-proof}

Recall the cycles $\mathcal S_{\Gamma, t}$ of \zcref{s:rep-cycle} and the integrand
\[
F_\psi(R) = \exp\Big( -\frac12 \langle R, J^{-1} R \rangle - \iu \sum_{i = 1}^N \Str\big( R_i \psi_i \psi_i^* \Lambda \big) \Big) ,
\]
and fix $\zeta_1, \dots, \zeta_N \in \C^{2k}$. We expand $p F_\psi$ in the odd entries of the $R_i$ and the odd coordinates $\chi_i$, $\bar \chi_i$. By \eqref{e:rep-str-vector}, we have $\Str(R_i \psi_i \psi_i^* \Lambda) = \psi_i^* \Lambda R_i \psi_i$, whose body $\zeta_i^* \Lambda_{\mathrm B} R_i^{\mathrm{BB}} \zeta_i$ involves only the BB block, and the odd entries appear in the exponent only through nilpotent terms. Each coefficient of $p F_\psi$ is therefore a polynomial in the BB and FF entries of the $R_i$, times
\[
e^{\mathcal E(R^{\mathrm{BB}})} \exp\Big( \frac12 \sum_{i, j} (J^{-1})_{ij} \Tr\big( R_i^{\mathrm{FF}} R_j^{\mathrm{FF}} \big) \Big) .
\]
Here $\mathcal E$ is \eqref{e:contour-V} with $n = N$, $m_i = 1$, $w_{i, i + 1} = W^2$, all other weights zero, and $\eta' = 0$, with the given $\zeta_i$. We used \eqref{e:rep-precision} and the identity $\zeta_i^* \Lambda_{\mathrm B} R_i^{\mathrm{BB}} \zeta_i = \Tr(R_i^{\mathrm{BB}} \zeta_i \zeta_i^* \Lambda_{\mathrm B})$, and the plus sign in the FF factor comes from the minus sign of $\Str$ on the FF block.

The BB blocks of $\mathcal S_{\Gamma, t}$ are the matrices $R_t(P, X)$ of \eqref{e:contour-homotopy} with $c = \eta$, so case \ref{i:contour-deform-massive} of \zcref{l:contour-deform} applies, with $\bar\eta_i = \eta$. Summing the bound \eqref{e:contour-vertex-bound} over the sites and the bound of \zcref{l:contour-real}\ref{i:contour-real-edge} over the links yields \eqref{e:rep-homotopy}, with any constant $C_{k, \eta}$ such that
\[
C_{k, \eta} \big( 1 + |\zeta_i|^4 \big) \ge k(s_E^2 + \eta^2) + (s_E + \eta) |\zeta_i|^2 + |\zeta_i|^4 + \frac{k \eta s_E}{2} + \frac{k \eta^2}{6} .
\]
Since $s_E \le 1$, we may choose $C_{k, \eta}$ depending only on $k$ and $\eta$. This completes the proof of \zcref{p:rep-contour}\ref{i:rep-contour-bound}.

Recall that the FF blocks of $\mathcal S_{\Gamma, t}$ have the form $\iu M_i + (1 - t) c_{\mathrm F}$, where $c_{\mathrm F} = \kappa_E \Id + \iu \eta_0 \Gamma_{\mathrm F}$. Since $J^{-1} \ge \Id$, the real part of the exponent of the FF factor is at most $-\frac12 \sum_i \|M_i\|^2 + C \sum_i \|M_i\| + C$ on $\mathcal S_{\Gamma, t}$, uniformly in $t$. We now apply \zcref{l:contour-stokes} to each coefficient, with $d = 8k^2 N$ and the joint deformation $\mathbf z_t$ of the BB and FF blocks that parametrizes $\mathcal S_{\Gamma, t}^N$. The Jacobian of $\mathbf z_t$ is one, as in the proof of \zcref{l:contour-deform}, since the FF blocks are translated by a constant. The derivative $\partial_t \mathbf z_t$ and the polynomial factors grow at most polynomially. By \eqref{e:contour-deform-bound} and the Gaussian bound on the FF factor, \eqref{e:contour-stokes-majorant} holds with an integrable $F^\sharp$. We conclude that each coefficient of $\int_{\mathcal S_{\Gamma, t}^N} p F_\psi \dd R$ converges absolutely and is independent of $t$, which is \zcref{p:rep-contour}\ref{i:rep-contour-deform}.
\hfill\qed

\section{The heat kernel on the cycle}\label{s:contour-heat}

We now prove \zcref{l:rep-heat}. Let $t, t' > 0$ and $S, S'' \in \mathcal S$. To avoid a clash with the heat time, we write $\tau \in [0, 1]$ for the deformation parameter in \eqref{e:contour-homotopy}, with $c = 0$.

The symmetry $k_t(S, S') = k_t(S', S)$ is clear. Let $(P, X, M)$ and $(P', X', M')$ be the coordinates of $S$ and $S'$. Since $S - S'$ has the FF block $\iu (M - M')$, the body of $\Str(S - S')^2$ has real part
\[
\|P - P'\|^2 + \|X - X'\|^2 - \|f_0(X) - f_0(X')\|^2 + \|M - M'\|^2 \ge \|P - P'\|^2 + \|M - M'\|^2 ,
\]
where we used \eqref{e:contour-edge} with $\tau = 0$ and \eqref{e:contour-edge-identity}. This implies the bound on the body of $k_t(S, S')$.

For the first identity, consider the coefficients of $k_t(S, S')$ in the odd entries of $S$ and $S'$ as functions of $S'^{\mathrm{BB}}$ and $S'^{\mathrm{FF}}$. They are polynomials times $e^{\mathcal E(S'^{\mathrm{BB}})} e^{\Tr(S'^{\mathrm{FF}} - S^{\mathrm{FF}})^2/(4t)}$, where $\mathcal E$ is \eqref{e:contour-V} with $n = 1$, $m_1 = 0$, $\zeta_1 = 0$, $\eta' = 0$, $w_{1 *} = (2t)^{-1}$, $w_{1 **} = 0$, and $R_* = S^{\mathrm{BB}}$. The FF factor is a Gaussian in $M'$, since $\Tr(\iu (M' - M))^2 = -\|M' - M\|^2$. Case \ref{i:contour-deform-heat} of \zcref{l:contour-deform} shows that $k_t(S, \cdot)$ is integrable on $\mathcal S$. Together with \zcref{l:contour-stokes}, applied as in \zcref{s:contour-proof}, it also shows that the integral does not change if the BB block of $S'$ is deformed from $\mathcal S^{\mathrm B}$ to the Hermitian matrices. The resulting cycle is the translate of $\mathcal S_\flat$ by $\diag(0 \mid \kappa_E \Id)$, and on it we write
\[
-\frac{1}{4t} \Str(S' - S)^2 = -\frac{1}{4t} \Str S'^2 - \iu \Str\Big( S' \cdot \frac{\iu S}{2t} \Big) - \frac{1}{4t} \Str S^2 .
\]
We apply \zcref{l:contour-flat} with $N = 1$, $\mathbf M = (2t)^{-1}$, and $B = \iu S/(2t)$, and we obtain
\[
\int_{\mathcal S} k_t(S, S') \dd S' = e^{\Str(S^2)/(4t)} e^{-\Str(S^2)/(4t)} = 1 .
\]

For the second identity, we argue in the same way with $w_{1 *} = (2t)^{-1}$, $w_{1 **} = (2t')^{-1}$, $R_* = S^{\mathrm{BB}}$, and $R_{**} = S''^{\mathrm{BB}}$. We then apply \zcref{l:contour-flat} on the flat cycle, with $\mathbf M = (t + t')/(2 t t')$ and $B = \iu (S/(2t) + S''/(2t'))$, and we find
\[
\int_{\mathcal S} k_t(S, S') k_{t'}(S', S'') \dd S' = \exp\Big( \frac{t t'}{t + t'} \Str\Big( \frac{S}{2t} + \frac{S''}{2t'} \Big)^2 - \frac{\Str S^2}{4t} - \frac{\Str S''^2}{4t'} \Big) .
\]
Expanding the square and using $\Str(S S'') = \Str(S'' S)$, we find
\[
\frac{t t'}{t + t'} \Str\Big( \frac{S}{2t} + \frac{S''}{2t'} \Big)^2 - \frac{\Str S^2}{4t} - \frac{\Str S''^2}{4t'} = -\frac{\Str(S - S'')^2}{4(t + t')} .
\]
This completes the proof of \zcref{l:rep-heat}.
\hfill\qed

\section{The deformation in the anchored chain}\label{s:contour-anchored}

In the proof of \zcref{p:rep-anchored}, we deform the variables $S_1, \dots, S_n$ of the anchored chain from $\mathcal S$ to the cycle with Hermitian BB blocks, for fixed $\psi$. We now explain why \zcref{l:contour-deform} applies. The BB part of the exponent of $\ell_n(S; \psi)$ is \eqref{e:contour-V} with unit masses, $w_{i, i + 1} = W^2$, the link $w_{1 *} = W^2$ to $R_* = S^{\mathrm{BB}}$, the given $\zeta_i$, and $\eta' = \eta$. Indeed, since the BB block of $\Gamma$ is $\eps \Lambda_{\mathrm B}$, the BB part of $-\iu \eta_0 \Str(S_i \Gamma)$ is the linear term $-\iu \eta \Tr(S_i^{\mathrm{BB}} \Lambda_{\mathrm B})$. The cycle $\mathcal S$ is the case $\tau = 0$ of \eqref{e:contour-homotopy} with $c = 0$, so case \ref{i:contour-deform-massive} applies. The FF blocks stay on $\kappa_E \Id + \iu \mathrm{Herm}(2k)$, where the FF part of the exponent is a Gaussian in the $M_i$, and the odd variables appear polynomially. As in \zcref{s:contour-proof}, each coefficient of the integrand is integrable on the deformed cycles, uniformly in $\tau$, and its integral is independent of $\tau$. At $\tau = 1$, the cycle is the translate of $\mathcal S_\flat^n$ by $\diag(0 \mid \kappa_E \Id)$ at each site, and applying \zcref{l:contour-flat} with $\mathbf M = J_n^{-1}$ and $B_i = \iu b_i$, we obtain the Gaussian integral used there.

For the marked anchored chains, the extra factor $\prod_i p_{\alpha_i}(\psi_i)$ involves only the $\psi_i$, and the same argument applies. The deformation of this section, with the inverse superdeterminants written as $\psi$-integrals and the order of the integrals exchanged, proves \zcref{p:rep-anchored} directly in the direction from the chain to the Gaussian matrix, without an auxiliary regularization. The damping of the onsite weights supplies the decay in the noncompact directions, through the term $-\frac{\bar\eta}{4} \Tr f_0(X)$ of \eqref{e:contour-vertex-bound} with $\bar\eta = \eta' = \eta$.

\section{The source factor on the saddle manifold}\label{s:contour-kick}

We now bound the BB part of the source factor $w_\Gamma/w_0 = e^{-\iu \eta_0 \Str(S \Gamma)}$ of \zcref{s:rep-symmetry}, together with its derivatives, at the points $S$ with $S^{\mathrm{BB}} = \kappa_E - \iu s_E Q$ and $Q \in H_k$. These bounds are used in Part IV, and they are stated in the geometry of \zcref{s:sigma}. Recall the space $H_k$, the weight $v$ of \eqref{e:sigma-weight}, and the Levi-Civita connection $\nabla$ of \zcref{s:sigma}.

\begin{lemma}\label{l:rep-kick}
Let $\Gamma$ be a source supermatrix, and for $Q \in H_k$ set $\mathbf S(Q) = e^{-\iu \eta_0 \Tr((\kappa_E - \iu s_E Q) \eps \Lambda_{\mathrm B})}$, which is the BB part of the source factor at a point $S$ with $S^{\mathrm{BB}} = \kappa_E - \iu s_E Q$. Then
\begin{equation}\label{e:rep-kick}
\mathbf S(Q) = e^{-2 \eta s_E (v(Q) - 1)} \in \big( 0, e^{-2k \eta s_E} \big] .
\end{equation}
In particular $0 < \mathbf S \le 1$. Moreover, for $m \in \{1, 2\}$ there exists $C$, depending only on $k$ and $s_E$, such that $|\nabla^m \mathbf S| \le C \eta v e^{-s_E \eta v}$ on $H_k$ whenever $\eta \le 1$. For a point $S \in \mathcal S$ with coordinates $(\kappa_E \Id, X, M)$, we have $\mathbf S(Q_X) = e^{-\eta \Tr f_0(X)}$, where $Q_X$ is as in \zcref{l:rep-cycle}\ref{i:rep-cycle-saddle}.
\end{lemma}

\begin{proof}
Using $\Tr \Lambda_{\mathrm B} = 0$, we compute the exponent,
\[
-\iu \eta \Tr\big( \kappa_E \Lambda_{\mathrm B} - \iu s_E Q \Lambda_{\mathrm B} \big) = -\eta s_E \Tr(\Lambda_{\mathrm B} Q) ,
\]
and the definition \eqref{e:sigma-weight} of $v$ gives \eqref{e:rep-kick}. The bound follows from $\frac12 \Tr(\Lambda_{\mathrm B} Q) \ge k$, which is \zcref{l:sigma-body}\ref{i:sigma-body-trace}.

For the derivatives, we write $\mathbf S = e^{-2 \eta s_E (v - 1)}$, so that
\[
\nabla \mathbf S = -2 \eta s_E (\nabla v) \mathbf S, \qquad \nabla^2 \mathbf S = \big( 4 \eta^2 s_E^2 \, \nabla v \otimes \nabla v - 2 \eta s_E \nabla^2 v \big) \mathbf S .
\]
Recall from \zcref{l:sigma-body}\ref{i:sigma-body-derivatives} that
\[
|\nabla v| + |\nabla^2 v| \le C v .
\]
For the term with $\eta^2 v^2$, we use
\[
\eta^2 v^2 e^{-2 \eta s_E v} \le \big( \eta v e^{-\eta s_E v} \big) \sup_{x \ge 0} x e^{-s_E x} = (e s_E)^{-1} \eta v e^{-\eta s_E v} ,
\]
and together with $e^{2 \eta s_E} \le e^2$, this implies the bound.

Finally, \zcref{l:rep-cycle}\ref{i:rep-cycle-g} implies that $\Lambda_{\mathrm B} \mathsf g_X^{-1} \Lambda_{\mathrm B} = \mathsf g_X$, and therefore
\[
s_E \Tr(\Lambda_{\mathrm B} Q_X) = s_E \Tr\big( \Lambda_{\mathrm B} \mathsf g_X^{-1} \Lambda_{\mathrm B} \mathsf g_X \big) = s_E \Tr \mathsf g_X^2 = \Tr\big( f_0(X) + X \big) = \Tr f_0(X) ,
\]
where we used $\Tr X = 0$ in the last step. Inserting this into the exponent above, we find $\mathbf S(Q_X) = e^{-\eta \Tr f_0(X)}$.
\end{proof}

In the critical regime, $\eta = \eps/(N \rho(E))$ is of order $\delta_W = W^{-2}$, so that the bound of \zcref{l:rep-kick} reads $|\nabla^m \mathbf S| \le C \delta_W v e^{-c \delta_W v}$, with constants depending on $\eps$, $E$, and the range of $X_N(E)$.

\chapter{Proof of the regular realization}\label{s:regularity}\label{s:sigma-regular-proof}

In this appendix, we prove \zcref{p:sigma-regular}, the description \eqref{e:sigma-domain-p} of the domains, and \zcref{l:sigma-chains}, which are stated in \zcref{s:sigma-partition-sec}. We use the notation of \zcref{s:sigma}, and the proofs use only the material of \zcref{s:sigma} that precedes these statements. The operator $\mathsf G$ is a second-order elliptic system on the bundle of superfunctions over $\mathcal M_k^0$, with a potential that grows like $v$. We realize it by Kato's form method, and we follow the standard arguments for elliptic operators on manifolds of bounded geometry \cite{shubin1992spectral}. Two features need care. The principal part of $\mathsf C_k$ is not a multiple of the identity on the odd coefficients, and the potential is not real. Both problems are solved by the choice of a small weight $\omega$ in the coefficient norms, since in the norm $| \cdot |_{2; \omega}$ the nilpotent parts of the principal symbol and of the potential become small.

Throughout the proof, constants may depend on $k$, $X$, $\eps$, $R_{\mathrm F}$, $p$, and $\omega$, and they are bounded for $(X, \eps)$ in compact subsets of $(0, \infty)^2$. We write $\| \cdot \| = \| \cdot \|_0$ and $\langle \cdot, \cdot \rangle = \langle \cdot, \cdot \rangle_0$.

\section{Local structure}\label{s:sigma-local}

By \zcref{l:sigma-casimir}\ref{i:sigma-casimir-local} and the homogeneity of \zcref{s:sigma-weighted}, in every translated chart the generator has the form
\begin{equation}\label{e:sigma-generator-local}
\mathsf G = - X \Delta_{\mathcal M_k^0} + X \sum_{\mu, \nu} n^{\mu \nu} \partial_\mu \partial_\nu + \sum_\mu \tilde b^\mu \partial_\mu + \tilde c + \pi \Str(Q \Gamma) ,
\end{equation}
where the coefficients $n^{\mu \nu}$, $\tilde b^\mu$, and $\tilde c$ are linear maps of $\Grass{4k^2}$ with smooth coefficients, the same in all translated charts. Each $n^{\mu \nu}$ raises the degree by at least two. In the norm $| \cdot |_{2; \omega}$, a derivative in $\chi_a$ costs a factor $\omega^{-1}$ and a factor $\chi_a$ gains a factor $\omega$, by \zcref{l:grass-norm}. Therefore
\begin{equation}\label{e:sigma-n-small}
\|n^{\mu \nu}\|_{| \cdot |_{2; \omega} \to | \cdot |_{2; \omega}} \le C \omega^2, \qquad \|\tilde b^\mu\| + \|\tilde c\| \le C_\omega ,
\end{equation}
where $C$ is uniform in $\omega \in (0, 1]$, and $C_\omega$ may depend on $\omega$. For the potential, \eqref{e:sigma-potential}, \zcref{l:sigma-multipliers}, and the bound $|\Tr(Q^{\mathrm{FF}} M)| \le 2k \|M\|_{\mathrm{op}}$ for the body imply
\begin{equation}\label{e:sigma-potential-bounds}
\begin{gathered}
\Re \big( \pi \Str(Q \Gamma) \big)_\emptyset \ge 2 \pi \eps (v - 1 - k) - C R_{\mathrm F}, \\
\big| \pi \Str(Q \Gamma) - (\pi \Str(Q \Gamma))_\emptyset \big|_{1; \omega} \le C \omega^2 (\eps v + R_{\mathrm F}) .
\end{gathered}
\end{equation}
Here we used that the soul of $Q^{\mathrm{FF}}$ has degree at least two, since odd powers of $\Theta$ have vanishing diagonal blocks, and that the imaginary part of the body comes only from the bounded fermionic term.

\section{The form}\label{s:sigma-form}

For compactly supported smooth superfunctions $f$ and $f'$, we set $\mathfrak t[f, f'] = \langle \mathsf G f, f' \rangle$ and $\|f\|_V^2 = \|\nabla f\|^2 + \|v^{1/2} f\|^2 + \|f\|^2$. We claim that there exist $c > 0$ and $C$ such that
\begin{equation}\label{e:sigma-coercive}
\Re \mathfrak t[f, f] + C \|f\|^2 \ge c \|f\|_V^2, \qquad |\mathfrak t[f, f']| \le C \|f\|_V \|f'\|_V ,
\end{equation}
for all compactly supported smooth $f$ and $f'$, provided $\omega$ is small enough.

To prove \eqref{e:sigma-coercive}, we fix a partition of unity $1 = \sum_\ell \phi_\ell^2$ on $\mathcal M_k^0$ subordinate to a cover by the domains of translated charts, with uniformly bounded multiplicity, such that each $\phi_\ell$ is the transport of one of finitely many fixed functions by the action of $G_0$. Such a cover exists since $\mathcal M_k^0$ is homogeneous. In each chart, we integrate the second-order terms by parts once. The term $-X \Delta_{\mathcal M_k^0}$ gives $X \|\nabla f\|^2$, up to terms bounded by $C \|\nabla f\| \|f\|$ that come from the derivatives of the $\phi_\ell$ and from the change of the odd frame between charts. Using \eqref{e:sigma-n-small}, we bound the terms with $n^{\mu \nu}$ by $C \omega^2 \|\nabla f\|^2 + C_\omega \|\nabla f\| \|f\|$, and the first-order and zeroth-order terms by $C_\omega \|\nabla f\| \|f\| + C_\omega \|f\|^2$.

For the potential, \eqref{e:sigma-potential-bounds} implies that
\[
\Re \langle \pi \Str(Q \Gamma) f, f \rangle \ge 2 \pi \eps \|v^{1/2} f\|^2 - C \omega^2 (\eps + R_{\mathrm F}) \|v^{1/2} f\|^2 - C \|f\|^2 ,
\]
where we used \zcref{l:grass-norm}\ref{i:grass-norm-sub} for the soul. We now choose $\omega$ so small that $C \omega^2 \le X/2$ in the bound for the principal part and $C \omega^2 (\eps + R_{\mathrm F}) \le \pi \eps$ in the bound for the potential. Absorbing the products $\|\nabla f\| \|f\|$ by Young's inequality then yields the first inequality in \eqref{e:sigma-coercive}. These two conditions are the only requirements on $\omega$ in the proof, and they hold uniformly for $(X, \eps)$ in compact subsets of $(0, \infty)^2$. The second inequality follows from the same integration by parts and the bound $|\pi \Str(Q \Gamma)|_{1; \omega} \le C v$.

By \eqref{e:sigma-coercive}, the form $\mathfrak t + C$ is sectorial and closable, and the domain of its closure is the completion of the compactly supported smooth superfunctions in $\| \cdot \|_V$. This completion is the space $V_0$ of part \ref{i:sigma-regular-kato}, since a superfunction with $\|f\|_V < \infty$ is the limit in $\| \cdot \|_V$ of $\psi_R f$, with the cutoffs $\psi_R$ of \eqref{e:sigma-cutoff}, followed by mollification in the charts. By Kato's first representation theorem \cite[Theorem~VI.2.1]{kato1995perturbation}, there exists an m-sectorial operator $\mathsf G_{(0)} + C$ such that $f \in D(\mathsf G_{(0)})$ if and only if $f \in V_0$ and there exists $g \in L^2_0$ with $\bar{\mathfrak t}[f, f'] = \langle g, f' \rangle$ for all $f' \in V_0$, and then $\mathsf G_{(0)} f = g$. Since the compactly supported smooth superfunctions are dense in $V_0$, it suffices to test with these $f'$, and an integration by parts yields the characterization
\begin{equation}\label{e:sigma-domain}
D(\mathsf G_{(0)}) = \{ f \in V_0 : \mathsf G f \in L^2_0 \} ,
\end{equation}
where $\mathsf G f$ is taken in the sense of distributions, and $\mathsf G_{(0)} f = \mathsf G f$. In particular, $\mathsf G_{(0)}$ extends $\mathsf G$ on compactly supported smooth superfunctions. Since $\mathsf G_{(0)} + C$ is m-sectorial, the operator $-\mathsf G_{(0)}$ generates a holomorphic semigroup with $\|e^{-t \mathsf G_{(0)}}\| \le e^{C t}$ \cite{kato1995perturbation}.

\section{The core}\label{s:sigma-core}

We now show that the compactly supported smooth superfunctions are a core for $\mathsf G_{(0)}$, and we first record the local regularity of the elements of $D(\mathsf G_{(0)})$. Let $f \in D(\mathsf G_{(0)})$. By \eqref{e:sigma-generator-local}, the principal part of $\mathsf G$ in a chart is triangular with respect to the degree in the $\chi_a$, with diagonal part $-X \Delta_{\mathcal M_k^0}$, since each $n^{\mu \nu}$ raises the degree. Since $f \in V_0$ and $\mathsf G f \in L^2_0$, the component $f_j$ of $f$ of degree $j$ satisfies $-X \Delta_{\mathcal M_k^0} f_j = g_j$ in each chart, where $g_j$ is square integrable once the components of degree less than $j$ have square integrable second derivatives. By induction on $j$ and interior regularity for scalar elliptic equations \cite{gilbarg2001elliptic}, $f$ has locally square integrable second derivatives.

We claim that $\psi_R f \to f$ in the graph norm of $\mathsf G_{(0)}$. We have $\psi_R f \in V_0$ and
\[
\mathsf G(\psi_R f) = \psi_R \mathsf G f + [\mathsf G, \psi_R] f .
\]
The potential commutes with $\psi_R$. The commutator is therefore a first-order operator whose coefficients are derivatives of $\psi_R$ of order one and two, multiplied by bounded coefficients of $\mathsf G$, and
\[
\|[\mathsf G, \psi_R] f\| \le C \big( \|\nabla \psi_R\|_\infty + \|\nabla^2 \psi_R\|_\infty \big) \big( \|\nabla f\| + \|f\| \big) \le C R^{-1} \|f\|_V \longrightarrow 0 .
\]
Moreover $\psi_R f \in D(\mathsf G_{(0)})$ by \eqref{e:sigma-domain}, and $\psi_R f \to f$ and $\psi_R \mathsf G f \to \mathsf G_{(0)} f$ in $L^2_0$, which proves the claim. Finally, a compactly supported element of $D(\mathsf G_{(0)})$ is the limit in the graph norm of its mollifications in finitely many charts, since its second derivatives are square integrable. We have proved part \ref{i:sigma-regular-kato} for $p = 0$.

\section{Weights}\label{s:sigma-weights-proof}

Let $p \in \R$. Multiplication by $v^p$ is a unitary map from $L^2_p$ onto $L^2_0$ that preserves the compactly supported smooth superfunctions. We have
\[
v^p \mathsf G v^{-p} = \mathsf G + \mathcal R_p ,
\]
where $\mathcal R_p$ is a first-order operator whose coefficients are polynomials in the derivatives of $\log v$ of order one and two, multiplied by coefficients of the differential part of $\mathsf G$. In particular, conjugating the first-order term contributes the bounded zeroth-order term $-p \sum_\mu \tilde b^\mu \partial_\mu \log v$. These coefficients are bounded, by \zcref{l:sigma-body}\ref{i:sigma-body-derivatives} and \eqref{e:sigma-n-small}, and \eqref{e:sigma-coercive} and the arguments of \zcref{s:sigma-form,s:sigma-core} hold for $\mathsf G + \mathcal R_p$ on $L^2_0$. Transporting back by multiplication by $v^{-p}$, we obtain part \ref{i:sigma-regular-kato} for all $p$, with $V_p = v^{-p} V_0$, which is the space displayed there, and the description \eqref{e:sigma-domain-p} of the domain of $\mathsf G_{(p)}$.

We now prove the consistency in part \ref{i:sigma-regular-weights}. Let $q \ge p$. Then $V_q \subset V_p$, since $v^p f = v^{p - q} (v^q f)$, and multiplication by $v^{p - q} \le 1$ preserves $V_0$ by \zcref{l:sigma-body}\ref{i:sigma-body-derivatives}. Let $\lambda$ be larger than the shifts of $\mathsf G_{(p)}$ and $\mathsf G_{(q)}$, let $f \in L^2_q$, and let $g = (\mathsf G_{(q)} + \lambda)^{-1} f$. Then $g \in V_q \subset V_p$, and $\mathsf G g = f - \lambda g \in L^2_p$ in the sense of distributions. Using \eqref{e:sigma-domain-p}, we find that $g \in D(\mathsf G_{(p)})$ and $(\mathsf G_{(p)} + \lambda) g = f$. The resolvents of $\mathsf G_{(p)}$ and $\mathsf G_{(q)}$ agree on $L^2_q$, and so do the semigroups, by the exponential formula $e^{-t \mathsf G} = \lim_{n \to \infty} (\Id + t \mathsf G/n)^{-n}$ \cite{kato1995perturbation}.

Next, we prove the smoothing estimate. Let $f \in L^2_0$ and $g(t) = e^{-t \mathsf G_{(0)}} f$. Since the semigroup is holomorphic, $\|\mathsf G_{(0)} g(t)\| \le C t^{-1} \|f\|$ for $0 < t \le T$, and \eqref{e:sigma-coercive} implies that
\[
c \|v^{1/2} g(t)\|^2 \le \Re \langle \mathsf G_{(0)} g(t), g(t) \rangle + C \|g(t)\|^2 \le C (t^{-1} + 1) \|f\|^2 .
\]
This is the case $p = 0$, $m = 1$ of the estimate, and the same argument for $\mathsf G + \mathcal R_p$ yields the case $m = 1$ for all $p$. For general $m$, we write $e^{-t \mathsf G} = (e^{-t \mathsf G/m})^m$, which is legitimate by consistency, and we apply the case $m = 1$ with the weights $p, p + \frac12, \dots, p + \frac{m - 1}{2}$.

It remains to show that $e^{-t \mathsf G} f$ is rapidly decreasing for $t > 0$ and $f \in L^2_p$. Recall the domains $D(\mathsf G^j_{(p)})$ of the powers of $\mathsf G$ from \zcref{s:sigma-partition-sec}. By the smoothing estimate, consistency, and holomorphy, $g = e^{-t \mathsf G} f$ belongs to $D(\mathsf G_{(p')}^n)$ for all $p'$ and all $n$. We use interior elliptic estimates in the translated charts. Let $x \in \mathcal M_k^0$, and let $B_1 \subset B_2$ denote the images of the balls of radii one and two centered at $\Lambda$ in the translated chart centered at $x$. We claim that for every integer $j \ge 1$ and every $p \in \R$, there exists $C$, independent of $x$, such that
\begin{equation}\label{e:sigma-chains-interior}
\sum_{i = 0}^{2j} \|\nabla^i g\|_{L^2(B_1)} \le C \, v(x)^j \sum_{l = 0}^j \|\mathsf G^l g\|_{L^2(B_2)} , \qquad g \in D(\mathsf G^j_{(p)}) ,
\end{equation}
where the norms are those of the coefficients in the chart.

To prove \eqref{e:sigma-chains-interior}, we first note that the local form of the coercivity estimate \eqref{e:sigma-coercive}, with a cutoff function, bounds the first derivatives of $g$ on a ball between $B_1$ and $B_2$. The part of degree $s$ of the equation $\mathsf G g = h$ is then an equation $-X \Delta_{\mathcal M_k^0} g_s = h_s - (\dots)$, in which the omitted terms contain second derivatives only of the parts of $g$ of degree at most $s - 2$, since each $n^{\mu \nu}$ in \eqref{e:sigma-generator-local} raises the degree by at least two, and first derivatives of all parts. By induction on $s$ and interior regularity for $-X \Delta_{\mathcal M_k^0}$ \cite{gilbarg2001elliptic}, we obtain the case $j = 1$, and the general case follows by differentiating the equation. The constant is uniform in $x$, since the coefficients of $\mathsf G - \pi \Str(Q \Gamma)$ are the same in all translated charts, the potential is a multiplier of degree one by \zcref{l:sigma-multipliers}, and $v$ varies by at most a bounded factor on $B_2$, since $\log v$ is Lipschitz.

Multiplying \eqref{e:sigma-chains-interior} for $g = e^{-t \mathsf G} f$ by $v(x)^{p'}$, summing the squares over a cover of bounded multiplicity, and using the Sobolev embedding theorem, we find that $g$ is smooth and that $\|\nabla^j g\|_{p'} < \infty$ for all $j$ and $p'$. This completes the proof of part \ref{i:sigma-regular-weights}.

\section{Symmetry, the split pairing, and small damping}\label{s:sigma-symmetry-proof}

We begin with part \ref{i:sigma-regular-transpose}. Recall from \eqref{e:sigma-integral} that $\mathcal B_k(f, f') = \int_{\mathcal M_k^0} \int \rho f f' \dd \chi \dd \mathrm{vol}$. The inner Berezin integral is the top coefficient of $\rho f f'$, and
\[
\Big| \int \rho f f' \dd \chi \Big| \le \omega^{-4k^2} |\rho f f'|_{1; \omega} \le C |f|_{2; \omega} |f'|_{2; \omega} ,
\]
where we used \zcref{l:grass-norm}\ref{i:grass-norm-sub} and the Cauchy--Schwarz inequality over the $2^{4k^2}$ monomials. Writing $1 = v^p v^{-p}$ and applying the Cauchy--Schwarz inequality on $\mathcal M_k^0$, we obtain $|\mathcal B_k(f, f')| \le C \|f\|_p \|f'\|_{-p}$.

By \zcref{l:sigma-casimir}\ref{i:sigma-casimir-symmetric}, we have $\mathcal B_k(\mathsf G f, f') = \mathcal B_k(f, \mathsf G f')$ for compactly supported smooth $f$ and $f'$, since the potential acts by multiplication by an even superfunction. These superfunctions are cores for $\mathsf G_{(p)}$ and $\mathsf G_{(-p)}$. Since $\mathcal B_k$ is bounded on $L^2_p \times L^2_{-p}$, the identity extends to $f \in D(\mathsf G_{(p)})$ and $f' \in D(\mathsf G_{(-p)})$. For such $f$ and $f'$, the function $s \mapsto \mathcal B_k(e^{-s \mathsf G} f, e^{-(t - s) \mathsf G} f')$ on $[0, t]$ is differentiable, with derivative
\[
- \mathcal B_k(\mathsf G e^{-s \mathsf G} f, e^{-(t - s) \mathsf G} f') + \mathcal B_k(e^{-s \mathsf G} f, \mathsf G e^{-(t - s) \mathsf G} f') = 0 .
\]
Comparing $s = 0$ and $s = t$, and using that the domains are dense, we obtain part \ref{i:sigma-regular-transpose}.

We now prove part \ref{i:sigma-regular-split}. By the layer cake formula and \zcref{l:sigma-body}\ref{i:sigma-body-volume}, we have $\|1\|_{-q}^2 = \int v^{-2q} \dd \mathrm{vol} < \infty$ for $2q > q_1$, and part \ref{i:sigma-regular-weights} shows that $e^{-t \mathsf G} 1$ is rapidly decreasing for $t > 0$. Applying part \ref{i:sigma-regular-transpose} with $p = -q$, $f = 1$, $t = a$, and $f' = e^{-(T - a) \mathsf G} 1 \in L^2_q$, and using consistency, we find
\[
\mathcal B_k(e^{-a \mathsf G} 1, e^{-(T - a) \mathsf G} 1) = \mathcal B_k(1, e^{-T \mathsf G} 1) = \int e^{-T \mathsf G} 1 .
\]

Finally, we prove part \ref{i:sigma-regular-uniform}, in which the main point is that the soul of the damping is controlled by its body, uniformly as $z \downarrow 0$. Let $0 \le z \le z_0$. Using \zcref{l:sigma-multipliers}\ref{i:sigma-mult-d} and \eqref{e:sigma-dk-body}, we find
\[
|d_k - (d_k)_\emptyset|_{1; \omega} \le C \omega^2 v \le C \omega^2 \big( (d_k)_\emptyset + 1 + k \big) .
\]
Choose $\omega_0 > 0$ small enough for the principal-part estimate of \zcref{s:sigma-form} and for $C \omega_0^2 \le \frac12$, and fix $\omega \in (0, \omega_0]$ for the rest of the argument. Then half of the nonnegative body $z (d_k)_\emptyset$ absorbs the soul of $z d_k$, up to the constant $(1 + k) z_0$, and the argument of \zcref{s:sigma-form} gives, for compactly supported smooth $f$,
\[
\Re \langle \mathsf G_{X, z} f, f \rangle + C_\omega \|f\|^2 \ge c \|\nabla f\|^2 + \frac z2 \langle (d_k)_\emptyset f, f \rangle \ge c \|\nabla f\|^2 ,
\]
\[
|\Im \langle \mathsf G_{X, z} f, f \rangle| \le C_\omega \big( \|\nabla f\|^2 + \|f\|^2 \big) + \frac z2 \langle (d_k)_\emptyset f, f \rangle ,
\]
with $c$ and $C_\omega$ uniform in $z$. The dependence on $\omega$ comes from the first-order and zeroth-order coefficient bounds $C_\omega$ in \eqref{e:sigma-n-small}; Young's inequality retains this dependence in the form shift. The same holds with the weight $v^{2p}$, by the argument of \zcref{s:sigma-weights-proof}. For $z = 0$, these bounds show, as in \zcref{s:sigma-form,s:sigma-core,s:sigma-weights-proof}, that $X \mathsf C_k$ is closable in $L^2_p$, and that its closure has the form domain $H^1_p$ and the domain $\{ f \in H^1_p : \mathsf C_k f \in L^2_p \}$; the potential plays no role in these arguments. The numerical range of $\mathsf G_{X, z} + C_\omega$ lies in a fixed sector for all $z \in [0, z_0]$, and for $0 < s \le T$ and $j \ge 0$,
\[
\|e^{-s \mathsf G_{X, z}}\|_{L^2_p \to L^2_p} \le e^{C_\omega s}, \qquad \|\mathsf G_{X, z}^j e^{-s \mathsf G_{X, z}}\|_{L^2_p \to L^2_p} \le C_{j,\omega} s^{-j} ,
\]
uniformly in $z$, with $\omega$ fixed; the first bound holds for all $s \ge 0$. For $X$ in a compact subset of $(0, \infty)$, the threshold $\omega_0$ and, at fixed admissible $\omega$, these constants can be chosen uniformly in $X$.

The bound on the coefficients of the superfunctions $e^{-s_n \mathsf G_{X, z}} m_n \cdots e^{-s_1 \mathsf G_{X, z}} m_1 1$ in \ref{i:sigma-regular-uniform} is part \ref{i:sigma-chains-compact} of \zcref{l:sigma-chains}, whose proof in \zcref{s:sigma-chains} below uses only the parts of \zcref{p:sigma-regular} proved so far. This completes the proof of \zcref{p:sigma-regular}.

\section{Semigroup products at all times}\label{s:sigma-chains}

We now prove \zcref{l:sigma-chains}, which gives bounds on the semigroup products \eqref{e:sigma-chain} that are uniform in the times.

\begin{proof}[Proof of \zcref{l:sigma-chains}]
We write $\mathsf G = \mathsf G_{X, z}$, and we fix $\omega$ so small that \zcref{p:sigma-regular} holds for the finitely many weights used below, uniformly in $z \in [0, z_0]$. We use three facts.

\emph{(A) Interior estimates.} Recall the interior estimate \eqref{e:sigma-chains-interior} from the proof of \zcref{p:sigma-regular}\ref{i:sigma-regular-weights}, for the balls $B_1 \subset B_2$ of the translated chart centered at $x$. Its proof uses only that $g \in D(\mathsf G^j_{(p)})$, and it applies to $\mathsf G = \mathsf G_{X, z}$ for $z \in [0, z_0]$, with the realization of \zcref{p:sigma-regular}\ref{i:sigma-regular-uniform} if $z = 0$. The constant $C$ in \eqref{e:sigma-chains-interior} is then uniform in $z \le z_0$, since $z d_k$ is $z$ times a multiplier of degree one.

Multiplying \eqref{e:sigma-chains-interior} by $v(x)^{p - j}$, squaring, and summing over the centers of a cover of bounded multiplicity, as in \zcref{s:sigma-form}, we obtain
\begin{equation}\label{e:sigma-chains-elliptic}
\sum_{i = 0}^{2j} \|\nabla^i g\|_{p - j} \le C \sum_{l = 0}^j \|\mathsf G^l g\|_p , \qquad g \in D(\mathsf G^j_{(p)}) .
\end{equation}

\emph{(B) Multipliers.} Let $m$ be a multiplier of degree $s$, let $j \ge 1$, and let $u$ be a smooth superfunction with $\|\nabla^i u\|_p \le C$ for $i \le 2j + 1$. In a translated chart, $\mathsf G^l (m u)$ is a sum of terms $a_\beta \partial^\beta u$ with $|\beta| \le 2l$, whose coefficients are products of derivatives of $m$, of the coefficients of $\mathsf C_k$, and of $z d_k$. The coefficients of $\mathsf C_k$ are bounded with all their derivatives in the translated charts, and $m$ and $z d_k$ are multipliers of degrees $s$ and one, so that
\[
|a_\beta|_{1; 1} \le C v^{s + l}, \qquad |\beta| \le 2l ,
\]
with all derivatives, uniformly in $z \le z_0$. Let $p' = p - s - j - 1$. Then $\mathsf G^l (m u) \in V_{p'}$ for $l < j$, with $H^1_{p'}$ in place of $V_{p'}$ if $z = 0$, and $\mathsf G^j (m u) \in L^2_{p'}$, with norms bounded by a constant. We apply \eqref{e:sigma-domain-p}, or its analogue for $z = 0$ in the proof of \zcref{p:sigma-regular}\ref{i:sigma-regular-uniform}, in turn to $\mathsf G^{j - 1}(m u), \mathsf G^{j - 2}(m u), \dots, m u$, and we obtain
\[
m u \in D(\mathsf G^j_{(p')}), \qquad \sum_{l = 0}^j \|\mathsf G^l (m u)\|_{p'} \le C .
\]

\emph{(C) The semigroup.} For $u \in D(\mathsf G^j_{(p)})$ and $s \ge 0$, we have $e^{-s \mathsf G} u \in D(\mathsf G^j_{(p)})$ and $\mathsf G^l e^{-s \mathsf G} u = e^{-s \mathsf G} \mathsf G^l u$ for $l \le j$, and the first bound of \zcref{p:sigma-regular}\ref{i:sigma-regular-uniform} implies that
\[
\| \mathsf G^l e^{-s \mathsf G} u \|_p \le e^{C s} \|\mathsf G^l u\|_p , \qquad l \le j, \ s \in [0, T] .
\]

We now prove \ref{i:sigma-chains-weighted} by induction over the construction of the semigroup product. Let $q > q_1/2$, so that $1 \in L^2_{-q}$ by \zcref{p:sigma-regular}\ref{i:sigma-regular-split}. The derivatives of the constant $1$ vanish in the translated charts, and (B) with $m = 1$ and $u = 1$ shows that $1 \in D(\mathsf G^J_{(p_J)})$ for every $J$, with $p_J = -q - J - 1$. If $u$ satisfies the bounds of \ref{i:sigma-chains-weighted} for some $J \ge 2$, then (A) bounds $\|\nabla^i u\|_{p - J}$ for $i \le 2J$, and (B) shows that $m u$ satisfies them with $J - 1$ in place of $J$ and a smaller weight. By (C), the bounds are preserved by a semigroup factor. Starting with $J = j + n + 1$, we obtain $f \in D(\mathsf G^{j + 1}_{(p)})$ for some $p$, with bounds uniform in $z$ and in the times, and (A) then implies \eqref{e:sigma-chains-weighted}, after lowering $p$. For \ref{i:sigma-chains-compact}, let $K$ be compact. On a compact neighborhood of $K$, the weight $v$ is bounded above and below, and \ref{i:sigma-chains-weighted} with $j$ large and the Sobolev embedding theorem in the translated charts bound the coefficients of $f$ and their derivatives of order at most $j$ on $K$.

For \ref{i:sigma-chains-time}, fix $z$ and the times. By \ref{i:sigma-chains-weighted}, for every $j$ there exists $p$ with $f \in D(\mathsf G^{j + 1}_{(p)})$. The map $t \mapsto e^{-t \mathsf G} f$ is then continuously differentiable on $[0, \infty)$ in the graph norm of $\mathsf G_{(p)}^j$, with derivative $- \mathsf G e^{-t \mathsf G} f = - e^{-t \mathsf G} \mathsf G f$. Iterating, we find that $t \mapsto e^{-t \mathsf G} f$ is $l$ times continuously differentiable in the graph norm of $\mathsf G_{(p)}^{j - l}$, for $l \le j$, with
\[
\partial_t^l e^{-t \mathsf G} f = (-1)^l e^{-t \mathsf G} \mathsf G^l f .
\] By \eqref{e:sigma-chains-elliptic} and the Sobolev embedding theorem, the coefficients of $\partial_t^l e^{-t \mathsf G} f$ have continuous derivatives in the body variables up to an order that tends to infinity with $j - l$, jointly continuous in $t \in [0, \infty)$. Since $j$ is arbitrary, the coefficients are smooth up to $t = 0$, and $\partial_t u = - \mathsf G u$ holds classically. The bound on $\|\nabla^i e^{-t \mathsf G} f\|_p$ follows from (C) and \eqref{e:sigma-chains-elliptic}.

For \ref{i:sigma-chains-rapid}, let $f$ be rapidly decreasing. Then (B) with $m = 1$ and $u = f$ shows that $f \in D(\mathsf G^j_{(p)})$ for all $j$ and $p$, and the proof of \ref{i:sigma-chains-time} applies with every $p$.

Finally, \ref{i:sigma-chains-scalar} follows from the proofs above and those of \zcref{p:sigma-regular}, in which there are then no odd coordinates, the terms $n^{\mu \nu}$ are absent, and the potential $z (d_k)_\emptyset$ has no soul. In this case the condition on $\omega$ disappears, and the form $f \mapsto X \|\nabla f\|^2 + z \langle (d_k)_\emptyset f, f \rangle$ of $A_{X, z}$ on $L^2_0$ is real and nonnegative. For $z>0$, its form domain is $V_0$, and the positive-damping realization and smoothing proofs apply. At $z=0$, its form domain is $H^1_0$ and the corresponding weighted realization has form domain $H^1_p$. The small-damping estimates and the semigroup-product arguments (A)--(C) apply throughout $0\le z\le z_0$, using this $H^1_p$ domain at zero, as in (B). They give the asserted weighted, compact, time-regularity, and rapid-data bounds also at $z=0$.
\end{proof}

\backmatter
\setlength{\bibsep}{3pt plus 1pt minus 1pt}


\begin{thebibliography}{140}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Agmon(1982)]{agmon1982lectures}
Shmuel Agmon.
\newblock \emph{Lectures on Exponential Decay of Solutions of Second-Order
  Elliptic Equations}.
\newblock Princeton University Press, Princeton, 1982.

\bibitem[Alldridge and Hilgert(2010)]{alldridge2010invariant}
Alexander Alldridge and Joachim Hilgert.
\newblock Invariant {B}erezin integration on homogeneous supermanifolds.
\newblock \emph{J. Lie Theory}, 20\penalty0 (1):\penalty0 65--91, 2010.

\bibitem[Alldridge et~al.(2012)Alldridge, Hilgert, and
  Palzer]{alldridge2012berezin}
Alexander Alldridge, Joachim Hilgert, and Wolfgang Palzer.
\newblock Berezin integration on non-compact supermanifolds.
\newblock \emph{J. Geom. Phys.}, 62\penalty0 (2):\penalty0 427--448, 2012.
\newblock \doi{10.1016/j.geomphys.2011.11.005}.

\bibitem[Altland and Fuchs(1995)]{altland1995spectral}
A.~Altland and D.~Fuchs.
\newblock Spectral statistics of mesoscopic wires: crossover from
  {W}igner--{D}yson to {P}oisson regime.
\newblock \emph{Phys. Rev. Lett.}, 74\penalty0 (21):\penalty0 4269--4272, 1995.
\newblock \doi{10.1103/PhysRevLett.74.4269}.

\bibitem[Al'tshuler and Shklovski{\u\i}(1986)]{altshuler1986repulsion}
B.~L. Al'tshuler and B.~I. Shklovski{\u\i}.
\newblock Repulsion of energy levels and conductivity of small metal samples.
\newblock \emph{Sov. Phys. JETP}, 64\penalty0 (1):\penalty0 127--135, 1986.
\newblock Russian original: Zh. Eksp. Teor. Fiz. \textbf{91} (1986), 220--234.

\bibitem[Bao and Erd{\H{o}}s(2017)]{bao2017delocalization}
Zhigang Bao and L{\'a}szl{\'o} Erd{\H{o}}s.
\newblock Delocalization for a class of random block band matrices.
\newblock \emph{Probab. Theory Related Fields}, 167\penalty0 (3-4):\penalty0
  673--776, 2017.
\newblock \doi{10.1007/s00440-015-0692-y}.

\bibitem[Bauerschmidt et~al.(2019)Bauerschmidt, Brydges, and
  Slade]{bauerschmidt2019introduction}
Roland Bauerschmidt, David~C. Brydges, and Gordon Slade.
\newblock \emph{Introduction to a Renormalisation Group Method}, volume 2242 of
  \emph{Lecture Notes in Mathematics}.
\newblock Springer, Singapore, 2019.
\newblock \doi{10.1007/978-981-32-9593-3}.

\bibitem[Berezin(1987)]{berezin1987introduction}
Felix~Alexandrovich Berezin.
\newblock \emph{Introduction to Superanalysis}.
\newblock D. Reidel (Springer Netherlands), 1987.
\newblock \doi{10.1007/978-94-017-1963-6}.

\bibitem[Blanter and Mirlin(1997)]{blanter1997correlations}
Ya.~M. Blanter and A.~D. Mirlin.
\newblock Correlations of eigenfunctions in disordered systems.
\newblock \emph{Phys. Rev. E}, 55\penalty0 (6):\penalty0 6514--6518, 1997.
\newblock \doi{10.1103/PhysRevE.55.6514}.

\bibitem[Bourgade(2019)]{bourgade2019random}
Paul Bourgade.
\newblock Random band matrices.
\newblock In \emph{Proceedings of the International Congress of Mathematicians
  (ICM 2018)}, pages 2759--2783. World Scientific, 2019.
\newblock \doi{10.1142/9789813272880_0159}.

\bibitem[Bourgade et~al.(2017)Bourgade, Erd{\H{o}}s, Yau, and
  Yin]{bourgade2017universality}
Paul Bourgade, L{\'a}szl{\'o} Erd{\H{o}}s, Horng-Tzer Yau, and Jun Yin.
\newblock Universality for a class of random band matrices.
\newblock \emph{Adv. Theor. Math. Phys.}, 21\penalty0 (3):\penalty0 739--800,
  2017.
\newblock \doi{10.4310/ATMP.2017.v21.n3.a5}.

\bibitem[Bourgade et~al.(2019)Bourgade, Yang, Yau, and
  Yin]{bourgade2019delocalizedII}
Paul Bourgade, Fan Yang, Horng-Tzer Yau, and Jun Yin.
\newblock Random band matrices in the delocalized phase, {II}: {G}eneralized
  resolvent estimates.
\newblock \emph{J. Stat. Phys.}, 174\penalty0 (6):\penalty0 1189--1221, 2019.
\newblock \doi{10.1007/s10955-019-02229-z}.

\bibitem[Bourgade et~al.(2020)Bourgade, Yau, and Yin]{bourgade2020delocalizedI}
Paul Bourgade, Horng-Tzer Yau, and Jun Yin.
\newblock Random band matrices in the delocalized phase {I}: {Q}uantum unique
  ergodicity and universality.
\newblock \emph{Comm. Pure Appl. Math.}, 73\penalty0 (7):\penalty0 1526--1596,
  2020.
\newblock \doi{10.1002/cpa.21895}.

\bibitem[Campanino and Klein(1986)]{campanino1986supersymmetric}
Massimo Campanino and Abel Klein.
\newblock A supersymmetric transfer matrix and differentiability of the density
  of states in the one-dimensional {A}nderson model.
\newblock \emph{Comm. Math. Phys.}, 104\penalty0 (2):\penalty0 227--241, 1986.

\bibitem[Casati et~al.(1990)Casati, Molinari, and Izrailev]{casati1990scaling}
Giulio Casati, Luca Molinari, and Felix Izrailev.
\newblock Scaling properties of band random matrices.
\newblock \emph{Phys. Rev. Lett.}, 64\penalty0 (16):\penalty0 1851--1854, 1990.
\newblock \doi{10.1103/PhysRevLett.64.1851}.

\bibitem[Casati et~al.(1991)Casati, Izrailev, and Molinari]{casati1991scaling}
Giulio Casati, Felix Izrailev, and Luca Molinari.
\newblock Scaling properties of the eigenvalue spacing distribution for band
  random matrices.
\newblock \emph{J. Phys. A}, 24\penalty0 (20):\penalty0 4755--4762, 1991.
\newblock \doi{10.1088/0305-4470/24/20/011}.

\bibitem[Chen and Smart(2022)]{chen2022random}
Nixia Chen and Charles~K. Smart.
\newblock Random band matrix localization by scalar fluctuations, 2022.
\newblock Preprint.

\bibitem[Chernoff(1973)]{chernoff1973essential}
Paul~R. Chernoff.
\newblock Essential self-adjointness of powers of generators of hyperbolic
  equations.
\newblock \emph{Journal of Functional Analysis}, 12:\penalty0 401--414, 1973.

\bibitem[Cipolloni et~al.(2024)Cipolloni, Peled, Schenker, and
  Shapiro]{cipolloni2024dynamical}
Giorgio Cipolloni, Ron Peled, Jeffrey Schenker, and Jacob Shapiro.
\newblock Dynamical localization for random band matrices up to {$W\ll
  N^{1/4}$}.
\newblock \emph{Comm. Math. Phys.}, 405\penalty0 (3):\penalty0 Paper No. 82,
  2024.
\newblock \doi{10.1007/s00220-024-04948-1}.

\bibitem[Comtet et~al.(1998)Comtet, Monthus, and Yor]{comtet1998exponential}
Alain Comtet, C{\'e}cile Monthus, and Marc Yor.
\newblock Exponential functionals of {B}rownian motion and disordered systems.
\newblock \emph{J. Appl. Probab.}, 35:\penalty0 255--271, 1998.
\newblock \doi{10.1239/jap/1032192845}.

\bibitem[Constantinescu(1988)]{constantinescu1988supersymmetric}
F.~Constantinescu.
\newblock The supersymmetric transfer matrix for linear chains with nondiagonal
  disorder.
\newblock \emph{J. Stat. Phys.}, 50\penalty0 (5-6):\penalty0 1167--1177, 1988.
\newblock \doi{10.1007/BF01019159}.

\bibitem[Daley and Vere-Jones(2003)]{daley2003introduction}
Daryl~J. Daley and David Vere-Jones.
\newblock \emph{An Introduction to the Theory of Point Processes. {V}ol. {I}:
  Elementary Theory and Methods}.
\newblock Springer, New York, second edition, 2003.

\bibitem[Daley and Vere-Jones(2008)]{daley2008introduction}
Daryl~J. Daley and David Vere-Jones.
\newblock \emph{An Introduction to the Theory of Point Processes. {V}ol. {II}:
  General Theory and Structure}.
\newblock Springer, New York, second edition, 2008.

\bibitem[Davies(1989)]{davies1989heat}
E.~B. Davies.
\newblock \emph{Heat Kernels and Spectral Theory}.
\newblock Cambridge University Press, Cambridge, 1989.

\bibitem[Disertori(2004)]{disertori2004density}
Margherita Disertori.
\newblock Density of states for {GUE} through supersymmetric approach.
\newblock \emph{Rev. Math. Phys.}, 16\penalty0 (9):\penalty0 1191--1225, 2004.
\newblock \doi{10.1142/S0129055X04002229}.

\bibitem[Disertori and Lager(2017)]{disertori2017density}
Margherita Disertori and Mareike Lager.
\newblock Density of states for random band matrices in two dimensions.
\newblock \emph{Ann. Henri Poincar{\'e}}, 18\penalty0 (7):\penalty0 2367--2413,
  2017.
\newblock \doi{10.1007/s00023-017-0572-3}.

\bibitem[Disertori et~al.(2002)Disertori, Pinson, and
  Spencer]{disertori2002density}
Margherita Disertori, H.~Pinson, and Thomas Spencer.
\newblock Density of states for random band matrices.
\newblock \emph{Comm. Math. Phys.}, 232\penalty0 (1):\penalty0 83--124, 2002.
\newblock \doi{10.1007/s00220-002-0733-0}.

\bibitem[Disertori et~al.(2010)Disertori, Spencer, and
  Zirnbauer]{disertori2010quasi}
Margherita Disertori, Thomas Spencer, and Martin~R. Zirnbauer.
\newblock Quasi-diffusion in a {3D} supersymmetric hyperbolic sigma model.
\newblock \emph{Comm. Math. Phys.}, 300\penalty0 (2):\penalty0 435--486, 2010.
\newblock \doi{10.1007/s00220-010-1117-5}.

\bibitem[Disertori et~al.(2021)Disertori, Lohmann, and
  Sodin]{disertori2021density}
Margherita Disertori, Martin Lohmann, and Sasha Sodin.
\newblock The density of states of {1D} random band matrices via a
  supersymmetric transfer operator.
\newblock \emph{J. Spectr. Theory}, 11\penalty0 (1):\penalty0 125--191, 2021.

\bibitem[DLMF()]{dlmf}
DLMF.
\newblock {NIST} digital library of mathematical functions.
\newblock \url{https://dlmf.nist.gov}, 2026.
\newblock Accessed 2026-11-04.

\bibitem[Drogin(2025)]{drogin2025localization}
Reuben Drogin.
\newblock Localization of one-dimensional random band matrices, 2025.
\newblock Preprint.

\bibitem[Dubova and Yang(2026)]{dubova2026quantum}
Sofiia Dubova and Kevin Yang.
\newblock Quantum diffusion and delocalization in one-dimensional band matrices
  via the flow method.
\newblock \emph{J. Math. Phys.}, 67\penalty0 (3):\penalty0 033301, 2026.
\newblock \doi{10.1063/5.0253873}.

\bibitem[Dufresne(1990)]{dufresne1990distribution}
Daniel Dufresne.
\newblock The distribution of a perpetuity, with applications to risk theory
  and pension funding.
\newblock \emph{Scand. Actuar. J.}, 1990\penalty0 (1):\penalty0 39--79, 1990.
\newblock \doi{10.1080/03461238.1990.10413872}.

\bibitem[Dumaz and Labb{\'e}(2023)]{dumaz2023delocalized}
Laure Dumaz and Cyril Labb{\'e}.
\newblock The delocalized phase of the {A}nderson {H}amiltonian in 1-d.
\newblock \emph{Ann. Probab.}, 51\penalty0 (3):\penalty0 805--839, 2023.
\newblock \doi{10.1214/22-AOP1591}.

\bibitem[Dumaz and Labb{\'e}(2024)]{dumaz2023localization}
Laure Dumaz and Cyril Labb{\'e}.
\newblock Localization crossover for the continuous {A}nderson {H}amiltonian in
  1-d.
\newblock \emph{Invent. Math.}, 235\penalty0 (2):\penalty0 345--440, 2024.
\newblock \doi{10.1007/s00222-023-01225-1}.

\bibitem[Efetov(1982)]{efetov1982supersymmetry}
K.~B. Efetov.
\newblock Supersymmetry method in localization theory.
\newblock \emph{Sov. Phys. JETP}, 55\penalty0 (3):\penalty0 514, 1982.
\newblock Russian original: Zh. Eksp. Teor. Fiz. \textbf{82} (1982), 872.

\bibitem[Efetov(1983)]{efetov1983supersymmetry}
K.~B. Efetov.
\newblock Supersymmetry and theory of disordered metals.
\newblock \emph{Adv. Phys.}, 32\penalty0 (1):\penalty0 53--127, 1983.
\newblock \doi{10.1080/00018738300101531}.

\bibitem[Efetov and Larkin(1983)]{efetov1983kinetics}
K.~B. Efetov and A.~I. Larkin.
\newblock Kinetics of a quantum particle in a long metallic wire.
\newblock \emph{Sov. Phys. JETP}, 58\penalty0 (2):\penalty0 444--451, 1983.
\newblock Russian original: Zh. Eksp. Teor. Fiz. \textbf{85} (1983), 764--778.

\bibitem[Efetov(1997)]{efetov1997supersymmetry}
Konstantin~B. Efetov.
\newblock \emph{Supersymmetry in Disorder and Chaos}.
\newblock Cambridge University Press, 1997.

\bibitem[Erd{\H{o}}s and Knowles(2011{\natexlab{a}})]{erdos2011quantum}
L{\'a}szl{\'o} Erd{\H{o}}s and Antti Knowles.
\newblock Quantum diffusion and eigenfunction delocalization in a random band
  matrix model.
\newblock \emph{Comm. Math. Phys.}, 303\penalty0 (2):\penalty0 509--554,
  2011{\natexlab{a}}.
\newblock \doi{10.1007/s00220-011-1204-2}.

\bibitem[Erd{\H{o}}s and Knowles(2011{\natexlab{b}})]{erdos2011quantumgeneral}
L{\'a}szl{\'o} Erd{\H{o}}s and Antti Knowles.
\newblock Quantum diffusion and delocalization for band matrices with general
  distribution.
\newblock \emph{Ann. Henri Poincar{\'e}}, 12\penalty0 (7):\penalty0 1227--1319,
  2011{\natexlab{b}}.
\newblock \doi{10.1007/s00023-011-0104-5}.

\bibitem[Erd{\H{o}}s and Knowles(2015{\natexlab{a}})]{erdos2015altshulerI}
L{\'a}szl{\'o} Erd{\H{o}}s and Antti Knowles.
\newblock The {A}ltshuler--{S}hklovskii formulas for random band matrices {I}:
  the unimodular case.
\newblock \emph{Comm. Math. Phys.}, 333\penalty0 (3):\penalty0 1365--1416,
  2015{\natexlab{a}}.
\newblock \doi{10.1007/s00220-014-2119-5}.

\bibitem[Erd{\H{o}}s and Knowles(2015{\natexlab{b}})]{erdos2015altshulerII}
L{\'a}szl{\'o} Erd{\H{o}}s and Antti Knowles.
\newblock The {A}ltshuler--{S}hklovskii formulas for random band matrices {II}:
  the general case.
\newblock \emph{Ann. Henri Poincar{\'e}}, 16\penalty0 (3):\penalty0 709--799,
  2015{\natexlab{b}}.
\newblock \doi{10.1007/s00023-014-0333-5}.

\bibitem[Erd{\H{o}}s and Riabov(2025)]{erdos2025zigzag}
L{\'a}szl{\'o} Erd{\H{o}}s and Volodymyr Riabov.
\newblock The zigzag strategy for random band matrices, 2025.
\newblock Preprint.

\bibitem[Erd{\H{o}}s et~al.(2013)Erd{\H{o}}s, Knowles, Yau, and
  Yin]{erdos2013delocalization}
L{\'a}szl{\'o} Erd{\H{o}}s, Antti Knowles, Horng-Tzer Yau, and Jun Yin.
\newblock Delocalization and diffusion profile for random band matrices.
\newblock \emph{Comm. Math. Phys.}, 323\penalty0 (1):\penalty0 367--416, 2013.
\newblock \doi{10.1007/s00220-013-1773-3}.

\bibitem[Ethier and Kurtz(1986)]{ethier1986markov}
Stewart~N. Ethier and Thomas~G. Kurtz.
\newblock \emph{Markov Processes: Characterization and Convergence}.
\newblock Wiley, New York, 1986.

\bibitem[Fan and Zou(2026)]{fan2026poisson}
Jiaqi Fan and Guangyi Zou.
\newblock Poisson statistics of one-dimensional random band matrices, 2026.
\newblock Preprint.

\bibitem[Fan et~al.(2025)Fan, Yang, and Yin]{fan2025block}
Jiaqi Fan, Fan Yang, and Jun Yin.
\newblock A block reduction method for random band matrices with general
  variance profiles, 2025.
\newblock Preprint.

\bibitem[Fan et~al.(2026)Fan, Yang, and Yin]{fan2026localization}
Jiaqi Fan, Fan Yang, and Jun Yin.
\newblock Localization lengths of power-law random band matrices, 2026.
\newblock Preprint.

\bibitem[Feller(1971)]{feller1971introduction}
William Feller.
\newblock \emph{An Introduction to Probability Theory and Its Applications.
  {V}ol. {II}}.
\newblock John Wiley \& Sons, second edition, 1971.

\bibitem[Fyodorov(2002)]{fyodorov2002negative}
Yan~V. Fyodorov.
\newblock Negative moments of characteristic polynomials of random matrices:
  {I}ngham--{S}iegel integral as an alternative to {H}ubbard--{S}tratonovich
  transformation.
\newblock \emph{Nuclear Phys. B}, 621\penalty0 (3):\penalty0 643--674, 2002.
\newblock \doi{10.1016/S0550-3213(01)00508-9}.

\bibitem[Fyodorov(2005)]{fyodorov2005hubbard}
Yan~V. Fyodorov.
\newblock On {H}ubbard--{S}tratonovich transformations over hyperbolic domains.
\newblock \emph{J. Phys.: Condens. Matter}, 17\penalty0 (20):\penalty0
  S1915--S1928, 2005.
\newblock \doi{10.1088/0953-8984/17/20/018}.

\bibitem[Fyodorov and Mirlin(1991)]{fyodorov1991scaling}
Yan~V. Fyodorov and Alexander~D. Mirlin.
\newblock Scaling properties of localization in random band matrices: a
  $\sigma$-model approach.
\newblock \emph{Phys. Rev. Lett.}, 67\penalty0 (18):\penalty0 2405--2409, 1991.
\newblock \doi{10.1103/PhysRevLett.67.2405}.

\bibitem[Fyodorov and Mirlin(1992)]{fyodorov1992analytical}
Yan~V. Fyodorov and Alexander~D. Mirlin.
\newblock Analytical derivation of the scaling law for the inverse
  participation ratio in quasi-one-dimensional disordered systems.
\newblock \emph{Phys. Rev. Lett.}, 69\penalty0 (7):\penalty0 1093--1096, 1992.
\newblock \doi{10.1103/PhysRevLett.69.1093}.
\newblock Erratum: Phys. Rev. Lett. \textbf{69} (1992), 1832.

\bibitem[Fyodorov and Mirlin(1993)]{fyodorov1993level}
Yan~V. Fyodorov and Alexander~D. Mirlin.
\newblock Level-to-level fluctuations of the inverse participation ratio in
  finite quasi {1D} disordered systems.
\newblock \emph{Phys. Rev. Lett.}, 71\penalty0 (3):\penalty0 412--415, 1993.
\newblock \doi{10.1103/PhysRevLett.71.412}.

\bibitem[Fyodorov and Mirlin(1994)]{fyodorov1994statistical}
Yan~V. Fyodorov and Alexander~D. Mirlin.
\newblock Statistical properties of eigenfunctions of random quasi {1D}
  one-particle {H}amiltonians.
\newblock \emph{Int. J. Mod. Phys. B}, 8\penalty0 (27):\penalty0 3795--3842,
  1994.
\newblock \doi{10.1142/S0217979294001640}.

\bibitem[Fyodorov and Mirlin(1995{\natexlab{a}})]{fyodorov1995mesoscopic}
Yan~V. Fyodorov and Alexander~D. Mirlin.
\newblock Mesoscopic fluctuations of eigenfunctions and level-velocity
  distribution in disordered metals.
\newblock \emph{Phys. Rev. B}, 51\penalty0 (19):\penalty0 13403--13409,
  1995{\natexlab{a}}.
\newblock \doi{10.1103/PhysRevB.51.13403}.

\bibitem[Fyodorov and Mirlin(1995{\natexlab{b}})]{fyodorov1995statistical}
Yan~V. Fyodorov and Alexander~D. Mirlin.
\newblock Statistical properties of random banded matrices with strongly
  fluctuating diagonal elements.
\newblock \emph{Phys. Rev. B}, 52\penalty0 (16):\penalty0 R11580--R11583,
  1995{\natexlab{b}}.
\newblock \doi{10.1103/PhysRevB.52.R11580}.

\bibitem[Fyodorov and Strahov(2003)]{fyodorov2003exact}
Yan~V. Fyodorov and Eugene Strahov.
\newblock An exact formula for general spectral correlation function of random
  {H}ermitian matrices.
\newblock \emph{J. Phys. A}, 36\penalty0 (12):\penalty0 3203--3213, 2003.
\newblock \doi{10.1088/0305-4470/36/12/320}.

\bibitem[Fyodorov et~al.(2008)Fyodorov, Wei, and
  Zirnbauer]{fyodorov2008hyperbolic}
Yan~V. Fyodorov, Y.~Wei, and Martin~R. Zirnbauer.
\newblock Hyperbolic {H}ubbard--{S}tratonovich transformation made rigorous.
\newblock \emph{J. Math. Phys.}, 49\penalty0 (5):\penalty0 053507, 2008.
\newblock \doi{10.1063/1.2917066}.

\bibitem[Ghosh and Peres(2017)]{ghosh2017rigidity}
Subhroshekhar Ghosh and Yuval Peres.
\newblock Rigidity and tolerance in point processes: {G}aussian zeros and
  {G}inibre eigenvalues.
\newblock \emph{Duke Math. J.}, 166\penalty0 (10):\penalty0 1789--1858, 2017.
\newblock \doi{10.1215/00127094-2017-0002}.

\bibitem[Gilbarg and Trudinger(2001)]{gilbarg2001elliptic}
David Gilbarg and Neil~S. Trudinger.
\newblock \emph{Elliptic Partial Differential Equations of Second Order}.
\newblock Classics in Mathematics. Springer, Berlin, 2001.

\bibitem[Graf and Vaghi(2007)]{graf2007remark}
Gian~Michele Graf and Alessio Vaghi.
\newblock A remark on the estimate of a determinant by {M}inami.
\newblock \emph{Lett. Math. Phys.}, 79\penalty0 (1):\penalty0 17--22, 2007.
\newblock arXiv:math-ph/0604033.

\bibitem[Grigor'yan(2009)]{grigoryan2009heat}
Alexander Grigor'yan.
\newblock \emph{Heat Kernel and Analysis on Manifolds}, volume~47 of
  \emph{AMS/IP Studies in Advanced Mathematics}.
\newblock American Mathematical Society, Providence, RI, 2009.

\bibitem[G{\"u}neysu(2017)]{guneysu2017covariant}
Batu G{\"u}neysu.
\newblock \emph{Covariant {S}chr{\"o}dinger Semigroups on {R}iemannian
  Manifolds}, volume 264 of \emph{Operator Theory: Advances and Applications}.
\newblock Birkh{\"a}user, 2017.

\bibitem[Helgason(1984)]{helgason1984groups}
Sigurdur Helgason.
\newblock \emph{Groups and Geometric Analysis: Integral Geometry, Invariant
  Differential Operators, and Spherical Functions}.
\newblock Academic Press, Orlando, FL, 1984.

\bibitem[Hislop and Krishna(2022)]{hislop2022local}
Peter~D. Hislop and M.~Krishna.
\newblock On the local eigenvalue statistics for random band matrices in the
  localization regime.
\newblock \emph{J. Stat. Phys.}, 187\penalty0 (3):\penalty0 Paper No. 26, 2022.
\newblock \doi{10.1007/s10955-022-02923-5}.

\bibitem[Hua(1955)]{hua1955inequalities}
Loo-Keng Hua.
\newblock Inequalities involving determinants.
\newblock \emph{Acta Math. Sinica}, 5:\penalty0 463--470, 1955.
\newblock English translation in Amer. Math. Soc. Transl. Ser. 2 \textbf{32}
  (1963), 265--272.

\bibitem[Hunziker(1986)]{hunziker1986distortion}
W.~Hunziker.
\newblock Distortion analyticity and molecular resonance curves.
\newblock \emph{Ann. Inst. H. Poincar\'e Phys. Th\'eor.}, 45:\penalty0
  339--358, 1986.

\bibitem[It{\^o} and McKean(1965)]{ito1965diffusion}
Kiyosi It{\^o} and Henry~P. McKean, Jr.
\newblock \emph{Diffusion Processes and their Sample Paths}, volume 125 of
  \emph{Grundlehren der mathematischen Wissenschaften}.
\newblock Springer, Berlin, 1965.

\bibitem[Ivanov et~al.(2009)Ivanov, Ostrovsky, and
  Skvortsov]{ivanov2009correlations}
D.~A. Ivanov, P.~M. Ostrovsky, and M.~A. Skvortsov.
\newblock Correlations of the local density of states in quasi-one-dimensional
  wires.
\newblock \emph{Phys. Rev. B}, 79\penalty0 (20):\penalty0 205108, 2009.
\newblock \doi{10.1103/PhysRevB.79.205108}.

\bibitem[Kato(1995)]{kato1995perturbation}
Tosio Kato.
\newblock \emph{Perturbation Theory for Linear Operators}.
\newblock Classics in Mathematics. Springer, Berlin, 1995.
\newblock \doi{10.1007/978-3-642-66282-9}.
\newblock Reprint of the 1980 edition.

\bibitem[Katznelson(2004)]{katznelson2004introduction}
Yitzhak Katznelson.
\newblock \emph{An Introduction to Harmonic Analysis}.
\newblock Cambridge University Press, Cambridge, third edition, 2004.

\bibitem[Kettemann(2000)]{kettemann2000symmetry}
S.~Kettemann.
\newblock Symmetry dependence of localization in quasi-one-dimensional
  disordered wires.
\newblock \emph{Phys. Rev. B}, 62\penalty0 (20):\penalty0 R13282--R13285, 2000.
\newblock \doi{10.1103/PhysRevB.62.R13282}.

\bibitem[Kettemann(1999)]{kettemann1999exploring}
Stefan Kettemann.
\newblock Exploring level statistics from quantum chaos to localization with
  the autocorrelation function of spectral determinants.
\newblock \emph{Phys. Rev. B}, 59\penalty0 (7):\penalty0 4799--4802, 1999.
\newblock \doi{10.1103/PhysRevB.59.4799}.

\bibitem[Kieburg(2011)]{kieburg2011efetov}
Mario Kieburg.
\newblock On the {E}fetov--{W}egner terms by diagonalizing a {H}ermitian
  supermatrix.
\newblock \emph{J. Phys. A}, 44\penalty0 (28):\penalty0 285210, 2011.
\newblock \doi{10.1088/1751-8113/44/28/285210}.

\bibitem[Killip and Stoiciu(2009)]{killip2009eigenvalue}
Rowan Killip and Mihai Stoiciu.
\newblock Eigenvalue statistics for {CMV} matrices: from {P}oisson to clock via
  random matrix ensembles.
\newblock \emph{Duke Math. J.}, 146\penalty0 (3):\penalty0 361--399, 2009.
\newblock \doi{10.1215/00127094-2009-001}.

\bibitem[Klein et~al.(1986)Klein, Martinelli, and Perez]{klein1986rigorous}
Abel Klein, Fabio Martinelli, and J.~Fernando Perez.
\newblock A rigorous replica trick approach to {A}nderson localization in one
  dimension.
\newblock \emph{Comm. Math. Phys.}, 106\penalty0 (4):\penalty0 623--633, 1986.

\bibitem[Kolokolov(1993)]{kolokolov1993method}
I.~V. Kolokolov.
\newblock The method of functional integration for one-dimensional
  localization, higher correlators, and the average current flowing in a
  mesoscopic ring in an arbitrary magnetic field.
\newblock \emph{Sov. Phys. JETP}, 76\penalty0 (6):\penalty0 1099, 1993.
\newblock Russian original: Zh. Eksp. Teor. Fiz. \textbf{103} (1993), 2196.

\bibitem[Kravtsov and Mirlin(1994)]{kravtsov1994level}
V.~E. Kravtsov and A.~D. Mirlin.
\newblock Level statistics in a metallic sample: corrections to the
  {W}igner--{D}yson distribution.
\newblock \emph{JETP Lett.}, 60:\penalty0 656, 1994.
\newblock Russian original: Pis'ma Zh. Eksp. Teor. Fiz. \textbf{60} (1994),
  645.

\bibitem[Kritchevski et~al.(2012)Kritchevski, Valk{\'o}, and
  Vir{\'a}g]{kritchevski2012scaling}
Evgenij Kritchevski, Benedek Valk{\'o}, and B{\'a}lint Vir{\'a}g.
\newblock The scaling limit of the critical one-dimensional random
  {S}chr{\"o}dinger operator.
\newblock \emph{Comm. Math. Phys.}, 314\penalty0 (3):\penalty0 775--806, 2012.
\newblock \doi{10.1007/s00220-012-1537-5}.

\bibitem[Kurtz(1969)]{kurtz1969extensions}
Thomas~G. Kurtz.
\newblock Extensions of {T}rotter's operator semigroup approximation theorems.
\newblock \emph{J. Funct. Anal.}, 3:\penalty0 354--375, 1969.

\bibitem[Kurtz(1973)]{kurtz1973limit}
Thomas~G. Kurtz.
\newblock A limit theorem for perturbed operator semigroups with applications
  to random evolutions.
\newblock \emph{J. Funct. Anal.}, 12:\penalty0 55--67, 1973.

\bibitem[Leites(1980)]{leites1980introduction}
Dimitry~A. Leites.
\newblock Introduction to the theory of supermanifolds.
\newblock \emph{Russian Math. Surveys}, 35\penalty0 (1):\penalty0 1--64, 1980.
\newblock \doi{10.1070/RM1980v035n01ABEH001545}.

\bibitem[Lions(1961)]{lions1961equations}
J.-L. Lions.
\newblock \emph{\'{E}quations Diff\'erentielles Op\'erationnelles et
  Probl\`emes aux Limites}.
\newblock Springer, Berlin, 1961.

\bibitem[Liu and Zou(2023)]{liu2024edge}
Dang-Zheng Liu and Guangyi Zou.
\newblock Edge statistics for random band matrices, 2023.
\newblock Preprint.

\bibitem[Marinho and Micklitz(2018)]{marinho2018spectral}
M.~Marinho and T.~Micklitz.
\newblock Spectral correlations in {A}nderson insulating wires.
\newblock \emph{Phys. Rev. B}, 97:\penalty0 041406(R), 2018.
\newblock arXiv:1711.00151.

\bibitem[Matsumoto and Yor(2005)]{matsumoto2005exponentialI}
Hiroyuki Matsumoto and Marc Yor.
\newblock Exponential functionals of {B}rownian motion, {I}: {P}robability laws
  at fixed time.
\newblock \emph{Probab. Surv.}, 2:\penalty0 312--347, 2005.
\newblock \doi{10.1214/154957805100000159}.

\bibitem[Mehler(1866)]{mehler1866entwicklung}
F.~Gustav Mehler.
\newblock Ueber die {E}ntwicklung einer {F}unction von beliebig vielen
  {V}ariablen nach {L}aplaceschen {F}unctionen h{\"o}herer {O}rdnung.
\newblock \emph{J. Reine Angew. Math.}, 66:\penalty0 161--176, 1866.

\bibitem[Micklitz(2016)]{micklitz2016spectral}
T.~Micklitz.
\newblock Spectral correlations in finite-size {A}nderson insulators.
\newblock \emph{Phys. Rev. B}, 93:\penalty0 094201, 2016.
\newblock arXiv:1611.07271.

\bibitem[Micklitz et~al.(2014)Micklitz, M{\"u}ller, and
  Altland]{micklitz2014strong}
T.~Micklitz, C.~A. M{\"u}ller, and A.~Altland.
\newblock Strong {A}nderson localization in cold atom quantum quenches.
\newblock \emph{Phys. Rev. Lett.}, 112:\penalty0 110602, 2014.
\newblock arXiv:1311.2268.

\bibitem[Minami(1996)]{minami1996local}
Nariyuki Minami.
\newblock Local fluctuation of the spectrum of a multidimensional {A}nderson
  tight binding model.
\newblock \emph{Comm. Math. Phys.}, 177\penalty0 (3):\penalty0 709--725, 1996.

\bibitem[Mirlin and Fyodorov(1993)]{mirlin1993statistics}
A.~D. Mirlin and Y.~V. Fyodorov.
\newblock The statistics of eigenvector components of random band matrices:
  analytical results.
\newblock \emph{J. Phys. A}, 26\penalty0 (12):\penalty0 L551--L558, 1993.
\newblock \doi{10.1088/0305-4470/26/12/012}.

\bibitem[Mirlin(2000{\natexlab{a}})]{mirlin2000statistics}
Alexander~D. Mirlin.
\newblock Statistics of energy levels and eigenfunctions in disordered systems.
\newblock \emph{Phys. Rep.}, 326:\penalty0 259--382, 2000{\natexlab{a}}.
\newblock \doi{10.1016/S0370-1573(99)00091-5}.

\bibitem[Mirlin(2000{\natexlab{b}})]{mirlin2000supersymmetry}
Alexander~D. Mirlin.
\newblock Statistics of energy levels and eigenfunctions in disordered and
  chaotic systems: supersymmetry approach.
\newblock In G.~Casati, I.~Guarneri, and U.~Smilansky, editors, \emph{New
  Directions in Quantum Chaos (Proceedings of the International School of
  Physics ``Enrico Fermi'', Course CXLIII)}, pages 223--298. IOS Press,
  Amsterdam, 2000{\natexlab{b}}.

\bibitem[M{\"u}ller-Hill and Zirnbauer(2011)]{mullerhill2011equivalence}
J.~M{\"u}ller-Hill and Martin~R. Zirnbauer.
\newblock Equivalence of domains for hyperbolic {H}ubbard--{S}tratonovich
  transformations.
\newblock \emph{J. Math. Phys.}, 52\penalty0 (5):\penalty0 053506, 2011.
\newblock \doi{10.1063/1.3585672}.

\bibitem[Nakano(2023)]{nakano2022shape}
Fumihiko Nakano.
\newblock Shape of eigenvectors for the decaying potential model.
\newblock \emph{Ann. Henri Poincar{\'e}}, 24\penalty0 (3):\penalty0 871--893,
  2023.
\newblock \doi{10.1007/s00023-022-01222-9}.

\bibitem[Nirenberg(1972)]{nirenberg1972abstract}
L.~Nirenberg.
\newblock An abstract form of the nonlinear {C}auchy--{K}owalewski theorem.
\newblock \emph{J. Differential Geom.}, 6:\penalty0 561--576, 1972.

\bibitem[Nishida(1977)]{nishida1977note}
Takaaki Nishida.
\newblock A note on a theorem of {N}irenberg.
\newblock \emph{J. Differential Geom.}, 12:\penalty0 629--633, 1977.

\bibitem[Olver and Swan(2018)]{olver2018evidence}
Sheehan Olver and Andrew Swan.
\newblock Evidence of the {P}oisson/{G}audin--{M}ehta phase transition for band
  matrices on global scales.
\newblock \emph{Random Matrices Theory Appl.}, 7\penalty0 (2):\penalty0
  1850002, 2018.
\newblock \doi{10.1142/S2010326318500028}.

\bibitem[Ovsjannikov(1971)]{ovsjannikov1971nonlinear}
L.~V. Ovsjannikov.
\newblock A nonlinear {C}auchy problem in a scale of {B}anach spaces.
\newblock \emph{Dokl. Akad. Nauk SSSR}, 200:\penalty0 789--792, 1971.

\bibitem[Paige et~al.(2008)Paige, Styan, Wang, and Zhang]{paige2008hua}
Chris Paige, George P.~H. Styan, Bo-Ying Wang, and Fuzhen Zhang.
\newblock Hua's matrix equality and {S}chur complements.
\newblock \emph{Int. J. Inf. Syst. Sci.}, 4\penalty0 (1):\penalty0 124--135,
  2008.

\bibitem[Parisi and Sourlas(1979)]{parisi1979random}
Giorgio Parisi and Nicolas Sourlas.
\newblock Random magnetic fields, supersymmetry, and negative dimensions.
\newblock \emph{Phys. Rev. Lett.}, 43:\penalty0 744--745, 1979.

\bibitem[Peled et~al.(2019)Peled, Schenker, Shamis, and Sodin]{peled2019wegner}
Ron Peled, Jeffrey Schenker, Mira Shamis, and Sasha Sodin.
\newblock On the {W}egner orbital model.
\newblock \emph{Int. Math. Res. Not. IMRN}, 2019\penalty0 (4):\penalty0
  1030--1058, 2019.

\bibitem[Pinsky(1995)]{pinsky1995positive}
Ross~G. Pinsky.
\newblock \emph{Positive Harmonic Functions and Diffusion}, volume~45 of
  \emph{Cambridge Studies in Advanced Mathematics}.
\newblock Cambridge University Press, Cambridge, 1995.

\bibitem[Ransford(1995)]{ransford1995potential}
Thomas Ransford.
\newblock \emph{Potential Theory in the Complex Plane}.
\newblock Cambridge University Press, Cambridge, 1995.

\bibitem[Reed and Simon(1975)]{reed1975methods}
Michael Reed and Barry Simon.
\newblock \emph{Methods of Modern Mathematical Physics. {II}. {F}ourier
  Analysis, Self-Adjointness}.
\newblock Academic Press, New York, 1975.

\bibitem[Revuz and Yor(1999)]{revuz1999continuous}
Daniel Revuz and Marc Yor.
\newblock \emph{Continuous Martingales and {B}rownian Motion}, volume 293 of
  \emph{Grundlehren der mathematischen Wissenschaften}.
\newblock Springer, Berlin, third edition, 1999.
\newblock \doi{10.1007/978-3-662-06400-9}.

\bibitem[Rifkind and Vir{\'a}g(2018)]{rifkind2018eigenvectors}
Ben Rifkind and B{\'a}lint Vir{\'a}g.
\newblock Eigenvectors of the 1-dimensional critical random {S}chr{\"o}dinger
  operator.
\newblock \emph{Geom. Funct. Anal.}, 28\penalty0 (5):\penalty0 1394--1419,
  2018.
\newblock arXiv:1605.00118.

\bibitem[Rothstein(1987)]{rothstein1987integration}
Mitchell~J. Rothstein.
\newblock Integration on noncompact supermanifolds.
\newblock \emph{Trans. Amer. Math. Soc.}, 299\penalty0 (1):\penalty0 387--396,
  1987.
\newblock \doi{10.1090/S0002-9947-1987-0869418-5}.

\bibitem[Sch{\"a}fer and Wegner(1980)]{schafer1980disordered}
Lothar Sch{\"a}fer and Franz Wegner.
\newblock Disordered system with $n$ orbitals per site: {L}agrange formulation,
  hyperbolic symmetry, and {G}oldstone modes.
\newblock \emph{Z. Phys. B}, 38\penalty0 (2):\penalty0 113--126, 1980.
\newblock \doi{10.1007/BF01598751}.

\bibitem[Schenker(2009)]{schenker2009eigenvector}
Jeffrey Schenker.
\newblock Eigenvector localization for random band matrices with power law band
  width.
\newblock \emph{Comm. Math. Phys.}, 290\penalty0 (3):\penalty0 1065--1097,
  2009.
\newblock \doi{10.1007/s00220-009-0798-0}.

\bibitem[Schwarz and Zaboronsky(1997)]{schwarz1997supersymmetry}
Albert Schwarz and Oleg Zaboronsky.
\newblock Supersymmetry and localization.
\newblock \emph{Comm. Math. Phys.}, 183:\penalty0 463--476, 1997.

\bibitem[Seligman et~al.(1985)Seligman, Verbaarschot, and
  Zirnbauer]{seligman1985spectral}
T.~H. Seligman, J.~J.~M. Verbaarschot, and M.~R. Zirnbauer.
\newblock Spectral fluctuation properties of {H}amiltonian systems: the
  transition region between order and chaos.
\newblock \emph{J. Phys. A}, 18\penalty0 (14):\penalty0 2751--2770, 1985.
\newblock \doi{10.1088/0305-4470/18/14/026}.

\bibitem[Shcherbina and Shcherbina(2016)]{shcherbina2016transfer}
Mariya Shcherbina and Tatyana Shcherbina.
\newblock Transfer matrix approach to {1d} random band matrices: density of
  states.
\newblock \emph{J. Stat. Phys.}, 164:\penalty0 1233--1260, 2016.
\newblock \doi{10.1007/s10955-016-1593-x}.

\bibitem[Shcherbina and Shcherbina(2017)]{shcherbina2017characteristic}
Mariya Shcherbina and Tatyana Shcherbina.
\newblock Characteristic polynomials for {1D} random band matrices from the
  localization side.
\newblock \emph{Comm. Math. Phys.}, 351:\penalty0 1009--1044, 2017.
\newblock \doi{10.1007/s00220-017-2849-2}.

\bibitem[Shcherbina and Shcherbina(2018)]{shcherbina2018universality}
Mariya Shcherbina and Tatyana Shcherbina.
\newblock Universality for {1d} random band matrices: sigma-model
  approximation.
\newblock \emph{J. Stat. Phys.}, 172:\penalty0 627--664, 2018.
\newblock \doi{10.1007/s10955-018-1969-1}.

\bibitem[Shcherbina and Shcherbina(2019)]{shcherbina2019transfer}
Mariya Shcherbina and Tatyana Shcherbina.
\newblock Transfer operator approach to 1d random band matrices.
\newblock In \emph{Proceedings of the International Congress of Mathematicians
  (Rio de Janeiro 2018)}, pages 2687--2707. World Scientific, 2019.
\newblock \doi{10.1142/9789813272880_0156}.
\newblock arXiv:1905.08252.

\bibitem[Shcherbina and Shcherbina(2021)]{shcherbina2021universality}
Mariya Shcherbina and Tatyana Shcherbina.
\newblock Universality for {1d} random band matrices.
\newblock \emph{Comm. Math. Phys.}, 385\penalty0 (2):\penalty0 667--716, 2021.
\newblock \doi{10.1007/s00220-021-04135-6}.

\bibitem[Shcherbina and
  Shcherbina(2026)]{shcherbina2026characteristicthreshold}
Mariya Shcherbina and Tatyana Shcherbina.
\newblock Characteristic polynomials of non-{H}ermitian random band matrices
  near the threshold, 2026.
\newblock Preprint.

\bibitem[Shcherbina(2014)]{shcherbina2014second}
Tatyana Shcherbina.
\newblock On the second mixed moment of the characteristic polynomials of {1D}
  band matrices.
\newblock \emph{Comm. Math. Phys.}, 328\penalty0 (1):\penalty0 45--82, 2014.
\newblock \doi{10.1007/s00220-014-1947-7}.

\bibitem[Shcherbina(2020)]{shcherbina2020characteristic}
Tatyana Shcherbina.
\newblock Characteristic polynomials for random band matrices near the
  threshold.
\newblock \emph{J. Stat. Phys.}, 179\penalty0 (4):\penalty0 920--944, 2020.
\newblock \doi{10.1007/s10955-020-02567-3}.

\bibitem[Shcherbina(2022)]{shcherbina2022susy}
Tatyana Shcherbina.
\newblock {SUSY} transfer matrix approach for the real symmetric {1d} random
  band matrices.
\newblock \emph{Electron. J. Probab.}, 27:\penalty0 1--29, 2022.
\newblock \doi{10.1214/22-EJP747}.

\bibitem[Shubin(1992)]{shubin1992spectral}
M.~A. Shubin.
\newblock Spectral theory of elliptic operators on non-compact manifolds.
\newblock \emph{Ast{\'e}risque}, 207:\penalty0 35--108, 1992.

\bibitem[Simon(2005)]{simon2005functional}
Barry Simon.
\newblock \emph{Functional Integration and Quantum Physics}.
\newblock AMS Chelsea Publishing, Providence, RI, second edition, 2005.

\bibitem[Skvortsov and Ostrovsky(2007)]{skvortsov2007local}
M.~A. Skvortsov and P.~M. Ostrovsky.
\newblock Local correlations of different eigenfunctions in a disordered wire.
\newblock \emph{JETP Lett.}, 85\penalty0 (1):\penalty0 72--76, 2007.
\newblock \doi{10.1134/S0021364007010158}.
\newblock Russian original: Pis'ma Zh. Eksp. Teor. Fiz. \textbf{85} (2007), 79.

\bibitem[Sodin(2010)]{sodin2010spectral}
Sasha Sodin.
\newblock The spectral edge of some random band matrices.
\newblock \emph{Ann. of Math. (2)}, 172\penalty0 (3):\penalty0 2223--2251,
  2010.
\newblock \doi{10.4007/annals.2010.172.2223}.

\bibitem[Spencer(2012)]{spencer2012susy}
Thomas Spencer.
\newblock {SUSY} statistical mechanics and random band matrices.
\newblock In \emph{Quantum Theory from Small to Large Scales}, volume~95 of
  \emph{Lecture Notes of the Les Houches Summer School}, pages 467--518. Oxford
  University Press, 2012.
\newblock \doi{10.1093/acprof:oso/9780199652495.003.0007}.

\bibitem[Spencer(2015)]{spencer2015random}
Thomas Spencer.
\newblock Random banded and sparse matrices.
\newblock In \emph{The {O}xford Handbook of Random Matrix Theory}, pages
  470--488. Oxford University Press, 2015.
\newblock \doi{10.1093/oxfordhb/9780198744191.013.23}.

\bibitem[Sz.-Nagy et~al.(2010)Sz.-Nagy, Foia{\c{s}}, Bercovici, and
  K{\'e}rchy]{sznagy2010harmonic}
B{\'e}la Sz.-Nagy, Ciprian Foia{\c{s}}, Hari Bercovici, and L{\'a}szl{\'o}
  K{\'e}rchy.
\newblock \emph{Harmonic Analysis of Operators on {H}ilbert Space}.
\newblock Universitext. Springer, New York, second edition, 2010.

\bibitem[Trotter(1958)]{trotter1958approximation}
H.~F. Trotter.
\newblock Approximation of semi-groups of operators.
\newblock \emph{Pacific J. Math.}, 8:\penalty0 887--919, 1958.

\bibitem[Varadarajan(2004)]{varadarajan2004supersymmetry}
V.~S. Varadarajan.
\newblock \emph{Supersymmetry for Mathematicians: An Introduction}, volume~11
  of \emph{Courant Lecture Notes in Mathematics}.
\newblock American Mathematical Society, 2004.

\bibitem[Verbaarschot et~al.(1985)Verbaarschot, Weidenm{\"u}ller, and
  Zirnbauer]{verbaarschot1985grassmann}
J.~J.~M. Verbaarschot, H.~A. Weidenm{\"u}ller, and M.~R. Zirnbauer.
\newblock Grassmann integration in stochastic quantum physics: the case of
  compound-nucleus scattering.
\newblock \emph{Phys. Rep.}, 129\penalty0 (6):\penalty0 367--438, 1985.
\newblock \doi{10.1016/0370-1573(85)90070-5}.

\bibitem[Wegner(1979)]{wegner1979mobility}
Franz Wegner.
\newblock The mobility edge problem: continuous symmetry and a conjecture.
\newblock \emph{Z. Phys. B}, 35\penalty0 (3):\penalty0 207--210, 1979.
\newblock \doi{10.1007/BF01319839}.

\bibitem[Wegner(2016)]{wegner2016supermathematics}
Franz Wegner.
\newblock \emph{Supermathematics and its Applications in Statistical Physics:
  {G}rassmann Variables and the Method of Supersymmetry}.
\newblock Lecture Notes in Physics. Springer, Berlin, Heidelberg, 2016.
\newblock \doi{10.1007/978-3-662-49170-6}.

\bibitem[Whitney(1943)]{whitney1943differentiable}
Hassler Whitney.
\newblock Differentiable even functions.
\newblock \emph{Duke Math. J.}, 10:\penalty0 159--160, 1943.

\bibitem[Yang and Yin(2021)]{yang2021delocalizedIII}
Fan Yang and Jun Yin.
\newblock Random band matrices in the delocalized phase, {III}: averaging
  fluctuations.
\newblock \emph{Probab. Theory Related Fields}, 179\penalty0 (1-2):\penalty0
  451--540, 2021.
\newblock \doi{10.1007/s00440-020-01013-5}.

\bibitem[Yau and Yin(2025)]{yau2025delocalization}
Horng-Tzer Yau and Jun Yin.
\newblock Delocalization of one-dimensional random band matrices, 2025.
\newblock Preprint.

\bibitem[Zirnbauer(1996)]{zirnbauer1996riemannian}
Martin~R. Zirnbauer.
\newblock Riemannian symmetric superspaces and their origin in random-matrix
  theory.
\newblock \emph{J. Math. Phys.}, 37\penalty0 (10):\penalty0 4986--5018, 1996.
\newblock \doi{10.1063/1.531675}.

\bibitem[Zirnbauer(2006)]{zirnbauer2006supersymmetry}
Martin~R. Zirnbauer.
\newblock The supersymmetry method of random matrix theory.
\newblock In \emph{Encyclopedia of Mathematical Physics}, volume~5, pages
  151--160. Elsevier, Amsterdam, 2006.

\end{thebibliography}
\end{document}